\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[OT2,OT1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[hidelinks]{hyperref}
\DeclareSymbolFont{cyrletters}{OT2}{wncyr}{m}{n}
\DeclareMathSymbol{\Sha}{\mathalpha}{cyrletters}{"58}
\newcommand{\mathscr}{\mathcal}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\OK}{\mathcal O_K}
\newcommand{\OF}{\mathcal O_F}
\newcommand{\Kinf}{K_\infty}
\newcommand{\Finf}{F_\infty}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\NKQ}{\operatorname{N}_{K/\mathbb Q}}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fg}{\mathfrak g}
\newcommand{\fk}{\mathfrak k}
\newcommand{\fl}{\mathfrak l}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fn}{\mathfrak n}
\newcommand{\fr}{\mathfrak r}
\newcommand{\fe}{\mathfrak e}
\newcommand{\Minf}{M_K^\infty}
\newcommand{\Mfin}{M_K^0}
\newcommand{\nK}{n_K}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Herm}{\operatorname{Herm}}
\renewcommand{\S}{\ensuremath{\mathsection}}

\begin{document}
\title{On the average size of the $6$-Selmer group of elliptic curves over number fields}
\author{Ashvin A. Swaminathan}
\date{}
\maketitle
\begin{abstract}
Let $K$ be a number field. We prove that, when elliptic curves over $K$ are ordered by the height of their short Weierstrass equations, the average size of the $6$-Selmer group is $12$. For $K=\mathbb Q$ this result was obtained independently of, and by a different method from, a recent preprint of Bhargava. The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $K$ be a number field of degree $\nK$ over $\mathbb Q$, with ring of integers $\OK$. Every elliptic curve over $K$ is isomorphic to a curve
\begin{equation*}
E=E_{A,B}:\ y^2=x^3+Ax+B,\qquad A,B\in K,\qquad \Delta=-4A^3-27B^2\ne0,
\end{equation*}
and $E_{A,B}$ is isomorphic to $E_{A',B'}$ exactly when $(A',B')=(u^4A,u^6B)$ for some $u\in K^\times$. Thus elliptic curves over $K$ up to isomorphism are the points of nonzero discriminant of the weighted projective space $\mathbb P(4,6)(K)$, and we order them by the height of this weighted projective space, as Bhargava, Shankar and Wang do \cite[\S2.2 and \S5]{BSW2}. For $(A,B)\in K^2$ let
\begin{equation*}
I(A,B)=\{a\in K:\ a^4A\in\OK,\ a^6B\in\OK\},
\end{equation*}
a fractional ideal of $K$, and define
\begin{equation*}
H(E)=H(A,B)=\Nm\big(I(A,B)\big)^{12}\prod_{v\mid\infty}\max\big(|4A^3|_v,|27B^2|_v\big),
\end{equation*}
where $v$ runs over the archimedean places of $K$ and $|\cdot|_v$ is the normalized absolute value (the square of the usual one at a complex place). By the product formula $H$ is unchanged under $(A,B)\mapsto(u^4A,u^6B)$, so it is a function of the isomorphism class of $E$. When $K=\mathbb Q$, every curve has a unique model with $A,B\in\mathbb Z$ such that no prime $p$ satisfies both $p^4\mid A$ and $p^6\mid B$; on this model $I(A,B)=\mathbb Z$ and $H(E)=\max(4|A|^3,27B^2)$.

For $n\ge1$ let $E[n]$ be the kernel of multiplication by $n$ on $E(\overline K)$, with its Galois action, and write $H^1(L,-)$ for continuous Galois cohomology over a field $L$. The $n$-Selmer group $\operatorname{Sel}_n(E/K)$ is the subgroup of $H^1(K,E[n])$ consisting of the classes whose restriction at every place $v$ of $K$ lies in the image of the Kummer map $E(K_v)/nE(K_v)\to H^1(K_v,E[n])$. Its size counts the zero class. Throughout, a \emph{mark} is a Selmer class on a specified curve; it is not a local orbit, nor a choice of integral model for the class.

When $K=\mathbb Q$, Bhargava and Shankar proved that, with curves ordered by height, the average sizes of the $2$-, $3$-, $4$- and $5$-Selmer groups are $3$, $4$, $7$ and $6$, respectively \cite{BS2,BS3,BS4,BS5}. Bhargava, Shankar and Wang extended these four results to every global field of suitable characteristic, and in particular to every number field \cite[Theorem~4]{BSW2}. In this paper we prove the corresponding result for the $6$-Selmer group over an arbitrary number field.

\begin{theorem}\label{thm:main}
Let $K$ be a number field. For $X>0$ let $\mathcal E_K(X)$ be the set of isomorphism classes of elliptic curves $E$ over $K$ with $H(E)<X$, and let $N_X$ be its cardinality. For $E\in\mathcal E_K(X)$ put $s_i=s_i(E)=\#\operatorname{Sel}_i(E/K)$, the number of global classes, including zero, that satisfy the Kummer conditions at every place of $K$. Then
\begin{equation*}
\lim_{X\to\infty}\frac{M_X}{N_X}=12,\qquad
 M_X=\sum_{E\in\mathcal E_K(X)}s_2s_3=\sum_{E\in\mathcal E_K(X)}s_6.
\end{equation*}
Moreover, the number of elements of exact order six, $P_X=\sum_E(s_2-1)(s_3-1)$, satisfies $P_X/N_X\to6$.
\end{theorem}

The limit does not depend on $K$; the number field enters only the constants of the error terms and the constant $c_K$ in the asymptotic $N_X\sim c_KX^{5/6}$ of Proposition~\ref{prop:aux5}, which cancels.

For $K=\mathbb Q$, Theorem~\ref{thm:main} was obtained independently of Bhargava, who proves that case in his preprint \cite{Bha6}, posted on Hexagon as hexagon:2612.03784v1 in December 2026, by a different method. Section~\ref{sec:comparison} describes his approach and compares the two. Our method generalizes the one developed by Bhargava, Shankar and the author in \cite{BSS}, which formed part of the author's PhD thesis. There the second moment of the size of the $2$-Selmer group over $\mathbb Q$ is bounded by counting pairs of $2$-Selmer elements of the same curve: the count is fibered over the first element, represented by an integral binary quartic form, and the second element is counted among integral representatives that lie in a family of increasingly sparse subsets of a lattice determined by the first. We fiber in the same way over a nonzero $2$-Selmer element, again represented by a binary quartic form, and count a nonzero $3$-Selmer element in the family that the quartic determines. The proof of Theorem~\ref{thm:main} is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.

The two expressions for $M_X$ agree because $\operatorname{Sel}_6(E/K)\simeq\operatorname{Sel}_2(E/K)\times\operatorname{Sel}_3(E/K)$ (Lemma~\ref{res:main:lemma:1}). The classes with a zero component number $s_2+s_3-1$ on each curve and average $3+4-1=6$ by the results of Bhargava, Shankar and Wang. Theorem~\ref{thm:main} is therefore equivalent to the assertion $P_X/N_X\to6$ about the classes of exact order six, and this is what we prove. The marginal results do not suffice: they do not bound the average of the product $s_2s_3$ in terms of the averages of its two factors, since both factors belong to the same curve.

\subsection{Arithmetic consequences}\label{subsec:consequences}

Because the $6$-Selmer group is the product of its primary parts, Theorem~\ref{thm:main} controls the joint behaviour of the $2$- and $3$-Selmer groups of a curve, and through the Kummer sequence it also controls the Mordell--Weil rank and the $2$- and $3$-primary parts of the Tate--Shafarevich group. We record three consequences, proved in Section~\ref{sec:consequences}. Write $\mathbb E_X$, $\mathbb P_X$ and $\operatorname{Cov}_X$ for the average, the proportion and the covariance with respect to the uniform measure on $\mathcal E_K(X)$. Let $\Sha=\Sha(E/K)$ be the Tate--Shafarevich group, $\Sha[i]$ its $i$-torsion subgroup and $\Sha[p^\infty]$ its $p$-primary part, and put $r_E=\operatorname{rank}E(K)$ and $u_i=\#\Sha[i]$.

The first consequence says that, on average, the $2$- and $3$-Selmer groups behave as if they were uncorrelated, and bounds the density of curves on which both are large.

\begin{theorem}\label{thm:cons-joint}
The mean of $s_3$ weighted by the number of nonzero $2$-Selmer elements tends to $4$, and the mean of $s_2$ weighted by the number of nonzero $3$-Selmer elements tends to $3$. In particular $\operatorname{Cov}_X(s_2,s_3)\to0$. The upper mean of $6^{r_E}u_6$ is at most $12$. For $i,j\ge1$, the set of curves whose $2$-Selmer group has dimension at least $i$ and whose $3$-Selmer group has dimension at least $j$ has upper density at most

\begin{equation*}
\min\left(1,\frac6{(2^i-1)(3^j-1)}\right),
\end{equation*}

and the same holds with $\Sha[2]$ and $\Sha[3]$ in place of the $2$- and $3$-Selmer groups.
\end{theorem}

The second bounds the base-$6$ exponential moment of the rank. The constant $g_K=8/5$ in it is a lower bound, proved in Section~\ref{sec:aux3}, for the average excess of $s_6$ over $6^{r_E}$; it uses only the averages of the $2$-, $3$- and $5$-Selmer groups over $K$.

\begin{theorem}\label{thm:cons-rank}
Put $g_K=8/5$. Then

\begin{equation*}
\limsup_X\mathbb E_X6^{r_E}\le12-g_K=\frac{52}5,
 \qquad \mathbb P_X(r_E\ge k)\le\frac{6+o(1)}{(2^k-1)(3^k-1)}\ll6^{-k}\quad(k\ge1),
\end{equation*}

where the $o(1)$ is uniform in $k$. In particular the upper densities of curves of rank at least $3$ and at least $4$ are at most $3/91$ and $1/200$, respectively.
\end{theorem}

The third gives a lower bound for the proportion of $6$-coverings that violate the Hasse principle. Here an element of $\operatorname{Sel}_6(E/K)$ is identified with an everywhere locally soluble $6$-covering of $E$.

\begin{theorem}\label{thm:cons-sha}
The mean number of elements of $\operatorname{Sel}_6(E/K)$ whose covering has no $K$-rational point is at least $g_K=8/5$ in the limit. Among all $6$-Selmer elements, counted together with their curves, the lower fraction whose covering fails the Hasse principle is at least $g_K/12=2/15>13.33\%$.
\end{theorem}

When $K=\mathbb Q$ the same method gives sharper constants and further consequences: an asymmetry between the $2$- and $3$-primary parts of $\Sha$ on a positive proportion of curves, $2$-Selmer elements that do not lift to the $4$-Selmer group, and a positive proportion of rationally soluble coverings among the elements of exact order six. These refinements use three inputs that are available only over $\mathbb Q$: the $p$-parity theorem of Dokchitser and Dokchitser \cite{DD}, a subfamily of density greater than $0.5501$ with equidistributed root numbers \cite{BS5,BSZ}, and the second moment of the $2$-Selmer group \cite{BSS}, together with the positive proportion of curves of rank one \cite{BSZ}. Remark~\ref{rem:Y:Q} explains how they enter.

\subsection{Background}

Poonen and Rains modeled the $p$-Selmer group by the intersection of two random maximal isotropic subspaces. For every global field $k$ and every prime $p$, their model predicts that the average size of $\operatorname{Sel}_p(E/k)$ is $p+1$ \cite[Conjecture~1.1(b)]{PR}. Combining the model at different primes, under the heuristic that the Selmer dimensions at different primes are independent except for their common parity, they predict that for every squarefree $n$ the average size of $\operatorname{Sel}_n(E/k)$ is the sum of the divisors of $n$ \cite[Conjecture~1.4(b)]{PR}. For $n=6$ the prediction is $(2+1)(3+1)=12$, over every number field. For $K=\mathbb Q$, the model of Bhargava, Kane, Lenstra, Poonen and Rains makes the conditional independence explicit: the Selmer groups at different primes are independent conditionally on their shared parity, and the conditional expected size at $p$ is still $p+1$ \cite[\S\S5.6--5.7]{BKLPR}. The value $12=\sum_{d\mid6}d$ is also the one predicted, for $K=\mathbb Q$, by Bhargava and Shankar's conjecture for Selmer groups of composite order \cite[Conjecture~4]{BS4}. We use neither the models nor the conjectures in the proof.

Several related results concern other families or other limits. Over function fields, Feng, Landesman and Rains obtained the moments for squarefree composite orders in the limit of large finite fields at fixed height degree \cite[Theorem~1.6]{FLR}; that limit differs from the limit of large height considered here. Over $\mathbb Q$, Koymans and Smith \cite[Theorem~1.5]{KS} obtained a bounded mixed average of the $2$-Selmer group and the Selmer group of a fixed isogeny of degree $3$, in a family of quadratic twists with irreducible $2$-torsion module and ordered by the twist parameter; and Bhargava, Shankar and Swaminathan proved that the average of $s_2^2$ is at most $15$ \cite{BSS}. We do not know an analogue of the last result over a general number field, and our proof does not use one. On the algebraic side, Fisher constructed $6$-coverings by combining coverings of coprime degrees geometrically \cite{Fisher6}, and Bhargava and Ho described genus one curves together with line bundle data by determinantal representations and Hermitian cubes \cite[\S\S5.1, 5.3--5.5]{CH}. Our question is different from all of these: we count pairs of classes on the same Jacobian, with curves weighted uniformly in the full height family over $K$.

\subsection{Method of proof}\label{subsec:method}

We count pairs consisting of a nonzero $2$-Selmer element and a nonzero $3$-Selmer element of the same curve. Following Bhargava and Shankar \cite{BS2}, and Bhargava, Shankar and Wang over number fields \cite[\S5]{BSW2}, the first is represented by an integral binary quartic form $f$ over $K$ with invariants $I=-48A$ and $J=-1728B$; because the class group of $\mathrm{PGL}_2$ over $\OK$ need not be trivial, ``integral'' means that $f$ lies in one of finitely many lattices $V_\beta$ commensurable with the forms with coefficients in $\OK$ \cite[\S3]{BSW2}. The quartic determines a quadratic algebra $F=K[\theta]/(\theta^2-k)$, where $k\in K^\times$ represents the square class of its leading coefficient, together with a point of $E(F)$ that the involution of $F$ sends to its negative. Relative to this point, the second Selmer element is represented by a Hermitian net over $F$: a three-by-three Hermitian matrix of linear forms in three variables whose determinant is a ternary cubic form defining the corresponding $3$-covering. Section~\ref{sec:nets} constructs these nets, determines their integral orbits at every prime of $K$, and computes the local weights. For a fixed quartic, counting the second element thus becomes counting points of a Hermitian $\OK$-lattice of rank nine (a lattice of rank $9\nK$ over $\mathbb Z$), averaged over the Haar probability on a quotient of $\mathrm{SL}_3(F\otimes_{\mathbb Q}\mathbb R)=\prod_{v\mid\infty}\mathrm{SL}_3(F\otimes_KK_v)$. We then sum over the quartics.

Two features of a general number field shape the argument. First, the integral scalars are the units $\OK^\times$, an infinite group when $K$ is neither $\mathbb Q$ nor imaginary quadratic, and the class group of $\OK$ prevents the existence of global minimal models and of free integral structures. We therefore work throughout with projective modules and with fundamental domains for unit actions, and we fix representatives of the ideal classes once and for all (Section~\ref{sec:Kprelim}). Second, $K$ has several archimedean places, possibly of both types. The reduction theory of $\operatorname{Res}_{K/\mathbb Q}\mathrm{SL}_m$ shows that the cusp is governed by a torus acting by the same real scalar at every archimedean place, the remaining directions being compact modulo units; measured by norms, the lattice counts then have the same exponents in the height as for $\mathbb Q$. Section~\ref{sec:Kprelim} records the corresponding facts about successive minima, lattice-point counts and reduced bases of $\OK$-lattices, with constants depending only on $K$ and the rank, and hence uniform in the quadratic extension $F$.

Where the Hermitian lattice has no short vector, we prove an effective equidistribution theorem for the relevant periods on congruence covers, uniformly in the quadratic extension $F$ (Section~\ref{sec:periods}). It rests on the theorem of Einsiedler, Margulis and Venkatesh \cite{EMV} for the closed orbits of $\operatorname{Res}_{F/\mathbb Q}\mathrm{SL}_3$ inside $\operatorname{Res}_{K/\mathbb Q}\mathrm{SL}_9$. We then compare the arithmetic weights with their averages (Section~\ref{sec:aux65}). This region produces the main term $6$, together with all of the weight lost to failures of the arithmetic conditions.

The region where the lattice has a short vector is the main difficulty. There a frame of three lattice vectors may represent the same three-dimensional $K$-subspace many times, so we first compare the count of frames with a count of distinct $K$-rational three-spaces, at the cost of a small power of the height. Every three-space that is counted has a witness: a triple whose determinant cubic is smooth, has no $K$-rational flex, and has no small integral zero. We then consider the trace-dual annihilator of the span of the short vectors, and the pair formed by its first two successive minima over $K$. Its configuration falls into one of three types: the determinant pencil of the pair is not identically zero; it vanishes identically and the pair has common support; or the first vector has rank one and the second has zero complementary block. Sections~\ref{sec:aux80}, \ref{sec:aux81} and \ref{sec:aux82} treat these three types. Each saves a fixed power of the height, and the saving is established before the loss from the comparison of frames with spaces is introduced. Throughout this step the archimedean and finite tests keep both outcomes of the arithmetic conditions, so no density estimate for the failures is needed.

For the lower bound we work on compact subsets of the two archimedean quotients. A radial weight with uniformly bounded periodization recovers their limiting mass. Outside a finite set of primes of $K$ the local tests impose no solubility condition, so the count includes each rational orbit together with all of its integral models there. We bound the number of these models by reversing the minimisation algorithms of Cremona, Fisher and Stoll, which are formulated over an arbitrary field with a discrete valuation \cite[\S3]{CFSmin}, and we remove the orbits that fail a local condition by sieving two discriminant conditions. The argument includes the denominators that can occur at primes of $K$ ramified in the quadratic algebra.

\subsection{Organization of the paper}

Section~\ref{sec:comparison} compares our method with that of Bhargava \cite{Bha6} over $\mathbb Q$. Section~\ref{sec:Kprelim} collects the facts about number fields and the geometry of numbers over $K$ that are used throughout: measures and covolumes, balanced generators of ideals, successive minima and reduced bases of $\OK$-lattices, lattice-point counts, counts of squarefree ideals, and quadratic extensions of $K$. Sections~\ref{sec:family}--\ref{sec:cubics} develop the arithmetic input. Section~\ref{sec:family} treats the height family, the decomposition of the $6$-Selmer group into its primary parts, and the curves with $K$-rational torsion; Section~\ref{sec:quartics} records the facts about binary quartic forms over $K$ that we need; Section~\ref{sec:nets} constructs the Hermitian nets and their integral orbits; and Section~\ref{sec:cubics} bounds short zeros of ternary cubic forms. Sections~\ref{sec:hermitian}--\ref{sec:thin} develop the geometry of numbers. Section~\ref{sec:hermitian} sets up Hermitian lattices over quadratic extensions of $K$ and their Haar measures; Section~\ref{sec:periods} proves the equidistribution of periods; Section~\ref{sec:orbital} carries out the orbital integration over quartics and constructs the radial majorant; and Section~\ref{sec:thin} studies short vectors and the thin part of the range. Section~\ref{sec:aux65} compares the weighted count with its main term and reduces the thin part to a count of $K$-rational three-spaces.

The upper bound is proved in Sections~\ref{sec:reduction}--\ref{sec:upper}. Section~\ref{sec:reduction} fixes the parameters and reduces the upper bound to the estimate of a single remainder term. Section~\ref{sec:binary} proves estimates for short vectors in binary column modules, Sections~\ref{sec:aux80}--\ref{sec:aux82} bound the three configurations of first pairs, and Section~\ref{sec:upper} combines these bounds. Section~\ref{sec:lower} proves the lower bound and completes the proof of Theorem~\ref{thm:main}. Finally, Section~\ref{sec:consequences} proves the arithmetic consequences.

\subsection{Notation and conventions}\label{subsec:notation}

Throughout, $K$ is a fixed number field of degree $\nK=[K:\mathbb Q]$, with $r_1$ real and $r_2$ complex places, discriminant $D_K$, ring of integers $\OK$, class group $\Cl(K)$ of order $h_K$, regulator $R_K$, and group of roots of unity of order $w_K$. We write $\Minf$ for the set of archimedean places and $\Mfin$ for the set of finite places, which we identify with the nonzero prime ideals $\fp$ of $\OK$; for $v\in\Minf$ we put $d_v=[K_v:\mathbb R]\in\{1,2\}$. The normalized absolute values are $|x|_v=|x|$ at a real place, $|x|_v=|x|^2$ at a complex place, and $|x|_\fp=\Nm\fp^{-v_\fp(x)}$ at a prime $\fp$, where $\Nm\fp=\#(\OK/\fp)$ and $v_\fp$ is the valuation; they satisfy the product formula. We write $K_\fp$, $\mathcal O_\fp$ and $k_\fp$ for the completion, its valuation ring and its residue field, and $\pi_\fp$ for a uniformizer. The absolute norm of a fractional ideal $\fa$ is $\Nm\fa$.

We put $\Kinf=K\otimes_{\mathbb Q}\mathbb R=\prod_{v\in\Minf}K_v$, and for $x\in\Kinf$ we write $\Nm(x)=\prod_{v\in\Minf}|x_v|_v$ and $\|x\|_\infty=\max_v|x_v|_v^{1/d_v}$. An element $x\in\Kinf^\times$ is $c$-balanced if $|x_v|_v^{1/d_v}\le c\,\Nm(x)^{1/\nK}$ for every $v\in\Minf$. The measures on $\Kinf$, on $\Finf=F\otimes_{\mathbb Q}\mathbb R$ for a quadratic algebra $F$ over $K$, and on spaces of Hermitian matrices are fixed in Lemma~\ref{lem:K-measures}. The Dedekind zeta function of $K$ is $\zeta_K(s)=\sum_{\fa}\Nm\fa^{-s}$, the sum running over the nonzero integral ideals, and ``squarefree'' for an integral ideal means not divisible by the square of a prime ideal.

The symbols $O$ and $\ll$ denote upper bounds up to a constant; a subscript indicates the parameters on which the constant may depend, and $\asymp$ denotes bounds in both directions. All implied constants may depend on $K$, and we do not indicate this dependence. Whenever a limit in the height is taken with cutoffs in place, the cutoffs are held fixed. We use the Euclidean norms fixed in Lemma~\ref{lem:K-measures}, and the sup norm on integral coefficient vectors in the test for small zeros. The covolume of a lattice in its real span is computed with the induced Lebesgue measure. For an $\OK$-lattice, the successive minima over $K$ are those of Lemma~\ref{lem:K-minima}. All rationality statements about a real translate of a lattice refer to the $K$-rational structure transported along with the lattice. We write $T=X^{1/12}$, so that $H(E)<X$ means $H(E)^{1/12}<T$.

\section{Comparison with Bhargava's method}\label{sec:comparison}

Bhargava's preprint \cite{Bha6} proves Theorem~\ref{thm:main} for $K=\mathbb Q$ as its Theorem~1, and its Theorems~35 and~41 give the upper and lower bounds for the average of $(s_2-1)(s_3-1)$. The two proofs share their reduction to elements of exact order six, the conclusion, and several inputs, but they are otherwise different. In this section we describe Bhargava's method in his terms, over $\mathbb Q$, summarize ours over $K$, and explain where the two diverge. Section, theorem and equation numbers prefixed by ``B'' refer to \cite{Bha6}; for example, Theorem~B26 is Theorem~26 of \cite{Bha6}.

\subsection{Bhargava's parametrization}

Bhargava parametrizes $6$-Selmer elements directly. An element of $\operatorname{Sel}_6(E/\mathbb Q)$ corresponds to a pair $(C,L)$, where $C$ is a locally soluble curve of genus one whose Jacobian is identified with $E$ and $L$ is a line bundle of degree six on $C$ (\S B3.1). He chooses a projective frame $(s,t,u_1,\dots,u_4)$ of $H^0(C,L)$ such that $s$ and $t$ have no common zero. The pencil spanned by $s$ and $t$ gives a map $\pi:C\to\mathbb P^1$ of degree six, and Proposition~B9 shows that
\begin{equation*}
\pi_*\mathcal O_C\simeq\mathcal O\oplus W\otimes\mathcal O(-1)\oplus\mathcal O(-2),
\end{equation*}
with $W$ of dimension four. The pairing on the middle summand is a constant nonsingular quaternary quadratic form $B$, and the middle product, taken modulo shears, is a pencil $u\sigma_0+v\sigma_1$ of pure spinors for $B$. Conversely, $B$ and the pencil determine the cover. This extends the parametrization of sextic rings by Bhargava and Lemke Oliver, in which a sextic ring with additional data corresponds to a quaternary form $B$ and a vector $\sigma$ in a sixteen-dimensional space satisfying ten quadratic equations; after a linear change of variables these are the equations of the cone of pure spinors for $\mathrm{Spin}(5,5)$ (\S\S B2.2--B2.3).

The images of the element in $\operatorname{Sel}_3(E/\mathbb Q)$ and $\operatorname{Sel}_2(E/\mathbb Q)$ are read off from the pencil (\S B4). Among the ten quadratic equations, those whose differentials vanish along the whole pencil form a space $\mathcal A$ of dimension three, and those whose differentials vanish at one member $\sigma$ form a space $\operatorname{Ann}(\sigma)$ of dimension five. Bhargava proves an exact sequence $0\to\mathcal A\to\operatorname{Ann}(\sigma)\to\mathcal D\to0$, in which $\mathcal A$ is the space of quadratic relations among the nine quadrics containing $C$ and $\mathcal D$ is the space of cubics containing the secant variety of $C$. Up to a constant, the determinant of a general relation in $\mathcal A$ is the cube of a ternary cubic form, which is the $3$-covering; and a double cover of $\mathbb P(\mathcal D)$ by $\operatorname{Pic}^3(C)$ gives the binary quartic form (Theorem~B11 and Proposition~B12).

\subsection{Bhargava's count}

Bhargava counts integral triples $(B,\sigma_0,\sigma_1)$ with weights that account for the choice of frame. For fixed $B$ he proves a mean value formula for saturated pairs of integral spinors spanning a line on the spinor variety (Theorem~B26). The stabilizer of such a pair has reductive quotient $\mathrm{SL}_3\times\mathrm{SL}_2$, acting on the common annihilator and on the two-dimensional quotient. The mean value formula therefore also records the shapes of the lattice of rank three in $\mathcal A$ and the lattice of rank two in $\mathcal D$, and in the main term these shapes are distributed independently according to Haar measure (Proposition~B27). Using the effective equidistribution theorem of Einsiedler, Margulis and Venkatesh \cite{EMV}, together with an average along a unipotent subgroup and property~(T) to pass to congruence covers, he shows that the same average arises on summing over integral quaternary forms $B$, with an error term that allows the real region and the congruence moduli to grow with the height (Theorem~B28 and \S B11). The ten entries of $B$ account for the factor $T^{10}$ in the main term. The constant $6$ comes from the Tamagawa numbers $6$ and $1$ of $\mathrm{PGL}_6$ and of the unipotent group of changes of frame, together with the local masses $\#(E(\mathbb Q_v)/6E(\mathbb Q_v))/\#E[6](\mathbb Q_v)=|6|_v^{-1}$ (\S B1.2 and \S B12).

For the upper bound (Theorem~B35) Bhargava shows that, apart from a negligible set, each element of exact order six receives weight at least $1-\epsilon$. Restricting the two shapes to compact sets loses few elements: this follows from the geometry of numbers for ternary cubic and binary quartic forms in the cusp (Lemma~B17 and \S B5.4) combined with the bound $|\operatorname{Sel}_6(E)|\ll_\epsilon T^\epsilon$ (Lemma~B15). That bound rests on the estimate of Alp\"oge, Anonymous and Claude for fields unramified outside a given set of primes \cite{AAC}. The remaining cusp, that of the rank-six lattice of sections of $L$, is treated by cases. A short section with distinct zeros gives a sextic order of small discriminant, and these orders are counted with the estimates of Bhargava and Lemke Oliver and of Alp\"oge, Anonymous and Claude (\S B8, Theorem~B21). A short section with a repeated rational zero leads to pairs of quaternary quadratic forms vanishing at a specified point (\S B9). To control the choice of pencil at large primes, Bhargava observes that $\det B$ is the resultant of the two sections, so a form $B$ of corank at least two modulo $p$ is a singular point of the resultant hypersurface modulo $p$; he applies a geometric sieve along lines in the space of pairs of sections (\S B13, Theorem~B33). The uniform estimates of \S B14 bound the number of digits needed at primes whose square divides the discriminant.

For the lower bound (Theorem~B41) Bhargava sieves the two conditions $p^2\nmid\det B$ and $p^2\nmid\operatorname{Disc}D_0$, where $D_0$ is the sextic order of the first member of the pencil (\S B16). At a large prime passing both sieves he recovers the possible section lattices from the minimal regular model of the curve (\S B17, Proposition~B38). He controls the weight of each individual Selmer element by averaging the count over finitely many radii for the first two sections of the frame, chosen so that every element receives total weight at most $1+\epsilon$ however far its lattice of sections lies in the cusp (Lemma~B40).

\subsection{The method of this paper}

Our method is a generalization of the one introduced by Bhargava, Shankar and the author in \cite{BSS}, which formed part of the author's PhD thesis. To bound the second moment of the size of the $2$-Selmer group, that paper counts pairs of $2$-Selmer elements of the same curve by fibering over the first element of the pair. The first element is an integral binary quartic form; the second is an orbit whose integral representatives lie not in a single lattice but in a family of increasingly sparse subsets of a lattice determined by the first. We keep this structure and change the second factor: the first element is again a $2$-Selmer element given by a binary quartic form, and the second is now a $3$-Selmer element, counted in the family of Hermitian nets that the quartic determines.

We do not parametrize the $6$-covering as a single object. Instead we parametrize the pair formed by its two primary components, one after the other, and we do so over $K$ from the outset. The nonzero $2$-Selmer element is represented, as in \cite{BS2} and \cite[\S5]{BSW2}, by an integral binary quartic form over $K$. The quartic determines a quadratic algebra $F=K[\theta]/(\theta^2-k)$ and a point of $E(F)$ that is negated by the involution of $F$ (Lemma~\ref{res:I0:lemma:1}). The nonzero $3$-Selmer element is then represented by a Hermitian net over $F$, that is, a three-by-three Hermitian matrix of linear forms whose determinant cubic is the $3$-covering (Section~\ref{sec:nets}). The group acting on these nets is generated by substitutions of the three variables over $K$ and by Hermitian congruences over $F$, subject to a determinant condition. For a fixed quartic, the $3$-Selmer elements become points of a Hermitian $\OK$-lattice of rank nine, averaged over Haar probability on a quotient of $\mathrm{SL}_3(\Finf)$. The quadratic algebra varies with the quartic, and the norms of the squarefree parts of the relative discriminants that occur range up to a constant times $T^2$.

The main term again comes from effective equidistribution in the sense of Einsiedler, Margulis and Venkatesh, here for closed orbits of the real points of $\operatorname{Res}_{F/\mathbb Q}\mathrm{SL}_3$ in the space of $\OK$-lattices of rank nine, that is, in a quotient of $\mathrm{SL}_9(\Kinf)$, the real points of $\operatorname{Res}_{K/\mathbb Q}\mathrm{SL}_9$; passing to congruence covers uses property~(T) of the archimedean factors (Section~\ref{sec:periods}). Our cusp is the region in which the Hermitian lattice has a short vector. We compare the count of frames there with a count of $K$-rational three-spaces, and then classify the first two successive minima over $K$ of the trace-dual annihilator of the short span into three configurations (Sections~\ref{sec:binary}--\ref{sec:upper}). For the lower bound we count integral models of the nets and quartics above a minimal equation at each prime of $K$ by reversing the local minimisation algorithms of Cremona, Fisher and Stoll \cite{CFSmin}, using Sadek's local count of models \cite{SadekCount}; we sieve the condition that $\fp^2$ divide the discriminant, or $\fp$ divide both it and the leading coefficient of the quartic; and we average a radial weight over finitely many dyadic radii (Section~\ref{sec:lower}).

\subsection{Where the two methods differ}

The essential difference is the choice of parametrization. Bhargava's triples $(B,\sigma_0,\sigma_1)$ form a single representation, independent of the curve, in which the $6$-covering and its lattice of sections are visible, and from which both primary images are recovered by the algebra of \S B4. In our approach the representation in which the $3$-Selmer element lives depends on the $2$-Selmer element through the quadratic algebra $F$. Our orbit counting therefore takes place in a family of Hermitian lattices indexed by quadratic extensions of $K$, and the equidistribution estimates must be uniform in the relative discriminant of $F$. In Bhargava's count the group $\mathrm{Spin}(5,5)$ is fixed, and the sum runs over the integral quaternary forms $B$.

The cusps differ accordingly. Bhargava controls three lattices: the lattices of ranks three and two in $\mathcal A$ and $\mathcal D$, whose shapes he restricts by means of the classical cusp estimates for ternary cubic and binary quartic forms, and the lattice of sections of rank six, whose short vectors he interprets as sextic orders or as sections with repeated zeros. We control one lattice, an $\OK$-lattice of rank nine, and its short vectors are handled by the geometry of the trace-dual annihilator and the three types of first pair. The sieves differ as well. Bhargava's sieve at large primes is a geometric sieve on the resultant of the two sections, whereas ours retains the exceptional primes in the weighted count, bounds the norm of their product by a small power of $T$, and pays for the corresponding congruence level in the comparison of Section~\ref{sec:aux65}. For the lower bound, Bhargava recovers the section lattices from minimal regular models, while we count the integral models above a minimal equation by reversing minimisation. Both arguments average over finitely many radii to bound the weight of each Selmer element.

The two proofs share several inputs: over $\mathbb Q$, the results of Bhargava and Shankar on $2$- and $3$-Selmer groups \cite{BS2,BS3}, which we use over $K$ in the form proved by Bhargava, Shankar and Wang \cite{BSW2}; the estimate of Alp\"oge, Anonymous and Claude for unramified fields \cite{AAC}, which we apply over $\mathbb Q$ to fields of degree at most $432\nK$ (Proposition~\ref{prop:aux36}); the equidistribution theorem of Einsiedler, Margulis and Venkatesh \cite{EMV}; and the work of Cremona, Fisher and Stoll and of Sadek on minimal models \cite{CFSmin,SadekCount}, of which we use only the local statements. Bhargava's parametrization places $6$-Selmer elements within his framework for sextic rings and keeps the $6$-covering and its lattice of sections in view throughout. Ours remains within the classical parametrizations of $2$- and $3$-Selmer elements and keeps the two primary components separate, which is the form in which the arithmetic consequences of Section~\ref{sec:consequences} are stated, and which is the form we have carried out over an arbitrary number field.

\section{Arithmetic and geometry of numbers over number fields}\label{sec:Kprelim}

In this section we collect the facts about $K$ and about lattices over $\OK$ on which the rest of the paper relies. Lemma~\ref{lem:K-measures} fixes the measures and Euclidean norms on the archimedean spaces. Lemma~\ref{lem:K-balanced} shows that every ideal has a generator, up to a fixed finite set of ideals, whose sizes at the archimedean places are all comparable; this is how integers of a given size over $\mathbb Q$ are replaced by elements of $K$. Lemma~\ref{lem:K-minima} compares the successive minima over $\mathbb Z$ of an $\OK$-lattice with its successive minima over $K$ and proves Minkowski's second theorem in this setting, and Lemma~\ref{lem:K-siegel} gives reduced pseudo-bases, that is, Siegel sets in the language of lattices. Lemma~\ref{lem:K-davenport} collects the lattice-point counts, Lemma~\ref{lem:K-ideals} counts squarefree ideals with local conditions, and Lemma~\ref{lem:K-quadratic} describes quadratic extensions of $K$ and their discriminants. Every constant in this section depends only on $K$ and on the ranks involved; in particular, when an $\OF$-module for a quadratic extension $F$ of $K$ is regarded as an $\OK$-module, the constants do not depend on $F$. This uniformity is the reason we always work with $\OK$-structures, rather than $\OF$-structures, when we measure the shape of a lattice.

Throughout this section a \emph{normed $\Kinf$-space} of rank $m$ is a real vector space $V=\bigoplus_{v\in\Minf}V_v$, where $V_v$ is a $K_v$-vector space of dimension $m$ with a positive definite Hermitian form $h_v$ (Euclidean if $v$ is real), endowed with the Euclidean norm $\|x\|^2=\sum_vc_vh_v(x_v,x_v)$ for fixed weights $c_v>0$. We write $\|x\|_v=h_v(x_v,x_v)^{1/2}$, so that $\|\alpha x\|_v=|\alpha_v|_v^{1/d_v}\|x\|_v$ for $\alpha\in\Kinf$. Constants are allowed to depend on the weights $c_v$, which in our applications are taken from a fixed finite list. An \emph{$\OK$-lattice} in $V$ is a discrete $\OK$-submodule $M$ of $V$ whose real span is $V$; it is a lattice of rank $m\nK$ over $\mathbb Z$, and it is a projective $\OK$-module of rank $m$. Since $M\otimes_{\mathbb Z}\mathbb Q$ embeds in $M\otimes_{\mathbb Z}\mathbb R=V$, the $K$-span $KM$ of $M$ is an $m$-dimensional $K$-vector space inside $V$, and linear independence over $K$ of elements of $M$ refers to it. For $x\in V$ with $x_v\ne0$ for all $v$ we put $\Nm\|x\|=\prod_v\|x\|_v^{d_v}$, and we call $x$ $c$-balanced if $\|x\|_v\le c\,\Nm\|x\|^{1/\nK}$ for every $v$. For $V=\Kinf$, $m=1$, this agrees with the notion of the notation section.

\subsection{Measures and norms}

The next lemma fixes the normalizations used throughout. For a quadratic algebra $F$ over $K$ (a quadratic field extension or $K\times K$) we write $\Finf=F\otimes_{\mathbb Q}\mathbb R=\prod_{v\in\Minf}F_v$, $F_v=F\otimes_KK_v$, and $D_F$ for the absolute discriminant of $F$ (for $F=K\times K$, $D_F=D_K^2$). The space $\Herm_3(F)$ of Hermitian $3\times3$ matrices over $F$, with respect to the involution of $F$, is a $K$-vector space of dimension nine.

\begin{lemma}\label{lem:K-measures}
Give $\Kinf$ the Euclidean norm $\|x\|^2=\sum_{\sigma}|\sigma(x)|^2$, the sum running over the $\nK$ embeddings $\sigma:K\to\mathbb C$, and the associated Lebesgue measure. Give $\Finf$ the Euclidean norm $\|z\|^2=\frac12\sum_\tau|\tau(z)|^2$, the sum running over the $2\nK$ embeddings $\tau:F\to\mathbb C$ (for $F=K\times K$, over the embeddings of the two factors), and the associated Lebesgue measure. Give $\Herm_3(\Finf)$ the Euclidean norm
\begin{equation*}
\|M\|^2=\sum_{i=1}^3\|M_{ii}\|^2+\sum_{i<j}\|M_{ij}\|^2,
\end{equation*}
the diagonal entries being measured in $\Kinf$ and the entries above the diagonal in $\Finf$, and the associated Lebesgue measure. Then the following hold.
\begin{enumerate}
\item The covolume of a fractional ideal $\fa$ of $K$ in $\Kinf$ is $\Nm\fa\,|D_K|^{1/2}$.
\item The covolume of a fractional ideal $\mathfrak A$ of $\OF$ in $\Finf$ is $\Nm_{F/\mathbb Q}(\mathfrak A)\,\delta_F$, where $\delta_F=2^{-\nK}|D_F|^{1/2}$.
\item For a fractional ideal $\mathfrak B$ of $\OF$, the lattice of matrices in $\Herm_3(F)$ with diagonal entries in $\OK$ and entries above the diagonal in $\mathfrak B$ has covolume $|D_K|^{3/2}\big(\Nm_{F/\mathbb Q}(\mathfrak B)\,\delta_F\big)^3$.
\item Each of these spaces is a normed $\Kinf$-space in the sense above, of ranks $1$, $2$ and $9$ respectively.
\end{enumerate}
When $K=\mathbb Q$ and $F=\mathbb Q(\sqrt k)$ with $k$ squarefree, the norm on $\Finf$ is $x^2+y^2$ in the coordinates $z=x+y\sqrt k/\sqrt{|k|}$, and $\delta_F$ is $\sqrt{|k|}/2$ or $\sqrt{|k|}$ according as $k\equiv1\bmod4$ or not.
\end{lemma}

\begin{proof}
The Lebesgue measure of the norm $\sum_\sigma|\sigma(x)|^2$ on $\Kinf$ is the measure that is Lebesgue measure on each real factor and twice the planar Lebesgue measure on each complex factor, since $|\sigma(x)|^2+|\bar\sigma(x)|^2=2|x_v|^2$ at a complex place $v$. For this measure $\OK$ has covolume $|D_K|^{1/2}$ \cite[Chapter~I, \S5]{Neukirch}, and the covolume of $\fa$ is $[\OK:\fa]$ times this for integral $\fa$, hence $\Nm\fa\,|D_K|^{1/2}$ in general by scaling. The same applies to $F$ with the norm $\sum_\tau|\tau(z)|^2$, for which $\OF$ has covolume $|D_F|^{1/2}$ (for $F=K\times K$ the lattice $\OK\times\OK$ has covolume $|D_K|=|D_F|^{1/2}$); halving the quadratic form multiplies the measure on the real space $\Finf$ of dimension $2\nK$ by $2^{-\nK}$, which gives the second assertion. The third follows by taking the product of three diagonal and three off-diagonal coordinates. For the fourth, $\Kinf$ acts on each factor by scalars, and at each place the norm is a positive multiple of a $K_v$-Hermitian form: on $F_v$ the form $\frac12\sum_{\tau\mid v}|\tau(z)|^2$ is a Hermitian form over $K_v$ on the two-dimensional $K_v$-space $F_v$, and the diagonal entries of a Hermitian matrix lie in $K_v$. For the last assertion, the two embeddings of $\mathbb Q(\sqrt k)$ send $x+y\sqrt k/\sqrt{|k|}$ to $x\pm y$ or $x\pm iy$, so that $\frac12\sum_\tau|\tau(z)|^2=x^2+y^2$; and $\OF$ has basis $1,\sqrt k$ or $1,(1+\sqrt k)/2$, of covolume $\sqrt{|k|}$ or $\sqrt{|k|}/2$ in these coordinates.
\end{proof}

\subsection{Balanced generators}

The next lemma replaces the integers of a given size used over $\mathbb Q$. Fix once and for all integral ideals $\mathfrak c_1,\dots,\mathfrak c_{h_K}$ representing the ideal classes of $K$, each coprime to $6$; since every ideal class contains infinitely many prime ideals, we may moreover choose them coprime to any prescribed finite set of primes, at the cost of constants depending on that set.

\begin{lemma}\label{lem:K-balanced}
There is a constant $c_K\ge1$ with the following properties.
\begin{enumerate}
\item For every normed $\Kinf$-space $V$ and every $x\in V$ with $x_v\ne0$ for all $v$, there is a unit $\varepsilon\in\OK^\times$ such that $\varepsilon x$ is $c_K$-balanced. If $\|\varepsilon x\|\ge\|x\|$ for every unit $\varepsilon$, then $x$ itself is $c_K$-balanced, and $\|x\|_v\ge c_K^{-1}\Nm\|x\|^{1/\nK}$ for every $v$. In particular this applies to $\Kinf$ itself.
\item Every fractional ideal $\fa$ of $K$ can be written as $\fa=\alpha\,\mathfrak c_i^{-1}$ with $\alpha\in K^\times$ $c_K$-balanced and $i$ determined by the class of $\fa$. Then $\alpha\in\fa$ and $\Nm(\alpha)=\Nm\fa\,\Nm\mathfrak c_i\asymp\Nm\fa$.
\item For every fractional ideal $\fa$, every nonzero $\alpha\in\fa$ satisfies $\|\alpha\|\ge\sqrt{\nK}\,\Nm\fa^{1/\nK}$ and $\|\alpha\|_\infty\ge\Nm\fa^{1/\nK}$, and all $\nK$ successive minima over $\mathbb Z$ of $\fa\subset\Kinf$ are $\asymp\Nm\fa^{1/\nK}$. A fundamental domain for $\Kinf/\fa$ can be chosen inside the ball of radius $O(\Nm\fa^{1/\nK})$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $r=r_1+r_2$ and let $\ell:\Kinf^\times\to\mathbb R^{\Minf}$ be $\ell(y)_v=\log|y_v|_v^{1/d_v}$, the logarithm of the usual absolute value. By Dirichlet's unit theorem \cite[Chapter~I, \S7]{Neukirch}, $\ell(\OK^\times)$ is a lattice in the hyperplane $\{\sum_vd_vy_v=0\}$, so there is a constant $c_0$ such that every point of this hyperplane lies within sup-distance $c_0$ of $\ell(\OK^\times)$. For $x$ as in the first assertion let $G=\Nm\|x\|^{1/\nK}$ and $y_v=\log(G/\|x\|_v)$; then $\sum_vd_vy_v=0$, and a unit $\varepsilon$ with $|\ell(\varepsilon)_v-y_v|\le c_0$ for all $v$ gives $\|\varepsilon x\|_v=|\varepsilon_v|^{1/d_v}_v\|x\|_v\le e^{c_0}G$, while $\Nm\|\varepsilon x\|=\Nm\|x\|$. Hence $\varepsilon x$ is $e^{c_0}$-balanced. If $x$ minimizes $\|\varepsilon x\|$ over units, then
\begin{equation*}
\max_v\|x\|_v\le C\|x\|\le C\|\varepsilon x\|\le C'G,
\end{equation*}
with $C,C'$ depending on the weights, so $x$ is balanced; and then $\|x\|_v^{d_v}=G^{\nK}/\prod_{w\ne v}\|x\|_w^{d_w}\ge G^{\nK}(C'G)^{d_v-\nK}$ gives the lower bound. For the second assertion choose $i$ with $\fa\mathfrak c_i$ principal, say $\fa\mathfrak c_i=(\alpha_0)$, and let $\alpha=\varepsilon\alpha_0$ be a balanced unit multiple; since $\mathfrak c_i$ is integral, $\alpha\in\alpha\mathfrak c_i^{-1}=\fa$. For the third, the inequality of arithmetic and geometric means gives $\|\alpha\|^2=\sum_\sigma|\sigma(\alpha)|^2\ge\nK\,\Nm(\alpha)^{2/\nK}\ge\nK\,\Nm\fa^{2/\nK}$, and $\|\alpha\|_\infty\ge\Nm(\alpha)^{1/\nK}$. Conversely, with $\alpha$ as in the second assertion and an integral basis $\omega_1,\dots,\omega_{\nK}$ of $\OK$, the elements $\alpha\omega_k\in\fa$ are linearly independent and have norm $\ll\|\alpha\|\ll\Nm\fa^{1/\nK}$. The parallelepiped spanned by these elements contains a fundamental domain for the sublattice $\alpha\OK$, hence a fundamental domain for $\fa$.
\end{proof}

\subsection{Successive minima over $K$}

For an $\OK$-lattice $M$ in a normed $\Kinf$-space $V$ of rank $m$ we write $\lambda_1(M)\le\dots\le\lambda_{m\nK}(M)$ for its successive minima as a lattice over $\mathbb Z$ in the Euclidean space $V$, and we define its \emph{successive minima over $K$} by
\begin{equation*}
\mu_i(M)=\min\{r>0:\ \text{the closed ball of radius $r$ contains $i$ elements of $M$ linearly independent over $K$}\},\qquad 1\le i\le m.
\end{equation*}
A \emph{minimal system} of $M$ is a sequence $v_1,\dots,v_m\in M$ chosen greedily: $v_i$ has least norm among the elements of $M$ not in the $K$-span $W_{i-1}$ of $v_1,\dots,v_{i-1}$.

\begin{lemma}\label{lem:K-minima}
Let $M$ be an $\OK$-lattice of rank $m$ in a normed $\Kinf$-space $V$. The implied constants below depend only on $K$, $m$ and the weights of $V$.
\begin{enumerate}
\item For $1\le i\le m$ and $1\le j\le\nK$,
\begin{equation*}
\mu_i(M)\le\lambda_{(i-1)\nK+1}(M)\le\lambda_{(i-1)\nK+j}(M)\le\lambda_{i\nK}(M)\ll\mu_i(M).
\end{equation*}
\item $\prod_{i=1}^m\mu_i(M)^{\nK}\asymp\operatorname{covol}(M)$.
\item Let $v_1,\dots,v_m$ be a minimal system. Then $\|v_i\|=\mu_i(M)$, each $v_i$ is $c_K$-balanced with $\|v_i\|_v\asymp\mu_i(M)$ for every $v\in\Minf$, and for each $i$ the lattice $M_i=M\cap(\Kinf W_i)$ is an $\OK$-lattice of rank $i$ with $\mu_j(M_i)=\mu_j(M)$ for $j\le i$ and
\begin{equation*}
\operatorname{covol}(M_i)\asymp\prod_{j\le i}\mu_j(M)^{\nK}.
\end{equation*}
\item Every vector of $M$ of norm less than $\mu_{i+1}(M)$ lies in $W_i$.
\end{enumerate}
In particular, all these statements hold uniformly for the $\OK$-lattices underlying $\OF$-lattices, for all quadratic algebras $F$ over $K$.
\end{lemma}

\begin{proof}
A $K$-subspace of $KM$ of dimension $d$ has dimension $d\nK$ over $\mathbb Q$. Hence any $(i-1)\nK+1$ elements of $M$ that are linearly independent over $\mathbb Z$ span a $K$-subspace of dimension at least $i$, and so contain $i$ elements independent over $K$; this gives $\mu_i\le\lambda_{(i-1)\nK+1}$. Conversely, let $u_1,\dots,u_i\in M$ be independent over $K$ with $\|u_j\|\le\mu_i$, and let $\omega_1,\dots,\omega_{\nK}$ be an integral basis of $\OK$. The $i\nK$ vectors $\omega_ku_j$ lie in $M$, are independent over $\mathbb Z$ (their $\mathbb Q$-span is the $K$-span of the $u_j$), and satisfy $\|\omega_ku_j\|\le\max_{k,v}|\omega_k|_v^{1/d_v}\,\|u_j\|$. This proves $\lambda_{i\nK}\ll\mu_i$, and the first assertion follows. The second follows from the first and Minkowski's second theorem over $\mathbb Z$, which gives $\prod_{l=1}^{m\nK}\lambda_l(M)\asymp\operatorname{covol}(M)$ with constants depending only on $m\nK$.

For the third assertion, let $r=\|v_i\|$. Since $v_i\notin W_{i-2}$, the minimality of $v_{i-1}$ gives $\|v_{i-1}\|\le r$, and inductively $\|v_j\|\le r$ for $j\le i$; so the closed ball of radius $r$ contains the $K$-independent vectors $v_1,\dots,v_i$ and $\mu_i\le r$. Every element of $M$ of norm less than $r$ lies in $W_{i-1}$, by the choice of $v_i$, so the open ball of radius $r$ contains at most $i-1$ elements independent over $K$, and $\mu_i\ge r$. This proves $\|v_i\|=\mu_i$ and also the fourth assertion. For every unit $\varepsilon$ the vector $\varepsilon v_i$ lies in $M\setminus W_{i-1}$, so $\|\varepsilon v_i\|\ge\|v_i\|$, and Lemma~\ref{lem:K-balanced} shows that $v_i$ is $c_K$-balanced with $\|v_i\|_v\asymp\Nm\|v_i\|^{1/\nK}\asymp\|v_i\|$. The module $M_i$ is a discrete $\OK$-submodule of the normed $\Kinf$-space $\Kinf W_i$ of rank $i$, and it contains the $\OK$-span of $v_1,\dots,v_i$, which spans $\Kinf W_i$ over $\mathbb R$; so it is an $\OK$-lattice of rank $i$. Its successive minima over $K$ are at least those of $M$, because $M_i\subset M$, and at most, because $v_1,\dots,v_j\in M_i$. The covolume estimate follows from the second assertion applied to $M_i$. The final sentence holds because an $\OF$-lattice is in particular an $\OK$-lattice, and none of the constants depends on $F$.
\end{proof}

Adelic versions of Minkowski's second theorem over number fields, with explicit constants, are due to McFeat \cite{McFeat} and Bombieri and Vaaler \cite{BV}, and Thunder used them to count subspaces of bounded height \cite{Thunder}; the comparison above, with constants depending on $K$, is all that we need.

\subsection{Sizes}\label{subsec:K-sizes}

Sections~\ref{sec:hermitian}--\ref{sec:lower} measure lattices and scaling parameters by norms rather than by Euclidean lengths, so that their thresholds take the same form for every $K$. For an $\OK$-lattice $M$ in a normed $\Kinf$-space we call
\begin{equation*}
\lambda_i(M)=\mu_i(M)^{\nK}\qquad(1\le i\le m)
\end{equation*}
the \emph{sizes} of $M$, where $\mu_i(M)$ are its successive minima over $K$; by Lemma~\ref{lem:K-minima}, $\prod_i\lambda_i(M)\asymp\operatorname{covol}(M)$. In these sections $\lambda_i$ always denotes a size, never a successive minimum over $\mathbb Z$. More generally, for a Euclidean length $x$ we write $\hat x=x^{\nK}$, and a vector \emph{of size $s$} is a vector of Euclidean length $s^{1/\nK}$. The stripping scales $S_1,S_2,S_3$ and the parameter $R$ of Sections~\ref{sec:hermitian} and~\ref{sec:periods} are sizes: the $i$th row is stripped by the real scalar $S_i^{1/\nK}$ at every archimedean place, which has Jacobian $S_i^9$ on $\Herm_3(\Finf)$, and $S_1S_2S_3=R^3=TU/w^{1/2}$. With these conventions every threshold and every exponent of $T$ in the later sections is the one of the case $K=\mathbb Q$, where sizes are Euclidean lengths.

\subsection{Reduced pseudo-bases}

Over $\mathbb Q$, a lattice has a reduced basis whose Gram--Schmidt lengths are comparable to its successive minima and whose Gram--Schmidt coefficients are bounded; equivalently, a matrix of the lattice lies in a Siegel set. Over $K$ an $\OK$-lattice need not be free, and the Siegel sets of $\operatorname{Res}_{K/\mathbb Q}\mathrm{SL}_m$ have a torus part that acts by the same positive scalar at every archimedean place, up to a compact set. The next lemma gives the corresponding statement in the language of lattices. For a normed $\Kinf$-space $V$ and a flag of $\Kinf$-submodules, the Gram--Schmidt process is carried out place by place with respect to the Hermitian forms $h_v$.

\begin{lemma}\label{lem:K-siegel}
Let $M$ be an $\OK$-lattice of rank $m$ in a normed $\Kinf$-space $V$, with successive minima $\mu_1\le\dots\le\mu_m$ over $K$. There are vectors $b_1,\dots,b_m\in KM$ and indices $j_1,\dots,j_m$ such that
\begin{equation*}
M=\mathfrak c_{j_1}^{-1}b_1\oplus\dots\oplus\mathfrak c_{j_m}^{-1}b_m,
\end{equation*}
and such that, writing $b_i=b_i^*+\sum_{l<i}\nu_{il}b_l^*$ with $b_i^*$ orthogonal at every place to $b_1,\dots,b_{i-1}$ and $\nu_{il}\in\Kinf$,
\begin{equation*}
\|b_i^*\|_v\asymp\mu_i\quad(v\in\Minf),\qquad |\nu_{il,v}|_v^{1/d_v}\ll1\quad(l<i,\ v\in\Minf).
\end{equation*}
The implied constants depend only on $K$, $m$ and the weights of $V$; in particular they are uniform over the $\OK$-lattices underlying $\OF$-lattices, for all quadratic algebras $F$ over $K$. Moreover, $M\cap\Kinf\langle b_1,\dots,b_i\rangle=M_i$ for a minimal system as in Lemma~\ref{lem:K-minima}. Equivalently, if $\{e_i\}$ is an orthonormal basis at every place of $V$, then $M=g\cdot\bigoplus_i\mathfrak c_{j_i}^{-1}e_i$ with $g=nak$, where $n$ is unipotent upper triangular with entries of size $O(1)$, $a=\operatorname{diag}(a_1,\dots,a_m)$ with $a_i\in\Kinf$ and $|a_{i,v}|_v^{1/d_v}\asymp\mu_i$ at every place, and $k$ is unitary at every place.
\end{lemma}

\begin{proof}
Let $v_1,\dots,v_m$ be a minimal system and $M_i$ as in Lemma~\ref{lem:K-minima}. For each $i$ let $b_i^*$ be the component of $v_i$ orthogonal, at every place, to $\Kinf W_{i-1}$, and let $\pi_{i-1}$ be the orthogonal projection onto the orthogonal complement of $\Kinf W_{i-1}$. The image $\pi_{i-1}(M_i)$ is an $\OK$-lattice of rank one in the line $\Kinf b_i^*$, because $M_{i-1}$ is a lattice in $\Kinf W_{i-1}$, and it contains $\OK b_i^*$. Writing its elements as $\alpha b_i^*$, the coefficients $\alpha$ form an $\OK$-module $\mathfrak A_i\subset\Kinf$ that contains $\OK$ with finite index, so $\mathfrak A_i$ is a fractional ideal of $K$ containing $\OK$; in particular $\Nm\mathfrak A_i\le1$. Since the projection is orthogonal over $\mathbb R$,
\begin{equation*}
\frac{\operatorname{covol}(M_i)}{\operatorname{covol}(M_{i-1})}=\operatorname{covol}(\mathfrak A_ib_i^*)\asymp\Nm\mathfrak A_i\,\Nm\|b_i^*\|,
\end{equation*}
by Lemma~\ref{lem:K-measures} and the effect of the scalings $\|b_i^*\|_v$ on the measure. By Lemma~\ref{lem:K-minima} the left-hand side is $\asymp\mu_i^{\nK}$. On the other hand $\|b_i^*\|_v\le\|v_i\|_v\ll\mu_i$ for every $v$, so $\Nm\|b_i^*\|\ll\mu_i^{\nK}$. Since $\Nm\mathfrak A_i\le1$, both factors must be of the extreme size: $\Nm\mathfrak A_i\asymp1$ and $\Nm\|b_i^*\|\asymp\mu_i^{\nK}$. Together with the upper bounds $\|b_i^*\|_v\ll\mu_i$ this gives $\|b_i^*\|_v\asymp\mu_i$ at every place.

By Lemma~\ref{lem:K-balanced}, $\mathfrak A_i=\alpha_i\mathfrak c_{j_i}^{-1}$ with $\alpha_i$ balanced and $\Nm(\alpha_i)\asymp1$, so that $|\alpha_{i,v}|_v^{1/d_v}\asymp1$. Replacing $b_i^*$ by $\alpha_ib_i^*$ we may assume $\mathfrak A_i=\mathfrak c_{j_i}^{-1}$, keeping $\|b_i^*\|_v\asymp\mu_i$. Since $\mathfrak c_{j_i}^{-1}$ is projective, the surjection $M_i\to\mathfrak c_{j_i}^{-1}b_i^*$ splits $\OK$-linearly; a splitting is determined by its $K$-linear extension, which sends $b_i^*$ to a vector $b_i\in KM_i$ with $\pi_{i-1}(b_i)=b_i^*$, so that $M_i=M_{i-1}\oplus\mathfrak c_{j_i}^{-1}b_i$. Any other splitting differs by a homomorphism $\mathfrak c_{j_i}^{-1}\to M_{i-1}$, that is, $b_i$ may be changed by any element of $\mathfrak c_{j_i}M_{i-1}$. Write $b_i=b_i^*+\sum_{l<i}\nu_{il}b_l^*$. Inductively for $l=i-1,i-2,\dots,1$ we subtract from $b_i$ an element $\beta b_l$ with $\beta\in\mathfrak c_{j_i}\mathfrak c_{j_l}^{-1}$, which changes $\nu_{il}$ by $\beta$ and changes only the coefficients $\nu_{il'}$ with $l'<l$. By the third assertion of Lemma~\ref{lem:K-balanced}, applied to the fixed ideal $\mathfrak c_{j_i}\mathfrak c_{j_l}^{-1}$, we may choose $\beta$ so that $|\nu_{il,v}|_v^{1/d_v}\ll1$ at every place. After the last step all coefficients are bounded, and induction on $i$ gives the decomposition of $M=M_m$. The matrix form is a restatement: take $a_i=\|b_i^*\|$ placewise, $k$ the unitary change from $(b_i^*/\|b_i^*\|)$ to $(e_i)$, and $n$ the matrix of the $\nu_{il}$ in the basis $b_l^*$, rescaled by $a_l/a_i$ in the usual way; the entries of $n$ in the basis $(b^*_l/\|b^*_l\|)$ are $\nu_{il}\|b_l^*\|_v/\|b_i^*\|_v$, which are $O(1)$ because $\mu_l\le\mu_i$.
\end{proof}

For an arithmetic subgroup $\Gamma$ of $\mathrm{SL}_m(E)$ over a fixed number field $E$, the same conclusion is the statement that a fundamental domain for $\Gamma$ in $\mathrm{SL}_m(E\otimes\mathbb R)$ lies in finitely many translates of a Siegel set $N'T(c,c')K'$, where $T(c,c')$ consists of diagonal elements whose entries at different archimedean places are comparable; see Bhargava, Shankar and Wang \cite[\S4.1, (17) and Theorem~4.2]{BSW1}, which relies on Springer's reduction theory over global fields \cite{Springer94}, and Borel \cite{Borel69} for the classical case $E=\mathbb Q$. Lemma~\ref{lem:K-siegel} is the form we use, because its constants do not depend on the quadratic extension $F$, whereas the Siegel sets of $\mathrm{SL}_3$ over $\OF$ involve the units of $F$.

\subsection{Counting lattice points}

We now collect the lattice-point counts used throughout. The first is the theorem of Barroero and Widmer; the second is the version of Davenport's lemma over number fields of Bhargava, Shankar and Wang; the third counts with congruence conditions; and the fourth is an elementary upper bound in terms of successive minima over $K$.

\begin{lemma}\label{lem:K-davenport}
\begin{enumerate}
\item Let $\Lambda$ be a lattice in $\mathbb R^N$ with successive minima $\lambda_1\le\dots\le\lambda_N$ with respect to the Euclidean unit ball, and let $Z\subset\mathbb R^{k+N}$ be a family definable in an o-minimal structure containing the semialgebraic sets, with bounded fibers $Z_t$. Then
\begin{equation*}
\Big|\#(Z_t\cap\Lambda)-\frac{\operatorname{vol}(Z_t)}{\det\Lambda}\Big|\le c_Z\sum_{j=0}^{N-1}\frac{V_j(Z_t)}{\lambda_1\cdots\lambda_j},
\end{equation*}
where $V_j(Z_t)$ is the sum of the $j$-dimensional volumes of the orthogonal projections of $Z_t$ to the $j$-dimensional coordinate subspaces, the term for $j=0$ is $1$, and $c_Z$ depends only on the family \cite[Theorem~1.3]{BW}. In particular this applies to the $\OK$-lattices of Lemma~\ref{lem:K-minima}, with $N=m\nK$, and the denominators may be bounded below by Lemma~\ref{lem:K-minima}(1). The exponential function is definable in the o-minimal structure $\mathbb R_{\exp}$, so the family may involve fundamental domains for the action of units defined through logarithms.
\item Let $\mathcal B$ be an open bounded semialgebraic subset of $\Kinf^n$, let $\mathcal K$ be a compact subset of $\mathrm{GL}_n(\Kinf)$ and let $c>0$. For $g\in\mathcal K$ and $t=\operatorname{diag}(t_1,\dots,t_n)\in\mathrm{GL}_n(\Kinf)$ with $|t_{i,w}|_w^{1/d_w}/|t_{i,w'}|_{w'}^{1/d_{w'}}<c$ for all $i$ and all $w,w'\in\Minf$,
\begin{equation*}
\#(tg\mathcal B\cap\OK^n)=\operatorname{Vol}_{\OK^n}(tg\mathcal B)+O\big(\operatorname{Vol}(\operatorname{proj}(tg\mathcal B))\big),
\end{equation*}
where $\operatorname{Vol}_{\OK^n}$ is normalized so that $\Kinf^n/\OK^n$ has volume one and the error term is the greatest volume of a projection of $tg\mathcal B$ to a coordinate subspace (over $\mathbb R$) of dimension between $1$ and $n\nK-1$; the implied constant depends only on $K$, $\mathcal B$, $\mathcal K$ and $c$ \cite[Proposition~2.4]{BSW2}.
\item Let $\mathcal B$ be a compact region in $\Kinf^n$, let $r\in\mathbb R_{>0}$, let $Y$ be a closed subscheme of $\mathbb A^n_{\OK}$ and let $\mathfrak I$ be a nonzero ideal of $\OK$. Then
\begin{equation*}
\#\{a\in r\mathcal B\cap\OK^n:\ a\bmod\mathfrak I\in Y(\OK/\mathfrak I)\}\ll_{\mathcal B}\Big(\frac{r^{n\nK}}{\Nm\mathfrak I^n}+1\Big)\#Y(\OK/\mathfrak I)
\end{equation*}
\cite[Proposition~2.5]{BSW2}.
\item Let $M$ be an $\OK$-lattice of rank $m$ in a normed $\Kinf$-space, with successive minima $\mu_i$ over $K$. For every $x\in V$ and $R>0$,
\begin{equation*}
\#\{y\in M:\ \|y-x\|\le R\}\ll\prod_{i=1}^m\max\Big(1,\frac{R}{\mu_i}\Big)^{\nK},
\end{equation*}
with an implied constant depending only on $K$, $m$ and the weights.
\end{enumerate}
\end{lemma}

\begin{proof}
The first three assertions are the cited results; for the first we note that the norms of Lemma~\ref{lem:K-measures} are Euclidean, so after an orthonormal change of coordinates $M$ is a lattice in $\mathbb R^{m\nK}$ with the same minima, and that $\mathbb R_{\exp}$ is o-minimal by Wilkie's theorem, as recalled in \cite[\S1]{BW}. For the fourth, if $y_0$ is one point of the set, the set is contained in $y_0+\{z\in M:\|z\|\le2R\}$, so we may take $x=0$ and replace $R$ by $2R$. Let $\lambda_l$ be the successive minima of $M$ over $\mathbb Z$, let $l_0$ be the largest index with $\lambda_{l_0}\le R$ (if there is none, the set is $\{0\}$), and let $u_1,\dots,u_{l_0}\in M$ be linearly independent vectors with $\|u_l\|=\lambda_l$. Every $z\in M$ with $\|z\|\le R<\lambda_{l_0+1}$ lies in the real span $W$ of $u_1,\dots,u_{l_0}$, since otherwise $u_1,\dots,u_{l_0},z$ would be $l_0+1$ independent vectors of norm less than $\lambda_{l_0+1}$. Put $\Lambda'=M\cap W$ and let $\Lambda''\subset\Lambda'$ be the sublattice spanned by the $u_l$, with half-open fundamental parallelepiped $P$. Each point of $\Lambda'$ of norm at most $R$ lies in a translate $y+P$ with $y\in\Lambda''$, and every such translate lies in the ball of radius $(1+l_0)R$ in $W$; each translate contains exactly $[\Lambda':\Lambda'']$ points of $\Lambda'$. Hence the number of points is at most
\begin{equation*}
[\Lambda':\Lambda'']\frac{\operatorname{vol}_W(B_{(1+l_0)R})}{\operatorname{vol}(P)}=\frac{\operatorname{vol}_W(B_{(1+l_0)R})}{\operatorname{covol}(\Lambda')}\ll\frac{R^{l_0}}{\lambda_1(\Lambda')\cdots\lambda_{l_0}(\Lambda')}=\prod_{l\le l_0}\frac{R}{\lambda_l},
\end{equation*}
by Minkowski's second theorem for $\Lambda'$, whose successive minima are $\lambda_1,\dots,\lambda_{l_0}$. Since $R/\lambda_l\ge1$ for $l\le l_0$, the product is at most $\prod_{l=1}^{m\nK}\max(1,R/\lambda_l)$, and Lemma~\ref{lem:K-minima}(1) bounds this by a constant times $\prod_i\max(1,R/\mu_i)^{\nK}$.
\end{proof}

\subsection{Counting squarefree ideals}

In the summation over quadratic extensions we count squarefree ideals in a fixed ray class with conditions at finitely many primes. For a nonzero integral ideal $\mathfrak f$ let $\Cl_{\mathfrak f}(K)$ be the narrow ray class group modulo $\mathfrak f$: the group of fractional ideals coprime to $\mathfrak f$ modulo the principal ideals $(\alpha)$ with $\alpha$ totally positive and $\alpha\equiv1\bmod^\times\mathfrak f$. It is finite, of order $h_{\mathfrak f}$. Let $\kappa_K=\operatorname{Res}_{s=1}\zeta_K(s)=2^{r_1}(2\pi)^{r_2}h_KR_K/(w_K|D_K|^{1/2})$ \cite[Chapter~VII, \S5]{Neukirch}.

\begin{lemma}\label{lem:K-ideals}
Let $\mathfrak f$ be a nonzero integral ideal, let $S$ be a finite set of prime ideals, let $\mathfrak s$ be a squarefree integral ideal supported on $S$, and let $C\in\Cl_{\mathfrak f}(K)$. Then, for $x\ge2$,
\begin{multline*}
\#\{\fa\subset\OK:\ \fa=\mathfrak s\fa',\ \fa'\text{ squarefree and coprime to }\mathfrak fS,\ \fa\in C,\ \Nm\fa\le x\}\\
=\frac{\kappa_K}{h_{\mathfrak f}\Nm\mathfrak s}\prod_{\fp\mid\mathfrak f\text{ or }\fp\in S}\Big(1-\frac1{\Nm\fp}\Big)\prod_{\fp\nmid\mathfrak f,\ \fp\notin S}\Big(1-\frac1{\Nm\fp^2}\Big)\,x+O_{\mathfrak f,S}\big(x^{1-1/(2\nK)}\big),
\end{multline*}
provided $\mathfrak s$ is coprime to $\mathfrak f$ (otherwise the set is empty). The same holds with $C$ replaced by any union of classes, the main term being multiplied by the number of classes.
\end{lemma}

\begin{proof}
We first count all integral ideals in a class. Fix an integral ideal $\fb$ coprime to $\mathfrak f$ in the class $C^{-1}$, and an element $\alpha_0\in\fb$ with $\alpha_0\equiv1\bmod^\times\mathfrak f$ (possible by the Chinese remainder theorem, since $\fb$ is coprime to $\mathfrak f$). An integral ideal $\fa$ coprime to $\mathfrak f$ lies in $C$ exactly when $\fa\fb=(\alpha)$ with $\alpha$ totally positive and $\alpha\equiv\alpha_0\bmod\mathfrak f\fb$ additively, and then $\alpha$ is unique up to the group $U_{\mathfrak f}$ of totally positive units congruent to $1$ modulo $\mathfrak f$, which has finite index in $\OK^\times$. Let $\mathcal D\subset\Kinf$ be a fundamental domain for the action of $U_{\mathfrak f}$ on the totally positive elements of $\Kinf^\times$, of the form $\{y:\ \ell(y)\in\mathcal P+\mathbb R(1/d_v)_v\}$ with $\ell$ as in the proof of Lemma~\ref{lem:K-balanced} and $\mathcal P$ a fundamental parallelotope for $\ell(U_{\mathfrak f})$; it is definable in $\mathbb R_{\exp}$ and $\mathcal D_x=\{y\in\mathcal D:\Nm(y)\le x\}=x^{1/\nK}\mathcal D_1$. By Lemma~\ref{lem:K-davenport}(1) applied to the translate $\alpha_0+\mathfrak f\fb$, whose minima are $\asymp1$ by Lemma~\ref{lem:K-balanced}, the number of $\alpha$ is
\begin{equation*}
\frac{\operatorname{vol}(\mathcal D_1)\Nm\fb}{\Nm(\mathfrak f\fb)|D_K|^{1/2}}x+O\big(x^{1-1/\nK}\big),
\end{equation*}
since the projections of $\mathcal D_x$ to coordinate subspaces of dimension $j$ have volume $O(x^{j/\nK})$. The main term does not depend on $C$, so it equals $1/h_{\mathfrak f}$ times the corresponding count of all ideals coprime to $\mathfrak f$, which is $\kappa_K\prod_{\fp\mid\mathfrak f}(1-\Nm\fp^{-1})x+o(x)$ by Möbius inversion over the divisors of the product of the primes dividing $\mathfrak f$ and the asymptotic $\#\{\fa:\Nm\fa\le x\}\sim\kappa_Kx$ \cite[Chapter~VII, \S5]{Neukirch}. Coprimality to the primes of $S$ not dividing $\mathfrak f$ is imposed by Möbius inversion over the divisors $\mathfrak d$ of their product, applied to the counts in the classes $C[\mathfrak d]^{-1}$ up to $x/\Nm\mathfrak d$; this gives the factors $1-\Nm\fp^{-1}$ for $\fp\in S$ and an error $O_{\mathfrak f,S}(x^{1-1/\nK})$.

Next we impose squarefreeness by writing the indicator of squarefree $\fa'$ as $\sum_{\fb^2\mid\fa'}\mu(\fb)$, with $\fb$ coprime to $\mathfrak fS$. The ideals $\fb$ with $\Nm\fb\le x^{1/2}$ contribute the main term with $x$ replaced by $x/(\Nm\mathfrak s\Nm\fb^2)$ and the class replaced by $C[\mathfrak s\fb^2]^{-1}$, which does not change the main term, plus errors
\begin{equation*}
\sum_{\Nm\fb\le x^{1/2}}\Big(\frac{x}{\Nm\fb^2}\Big)^{1-1/\nK}\ll\begin{cases}x^{1/2}&\nK=1,\\x^{1/2}\log x&\nK=2,\\x^{1-1/\nK}&\nK\ge3,\end{cases}
\end{equation*}
using $\#\{\fb:\Nm\fb\le y\}\ll y$. The terms with $\Nm\fb>x^{1/2}$ contribute nothing, and completing the main series costs $O(x\sum_{\Nm\fb>x^{1/2}}\Nm\fb^{-2})=O(x^{1/2})$. All errors are $O(x^{1-1/(2\nK)})$, and the Euler product $\sum_{\fb}\mu(\fb)\Nm\fb^{-2}$ over $\fb$ coprime to $\mathfrak fS$ is $\prod_{\fp\nmid\mathfrak f,\fp\notin S}(1-\Nm\fp^{-2})$. Unions of classes follow by addition.
\end{proof}

\subsection{Quadratic extensions}

Finally we describe the quadratic algebras that occur. Every quadratic algebra over $K$ has the form $F=K[\theta]/(\theta^2-k)$ with $k\in K^\times$, and it depends only on the class of $k$ in $K^\times/K^{\times2}$; it is the split algebra $K\times K$ exactly when $k\in K^{\times2}$. Let
\begin{equation*}
\mathcal S_K=\{x\in K^\times/K^{\times2}:\ v_\fp(x)\text{ is even for every prime }\fp\}.
\end{equation*}
For $k\in K^\times$ write $(k)=\fk\fb^2$ with $\fk$ a squarefree integral ideal and $\fb$ a fractional ideal; the ideal $\fk$, the \emph{squarefree part} of $k$, depends only on the square class of $k$.

\begin{lemma}\label{lem:K-quadratic}
\begin{enumerate}
\item The group $\mathcal S_K$ sits in an exact sequence $1\to\OK^\times/\OK^{\times2}\to\mathcal S_K\to\Cl(K)[2]\to1$, so $\#\mathcal S_K=2^{r_1+r_2}\#\Cl(K)[2]$. A squarefree ideal $\fk$ is the squarefree part of some $k\in K^\times$ if and only if its class lies in $\Cl(K)^2$, and then the square classes with squarefree part $\fk$ form a coset of $\mathcal S_K$.
\item Let $F=K(\sqrt k)$ be a quadratic field extension with squarefree part $\fk$. Its relative discriminant is $\mathfrak d_{F/K}=4\fk\fe_k^{-2}$ for an integral ideal $\fe_k$ dividing $2$, with $v_\fp(\fe_k)=0$ whenever $\fp\nmid2$ or $v_\fp(\fk)=1$. Moreover $|D_F|=D_K^2\Nm\mathfrak d_{F/K}$, and
\begin{equation*}
\delta_F=2^{-\nK}|D_F|^{1/2}=|D_K|\,\frac{\Nm\fk^{1/2}}{\Nm\fe_k}.
\end{equation*}
For $F=K\times K$ we put $\fk=\OK$, $\fe_k=2\OK$, so that the same formulas hold with $\mathfrak d_{F/K}=\OK$.
\item For each prime $\fp\mid2$, the ideal $\fp^{v_\fp(\fe_k)}$ depends only on the class of $k$ in $K_\fp^\times/K_\fp^{\times2}$, a finite group in which $K_\fp^{\times2}$ is open; hence it is determined by $k$ modulo a fixed power of $\fp$ times $k\fp$, that is, by finitely many $\fp$-adic digits of $k$.
\item Every prime $\fp\mid\fk$ is ramified in $F$. If $\fl\mid\fk$, there is a unique ideal $\mathfrak P_\fl$ of $\OF$ with $\mathfrak P_\fl^2=\fl\OF$, and $\Nm_{F/\mathbb Q}\mathfrak P_\fl=\Nm\fl$.
\item The type of $F$ at a real place $v$ is $F_v\simeq\mathbb C$ if $k$ is negative at $v$ and $F_v\simeq\mathbb R\times\mathbb R$ otherwise; at a complex place $F_v\simeq\mathbb C\times\mathbb C$. There are at most $2^{r_1}$ archimedean types.
\end{enumerate}
When $K=\mathbb Q$, $\mathcal S_{\mathbb Q}=\{\pm1\}$, $\fk=(|k|)$ for squarefree $k$, $\fe_k=(2)$ if $k\equiv1\bmod4$ and $\fe_k=(1)$ otherwise, and $\delta_F=\sqrt{|k|}/e_k$.
\end{lemma}

\begin{proof}
For the first assertion, an element $x$ of $\mathcal S_K$ has $(x)=\fb^2$, and we map it to the class of $\fb$, which has order dividing two; this is well defined on square classes and surjective, since if $\fb^2=(x)$ then $x\in\mathcal S_K$. Its kernel consists of the classes of $x$ with $(x)=(y)^2$, that is, of units times squares; and a unit that is a square in $K$ is the square of a unit. Since $\OK^\times\simeq\mu_K\times\mathbb Z^{r_1+r_2-1}$ with $\mu_K$ cyclic of even order, $\#\OK^\times/\OK^{\times2}=2^{r_1+r_2}$. If $(k)=\fk\fb^2$ then $[\fk]=[\fb]^{-2}$; conversely, if $[\fk]=[\fb]^{-2}$, then $\fk\fb^2=(k)$ for some $k$. Two elements with the same squarefree part differ by an element whose ideal is a square, which gives the coset statement.

For the second assertion we work locally at each prime $\fp$. Choose $k_\fp\in K_\fp^\times$ in the square class of $k$ with $v_\fp(k_\fp)=v_\fp(\fk)\in\{0,1\}$. The order $\mathcal O_\fp[\sqrt{k_\fp}]$ has discriminant $4k_\fp$ and is contained in the maximal order of $F\otimes K_\fp$, so the local discriminant is $4k_\fp$ divided by the square of the index ideal; this gives $\mathfrak d_{F/K}=4\fk\fe_k^{-2}$ with $\fe_k$ integral. If $v_\fp(k_\fp)=1$, the polynomial $x^2-k_\fp$ is Eisenstein, so $F\otimes K_\fp$ is a totally ramified field with uniformizer $\sqrt{k_\fp}$; every element of its valuation ring is $a+b\sqrt{k_\fp}$ with $a,b\in\mathcal O_\fp$, by comparing valuations, which have different parities on the two summands. Hence $\mathcal O_\fp[\sqrt{k_\fp}]$ is maximal and $v_\fp(\fe_k)=0$. If $\fp\nmid2$ and $v_\fp(k_\fp)=0$, then $x^2-k_\fp$ is separable modulo $\fp$, the order is maximal and again $v_\fp(\fe_k)=0$. For $\fp\mid2$ the integrality of $\mathfrak d_{F/K}$ gives $v_\fp(\fe_k)\le v_\fp(2)$ when $v_\fp(\fk)=0$, so $\fe_k\mid2$. The formula $|D_F|=|D_K|^{[F:K]}\Nm\mathfrak d_{F/K}$ is the transitivity of discriminants in the tower $F/K/\mathbb Q$ \cite[Chapter~III, \S2]{Neukirch}. Substituting $\Nm(4\fk\fe_k^{-2})=4^{\nK}\Nm\fk/\Nm\fe_k^2$ gives the formula for $\delta_F$. For the split algebra, $D_F=D_K^2$ and the formula holds with the stated conventions.

The third assertion holds because the local discriminant of $F\otimes K_\fp$ depends only on the algebra $F\otimes K_\fp=K_\fp[x]/(x^2-k)$, that is, on the class of $k$ in $K_\fp^\times/K_\fp^{\times2}$; this group is finite and $K_\fp^{\times2}$ is open, since by Hensel's lemma every element of $1+4\pi_\fp\mathcal O_\fp$ is a square. The fourth assertion follows from the second: if $v_\fp(\fk)=1$ then $v_\fp(\mathfrak d_{F/K})$ is odd, so $\fp$ ramifies and $\fp\OF=\mathfrak P^2$ with $\Nm_{F/K}\mathfrak P=\fp$; take $\mathfrak P_\fl$ to be the product of these primes over $\fp\mid\fl$. The fifth is the decomposition of $K_v[x]/(x^2-k)$. For $K=\mathbb Q$ all statements are the classical ones; for instance $\mathfrak d=(k)$ if $k\equiv1\bmod4$ and $(4k)$ otherwise.
\end{proof}

The squarefree part $\fk$ of the leading coefficient of a quartic, its divisor $\fl$, the ideal $\mathfrak P_\fl$, and the quantities $w=\Nm\fk$ and $\delta_F$ are the number-field forms of the integers $|k|$, $\ell$, the ideal $\mathcal O_F+(\sqrt k/\ell)\mathcal O_F$, and the covolume $\sqrt{|k|}/e_k$ used for $K=\mathbb Q$; they are introduced in Sections~\ref{sec:quartics} and~\ref{sec:nets}.

\section{Elliptic curves of bounded height and their Selmer groups}\label{sec:family}

In this section we collect the facts about the family of elliptic curves over $K$ that the rest of the paper uses. We first fix the integral models. For $(A,B)\in K^2$ let
\begin{equation*}
I(A,B)=\{\alpha\in K:\ \alpha^4A\in\OK,\ \alpha^6B\in\OK\},
\end{equation*}
a fractional ideal of $K$ when $(A,B)\ne(0,0)$, and recall that $E_{A,B}\simeq E_{A',B'}$ over $K$ if and only if $(A',B')=(u^4A,u^6B)$ for some $u\in K^\times$. The height of $E=E_{A,B}$ is
\begin{equation*}
H(E)=H(A,B)=\Nm\bigl(I(A,B)\bigr)^{12}\prod_{v\mid\infty}\max\bigl(|4A^3|_v,|27B^2|_v\bigr),
\end{equation*}
which does not depend on the model, by the product formula and the identity $I(u^4A,u^6B)=u^{-1}I(A,B)$. We fix integral ideals $\fg_1,\dots,\fg_{h_K}$ representing the ideal classes of $K$, each coprime to $6$. A pair $(A,B)$ is $\fg$-minimal if $A\in\fg^4$, $B\in\fg^6$, and no prime $\fp$ satisfies both $A\in\fp^4\fg^4$ and $B\in\fp^6\fg^6$; on such pairs $H=\Nm\fg^{-12}\prod_{v\mid\infty}\max(|4A^3|_v,|27B^2|_v)$. We write $\Delta=-4A^3-27B^2$ and $\mathfrak D_E=\Delta\fg^{-12}$ for the minimal discriminant ideal (Lemma~\ref{k:lem:models} below).

Throughout, $\mathcal E_K(X)$ is the set of $K$-isomorphism classes of elliptic curves $E/K$ with $H(E)<X$, and $N_X=\#\mathcal E_K(X)$. For $E\in\mathcal E_K(X)$ we put $s_j(E)=\#\operatorname{Sel}_j(E/K)$, with the zero class included, and
\begin{equation*}
M_X=\sum_{E\in\mathcal E_K(X)}s_2(E)s_3(E),\qquad P_X=\sum_{E\in\mathcal E_K(X)}(s_2(E)-1)(s_3(E)-1),\qquad T=X^{1/12}.
\end{equation*}
When $K=\mathbb Q$ and $\fg_1=\mathbb Z$, the $\fg$-minimal pairs are the short-minimal pairs, $H=\max(4|A|^3,27B^2)$, and these are the objects of \cite{BS2,BS3}.

Section~\ref{sec:aux5} identifies $\mathcal E_K(X)$ with $\fg$-minimal models modulo units, counts the family, and converts estimates on dyadic shells of the height into upper means. Section~\ref{sec:aux6} splits the $6$-Selmer group into its $2$- and $3$-primary parts; this reduces Theorem~\ref{thm:main} to the statement $P_X/N_X\to6$ and gives the rank and Tate--Shafarevich consequences of Section~\ref{sec:consequences}. Section~\ref{sec:aux36} proves the pointwise bound $s_2s_3\ll_{K,\epsilon} T^\epsilon$, which lets us discard any set of curves that is smaller than the family by a power of $T$. Section~\ref{sec:aux21} records an inequality that weighs a sparse exceptional set against the rank. Finally, Sections~\ref{sec:aux7} and~\ref{sec:aux39} show that curves with a $K$-rational point of order two or three contribute negligibly to $M_X$; the parametrizations of the later sections exclude these curves. The following lemma, which combines Sections~\ref{sec:aux5} and~\ref{sec:aux6}, is the form in which these results enter the proof of the upper bound in Sections~\ref{sec:reduction} and~\ref{sec:upper}.

\begin{lemma}\label{res:main:lemma:1}
Let $c_K$ be the constant of Proposition~\ref{prop:aux5}. With $T=X^{1/12}$,
\begin{equation*}
N_X=c_KT^{10}+O_K\bigl(T^{10-4/\nK}\bigr),\qquad
 \frac{M_X}{N_X}=6+\frac{P_X}{N_X}+o(1).
\end{equation*}
\end{lemma}

\begin{proof}
The formula for $N_X$ is Proposition~\ref{prop:aux5}. By Proposition~\ref{prop:aux6}, $\operatorname{Sel}_6(E/K)\simeq\operatorname{Sel}_2(E/K)\oplus\operatorname{Sel}_3(E/K)$, so $s_2s_3=(s_2-1)(s_3-1)+s_2+s_3-1$ on each curve. The classes with a zero component number $s_2+s_3-1$, and their sum over $\mathcal E_K(X)$ is $(3+4-1+o(1))N_X$ by the theorem of Bhargava, Shankar and Wang recorded in Proposition~\ref{prop:aux6}. Dividing by $N_X$ gives the second formula. All of these statements concern the full box $H<X$ rather than a dyadic shell.
\end{proof}

\subsection{Counting the full height family}\label{sec:aux5}

We begin by identifying $\mathcal E_K(X)$ with a set of integral models and counting it. The later sections estimate their sums over a dyadic shell $T/2\le H^{1/12}<T$, and the second part of Proposition~\ref{prop:aux5} converts such shell estimates into upper means over the full family.

The first lemma is the number-field form of the statement that every elliptic curve over $\mathbb Q$ has a unique short-minimal model; compare Bhargava, Shankar and Wang \cite[Lemma~2.2]{BSW2}. Over $K$ the model exists only relative to the representative of an ideal class, and it is unique only up to the units of $\OK$.

\begin{lemma}\label{k:lem:models}
Let $(A,B)\in K^2\setminus\{(0,0)\}$. Locally at a prime $\fp$, $I(A,B)\mathcal O_\fp=\fp^{-t}$ with $t=\min(\lfloor v_\fp(A)/4\rfloor,\lfloor v_\fp(B)/6\rfloor)$. The pair is $\fg$-minimal if and only if $I(A,B)=\fg^{-1}$. Every elliptic curve $E/K$ has a $\fg$-minimal model for exactly one of the representatives $\fg=\fg_i$, namely the one in the class of $I(A,B)^{-1}$ for any model $(A,B)$, and two $\fg$-minimal models of the same curve differ by $(A,B)\mapsto(u^4A,u^6B)$ with $u\in\OK^\times$. If $(A,B)$ is $\fg$-minimal and $g=v_\fp(\fg)$, then $(\pi_\fp^{-4g}A,\pi_\fp^{-6g}B)$ is a short Weierstrass model over $\mathcal O_\fp$ that is minimal among short models, its discriminant generates $\mathfrak D_E\mathcal O_\fp$, and $E$ has good reduction at every $\fp\nmid6\mathfrak D_E$.
\end{lemma}

\begin{proof}
For $\alpha\in K_\fp$ the conditions $v_\fp(\alpha^4A)\ge0$ and $v_\fp(\alpha^6B)\ge0$ say $v_\fp(\alpha)\ge-t$, which gives the local description; in particular $I(A,B)$ is an $\OK$-module, and it is a fractional ideal because $t$ vanishes at almost every $\fp$. By the local description, $I(A,B)\supseteq\fg^{-1}$ if and only if $v_\fp(A)\ge4v_\fp(\fg)$ and $v_\fp(B)\ge6v_\fp(\fg)$ for every $\fp$, that is, $A\in\fg^4$ and $B\in\fg^6$; and the inclusion is strict if and only if $I(A,B)\supseteq\fp^{-1}\fg^{-1}$ for some $\fp$, that is, $A\in\fp^4\fg^4$ and $B\in\fp^6\fg^6$. This proves the characterization of $\fg$-minimality.

Since $I(u^4A,u^6B)=u^{-1}I(A,B)$, the class of $I(A,B)^{-1}$ depends only on $E$. Let $\fg$ be its representative and write $I(A,B)\fg=u\OK$. Then $I(u^4A,u^6B)=\fg^{-1}$, so $(u^4A,u^6B)$ is a $\fg$-minimal model of $E$. If $(A,B)$ and $(u^4A,u^6B)$ are both $\fg$-minimal, then $\fg^{-1}=u^{-1}\fg^{-1}$, so $u\in\OK^\times$. A model of $E$ can be $\fg'$-minimal only if $\fg'^{-1}$ lies in the class of $I(A,B)$, which determines $\fg'$.

For the last assertions, the local description shows that $(\pi_\fp^{-4g}A,\pi_\fp^{-6g}B)$ has integral coefficients and is not divisible by $(\pi_\fp^4,\pi_\fp^6)$; its discriminant is $\pi_\fp^{-12g}\Delta$, which generates $\mathfrak D_E\mathcal O_\fp$. If $\fp\nmid6\mathfrak D_E$, this discriminant is a unit and $\fp\nmid6$, so the model has good reduction (Silverman~\cite[VII.5]{Silverman}).
\end{proof}

For each representative $\fg$ let $S_\fg$ be the set of $\fg$-minimal pairs with $\Delta\ne0$. By Lemma~\ref{k:lem:models}, $E\mapsto$ its $\fg$-minimal model identifies $\mathcal E_K(X)$ with the disjoint union over $\fg$ of the sets of $\OK^\times$-orbits on $\{(A,B)\in S_\fg:H(A,B)<X\}$, where $u\in\OK^\times$ acts by $u\cdot(A,B)=(u^4A,u^6B)$. The elements $\pm1$ act trivially. If $AB\ne0$ the group $\OK^\times/\{\pm1\}$ acts freely, since $u^4A=A$ and $u^6B=B$ force $u^2=1$.

We now construct a fundamental domain for this action on $\Kinf^2$. Write $r=r_1+r_2$, and for $x=(A_v,B_v)_v\in\Kinf^2$ with $\Phi_v(x)=\max(|4A_v^3|_v,|27B_v^2|_v)\ne0$ for all $v$ put
\begin{equation*}
L(x)=\bigl(\log\Phi_v(x)\bigr)_{v\mid\infty}\in\mathbb R^r,\qquad \Phi(x)=\prod_{v\mid\infty}\Phi_v(x).
\end{equation*}
For $u\in\OK^\times$ we have $L(u\cdot x)=L(x)+12\,\ell(u)$, where $\ell(u)=(\log|u|_v)_v$ lies in the hyperplane $\mathcal H_0=\{y:\sum_vy_v=0\}$. Let $\varpi:\mathbb R^r\to\mathcal H_0$ be the projection $\varpi(y)=y-\nK^{-1}(\sum_vy_v)(d_v)_v$, let $\mathcal P\subset\mathcal H_0$ be a bounded fundamental parallelotope for the lattice $12\,\ell(\OK^\times)$, and let $\mathcal F$ be the set of $x$ with $\varpi(L(x))\in\mathcal P$, intersected with a fundamental set for the finite group $\mu_K/\{\pm1\}$, which acts on $\{\varpi(L(x))\in\mathcal P\}$ by measure-preserving maps. For instance, if $K$ has a complex place $v_1$, such a fundamental set may be cut out by finitely many sectorial conditions on $(A_{v_1},B_{v_1})$; if $K$ has no complex place then $\mu_K=\{\pm1\}$ and no condition is needed. Then $\mathcal F$ is a fundamental set for $\OK^\times/\{\pm1\}$ on the vectors with $\Phi_v\ne0$ for all $v$, and it is definable in the o-minimal structure $\mathbb R_{\exp}$. On $\mathcal F$ the local heights are balanced: since $\varpi(L(x))$ is bounded,
\begin{equation}
\Phi_v(x)\asymp_K\Phi(x)^{d_v/\nK}\qquad(v\mid\infty,\ x\in\mathcal F).\label{eq:k:balanced-height}
\end{equation}

\begin{proposition}\label{prop:aux5}
Let $\mathcal E_K(X)$ and $N_X$ be as in Section~\ref{sec:family}, and put
\begin{equation*}
c_K=\frac{2h_KR_K\,10^{r_1+r_2-1}}{w_K\,|D_K|\,\zeta_K(10)}\prod_{v\mid\infty}V_v,\qquad
 V_v=\operatorname{vol}\{(A,B)\in K_v^2:\ \max(|4A^3|_v,|27B^2|_v)<1\},
\end{equation*}
with the Haar measure of Lemma~\ref{lem:K-measures} on each $K_v$, so that $V_v=4\cdot4^{-1/3}27^{-1/2}$ for real $v$ and $V_v=(2\pi\,4^{-2/3})(2\pi/27)$ for complex $v$. Then
\begin{equation*}
N_X=c_KX^{5/6}+O_K\bigl(X^{5/6-1/(3\nK)}\bigr).
\end{equation*}
Moreover, suppose that a nonnegative statistic on the family has sum at most $CT^{10}+o(T^{10})$ over each shell $T/2\le H^{1/12}<T$, with a uniform error, and has bounded total at bounded heights. Then its upper mean over $H<X$ is at most $C/((1-2^{-10})c_K)$.
\end{proposition}

\begin{proof}
The proof has three steps: we compute the volume of the relevant region, count lattice points in it for each divisor, and sum over divisors by M\"obius inversion.

We first compute the volume of $\mathcal F(Y)=\{x\in\mathcal F:\Phi(x)<Y\}$. For $t\in K_v^\times$ the weighted scaling $(A,B)\mapsto(t^4A,t^6B)$ multiplies $\Phi_v$ by $|t|_v^{12}$ and the Haar measure of $K_v^2$ by $|t|_v^{10}$. Hence $\operatorname{vol}\{\Phi_v<e^s\}=V_ve^{5s/6}$, and the push-forward of the measure on $K_v^2$ under $\log\Phi_v$ is $\frac56V_ve^{5s/6}\,ds$. The coordinates at distinct places are independent, so
\begin{equation*}
\operatorname{vol}\bigl(\{\varpi(L(x))\in\mathcal P,\ \Phi(x)<Y\}\bigr)=\Bigl(\frac56\Bigr)^r\prod_vV_v\int_{\varpi(s)\in\mathcal P,\ \sum_v s_v<\log Y}e^{\frac56\sum_vs_v}\,ds.
\end{equation*}
Fix a place $v_0$ and change variables to $\sigma=\sum_vs_v$ and $h_v=\varpi(s)_v$ for $v\ne v_0$. The Jacobian is one: adding $d_v/\nK$ times the row of $\sigma$ to the row of $h_v$ recovers $s_v$. In the coordinates $(h_v)_{v\ne v_0}$ the set $\mathcal P$ is a fundamental domain for the projection of $12\,\ell(\OK^\times)$, whose covolume is $12^{r-1}R_K$ by the definition of the regulator. Hence the integral equals $12^{r-1}R_K\cdot\frac65Y^{5/6}$. Dividing by the order $w_K/2$ of $\mu_K/\{\pm1\}$, we obtain
\begin{equation}
\operatorname{vol}\mathcal F(Y)=\frac{2}{w_K}10^{r-1}R_K\prod_vV_v\;Y^{5/6}.\label{eq:k:volF}
\end{equation}

Next fix $\fg$ and an integral ideal $\mathfrak d$, and count the points of the lattice $\Lambda_{\mathfrak d}=(\fg\mathfrak d)^4\times(\fg\mathfrak d)^6\subset\Kinf^2$ in $\mathcal F(Y)$ with $Y=\Nm\fg^{12}X$. The covolume of $\Lambda_{\mathfrak d}$ is $\Nm(\fg\mathfrak d)^{10}|D_K|$, by Lemma~\ref{lem:K-measures}. A nonzero ideal $\mathfrak c$, viewed as a lattice in $\Kinf$, has all its successive minima $\asymp_K\Nm\mathfrak c^{1/\nK}$, by Lemma~\ref{lem:K-minima}; so $\Lambda_{\mathfrak d}$ has $\nK$ minima $\asymp\beta^{4/\nK}$ and $\nK$ minima $\asymp\beta^{6/\nK}$, where $\beta=\Nm(\fg\mathfrak d)$. By \eqref{eq:k:balanced-height}, $\mathcal F(Y)$ lies in the box $|A_v|_v^{1/d_v}\ll_K(\Nm\fg\, T)^{4/\nK}$, $|B_v|_v^{1/d_v}\ll_K(\Nm\fg\, T)^{6/\nK}$, so every projection of $\mathcal F(Y)$ onto a $j$-dimensional coordinate subspace has volume $O_K$ of the product of the $j$ largest side lengths. The sets $\mathcal F(Y)$ form a definable family with bounded fibers, so Barroero and Widmer's theorem \cite[Theorem~1.3]{BW} gives
\begin{equation*}
\#\bigl(\Lambda_{\mathfrak d}\cap\mathcal F(Y)\bigr)=\frac{\operatorname{vol}\mathcal F(Y)}{\Nm(\fg\mathfrak d)^{10}|D_K|}+O_K\Bigl(\sum_{j=0}^{2\nK-1}\frac{V_j(\mathcal F(Y))}{\lambda_1\cdots\lambda_j}\Bigr),
\end{equation*}
with the implied constant independent of $\mathfrak d$. For $j\le\nK$ the $j$th term is $O(T^{6j/\nK}\beta^{-4j/\nK})$, and for $\nK<j<2\nK$ it is $O(T^{6+4(j-\nK)/\nK}\beta^{-4-6(j-\nK)/\nK})$.

Finally we sum over $\mathfrak d$. A pair in $\Lambda_{\mathfrak d}\cap\mathcal F(Y)$ with $A\ne0$ has $\Nm(\fg\mathfrak d)^4\le\Nm A\ll T^4$, and one with $B\ne0$ has $\Nm(\fg\mathfrak d)^6\ll T^6$; so only $\Nm\mathfrak d\ll_KT$ contributes nonzero pairs. By Lemma~\ref{k:lem:models}, the $\fg$-minimal pairs are counted by $\sum_\mathfrak d\mu(\mathfrak d)\#(\Lambda_{\mathfrak d}\cap\mathcal F(Y)\setminus\{0\})$, where $\mu$ is the M\"obius function on integral ideals. The error terms with $\nK<j<2\nK$ sum to $O(T^{10-4/\nK})$, since $\sum_\mathfrak d\Nm\mathfrak d^{-4}$ converges. Those with $1\le j\le\nK$ sum to $O(T^{6j/\nK}(1+T^{1-4j/\nK}))=O(T^6)$, using $\#\{\mathfrak d:\Nm\mathfrak d\le y\}\ll_Ky$, and the terms $j=0$ and the removed origin contribute $O(T)$. The main terms give $\operatorname{vol}\mathcal F(Y)\,(\Nm\fg^{10}|D_K|)^{-1}\sum_{\Nm\mathfrak d\ll T}\mu(\mathfrak d)\Nm\mathfrak d^{-10}$; completing the series to $\zeta_K(10)^{-1}$ costs $O(T^{10}\cdot T^{-9})$. Since $Y^{5/6}=\Nm\fg^{10}T^{10}$, each class contributes $\frac{2}{w_K}10^{r-1}R_K\prod_vV_v\,(|D_K|\zeta_K(10))^{-1}T^{10}$, independently of $\fg$.

It remains to pass from lattice points to curves. The points of $\mathcal F$ with $\Phi_v\ne0$ for all $v$ include every nonzero $(A,B)\in K^2$, and by construction $\mathcal F$ contains exactly one point of each $\OK^\times/\{\pm1\}$-orbit on which this group acts freely. The remaining orbits are those with $AB=0$, each of which meets $\mathcal F$ at most $w_K$ times, and those with $\Delta=0$. In a $\fg$-minimal pair in $\mathcal F(Y)$ there are $O(T^4)$ choices of $A$ and $O(T^6)$ choices of $B$, by the lattice count above with $j\le\nK$; given $A$ there are at most two $B$ with $\Delta=0$. Hence these orbits number $O(T^6)$. Summing over the $h_K$ classes gives $N_X=c_KT^{10}+O(T^{10-4/\nK})$, which is the asserted formula since $T^{10}=X^{5/6}$ and $10-4/\nK\ge6$.

For the second assertion we sum the shell estimates over $T=2^{-j}X^{1/12}$, $j\ge0$. Above a fixed threshold we bound each error by $\epsilon T^{10}$; below it the sum is bounded. The leading terms sum to $CX^{5/6}/(1-2^{-10})$. We divide by $N_X$ and let $\epsilon\to0$.
\end{proof}

When $K=\mathbb Q$ we have $h_K=R_K=1$, $w_K=2$, $|D_K|=1$, and $c_{\mathbb Q}=4/(4^{1/3}\sqrt{27}\,\zeta(10))$, with error $O(X^{1/2})$.

\subsection{Primary decomposition and Kummer exactness}\label{sec:aux6}

We now show that the $6$-Selmer group is the product of its $2$- and $3$-primary parts. Since the first moments of $s_2$ and $s_3$ are known over every number field, this reduces Theorem~\ref{thm:main} to an estimate for $P_X$, the number of Selmer elements of exact order six. The Kummer exact sequence then turns bounds on $P_X$ into bounds on ranks and on Tate--Shafarevich groups; these consequences are developed in Section~\ref{sec:consequences}.

The marginal averages are due to Bhargava, Shankar and Wang \cite[Theorem~4]{BSW2}, who prove that, when all elliptic curves over a number field $K$ are ordered by height, the average size of $\operatorname{Sel}_n$ is $\sigma(n)$ for $n=2,3,4,5$. Their height is $\Nm(I)\prod_{v\mid\infty}\max(|A|_v^{1/4},|B|_v^{1/6})$ \cite[(35)]{BSW2}, whereas ours inserts the constants $4,27$ and takes the twelfth power. The ordering by a power of a height is the same ordering, and the following remark explains why the constants make no difference.

\begin{remark}\label{k:rem:height}
In the proof of \cite[Theorem~5.1]{BSW2}, the archimedean height enters in two places: in the construction of the fundamental domain $\Sigma_\infty$ for the action of $\mathbb G_m(K)$ on pairs $(A,B)$ \cite[Proposition~2.1]{BSW2}, and in the region $\{H<X\}$ over which the orbits are counted in the axiomatic framework of \cite[Theorem~3.8]{BSW2}. The construction of $\Sigma_\infty$ uses only that each local height $H_v$ is continuous, positive away from $(0,0)$, and satisfies $H_v(t^4A,t^6B)=|t|_v H_v(A,B)$; the same construction with the local heights $\max(|4A^3|_v,|27B^2|_v)^{1/12}$ produces our domain $\mathcal F$, as \cite[Remark~2.3]{BSW2} indicates for other normalizations. In the counting framework the main term is the product of the volume of the height region and the local masses, and the average is the quotient of this count by the count of curves, in which the same archimedean volume appears; the volume therefore cancels. We use \cite[Theorem~4]{BSW2} for our height on this basis.
\end{remark}

\begin{proposition}\label{prop:aux6}
Let $\mathcal E_K(X)$, $s_j$, $N_X$, $M_X$ and $P_X$ be as in Section~\ref{sec:family}. Then $\operatorname{Sel}_6(E/K)\simeq\operatorname{Sel}_2(E/K)\oplus\operatorname{Sel}_3(E/K)$, and $P_X$ counts the elements of exact order $6$ together with their curves. Moreover $M_X=P_X+(6+o(1))N_X$; in particular, $\limsup M_X/N_X\le12$ is equivalent to $\limsup P_X/N_X\le6$. Suppose that this bound holds. Then the upper mean of $6^{\operatorname{rank}E(K)}\#\Sha(E/K)[6]$ is at most $12$. For integers $a,b\ge1$, the upper density of curves whose $2$- and $3$-Selmer dimensions are at least $a$ and $b$, respectively, is at most $\min(1,6/((2^a-1)(3^b-1)))$, and the same bound holds for the upper density of curves whose $\Sha[2]$ and $\Sha[3]$ dimensions are at least $a$ and $b$. For rank at least $k\ge1$, taking $a=b=k$ gives $3/91$ at $k=3$ and $1/200$ at $k=4$. None of this assumes that the full group $\Sha(E/K)$ is finite.
\end{proposition}

\begin{proof}
The map on torsion is $Q\mapsto(3Q,2Q)$, with inverse $(U,V)\mapsto U+2V$, and it is Galois equivariant. It takes the Kummer cocycle $\sigma\mapsto\sigma R-R$ of a sixth division point $R$ of $P$ to the cocycles of the second division point $3R$ and the third division point $2R$ of $P$. For any abelian group $\mathcal M$, the quotient $\mathcal M/6\mathcal M$ maps isomorphically onto $\mathcal M/2\mathcal M\times\mathcal M/3\mathcal M$ (a simultaneous lift of $(P_2,P_3)$ is $3P_2+4P_3$). Applying this to $E(K_v)$ at every place $v$ shows that the local Kummer images correspond, which proves the decomposition. An element has exact order six only if both components are nonzero.

By \cite[Theorem~4]{BSW2} and Remark~\ref{k:rem:height}, the averages of $s_2$ and $s_3$ over $\mathcal E_K(X)$ tend to $3$ and $4$. Expanding $(1+(s_2-1))(1+(s_3-1))$ gives the identity for $M_X$.

For the consequences, the Kummer exact sequence and localization give $0\to E(K)/jE(K)\to\operatorname{Sel}_j(E/K)\to\Sha(E/K)[j]\to0$. Here $\Sha(E/K)$ is the kernel of localization on $H^1(K,E)$; any class killed by $j$ lifts by global Kummer exactness, and local triviality in $H^1(K_v,E)$ is the local Kummer condition. Since $E(K)$ is finitely generated by the Mordell--Weil theorem, $\#(E(K)/jE(K))=j^{\operatorname{rank}E(K)}\#E(K)[j]$. This gives the bound on the mean and reduces the tails for $\Sha$ and for the rank to the Selmer tail. Finally, each curve in the simultaneous Selmer tail contributes at least $(2^a-1)(3^b-1)$ to $P_X$, which proves the claimed densities.
\end{proof}

\subsection{A pointwise bound for Selmer sizes}\label{sec:aux36}

Throughout the paper we discard sets of curves that are smaller than the family by a fixed power of $T$. To do so we need a bound for $s_2s_3$ on each individual curve that loses only $T^\epsilon$. The next proposition covers every curve of height less than $T^{12}$, whatever model is used to present it.

\begin{proposition}\label{prop:aux36}
Let $T\ge2$ and let $E/K$ be an elliptic curve with $H(E)<T^{12}$; for instance $E=E_{A,B}$ with $A,B\in\OK$, $\Delta\ne0$ and $\prod_{v\mid\infty}\max(|4A^3|_v,|27B^2|_v)<T^{12}$. Write $s_j(E)=\#\operatorname{Sel}_j(E/K)$, with all local Kummer conditions imposed and zero included. Then, uniformly on this family, $s_2(E)s_3(E)\ll_{K,\epsilon}T^\epsilon$ for every $\epsilon>0$. In particular, the sum of $s_2s_3$ over any subset $\mathcal U$ is $O_{K,\epsilon}(T^\epsilon\#\mathcal U)$.
\end{proposition}

\begin{proof}
For integral $(A,B)$ we have $I(A,B)\supseteq\OK$, so $\Nm I(A,B)\le1$ and $H(E)\le\prod_v\max(|4A^3|_v,|27B^2|_v)$; this explains the example. The input is a count of number fields with restricted ramification, due to Alp\"oge, Anonymous and Claude \cite{AAC}; we use the \texttt{UnramifiedOutsideWith} clause of \texttt{CountsFiveExponentials} in its formally verified statement. It states the following: for all natural numbers $d,g$ and every positive integer $m$, the number of subfields of a fixed algebraic closure of $\mathbb Q$ of degree $d$ over $\mathbb Q$ whose discriminant has all its prime divisors among those of $m$ is at most $L_5(2^{7(d+4)^4}(g+1)^6)\,m^{1/(g+1)}$, where $L_0(x)=x$ and $L_{i+1}(x)=2^{L_i(x)}$. The point is that $g$ is arbitrary.

Let $(A,B)$ be a $\fg$-minimal model of $E$. By Lemma~\ref{k:lem:models}, $E$ has good reduction at every prime $\fp\nmid6\mathfrak D_E$. Since $|\Delta|_v\le2^{d_v}\max(|4A^3|_v,|27B^2|_v)$ at each archimedean place, $\Nm\mathfrak D_E=\Nm\fg^{-12}\prod_v|\Delta|_v\le2^{\nK}H(E)<2^{\nK}T^{12}$.

Let $j\in\{2,3\}$ and fix a basis of $E[j](\overline K)\cong\mathbb F_j^2=V$. By the cocycle identity, a continuous Selmer cocycle $z$ gives a homomorphism $\sigma\mapsto(z(\sigma),\sigma|_V)$ from $\operatorname{Gal}(\overline K/K)$ into $V\rtimes\mathrm{GL}(V)$, a finite group of order $24$ or $432$, respectively. We show that this homomorphism is unramified at every $\fp\nmid6\mathfrak D_E$. At such $\fp$ the minimal short model over $\mathcal O_\fp$ is smooth and proper, and multiplication by $j$ on it is \'etale, since its tangent multiplier is the unit $j$. A local point extends to the model by properness, and the division points of its reduction over the algebraic closure of the residue field lift by Hensel's lemma over the maximal unramified extension of $K_\fp$. This applies also to the origin, so inertia acts trivially on $V$. Every representative of a local Kummer class therefore vanishes on inertia: its division-point cocycle does, and coboundaries vanish there.

Hence the kernel field $L_z$ of the homomorphism is a Galois extension of $K$ of degree at most $432$ that is unramified at every prime $\fp\nmid6\mathfrak D_E$. As a subfield of $\overline{\mathbb Q}$ it has degree $d\le432\nK$ over $\mathbb Q$, and its discriminant over $\mathbb Q$ is $D_K^{[L_z:K]}\NKQ(\mathfrak d_{L_z/K})$, so all its prime divisors divide $m=6|D_K|\Nm\mathfrak D_E<12|D_K|\,2^{\nK}T^{12}$. For each such field there are at most $432^{432}$ homomorphisms from $\operatorname{Gal}(L_z/K)$ to the affine group, and the homomorphism recovers its cocycle. The field-counting theorem, summed over $1\le d\le432\nK$, gives $s_j\ll_{K,g}T^{12/(g+1)}$. We choose $g$ with $24/(g+1)<\epsilon$.
\end{proof}

\subsection{A rank-sensitive interpolation inequality}\label{sec:aux21}

The next proposition bounds a weighted sum $C_X$ over a sparse set of curves. The weight $a_E$ may grow with the rank, but only like a power of $3^{r_E}$ slightly below the first. Over $\mathbb Q$ this inequality was derived from the second moment of $s_2$ \cite{BSS}, which is not available over a general number field; here we derive it from the pointwise bound of Proposition~\ref{prop:aux36}, which also gives the much stronger estimate \eqref{eq:k:aux21-direct}.

\begin{proposition}\label{prop:aux21}
Let $\mathcal E_K(X)$ and $s_i(E)=\#\operatorname{Sel}_i(E/K)$ be as in Section~\ref{sec:family}. Write $A_X=X^{5/6}$, $B_X=\sum s_2(E)^2$, $M_X=\sum s_2(E)s_3(E)$ and $r_E=\operatorname{rank}E(K)$, with sums over $\mathcal E_K(X)$. Suppose that nonnegative numbers $a_E,I_E$ on the family satisfy, for all $\epsilon>0$, $a_E\ll_\epsilon X^\epsilon (3^{r_E})^{497/500}$, $I_E\ll_\epsilon X^\epsilon$, and $\sum_E a_E\ll X^{3/4}\log(2X)$. Define $R_X=\sum_{a_E>0}s_2(E)3^{r_E}$ and $C_X=\sum_E s_2(E)I_Ea_E$. Then $R_X\le M_X$, $B_X\ll_{K,\epsilon}X^\epsilon A_X$, and
\begin{equation*}
C_X\ll_\epsilon X^\epsilon(X^{3/4}B_X)^{3/503}R_X^{497/503},\qquad C_X/A_X\ll_{K,\epsilon} X^{-1/2012+\epsilon}(R_X/A_X)^{497/503}.
\end{equation*}
In particular $C_X/M_X\ll_{K,\epsilon} X^{-1/2012+\epsilon}$. In fact
\begin{equation}
C_X\ll_{K,\epsilon}X^{3/4+\epsilon},\label{eq:k:aux21-direct}
\end{equation}
so that $C_X=o(A_X)$ unconditionally; in particular $C_X=o(A_X)$ if either $R_X\ll A_XX^\kappa$ for some $\kappa<1/1988$, or $M_X\le K_0 A_X+K_0'C_X$ for fixed nonnegative constants $K_0,K_0'$.
\end{proposition}

\begin{proof}
Put $\lambda=3/503$ and $\mu=497/503$, so that $2\lambda+\mu=1$ and $(1-\lambda)497/500=\mu$. On $a_E>0$ the summand is $\ll_\epsilon X^\epsilon a_E^\lambda(s_2^2)^\lambda(s_23^{r_E})^\mu$. We apply H\"older's inequality with these weights, starting with a smaller $\epsilon$ to absorb the logarithm. This gives the first bound.

The Kummer map injects $E(K)/3E(K)$ into the $3$-Selmer group, and by the structure of the finitely generated group $E(K)$ its size is at least $3^{r_E}$. Hence $R_X\le M_X$. By Proposition~\ref{prop:aux36}, $s_2(E)\ll_{K,\epsilon}X^{\epsilon}$ on $\mathcal E_K(X)$, and by Proposition~\ref{prop:aux5}, $N_X\asymp_KA_X$; hence $B_X\ll_{K,\epsilon}X^{\epsilon}A_X$, and also $M_X\ge N_X\gg_KA_X$. Inserting the bound for $B_X$ into the first bound gives $C_X\ll_\epsilon X^{2\epsilon}A_X\,X^{-\lambda/12}(R_X/A_X)^\mu$, which is the second bound, since $\lambda/12=1/2012$. Dividing by $M_X$ and using $R_X\le M_X$, $M_X\gg A_X$ and $\mu<1$ proves the relative claim.

For \eqref{eq:k:aux21-direct} we use Proposition~\ref{prop:aux36} once more: $s_2(E)I_E\ll_{K,\epsilon}X^{2\epsilon}$, so $C_X\ll X^{2\epsilon}\sum_Ea_E\ll X^{3/4+3\epsilon}$. Since $3/4<5/6$, this gives $C_X=o(A_X)$, and a fortiori the two conditional statements.
\end{proof}

\subsection{The rational two-torsion locus}\label{sec:aux7}

A nonzero $2$-Selmer class is represented by a binary quartic form whose resolvent cubic is $x^3+Ax+B$, and in Section~\ref{sec:quartics} we assume that this cubic has no root in $K$. We now show that the curves violating this assumption, namely those with a $K$-rational point of order two, contribute negligibly to $M_X$. We first record an elementary count, used here and in Section~\ref{sec:aux39}.

\begin{lemma}\label{k:lem:box-count}
Let $\mathfrak c$ be a nonzero fractional ideal and $R\ge1$. The number of $\alpha\in\mathfrak c$ with $|\alpha|_v^{1/d_v}\le R$ for every archimedean place $v$ is $O_K(1+R^{\nK}/\Nm\mathfrak c)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:K-minima}, the successive minima of $\mathfrak c\subset\Kinf$ are all $\asymp_K\Nm\mathfrak c^{1/\nK}$. The number of lattice points in a ball of radius $R'$ of a lattice in $\mathbb R^{\nK}$ whose minima are all at least $\lambda$ is $O((1+R'/\lambda)^{\nK})$, by a packing argument; and $(1+R/\Nm\mathfrak c^{1/\nK})^{\nK}\ll1+R^{\nK}/\Nm\mathfrak c$.
\end{proof}

\begin{proposition}\label{prop:aux7}
Let $\mathcal E_K(X)$ and $s_j$ be as in Section~\ref{sec:family}. There are $O_K(X^{1/2})$ curves in $\mathcal E_K(X)$ with $E(K)[2]\ne0$, and for all $\epsilon>0$, $\sum_{E\in\mathcal E_K(X),\ E(K)[2]\ne0}s_2(E)s_3(E)\ll_{K,\epsilon}X^{1/2+\epsilon}$.
\end{proposition}

\begin{proof}
Represent each curve by its $\fg$-minimal model $(A,B)$ in the fundamental set $\mathcal F$ of Section~\ref{sec:aux5}, so that by \eqref{eq:k:balanced-height}, with $T=X^{1/12}$,
\begin{equation*}
|A|_v^{1/d_v}\ll_K T^{4/\nK},\qquad |B|_v^{1/d_v}\ll_K T^{6/\nK}\qquad(v\mid\infty).
\end{equation*}
If $E(K)[2]\ne0$, choose a root $t\in K$ of $x^3+Ax+B$. At each prime $\fp$, with $g=v_\fp(\fg)$, the element $\pi_\fp^{-2g}t$ is a root of the monic cubic $x^3+\pi_\fp^{-4g}Ax+\pi_\fp^{-6g}B$ over $\mathcal O_\fp$, hence integral; so $t\in\fg^2$. At each archimedean place, $|t|^3\le|A||t|+|B|$ in the usual absolute value gives $|t|_v^{1/d_v}\ll_K T^{2/\nK}$. By Lemma~\ref{k:lem:box-count} there are $O(T^2)$ such $t$ and $O(T^4)$ such $A$, and the pair $(t,A)$ determines $B=-t^3-At$. Hence there are $O(T^6)=O(X^{1/2})$ such curves. By Proposition~\ref{prop:aux36}, $s_2s_3\ll_{K,\epsilon}X^\epsilon$ on each of them, which proves the second assertion.
\end{proof}

\subsection{The rational three-torsion locus}\label{sec:aux39}

Similarly, the ternary cubic forms of Section~\ref{sec:cubics} are taken without a $K$-rational flex, which excludes curves with a $K$-rational point of order three. These curves are few, and we show that they too contribute negligibly to $M_X$. On this locus the bound $s_3\ll T^\epsilon$ has an elementary proof by Kummer theory, which we include because it makes the three-torsion locus independent of the field-counting input of Proposition~\ref{prop:aux36}.

\begin{proposition}\label{prop:aux39}
Let $\mathcal E_K(X)$ and $s_j$ be as in Section~\ref{sec:family}, with $X=T^{12}$ and $T\ge2$. There are $O_K(T^6)$ curves in $\mathcal E_K(X)$ with $E(K)[3]\ne0$. On this locus $s_3(E)\ll_{K,\epsilon}T^\epsilon$, and $\sum_{E(K)[3]\ne0}s_2(E)s_3(E)\ll_{K,\epsilon}T^{6+\epsilon}$; in particular this sum is $O(T^{8+\epsilon})$.
\end{proposition}

\begin{proof}
The proof has three steps: we count the curves, bound $s_3$ on each of them, and combine these bounds with Proposition~\ref{prop:aux36}.

Represent each curve by its $\fg$-minimal model in $\mathcal F$, as in the proof of Proposition~\ref{prop:aux7}. If $P$ has order three, then $x(2P)=x(P)$ and $y(P)\ne0$, and the tangent formula gives $3x^4+6Ax^2+12Bx-A^2=0$ for $x=x(P)\in K$. At each prime $\fp$, with $g=v_\fp(\fg)$, the element $X'=3\pi_\fp^{-2g}x$ satisfies the monic equation $X'^4+18A'X'^2+324B'X'-27A'^2=0$ with $A'=\pi_\fp^{-4g}A$, $B'=\pi_\fp^{-6g}B$ integral; hence $3x\in\fg^2$. At each archimedean place the usual bound for the roots of a polynomial with leading coefficient $3$ gives $|x|_v^{1/d_v}\ll_KT^{2/\nK}$. By Lemma~\ref{k:lem:box-count} there are $O(T^2)$ such $x$ and $O(T^4)$ such $A$. For $x\ne0$ the equation determines $B$ from $(x,A)$, giving $O(T^6)$ curves; $x=0$ forces $A=0$ and gives $O(T^6)$ choices of $B$.

To bound $s_3$, let $L=K(\zeta_3)$, of degree at most two over $K$. Restriction to $L$ is injective on $H^1(K,E[3])$, since restriction followed by corestriction is multiplication by $[L:K]$, which is prime to $3$. By good reduction and the \'etaleness of tripling, as in the proof of Proposition~\ref{prop:aux36}, the module $E[3]$ and the local Kummer cocycles are unramified outside the set $S_L$ of primes of $L$ above $6\mathfrak D_E$. Hence the restricted classes lie in $H^1(G_{L,S},E[3])$, where $G_{L,S}$ is the Galois group of the maximal extension of $L$ unramified outside $S_L$. A rational point of order three spans a trivial submodule of $E[3]$, and the quotient is $\mu_3$ by the perfect, alternating, Galois-equivariant Weil pairing; both are trivial over $L$. The cohomology exact sequence gives $s_3\le\#H^1(G_{L,S},\mu_3)^2$. By Kummer theory, $H^1(G_{L,S},\mu_3)$ is an extension of a subgroup of $\Cl(\mathcal O_{L,S})[3]$ by $\mathcal O_{L,S}^\times/\mathcal O_{L,S}^{\times3}$, where $\mathcal O_{L,S}$ is the ring of $S_L$-integers. By Dirichlet's $S$-unit theorem the latter group has order $3^{\#S_L+r_1(L)+r_2(L)}$, the extra factor coming from $\mu_3\subset L$, and the former has order at most the class number $h_L$, which depends only on $K$. Every prime of $K$ dividing $6\mathfrak D_E$ lies above a rational prime dividing $6\Nm\mathfrak D_E$, so $\#S_L\le2\nK\,\omega(6\Nm\mathfrak D_E)$, where $\omega$ counts distinct rational prime divisors. Since $\Nm\mathfrak D_E<2^{\nK}T^{12}$ and $\omega(m)\ll\log m/\log\log m$, we obtain $s_3\ll_{K,\epsilon}T^\epsilon$.

Finally, Proposition~\ref{prop:aux36} gives $s_2\ll_{K,\epsilon}T^\epsilon$, and multiplying by the count $O(T^6)$ proves the result.
\end{proof}

\section{Binary quartic forms}\label{sec:quartics}

A nonzero $2$-Selmer class of $E$ is represented by a binary quartic form over $K$ with invariants determined by $(A,B)$ \cite[Theorem~5.2]{BSW2}, and the first half of each pair we count in this paper is such a form. This section proves the two facts about binary quartic forms that the later sections need. In Section~\ref{sec:aux12} we show that, outside a set of small measure where the discriminant is highly divisible by $\fp$, the local data attached to a quartic over $\mathcal O_\fp$ (local solubility and the number of integral forms in its orbit) depend only on its coefficients to bounded $\fp$-adic precision; we also bound the fibers of the invariants modulo $\fp$. These facts let us replace the local weights by locally constant functions in the orbital integration of Section~\ref{sec:orbital} and in the sieve of Section~\ref{sec:lower}. In Section~\ref{sec:aux18} we attach to an integral quartic an element $x_0\in K$ and the ideals $\fm,\fl,\fr$; these determine the quadratic algebra over which the Hermitian net of Section~\ref{sec:nets} is defined. We bound the size of the resulting parameters in terms of the shape of the quartic, and we show that bounded changes of basis keep the relevant primes small.

We first fix the integral structure. For $f=ax^4+bx^3y+cx^2y^2+exy^3+gy^4$ we use the twisted action $(\gamma\cdot f)(x,y)=(\det\gamma)^{-2}f((x,y)\gamma)$ of $\mathrm{PGL}_2$, and the invariants
\begin{equation*}
I=12ag-3be+c^2,\qquad J=72acg+9bce-27ae^2-27gb^2-2c^3,\qquad \Delta(f)=(4I^3-J^2)/27.
\end{equation*}
For a nonzero fractional ideal $\fb$ and a representative $\fg$, let $V_{\fg,\fb}$ be the $\OK$-lattice of forms with
\begin{equation}
a\in\fg^2\fb^2,\quad b\in\fg^2\fb,\quad c\in\fg^2,\quad e\in\fg^2\fb^{-1},\quad g\in\fg^2\fb^{-2}.\label{eq:k:Vgb}
\end{equation}
These are the binary quartic forms on the module $\OK\oplus\fb$ with values in $\fg^2\fb^2$; their invariants lie in $\fg^4$ and $\fg^6$. Replacing $\fb$ by $\fb\mathfrak c^2$ for a fractional ideal $\mathfrak c$ gives a lattice that is a $\mathrm{PGL}_2(K)$-translate of $V_{\fg,\fb}$, so only the class of $\fb$ in $\Cl(K)/2\Cl(K)$ matters, and we fix integral representatives $\fb$ of this group, coprime to $6$. When $K=\mathbb Q$ these lattices reduce to the integral binary quartic forms. A form is primitive at $\fp$ if it does not lie in $\fp V_{\fg,\fb}$.

\subsection{Finite precision for binary quartics}\label{sec:aux12}

The next proposition shows that, away from a set of small measure where the discriminant is highly divisible by $\fp$, the $\fp$-adic data of a binary quartic are locally constant in its coefficients. At $\fp\nmid\fg\fb$ the local lattice $V_{\fg,\fb}\otimes\mathcal O_\fp$ consists of the forms with coefficients in $\mathcal O_\fp$, and at the finitely many remaining primes it is a fixed rescaling of it; we state the result for forms with coefficients in $\mathcal O_\fp$.

\begin{proposition}\label{prop:aux12}
For a binary quartic $f=ax^4+bx^3y+cx^2y^2+dxy^3+ey^4$ over $K_\fp$, let $I,J,\Delta$ be as above. If the five coefficients are independent and Haar-uniform in $\mathcal O_\fp$, then $\Pr(v_\fp(\Delta)\ge D_0)\ll_K \Nm\fp^{-\lceil D_0/3\rceil}$ for every prime $\fp$ and every integer $D_0\ge2$; the implied constant is absolute for $\fp\nmid6$. Suppose $D_0\ge\max(2,2v_\fp(2))$. On the set where $v_\fp(\Delta)<D_0$, the following are determined by $f$ modulo $\fp^{2D_0}$: local solubility of $z^2=f(x,y)$ with $(x,y)\ne(0,0)$, and the count $m_{2,\fp}=\#\{\mathcal K_\fp\gamma:\gamma\in\mathrm{PGL}_2(K_\fp),\ \gamma\cdot f\text{ is integral}\}$, where $\mathcal K_\fp=\mathrm{PGL}_2(\mathcal O_\fp)$. For $\fp\nmid6$, the fiber of any fixed pair of quartic invariants modulo $\fp$ contains at most $q^3+q^2-q$ forms, where $q=\Nm\fp$.
\end{proposition}

\begin{proof}
The proof has four parts: the probability bound, the integral cosets, local solubility, and the count of fibers. Write $v=v_\fp$, $\pi=\pi_\fp$ and $q=\Nm\fp$.

We first bound the probability. Let $f$ be primitive. We claim that after a substitution in $\mathrm{GL}_2(\mathcal O_\fp)$ the leading coefficient $a$ has valuation at most a constant $h_0$, with $h_0=0$ for $\fp\nmid6$. If $q\ge5$, the reduction of $f$ is a nonzero binary quartic over the residue field, which vanishes at no more than four of the $q+1\ge6$ points of $\mathbb P^1(k_\fp)$; moving a nonzero point to $(1,0)$ makes $a$ a unit. In general, consider the five values $f(1,j)$, $0\le j\le4$, with $j\in\mathbb Z\subset\mathcal O_\fp$. Inverting the Vandermonde matrix by its adjugate shows that one of them has valuation at most $h_0=v(\prod_{0\le i<j\le4}(j-i))=v(288)$, and a unimodular substitution moves that value to the leading coefficient. If $q<5$ then $\fp\mid6$, so $h_0=0$ for $\fp\nmid6$ in both cases. As a polynomial in $e$, the discriminant of $ax^4+bx^3y+cx^2y^2+dxy^3+ey^4$ has degree three and leading coefficient $256a^3$ (substitute $I$ and $J$ in $(4I^3-J^2)/27$). Let $h=v(256a^3)$; then $h=0$ if $\fp\nmid6$, and $h\le3h_0+v(256)$ in general. Factoring over an algebraic closure of $K_\fp$ shows that $v(\Delta)\ge D_0$ requires $e$ to lie within valuation $(D_0-h)/3$ of one of three roots. Each such ball meeting $\mathcal O_\fp$ has measure at most $q^{-\lceil(D_0-h)/3\rceil}$, as one sees by recentering at an integral point. Taking the union over the substitutions proves the bound for primitive forms. Since the discriminant has degree six, forms of content valuation $l$ contribute at most a constant times $q^{-5l-\lceil(D_0-6l)/3\rceil}$, and summing the geometric series proves the probability bound.

For the local cosets we use elementary divisors over $\mathcal O_\fp$: each $\gamma\in\mathrm{PGL}_2(K_\fp)$ is $k_1\operatorname{diag}(\pi^t,1)k_2$ with $k_1,k_2\in\mathcal K_\fp$ and $t\ge0$. If $\gamma\cdot f$ is integral, the first two coefficients of $k_2\cdot f$ satisfy $\pi^{2t}\mid a$ and $\pi^t\mid b$. The discriminant vanishes identically at $a=b=0$ (the form then has a double root), so it lies in the ideal generated by $a,b$ in the polynomial ring of the coefficients, and $t\le v(\Delta)<D_0$. Since all these $\gamma$ act with denominators at most $\pi^{2t}$, the integrality test depends only on the coefficients modulo $\fp^{2D_0}$. Because $(k\gamma)\cdot f=k\cdot(\gamma\cdot f)$ for $k\in\mathcal K_\fp$, the transformations that pass the test form the same union of cosets $\mathcal K_\fp\gamma$ for congruent forms. Inversion sends each $\mathcal K_\fp\gamma$ to $\gamma^{-1}\mathcal K_\fp$, and $\gamma\cdot f=f\cdot\gamma^{-1}$; so these are the cosets that define $m_{2,\fp}$ for the right action in Section~\ref{sec:aux40} and in the main count.

For solubility, we normalize a point of $z^2=f(x,y)$ so that $(x,y)$ is a primitive integral vector and $z\in\mathcal O_\fp$, and we change coordinates so that this vector becomes $(1,0)$. In the new coordinates $a=z^2$. If both $2z$ and $b$ vanish modulo $\fp^{D_0}$, then $v(z)\ge D_0-v(2)$, so $v(a)\ge2D_0-2v(2)\ge D_0$ by the hypothesis on $D_0$; as $\Delta$ lies in the ideal generated by $a$ and $b$, this contradicts $v(\Delta)<D_0$. Thus the derivative of $z^2-f(1,y)$ with respect to one of the variables $z,y$ has valuation $<D_0$. After a perturbation modulo $\fp^{2D_0}$, the value still has valuation strictly greater than twice this derivative valuation, so the one-variable Hensel criterion applies over $\mathcal O_\fp$: the Newton correction has valuation larger than the derivative valuation, preserves it, and at least doubles the excess of the value valuation over twice the derivative valuation at each step. Exchanging the roles of the two forms gives the equivalence.

Finally, let $\fp\nmid6$, so that $2$, $3$ and $4a$ are invertible whenever $a$ is a unit. We show that every fiber of the invariants modulo $\fp$ contains at most $q^3+q^2-q$ forms; write $I_2,J_2$ for the prescribed residues. If the leading coefficient $a'$ is nonzero, a shear kills the second coefficient, and there are $q$ choices of the shear. For the resulting coefficients $a',0,c,d,e'$, the first invariant determines $e'$, and the second reads $J_2=6cI_2-8c^3-27a'd^2$. For each $c$ there are at most $q-1$ choices of $(a',d)$, whether or not the resulting constraint on $a'd^2$ has zero right-hand side. If $a'=0$ and the second coefficient is nonzero, then $c$ is free and the last two coefficients are determined successively by the invariants, giving at most $q(q-1)$ forms. If the first two coefficients vanish, the equations $c^2=I_2$ and $-2c^3=J_2$ determine at most one $c$, giving at most $q^2$ forms. Adding the three counts proves the bound.
\end{proof}

\subsection{Quartic assignments and bounded changes of basis}\label{sec:aux18}

We now attach to an integral quartic of a curve without $K$-rational two-torsion the element $x_0\in K$, the ideals $\fn,\mathfrak u,\fm,\fl,\fr,\fk$, and the parameters $m,\ell,r,w,U$ that organize the Hermitian lattices of Sections~\ref{sec:hermitian} and~\ref{sec:periods}. The next proposition bounds $wU^2$ in terms of the coefficient bounds of the quartic, shows that equal values of $x_0$ on a fixed curve come from equivalent forms, and shows that among boundedly many shears of a quartic most give an ideal $\fm$ without prime factors of large norm. The archimedean coefficient bounds in its hypothesis are those satisfied by representatives in a Siegel set of $\mathrm{PGL}_2$ over $\OK$ (Lemma~\ref{lem:K-siegel}), whose torus coordinate $t\ge1$ is balanced; the parameter $Z$ is its norm $t^{2\nK}$.

\begin{proposition}\label{prop:aux18}
Let $(A,B)$ be $\fg$-minimal with $\Delta\ne0$, such that $F_E(x)=x^3+Ax+B$ has no root in $K$. Put $H=H(E)$, and let $T\ge2$ with $T/2\le H^{1/12}<T$. Let $f=ax^4+bx^3y+cx^2y^2+exy^3+gy^4\in V_{\fg,\fb}$ be primitive at every $\fp\nmid6$ and without linear factor over $K$, with $I=-48A$ and $J=-1728B$. Suppose further that, for some $Z\ge1$ and $C\ge1$, at every archimedean place $v$,
\begin{equation*}
|a|_v\le(CT^2Z^{-2})^{d_v/\nK},\quad |b|_v\le(CT^2Z^{-1})^{d_v/\nK},\quad |c|_v\le(CT^2)^{d_v/\nK},\quad |e|_v\le(CT^2Z)^{d_v/\nK},\quad |g|_v\le(CT^2Z^2)^{d_v/\nK}.
\end{equation*}
Put $H_0=3b^2-8ac$, $R_0=b^3-4abc+8a^2e$ and $x_0=H_0/(48a)$. Write $(x_0)\fg^{-2}=\mathfrak u\fn^{-1}$ with $\mathfrak u,\fn$ coprime integral ideals (with $\mathfrak u=0$ and $\fn=\OK$ if $x_0=0$), and $(F_E(x_0))\fg^{-6}\fn^3=\fm\mathfrak v^2$ with $\fm$ squarefree and $\mathfrak v$ integral. Then $\fm$ is coprime to $\fn$ and $\fm\mid6\mathfrak D_E$. Write $\fn=\fl\fr^2$ with $\fl$ squarefree, put $\fk=\fm\fl$, $m=\Nm\fm$, $\ell=\Nm\fl$, $r=\Nm\fr$, $w=\Nm\fk=m\ell$, and let $U$ be the upper dyadic rounding of $\max(r,\sqrt{\Nm\mathfrak u/\ell}/T)$. Then
\begin{equation*}
wU^2\le4\max(144^{\nK}C,\ 33^{\nK}C^2)\,T^2/Z^2,
\end{equation*}
and $(a)=\fk\cdot\mathfrak c^2$ for a fractional ideal $\mathfrak c$, so that $\fk$ is the squarefree part of $(a)$. On a fixed $E$, equal values of $x_0$ imply twisted equivalence over $K$, even when the forms arise after different shears. Fix $0<\eta<1$, $Q\ge1$, $D_0=\lceil26/\eta\rceil$ and an integer $J_0>2D_0$. If $Z\le Q$ and $T$ is sufficiently large in terms of $K,\eta,J_0$, then at least $J_0-2D_0$ of the shears $f(x,jx+y)$ with $0\le j<J_0$ yield an ideal $\fm$ with no prime factor of norm exceeding $T^{\eta/2}$. All the sheared forms satisfy $wU^2\ll_{K,C,Q,J_0}T^2$ in this range. No nonsplitting hypothesis is needed.
\end{proposition}

\begin{proof}
Throughout, $a,b,c,e,g$ denote the coefficients of the form after the chosen shear. The shear preserves $V_{\fg,\fb}$ (since $\fb$ is integral) and the invariants, as one checks by substituting into $I,J$; equivalently, the derivatives of the coefficients along the shear are $(b,2c,3e,4g,0)$, and both derivatives of the invariants vanish. Expansion gives
\begin{equation*}
H_0^3-48a^2 I H_0-64a^3J=27R_0^2,\qquad
 F_E(H_0/(48a))=R_0^2/(4096a^3).
\end{equation*}
Here $a\ne0$ and $R_0\ne0$, since $f$ has no linear factor and $F_E$ has no root in $K$.

By \eqref{eq:k:Vgb} the ideals $\mathfrak a'=(a)\fg^{-2}\fb^{-2}$, $\mathfrak h'=(H_0)\fg^{-4}\fb^{-2}$ and $\mathfrak r'=(R_0)\fg^{-6}\fb^{-3}$ are integral. Then $(x_0)\fg^{-2}=\mathfrak h'(48\mathfrak a')^{-1}$. Put $\mathfrak j=48\mathfrak a'+\mathfrak h'$ (with $\mathfrak j=48\mathfrak a'$ if $H_0=0$); then $\fn=48\mathfrak a'\mathfrak j^{-1}$ and $\mathfrak u=\mathfrak h'\mathfrak j^{-1}$. Since $48^3=27\cdot4096$, the identity for $F_E$ gives
\begin{equation*}
(F_E(x_0))\fg^{-6}\fn^3=(27)\,\mathfrak r'^2\,\mathfrak j^{-3}.
\end{equation*}
This ideal is integral: at each $\fp$, with $g=v_\fp(\fg)$, the element $x'=\pi_\fp^{-2g}x_0$ has denominator exactly $\fn\mathcal O_\fp$, and $x'^3+\pi_\fp^{-4g}Ax'+\pi_\fp^{-6g}B$ has valuation at least $-3v_\fp(\fn)$. In particular $\fm\mathfrak v^2$ is well defined, and modulo squares of fractional ideals $\fm$ lies in the class of $3\mathfrak j$; since $\fm$ is squarefree and $3\mathfrak j$ is integral, $\fm\mid3\mathfrak j$. If $\fp\mid\fn$, then $v_\fp(x')<0$ and the valuation above equals $-3v_\fp(\fn)$ exactly, so $v_\fp(\fm\mathfrak v^2)=0$ and $\fp\nmid\fm$. If $\fp\nmid6$ divides $\fm$, then $\fp$ divides $\mathfrak j$, hence $\mathfrak a'$ and $\mathfrak h'$ (as $\fp\nmid48$). Then $3b^2=H_0+8ac$ lies in $\fp\fg^4\fb^2$, and since $\fp\nmid3$ this gives $\fp\mid\mathfrak b'$ for $\mathfrak b'=(b)\fg^{-2}\fb^{-1}$, so that, after rescaling locally to the $\fp$-minimal model, $I\equiv c^2$ and $J\equiv-2c^3$ modulo $\fp$, and $\fp$ divides $4I^3-J^2=48^3\Delta$, that is, $\fp\mid\mathfrak D_E$. Hence $\fm\mid6\mathfrak D_E$.

Since $F_E(x_0)=R_0^2/(4096a^3)$, the square classes of $F_E(x_0)$ and $a$ in $K^\times/K^{\times2}$ agree. In the group of fractional ideals modulo squares, $(F_E(x_0))=\fm\mathfrak v^2\fn^{-3}\fg^{6}$ lies in the class of $\fm\fn$, hence of $\fm\fl$, and so does $(a)$. Since $\fm$ and $\fl$ are coprime and squarefree, $\fk=\fm\fl$ is the squarefree part of $(a)$.

Next we bound $wU^2$. Since $U$ is at most twice $\max(r,\sqrt{\Nm\mathfrak u/\ell}/T)$ and $w=m\ell$,
\begin{equation*}
wU^2\le4\max\bigl(m\ell r^2,\ m\Nm\mathfrak u/T^2\bigr)=4\max\bigl(m\Nm\fn,\ m\Nm\mathfrak u/T^2\bigr).
\end{equation*}
From $\fm\mid3\mathfrak j$ we get $m\le3^{\nK}\Nm\mathfrak j$, hence $m\Nm\fn\le3^{\nK}\Nm(48\mathfrak a')=144^{\nK}\Nm a/\Nm(\fg\fb)^2\le144^{\nK}CT^2/Z^2$, and $m\Nm\mathfrak u\le3^{\nK}\Nm\mathfrak h'\le3^{\nK}\prod_v|3b^2-8ac|_v\le3^{\nK}\cdot11^{\nK}C^2T^4/Z^2$. This gives the bound for the original form. After a shear by $0\le j<J_0$, binomial expansion shows that the hypotheses hold with $C$ replaced by $16\cdot5\,CQ^2(1+J_0)^4$ and with $Z=1$, which gives the last assertion.

We now show that most shears avoid primes of large norm. Since $\Nm\mathfrak D_E\le2^{\nK}T^{12}$ (proof of Proposition~\ref{prop:aux36}), at most $D_0$ primes $\fp$ with $\Nm\fp>T^{\eta/2}$ divide $\mathfrak D_E$, once $T$ is large. Let $\fp$ be such a prime, and let $p$ be the rational prime below it; then $p\ge\Nm\fp^{1/\nK}>T^{\eta/(2\nK)}$, and we take $T$ so large that this exceeds $\max(J_0,5)$ and $\Nm\fp$ exceeds the norms of $\fg$ and $\fb$. Then $\fp\nmid6\fg\fb$, the integers $0\le j<J_0$ are distinct modulo $\fp$, and $f$ is primitive at $\fp$. If $\fp$ divides the ideal $\fm$ of the shear by $j$, then by the argument above $\fp$ divides its first two coefficients, which are $f(1,j)$ and $\partial_yf(1,j)$. The polynomial $f(1,t)$ modulo $\fp$ has the coefficients of $f$, so it is nonzero by primitivity; it has degree at most four, and hence at most two distinct multiple roots in $k_\fp$. Each such prime therefore spoils at most two shears, which proves the assertion about shears.

Finally, we prove injectivity. If two forms give equal values of $x_0$, the identity $F_E(x_0)=R_0^2/(4096a^3)$ shows that the ratio of their leading coefficients is a square in $K^\times$. The substitution $x\mapsto x-by/(4a)$ gives the coefficients $(a,0,-H_0/(8a),R_0/(8a^2),(I-H_0^2/(64a^2))/(12a))$. The twisted diagonal change $f\mapsto t^{-2} f(tx,y)$ with $t\in K^\times$ scales $(a,H_0,R_0)$ by $(t^2,t^2,t^3)$. We choose $t$ to match the leading coefficients, with the sign chosen to match $R_0$; then all the depressed coefficients agree.
\end{proof}

When $K=\mathbb Q$ and $\fg=\fb=\mathbb Z$, the ideals are generated by the integers $n,u,m,\ell,r$ of the classical construction, $\Nm\mathfrak u=|u|$, and $U$ is the upper dyadic rounding of $\max(r,\sqrt{|u|/\ell}/T)$.

\section{Hermitian nets and their integral orbits}\label{sec:nets}

In this section we represent pairs of Selmer elements by integral orbits of Hermitian nets over quadratic extensions of $K$. By Section~\ref{sec:family}, the main theorem reduces to counting Selmer elements of exact order six, and Section~\ref{sec:quartics} represents the $2$-component of such an element by an integral binary quartic form. In Section~\ref{sec:aux1} we represent the $3$-component by a Hermitian net: a line of $3\times3$ Hermitian matrices of linear forms over the quadratic algebra attached to the quartic, whose determinant is a plane model of the corresponding $3$-covering. We impose local integrality tests on these nets at every prime of $K$, show that every rational orbit passes them, and prove an exact weighted orbit identity, Theorem~\ref{res:I0:theorem:9}. In it the class number of the quadratic algebra appears, but neither the class number nor the units of $K$; this identity is the starting point for the lattice-point counts of the later sections. The last two subsections connect Hermitian nets with the ternary cubic forms of Section~\ref{sec:cubics}. Section~\ref{sec:aux23} shows that each projective equivalence class of plane cubics arises from at most six $3$-Selmer classes, and Section~\ref{sec:aux24} shows that the determinant of a Hermitian net, suitably normalized, is an integral ternary cubic form with the invariants of the curve and with controlled reduced shape.

\subsection{Determinantal representations and integral local charts}\label{sec:aux1}

We now construct the objects that represent Selmer elements of exact order six, together with the local tests that make them integral. The construction has two halves. A nonzero $2$-Selmer element is recorded by an element $x_0\in K$ obtained from an integral binary quartic form, and $x_0$ determines a point over a quadratic algebra (Lemma~\ref{res:I0:lemma:1}). A nonzero $3$-Selmer element is then represented by a Hermitian net whose kernel maps are determined by that point (Lemma~\ref{res:I0:lemma:2}). We show that every such net passes our local tests at every prime of $K$, compute the local and global multiplicities of the integral orbits, and combine everything in Theorem~\ref{res:I0:theorem:9}.

We use the following conventions throughout this section. We allow the split quadratic algebra $K\times K$ and order its two factors; its norm and involution are the product and the interchange of the factors. For a quadratic field the norm is the field norm $\operatorname{Nm}=\operatorname{N}_{F/K}$ and the involution is the nontrivial automorphism over $K$. Two lattices in a space are homothetic if one is a multiple of the other by a scalar of the base field (in the paired space, by a scalar of the quadratic algebra). We fix a curve $E=E_{A,B}$ by its $\fg$-minimal model in the fundamental set $\mathcal F$ of Section~\ref{sec:aux5}, write $\Delta=-4A^3-27B^2$, $\mathfrak D_E=\Delta\fg^{-12}$ and $Y=H(E)^{1/12}$; $O$ is the origin of $E$, and $[Q]$ is the divisor of a point $Q$. A degree-three system of sum $Q$ is the complete linear system of $2[O]+[Q]$. A three-mark is given by the Galois cocycle of a geometric flex, with the Jacobian identified with $E$.

\subsubsection{Assignment, including exceptions}

We begin with the $2$-Selmer component. The next lemma attaches to each nonzero $2$-Selmer element an element $x_0\in K$, and hence a point over a quadratic algebra, with explicit bounds on the attached ideals.

\begin{lemma}\label{res:I0:lemma:1}
For each curve the number of Selmer elements of exact order six is $(s_2-1)(s_3-1)$. Moreover, one can choose exactly $s_2-1$ distinct elements $x_0\in K$, one for each nonzero $2$-Selmer element, together with $k\in K^\times$ and $y_1\in K^\times$, such that
\begin{equation}
x_0^3+Ax_0+B=k\,y_1^2,\qquad (x_0)\fg^{-2}=\mathfrak u\fn^{-1},\qquad (x_0^3+Ax_0+B)\fg^{-6}\fn^3=\fm\mathfrak v^2,\qquad \fm\mid6\mathfrak D_E,
\label{eq:I0:1}
\end{equation}
where $\mathfrak u,\fn$ are coprime integral ideals (with $\mathfrak u=0$, $\fn=\OK$ if $x_0=0$), $\fm$ is squarefree and coprime to $\fn$, and $\mathfrak v$ is integral. On $E(K)[2]=0$ the choice can be made with $\Nm\fm\Nm\fn\ll_KY^2$ and $\Nm\fm\Nm\mathfrak u\ll_KY^4$. Curves with nontrivial $K$-rational two-torsion are kept, but for them these two bounds are not needed. Write $\fn=\fl\fr^2$ with $\fl$ squarefree, and put $\fk=\fm\fl$ and $\mathfrak h=\fl\fr$. Then $\fk$ is squarefree, and $k$ may be chosen with $(k)=\fk\mathfrak c^{-2}$ for an ideal $\mathfrak c$ from the fixed set of representatives of Lemma~\ref{lem:K-balanced}. The case $k\in K^{\times2}$ is allowed.
\end{lemma}

\begin{proof}
The proof has three parts. First we split elements of order six into their components. Next we choose integral quartic representatives of the nonzero $2$-Selmer elements. Finally we extract $x_0$ from each representative and check its properties.

The map $Q\mapsto(3Q,2Q)$ identifies $E[6]$ with $E[2]\oplus E[3]$, and it takes the Kummer coboundary of a sixth part of a point to the coboundaries of its halves and thirds. By the Chinese remainder theorem the two local quotients are attained simultaneously, at every place of $K$. An element has order six exactly when both components are nonzero; there is no division by two.

For the $2$-component we use the parametrization of Bhargava, Shankar and Wang \cite[Theorem~5.2]{BSW2}: the elements of $\operatorname{Sel}_2(E/K)$ correspond to the locally soluble $\mathrm{PGL}_2(K)$-orbits of binary quartic forms over $K$ with invariants $(-48A,-1728B)$, under the action $f\mapsto(\det\gamma)^{-2}f((x,y)\gamma)$, and the identity corresponds to the orbit of forms with a linear factor over $K$. Every locally soluble orbit meets one of the lattices $V_{\fg,\fb}$ of \eqref{eq:k:Vgb}. Indeed, at each prime $\fp$ the orbit contains a form that is integral at $\fp$ after the rescaling to the $\fp$-minimal model of Lemma~\ref{k:lem:models}; this is the local minimisation statement verified in \cite[\S5.1, AXIOM: Local Weights, Condition~3]{BSW2}, which rests on the minimisation theorem of Cremona, Fisher and Stoll \cite[Theorem~3.4]{CFSmin} over the local field $K_\fp$. At almost every $\fp$ the given form is already integral. The local lattices $\gamma_\fp\mathcal O_\fp^2$ glue to a projective $\OK$-module $M\subset K^2$ of rank two, isomorphic to $\OK\oplus\fb'$ for an ideal $\fb'$, and in a $K$-basis adapted to this decomposition the form lies in $V_{\fg,\fb'}$; replacing $\fb'$ by its representative modulo $2\Cl(K)$ by a further element of $\mathrm{PGL}_2(K)$, the form lies in some $V_{\fg,\fb}$.

We choose one integral representative for each nonidentity rational orbit, not one for each integral equivalence class, in the following way. Let $\Gamma_\fb\subset\mathrm{PGL}_2(K)$ be the stabilizer of $V_{\fg,\fb}$; it contains the image of $\mathrm{SL}(\OK\oplus\fb)$ with finite index. At each archimedean place $v$ the forms over $K_v$ with invariants $(-48A,-1728B)$ and nonzero discriminant form finitely many $\mathrm{PGL}_2(K_v)$-orbits (one if $v$ is complex, and those described by Bhargava and Shankar \cite[\S2.1]{BS2} if $v$ is real), and each orbit contains a form $\lambda_vf_v$, where $f_v$ runs over a fixed compact set of forms whose invariants have invariant height one and $|\lambda_v|^6\asymp\max(|I|^3,J^2/4)$ in the usual absolute value. Since the invariant height is a fixed multiple of $\max(|4A^3|,27B^2)$ and the model lies in $\mathcal F$, we have $|\lambda_v|\asymp_K(\Nm\fg\, Y)^{2/\nK}$ by \eqref{eq:k:balanced-height}. By Lemma~\ref{lem:K-siegel}, $\mathrm{PGL}_2(\Kinf)$ is covered by finitely many translates $\Gamma_\fb\xi_i\,\omega A_cK_\infty$ of a Siegel set, where $\xi_i\in\mathrm{PGL}_2(K)$ runs over a fixed finite set, $\omega$ is compact, $K_\infty$ is a maximal compact subgroup, and $A_c$ consists of the balanced elements $\operatorname{diag}(t^{-1},t)$, $t\ge c$, acting by the same real $t$ at every archimedean place. We choose the representative $f$ in the $\Gamma_\fb$-orbit whose archimedean component lies in $\xi_i\omega A_cK_\infty\cdot(\lambda_vf_v)_v$, and break ties by a fixed measurable fundamental set inside this finite union. The diagonal element $\operatorname{diag}(t^{-1},t)$ multiplies the coefficients $a,b,c,e,g$ by $t^{-4},t^{-2},1,t^2,t^4$. Hence, with $Z=t^{2\nK}\ge c^{2\nK}$, the coefficients satisfy the archimedean bounds of Proposition~\ref{prop:aux18} with $T$ replaced by $Y$ and $C\ll_K1$, after absorbing the fixed elements $\xi_i$ into the constant and into the fixed lattices $\xi_i^{-1}V_{\fg,\fb}$, which lie between fixed multiples of $V_{\fg,\fb}$.

We now extract $x_0$. Put $H_0=3b^2-8ac$ and $R_0=b^3-4abc+8a^2e$. Depressing by $x\mapsto x-by/(4a)$ turns the last three coefficients into $-H_0/(8a)$, $R_0/(8a^2)$ and $(I-H_0^2/(64a^2))/(12a)$, where $I=12ag-3be+c^2$. Substituting these into $J=72acg+9bce-27ae^2-27gb^2-2c^3$ gives $H_0^3-48a^2IH_0-64a^3J=27R_0^2$. Thus
\begin{equation}
x_0=H_0/(48a),\qquad x_0^3+Ax_0+B=R_0^2/(4096a^3).\label{eq:I0:2}
\end{equation}
If $R_0=0$, which is only possible on the exception $E(K)[2]\ne0$, we first replace $f$ by $f(x,tx+y)$ for the least nonnegative integer $t$ giving nonzero $R_0$, and recompute. Such $t$ exists: with $q(t)=f(1,t)$ the new $H_0$ is $3q'^2-4qq''$, and its ratio to $48q$ has a pole at each simple root of $q$. Here $q$ has degree four and distinct roots, because $f$ has no linear factor over $K$ and is nonsingular. Thus only finitely many $t$ give a root of the cubic in \eqref{eq:I0:2}.

Distinct marks give distinct elements $x_0$. Indeed, if two of them agree, \eqref{eq:I0:2} shows that the ratio of the leading coefficients is a square in $K^\times$. On depressed forms, $z^{-2}f(zx,y)$ with $z\in K^\times$ scales $a,H_0,R_0$ by $z^2,z^2,z^3$. Matching $a$ and then choosing the sign of $z$ to match $R_0$ makes the displayed depressed coefficients agree.

The ideals $\mathfrak u,\fn,\fm,\mathfrak v$ and their properties, including $\fm\mid6\mathfrak D_E$, coprimality of $\fm$ and $\fn$, and the fact that $\fk=\fm\fl$ is the squarefree part of $(a)$, are given by Proposition~\ref{prop:aux18} and its proof; the hypothesis that $F_E$ has no root in $K$ is used there only to ensure $R_0\ne0$, which we have arranged in all cases. Off the exception the archimedean bounds above and Proposition~\ref{prop:aux18} give $\Nm\fm\Nm\fn\le144^{\nK}\Nm a/\Nm(\fg\fb)^2\ll_KY^2$ and $\Nm\fm\Nm\mathfrak u\le33^{\nK}\prod_v|H_0|_v/\Nm(\fg^4\fb^2)\ll_KY^4$. Finally, since $(a)=\fk\cdot\mathfrak c_0^2$ for a fractional ideal $\mathfrak c_0$, Lemma~\ref{lem:K-balanced} gives $\mathfrak c_0^{-1}=\alpha\mathfrak c^{-1}$ with $\alpha\in K^\times$ and $\mathfrak c$ a fixed representative, and $k=a\alpha^2$ satisfies $(k)=\fk\mathfrak c^{-2}$ and has the square class of $a$, hence of $x_0^3+Ax_0+B$; this defines $y_1$. In particular $k$ is a square exactly when the selected base point lifts to $E(K)$.
\end{proof}

For every selected $x_0$ we use the quadratic algebra and the point
\begin{equation}
F=K[\theta]/(\theta^2-k),\quad \bar\theta=-\theta,\qquad P=(a,b)=\left(x_0,\ y_1\theta\right)\in E(F).\label{eq:I0:3}
\end{equation}
From now on $a,b$ denote these point coordinates rather than quartic coefficients. Then $\bar P=-P$, and $b$ is invertible in $F$. For $k\in K^{\times2}$ we identify $F$ with $K\times K$ and take $\theta=(\sqrt k,-\sqrt k)$. We never quotient by the involution of $F$. We write $\OF$ for the integral closure of $\OK$ in $F$ (equal to $\OK\times\OK$ in the split case), $h_F=\#\Cl(\OF)$ (equal to $h_K^2$ in the split case), and $\mathfrak P_\fl$ for the $\OF$-ideal with $\mathfrak P_\fl^2=\fl\OF$, which exists because every prime of $\fl$ divides $\fk$ to the first power and hence ramifies in $F$ (Lemma~\ref{lem:K-quadratic}); in the split case $\fl=\OK$.

We also fix local normalizations. At a prime $\fp$ put $g=v_\fp(\fg)$ and replace $(A,B,a,b)$ by $(\pi_\fp^{-4g}A,\pi_\fp^{-6g}B,\pi_\fp^{-2g}a,\pi_\fp^{-3g}b)$; this is an isomorphism of curves over $K_\fp$ onto the $\fp$-minimal short model of Lemma~\ref{k:lem:models}, and we write $\omega_{E,\fp}=dx/(2y)$ for the invariant differential of that model. Choose $k_\fp\in kK_\fp^{\times2}$ with $v_\fp(k_\fp)=v_\fp(\fk)\in\{0,1\}$ and $\theta_\fp\in F_\fp=F\otimes_KK_\fp$ with $\theta_\fp^2=k_\fp$ and $\theta_\fp\in K_\fp^\times\theta$; choose $\lambda_\fp\in K_\fp$ generating $\fl\mathcal O_\fp$, and put
\begin{equation*}
\rho=\rho_\fp=\theta_\fp/\lambda_\fp .
\end{equation*}
Then $\rho\mathcal O_{F,\fp}$ is $\mathfrak P_\fl^{-1}\mathcal O_{F,\fp}$ if $\fp\mid\fl$, the prime of $F$ above $\fp$ if $\fp\mid\fm$, and $\mathcal O_{F,\fp}$ otherwise; and $\rho$ is determined up to a factor in $\mathcal O_\fp^\times$. In the local model, $(\eta^2a,\eta^3b)$ is integral for any generator $\eta$ of $\mathfrak h\mathcal O_\fp$; when $\fp\mid\fn$, $v_\fp(a)=-v_\fp(\fn)$ and $v_\fp(b)=-\frac32v_\fp(\fn)$ in each factor of $F_\fp$.

\subsubsection{Rational objects and their stabilizers}

We now turn to the $3$-component. The next lemma describes the Hermitian nets attached to the point $P$ and shows that their rational orbits are in bijection with the nonzero three-marks.

\begin{lemma}\label{res:I0:lemma:2}
Fix $E$ and the data \eqref{eq:I0:3}. Consider lines of Hermitian matrices $M(X)$ of linear forms on a three-dimensional $K$-vector space, with paired variables in a free $F$-module of rank three. In bases the action is
\begin{equation}
M(X)\longmapsto c\bar H^{t} M(GX)H,\qquad c\in K^\times,\ G\in\mathrm{GL}_3(K),\ H\in\mathrm{GL}_3(F).
\label{eq:I0:4}
\end{equation}
We require that the first determinant curve $C$ be smooth and everywhere locally soluble, with an identification $\iota:\operatorname{Pic}^0 C\simeq E$ over $K$. Write $\mathcal L$ for its plane bundle. We require that the right and left kernel maps be complete plane systems whose bundle differences from $\mathcal L$ are equal under $\iota$ to $P$ and $-P$, respectively, and that there be no $K$-rational flex. Isomorphisms preserve $\iota$. Then the rational orbits are in bijection with the nonzero three-marks, and the effective projective automorphism group has order $\#E(K)[3]$.
\end{lemma}

\begin{proof}
The proof has three steps. First we recall the descent argument, which specifies the markings. Next we show that the three plane systems descend. Finally we write down an explicit matrix in the geometric flex frame and show that the line of relations it spans is unique; this gives the Hermitian generator.

Over an algebraic closure $\overline K$, choose a flex as origin and use $\iota$ to identify the curve with $E$; the plane system becomes $3[O]$. Changing the flex is translation by $E[3]$, so the Galois differences give a class in $H^1(K,E[3])$. Conversely, twisting this marked plane pair by translations gives the inverse construction (changing the cocycle by a coboundary changes the frame). Here we use that automorphisms inducing the identity on the Jacobian are translations, and that, by the divisor sum criterion, a translation preserves the plane system exactly when it is killed by three. A point over $K_v$ exists exactly when the translation cocycle is a coboundary in $E$, that is, when the class lies in the local Kummer image of the multiplication-by-three sequence. A $K$-rational flex exists exactly when the class is zero. The archimedean conditions cause no loss: at a real place restriction-corestriction shows that positive-degree Galois cohomology over $\mathbb R$ is killed by two, and here it is also killed by three; at a complex place it vanishes.

Next we show that the plane systems descend. The invariant degree-three classes on the twisted curve that we need are $\mathcal L$ over $K$ and $\mathcal L\pm P$ (in additive Picard notation) over each field factor of $F$. We claim that they are represented by actual bundles. Choose geometric bundle comparison maps for an invariant class. Their failure to satisfy the cocycle law is scalar, and it defines a Brauer class of the field of definition, which is $K$ or a field factor of $F$. At any completion, a point allows us to normalize the comparison to the identity on its trivialized fiber, which kills this obstruction. Since local points persist over all these completions, the Brauer--Hasse--Noether theorem (injectivity of $\operatorname{Br}L\to\prod_w\operatorname{Br}L_w$ for a number field $L$; see the global Brauer sequence in Neukirch, Schmidt and Wingberg~\cite[Chapter~VIII, \S1]{NSW}) shows that the obstruction vanishes. Correcting the scalars then gives descent of the bundle.

The descended data are effective. To see this, work over a finite Galois extension containing the comparison data. The tensor product of the conjugates of a very ample bundle carries a compatible action permuting the factors, and so it embeds the twist in a projective space with a semilinear action. On any finite-dimensional semilinear space the fixed vectors span: as the field element $\alpha$ varies, the invariant sums $\sum_\sigma\sigma(\alpha v)$ span $v$, by linear independence of the distinct field embeddings. In a basis chosen among fixed vectors, every fixed vector has invariant coordinates. We apply this to the ambient space, to the defining homogeneous ideal in each degree, and, after the scalar correction, to the spaces of sections of the three bundles. The facts about elliptic curves used here are Riemann--Roch and the identification $Q\mapsto[Q]-[O]$ of $E$ with $\operatorname{Pic}^0E$ (Silverman~\cite[II.5 and III.3]{Silverman}): a bundle of positive degree $d$ on a smooth genus-one curve has $d$ sections, and degree three gives an embedding, since imposing any length-two divisor drops the dimension by two.

Finally, in the geometric flex frame the matrix
\begin{equation}
M_0=\begin{pmatrix}x-az&0&y+bz\\0&-z&x\\y-bz&x&ax+(a^2+A)z\end{pmatrix}\label{eq:I0:5}
\end{equation}
realizes these maps. Its determinant is $y^2z-x^3-Axz^2-Bz^3$. Multiplying out shows that the right and left kernels on the affine curve are $(-(y\pm b)/(x-a),x,1)^t$, respectively; their common pole divisors are $2[O]+[\pm P]$. We claim that there is a unique tensor line with these two kernel identities. Among the nine products of a first and a right coordinate, the five $1,x,y,x^2,xy$ have distinct pole orders at $O$, and the additional function with a pole at $P$ gives a sixth dimension, which is the full dimension in degree six. Hence the three independent rows of \eqref{eq:I0:5} span all relations. Any other solution is $DM_0$ with $D$ constant, and the transpose of $D$ must carry each left kernel vector into its own line. The eigenvectors of a nonscalar matrix lie in a finite union of proper subspaces, which cannot contain an irreducible spanning plane curve. This proves uniqueness, even for possibly singular $D$.

Consequently, in conjugate paired bases the relation line descends to $K$ and is stable under conjugate transpose. It therefore has a Hermitian generator, unique up to a scalar in $K^\times$ (take the sum with the adjoint, first multiplying by $\theta$ if needed). This works factor by factor also for the split algebra. Conversely, the systems recover the line, and by completeness every marked plane isomorphism extends uniquely projectively to the paired factors. Since translations commute, the translation automorphisms that descend are exactly those by $E(K)[3]$. This proves the lemma. In particular, we do not count arbitrary choices of the sign of a cubic equation, lifts of projectivities, or the two exchanges of a paired plane.
\end{proof}

Our first local test concerns the scaling of the determinant. We measure it by comparing the residue differential of the determinant cubic with the invariant differential of the local minimal model.

\begin{lemma}\label{res:I0:lemma:3}
Fix a prime $\fp$. In any local bases, give the determinant cubic $f$ its residue differential $\omega_f$ (for example $dx/f_y$ on an affine chart), with a consistent cyclic sign convention. Define the multiplier $\lambda=\lambda_\fp$, up to sign, by $\omega_f=\lambda^{-1}\omega_{E,\fp}$ using $\iota$ (on the torsor we use a geometric translation identification). Under \eqref{eq:I0:4} the multiplier changes by $c^3\det G\operatorname{Nm}\det H$. The local condition we impose is
\begin{equation}
v_\fp(\lambda)=e-f_0,\qquad e=v_\fp(\fr),\quad f_0=v_\fp(\fl).\label{eq:I0:6}
\end{equation}
Relative to the scaled section, this condition says that the valuation is $-2f_0$.
\end{lemma}

\begin{proof}
The homogeneous residue numerator $X_1dX_2\wedge dX_3+\text{cyclic}$ transforms by $\det G$, and the determinant polynomial changes by substitution and by the factor $c^3\operatorname{Nm}\det H$. This gives the transformation rule. Translation preserves the invariant differential, so the ratio descends. Let $\eta$ generate $\mathfrak h\mathcal O_\fp$. The section on the $\eta$-scaled equation $y^2=x^3+\eta^4Ax+\eta^6B$ pulls back its differential to $\eta^{-1}\omega_{E,\fp}$; subtracting $v_\fp(\eta)=e+f_0$ from \eqref{eq:I0:6} gives $-2f_0$.
\end{proof}

\subsubsection{The full local population}
\label{subsec:local-population}

We now state the remaining local tests and show that every Hermitian net of Lemma~\ref{res:I0:lemma:2} passes all of them at every prime of $K$, after a suitable change of bases.

Fix a prime $\fp$ of $K$, with uniformizer $\pi$ and valuation $v=v_\fp$, and put $B_\fp=F\otimes_KK_\fp$ and $\mathcal O=\OF\otimes_{\OK}\mathcal O_\fp$; we use the local normalizations fixed after \eqref{eq:I0:3}. Valuations on the field factors of $B_\fp$ are normalized to extend $v$. The coefficient lattice $\mathcal H$ consists of the Hermitian matrices with diagonal entries in $\mathcal O_\fp$ and upper entries in $\mathcal O+\rho\mathcal O=(\mathfrak P_\fl^{-1})\mathcal O$. Our tests are \eqref{eq:I0:6}, membership of each slice in $\mathcal H$, and, if $e>0$, congruence modulo $\pi^e\mathcal H$ to
\begin{equation}
t\rho\det(X,CU,\bar C V),\qquad t\in\mathcal O_\fp^\times,\quad C\in\mathrm{GL}_3(\mathcal O),\label{eq:I0:7}
\end{equation}
where the tensor is evaluated as $V^t M(X)U$. The tests do not depend on the choices of $\pi$, $\theta_\fp$ and $\lambda_\fp$, which change $\rho$ by a unit of $\mathcal O_\fp$. They are stable under integral changes of all bases and under multiplication by an element of $\mathcal O_\fp^\times$. Indeed, $\operatorname{Tr}(\rho\mathcal O)\subseteq\mathcal O_\fp$, since $\rho\mathcal O$ is contained in the inverse different of $\mathcal O$ over $\mathcal O_\fp$ when $\fp\mid\fl$ and in $\mathcal O$ otherwise, and the off-diagonal terms contributing to a diagonal entry come in trace pairs. For the first substitution we use $\det(GX,CU,\bar CV)=\det G\det(X,G^{-1}CU,G^{-1}\bar C V)$. At $\fp\mid\fn$ one has $v(\rho)=-f_0/2$ in every factor, $\mathcal O+\rho\mathcal O=\rho\mathcal O$ and $\rho\mathcal O\cap K_\fp=\mathcal O_\fp$; thus the congruence can equivalently be checked coefficientwise after division by $\rho$, including at the primes above $2$. These facts hold also in the split case.

Locally we identify the torsor with $E$ using any local point. Then the first system has sum some $Q\in E(K_\fp)$, and the other two have sums $Q+P$ and $Q-P$. Changing the origin by $R'\in E(K_\fp)$ changes $Q$ by $-3R'$. We can therefore avoid $Q=O$ and $x(Q)=a$ whenever necessary, because multiplication by three has infinite image (each geometric fiber is finite, and a local parameter at $O$ gives infinitely many points). Below we also allow $Q=O$. No condition is imposed on the component of $Q$. The next three lemmas construct passing bases in all cases: Lemma~\ref{res:I0:lemma:4} treats integral $Q$, Lemma~\ref{res:I0:lemma:5} treats the origin and, when $P$ is integral, nonintegral $Q$, and Lemma~\ref{res:I0:lemma:6} treats the remaining case, in which $Q$ reduces to the origin and $P$ is nonintegral.

\begin{lemma}\label{res:I0:lemma:4}
Suppose $Q=(R,S)$ with $R,S\in\mathcal O_\fp$ and $R\ne a$. Then the line with the three indicated systems admits all the tests \eqref{eq:I0:6}--\eqref{eq:I0:7}, whether or not $P$ is integral.
\end{lemma}

\begin{proof}
We first write down a matrix for the line, and then change bases to meet the tests, separately for $\fp\nmid\fn$ and for $\fp\mid\fn$.

Use the first coordinates $X=x-R$, $Y=(y+S)/(x-R)$, $Z=1$, and put $D=a-R$. The cubic is
\begin{equation*}
g=XY^2-2SYZ^2-X^2Z-3RXZ^2-(3R^2+A)Z^3=0.
\end{equation*}
By their poles, the three functions span the system of sum $Q$ (if $S=0$, the local orders of $y,x-R$ at $Q$ are one and two). The differential $dX/g_Y$ is $dx/(2y)$. We use the matrix
\begin{equation}
M=\begin{pmatrix}
 D(X+(2R+a)Z)&-(S+b)Z&-Y\\
 -(S-b)Z&X&Z\\ -Y&Z&Z/D
 \end{pmatrix}.\label{eq:I0:8}
\end{equation}
Its determinant is $-g$, by the identity $(b^2-S^2)/D=a^2+aR+R^2+A$. With $\mu'=(y+b)/(x-a)$ the right kernel is $(1,Y-\mu',D\mu')^t$: the last two rows vanish by definition, and the determinant is zero (the bottom minor $X/D-Z$ is generically nonzero). The functions in this kernel span the system $[O]+[Q]+[P]$, by their simple poles at $Q$, $P$ and $O$. Conjugation gives the other system. Hence Lemma~\ref{res:I0:lemma:2} identifies the line.

Suppose first that $a$ is integral; then so is $b$. Set $t_0=v(D)\ge0$. In the split case, choose $z_0\in\mathcal O$ of norm valuation $t_0$ with $\bar z_0\mid S+b$. This is possible by distributing $t_0$ between the two valuations, whose sum is at least $t_0$ by the norm identity. In a ramified field, or in an unramified field with $t_0$ even, take $z_0$ with $v(z_0)=t_0/2$; again $v(S+b)\ge t_0/2$. Apply $H=\operatorname{diag}(1/z_0,1,\bar z_0)$. The $11$ and $33$ entries are multiplied by inverse norms and by norms, respectively, the $12$ entry is divided by $\bar z_0$, the $13$ entry is unchanged, and the $23$ entry is multiplied by $\bar z_0$. Thus the entries are integral, and the multiplier valuation remains zero.

In an unramified field with $t_0=2j+1$ we use instead
\begin{equation*}
H=\operatorname{diag}(\pi^{-j},1,\pi^{j+1}),\qquad G=\operatorname{diag}(1,\pi^{-1},\pi^{-1}).
\end{equation*}
The coefficient valuations in the $11$ entry are at least $1,0$ for $X,Z$; in the $12$ entry they are at least $v(S+b)-j-1\ge0$; and in the $13,22,23,33$ entries they are $0,0,j,0$. The determinant changes cancel. In this case and in the preceding one, $\fp\nmid\fn$, so the congruence test is void.

Now suppose $\fp\mid\fn$, and put $s=e+f_0/2>0$; then $v(a)=-2s$, $v(b)=-3s$ and $v(D)=-2s$. First add $(S-b)$ times column three to column one, always performing the conjugate row operation as well. This gives
\begin{equation}
N=\begin{pmatrix}
 DX-2SY-(3R^2+A)Z&0&-Y+(S+b)Z/D\\
 0&X&Z\\ -Y+(S-b)Z/D&Z&Z/D
 \end{pmatrix}.\label{eq:I0:9}
\end{equation}
Put $\mu=b/D$ and let $\varrho\in K_\fp$ generate $\fr\mathcal O_\fp$. Add $\mu$ times column two to column one, multiply column three by $\mu$, and scale the whole matrix by $\varrho$. The three upper entries become
\begin{equation*}
\varrho\mu(-X,\ -Y+SZ/D,\ Z),
\end{equation*}
and the diagonal entries become $\varrho$ times
\begin{equation*}
(D-\mu^2)X-2SY-(3R^2+A)Z,\qquad X,\qquad -\mu^2Z/D.
\end{equation*}
These diagonal expressions are integral before multiplication by $\varrho$, since $D^3-b^2=-3Ra^2+(3R^2-A)a-R^3-B$ has valuation at least $-4s$. Moreover $\varrho\mu/\rho$ lies in $K_\fp$ (both $\mu$ and $\rho$ lie in $K_\fp^\times\theta$) and is a unit, since $v(\varrho\mu/\rho)=e-s+f_0/2=0$. Dividing the upper entries by $\rho$ gives an invertible integral linear change of the three variables over $\mathcal O_\fp$, and the lower entries, after the same division, are their negatives. By the first substitution rule this gives \eqref{eq:I0:7}, while $3e-2s=e-f_0$ gives \eqref{eq:I0:6}.
\end{proof}

The next lemma treats the origin, and nonintegral points $Q$ when $P$ is integral.

\begin{lemma}\label{res:I0:lemma:5}
If $Q=O$, the tests hold for any $P$. If $Q=(R,S)$ with $v(R)<0$ and $P$ is integral, the tests also hold.
\end{lemma}

\begin{proof}
For $Q=O$ and integral $P$ we use \eqref{eq:I0:5}. For $Q=O$ and nonintegral $P$, put $c'=b/a$ and take the paired columns $(1,c',0)^t,(0,1,0)^t,(c',0,1)^t$ in \eqref{eq:I0:5}. Before further scaling, the diagonal entries are
\begin{equation*}
x+(c'^2-a)z,\quad -z,\quad (a-c'^2)x-(B/a)z,
\end{equation*}
and the upper entries are $-c'z,y,x$. Multiply column three by $c'$, with the conjugate row operation, and scale the matrix by $\varrho$. Since $c'^2-a=A/a+B/a^2$, the diagonal entries lie in $\varrho\,\mathcal O_\fp[x,y,z]$, the upper entries are $\varrho c'(-z,y,x)$, and $v(c')=-s$ with $s=e+f_0/2$. The checks are now the same as in the proof of Lemma~\ref{res:I0:lemma:4}.

For nonintegral $Q$ put $j=S/R$, so that $j^2=R+A/R+B/R^2$ and $v(j^2)=v(R)<0$. We use \eqref{eq:I0:9}, which is an identity over $K_\fp$ requiring no integrality assumptions. Substitute
\begin{equation*}
X=x-Rz,\quad Y=(-W-Sz-jx)/R,\quad Z=z,
\end{equation*}
and take as new paired columns $e_1-j(e_2+Re_3)$, $e_2/j$, $e_2+Re_3$, in terms of the standard basis vectors. The multiplier changes by $(-1/R)(R/j)^2$, a unit. The upper entries are $-x$, $W+Rbz/D$ and $x/j$, and the diagonal entries are
\begin{equation*}
(D+j^2)x+\left(A+2B/R-aR(1+j^2/D)\right)z,\quad
 (x-Rz)/j^2,\quad x+aRz/D.
\end{equation*}
To check this, note that the intermediate third diagonal entry is $x+aRz/D$, and that subtracting $j$ times that column cancels the term $jx$ in the first-to-third entry. Since $D+j^2=a+A/R+B/R^2$ and $R/D$ is a unit, all entries are integral.
\end{proof}

It remains to treat the case in which $\fp$ divides $\fn$ and both $P$ and $Q$ reduce to the origin. Here no explicit matrix is available, and we construct the generator by integral linear algebra.

\begin{lemma}\label{res:I0:lemma:6}
Suppose $\fp\mid\fn$ and $Q$ reduces to $O$ on the $\fp$-minimal short model. Then the tests also hold for such $Q$.
\end{lemma}

\begin{proof}
The proof has four steps. We first recall the facts about the formal group that we need and reduce to residue characteristic different from two. Next we construct plane frames with prescribed sums and compute the first cubic. Then we construct an integral skew-Hermitian generator congruent to the standard alternating tensor and show that its determinant has the correct valuation. Finally we multiply by $\rho$ to obtain a Hermitian generator that passes the tests.

We use the formal group of the integral Weierstrass equation at its smooth origin. The facts we need are the following (Silverman~\cite[IV \S\S1--3, VII \S2]{Silverman}, valid over any complete discrete valuation ring): $t=-x/y$ identifies the points reducing to $O$ with the maximal ideal; addition is a power series over the valuation ring beginning with $t_1+t_2$, with higher terms divisible by $t_1t_2$; and multiplication by an integer that is a unit at $\fp$ is invertible there, by power-series inversion. These statements use only the smooth neighborhood of $O$, and no minimality of the model is needed. Thus at a prime $\fp\mid2$ the integer $3$ is a unit, and we may take $Q=O$ by changing the origin by a formal point $R'$ with $3R'=Q$, and apply Lemma~\ref{res:I0:lemma:5}. We may therefore assume that the residue characteristic of $\fp$ is odd.

For a formal point $T'$ write $u_{T'}=1/x(T')$ and $v_{T'}=y(T')/x(T')^2$ (both vanish at $O$). Then $v_{T'}^2=u_{T'}+A u_{T'}^3+B u_{T'}^4$ and $u_{T'}=-t_{T'} v_{T'}$. In particular, solving $u=t^2(1+Au^2+Bu^3)$ shows that $u_{T'}=t_{T'}^2+\cdots$ and $v_{T'}=-t_{T'}+\cdots$ integrally. We use the plane frame
\begin{equation}
X_{T'}=(1,x,W_{T'})^t,\qquad W_{T'}=\frac{y+v_{T'} x^2}{1-u_{T'} x}.\label{eq:I0:10}
\end{equation}
For $T'=(R,S)$ this is the frame $W=-RY-S-(S/R)x$ of the proof of Lemma~\ref{res:I0:lemma:5}, with $Y=(y+S)/(x-R)$, so this frame has sum $T'$; at $O$ it is the ordinary frame. For $T'=Q$ the first cubic is the homogenization of
\begin{equation*}
g_Q=(1-u_Qx)W^2-2v_Qx^2 W+
 \frac{v_Q^2 x^4-x^3-Ax-B}{1-u_Qx}.
\end{equation*}
The quotient is a polynomial with integral coefficients: from the constant term up, its coefficients are $-B$, $-A-Bu_Q$, $-Au_Q-Bu_Q^2$, $-1-Au_Q^2-Bu_Q^3$. The $W$ derivative on the curve is $2y$. Hence this primitive equation has unit multiplier. It reduces to the original cubic, which is geometrically integral even in bad reduction, since in odd characteristic a monic cubic polynomial cannot be a square.

Next we construct the generator. Take the three frames $X_Q,X_{Q+P},X_{Q-P}$ and impose the simultaneous right and left kernel equations of Lemma~\ref{res:I0:lemma:2}. We work in each field factor of $B_\fp$, with valuation ring $\mathcal R$, uniformizer $\varpi$, and $\delta=t_P$ of valuation $s=e+f_0/2$. Clearing the denominators in \eqref{eq:I0:10} and comparing polynomial coefficients of $1,y$ after substituting $y^2=x^3+Ax+B$, we obtain linear equations in $27$ entries over $\mathcal R$. Modulo $\delta$ all three frames coincide, and the determinant tensor $\mathcal A(X)$ (the cross product matrix, $\mathcal A(X)U=X\times U$) solves the equations there. Modulo $\varpi$ the space of solutions is one-dimensional. Indeed, each row and each column of a solution gives a quadratic vanishing on the reduced first cubic, hence the zero polynomial, since the cubic is integral of degree three. By polarization the tensor is then alternating in the first slot and each other slot, so it is a multiple of $\mathcal A$. By Lemma~\ref{res:I0:lemma:2} the equations have rank $26$ generically, and by this reduction they have a unit minor of size $26$. Solving on that minor yields an integral generator congruent to $\mathcal A$ modulo $\delta$ (normalize a nonzero alternating coordinate). Combine the factors and replace the generator $\mathcal T$ by $(\mathcal T-\bar{\mathcal T}^t)/2$, which is legitimate since $2$ is a unit. Paired conjugacy preserves the line and the congruence, so this is a skew-Hermitian generator $N$, still congruent to $\mathcal A$ modulo $\delta$ in each factor.

We claim that $\det N$ is $g_Q$ times a scalar of valuation exactly $s$. By the first kernel identity and smoothness in characteristic zero, $\det N$ is a scalar multiple of $g_Q$; divisibility of the scalar by $\delta$ follows from the congruence and primitivity. Write $N=\mathcal A+\delta\mathcal M$ in one factor. Since $\operatorname{adj}(\mathcal A)=XX^t$, the first variation of the determinant modulo $\varpi$, after division by $\delta$, is $X^t\mathcal M(X)X$. On the reduced affine curve put $X=(1,x,y)^t$. By the formal addition law and \eqref{eq:I0:10},
\begin{equation*}
(X_{Q+P}-X_Q)/\delta\equiv (0,0,-x^2)^t=:V\pmod\varpi
\end{equation*}
as rational functions, since the differences of $u,v$ divided by $\delta$ reduce to $0,-1$, respectively. The right kernel identity therefore gives
\begin{equation}
\mathcal M(X)X+\mathcal A(X)V=0 \quad\text{on the reduced curve}.\label{eq:I0:11}
\end{equation}
It remains to show that the first variation does not vanish. If it vanished as a polynomial, the quadratic vector $\mathcal M(X)X$ would equal $\mathcal A(X)L'X$ for a constant matrix $L'$. Indeed, the map from triples of quadratics to cubics given by the dot product with $X$ is surjective, with kernel of dimension $18-10=8$, and the proposed subspace has dimension $9-1=8$, since $X\times L'X=0$ identically forces $L'$ to be scalar, by comparing coefficients. Equation \eqref{eq:I0:11} would then make $L'X+V$ proportional to $X$. The second row gives $(L'X)_2=x(L'X)_1$ on the curve, which forces $(L'X)_1$ to be constant by the independence of $1,x,y,x^2,xy$. The third row would then express $x^2$ in the span of $1,x,y$, which is impossible. The independence follows directly from the quadratic relation for $y$ over the rational function field. This proves the claim.

Finally, we take $M=\rho N$, which is Hermitian. Its multiplier valuation is $s-3f_0/2=e-f_0$. Its diagonal coefficients have valuation at least $s-f_0/2=e$ and lie in $K_\fp$, and its off-diagonal entries lie in $\rho\mathcal O$. Since $s\ge e$, the congruence to $\rho\mathcal A$ holds modulo $\pi^e\mathcal H$. This completes the construction, with no restriction to the smooth component and no local vanishing condition.
\end{proof}

\subsubsection{Exact local and global weights}

By Lemmas~\ref{res:I0:lemma:4}--\ref{res:I0:lemma:6}, every rational orbit has integral representatives at every prime of $K$. We now count them. Lemma~\ref{res:I0:lemma:7} defines the local multiplicity of a rational orbit and shows that it is a positive integer, equal to one at almost every prime, which can be computed by a finite search. Lemma~\ref{res:I0:lemma:8} assembles the local data into a global count of integral orbits. Over $K$ two new phenomena appear: the first lattice need not be free, and a change of the two lattices by ideals can be compensated by a scalar only when a certain ideal is principal. We show that these two effects cancel, so that the class number of $F$ is again the only global factor.

\begin{lemma}\label{res:I0:lemma:7}
Fix a rational object $\mathcal T$ of Lemma~\ref{res:I0:lemma:2}, with any one generator and $K$-bases. For each prime $\fp$ let $\mathscr L_\fp(\mathcal T)$ be the set of pairs of lattices in the first and paired spaces, over $\mathcal O_\fp$ and $\mathcal O$ respectively, up to separate homotheties by $K_\fp^\times$ and $B_\fp^\times$, such that in their bases a scalar multiple of the generator passes the tests of Section~\ref{subsec:local-population}, namely \eqref{eq:I0:6}--\eqref{eq:I0:7} and the lattice test. Define
\begin{equation}
m_\fp(\mathcal T)=\sum_{(L_1,L_2)\ \mathrm{mod\ homothety}}
 \mathbf 1\{\text{tests pass}\}.\label{eq:I0:12}
\end{equation}
These numbers are positive integers that depend only on the local marked line and equal one for almost every prime. They are determined by finite tests with an explicit search bound, given in the proof.
\end{lemma}

\begin{proof}
The proof has three steps. First we show that a basis pair determines the valuation of the scalar, so that the count is well defined, and we note that it is positive. Next we show that the tensor has three smooth determinant cubics, one for each slot. Finally we use the discriminants of these cubics to bound the elementary divisors of any successful change of basis, which reduces the count to a finite search.

A basis pair $G,H$ in \eqref{eq:I0:4} first prescribes a unique valuation for $c$, namely
\begin{equation}
\frac{e-f_0-v(\lambda_\fp(\mathcal T))-v(\det G)-v(\operatorname{Nm}\det H)}{3}.
\label{eq:I0:13}
\end{equation}
If this is not an integer we reject the pair; otherwise we use any $c\in K_\fp^\times$ of that valuation. By the stability properties in Section~\ref{subsec:local-population}, homotheties and unit basis changes have no effect. Lemmas~\ref{res:I0:lemma:4}--\ref{res:I0:lemma:6} prove positivity. We now bound the search, so that no finiteness of a multiplicity has to be assumed.

Over a field factor of $B_\fp$ the tensor has three ordinary ternary determinant cubics, one for each slot, and all three are smooth. Indeed, the zero sets of the latter two are the two kernel images: for a nonzero right vector $U$ the contraction determinant vanishes exactly when $M(X)U=0$ for some projective $X$, which necessarily lies on the first cubic. There the rank is two, since otherwise the gradient of the determinant would vanish. By completeness the image is a plane cubic rather than the whole plane, so its degree-three equation is the contraction determinant up to a scalar. The same applies on the left. For any one slot with variable change $g_i$, taking the other two determinants shows that the transformed determinant is
\begin{equation*}
F_i'=a_i F_i(g_i X),\qquad a_i\det g_i=c^3\det G\operatorname{Nm}\det H.
\end{equation*}
Here the three changes are $G$, $H$ and $\bar H$ over the factor. In the split case we use both paired slots to bound both lattices.

Use the normalized valuation $v'$ of this factor, with integer values, and a uniformizer $\varpi$, and put $b_0=v'(\pi)(e-f_0-v(\lambda_\fp(\mathcal T)))$. Write $F_i=\varpi^{q_i} F_i^0$ with $F_i^0$ primitive integral. For any successful basis, all coefficients of $F_i'$ have valuation at least $-D_0$, where $D_0=3\max(0,-v'(\rho))$, since each term involves three matrix entries. As a concrete discriminant test, let $\mathcal D(F)$ be the homogeneous resultant of the three partial derivatives of $F$, and let $d_i=v'(\mathcal D(F_i^0))\ge0$; this is finite. We use the basic theorem on resultants (see, for example, Gelfand, Kapranov and Zelevinsky~\cite[Chapter~13, \S1]{GKZ}): for three homogeneous quadrics in three variables the resultant is an integral polynomial that vanishes exactly when they have a common geometric projective zero, and invertible changes of variables and of equations multiply it by powers of their determinants. In characteristic zero Euler's identity makes this the singularity test. In particular, by the chain rule, $d_i$ is unchanged by unimodular changes of variables.

Modulo homothety the elementary divisors of $g_i$ have valuations $0,j,l$, $0\le j\le l$. We absorb the left unimodular factor of $g_i$ into $F_i^0$ and undo the right one on the output. Scaling $g_i$ by a homothety is compensated in $a_i$ by the inverse cube. Thus, in the primitive input form after the left change, the coefficient of $X_1^{3-m'-n'}X_2^{m'} X_3^{n'}$ has valuation at least
\begin{equation*}
j+l-m'j-n'l-C_i,\qquad C_i=D_0+|q_i|+|b_0|.
\end{equation*}
If $j>C_i+d_i$, the three coefficients of $X_1^3,X_1^2X_2,X_1^2X_3$ all vanish modulo $\varpi^{d_i+1}$. Setting them equal to zero gives a form that is singular at $(1:0:0)$, which contradicts the valuation of the resultant by polynomial congruence. If $l>2j+C_i+d_i$, all terms free of $X_3$ vanish to that precision. Setting them equal to zero gives a multiple of $X_3$, which is singular over the algebraic closure at an intersection with its quadratic cofactor (or along the repeated line). Thus
\begin{equation}
0\le j\le C_i+d_i,\qquad l\le 3(C_i+d_i).\label{eq:I0:14}
\end{equation}
The statement about elementary divisors is ordinary diagonal reduction over a discrete valuation ring: choose an entry of smallest valuation, use it to clear its row and column, and iterate. For the first lattice over $K_\fp$, the same exponents are multiplied by the ramification index of the factor over $K_\fp$. Consequently, in the relevant factor, with valuation ring $\mathcal R$, we may enumerate the submodules between $\varpi^{3(C_i+d_i)}\mathcal R^3$ and $\mathcal R^3$ that are not contained in $\varpi\mathcal R^3$; for the first lattice we use $\pi$ and divide the exponent by the ramification index, rounding down. This enumerates the normalized homothety classes without repetition. To each class we then apply \eqref{eq:I0:13}, the coefficient lattice test and the congruence test \eqref{eq:I0:7}. At almost every prime the starting generator and all three cubics are integral with unit resultants, $q_i=b_0=D_0=0$, and the starting bases already pass; the bound then forces uniqueness. This proves \eqref{eq:I0:12} without assuming any independence of Selmer localizations.
\end{proof}

We now pass from local lattices to global ones.

\begin{lemma}\label{res:I0:lemma:8}
Let $h_F=\#\Cl(\OF)$ (equal to $h_K^2$ for the split algebra). An integral object consists of a line as in Lemma~\ref{res:I0:lemma:2}, a full $\OK$-lattice $L_1$ in the first space and a full $\OF$-lattice $L_2$ in the paired space, such that, for some generator of the line, the tests are satisfied at every prime of $K$. Two integral objects are identified if a change as in \eqref{eq:I0:4} preserving the markings carries the lattices of one onto those of the other. For an integral orbit $\mathcal B$ let $a(\mathcal B)$ be the number of projective marked automorphisms that admit simultaneous linear lifts preserving the two lattices. Then, for a fixed rational orbit $\mathcal T$, the sum of $\#E(K)[3]/a(\mathcal B)$ over the integral orbits in $\mathcal T$ equals $h_F\prod_\fp m_\fp(\mathcal T)$.
\end{lemma}

\begin{proof}
We count in two stages: first lattice pairs modulo scalars, and then their orbits under the rational stabilizer.

First fix the rational spaces and the line, and let $\mathcal X$ be the set of lattice pairs $(L_1,L_2)$, modulo the scalar groups $K^\times$ and $F^\times$ acting separately, for which some generator passes all tests. The lattices $L_1$ and $L_2$ are projective modules of rank three over $\OK$ and $\OF$, since they are locally free. Map $\mathcal X$ to $\prod_\fp\mathscr L_\fp(\mathcal T)$. We first show that this map is surjective. By Lemma~\ref{res:I0:lemma:7}, a local choice is standard at almost every prime. Lattices representing the local choices there and at the finitely many remaining primes glue by intersection: sandwich them between $N$ times and $1/N$ times the standard lattice for a common integer $N$, and apply the Chinese remainder theorem in this finite quotient. The local scalar valuations \eqref{eq:I0:13} vanish at almost every prime, and they define a fractional ideal $\mathfrak c(L_1,L_2)$ of $K$ such that the tests pass for the generator multiplied by $c\in K^\times$ if and only if $(c)=\mathfrak c(L_1,L_2)$. Replacing $L_1$ by $\fa L_1$ for a fractional ideal $\fa$ does not change the local homothety classes, and it multiplies $\det G$ locally by generators of $\fa^3$, hence replaces $\mathfrak c(L_1,L_2)$ by $\fa^{-1}\mathfrak c(L_1,L_2)$. Choosing $\fa$ in the class of $\mathfrak c(L_1,L_2)$ makes this ideal principal, and a generator $c$ then gives a global generator passing all tests, unique up to $\OK^\times$; we count its line.

Next we compute the fibers. Two pairs with the same local homothety classes differ by $(L_1,L_2)\mapsto(\fa L_1,\mathfrak A L_2)$, where $\fa$ is a fractional ideal of $K$ and $\mathfrak A$ a fractional ideal of $\OF$; since the local lattices are free, the local homothety factors determine $\fa$ and $\mathfrak A$ uniquely. This change replaces $\mathfrak c$ by $\fa^{-1}\operatorname{N}_{F/K}(\mathfrak A)^{-1}\mathfrak c$, because the norm of a local generator of $\mathfrak A$ generates the local component of $\operatorname{N}_{F/K}(\mathfrak A)$. Starting from a pair in $\mathcal X$, the new pair lies in $\mathcal X$ if and only if $\fa\operatorname{N}_{F/K}(\mathfrak A)$ is principal. Two such changes give the same element of $\mathcal X$ if and only if they differ by a pair of principal ideals $((\alpha),(\beta))$ with $\alpha\in K^\times$, $\beta\in F^\times$: if $\fa L_1=\alpha L_1$, then comparing determinant ideals gives $\fa^3=(\alpha)^3$, hence $\fa=(\alpha)$, and similarly for $\mathfrak A$. Hence the fiber is in bijection with
\begin{equation*}
\{([\fa],[\mathfrak A])\in\Cl(K)\times\Cl(\OF):\ [\fa]=[\operatorname{N}_{F/K}\mathfrak A]^{-1}\},
\end{equation*}
which has $h_F$ elements, since $[\fa]$ is determined by $[\mathfrak A]$. Here we use unique factorization of ideals and finiteness of the class number for the ring of integers of a number field (see, for example, Neukirch~\cite[Chapter~I, \S\S3, 6]{Neukirch}), applied componentwise in the split case. Thus $\#\mathcal X=h_F\prod_\fp m_\fp(\mathcal T)$. The Steinitz classes of $L_1$ and $L_2$ vary across $\mathcal X$; the count does not assert transitivity on Steinitz classes.

What remains is the action of the projective rational stabilizer of Lemma~\ref{res:I0:lemma:2}, which has order $\#E(K)[3]$ and acts on $\mathcal X$, since the tests are invariant under the changes \eqref{eq:I0:4} with the compensating scalar. The integral orbits in $\mathcal T$ are its orbits on $\mathcal X$, and the stabilizer of an element of $\mathcal X$ is exactly the group counted by $a(\mathcal B)$: an automorphism fixes the element if and only if it has lifts $G,H$ with $GL_1=\alpha L_1$ and $HL_2=\beta L_2$ for scalars $\alpha\in K^\times$, $\beta\in F^\times$, and then $\alpha^{-1}G$, $\beta^{-1}H$ preserve the lattices. The orbit-stabilizer formula now gives the claim. In particular, the units of $\OK$ and $\OF$, which form infinite groups when $K\ne\mathbb Q$ or $F$ is real, act as scalars and contribute no further factor.
\end{proof}

\subsubsection{The weighted orbit identity}

Combining Lemmas~\ref{res:I0:lemma:1}, \ref{res:I0:lemma:2} and~\ref{res:I0:lemma:8}, we obtain the main result of this subsection: the number of Selmer elements of exact order six, summed over the family, is a weighted count of integral orbits of Hermitian nets.

\begin{theorem}\label{res:I0:theorem:9}
Let $\mathcal A(E)$ be the set of elements $x_0$ selected in Lemma~\ref{res:I0:lemma:1}, with the data \eqref{eq:I0:1}--\eqref{eq:I0:3} attached. For each $E$ and $\tau\in\mathcal A(E)$ let $\mathfrak B(E,\tau)$ be the set of integral orbits specified in Lemmas~\ref{res:I0:lemma:2} and~\ref{res:I0:lemma:8}, over all module classes. Write $\mathcal T_{\mathcal B}$ for the underlying rational tensor line with its markings. Then
\begin{equation}
\boxed{\displaystyle
 \sum_{E\in\mathcal E_K(X)}\#\{\eta\in\operatorname{Sel}_6(E/K):\operatorname{ord}(\eta)=6\}
 =\sum_{E\in\mathcal E_K(X)}\ \sum_{\tau\in\mathcal A(E)}
 \sum_{\mathcal B\in\mathfrak B(E,\tau)}
 \frac{\#E(K)[3]}{a(\mathcal B)\,h_F\,\prod_\fp m_\fp(\mathcal T_{\mathcal B})}.}
\label{eq:I0:15}
\end{equation}
The weight is determined by finite lattice counts; it does not involve the number of global Selmer elements or their localization index.
\end{theorem}

\begin{proof}
By Lemma~\ref{res:I0:lemma:8}, the inner sum restricted to any one rational orbit equals one. By Lemma~\ref{res:I0:lemma:2} this gives $s_3-1$ for each $x_0$, and Lemma~\ref{res:I0:lemma:1} supplies the other factor and the assertion about the order. All tests and the sum include the split case and the curves with $K$-rational two- or three-torsion. The normalization by tests identifies generators only up to units of $\OK$, and we work with lines from the start. Thus no factor is missing for units, choices of root, or unmarked automorphisms.
\end{proof}

\subsection{Projective multiplicity of plane twists}\label{sec:aux23}

In Section~\ref{sec:cubics} we count ternary cubic forms up to projective equivalence over $K$, rather than counting $3$-Selmer classes directly. The next proposition shows that this loses at most a factor of six: each projective equivalence class of plane cubics arises from at most six cohomology classes.

\begin{proposition}\label{prop:aux23}
Fix an elliptic curve $E=E_{A,B}$ over $K$ with origin $O$, and consider its embedding as a plane curve by the complete linear system $|3O|$. Consider the plane twists obtained by changing its Galois action by a translation cocycle representing $\xi\in H^1(K,E[3])$, in the cases where the descended projective plane is split over $K$. For nonzero $\xi$ the plane cubic is smooth and has no $K$-rational flex. Each projective equivalence class over $K$ of such cubics arises from at most six cohomology classes, including when $j(E)$ is $0$ or $1728$.
\end{proposition}

\begin{proof}
Over $\overline K$ the cubic is unchanged. Its flexes are the points of $E[3]$: a point $P'$ is a flex exactly when the effective divisor $3[P']$ is a line section, that is, when $3[P']\sim3[O]$. The twisted Galois action on the flexes is $P'\mapsto\sigma P'+\xi_\sigma$, so a fixed flex would make the cocycle a coboundary. A projective equivalence defined over $K$, pulled back to the original cubic, has the form $P'\mapsto R+\alpha(P')$. Here $R\in E[3]$, since the map takes the origin to a flex, and $\alpha$ is a group automorphism fixing the origin (an automorphism of an elliptic curve that preserves the origin preserves the group law, via $P'\mapsto[P']-[O]$ in $\operatorname{Pic}^0$). The map intertwines the two twisted actions. Comparing linear parts gives $\sigma\alpha=\alpha$, and evaluating at $O$ gives $\xi'_\sigma=\alpha(\xi_\sigma)+R-\sigma R$. Thus the cohomology class of $\xi'$ is determined by $\alpha$ and $\xi$. In characteristic zero the origin-preserving isomorphisms of a short model have the form $(x,y)\mapsto(t^2x,t^3y)$ with $t^4 A=A$ and $t^6 B=B$ (compare coefficients in the general Weierstrass change of coordinates), and at least one of $A,B$ is nonzero. Hence there are at most six $t$ over the algebraic closure.
\end{proof}

\subsection{Determinant normalization in local models}\label{sec:aux24}

Finally we show that the determinant of a Hermitian net, suitably normalized, is an integral ternary cubic form with the invariants of the curve, and that a short archimedean zero of the determinant yields a short zero in a reduced basis of the first lattice. This is the form in which Hermitian nets enter the count of ternary cubic forms with short zeros in Section~\ref{sec:cubics}.

Over $K$ the first lattice $L_1$ need not be free, so we state integrality intrinsically. For a ternary cubic form $f$ on the first space and a prime $\fp$, choose a matrix $g_\fp\in\mathrm{GL}_3(K_\fp)$ whose rows form an $\mathcal O_\fp$-basis of $L_1\otimes\mathcal O_\fp$; we say that $f$ is integral on $L_1$ if $(\det g_\fp)^{-1}f(Xg_\fp)$ has coefficients in $\fg\mathcal O_\fp$ for every $\fp$. This does not depend on the choice of $g_\fp$, since $(\det\gamma)^{-1}f(X\gamma)$ has the same content as $f$ for $\gamma\in\mathrm{GL}_3(\mathcal O_\fp)$; it is unchanged when $L_1$ is replaced by a homothetic lattice; and the invariants of an integral form lie in $\fg^4$ and $\fg^6$. When $K=\mathbb Q$ and $L_1=\mathbb Z^3$ this is ordinary integrality.

\begin{proposition}\label{prop:aux24}
Let $E=E_{A,B}$ be given by a $\fg$-minimal model in $\mathcal F$, in the shell $T/2\le H(E)^{1/12}<T$, and write $F_0=y^2z-x^3-Axz^2-Bz^3$. Let $\fl,\fr$ be integral ideals with $\fl$ squarefree, put $\fn=\fl\fr^2$ and $\mathfrak h=\fl\fr$, and let $k\in K^\times\setminus K^{\times2}$ with $(k)=\fm\fl\cdot\mathfrak c^{-2}$, where $\fm$ is squarefree and coprime to $\fn$. Let $F=K(\sqrt k)$. Suppose that an actual plane translation twist of the complete linear system $|3O|$, by a cocycle with values in $E[3]$, has a first determinant over $K$ coming from Hermitian slices on a paired $\OF$-module of rank three, with first lattice $L_1$. Suppose also that, at each prime $\fp$ and after a local unramified trivialization, it has the following determinant models in local bases of the modules, up to unit scalars and unimodular basis substitutions, where $\eta$ generates $\mathfrak h\mathcal O_\fp$ and the local data are normalized as after \eqref{eq:I0:3}. Off $\fn$ the model is $M$, with determinant $W_\eta=y^2z-x^3-\eta^4Axz^2-\eta^6Bz^3$. At $\fp\mid\fn$ it is $\pi^{-v_\fp(\fl)}\bar H_\fp^t N H_\fp$ with $H_\fp=\operatorname{diag}(1,1,\theta_\fp)$, where $N$ is the section obtained by substituting $(\eta^2x,\eta^3y,z)$ into $M$ and applying paired operations of combined determinant $\eta^{-2}$ and matrix scalar $\eta^{-1}$. Choose three $F$-independent vectors of the paired module whose $\OF$-span has index ideal $\mathfrak J_0$ (an ideal of $\OK$), and let $C$ be the resulting first determinant. Then there is $\nu\in K^\times$, unique up to sign, such that $f=\nu C$ has Bhargava--Shankar invariants $(-3A,-27B)$; we have $(\nu)=\fl\fr^{-1}\mathfrak J_0^{-1}\fg\cdot\det(L_1)$, where $\det(L_1)$ is the determinant ideal of $L_1$ in the fixed $K$-coordinates of the first space, and $f$ is integral on $L_1$.

Assume moreover that, at each archimedean place $v$, the real first determinant-one metric of the same realization identifies the determinant with the rescaled section up to a scalar and uniformly bounded invertible changes with bounded inverse, and that some nonzero zero of $f$ in $L_1$ has length $O(T^{9/(25\nK)})$ in this metric at every archimedean place. Here, with $U\ge r$ and $q=r/U$, the rescaled section at $v$ is the one that, after the additional $N$ transformation, has determinant $W_{q^{1/\nK}}$ with coefficients $A/T^{4/\nK},B/T^{6/\nK}$ in place of $A,B$ for $q^{1/\nK}\ge1/4$, and determinant $q^{1/\nK}W_1$ with those coefficients for $q^{1/\nK}<1/4$. Then there are a $K$-basis $(b_1,b_2,b_3)$ of the first space and fractional ideals $\fa_1,\fa_2,\fa_3$ from a fixed finite set with $L_1=\fa_1b_1\oplus\fa_2b_2\oplus\fa_3b_3$, and balanced real numbers $0<a_1\le a_2\le a_3$ with $a_1a_2a_3=1$, such that the coefficients of $f$ in this basis satisfy $|f_{ijk}|_v^{1/d_v}\ll_K T^{1/\nK}a_1^i a_2^j a_3^k$ at every archimedean place $v$, and there is a nonzero zero $z=\sum_iz_ib_i\in L_1$ with $\max_i a_i|z_i|_v^{1/d_v}\ll_K T^{9/(25\nK)}$ at every archimedean place. The proposition does not assert the existence of simultaneous witnesses with these local and archimedean properties.
\end{proposition}

\begin{proof}
The proof has three steps. We first prove integrality and compute the invariants, then bound the coefficients in the archimedean metrics, and finally pass to a reduced basis of $L_1$.

Fix $\fp$. Substituting into $W_\eta$ gives $\eta^6F_0$ (in the local minimal model), and the paired and scalar factors contribute $\eta^{-2}$ and $\eta^{-3}$ to the determinant; hence $\det N=\eta F_0$. The norm of $\det H_\fp$ is $-k_\fp$. Thus at $\fp\mid\fn$ the determinant is $-k_\fp\pi^{-3v_\fp(\fl)}\eta F_0$, whose coefficient content has valuation $v_\fp(\fr)-v_\fp(\fl)$, since $F_0$ is primitive and $v_\fp(k_\fp)=v_\fp(\fl)$. Off $\fn$ the content valuation is zero. Changing to the chosen paired vectors multiplies the determinant by the norm of their determinant, whose valuation is $v_\fp(\mathfrak J_0)$ by the lattice index formula (as a determinant of a $K_\fp$-linear map, the determinant of the paired change equals the norm, also when the quadratic algebra is split). The unramified extension does not affect these valuations. Hence, in a local basis $g_\fp$ of $L_1$, the form $C(Xg_\fp)$ equals a scalar $\gamma_\fp$ of valuation $v_\fp(\fr\fl^{-1}\mathfrak J_0)$ times a unimodular transform of the local minimal cubic $F_0^{(\fp)}=y^2z-x^3-A'xz^2-B'z^3$, with $A'=\pi^{-4g}A$, $B'=\pi^{-6g}B$ and $g=v_\fp(\fg)$.

We now determine the invariants. Over $K$, the cubic $C$ defines a plane model of a $3$-covering of $E$, so its Jacobian is $E$. In the normalization of the invariants used by Bhargava and Shankar~\cite[(1)--(3), (29)--(31)]{BS3} and by Bhargava, Shankar and Wang~\cite[\S5.1]{BSW2}, a smooth ternary cubic over $K$ with invariants $(I,J)$ has Jacobian $y^2=x^3-\frac I3x-\frac J{27}$; in particular $F_0$ has invariants $(-3A,-27B)$. Since the Jacobian of $C$ is isomorphic to $E$ over $K$, there is $\mu\in K^\times$ with $I(C)=\mu^4(-3A)$ and $J(C)=\mu^6(-27B)$ (if $AB=0$, one of these equations is vacuous and $\mu$ is provided by the other and by the isomorphism). Put $\nu=\mu^{-1}$; then $f=\nu C$ has invariants $(-3A,-27B)$, and $\nu$ is unique up to sign, since scaling a cubic by $s$ multiplies its invariants by $s^4,s^6$. To compute $(\nu)$, recall that scaling a cubic by $s$ and substituting by $G$ multiplies its invariants by $(s\det G)^4$ and $(s\det G)^6$. Comparing the invariants of $C(Xg_\fp)=\gamma_\fp\,F_0^{(\fp)}(XG')$, with $G'$ unimodular, with those of $F_0^{(\fp)}$, which are $(-3A',-27B')$, gives $\det(g_\fp)^4\mu^4=\gamma_\fp^4\pi^{-4g}\cdot(\text{unit})$ and similarly in degree six, so $v_\fp(\mu)=v_\fp(\gamma_\fp)-g-v_\fp(\det g_\fp)$. Hence $(\nu)=\fl\fr^{-1}\mathfrak J_0^{-1}\fg\det(L_1)$, and $(\det g_\fp)^{-1}f(Xg_\fp)=\nu\gamma_\fp(\det g_\fp)^{-1}F_0^{(\fp)}(XG')$ has content of valuation exactly $g$. So $f$ is integral on $L_1$.

We now turn to the archimedean metrics. Fix an archimedean place $v$. Over $K_v$ the translation twist is trivial (its cohomology is killed by both $2$ and $3$ at a real place, and vanishes at a complex place), so the real determinant is a twist of $F_0$ by a real substitution. The real determinant has size $O(q^{1/\nK})$ in the section: for $q^{1/\nK}\ge1/4$ all its coefficients are bounded and $q^{1/\nK}\gg1$, and in the other case the factor $q^{1/\nK}$ is explicit. Relative to $F_0$, its invariant multiplier $s\det G$ satisfies $|s\det G|=(q/T)^{1/\nK}$ in the usual absolute value of $K_v$. Indeed, replacing $A,B$ by $A/T^{4/\nK},B/T^{6/\nK}$ gives multipliers $T^{-j/\nK}$ in degrees $j=4,6$, and the scaled $W_{q^{1/\nK}}$ and $q^{1/\nK}W_1$ each contribute a further $q^{j/\nK}$. The metric compares $f$ with this determinant up to a scalar and uniformly bounded changes. Comparing either nonzero invariant, with the determinant-one metric, therefore shows that the coefficient norm of $f$ in this metric is $O((T/q)^{1/\nK}q^{1/\nK})=O(T^{1/\nK})$. The zero is short in the same metric.

Finally we pass to a reduced basis of $L_1$. The archimedean determinant-one metrics define an element $g_\infty\in\mathrm{SL}_3(\Kinf)$, up to the maximal compact subgroup and a real scalar. By Lemma~\ref{lem:K-siegel} applied to $\mathrm{SL}(L_1)$, there are $\gamma\in\mathrm{SL}(L_1)$ and an element $\xi$ of a fixed finite subset of $\mathrm{SL}_3(K)$ such that $\gamma g_\infty\in\xi\,\omega A_c\,K_\infty$, with $\omega$ compact and $A_c$ consisting of the balanced diagonal elements $\operatorname{diag}(a_1,a_2,a_3)$, $a_1a_2a_3=1$, $a_i\le c\,a_{i+1}$, acting identically at every archimedean place. The rows of $\xi$ give a $K$-basis $(b_1,b_2,b_3)$ with $\gamma L_1=\fa_1b_1\oplus\fa_2b_2\oplus\fa_3b_3$ for ideals $\fa_i$ from a fixed finite set. We replace $L_1$, $f$ and the zero by their images under $\gamma$, which preserves integrality on $L_1$ and maps zeros in $L_1$ to zeros in $L_1$. In the basis $(b_i)$ the metric is $\omega A_c$ up to bounded changes, so expanding the bounded cubic on the rows of this basis gives the coefficient bounds at each place, after sorting the $a_i$ (which differ from an increasing sequence only by the fixed factor $c$). The same comparison of row coordinates gives the asserted bound for the zero.
\end{proof}

\section{Ternary cubic forms}\label{sec:cubics}

A nonzero $3$-Selmer class of $E$ is represented by an everywhere locally soluble ternary cubic form over $K$, and in our counting such cubics arise as the determinant cubics of Hermitian nets. In this section we show that two exceptional families of cubics are small, so that they can be removed before the main count. In Section~\ref{sec:aux14} we count the cubics that have a $K$-rational zero which is short in a metric where the cubic has small coefficients. In Section~\ref{sec:aux44} we count the cubics whose reduced frame is very unbalanced; we call these exceptional first shapes. Both families occupy a power of $T$ fewer rational orbits than the $T^{10}$ curves of the family, and by the parametrization of Lemma~\ref{lem:K-cubic-param} the same saving holds for the pairs consisting of a curve and a $3$-Selmer class. The two arguments share their reduction theory: we reduce the $\OK$-lattice attached to the metric, count forms in a box whose sides are adapted to a reduced frame of that lattice, and account for the volume of each orbit by integral shears. These bounds are applied in Section~\ref{sec:orbital}, where large first shapes are deleted from the original mass, and in Section~\ref{sec:aux65}, where curves carrying a short zero or an exceptional shape are excluded.

Section~\ref{sec:K-cubic-int} records the two facts over $\OK$ on which both counts rest: the parametrization of $3$-Selmer classes by integral cubic forms on $\OK$-lattices, and the existence of reduced split frames for an $\OK$-lattice with a metric over $\Kinf$. Throughout the section, sizes over $\Kinf$ are measured as in Section~\ref{sec:Kprelim}. For a ternary cubic form $\phi$ over $K_v$ we write $\|\phi\|_v$ for the largest usual absolute value of a monomial coefficient of $\phi$, and for a form $\phi$ over $\Kinf$ we put $\|\phi\|_\infty=\max_v\|\phi\|_v$. Rows $z\in\Kinf^3$ carry the Euclidean norm $|z|$ of Section~\ref{sec:Kprelim}, and $|z_v|$ denotes the usual Euclidean norm of the component $z_v\in K_v^3$. By the exponent dictionary of Section~\ref{sec:Kprelim}, a coefficient bound $CT$ and a row bound $CT^{\theta}$ over $\mathbb Q$ correspond to the bounds $CT^{1/\nK}$ and $CT^{\theta/\nK}$ at every archimedean place.

\subsection{Integral cubic forms over $\OK$}\label{sec:K-cubic-int}

We use the twisted action of $\mathrm{GL}_3$ on ternary cubic forms in row variables,
\begin{equation}
(\gamma\cdot f)(\mathbf x)=\frac{f(\mathbf x\gamma)}{\det\gamma},\label{eq:K-cubic-action}
\end{equation}
under which scalar matrices act trivially. This is the action of $\mathrm{PGL}_3$ used by Bhargava, Shankar and Wang \cite[\S5.1]{BSW2}. For an $\OK$-lattice $\Lambda\subset K^3$ of rank three, let $\mathfrak d(\Lambda)$ be the fractional ideal with $\wedge^3\Lambda=\mathfrak d(\Lambda)\,(\epsilon_1\wedge\epsilon_2\wedge\epsilon_3)$, where $\epsilon_1,\epsilon_2,\epsilon_3$ is the standard basis of $K^3$.

\begin{definition}\label{def:K-cubic-integral}
A ternary cubic form $f$ over $K$ is integral on $\Lambda$ if, for every prime $\fp$ and every matrix $h_\fp\in\mathrm{GL}_3(K_\fp)$ whose rows form a basis of $\Lambda_\fp=\Lambda\otimes_{\OK}\mathcal O_\fp$, the form $f(\mathbf xh_\fp)/\det h_\fp$ has coefficients in $\mathcal O_\fp$.
\end{definition}

The condition does not depend on the choice of $h_\fp$, because $\mathrm{GL}_3(\mathcal O_\fp)$ preserves integral forms and has unit determinants. If $f$ is integral on $\Lambda$ and $\gamma\in\mathrm{GL}_3(K)$, then $\gamma\cdot f$ is integral on $\Lambda\gamma^{-1}$: a basis matrix of $(\Lambda\gamma^{-1})_\fp$ is $h_\fp\gamma^{-1}$, and $(\gamma\cdot f)(\mathbf xh_\fp\gamma^{-1})/\det(h_\fp\gamma^{-1})=f(\mathbf xh_\fp)/\det h_\fp$. The Steinitz class of $\Lambda\gamma^{-1}$ is that of $\Lambda$. Fix integral ideals $\mathfrak c$ representing the classes of $\Cl(K)$ and put $\Lambda_{\mathfrak c}=\OK\oplus\OK\oplus\mathfrak c$. Every $\OK$-lattice of rank three in $K^3$ has the form $\Lambda_{\mathfrak c}\gamma$ for one $\mathfrak c$ and some $\gamma\in\mathrm{GL}_3(K)$, so every rational orbit containing a form integral on some lattice contains a form integral on one of the finitely many lattices $\Lambda_{\mathfrak c}$.

The invariants $I_3,J_3$ of degrees $4$ and $6$ are those of Bhargava and Shankar; the Jacobian of the plane cubic $f=0$ is $y^2=x^3-\tfrac13I_3(f)x-\tfrac1{27}J_3(f)$ \cite[\S5.1]{BSW2}. They are invariant under \eqref{eq:K-cubic-action}, since they have degrees $4,6$ and are multiplied by $(\det\gamma)^4,(\det\gamma)^6$ under $f\mapsto f(\mathbf x\gamma)$. In particular a cubic with invariants $(-3A,-27B)$ has Jacobian $y^2=x^3+Ax+B$.

\begin{lemma}\label{lem:K-cubic-param}
Let $(A,B)$ be a $\fg$-minimal pair with $\Delta=-4A^3-27B^2\ne0$, and let $E=E_{A,B}$.
\begin{enumerate}[label=(\roman*)]
\item The elements of $\operatorname{Sel}_3(E/K)$ are in bijection with the locally soluble orbits of $\mathrm{GL}_3(K)$, under \eqref{eq:K-cubic-action}, on ternary cubic forms over $K$ with invariants $(-3A,-27B)$; the zero class corresponds to the orbit of forms whose curve has a $K$-rational flex. The stabilizer in $\mathrm{SL}_3(\overline K)$ of a form with nonzero discriminant has order at most $27$.
\item There is a nonzero integer $\lambda_0$, depending on nothing, with the following property. For every orbit $\mathcal O$ in \emph{(i)}, the orbit $\lambda_0\mathcal O=\{\lambda_0f:f\in\mathcal O\}$, which has invariants $(-3\lambda_0^4A,-27\lambda_0^6B)$, contains a form integral on some $\OK$-lattice of rank three, and hence a form integral on one of the lattices $\Lambda_{\mathfrak c}$. For $K=\mathbb Q$ one may take $\lambda_0=1$ \cite[Proposition~30]{BS3}.
\end{enumerate}
\end{lemma}

\begin{proof}
The bijection in (i) is Theorem~5.2 of Bhargava, Shankar and Wang \cite{BSW2}, which also identifies the stabilizer in $\mathrm{PGL}_3$ of a form of nonzero discriminant with $E[3]$, a group of order $9$ over $\overline K$. The forms of the zero class are those whose curve is isomorphic over $K$ to $E$ as a $3$-covering, that is, those whose curve has a $K$-rational flex. Since scalars act trivially, the stabilizer of $f$ in $\mathrm{SL}_3(\overline K)$ maps to its stabilizer in $\mathrm{PGL}_3(\overline K)$ with kernel $\mu_3$, so it has order at most $27$.

For (ii) we use the minimisation theorem of Cremona, Fisher and Stoll, which holds over every field complete for a discrete valuation with perfect residue field \cite[Theorem~3.4]{CFSmin}. We work with their invariants $c_4,c_6$ of a ternary cubic and their group of transformations $(\mu,M)$, which acts by $f\mapsto\mu f(\mathbf xM)$ and multiplies $c_4,c_6$ by $(\mu\det M)^4,(\mu\det M)^6$; the Jacobian of $f=0$ is $y^2=x^3-27c_4(f)x-54c_6(f)$ \cite[\S2]{CFSmin}. The spaces of invariants of degrees $4$ and $6$ of ternary cubics over $\mathbb Q$ are one-dimensional, so $c_4=\kappa_4I_3$ and $c_6=\kappa_6J_3$ for universal constants $\kappa_4,\kappa_6\in\mathbb Q^\times$.

Fix $f\in\mathcal O$ and a prime $\fp$. Since $f$ is soluble over $K_\fp$, Theorem~3.4 of \cite{CFSmin} provides $(\mu,M)$ over $K_\fp$ such that $\Phi=\mu f(\mathbf xM)$ is integral of level zero, that is, $v_\fp(\Delta(\Phi))=v_\fp(\Delta_{\min})$, where $\Delta_{\min}$ is the discriminant of a minimal Weierstrass model of $E$ over $\mathcal O_\fp$ and $\Delta(\Phi)=(c_4(\Phi)^3-c_6(\Phi)^2)/1728$ \cite[Lemma~3.2]{CFSmin}. The Weierstrass equation $y^2=x^3-27c_4(\Phi)x-54c_6(\Phi)$ is a model of $E$ with invariants $(6^4c_4(\Phi),6^6c_6(\Phi))$, so these invariants equal $(w^4c_4^{\min},w^6c_6^{\min})$ for some $w\in K_\fp^\times$, where $c_4^{\min},c_6^{\min}$ are those of the minimal model; comparing discriminants gives $v_\fp(w)=v_\fp(6)$, so $\epsilon=w/6$ is a unit. Since $(A,B)$ is integral at $\fp$, the invariants $(-48A,-864B)$ of $y^2=x^3+Ax+B$ equal $(u^4c_4^{\min},u^6c_6^{\min})$ with $u\in\mathcal O_\fp$. Writing $\nu=(\mu\det M)^{-1}$, we have $c_i(f)=\nu^ic_i(\Phi)$ for $i=4,6$, and therefore $(\kappa_4(-3A),\kappa_6(-27B))=((\nu\epsilon/u)^4(-48A),(\nu\epsilon/u)^6(-864B))$. As $A$ and $B$ are not both zero, $\nu_0=\nu\epsilon/u$ satisfies $\nu_0^4=\kappa_4/16$ or $\nu_0^6=\kappa_6/32$. Hence $\nu_0$ is a root of one of two fixed rational numbers, and we may choose a nonzero integer $\lambda_0$, independent of $K$, $E$ and $\fp$, such that $\lambda_0\nu_0$ is integral over $\mathbb Z$ in both cases. Then $\Psi=\lambda_0\nu_0u\epsilon^{-1}\Phi$ is integral over $\mathcal O_\fp$. Since $\nu_0u\epsilon^{-1}=\nu$ and $\Phi=\mu f(\mathbf xM)$, we have $\Psi=\nu\mu\,(\lambda_0f)(\mathbf xM)$, so $\Psi$ is obtained from $\lambda_0f$ by the transformation $(\nu\mu,M)$, whose product $\nu\mu\det M$ equals $1$. A transformation with $\mu\det M=1$ is an instance of \eqref{eq:K-cubic-action}, with $\gamma=M$. Thus $\Psi=h_\fp\cdot(\lambda_0f)$ for some $h_\fp\in\mathrm{GL}_3(K_\fp)$.

For all but finitely many $\fp$ the form $\lambda_0f$ has integral coefficients and we take $h_\fp=1$. Let $\Lambda$ be the $\OK$-lattice in $K^3$ with completions $\Lambda_\fp=\mathcal O_\fp^3h_\fp$. Since $h_\fp\cdot(\lambda_0f)$ is integral on $\mathcal O_\fp^3$, the form $\lambda_0f$ is integral on $\mathcal O_\fp^3h_\fp$ at every $\fp$, that is, on $\Lambda$. The last assertion follows from the discussion before the lemma. For $K=\mathbb Q$, Bhargava and Shankar \cite[Proposition~30]{BS3} construct integral representatives with invariants exactly $(-3A,-27B)$.
\end{proof}

All the counts below are stated for cubics with invariants $(-3\lambda^4A,-27\lambda^6B)$, where $\lambda\in\OK\smallsetminus\{0\}$ is fixed and $(A,B)$ is the $\fg$-minimal pair of the curve; the implied constants may depend on $\lambda$. Lemma~\ref{lem:K-cubic-param} is applied with $\lambda=\lambda_0$. The value $\lambda=8$ is used in Section~\ref{sec:aux44}.

The second fact is the reduction theory that replaces the Gram--Schmidt reduction of a lattice in $\mathbb R^3$. Let $\mathcal A$ be a fixed finite set of integral ideals representing $\Cl(K)$.

\begin{lemma}\label{lem:K-cubic-frames}
Let $C_0\ge1$. There is a constant $c_1\ge1$, depending only on $K$, $\mathcal A$ and $C_0$, with the following property. Let $\Lambda\subset K^3$ be an $\OK$-lattice of rank three with $C_0^{-1}\le\Nm\mathfrak d(\Lambda)\le C_0$, and let $g\in\mathrm{SL}_3(\Kinf)$. Then there are ideals $\fa_1,\fa_2,\fa_3\in\mathcal A$, a basis $e_1,e_2,e_3$ of $K^3$, and positive real numbers $a_1,a_2,a_3$ with $a_1a_2a_3=1$, $a_1\le c_1a_2$ and $a_2\le c_1a_3$, such that $\Lambda=\fa_1e_1\oplus\fa_2e_2\oplus\fa_3e_3$ and, for every archimedean place $v$, the matrix $E_v$ whose rows are $(e_1g)_v,(e_2g)_v,(e_3g)_v$ satisfies
\begin{equation}
E_v=\operatorname{diag}(a_1,a_2,a_3)\,\beta_v,\qquad \|\beta_v\|\le c_1,\quad\|\beta_v^{-1}\|\le c_1,\label{eq:K-cubic-frame}
\end{equation}
in the operator norm on $K_v^3$. Moreover $a_i\asymp_{K,C_0}\mu_i(\Lambda g)$, the $i$th $K$-minimum of $\Lambda g$ in the sense of Lemma~\ref{lem:K-minima}.
\end{lemma}

\begin{proof}
Let $\mu_1\le\mu_2\le\mu_3$ be the $K$-minima of $\Lambda g$, attained by $K$-linearly independent vectors $u_1g,u_2g,u_3g$ with $u_i\in\Lambda$. Put $V_i=Ku_1+\dots+Ku_i$ and $M_i=\Lambda\cap V_i$. By Lemma~\ref{lem:K-minima}, the covolume of $M_ig$ in its real span is $\asymp\prod_{j\le i}\mu_j^{\nK}$. The quotients $M_1$, $M_2/M_1$ and $\Lambda/M_2$ are projective of rank one, so each is isomorphic to an ideal of $\mathcal A$, and the filtration splits: $\Lambda=\fa_1e_1'\oplus\fa_2e_2'\oplus\fa_3e_3'$ with $e_i'\in V_i$. Each $e_i'$ may be changed by a unit multiple and by adding an element of $\sum_{j<i}\fa_j\fa_i^{-1}e_j'$ without changing the decomposition.

We now normalize the vectors one at a time. At each place $v$ let $(f_{1,v},f_{2,v},f_{3,v})$ be the Gram--Schmidt orthonormalization of $((e_1'g)_v,(e_2'g)_v,(e_3'g)_v)$, and let $a_{i,v}>0$ be the length of the component of $(e_i'g)_v$ orthogonal to $(e_jg)_v$, $j<i$. Multiplying $e_i'$ by $\varepsilon\in\OK^\times$ multiplies $a_{i,v}$ by $|\varepsilon|_v^{1/d_v}$ and does not affect the other lengths. Since the logarithmic unit lattice is cocompact in the trace-zero hyperplane, we may choose $\varepsilon$ so that $a_{i,v}\asymp_K a_i:=(\prod_v a_{i,v}^{d_v})^{1/\nK}$ for every $v$. After this, for $i=2$ and then $i=3$, we reduce: the coefficients of $(e_i'g)_v$ along $(e_jg)_v$, $j<i$, taken in decreasing order of $j$, form an element of $\Kinf$, and we subtract from $e_i'$ the element of $\fa_j\fa_i^{-1}e_j$ nearest to it. Since $\fa_j\fa_i^{-1}$ belongs to a fixed finite set of lattices in $\Kinf$, the remaining coefficients are bounded at every place by a constant depending only on $K$ and $\mathcal A$; the reduction does not change the orthogonal lengths. Call the resulting vectors $e_1,e_2,e_3$. At each place, $E_v=N_vD_vF_v$, where $N_v$ is lower unitriangular with bounded entries, $D_v=\operatorname{diag}(a_{1,v},a_{2,v},a_{3,v})$, and $F_v$ has orthonormal rows.

The covolume of $M_ig$ equals $\prod_{j\le i}\Nm\fa_j\,|D_K|^{1/2}\prod_v\prod_{j\le i}a_{j,v}^{d_v}\asymp\prod_{j\le i}a_j^{\nK}$, so the comparison with the $K$-minima gives $a_i\asymp\mu_i$; in particular $a_1\ll a_2\ll a_3$. Also $\prod_ja_j^{\nK}\asymp\operatorname{covol}(\Lambda g)=\operatorname{covol}(\Lambda)\asymp_{C_0}1$, since $\det g_v=1$ at every place, so after multiplying the $a_i$ by bounded factors we may assume $a_1a_2a_3=1$. Finally $E_v=D(D^{-1}N_vD)(D^{-1}D_v)F_v$ with $D=\operatorname{diag}(a_1,a_2,a_3)$. The matrix $D^{-1}D_v$ is diagonal with entries $\asymp1$, and $D^{-1}N_vD$ is lower unitriangular with entries $(N_v)_{ij}a_j/a_i\ll1$ for $i>j$. This gives \eqref{eq:K-cubic-frame}.
\end{proof}

Two consequences of \eqref{eq:K-cubic-frame} are used repeatedly. For a row $z=\sum_iz_ie_i$ with $z_i\in\Kinf$, we have $(zg)_v=(z_{1,v},z_{2,v},z_{3,v})\operatorname{diag}(a_1,a_2,a_3)\beta_v$, so
\begin{equation}
|(zg)_v|\asymp\max_ia_i|z_{i,v}|\quad\text{for every }v.\label{eq:K-cubic-rowsize}
\end{equation}
For a cubic form $\phi$ over $\Kinf$, write $\phi^{e}(\mathbf y)=\phi(\sum_iy_ie_i)=\sum\phi^e_{ijk}y_1^iy_2^jy_3^k$. Then $\phi^e(\mathbf y)=(\phi\circ g^{-1})(\mathbf y\operatorname{diag}(a_1,a_2,a_3)\beta_v)$ at $v$, and since $\beta_v$ and $\beta_v^{-1}$ are bounded,
\begin{equation}
\max_{i+j+k=3}\frac{|\phi^e_{ijk,v}|}{a_1^ia_2^ja_3^k}\asymp\|\phi(\mathbf xg^{-1})\|_v.\label{eq:K-cubic-coeffsize}
\end{equation}
If $f$ is integral on $\Lambda=\bigoplus\fa_ie_i$, then $f^e_{ijk}\in\mathfrak f_{ijk}:=\fa_1^{1-i}\fa_2^{1-j}\fa_3^{1-k}$, by Definition~\ref{def:K-cubic-integral} with the local basis matrices $\operatorname{diag}(\alpha_{1,\fp},\alpha_{2,\fp},\alpha_{3,\fp})$, where $\alpha_{i,\fp}$ generates $\fa_{i,\fp}$. Each $\mathfrak f_{ijk}$ belongs to a fixed finite set of fractional ideals. For such an ideal $\mathfrak f$ and $W>0$,
\begin{equation}
\#\{x\in\mathfrak f:|x|_v^{1/d_v}\le W\text{ for all }v\}\ll_K1+W^{\nK},\label{eq:K-cubic-idealcount}
\end{equation}
and the set is $\{0\}$ if $W<c_{\mathfrak f}$ for a constant $c_{\mathfrak f}>0$: a nonzero $x\in\mathfrak f$ has $\Nm(x)\ge\Nm\mathfrak f$, and the count follows from Lemma~\ref{lem:K-davenport} (the successive minima of $\mathfrak f$ in $\Kinf$ are $\asymp_K1$). We write $\alpha=a^{\nK}$, $\beta=b^{\nK}$, $\gamma=c^{\nK}$ for the norms of the scales $a\le b\le c$ used below; by \eqref{eq:K-cubic-idealcount}, a coefficient with width $W=C T^{1/\nK}a^ib^jc^k$ at every place has $O(1+T\alpha^i\beta^j\gamma^k)$ choices, and is zero if $T\alpha^i\beta^j\gamma^k$ is below a fixed constant. This is the precise form of the exponent dictionary in this section.

\subsection{Short zeros of ternary cubics}\label{sec:aux14}

We first count the cubics with a short $K$-rational zero. By the parametrization of $3$-Selmer classes, the problem reduces to counting rational orbits of cubics, which we do in Lemmas~\ref{res:E:lemma:1}--\ref{res:E:lemma:3}.

\begin{proposition}\label{prop:aux14}
Let $(A,B)$ be a $\fg$-minimal pair with $\Delta=-4A^3-27B^2\ne0$, let $E=E_{A,B}$, $H=H(E)$, $Y=H^{1/12}$ and $s_j(E)=\#\operatorname{Sel}_j(E/K)$, and consider the shells $T/2\le Y<T$. Fix $C\ge1$, $T\ge2$ and $\lambda\in\OK\smallsetminus\{0\}$. Consider the triples $(\Lambda,f,z)$ consisting of an $\OK$-lattice $\Lambda\subset K^3$ with $C^{-1}\le\Nm\mathfrak d(\Lambda)\le C$, a smooth ternary cubic form $f$ over $K$ without a $K$-rational flex, integral on $\Lambda$, and a nonzero $z\in\Lambda$, for which some $g\in\mathrm{SL}_3(\Kinf)$ satisfies
\begin{equation*}
f(z)=0,\qquad\|f(\mathbf xg^{-1})\|_\infty\le CT^{1/\nK},\qquad |(zg)_v|\le CT^{2/(3\nK)}\ \text{for every }v.
\end{equation*}
The forms $f$ occurring in such triples lie in $O_{C,\lambda}(T^9\log^3(2T))$ rational orbits under \eqref{eq:K-cubic-action}; the metric $g$ and the zero $z$ may depend on the cubic. Consequently, the total number, over the curves of the shell $T/2\le Y<T$, of nonzero classes in $\operatorname{Sel}_3(E/K)$ whose orbit, scaled by $\lambda$ as in Lemma~\ref{lem:K-cubic-param}, contains such a form with invariants $(-3\lambda^4A,-27\lambda^6B)$ is also $O_{C,\lambda}(T^9\log^3(2T))$. This remains true if the length cutoff is $CT^{\theta/\nK}$ for any $\theta\le2/3$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:K-cubic-param}, the classes in $\operatorname{Sel}_3(E/K)$ correspond to the locally soluble orbits with invariants $(-3A,-27B)$, multiplication by $\lambda$ is a bijection onto the orbits with invariants $(-3\lambda^4A,-27\lambda^6B)$ that preserves local solubility and rational flexes, and the zero class corresponds to the orbit with a rational flex. The invariants of an orbit determine the pair $(A,B)$, and hence the curve. The proposition therefore follows from the orbit count, which is Lemma~\ref{res:E:lemma:3} below.
\end{proof}

We prove the orbit count in three steps. Lemma~\ref{res:E:lemma:1} reduces it to counting forms in boxes adapted to a reduced frame, each weighted by an integral volume factor. Lemma~\ref{res:E:lemma:2} counts the forms with a short zero in a single box, and Lemma~\ref{res:E:lemma:3} combines the two.

\begin{lemma}\label{res:E:lemma:1}
Let $T\ge2$, and let $C\ge1$ be fixed. Consider the triples $(\Lambda,f,z)$ of Proposition~\ref{prop:aux14}, that is,
\begin{equation}
\|f(\mathbf xg^{-1})\|_\infty\le CT^{1/\nK},\qquad f(z)=0,\qquad |(zg)_v|\le CT^{2/(3\nK)}\ (v\mid\infty),
\label{eq:E:1}
\end{equation}
for some $g\in\mathrm{SL}_3(\Kinf)$. To bound the number of distinct rational orbits of these cubics, it suffices to sum, over $O_C(\log^2(2T))$ triples of real scales $a\le b\le c$ with $abc=1$ and over the finitely many triples $(\fa_1,\fa_2,\fa_3)\in\mathcal A^3$, the number of pairs consisting of a form $f$ with coefficients $f_{ijk}\in\mathfrak f_{ijk}$ and a nonzero $z\in\fa_1\oplus\fa_2\oplus\fa_3$ satisfying
\begin{equation}
f(z)=0,\qquad |f_{ijk}|_v^{1/d_v}\ll_C T^{1/\nK}a^ib^jc^k\quad(i+j+k=3),\qquad
 \max(a|z_{1,v}|,b|z_{2,v}|,c|z_{3,v}|)\ll_C T^{2/(3\nK)}
\label{eq:E:2}
\end{equation}
at every place $v$, multiplied by $O_C(\alpha^2/\gamma^2)$, where $\alpha=a^{\nK}$ and $\gamma=c^{\nK}$. Moreover, one may assume $T\alpha^2\gamma,T\alpha\beta^2\gg_C1$ with $\beta=b^{\nK}$, and the orbits with $\alpha<T^{-1/3}$ contribute $O_C(T^9)$ per triple of scales, without any test for zeros.
\end{lemma}

\begin{proof}
The proof has four steps: we move each orbit into a box, bound the number of scales, attach the volume factor, and treat small $\alpha$.

Choose one witness $(\Lambda,f,z,g)$ for each orbit. Apply Lemma~\ref{lem:K-cubic-frames} to $\Lambda$ and $g$, and let $\gamma_0\in\mathrm{GL}_3(K)$ be the matrix with rows $e_1,e_2,e_3$, so that $\Lambda=(\fa_1\oplus\fa_2\oplus\fa_3)\gamma_0$. Put $f'=\gamma_0\cdot f$, which is integral on $\fa_1\oplus\fa_2\oplus\fa_3$, and $z'=z\gamma_0^{-1}$, so that $f'(z')=0$. In the notation of \eqref{eq:K-cubic-coeffsize}, $f'=f^e/\det\gamma_0$, and $|\det\gamma_{0}|_v^{1/d_v}=|\det E_v|\asymp1$ by \eqref{eq:K-cubic-frame}, since $\det g_v=1$. Hence \eqref{eq:K-cubic-coeffsize} and \eqref{eq:K-cubic-rowsize} turn \eqref{eq:E:1} into \eqref{eq:E:2} with the scales $a_1,a_2,a_3$. Finally, we sort the three scales, round the smallest down and the largest up to powers of two, and determine the middle one by the product rule (sorting once more if necessary). Each scale changes only by a bounded factor, because $a_1\ll a_2\ll a_3$.

Next we bound the number of scales. If $T\alpha^2\gamma$ is sufficiently small, then by \eqref{eq:K-cubic-idealcount} the coefficients of $x^3,x^2y,x^2z$ vanish and $[1:0:0]$ is a singular point. If $T\alpha\beta^2$ is sufficiently small, then the restriction to the line where the last coordinate vanishes is a multiple of $y^3$, which gives either a line component or a $K$-rational flex. Smoothness excludes a line component: over $\overline K$ the residual conic either meets the line, giving a singular point, or contains it. Thus $T\alpha^2\gamma=T\alpha/\beta$ and $T\alpha\beta^2=T\beta/\gamma$ are bounded below. The adjacent ratios $b/a$ and $c/b$ are therefore $O_C(T^{1/\nK})$, so the scales are polynomially bounded in $T$ in both directions, and the number of dyadic triples is $O_C(\log^2(2T))$.

We now attach the volume factor. Apply all lower unitriangular substitutions $u$ with $u_{ij}\in\fa_j\fa_i^{-1}$ for $i>j$ and $|u_{21}|_v^{1/d_v}\le b/a$, $|u_{31}|_v^{1/d_v}\le c/a$, $|u_{32}|_v^{1/d_v}\le c/b$ at every place. These preserve the lattice $\fa_1\oplus\fa_2\oplus\fa_3$ and have determinant one, and since conjugation by $\operatorname{diag}(a,b,c)$ bounds both $u$ and its inverse at every place, they preserve \eqref{eq:E:2} up to fixed factors, including the condition on the transformed zero. By \eqref{eq:K-cubic-idealcount} and $b\ge a$, $c\ge b$, there are $\gg(\beta/\alpha)(\gamma/\alpha)(\gamma/\beta)=\gamma^2/\alpha^2$ of them. By Lemma~\ref{lem:K-cubic-param}(i), the stabilizer of a form of nonzero discriminant in $\mathrm{SL}_3(\overline K)$ has order at most $27$, so at most $27$ substitutions yield the same form. The sets obtained from distinct rational orbits are disjoint. This proves the volume factor by direct counting; no averaging over a metric chosen independently of the zero is involved.

Finally we treat small $\alpha$. By \eqref{eq:K-cubic-idealcount}, the number of forms is at most the product of the ten factors $1+T\alpha^i\beta^j\gamma^k$, and the product of the ten numbers $T\alpha^i\beta^j\gamma^k$ is $T^{10}$. By the two lower bounds above, only $T\alpha^3$ and $T\alpha^2\beta$ can be small. Hence for $T\alpha^3<1$ the number of forms times the volume factor is
\begin{equation*}
\ll T^9\frac{\alpha^2}{\gamma^2 \alpha^3}\left(1+\frac{\gamma}{T\alpha}\right)
 =T^9\left(\frac1{\alpha\gamma^2}+\frac1{T\alpha^2\gamma}\right)\ll T^9,
\end{equation*}
since $\alpha\gamma^2=\gamma/\beta\ge1$. From now on all implicit constants may depend on $C$, $\lambda$ and $K$.
\end{proof}

The next lemma counts the forms with a short zero in a single box. For a row $z$ in \eqref{eq:E:2} we put $L_v=\max(a|z_{1,v}|,b|z_{2,v}|,c|z_{3,v}|)$.

\begin{lemma}\label{res:E:lemma:2}
Suppose that $a\le b\le c$, $abc=1$ and $\alpha=a^{\nK}\ge T^{-1/3}$, fix $(\fa_1,\fa_2,\fa_3)\in\mathcal A^3$ and a dyadic range $L_0\ll T^{2/(3\nK)}$, and restrict \eqref{eq:E:2} to rows with $\max_vL_v\asymp L_0$. Then the number of pairs consisting of a smooth form and a nonzero zero row satisfying \eqref{eq:E:2}, counted with one row on each $K$-line, multiplied by $\alpha^2/\gamma^2$, is $O(T^9)$.
\end{lemma}

\begin{proof}
Put $\mathcal R=L_0^{\nK}$, so that $\mathcal R\ll T^{2/3}$. We have $\gamma\le\alpha^{-2}\le T^{2/3}$, and all the numbers $T\alpha^i\beta^j\gamma^k$ are bounded below by fixed constants. Let $D_0=\operatorname{diag}(a,b,c)$, acting at every place, and measure the sizes of polynomials after the substitution $\mathbf x\mapsto\mathbf xD_0^{-1}$; in these scaled coordinates the coefficients have size $O(T^{1/\nK})$ at every place.

We first normalize the zero on its line. Let $M_z=Kz\cap(\fa_1\oplus\fa_2\oplus\fa_3)$, a projective module of rank one, and write $M_z=\fa z_0$ with $\fa\in\mathcal A$; the vector $z_0$ is determined up to $\OK^\times$, and we choose it so that the lengths $|(z_0D_0)_v|$ are balanced up to a constant depending on $K$, as in the proof of Lemma~\ref{lem:K-cubic-frames}. Since $z\in M_z$ and the shortest nonzero vector of $M_zD_0$ has length $\asymp(\prod_v|(z_0D_0)_v|^{d_v})^{1/\nK}$, we have $|(z_0D_0)_v|\ll\max_wL_w\asymp L_0$ at every place. We replace $z$ by $z_0$; this changes the box \eqref{eq:E:2} by a fixed factor and counts each $K$-line once. From now on $|(zD_0)_v|\asymp L_0$ at every place. For the multiplication of linear or quadratic forms over $K_v$, the coefficient norm of a product is bounded above and below by constant multiples of the product of the norms; the lower bound follows from compactness of the unit spheres and the absence of zero divisors. We distinguish three cases according to which coordinates of $z$ vanish.

If $z_2=z_3=0$, the line is $Ke_1$, and the zero forces the $x^3$ coefficient to vanish. By \eqref{eq:K-cubic-idealcount}, after multiplication by $\alpha^2/\gamma^2$, this case contributes $O(T^{10}(T\alpha^3)^{-1}\alpha^2\gamma^{-2})=O(T^9/(\alpha\gamma^2))=O(T^9)$.

Suppose next that $z_3=0$ and $z_2\ne0$. Since $z_2$ is a nonzero element of $\fa_2$ and the lengths $|(zD_0)_v|$ are balanced, we have $L_0\gg b$, and by \eqref{eq:K-cubic-idealcount} applied to $z_1\in\fa_1$ and $z_2\in\fa_2$ there are $O(\mathcal R^2/(\alpha\beta))=O(\mathcal R^2\gamma)$ such rows. By smoothness, the restriction $f(x_1,x_2,0)$ is nonzero, and it is divisible over $K$ by the linear form $\ell_z=z_2x_1-z_1x_2$. Gauss's lemma over the discrete valuation rings $\mathcal O_\fp$ (the content of a product is the product of the contents), applied after substituting local generators of $\fa_1,\fa_2$ for the variables, shows that the coefficients of the quadratic quotient lie in fractional ideals from a finite set depending only on $K$ and $\mathcal A$; here we use that $M_z=\fa z$ with $\fa\in\mathcal A$, which fixes the content of $\ell_z$ up to a finite set. The scaled norm of $\ell_z$ at every place is $\asymp L_0/(ab)=L_0c$. Consequently the three coefficients of the quotient are bounded at every place by constant multiples of $W_{i,v}$, where the norms $W_i=\prod_vW_{i,v}^{d_v}$ are
\begin{equation*}
W_1=\frac{T\alpha^2}{\mathcal R\gamma},\qquad W_2=\frac{T\alpha\beta}{\mathcal R\gamma},\qquad W_3=\frac{T\beta^2}{\mathcal R\gamma}.
\end{equation*}
Since the quotient is nonzero, $W_3\gg1$. Removing the four binary coefficient norms, whose product is $T^4(\alpha\beta)^6$, the other six coefficients of the cubic have norms with product $T^6\gamma^6$. Thus, by \eqref{eq:K-cubic-idealcount}, the weighted count is
\begin{equation*}
\ll \frac{\alpha^2}{\gamma^2}\mathcal R^2\gamma\, T^6\gamma^6 W_1W_2W_3(1+W_1^{-1})(1+W_2^{-1})
 =T^9\frac{\alpha^2}{\gamma\mathcal R}\left(1+\frac{\mathcal R\gamma}{T\alpha^2}\right)\left(1+\frac{\mathcal R\gamma^2}{T}\right).
\end{equation*}
The prefactor satisfies $\alpha^2/(\gamma\mathcal R)\ll\alpha^3$, since $\mathcal R\gg\beta$. After multiplication by the prefactor, the larger single correction gives $1/T$, and the product of the two corrections gives $\mathcal R\gamma^2/T^2\ll1$.

Finally suppose that $z_3\ne0$. Then $L_0\gg c$, and there are $O(\mathcal R^3)$ such rows, by \eqref{eq:K-cubic-idealcount} applied to the three coordinates and $\alpha\beta\gamma=1$. For fixed $z$, consider the $\OK$-lattice $\mathcal C=\bigoplus\mathfrak f_{ijk}$ of integral cubic forms and its sublattice $\mathcal C_z$ of forms vanishing at $z$, of rank nine. We compute the covolume of $\mathcal C_z$ in the scaled coordinates. Let $\varphi:\mathcal C\to K$ be evaluation at $z$. The image $\varphi(\mathcal C)=\sum\mathfrak f_{ijk}z_1^iz_2^jz_3^k$ equals $\fa_1\fa_2\fa_3\,\mathfrak c(z)^3$, where $\mathfrak c(z)=\sum_iz_i\fa_i^{-1}=\fa^{-1}$; this uses $(\mathfrak b_1+\mathfrak b_2+\mathfrak b_3)^3=\sum\mathfrak b_1^i\mathfrak b_2^j\mathfrak b_3^k$ for ideals. Thus $\varphi(\mathcal C)$ belongs to a finite set of ideals. The quotient $\mathcal C/\mathcal C_z\simeq\varphi(\mathcal C)$, and at each place the orthogonal complement of $\ker\varphi_v$ is mapped to $K_v$ by $\varphi_v$, which scales lengths by the length $|\varphi_v|$ of the scaled evaluation normal, the vector of the ten monomials in $(zD_0)_v$. Hence
\begin{equation*}
\operatorname{covol}(\mathcal C_z)=\operatorname{covol}(\mathcal C)\,\frac{\prod_v|\varphi_v|^{d_v}}{|D_K|^{1/2}\Nm\varphi(\mathcal C)}\asymp\prod_v|(zD_0)_v|^{3d_v}\asymp\mathcal R^3,
\end{equation*}
since the scaled lattice $\mathcal C$ has covolume $\asymp1$ (the substitution has determinant one at every place, as $abc=1$) and $|\varphi_v|\asymp|(zD_0)_v|^3$ (the normal contains the pure cubes).

Similarly, the rank-two $\OK$-lattice of linear forms $h$ with $h_i\in\fa_i^{-1}\fa_1\fa_2\fa_3$ (the coefficient ideals of integral linear forms twisted as in Definition~\ref{def:K-cubic-integral}) that vanish at $z$ has scaled covolume $\asymp\mathcal R$, by the same computation. Let $\mu_1'\le\mu_2'$ be its $K$-minima, attained by $h_1,h_2$. By Lemma~\ref{lem:K-minima}, $(\mu_1'\mu_2')^{\nK}\asymp\mathcal R$, so $\mu_1'^{\nK}\ll\sqrt{\mathcal R}$. Since $z_3\ne0$, every nonzero annihilator has a nonzero first or second coefficient, so $\mu_1'\gg1/b$ (a nonzero element of a fixed ideal has size $\gg1$ at some place) and $\mu_2'^{\nK}\ll\mathcal R\beta$.

We now construct nine $K$-linearly independent vectors in $\mathcal C_z$. Fix, for each monomial of degree two, a nonzero element of bounded size in the ideal needed to make its product with $h_1$ or $h_2$ integral; there are finitely many such ideals. The six products of $h_1$ with the quadratic monomials have scaled lengths $\ll\mu_1'/a^2$ at every place, and $(\mu_1'/a^2)^{\nK}\ll\sqrt{\mathcal R}/\alpha^2\ll T$. Choose a variable with nonzero coefficient in $h_1$, and add the products of $h_2$ with the three quadratic monomials in the two remaining variables. These nine cubics are independent: modulo $h_1$, the last three are independent because multiplication by the nonzero image of $h_2$ in a polynomial ring in two variables is injective. Ordering the weights of the quadratic monomials, we see that at most one of these last three has norm-length $O(\mathcal R\beta/\alpha^2)$ rather than $O(\mathcal R\beta/(\alpha\beta))=O(\mathcal R/\alpha)=O(T)$.

To count, we use the following principle. Let $M$ be an $\OK$-lattice of rank nine in a Euclidean space of dimension $9\nK$, and suppose that $M$ contains nine $K$-linearly independent vectors, eight of length at most $\tau$ and one of length at most $\tau'\ge\tau$. Then the number of points of $M$ in a ball of radius $\tau$ is $O_K(\tau^{9\nK}(\tau'/\tau)^{\nK}/\operatorname{covol}(M))$. Indeed, if $\omega_1,\dots,\omega_{\nK}$ is a $\mathbb Z$-basis of $\OK$, the $9\nK$ vectors $\omega_kv_j$ are $\mathbb Z$-linearly independent and span a sublattice $M''$ of finite index; eight groups of $\nK$ of them have length $\ll_K\tau$ and one group has length $\ll_K\tau'$. In each coset of $M''$, translate the half-open fundamental parallelepiped of $M''$ by the points counted. The translates have disjoint interiors and lie in the sum of a ball of radius $O(\tau)$ and a parallelepiped spanned by $\nK$ vectors of length $O(\tau')$, whose volume is $O(\tau^{9\nK}(1+\tau'/\tau)^{\nK})$ by slicing. Multiplying by the number of cosets cancels the index in the volume of the parallelepiped. We apply this with $\tau\asymp T^{1/\nK}$, $\tau'^{\nK}\asymp\max(T,\mathcal R\beta/\alpha^2)$ and $\operatorname{covol}(\mathcal C_z)\asymp\mathcal R^3$, and sum over the rows. This gives the weighted bound
\begin{equation*}
\ll T^9\frac{\alpha^2}{\gamma^2}\left(1+\frac{\mathcal R\beta}{T\alpha^2}\right)\ll T^9,
\end{equation*}
since $\beta\le\gamma$, $\gamma\ge1$ and $\mathcal R\ll T^{2/3}$. This completes the third case.
\end{proof}

Combining the two lemmas gives the orbit count required in Proposition~\ref{prop:aux14}.

\begin{lemma}\label{res:E:lemma:3}
The number of rational cubic orbits in Lemma~\ref{res:E:lemma:1} is $O_C(T^9\log^3(2T))$. In particular, let $a_E(\theta)$ be the number of nonidentity $3$-marks of a curve $E$ on a shell (that is, nonzero classes in $\operatorname{Sel}_3(E/K)$) whose orbit, scaled by $\lambda$, contains a form with the specified invariants that admits a witness as in \eqref{eq:E:1} with $CT^{\theta/\nK}$ in place of $CT^{2/(3\nK)}$. Then for every $\theta\le2/3$,
\begin{equation}
\sum_E a_E(\theta)\ll_C T^9\log^3(2T).
\label{eq:E:3}
\end{equation}
\end{lemma}

\begin{proof}
In the range of small $\alpha$ we use Lemma~\ref{res:E:lemma:1}. Otherwise we apply Lemma~\ref{res:E:lemma:2}; since $L_0\gg a$ and $L_0\ll T^{2/(3\nK)}$, there are $O(\log(2T))$ dyadic ranges for $L_0$. Together with the $O_C(\log^2(2T))$ triples of scales and the finitely many triples of ideals, this gives the orbit count, and \eqref{eq:E:3} follows from Lemma~\ref{lem:K-cubic-param}, as in the proof of Proposition~\ref{prop:aux14}. Each orbit is counted once; the proof never sums over all possible metrics.
\end{proof}

\subsection{Exceptional first shapes}\label{sec:aux44}

We now bound the cubics whose reduced frame is very unbalanced, that is, for which the norm $(c/a)^{\nK}$ of the ratio of the largest to the smallest reduced scale exceeds a power of $T$. The proof reuses the reduction and the shears of Section~\ref{sec:aux14}. We also record the resulting bound for pairs consisting of a curve and a $3$-Selmer class, which is the form in which it is applied in Sections~\ref{sec:orbital} and~\ref{sec:aux65}.

\begin{proposition}\label{prop:aux44}
Fix $T\ge2$, $C\ge1$ and $\lambda\in\OK\smallsetminus\{0\}$. Consider pairs $(\Lambda,f)$ consisting of an $\OK$-lattice $\Lambda\subset K^3$ with $C^{-1}\le\Nm\mathfrak d(\Lambda)\le C$ and a smooth ternary cubic form $f$ over $K$ without a $K$-rational flex, integral on $\Lambda$, that admit $g\in\mathrm{SL}_3(\Kinf)$ with $\|f(\mathbf xg^{-1})\|_\infty\le CT^{1/\nK}$. Let $a\le b\le c$ be the scales $a_1,a_2,a_3$ of Lemma~\ref{lem:K-cubic-frames} for $\Lambda$ and $g$, sorted by size, or scales comparable to them with $abc=1$, and call $(c/a)^{\nK}$ the shape ratio of the witness. A three-mark of a curve is a nonzero class in $\operatorname{Sel}_3(E/K)$, which gives a plane translation twist of the curve.

For fixed $0<\tau\le1/2000$, at most $O_{C,\tau,\lambda}(T^{10-\tau})$ rational orbits under \eqref{eq:K-cubic-action} admit such a witness with shape ratio $>T^\tau$. In particular, this bounds the number of curves in $\mathcal E_K(T^{12})$ whose invariants $(-3\lambda^4A,-27\lambda^6B)$, formed with their $\fg$-minimal pair, occur among such cubics. This applies in particular to $\lambda=1$ and to $\lambda=8$, and for every $\lambda$, by Proposition~\ref{prop:aux23}, boundedly many nonzero three-marks of one curve yield the same plane.

More generally, fix $0<\theta<1/20$. For each fixed $\lambda$, the number of pairs consisting of a curve and a three-mark for which some such representative of the $\lambda$-scaled orbit has shape ratio $>T^\theta$, or has a nonzero zero $z\in\Lambda$ with $|(zg)_v|\le C_*T^{2/(3\nK)}$ at every place, is $O_{C,C_*,\theta,\lambda}(T^{10-c\theta})$ for an absolute constant $c>0$. Since $s_2\ll_\epsilon T^\epsilon$ uniformly for every $\epsilon>0$ (Proposition~\ref{prop:aux36}), a bound of the same type, possibly with a smaller $c>0$, holds for such pairs that also carry a nonzero two-mark.
\end{proposition}

\begin{proof}
We first place each orbit in a box. Choose one witness for each orbit and apply Lemma~\ref{lem:K-cubic-frames}; as in the proof of Lemma~\ref{res:E:lemma:1}, transport the form to the lattice $\fa_1\oplus\fa_2\oplus\fa_3$, sort the scales, round the smallest and largest dyadically and adjust the middle one. The coefficients then satisfy $|f_{ijk}|_v^{1/d_v}\ll_CT^{1/\nK}a^ib^jc^k$ at every place, with the ratios unchanged up to fixed factors. If $T\alpha^2\gamma$ is too small, the coefficients of $x^3,x^2y,x^2z$ vanish and the first coordinate point is singular. If $T\alpha\beta^2$ is too small, the restriction to the first coordinate line $z=0$ is a multiple of $y^3$, so this line is a component or gives a rational flex. Consequently both quantities are $\gg_C1$, which bounds the consecutive ratios by $O_C(T^{1/\nK})$ and leaves $O_C(\log^2(2T))$ shapes.

Next we count the orbits of each shape. The integral shears of Lemma~\ref{res:E:lemma:1}, with entries in the ideals $\fa_j\fa_i^{-1}$ bounded at every place by $b/a,c/a,c/b$, preserve the enlarged box by expansion. By the stabilizer bound of Lemma~\ref{lem:K-cubic-param}(i), they give $\gg_C(\gamma/\alpha)^2$ forms per orbit, up to at most $27$ repetitions. Distinct rational orbits give disjoint sets. Among the ten numbers $T\alpha^i\beta^j\gamma^k$, only $T\alpha^3$ and $T\alpha^2\beta$ can be below a fixed positive constant, and their product over all ten is $T^{10}$. If $T\alpha^3\ge1$, the count \eqref{eq:K-cubic-idealcount} divided by the shear factor is $O_C(T^{10}(\alpha/\gamma)^2)$. Otherwise it is at most
\begin{equation*}
O_C\left(\frac{T^9}{\alpha\gamma^2}\left(1+\frac{\gamma}{T\alpha}\right)\right)=O_C(T^9),
\end{equation*}
using $\alpha\gamma^2=\gamma/\beta\ge1$ and $T\alpha^2\gamma\gg_C1$. Summing these estimates over the shapes with $\gamma/\alpha\gg T^\tau$ and over the finitely many triples of ideals proves the bound on orbits.

It remains to pass from orbits to curves and marks. The invariant pair is constant on each orbit and determines the $\fg$-minimal pair $(A,B)$, and hence the curve, also after the fixed scaling by $\lambda$. By Proposition~\ref{prop:aux23}, the translation twists of the plane together with its curve give fibers of bounded size; multiplying a defining equation by $\lambda$ does not change the plane. In the general range of shapes, the same computation gives $O_C((T^{10-2\theta}+T^9)\log^2(2T))$ rational orbits. For the zero witness, apply the orbit statement of Proposition~\ref{prop:aux14} with the cutoff $C_*T^{2/(3\nK)}$; it bounds the union of these orbits by $O_{C,C_*}(T^9\log^3(2T))$, for every fixed $\lambda$. Counting the marks in this union by Proposition~\ref{prop:aux23} proves the assertion for pairs without a two-mark. For pairs that also carry a nonzero two-mark, multiply by the pointwise bound for $s_2$ of Proposition~\ref{prop:aux36}, with its exponent chosen sufficiently smaller than $\theta$. Each orbit is counted once, however many witnesses or integral representatives it has.
\end{proof}

\section{Hermitian lattices over quadratic extensions}\label{sec:hermitian}

In this section we collect the facts about Hermitian lattices over the quadratic extension $F=K(\sqrt k)$ of $K$ on which the counting of Hermitian nets rests. Our counts are averages, over $\mathrm{SL}_3(\Finf)$, of the number of points of a lattice of Hermitian nets, so we need its covolume, a normalization of the Haar measure, and control of the local conditions. Section~\ref{sec:aux27} computes the covolume of the Hermitian lattice attached to a projective $\OF$-module and expresses the height of the curve through the invariants of the normalized determinant cubic; this normalization is used throughout the rest of the paper. Section~\ref{sec:aux42} fixes the Haar measure on $\mathrm{SL}_n(\Finf)$, computes the volume of the quotient by the automorphism group of a projective module for $n=2,3$, and proves the identity \eqref{eq:Q1:6} that unfolds a sum over nonzero module vectors along the first column; this identity is the basic tool of Sections~\ref{sec:binary}--\ref{sec:aux82}. The last two subsections concern the local conditions. Section~\ref{sec:aux31} shows that the local tests on the coefficients of a net depend on only finitely many digits, and that their densities depend on the field only through the local square classes of $k$ at a fixed finite set of primes; this is used for the summation over fields in Section~\ref{sec:periods}. Section~\ref{sec:aux43} proves the corresponding finite-precision statement for the local multiplicities $m_\fp$ of Lemma~\ref{res:I0:lemma:7}, which is needed in Section~\ref{sec:aux65}.

Throughout the section we use the notation of Section~\ref{sec:Kprelim} and Lemma~\ref{lem:K-quadratic}. The field $F=K[\theta]/(\theta^2-k)$ has $k\in K^\times\smallsetminus K^{\times2}$ and $(k)=\fm\fl\,\fb_k^2$, where $\fm,\fl$ are coprime squarefree integral ideals and $\fb_k$ is a fractional ideal; its conjugation is $\theta\mapsto-\theta$. We put $\fk=\fm\fl$, $w=\Nm\fk$ and $\ell=\Nm\fl$, and we let $\fe_k\mid2$ be the integral ideal with $\mathfrak d_{F/K}=4\fk\fe_k^{-2}$. Every prime of $\fl$ ramifies in $F$; we write $\mathfrak P_\fl$ for the $\OF$-ideal with $\mathfrak P_\fl^2=\fl\OF$ and put $\fb=\mathfrak P_\fl^{-1}$. We give $\Kinf$ its canonical Haar measure $\mu_K$, with $\operatorname{covol}(\OK)=|D_K|^{1/2}$, and $\Finf=F\otimes_{\mathbb Q}\mathbb R$ the measure $\mu_F$ equal to $2^{-\nK}$ times the canonical one, so that
\begin{equation}
\delta_F:=\operatorname{covol}_{\mu_F}(\OF)=2^{-\nK}|D_F|^{1/2}=\frac{|D_K|\,w^{1/2}}{\Nm\fe_k},\label{eq:K-deltaF}
\end{equation}
using $|D_F|=D_K^2\Nm\mathfrak d_{F/K}$ and $\Nm\mathfrak d_{F/K}=4^{\nK}w/(\Nm\fe_k)^2$. For a fractional $\OF$-ideal $\mathfrak J$ we have $\operatorname{covol}_{\mu_F}(\mathfrak J)=\delta_F\Nm_{F/\mathbb Q}\mathfrak J$. For $K=\mathbb Q$, $\mu_F$ is Lebesgue measure in the coordinates $1,\sqrt k/\sqrt{|k|}$ and $\delta_F$ is the number $\sqrt{|k|}/e_k$ with $e_k\in\{1,2\}$.

\subsection{Covolume and metric of Hermitian lattices}\label{sec:aux27}

We begin by computing the covolume of the Hermitian lattice attached to a projective module, and by relating the height of the curve to the invariants of the normalized determinant cubic.

The space $\Herm_3(F)$ of $3\times3$ matrices $X$ over $F$ with $\bar X^t=X$ is a $K$-vector space of dimension nine, and $\Herm_3(\Finf)=\Herm_3(F)\otimes_{\mathbb Q}\mathbb R$ is identified with $\Kinf^3\times\Finf^3$ by the three diagonal entries and the three entries above the diagonal. We give it the product measure $\mu_K^3\times\mu_F^3$. For a locally free $\OF$-module $P\subset F^3$ of rank three, let $\mathfrak d_P$ be the fractional $\OF$-ideal with $\wedge^3P=\mathfrak d_P\,(\epsilon_1\wedge\epsilon_2\wedge\epsilon_3)$, and put $a_P=\Nm_{F/\mathbb Q}\mathfrak d_P$. Let $\mathcal H(P)\subset\Herm_3(F)$ be the set of $X$ such that, for every prime $\fp$ of $K$ and every matrix $h$ whose columns form a basis of $P_\fp=P\otimes_{\OK}\mathcal O_\fp$ over $\OF\otimes_{\OK}\mathcal O_\fp$, the matrix $\bar h^tXh$ has diagonal entries in $\mathcal O_\fp$ and off-diagonal entries in $\fb_\fp$.

\begin{proposition}\label{prop:aux27}
With the notation above, $\mathcal H(P)$ is an $\OK$-lattice of rank nine in $\Herm_3(F)$, and its covolume is
\begin{equation*}
\operatorname{covol}\mathcal H(P)=|D_K|^{3/2}\Big(\frac{\delta_F}{\ell a_P}\Big)^3.
\end{equation*}

Let $U,T,r>0$, put $q=r/U$, and let $R>0$ be defined by $R^3=TU/w^{1/2}$; as in Section~\ref{subsec:K-sizes}, $R$ and the stripping scales below are sizes. Let $C$ be the determinant cubic of three slices in $\mathcal H(P)$, a ternary cubic form over $K$ in the first variables. Let $(A,B)$ be a $\fg$-minimal pair and suppose that $\lambda\in K^\times$ is such that $\lambda C$ has the ternary-cubic invariants $(-3A,-27B)$. Normalize the form lattice to covolume one by the common real homothety $\kappa>0$, the same at every place, with $\kappa^{9\nK}\operatorname{covol}\mathcal H(P)=1$; apply a paired change $X\mapsto\bar H^tXH$ with $H\in\mathrm{SL}_3(\Finf)$; and strip the three slices by the sizes $S_1,S_2,S_3$ with $S_1S_2S_3=R^3$, that is, divide the $i$th slice by the real scalar $S_i^{1/\nK}$ at every place. Call the resulting determinant cubic $C'$, a form over $\Kinf$, and put
\begin{equation*}
\mathscr H(C')=\prod_{v\mid\infty}\max\big(|4(I_3(C')/3)^3|_v,\ |27(J_3(C')/27)^2|_v\big).
\end{equation*}
Then
\begin{equation}
\mathscr H(C')=\left(\frac{\ell a_P\,\Nm\fe_k}{|D_K|^{3/2}\,|\NKQ(\lambda)|\,TU}\right)^{12}\prod_{v\mid\infty}\max(|4A^3|_v,|27B^2|_v).\label{eq:K-aux27-general}
\end{equation}
In particular, take the first lattice to be $\OK^3$ and the frame of the paired space to be the standard basis of $F^3$, whose $\OF$-span $\OF^3$ has index ideal $\mathfrak J_0=\Nm_{F/K}(\mathfrak d_P)^{-1}$ in $P$. If $(\lambda)=\fl\fr^{-1}\mathfrak J_0^{-1}\fg=\fg\,\fl\,\fr^{-1}\Nm_{F/K}(\mathfrak d_P)$ for an integral ideal $\fr$ with $\Nm\fr=r$, which is the normalization of Proposition~\ref{prop:aux24} (with $\det(L_1)=\OK$) forced by the local tests \eqref{eq:I0:6}, then
\begin{equation}
\mathscr H(C')=\Big(\frac{\varepsilon_Fq}{T}\Big)^{12}H(E_{A,B}),\qquad \varepsilon_F=\frac{\Nm\fe_k}{|D_K|^{3/2}}.\label{eq:K-aux27}
\end{equation}
Equivalently, the shell $T/2\le H(E)^{1/12}<T$ is the region $2^{-12}(\varepsilon_Fq)^{12}\le\mathscr H(C')<(\varepsilon_Fq)^{12}$. This description is unaffected by changes of the first basis by elements of $\mathrm{GL}_3(\Kinf)$ with $\prod_v|\det|_v=1$, in particular by $\mathrm{SL}_3(\Kinf)$. For $K=\mathbb Q$ one has $\varepsilon_F=e_k$.
\end{proposition}

\begin{proof}
We first compute the covolume for $P=\OF^3$. Then $\mathcal H(P)=\OK^3\times\fb^3$ in the coordinates above, so its covolume is $\operatorname{covol}(\OK)^3\operatorname{covol}_{\mu_F}(\fb)^3=|D_K|^{3/2}(\delta_F\Nm_{F/\mathbb Q}\mathfrak P_\fl^{-1})^3=|D_K|^{3/2}(\delta_F/\ell)^3$, since $\Nm_{F/\mathbb Q}\mathfrak P_\fl^2=\Nm_{F/\mathbb Q}(\fl\OF)=\ell^2$.

For general $P$ we compare with the free module locally. Fix $\fp$ and put $\mathcal O_{F,\fp}=\OF\otimes_{\OK}\mathcal O_\fp$, a semilocal Dedekind domain and hence a principal ideal domain. First, the local lattice $\mathcal H_\fp$ of the free module is preserved by $X\mapsto\bar k^tXk$ for $k\in\mathrm{GL}_3(\mathcal O_{F,\fp})$. Indeed, a diagonal entry of $\bar k^tXk$ is a sum of terms $\Nm_{F/K}(k_{ai})X_{aa}\in\mathcal O_\fp$ and of pairs $\bar k_{ai}X_{ab}k_{bi}+\overline{\bar k_{ai}X_{ab}k_{bi}}=\operatorname{Tr}_{F/K}(\bar k_{ai}X_{ab}k_{bi})$ with $a<b$, and $\operatorname{Tr}_{F/K}(\fb_\fp)\subseteq\mathcal O_\fp$ because every prime of $\mathfrak P_\fl$ is ramified and so divides the different $\mathfrak D_{F/K}$, whence $\fb\subseteq\mathfrak D_{F/K}^{-1}$; the off-diagonal entries lie in $\OF\fb\subseteq\fb$. Next, write a basis matrix of $P_\fp$ as $h=k_1\operatorname{diag}(\varpi_1,\varpi_2,\varpi_3)k_2$ with $k_1,k_2\in\mathrm{GL}_3(\mathcal O_{F,\fp})$ (elementary divisors). By the invariance just proved, $\mathcal H(P)_\fp$ is the image of $\mathcal H_\fp$ under $X\mapsto\bar k_1^{-t}\operatorname{diag}(\bar\varpi_i^{-1})X\operatorname{diag}(\varpi_i^{-1})k_1^{-1}$. The inner diagonal map multiplies the diagonal entry $X_{ii}$ by $\Nm_{F/K}(\varpi_i)^{-1}$ and the entry $X_{ij}$ by $(\bar\varpi_i\varpi_j)^{-1}$; its effect on the local index is the factor $\prod_i\Nm_{F/\mathbb Q}(\varpi_i)^{-1}\prod_{i<j}\Nm_{F/\mathbb Q}(\varpi_i\varpi_j)^{-1}=\prod_i\Nm_{F/\mathbb Q}(\varpi_i)^{-3}$ on the $\fp$-part, where $\Nm_{F/\mathbb Q}$ of a local element means the absolute norm of the ideal it generates. The outer map has unit determinant. Since the index of two commensurable lattices is the product of its $\fp$-parts, and $\prod_\fp\prod_i\Nm(\varpi_i)$ is the norm of $\mathfrak d_P$, the covolume is multiplied by $a_P^{-3}$. This is the same computation at split, inert and ramified primes.

For the second assertion, the paired change multiplies the determinant of each Hermitian matrix by $\Nm_{F_v/K_v}\det H_v=1$, so it does not change the determinant cubic. The homothety multiplies the determinant cubic by $\kappa^3$, and stripping substitutes $\operatorname{diag}(S_i^{-1/\nK})$, of determinant $R^{-3/\nK}$, at every place. Write $C=\lambda^{-1}C_0$, where $C_0$ has invariants $(-3A,-27B)$. Since $I_3(c\,f(\mathbf xM))=c^4(\det M)^4I_3(f)$ and similarly for $J_3$ with exponent $6$, the invariants of $C'$ at $v$ are those of $C_0$ multiplied by $\mu_v^4,\mu_v^6$ with $\mu_v=\kappa^3\lambda_v^{-1}R^{-3/\nK}$. Hence $\mathscr H(C')=\prod_v|\mu_v|_v^{12}\max(|4A^3|_v,|27B^2|_v)$, and
\begin{equation*}
\prod_v|\mu_v|_v=\frac{\kappa^{3\nK}}{R^{3}|\NKQ(\lambda)|}=\frac{\ell a_P}{\delta_F|D_K|^{1/2}}\cdot\frac{w^{1/2}}{TU}\cdot\frac1{|\NKQ(\lambda)|},
\end{equation*}
using $\kappa^{9\nK}=(\ell a_P/\delta_F)^3|D_K|^{-3/2}$. Inserting \eqref{eq:K-deltaF} gives \eqref{eq:K-aux27-general}. Under the stated normalization of $\lambda$, $|\NKQ(\lambda)|=\Nm\fg\,\ell\,a_P/r$, because $\NKQ\Nm_{F/K}\mathfrak d_P=a_P$; with $H(E_{A,B})=\Nm\fg^{-12}\prod_v\max(|4A^3|_v,|27B^2|_v)$ this gives \eqref{eq:K-aux27}. A change of the first basis by $M\in\mathrm{GL}_3(\Kinf)$ multiplies $\mathscr H$ by $\prod_v|\det M_v|_v^{12}$. For $K=\mathbb Q$, $\Nm\fe_k=e_k$ and $D_K=1$.
\end{proof}

\subsection{Haar measure and column unfolding over quadratic extensions}\label{sec:aux42}

We next fix the Haar measure on $\mathrm{SL}_n(\Finf)$ used throughout the paper, compute the volume of the quotient by the automorphism group of a projective module, and prove the identity that unfolds a sum over the nonzero vectors of a module along the first column. Here $F$ is the quadratic field extension of $K$ above, a number field of degree $2\nK$; the argument uses only that $F$ is a number field, and the infinitude of $\OF^\times$ plays no role, because the unfolding is organized by content ideals rather than by generators.

\begin{proposition}\label{prop:aux42}
Let $F/K$ be a quadratic extension of number fields, and give $\Finf$ the measure $\mu_F$ and $\Finf^n$ the measure $\mu_F^n$. Let $\delta_F$ be the covolume of $\OF$, as in \eqref{eq:K-deltaF}. For a full $\OF$-module $P\subset F^n$ with $n=2,3$, write $\mathrm{SL}(P)$ for its group of automorphisms of determinant one, and put $a_P=\Nm_{F/\mathbb Q}\mathfrak d_P$. Give $G_n=\mathrm{SL}_n(\Finf)$ the Haar measure that disintegrates over the first column with the measure $\mu_F^n$ on the column and the measure $du\,dg_{n-1}$ on the stabilizer, consisting of the blocks $\left(\begin{smallmatrix}1&u\\0&g_{n-1}\end{smallmatrix}\right)$, with $du=\mu_F^{n-1}$, starting with volume one for $n=1$. Then
\begin{equation*}
\operatorname{vol}(\mathrm{SL}(P)\backslash G_n)=\delta_F^{\,n^2-1}\prod_{i=2}^n\zeta_F(i),
\end{equation*}
where $\zeta_F(i)=\sum_{\mathfrak J\ne0}(\Nm_{F/\mathbb Q}\mathfrak J)^{-i}$ is the Dedekind zeta function of $F$, the sum running over nonzero integral ideals of $\OF$. In each rank there are $h_F$ isomorphism classes of modules, where $h_F$ is the class number of $F$.
\end{proposition}

\begin{proof}
The proof has three steps. First we check that the measure is a well-defined Haar measure and that the quotients make sense. Next we recall the structure of projective $\OF$-modules and compute the stabilizers of module vectors. Finally we unfold and compute the volumes by induction on $n$.

The column space is the set of vectors in $\Finf^n=\prod_wF_w^n$ that are nonzero in each factor $F_w\in\{\mathbb R,\mathbb C\}$, where $w$ runs over the archimedean places of $F$; it has full measure. On any chart, choose a section of determinant one with the given first column and multiply it on the right by the stated stabilizer. The fiber measure is both left and right invariant, by the multiplication law for rows and the determinant condition. A change of section acts by left translation on the fiber, and the action on the base preserves $\mu_F^n$, because $|\Nm_{F_w/\mathbb R}\det g_w|=1$ for $g\in G_n$; this proves left invariance. The group $G_n$ is unimodular: conjugation, being a composition of left and right multiplications, acts on all matrices with real determinant one, and it fixes the scalar complement of the trace-zero matrices, so the derivative of conjugation has determinant one on the Lie algebra. Hence inversion interchanges the two quotient conventions without a factor. The module groups are discrete, since preserving a full additive lattice is a discrete matrix condition. Quotient integrals below may be computed on measurable fundamental sets: take a countable cover by open sets on which the projection is injective (by discreteness), and at each step remove the images of all earlier sets.

We now recall the module facts used in the calculation, using the arithmetic of invertible fractional ideals and the finiteness of the class group of $F$. A full module splits into ideals: project it onto a coordinate ideal and split this projection. For an invertible ideal $J$, write $1=\sum a_ib_i$ with $a_i\in J$, $b_i\in J^{-1}$, and lift $x\in J$ by summing chosen lifts of the $a_i$ multiplied by $b_ix$; then iterate on the kernel. Two ideal summands $J,J'$ can be replaced by $\OF,JJ'$ up to isomorphism. Indeed, scale them to coprime integral representatives (after fixing an integral $J$, choose by the Chinese remainder theorem a nonzero element of $J'^{-1}$ that generates it locally at the primes of $J$); then the sum map onto $\OF$ has kernel isomorphic to the product. Thus modules are classified by their rank and determinant class, each class being realized by an ideal plus free summands, and the determinant can be adjusted by units of $\OF$ on a summand. Write $V_j$ for the quotient volume in rank $j$.

Next we describe the orbits of nonzero vectors and their stabilizers. For $0\ne v\in P$ let $I=\{\phi(v):\phi\in\operatorname{Hom}(P,\OF)\}$, an integral ideal of $\OF$. Taking the gcd of the coordinates locally gives $Fv\cap P=I^{-1}v$. The corresponding quotient is torsion free, since it embeds in the vector space modulo $Fv$, and so it splits off by the ideal argument. Every $I$ occurs: if $\det Q$ lies in the class of $I\det P$, then $I^{-1}\oplus Q$ is isomorphic to $P$, and we may take $1$ in the first summand. Two such vectors with the same content ideal are related by a module automorphism carrying one to the other, because their complements are isomorphic; the determinant of this automorphism is a unit of $\OF$, and it can be adjusted to one on the complement, which has rank $n-1\ge1$. Choose a frame over $F$ of determinant one with first column $v$ and other columns spanning the complement. In these coordinates $P=I^{-1}\oplus Q$, with $\det Q=I\det P$ as ideals. The stabilizer of $v$ in $\mathrm{SL}(P)$ is the extension of $\mathrm{SL}(Q)$ by the rows $\operatorname{Hom}(Q,I^{-1})$, and its row covolume is
\begin{equation*}
\delta_F^{\,n-1}\Nm(I)^{-(n-1)}/\Nm(\det Q)
 =\frac{\delta_F^{\,n-1}}{\Nm(I)^n a_P},
\end{equation*}
with $\Nm=\Nm_{F/\mathbb Q}$. Indeed, computing with local bases, the row lattice has determinant ideal $I^{-(n-1)}(\det Q)^{-1}$, and by local comparison of indices with the free lattice, an $\OF$-module of rank $j'$ in $F^{j'}$ has covolume $\delta_F^{\,j'}$ times the norm of its determinant ideal. The quotient volume of the fiber is this row covolume times $V_{n-1}$: in a right quotient, first reduce the lower block and then translate the row into a fundamental domain for the row lattice.

Finally we unfold. Unfolding the sum over nonzero vectors in $G_n/\mathrm{SL}(P)$ along these orbits, we obtain, for every nonnegative integrable $f$ on $\Finf^n$,
\begin{equation}
\int\sum_{0\ne v\in P} f(gv)\,dg_n=
 \frac{\delta_F^{\,n-1}}{a_P}\zeta_F(n)V_{n-1}\int f(x)\,d\mu_F^n(x) .\label{eq:Q1:6}
\end{equation}
Indeed, for a single orbit the translated fundamental sets tile the quotient by the stabilizer of the vector, and the change of frame above gives the stated disintegration along the column. The series over ideals converges, since $n\ge2>1$ and $\zeta_F$ converges absolutely to the right of $1$. So far we have not assumed that $V_n<\infty$.

Now fix a bounded box $\mathcal B\subset\Finf^n\simeq\mathbb R^{2\nK n}$ with nonempty interior, take $f=\mathbf1_{L\mathcal B}$, divide by $\mu_F^n(L\mathcal B)$ and let $L\to\infty$. Pointwise the limit is $1/\operatorname{covol}(gP)=1/(\delta_F^na_P)$: tile by translates of a fixed bounded fundamental parallelepiped of the lattice and sandwich between dilates of the box whose boundary layers have constant width. To obtain an integrable majorant, subdivide $L\mathcal B$ into $O(L^{2\nK n})$ cubes of a fixed side $b$ with $b^{2\nK n}>\delta_F^na_P$ times the density of $\mu_F^n$ in the chosen coordinates. By subtraction, each cube contains at most one plus the number of nonzero lattice points in the cube of side $2b$ centered at the origin. This latter number is at least one, since by its volume the cube of side $b$ overlaps itself when projected modulo the lattice. Its integral is finite by the unfolding identity and induction. Dominated convergence now gives $V_n=\delta_F^{\,2n-1}\zeta_F(n)V_{n-1}$, which yields the asserted formula. The number of isomorphism classes of modules of a given rank is the number of determinant classes, namely $h_F$.
\end{proof}

\subsection{Local coefficient lattices and local constancy}\label{sec:aux31}

In the summation over fields in Section~\ref{sec:periods}, the local conditions at a fixed finite set of primes are imposed by tests on the coefficients of a net. We now show that these tests depend on only finitely many digits of the coefficients, and that their densities depend on the field only through the local square classes of $k$ at the chosen primes.

We first fix local coordinates. Let $\fp$ be a prime of $K$ and suppose that $v_\fp(k)=v_\fp(\fk)\in\{0,1\}$; this can always be arranged for finitely many $\fp$ by multiplying $k$ by the square of an element of $K^\times$, by weak approximation. Put $\mathcal O_{F,\fp}=\OF\otimes_{\OK}\mathcal O_\fp$. The discriminant of $\mathcal O_\fp[\theta]$ is $4k$, so $2\mathcal O_{F,\fp}\subseteq\mathcal O_\fp[\theta]$, and since $\mathcal O_{F,\fp}\cap K_\fp=\mathcal O_\fp$ there are $t,s\in\mathcal O_\fp$ with $s\mid2$ such that $1,\omega_\fp=(t+\theta)/s$ is an $\mathcal O_\fp$-basis of $\mathcal O_{F,\fp}$; one has $\fe_{k,\fp}=s\mathcal O_\fp$, and for $\fp\nmid2$ one may take $t=0$, $s=1$. Let $\pi_\fl$ be a generator of $\fl\mathcal O_\fp$ (so $\pi_\fl=1$ if $\fp\nmid\fl$) and put $\rho_\fp=\theta/\pi_\fl$ and $d_\fp=k/\pi_\fl$. Then $\rho_\fp^2=d_\fp/\pi_\fl$, $\bar\rho_\fp=-\rho_\fp$, and $\fb_\fp=\mathcal O_{F,\fp}+\rho_\fp\mathcal O_{F,\fp}$; at $\fp\mid\fl$ this is $\rho_\fp\mathcal O_{F,\fp}=\theta^{-1}\mathcal O_{F,\fp}$, because $\theta$ is a uniformizer of the ramified prime and $\theta\rho_\fp=d_\fp$ is a unit. We use the $\mathcal O_\fp$-basis $1,\omega_\fp$ of $\mathcal O_{F,\fp}$ and the corresponding basis $1,\rho_\fp$ or $1,\rho_\fp\omega_\fp\theta^{-1}$ of $\fb_\fp$ at $\fp\nmid\fl$ or $\fp\mid\fl$, respectively; the matrices converting between these bases and the coordinates $1,\rho_\fp$ of $F_\fp$ have entries in $s^{-1}\pi_\fl^{-1}\mathcal O_\fp$ and $\mathcal O_\fp$.

\begin{proposition}\label{prop:aux31}
Fix integral ideals $\fr,\fm$ with $\fm$ squarefree, an integral ideal $\fg$ in the fixed set of representatives, and a finite set $S$ of primes of $K$ containing the primes dividing $6\fm\fr$. Let $k$ vary over the elements of $K^\times\smallsetminus K^{\times2}$ with $(k)=\fm\fl\fb_k^2$, $\fl$ squarefree and coprime to $\fm$, and $v_\fp(k)=v_\fp(\fm\fl)$ for $\fp\in S$; write $F=K(\sqrt k)$, $\fb=\mathfrak P_\fl^{-1}$, and use the local coordinates above. At each $\fp\in S$, consider triples of Hermitian slices $A_1,A_2,A_3$ in local free module coordinates, with diagonal coefficients in $\mathcal O_\fp$ and off-diagonal coefficients in $\fb_\fp$. Let $c_\fp\in K_\fp^\times$ have valuation $v_\fp(\fg\fl\fr^{-1})$, define $C_\fp=c_\fp\det(\sum_ix_iA_i)$, and let $A_\fp=-I_3(C_\fp)/3$ and $B_\fp=-J_3(C_\fp)/27$. Put $g_\fp=v_\fp(\fg)$. Then the following tests depend only on the coefficient coordinates, each to a precision $\fp^N$ with $N$ depending only on $K$, $S$, $\fm$ and $\fr$: that $A_\fp\in\fp^{4g_\fp}$ and $B_\fp\in\fp^{6g_\fp}$; that $A_\fp,B_\fp$ do not lie simultaneously in $\fp^{4g_\fp+4}$ and $\fp^{6g_\fp+6}$; and that $v_\fp(\fm)\le v_\fp\big(6(-4A_\fp^3-27B_\fp^2)\big)-12g_\fp$. The same holds at $\fp^a\Vert\fr$ for the image chart, which imposes membership in the residue image of $t\rho_\fp\det(X,CU,\bar CV)$, in the multilinear variables $X,U,V$, modulo $\fp^a\rho_\fp\mathcal O_{F,\fp}$; here $t\in\mathcal O_\fp$, $C\in M_3(\mathcal O_{F,\fp})$, and bars denote conjugation. None of these tests depends on the choice of $c_\fp$. Moreover, the Haar density of the set of triples passing each test depends on $k$ only through the classes $kK_\fp^{\times2}$, $\fp\in S$. In particular, for fixed $\fm,\fr,\fg,S$ the densities are functions on the finite group $\prod_{\fp\in S}K_\fp^\times/K_\fp^{\times2}$, and the class of $k$ in this group is determined by $k$ modulo $\fp^{2v_\fp(2)+1+v_\fp(k)}$ at each $\fp\in S$.
\end{proposition}

\begin{proof}
Let $S_0$ be a symmetric matrix of linear forms over $K_\fp$ and $[v]_\times$ the skew-symmetric matrix of the cross product with a column $v$ of linear forms. Every Hermitian matrix over $F_\fp=K_\fp\oplus K_\fp\rho_\fp$ is uniquely of the form $S_0+\rho_\fp[v]_\times$: assign the $K_\fp$-part of an off-diagonal entry symmetrically and the $\rho_\fp$-part skew-symmetrically, using $\bar\rho_\fp=-\rho_\fp$. In the chosen bases, the coordinates of $S_0$ and $v$ are linear in the lattice coordinates with denominators dividing $s\pi_\fl$, a divisor of a fixed power of $2$ times $\pi_\fl$. Since $\rho_\fp^2=d_\fp/\pi_\fl$, expanding the determinant (or computing with the three skew entries) gives
\begin{equation*}
\pi_\fl\det(S_0+\rho_\fp[v]_\times)=\pi_\fl\det S_0+d_\fp\,v^tS_0v.
\end{equation*}
The coefficients of this cubic are polynomials in $d_\fp$, $\pi_\fl$ and the lattice coordinates, with fixed denominators. The same is true of the invariants of $C_\fp$, after the fixed denominators coming from $c_\fp$ and from the normalization of the invariants. Hence each of the polynomial conditions of integrality or divisibility uses only finitely many digits. Multiplying $c_\fp$ by a unit $u$ multiplies $A_\fp,B_\fp$ by $u^4,u^6$, which affects none of the tests.

For the image chart, multiplication in $\mathcal O_{F,\fp}$ and conjugation are polynomial in $t,s,k$ in the chosen basis, with denominators dividing a fixed power of $s$. Express the output in the basis $\rho_\fp,\rho_\fp\omega_\fp$ of $\rho_\fp\mathcal O_{F,\fp}$. The conversion involves only fixed denominators: since $\rho_\fp\theta=d_\fp$, the matrices converting between these bases and the chosen coordinates of $\fb_\fp$, in both directions, have denominators dividing fixed multiples of $s\,d_\fp$, and $v_\fp(d_\fp)\le v_\fp(\fm)$. Thus membership modulo $\fp^a$ is an existential test on a finite set of residues of $t,C$ and of the coefficients in those coordinates; the input precision may need to be increased by the fixed valuations of the denominators. The test uses the coefficient tensor in the three distinct variables, rather than a diagonal evaluation.

It remains to prove the dependence on $k$. Each test is defined intrinsically by the following data: the algebra $F_\fp$ with its involution, the $\mathcal O_{F,\fp}$-module $\fb_\fp$, the ideal $\rho_\fp\mathcal O_{F,\fp}$, and the valuation of $c_\fp$. Indeed, the local Hermitian lattice is the set of Hermitian matrices with diagonal in $\mathcal O_\fp$ and off-diagonal entries in $\fb_\fp$, and the integrality tests are invariant under $c_\fp\mapsto uc_\fp$, while in the image chart a unit change of $\rho_\fp$ is absorbed by $t$. If $k'=y^2k$ with $y\in K_\fp^\times$ and $v_\fp(k')=v_\fp(k)$, then $y$ is a unit, and $\theta'\mapsto y\theta$ defines an isomorphism $K_\fp(\sqrt{k'})\to K_\fp(\sqrt k)$ commuting with the involutions. It maps $\mathcal O_{F',\fp}$ onto $\mathcal O_{F,\fp}$, $\fb'_\fp$ onto $\fb_\fp$ and $\rho'_\fp\mathcal O_{F',\fp}$ onto $\rho_\fp\mathcal O_{F,\fp}$, and it is $\mathcal O_\fp$-linear, so it maps the accepted sets bijectively and preserves Haar measure. Thus each density depends only on the class $kK_\fp^{\times2}$; the valuation $v_\fp(\fl)$ is determined by this class and $v_\fp(\fm)$, since $v_\fp(k)\in\{0,1\}$. Finally, by the local square theorem, a unit $x\equiv1\pmod{\fp^{2v_\fp(2)+1}}$ is a square in $K_\fp$, so the class of $k$ depends only on $k$ modulo $\fp^{2v_\fp(2)+1+v_\fp(k)}$. Taking common precisions over the finitely many $\fp\in S$, each test accepts a subset of the residue coefficient lattice of rank $27$ over $\mathcal O_\fp$, so its Haar density is the number of accepted residues divided by the total number of residues.
\end{proof}

For $K=\mathbb Q$, the class of $k=sm\ell$ in $\prod_{p\in S}\mathbb Q_p^\times/\mathbb Q_p^{\times2}$ is determined by $\ell$ modulo $4m\prod_{p\in S}p$ for fixed $s,m$, so the densities are periodic in $\ell$.

\subsection{Finite precision for paired lattice multiplicities}\label{sec:aux43}

Finally we prove a finite-precision statement for the local multiplicities $m_\fp$ of Lemma~\ref{res:I0:lemma:7}, which count the lattice pairs passing the local tests. We show that $m_\fp$ is determined by boundedly many digits of the local data and of $k$, and that on a height shell only primes of norm bounded by a polynomial in $T$, and precisions logarithmic in $T$, are involved. This is used in Section~\ref{sec:aux65}.

\begin{proposition}\label{prop:aux43}
Let $\fm,\fl,\fr$ be integral ideals with $\fm,\fl$ squarefree and $\fm$ coprime to $\fl\fr$, and let $k\in K^\times$ with $(k)=\fm\fl\fb_k^2$ generate a quadratic field $F=K(\theta)$, $\theta^2=k$. Fix a prime $\fp$ with $v_\fp(k)=v_\fp(\fm\fl)$, use the local quantities $\rho_\fp,d_\fp$ of Section~\ref{sec:aux31}, and let $e=v_\fp(\fr)$ and $f=v_\fp(\fl)$. Consider a generator, as in Section~\ref{sec:aux1}, that passes the local tests at $\fp$ in local bases of the paired module and integral first bases. The local count $m_\fp$ counts the pairs of lattice homothety classes, taken separately in the two spaces, that pass the tests, including the multiplier condition $v_\fp(\lambda)=e-f$ and the unit alternating chart of Section~\ref{sec:aux1} at $\fp^e$. Let $d_0$ be the degree of the derivative resultant in the cubic coefficients, and suppose that the nonnegative integer $B$ bounds all factor valuations (normalized so that each uniformizer of $F_\fp$ has valuation one) of the derivative resultants of the three contraction cubics of the starting generator. Put $L_0=3(6+2B+3d_0)$ and $N=6L_0+e+5$. Then, on this passing locus, $m_\fp$ is determined by the local quadratic data and by the frame coefficients in the bases of Section~\ref{sec:aux31} modulo $\fp^N$. For fixed $\fm,\fr$ it suffices to know $k$ modulo $\fp^{N+3+2v_\fp(2)+v_\fp(k)}$. Suppose that $E$ lies in a height shell $T/2\le H(E)^{1/12}<T$, that $x_0$, $\fm$, $\fn=\fl\fr^2$ arise from a binary quartic satisfying the hypotheses of Proposition~\ref{prop:aux18} for some $Z\ge1$, and that the $\fg$-minimal pair $(A,B)$ lies in the fundamental domain of \cite[Proposition~2.1]{BSW2}. Then only primes of norm bounded by a fixed polynomial in $T$, and precision $O(1+\log_{\Nm\fp}T)$, are needed. The statement concerns only the local count; it does not test the global mark or its assignment.
\end{proposition}

\begin{proof}
The proof has three parts. We first show that $m_\fp$ is determined modulo $\fp^N$ for a fixed $k$, then allow $k$ to vary, and finally bound the primes and precisions needed on a height shell.

We use the enumeration \eqref{eq:I0:12}--\eqref{eq:I0:14} in Lemma~\ref{res:I0:lemma:7}. For each contraction cubic $F_i$, $1\le i\le3$, write $F_i=\pi^{q_i}F_i^0$ with $F_i^0$ primitive (of minimum coefficient valuation zero), and put $d_i=v(\mathcal D_\partial(F_i^0))$, where $\mathcal D_\partial$ is the resultant of the three first partial derivatives. Here $\pi$ is a uniformizer in the chosen factor of $F_\fp$, $v$ is its normalized valuation, and $t'_\fp=v(\pi_\fp)\in\{1,2\}$ for a uniformizer $\pi_\fp$ of $K_\fp$. In the notation of Lemma~\ref{res:I0:lemma:7}, $b_0=0$ because the starting multiplier passes, and $D_0=3\max(0,-v(\rho_\fp))\le3$: at $\fp\mid\fl$ the extension is ramified and $v(\rho_\fp)=v(\theta)-v(\pi_\fl)=1-2=-1$, and otherwise $\rho_\fp$ is integral. Thus
\begin{equation*}
-3\le q_i\le B/d_0,\quad 0\le d_i\le B+3d_0,\quad
 3(D_0+|q_i|+d_i)\le L_0.
\end{equation*}
The last quantity bounds the largest exponent of an elementary divisor. In each paired factor, enumerate all submodules between $\pi^{L_0}\mathcal O^3$ and $\mathcal O^3$ that are not contained in $\pi\mathcal O^3$, where $\mathcal O$ is the ring of integers of the factor, and use $\pi_\fp^{L_0}\mathcal O_\fp^3$ and $\mathcal O_\fp^3$ for the first lattice. This may produce extra candidates, but none twice modulo homothety. Take integral basis matrices $G',H'$ of these lattices. The required scalar exponent is
\begin{equation*}
j_0=-\big(v_\fp(\det G')+v_\fp(\Nm_{F/K}\det H')\big)/3,
\end{equation*}
and we reject the candidate if this is not an integer. The first determinant valuation is at most $3L_0$, and, summing residue degrees, the paired norm valuation is at most $6L_0$. Thus $-3L_0\le j_0\le0$. Integral basis matrices, even if they are not invertible modulo $\fp$, send the local Hermitian coefficient lattice $\mathcal H$ into itself, by expansion and because $\operatorname{Tr}_{F/K}(\fb_\fp)\subseteq\mathcal O_\fp$ (proof of Proposition~\ref{prop:aux27} and Section~\ref{subsec:local-population}). Changing the input by an element of $\fp^N\mathcal H$ therefore changes the transformed tensor by an element of $\fp^{N-3L_0}\mathcal H$. This preserves membership and the residue of the unit alternating chart of Section~\ref{sec:aux1}, in which the unit and invertibility conditions are decidable modulo $\fp^e$ for $e>0$. The multiplier after this scalar is correct by construction. Counting the successes gives $m_\fp$ itself, rather than the density of the chart.

Next we let $k$ vary. Let $k'\in K^\times$ with $k'/k\equiv1\pmod{\fp^{M}}$, $M=N+3+2v_\fp(2)$, and the same $\fm,\fr$. Then $v_\fp(k')=v_\fp(k)$, so $f$ is unchanged, and $k'/k=1+x$ with $v_\fp(x)\ge M>2v_\fp(2)$. By Hensel's lemma $1+x=y^2$ with $y\equiv1\pmod{\fp^{v_\fp(x)-v_\fp(2)}}$, so $y\equiv1\pmod{\fp^{N+3}}$: indeed $y=1+z$ with $z^2+2z=x$, and the Newton iteration from $z_0=x/2$ converges with $v_\fp(z)=v_\fp(x)-v_\fp(2)$. Identify $\theta_{k'}$ with $y\theta$. Under this isomorphism the maximal orders agree, and $\rho'_\fp$ maps to $y\rho_\fp$ (we use the same $\pi_\fl$). The bases of Section~\ref{sec:aux31} for the upper entries therefore agree to precision $\fp^N\fb_\fp$ (including the loss at the primes above $2$), and the chart is unchanged since $y$ is a local unit of $K_\fp$. This proves the finite-precision statement for varying $k$ as well.

On rational frames with the proposed curve $E$, the starting multiplier can be tested with either nonzero invariant: for $j=4$ or $6$, take the valuation of the ratio of the corresponding invariant to $-3A$ or $-27B$ respectively, and divide by $j$, using the transformation of the multiplier in Section~\ref{sec:aux1}. For bounded valuations this requires only enough digits to determine that valuation, after clearing the fixed polynomial denominators and the local denominators of the entries. This test presupposes the identification of the Jacobian over $K$.

Finally we bound the valuations needed on the assigned shell, uniformly and without any assumption on the distribution of large prime factors. Fix, for each class of $\Cl(K)$, two integral representatives with coprime supports, and let $\mathfrak c$ be the one of the class of $(\fl\fr)^{-1}$ that is not divisible by $\fp$. By Lemma~\ref{lem:K-balanced} we may write $\fl\fr\mathfrak c=(h)$ with $h\in\OK$ balanced, so that $|h|_v^{\nK/d_v}\asymp\Nm(h)=\ell r\Nm\mathfrak c\ll\ell r$ at every archimedean place, and $v_\fp(h)=e+f$. Since $(x_0)=\mathfrak u\fn^{-1}\fg^2$ with $\fn=\fl\fr^2$ (Proposition~\ref{prop:aux18}), the element $h^2x_0$ lies in $\fl\mathfrak u\mathfrak c^2\fg^2\subseteq\OK$, and $(h^3y_0\theta)^2=(h^2x_0)^3+h^4A(h^2x_0)+h^6B$, so $h^3y_0\theta\in\OF$. Take the integral section $M_h$ obtained from \eqref{eq:I0:5} with parameters $h^2x_0,\ h^3y_0\theta,\ h^4A$; its absolute multiplier relative to $E$ is $h$. Let $R_i$ be its three derivative resultants; by the smooth contraction argument of Lemma~\ref{res:I0:lemma:7}, they are nonzero elements of $\OF$. For the starting local frame we have, in any factor,
\begin{equation}
v(\mathcal D_\partial(F_i))=v(R_i)-2d_0 t'_\fp f.\label{eq:Q2:17}
\end{equation}
Indeed, over an algebraic closure the marked line is related to this section by three linear changes and a scalar. The contraction in slot $i$ changes by a scalar $a_i$ and a substitution $g_i$, where $a_i\det g_i$ equals the common multiplier ratio, as in Lemma~\ref{res:I0:lemma:7}; in the base normalization its valuation is $e-f-v_\fp(h)=-2f$. The transformation of the resultant by powers of the determinant in that lemma gives the factor $(a_i\det g_i)^{d_0}$: scalar multiplication gives the exponent $d_0$, and the exponent for the substitution follows by taking $g_i=x1_3$ for a cubic. This remains true after a splitting extension, and unit factors do not affect the valuation.

We bound the archimedean sizes through the products $\mathcal M(x)=\prod_\sigma\max(1,|\sigma(x)|)$ over the embeddings $\sigma$ of $K$ (or of $F$), which satisfy $\mathcal M(xy)\le\mathcal M(x)\mathcal M(y)$ and $\mathcal M(x+y)\le2^{[K:\mathbb Q]}\mathcal M(x)\mathcal M(y)$. By Proposition~\ref{prop:aux18}, $wU^2\ll T^2/Z^2\le T^2$ and $U\ge r$, so $\ell r\le wr^2\ll T^2$, and $|h|_v^{\nK/d_v}\ll T^2$ at every place. The coefficients of the quartic satisfy $|c_j|_v\le(CT^2Z^2)^{d_v/\nK}$ at every place, and $Z\ll T$ because the leading coefficient $a$ is a nonzero element of a fractional ideal from a finite set, so that $\Nm(a)\gg1$. Hence $\mathcal M(H_0)\ll T^{O(1)}$, and $\mathcal M(a^{-1})\le\mathcal M(a)/|\NKQ(a)|\ll T^{O(1)}$, so $\mathcal M(x_0)\ll T^{O(1)}$. Since $(A,B)$ lies in the fundamental domain of \cite[Proposition~2.1]{BSW2}, its local heights are balanced and $|A|_v^{\nK/d_v}\ll T^4$, $|B|_v^{\nK/d_v}\ll T^6$ at every place. Consequently $h^2x_0$, $h^4A$ and $h^6B$ have $\mathcal M\ll T^{O(1)}$, and the ordinate $h^3y_0\theta$, whose square is $(h^2x_0)^3+h^4A(h^2x_0)+h^6B$, has $\mathcal M\ll T^{O(1)}$ as an element of $F$. The coefficients of the contraction cubics are fixed polynomials in these three quantities, and $R_i$ is a polynomial of degree $d_0$ in those coefficients, so $1\le|\Nm_{F/\mathbb Q}R_i|\le\mathcal M(R_i)\ll T^{c_0}$ for a constant $c_0$ depending only on $K$. Since each nonnegative factor valuation of $R_i$ is at most the valuation of $\Nm_{F/\mathbb Q}R_i$ at the rational prime below $\fp$ divided by the residue degree, it follows from \eqref{eq:Q2:17} that $B=O(1+\log_{\Nm\fp}T)$ suffices. Also $e\ll1+\log_{\Nm\fp}T$. Outside the primes dividing $\fl\prod_i\Nm_{F/K}(R_i)$, integrality and \eqref{eq:Q2:17} give $D_0=0$ and all $q_i,d_i=0$, and then \eqref{eq:I0:14} forces the standard pair alone, which passes. The primes dividing $\Nm_{F/K}(R_i)$ have norm at most $|\Nm_{F/\mathbb Q}R_i|\ll T^{c_0}$. This proves the polynomial bound on all primes needed, without truncating at a fixed level.
\end{proof}

\section{Effective equidistribution of periods}\label{sec:periods}

In this section we prove the equidistribution statement that produces the main term in the thick range. Fix a quadratic extension $F=K(\sqrt k)$ and a projective $\OF$-module $P$ of rank three. The Hermitian lattice $M_P$ of Section~\ref{sec:hermitian} is an $\OK$-lattice of rank nine in the real space $V=\Herm_3(\Finf)$, of dimension $9\nK$. It determines a closed orbit of $\mathrm{SL}_3(\Finf)$ in a space of $\OK$-lattices in $\Kinf^9$, and the average over this orbit of the number of $K$-independent triples of lattice vectors in a fixed region is a period. We show that this period agrees with the corresponding average over the whole space, up to an error that saves a power of $w=\Nm\fk$, and that the main terms, summed over the quadratic extensions, give the constant in the main term. Section~\ref{sec:aux20} counts squarefree ideals with prescribed local behaviour at a finite set of places, with the weight that arises when we sum over quadratic extensions, and Section~\ref{sec:aux29} uses this count to sum period bounds over all labels. Section~\ref{sec:aux33} proves the period bound itself, by combining the effective equidistribution theorem of Einsiedler, Margulis and Venkatesh~\cite{EMV} for the group $\Res_{K/\mathbb Q}\mathrm{SL}_9$ with a lower bound for the discriminant of the orbit and an exact computation of the ambient mean. Section~\ref{sec:aux55} extends the comparison to congruence covers of arbitrary level, at the cost of the square root of the index of the cover. These results are used in Sections~\ref{sec:orbital}, \ref{sec:thin}, \ref{sec:aux65}, \ref{sec:reduction} and~\ref{sec:binary}, and in the proof of the lower bound in Section~\ref{sec:lower}.

Throughout the section we use the normalization of lengths described in Section~\ref{sec:Kprelim}. The stripping scales $S_i$ and the parameter $R$ are norm-sized quantities; a row is stripped by dividing it by the real number $S_i^{1/\nK}$ at every archimedean place, which has Jacobian $S_i^{9}$ on $V$. As in Section~\ref{subsec:K-sizes}, $\lambda_1$ denotes the size of a lattice, that is, the $\nK$th power of the Euclidean length of a shortest nonzero vector, and the thickness threshold is the size $\sigma=c_\sigma T^{-\eta}$; thus $\lambda_1\ge\sigma$ means that every nonzero vector has Euclidean length at least $\sigma^{1/\nK}$. With these conventions all exponents of $T$ in the main terms are independent of $K$.

\subsection{Squarefree summation with prescribed local behaviour}\label{sec:aux20}

When we sum over the quadratic extensions $F=K(\sqrt k)$, the label consists of a squarefree ideal $\fl$ together with a square class $k$ whose ideal part is $\fm\fl$ modulo squares, and the local tests depend only on the local behaviour of $k$ at a fixed finite set of places. The labels are weighted by the normalizing factor $w^4R^{27}$. The following proposition evaluates such sums against functions of bounded variation in the variable $z=wU^2/T^2$.

We first fix the notation for labels. Let $\fm$ be a squarefree integral ideal and let $S_0$ be a finite set of places of $K$ containing all archimedean places, all primes above $2$ and $3$, and all primes dividing $\fm$. Put
\begin{equation*}
\mathcal G_{S_0}=\prod_{v\in S_0}K_v^\times/K_v^{\times2},
\end{equation*}
a finite group. A label for $\fm$ is a pair $(\fl,k)$, where $\fl$ is a squarefree integral ideal coprime to $\fm$ and $k\in K^\times/K^{\times2}$ is a square class, $k\ne1$, whose ideal part is $\fm\fl$ modulo squares of fractional ideals; that is, $v_\fp(k)\equiv v_\fp(\fm\fl)\pmod 2$ for every prime $\fp$. The local type of the label is the image $a(\fl,k)\in\mathcal G_{S_0}$ of $k$. For $\fp\in S_0$ with $\fp\nmid\fm$, the parity of $v_\fp(k)$ records whether $\fp\mid\fl$; hence the local type determines the $S_0$-part $\fl_0(a)$ of $\fl$, and we write $\fl=\fl_0(a)\fl_1$ with $\fl_1$ coprime to $S_0$. For a given $\fl$ the square classes $k$ with ideal part $\fm\fl$ form either the empty set or a torsor under the finite group $\mathcal S_K$ of Lemma~\ref{lem:K-quadratic}.

Let $\mathfrak f$ be the modulus consisting of all real places of $K$ and of $\fp^{2v_\fp(2)+1}$ for each finite $\fp\in S_0$, and let $\Cl_{\mathfrak f}$ be the ray class group modulo $\mathfrak f$, of order $h_{\mathfrak f}$. By the choice of exponents, every element $\beta\equiv1\bmod^\times\mathfrak f$ is a square in $K_\fp$ for each finite $\fp\in S_0$ and is positive at every real place.

\begin{lemma}\label{lem:K-label-classes}
For a class $C\in\Cl_{\mathfrak f}$ and $a\in\mathcal G_{S_0}$, the number $n(C,a)$ of square classes $k$ (including $k=1$) with ideal part $\fm\fl_0(a)\fl_1$ modulo squares and with local type $a$ is the same for every squarefree $\fl_1$ in $C$ coprime to $S_0$. Moreover $n(C,a)\le\#\mathcal S_K$.
\end{lemma}

\begin{proof}
Let $\fl_1$ and $\fl_1'$ lie in $C$, so that $\fl_1'=\fl_1(\beta)$ with $\beta\equiv1\bmod^\times\mathfrak f$. The map $k\mapsto k\beta$ is a bijection between square classes with ideal part $\fm\fl_0\fl_1$ and those with ideal part $\fm\fl_0\fl_1'$ modulo squares. Since $\beta$ is a local square at every finite $\fp\in S_0$, is positive at every real place, and every class is a square at a complex place, this bijection preserves the local type. The bound $n(C,a)\le\#\mathcal S_K$ holds because the square classes with given ideal part form at most one $\mathcal S_K$-torsor.
\end{proof}

For the counting we use the following form of Lemma~\ref{lem:K-ideals}: for every ray class $C$ modulo $\mathfrak f$,
\begin{equation}\label{eq:K-landau}
\#\{\fa\subseteq\OK:\ \fa\in C,\ \Nm\fa\le y\}=\frac{\varrho_{\mathfrak f}}{h_{\mathfrak f}}\,y+O_{K,\mathfrak f}\big(y^{1-\theta_0}\big),\qquad
\varrho_{\mathfrak f}=\operatorname*{Res}_{s=1}\zeta_K(s)\prod_{\fp\mid\mathfrak f}\big(1-\Nm\fp^{-1}\big),
\end{equation}
with $\theta_0=2/(\nK+1)$. Put $\theta_K=\min(1/2,\theta_0)$ and
\begin{equation*}
\delta_{S_0}=\frac{\operatorname{Res}_{s=1}\zeta_K(s)}{\zeta_K(2)\prod_{\fp\in S_0}(1+\Nm\fp^{-1})},\qquad
D(a)=\frac{\delta_{S_0}}{h_{\mathfrak f}\,\Nm\fl_0(a)}\sum_{C\in\Cl_{\mathfrak f}}n(C,a).
\end{equation*}
For $K=\mathbb Q$ the number $D(a)$ is the density $D_L(a)$ of squarefree integers in a residue class modulo $L$, and $\theta_K=1/2$.

\begin{proposition}\label{prop:aux20}
Fix real numbers $U,u_1,u_2,C_0>0$, a squarefree integral ideal $\fm$ with $m=\Nm\fm$, and a finite set $S_0$ as above. For each $a\in\mathcal G_{S_0}$, let $F_a:[0,C_0]\to\mathbb R$ be bounded and of bounded variation. Let $T\to\infty$. For each label $(\fl,k)$ for $\fm$ put $\ell=\Nm\fl$, $w=m\ell$, $z=wU^2/T^2$ and $R=(TU/\sqrt w)^{1/3}$. Then the sum of $w^4R^{27}F_{a(\fl,k)}(z)/(u_1u_2)^2$ over the labels with $z\le C_0$ equals
\begin{equation*}
\frac{T^{10}U^8}{m(u_1u_2)^2}\sum_{a\in\mathcal G_{S_0}}D(a)\int_0^{C_0}F_a(z)\frac{dz}{\sqrt z}+O_{\rm fixed}\big(T^{10-2\theta_K}\log(2T)\big).
\end{equation*}
\end{proposition}

\begin{proof}
We first count squarefree ideals in a ray class. Let $C\in\Cl_{\mathfrak f}$. Inserting $\sum_{\mathfrak h^2\mid\fa}\mu(\mathfrak h)$, where $\mu$ is the Möbius function on ideals and $\mathfrak h$ is coprime to $S_0$, the number of squarefree $\fa$ in $C$ coprime to $S_0$ with $\Nm\fa\le y$ equals
\begin{equation*}
\sum_{\Nm\mathfrak h\le\sqrt y}\mu(\mathfrak h)\,\#\{\fa'\subseteq\OK:\ \fa'\in C[\mathfrak h]^{-2},\ (\fa',S_0)=1,\ \Nm\fa'\le y/\Nm\mathfrak h^2\}.
\end{equation*}
The condition $(\fa',S_0)=1$ is automatic for ideals in a ray class modulo $\mathfrak f$, since $\mathfrak f$ is divisible by every finite prime of $S_0$. By \eqref{eq:K-landau}, the inner count is $\varrho_{\mathfrak f}y/(h_{\mathfrak f}\Nm\mathfrak h^2)+O((y/\Nm\mathfrak h^2)^{1-\theta_0})$. Since the number of ideals of norm at most $x$ is $O_K(x)$, the error terms sum to $O(y^{1-\theta_K}\log(2y))$, and completing the main sum costs $O(y\sum_{\Nm\mathfrak h>\sqrt y}\Nm\mathfrak h^{-2})=O(y^{1/2})$. The completed sum is
\begin{equation*}
\frac{\varrho_{\mathfrak f}}{h_{\mathfrak f}}\prod_{\fp\notin S_0}\big(1-\Nm\fp^{-2}\big)\,y=\frac{\delta_{S_0}}{h_{\mathfrak f}}\,y,
\end{equation*}
since $\prod_{\fp\notin S_0}(1-\Nm\fp^{-2})=\zeta_K(2)^{-1}\prod_{\fp\in S_0}(1-\Nm\fp^{-2})^{-1}$. In particular the density does not depend on $C$.

Next we count labels. By Lemma~\ref{lem:K-label-classes}, the number of labels $(\fl,k)$ of local type $a$, with $k$ allowed to be $1$ and with $\Nm\fl\le x$, equals
\begin{equation*}
A_a(x)=\sum_{C\in\Cl_{\mathfrak f}}n(C,a)\,\#\{\fl_1\in C\ \text{squarefree},\ (\fl_1,S_0)=1,\ \Nm\fl_1\le x/\Nm\fl_0(a)\}=D(a)\,x+O\big(x^{1-\theta_K}\log(2x)\big).
\end{equation*}
The excluded class $k=1$ requires $\fm\fl$ to be the square of an ideal, hence $\fm=\fl=\OK$, so it removes at most one label.

Finally we sum. Since $w^4R^{27}=(TU)^9(m\ell)^{-1/2}$, the sum in question is $(TU)^9m^{-1/2}(u_1u_2)^{-2}\sum_a\int g_a\,dA_a$, where $g_a(x)=x^{-1/2}F_a(mU^2x/T^2)$ on $1\le x\le x_1=C_0T^2/(mU^2)$. Write $A_a=D(a)x+E_a$. Integration by parts bounds $|\int g_a\,dE_a|$ by the boundary terms plus $\int|E_a|\,|dg_a|$, and $|dg_a|\le|F_a|\,|d(x^{-1/2})|+x^{-1/2}|dF_a(mU^2x/T^2)|$. Since $|E_a(x)|\ll x^{1-\theta_K}\log(2x)$, this is $O((\sup|F_a|+\operatorname{Var}F_a)\,x_1^{1/2-\theta_K}\log(2x_1))$. The substitution $x=T^2z/(mU^2)$ gives $dx/\sqrt x=T\,dz/(U\sqrt{mz})$, so the main term is
\begin{equation*}
(TU)^9m^{-1/2}D(a)\frac{T}{U\sqrt m}\int_0^{C_0}F_a(z)\frac{dz}{\sqrt z}=\frac{T^{10}U^8}{m}D(a)\int_0^{C_0}F_a(z)\frac{dz}{\sqrt z},
\end{equation*}
and the error is $O_{\rm fixed}(T^9\cdot T^{1-2\theta_K}\log(2T))$. Summing over the finitely many $a$ proves the proposition.
\end{proof}

\subsection{Summation of fixed-test frame means}\label{sec:aux29}

We now sum period bounds over all labels. The next proposition takes as its hypothesis a bound for each period, with main term $\rho_a\int f_a$ and an error that saves a power of $w$; this bound is proved in Proposition~\ref{prop:aux33} below. Under this hypothesis, the weighted sum of the periods over the labels is at most $T^{10}$ times an explicit constant, up to a power saving in $T$.

\begin{proposition}\label{prop:aux29}
Let $T\ge2$. Consider dyadic powers $U,u_1,u_2\ge1$, integral ideals $\fr$ with $1\le r=\Nm\fr\le U$, squarefree integral ideals $\fm$ coprime to $\fr$, and labels $(\fl,k)$ for $\fm$ in the sense of Section~\ref{sec:aux20} with $\fl$ coprime to $\fm$; put $\ell=\Nm\fl$, $m=\Nm\fm$, $w=m\ell$, $q=r/U$ and $R^3=TU/\sqrt w$. Let $X_1X_2X_3=1$ with $X_{i+1}/X_i=u_i$, and put $S_i=RX_i$. For each label let $\mathcal P$ be a nonnegative probability average (or a supremum of such averages over modules) of the number of $K$-independent ordered frames in an $\OK$-lattice of covolume one in $V\simeq\Kinf^9$ whose size $\lambda_1$ (Section~\ref{subsec:K-sizes}) is at least $c_\sigma T^{-\eta}$, where $c_\sigma>0$ is fixed and the three vectors of a frame lie in balls of radii $O(S_i^{1/\nK})$. Alternatively, for the estimates below it is enough to assume that $\mathcal P\ll R^{27}T^{27\eta}$ for $w\le T^{3/2}$. Fix finite cutoffs $U\le U_0$, $u_1u_2\le K_0$ and $m\le M_1$, and require $wU^2\le C_0T^2$ for a fixed $C_0>0$. For each fixed outer label $(U,u_1,u_2,\fr,\fm)$, fix a finite set $S_0$ as in Section~\ref{sec:aux20}, containing the primes dividing $\fr$, and, for each $a\in\mathcal G_{S_0}$, a density $\rho_a\ge0$ and a bounded integrable nonnegative test function $f_a$ on $V^3$. Assume that for $w>T^{3/2}$, with $a=a(\fl,k)$,
\begin{equation*}
\mathcal P\le R^{27}\left(\rho_a\int_{V^3} f_a+O_{\rm fixed}\big(w^{-4\kappa}T^{(72b+27)\eta}\big)\right),
\end{equation*}
for some fixed $b,\kappa>0$ and $0<\eta<\min(1/296,3\kappa/(75b+37))$. Then, for $0<\delta<\min(1/8,3\kappa,\eta/2,2\theta_K)$, the sum of $w^4\mathcal P/(u_1u_2)^2$ over all labels is at most $T^{10}\mathfrak C+O_{\rm fixed}(T^{10-\delta})$, where
\begin{equation*}
\mathfrak C=2\sqrt{C_0}\sum_{(U,u_1,u_2,\fr,\fm)}\frac{U^8}{m(u_1u_2)^2}\sum_{a\in\mathcal G_{S_0}} D(a)\rho_a\int_{V^3}f_a,
\end{equation*}
with $D(a)$ and $\theta_K$ as in Section~\ref{sec:aux20}.
\end{proposition}

\begin{proof}
We first bound the two error contributions and then sum the main terms.

Consider the labels with $w\le T^{3/2}$. If the count is nonzero, the frame vectors are independent, hence nonzero, so each $S_i\gg\sigma$, where $\sigma=c_\sigma T^{-\eta}$. Disjoint balls of Euclidean radius $\sigma^{1/\nK}/2$ about the possible frame vectors bound the count by $O(\prod_i(S_i/\sigma)^{9})=O(R^{27}T^{27\eta})$. Since $w^4R^{27}=(TU)^9(m\ell)^{-1/2}$, and since there are $O(\#\mathcal S_K)$ square classes for each $\fl$ and $O_K(x)$ ideals of norm at most $x$, partial summation gives $\sum_{\ell\le T^{3/2}/m}\ell^{-1/2}\ll T^{3/4}$ over the labels, so these labels contribute $O_{\rm fixed}(T^{39/4+27\eta})$ in total. For $w>T^{3/2}$ we sum the error term of the hypothesis against the weight, using that the sum of $\ell^{-1/2}$ over the labels with $\ell\le C_0T^2/(mU^2)$ is $O_{\rm fixed}(T)$ and that $w^{-4\kappa}\le T^{-6\kappa}$; this gives $O_{\rm fixed}(T^{10-6\kappa+(72b+27)\eta})$. Since $\eta<3\kappa/(75b+37)$, both errors are within the asserted power saving.

It remains to sum the main terms. They are nonnegative, so we may extend their sum to all $w$. We apply Proposition~\ref{prop:aux20} with the constant functions $F_a=\rho_a\int f_a$ on $[0,C_0]$, which have variation zero. The integral $\int_0^{C_0}z^{-1/2}\,dz=2\sqrt{C_0}$ gives the coefficient $\mathfrak C$, with an additional error $O_{\rm fixed}(T^{10-2\theta_K}\log(2T))$, which is within the asserted power saving because $\delta<2\theta_K$.
\end{proof}

\subsection{Effective periods and exact ambient normalization}\label{sec:aux33}

In this subsection we prove the period bound assumed in Proposition~\ref{prop:aux29}. We first fix notation and state the result, Proposition~\ref{prop:aux33}. The rest of the subsection proves it in three stages. First, we realize the module average as the invariant probability measure on a closed orbit of a subgroup $J$ in a congruence quotient of $\mathrm{SL}_9(\Kinf)$ (Lemma~\ref{res:N:lemma:1}), bound the discriminant of this orbit from below by a constant times $w^8$ (Lemma~\ref{res:N:lemma:2}), and deduce from the theorem of Einsiedler, Margulis and Venkatesh an effective comparison with the ambient probability measure (Lemma~\ref{res:N:lemma:3}). When $K$ has more than one archimedean place, the subgroup $J$ is not maximal in $\mathrm{SL}_9(\Kinf)$, and a separate rationality argument (Lemma~\ref{lem:K-intermediate}) excludes the intermediate subgroups. Next, we compute the ambient mean of the frame count exactly and bound the contribution of the cusp (Lemmas~\ref{res:N:lemma:4} and~\ref{res:N:lemma:5}). Finally, we insert smooth cutoffs to the thick part, which proves the proposition for smooth tests (Lemma~\ref{res:N:lemma:6}) and for indicators of boxes and height shells (Lemma~\ref{res:N:lemma:7}), and we sum the results over the labels (Lemma~\ref{res:N:lemma:8}).

\subsubsection{Statement and conventions}
\label{subsec:period-conventions}

We use the labels of Section~\ref{sec:aux29}: $T\ge2$; dyadic $U,u_1,u_2\ge1$; an integral ideal $\fr$ with $1\le r=\Nm\fr\le U$; a squarefree integral ideal $\fm$ coprime to $\fr$; and a label $(\fl,k)$ for $\fm$, with $\fl$ coprime to $\fm$, $k\ne1$ and $w=m\ell$. Either the outer labels $(U,u_1,u_2,\fr,\fm)$ are fixed, or they range over fixed finite cutoffs $U\le U_0$, $u_1u_2\le K_0$, $m\le M_1$. We require $wU^2\le C_0T^2$, where $C_0>0$ is fixed. Set
\begin{equation*}
F=K(\sqrt k),\quad \fb=\mathfrak P_\fl^{-1},\quad H=\Res_{F/\mathbb Q}\mathrm{SL}_3,
\qquad R^3=TU/\sqrt w,\quad S_i=RX_i,
\end{equation*}
where $\mathfrak P_\fl$ is the $\OF$-ideal with $\mathfrak P_\fl^2=\fl\OF$, $X_i>0$, $\prod X_i=1$ and $X_{i+1}/X_i=u_i$. Write $q=r/U$ and $\sigma=c_\sigma T^{-\eta}$, with $c_\sigma>0$ fixed; $\sigma$ is a size in the sense of Section~\ref{subsec:K-sizes}. Note that $R^3\ge U^2/\sqrt{C_0}$. The real type of the label is the vector of signs of $k$ at the real places of $K$; it determines $F_v=F\otimes_KK_v$ for every archimedean $v$, and there are at most $2^{r_1}$ types.

Let $P$ be a projective $\OF$-module of rank three, and identify $P\otimes_{\OF}F$ with $F^3$. In local bases, the Hermitian lattice $M_P$ consists of the Hermitian matrices with diagonal entries in $\mathcal O_\fp$ and upper entries in $\fb_\fp$. It is an $\OK$-lattice of rank nine in the $K$-space $\Herm_3(F)$. Let $V=\Herm_3(F)\otimes_{\mathbb Q}\mathbb R=\prod_{v\mid\infty}\Herm_3(F_v)$, with the Lebesgue measure, the Euclidean norm, and the $K_v$-linear identifications $\iota_v:K_v^9\to\Herm_3(F_v)$ fixed in Lemma~\ref{lem:K-measures} for the given real type. Let $\alpha=\operatorname{covol}(M_P)^{-1/(9\nK)}$, where the covolume is computed in Proposition~\ref{prop:aux27}, so that $\alpha M_P$ has covolume one. We write elements of $V$ as rows, and $\mathrm{SL}_3(\Finf)$ acts on the right by $A\cdot h=h^tA\bar h$; interchanging the two paired variables gives the other convention.

We next fix a base point. By the structure of projective modules recalled in Section~\ref{sec:aux42}, the $\OK$-module $M_P$ is isomorphic to $M_{\mathfrak c}=\OK^8\oplus\mathfrak c$ for exactly one of the fixed representatives $\mathfrak c$ of $\Cl(K)$ of Lemma~\ref{lem:K-balanced}. Let $M^1_{\mathfrak c}$ be the real multiple of $M_{\mathfrak c}\subset\Kinf^9$ of covolume one. Choose an $\OK$-isomorphism $\varphi_P:M_{\mathfrak c}\to M_P$. Composing with an automorphism $\operatorname{diag}(\varepsilon,1,\dots,1)$ of $M_{\mathfrak c}$, $\varepsilon\in\OK^\times$, we may assume by Lemma~\ref{lem:K-balanced} that $\det\varphi_P\in K^\times$, computed in the coordinates $\iota$, is $c_K$-balanced. Let $\alpha_P\in\Kinf^\times$ be a scalar with $\alpha_{P,v}^9\det\varphi_{P,v}=c_{\mathfrak c}$ at every $v$, where $c_{\mathfrak c}>0$ is the real scaling from $M_{\mathfrak c}$ to $M^1_{\mathfrak c}$, raised to the power $9$. Then the matrix $g_P$ of $\alpha_P\varphi_P$, from $M^1_{\mathfrak c}$ to $\alpha_PM_P$, lies in $\mathrm{SL}_9(\Kinf)$, and since $\det\varphi_P$ is balanced, $\alpha_P=\alpha u_P$ with $u_P\in\Kinf^\times$, $\Nm(u_P)=1$ and $|u_{P,v}|_v^{1/d_v}\asymp_K1$ at every $v$. Multiplication by $u_P$ changes Euclidean lengths in $V$ by bounded factors. Let $\Lambda_h=(\alpha_PM_P)\cdot h$, and let $\lambda_1$ denote its size, the $\nK$th power of the Euclidean length of a shortest nonzero vector (Section~\ref{subsec:K-sizes}).

For each module, $d\mu_P$ is the invariant probability measure on $\Gamma_P\backslash\mathrm{SL}_3(\Finf)$, where $\Gamma_P=\mathrm{SL}(P)$; it is not conditioned on thickness. Let $\psi$ be the joint indicator of the fixed local tests of Section~\ref{sec:aux31}. In local bases these are the integrality, minimality and $\fm\mid6\mathfrak D$ tests, read off from the normalized determinant cubic of Proposition~\ref{prop:aux31} at the primes of a chosen finite set $S_0$ as in Section~\ref{sec:aux20}, containing the primes dividing $6\fm\fr$, together with the multilinear image chart at the primes dividing $\fr$. One may also use any subcollection of these tests, or add further fixed congruences that are invariant under $\mathrm{SL}(P_\fp)$ and have the same local-type property. The test $\psi$ is applied before the scaling by $\alpha_P$, the real translation and the stripping. On each local coefficient lattice we use the additive Haar measure that gives mass one to $\mathcal O_\fp$ in each integral basis coordinate. By Proposition~\ref{prop:aux31} there is an integral ideal $\mathfrak M_0$, supported on $S_0$, such that $\psi$ depends only on the coefficients modulo $\mathfrak M_0$, and the passing fraction $\rho_a=\#\mathrm{pass}/\Nm\mathfrak M_0^{27}$ depends only on the outer label and on the local type $a=a(\fl,k)\in\mathcal G_{S_0}$. The fraction $\rho_a$ is the joint passing fraction of all the tests; it is not a product of marginal probabilities at the same prime.

For $f=f_a\ge0$ on $V^3$ we define the period
\begin{equation}
\mathcal P_P(f)=\int \mathbf1_{\lambda_1(\Lambda_h)\ge\sigma}
\sum_{(A_i)\in M_P^3\ {\rm independent}}\psi((A_i))
f\big((\alpha_PA_i\cdot h/S_i^{1/\nK})_{i=1}^3\big)\,d\mu_P(h).
\label{eq:N:1}
\end{equation}
The sum runs over ordered triples that are linearly independent over $K$; there is no primitivity condition, no division by the multiplicity of the span, and no discriminant weight. Real integrals $\int f$ are taken with respect to the $27\nK$-dimensional product Lebesgue measure on $V^3$ in stripped coordinates. The main result of this subsection compares the period with the ambient mean $\rho_a\int f$.

\begin{proposition}\label{prop:aux33}
There are $b\ge1$ and $\kappa>0$, depending only on $K$, with the following property. For each fixed finite list of levels and each fixed list of nonnegative $C_c^\infty$ tests, uniformly in $P$, the label $(\fl,k)$ and $T$ with $w>T^{3/2}$,
\begin{equation}
\frac{\mathcal P_P(f)}{R^{27}}\le \rho_a\int f+O_{\rm fixed}(E),\qquad
E=w^{-4\kappa}T^{(72b+27)\eta}.\label{eq:N:2}
\end{equation}
This bound applies unchanged to any count bounded by \eqref{eq:N:1}, in particular when $f$ is a fixed majorant. For the actual test in \eqref{eq:N:1} we have
\begin{equation}
\frac{\mathcal P_P(f)}{R^{27}}=\rho_a\int f+O_{\rm fixed}(E+T^{-\eta}).\label{eq:N:3}
\end{equation}
Equation \eqref{eq:N:3} also holds when $f$ is the indicator of a fixed bounded box, with or without the stripped height shell of Proposition~\ref{prop:aux27}. The implied constants may depend on $K$, the cutoffs, the levels, the supports of the tests and finitely many of their smooth seminorms (or the fixed box and shell data), and on $c_\sigma$; we make no claim of uniformity in the level.
\end{proposition}

Lemma~\ref{res:N:lemma:8} below sums these estimates over the labels.

\subsubsection{A real congruence cover and its orbit size}

We first realize the period as an average over a closed orbit in a homogeneous space of fixed level, and then bound the size of this orbit from below. The next lemma identifies the probability measure against which the period is integrated.

\begin{lemma}\label{res:N:lemma:1}
Let $\mathbf G=\Res_{K/\mathbb Q}\mathrm{SL}(M_{\mathfrak c}\otimes\mathbb Q)$, a connected semisimple group over $\mathbb Q$ with $\mathbf G(\mathbb R)=G=\mathrm{SL}_9(\Kinf)$. Let $\Gamma=\Gamma_{\mathfrak c}(\mathfrak M_0)$ be the principal congruence subgroup of level $\mathfrak M_0$ of $\mathrm{SL}(M_{\mathfrak c})$, and let $X=\Gamma\backslash G$, with invariant probability measure $dx$. Let $g=g_P\in G$ be the matrix of Section~\ref{subsec:period-conventions}, and let $J\subset G$ be the image of $\mathrm{SL}_3(\Finf)$ acting on $V$ through the identifications $\iota_v$. Write $\psi_P$ for $\psi$ transported to $M_{\mathfrak c}^3$ by $\varphi_P$. On $X$ define
\begin{equation}
B_f(\Gamma y)=\sum_{\substack{N\in M_{\mathfrak c}^3\\ \operatorname{rank}_KN=3}}
\psi_P(N) f\big(((Ny)_i/S_i^{1/\nK})_i\big),\qquad \lambda(\Gamma y)=\lambda_1(M^1_{\mathfrak c}y).
\label{eq:N:4}
\end{equation}
Then $Y=\Gamma gJ$ is closed and has finite volume, and \eqref{eq:N:1} equals the integral of $\mathbf1_{\lambda\ge\sigma}B_f$ against the invariant probability measure $\mu_Y$ on $Y$.
\end{lemma}

\begin{proof}
The proof has three steps: we show that the test descends to $X$, we identify the measures, and we prove that $Y$ is closed.

We first show that the joint test is invariant under $\Gamma_P$. Local integral paired substitutions preserve the lattice. Indeed, $\fb_\fp$ contains $\mathcal O_{F,\fp}$ and is stable under conjugation, and $\operatorname{Tr}_{F/K}(\fb)\subseteq\OK$, because every prime of $\fl$ ramifies in $F$ and so divides the different of $F/K$, whence $\mathfrak P_\fl^{-1}$ lies in the inverse different. In a diagonal entry the off-diagonal terms occur in trace pairs. The same applies to the inverse substitution. Substitutions of determinant one leave the determinant cubic unchanged. In the image chart $t\varpi\det(X,CU,\bar CV)$ of Section~\ref{sec:aux1}, with $\varpi$ a local generator of $\fb_\fp$, the substitution acting by $h$ on $U$ and by $\bar h$ on $V$ replaces $C$ by $Ch$; this is a bijection on local matrices and preserves the coefficient modulus. Hence the joint test is invariant under $\Gamma_P$. The change of basis from any local integral basis of $M_P$ to the one transported from $M_{\mathfrak c}$ lies in $\mathrm{GL}_9(\mathcal O_\fp)$, so \eqref{eq:N:4} uses the same residue fraction, also at the primes above $2$. Finally, reindexing $N$ by right multiplication by $\gamma\in\Gamma$ leaves its residues modulo $\mathfrak M_0$ unchanged, so $B_f$ descends to $X$.

Next we identify the measures. The group $H=\Res_{F/\mathbb Q}\mathrm{SL}_3$ is connected, semisimple and simply connected, and $\Gamma_P$ is an arithmetic subgroup of $H(\mathbb Q)$: in a $\mathbb Z$-basis of $P$ it is the integral stabilizer in the faithful action on the underlying rational space of dimension $6\nK$. Hence $\Gamma_P$ is a lattice in $H(\mathbb R)=\mathrm{SL}_3(\Finf)$ by Borel and Harish-Chandra~\cite[Theorem~9.4]{BHC}, since $H$ has no nontrivial rational characters. Let $j(h)$ denote the action of $h$ on $V$. The homomorphism $j:H\to\mathbf G$, transported by $\varphi_P$, is defined over $\mathbb Q$, and in the coordinates of $M_{\mathfrak c}$ the action of $\gamma\in\Gamma_P$ is $gj(\gamma)g^{-1}$, since the scalar $\alpha_P$ is central and cancels. The subgroup $\Gamma'_P$ of elements of $\Gamma_P$ that map into $\Gamma$ has finite index, by reduction to the finite quotient $\mathrm{SL}(M_{\mathfrak c}/\mathfrak M_0M_{\mathfrak c})$. Its quotient probability measure pushes forward to $\mu_P$ by invariance, and to a $J$-invariant probability measure on $Y$ via $h\mapsto\Gamma gj(h)$. In particular, the stabilizer of the image is discrete and contains the image of this lattice under a map with finite kernel, so it has finite covolume. Further identifications do not change the pushforward of a probability measure. Evaluating \eqref{eq:N:4} along this map proves the integral identity, since $M_{\mathfrak c}^1g=\alpha_PM_P$ and $\varphi_P$ carries $K$-independent triples to $K$-independent triples.

It remains to prove that $Y$ is closed, and for this we first describe the Lie algebras. We have $\mathfrak g=\operatorname{Lie}G=\bigoplus_{v\mid\infty}\mathfrak{sl}_9(K_v)$ and $\mathfrak j=\operatorname{Lie}J=\bigoplus_v\mathfrak j_v$, where $\mathfrak j_v$ is the image of $\mathfrak{sl}_3(F_v)$ in $\mathfrak{sl}_9(K_v)$. Let $\bar K_v$ be an algebraic closure of $K_v$. Over $\bar K_v$ the algebra $F_v$ splits, the Hermitian space becomes the space $M_3(\bar K_v)$ of all $3\times3$ matrices, and the two $\mathrm{SL}_3$ factors act by $A\mapsto X_1^tAX_2$, that is, by the tensor product of two standard representations. For $v$ real with $F_v\simeq\mathbb C$ this is the complexification of the real representation; for $v$ real with $F_v\simeq\mathbb R\times\mathbb R$, and for $v$ complex with $F_v\simeq\mathbb C\times\mathbb C$, the representation is already the tensor product over $K_v$. The kernel is finite (it consists of opposite scalar factors), the determinant is one, and $J$ is connected and has no compact factors, since its local factors are $\mathrm{SL}_3(\mathbb C)$, $\mathrm{SL}_3(\mathbb R)^2$ and $\mathrm{SL}_3(\mathbb C)^2$. Over $\bar K_v$,
\begin{equation}
\mathfrak{sl}_9=(\mathfrak{sl}_3\otimes 1)\oplus(1\otimes\mathfrak{sl}_3)\oplus(\mathfrak{sl}_3\otimes\mathfrak{sl}_3),\label{eq:N:5}
\end{equation}
and the last summand is irreducible and has no invariants. The adjoint factors are simple modules, since their submodules are ideals in $\mathfrak{sl}_3$, and from a nonzero submodule of the last summand one can extract a tensor of two root vectors by joint projection to diagonal weights, after acting by brackets on any factors of weight zero. More explicitly, if a projected factor is diagonal, bracketing with a matrix unit extracts a root vector times the corresponding difference of diagonal coordinates; these differences separate traceless diagonal matrices, also when both factors are diagonal. Brackets in each factor then generate the whole tensor space, since by brackets a matrix unit generates all off-diagonal units and the diagonal differences. Consequently the centralizer of $\mathfrak j_v$ in $\mathfrak{sl}_9(K_v)$ is zero for every $v$: it is contained in the commutant of an absolutely irreducible representation, which consists of scalars, and the trace vanishes. Since $[\mathfrak g_v,\mathfrak g_{v'}]=0$ for $v\ne v'$, the centralizer of $\mathfrak j$ in $\mathfrak g$ is the sum of the local centralizers, and so it is zero.

We now prove closedness. The subspace $\operatorname{Ad}(g)\mathfrak j=\operatorname{Ad}(\varphi_P)\mathfrak j$ is the real span of the $\mathbb Q$-subspace $\operatorname{Ad}(\varphi_P)\,dj(\mathfrak{sl}_3(F))$ of $\mathfrak{sl}_9(K)$, which is rational in the integral coordinates given by the $\mathbb Z$-lattice $\mathfrak{sl}(M_{\mathfrak c})$. Let $r=\dim\mathfrak j=16\nK$ and let $\mathsf v$ be a primitive integral top wedge of this subspace in $\bigwedge^r\mathfrak{sl}(M_{\mathfrak c})$. Let $N$ be the stabilizer of $\mathsf v$ in $G$. It is contained in the normalizer $N_G(\operatorname{Ad}(g)\mathfrak j)$, which is the group of real points of a real algebraic group, and therefore has finitely many connected components (Whitney's theorem). The Lie algebra of this normalizer is the normalizer of $\operatorname{Ad}(g)\mathfrak j$ in $\mathfrak g$, which equals $\operatorname{Ad}(g)\mathfrak j$ plus its centralizer, because $\mathfrak j$ is semisimple and every derivation of it is inner; the centralizer is zero. Since $J$ is connected and semisimple, it acts on $\bigwedge^r\mathfrak j$ with determinant one. Hence $N$ has finitely many components and identity component $gJg^{-1}$. Now suppose that $\gamma_ig j_i$ converges in $G$, with $\gamma_i\in\Gamma$ and $j_i\in J$. Then $\operatorname{Ad}(\gamma_igj_i)$ applied to a fixed top wedge of $\mathfrak j$ converges; this vector is a fixed multiple of $\operatorname{Ad}(\gamma_i)\mathsf v$. Since $\Gamma$ preserves the integral lattice $\bigwedge^r\mathfrak{sl}(M_{\mathfrak c})$, the vectors $\operatorname{Ad}(\gamma_i)\mathsf v$ lie in a discrete set and are eventually constant, say equal to $\operatorname{Ad}(\gamma_{i_0})\mathsf v$. Then $\delta_i=\gamma_{i_0}^{-1}\gamma_i\in\Gamma\cap N$. Passing to a subsequence, all $\delta_i$ lie in one component $xgJg^{-1}$ of $N$, and so $\gamma_igj_i\in\gamma_{i_0}xgJ$ for all large $i$. Since $\gamma_{i_0}x=\gamma_{i_0}\delta_{i_1}n$ with $n\in gJg^{-1}$, this coset equals $\gamma'gJ$ with $\gamma'=\gamma_{i_0}\delta_{i_1}\in\Gamma$. It is closed in $G$, so the limit lies in $\Gamma gJ$. This proves that $Y$ is closed in the quotient.
\end{proof}

The size of $Y$ is controlled by the discriminant of the integral Lie algebra $\mathfrak l$ defined below. The next lemma bounds this discriminant from below in terms of the absolute discriminant $D_F$ of $F$.

\begin{lemma}\label{res:N:lemma:2}
In the notation of Lemma~\ref{res:N:lemma:1}, let $\mathfrak l=\operatorname{Ad}(g)\mathfrak j\cap\mathfrak{sl}(M_{\mathfrak c})$, and let $B(D,E)=\operatorname{Tr}_{K/\mathbb Q}\operatorname{tr}_9(DE)$ on $\mathfrak{sl}_9(K)$. Then
\begin{equation}
|\det B|_{\mathfrak l}|\ge3^{-14\nK}|D_F|^8\gg_K w^8,\label{eq:N:6}
\end{equation}
where the determinant is computed in any $\mathbb Z$-basis of $\mathfrak l$. The bound is uniform in $P$.
\end{lemma}

\begin{proof}
We pull $\mathfrak l$ back under the rational differential to a $\mathbb Z$-lattice $\mathcal L$ in $\mathfrak{sl}_3(F)$. An element $X$ lies in $\mathcal L$ if and only if $A\mapsto X^tA+A\bar X$ maps $M_P$ into itself, since the scalar $\alpha_P$ and the isomorphism $\varphi_P$ cancel.

We first bound $\mathcal L$ from above. This is a local question; at a prime $\fp$, write $\mathcal O=\mathcal O_{F,\fp}$ and work in a free basis of $P_\fp$. For distinct $i,t,j$, test against the matrix with $A_{tj}=z$, $A_{jt}=\bar z$ and all other entries zero, where $z\in\fb_\fp$. The $ij$ entry of the output is $X_{ti}z$, so $X_{ti}\in\mathcal O$, because the fractional ideal $\fb_\fp$ is invertible. Testing instead against the pair of entries $ij,ji$ gives $(x_i+\bar x_j)z\in\fb_\fp$ for all $z\in\fb_\fp$, where $x_i=X_{ii}$; hence $x_i+\bar x_j\in\mathcal O$ for $i\ne j$. Subtracting, using the third index, gives $x_i-x_t\in\mathcal O$, and since $\sum x_i=0$ we obtain $3x_i\in\mathcal O$. These arguments work in the split product as well. Conversely every $\OF$-linear traceless endomorphism of $P$ preserves $M_P$, by the trace computation in the proof of Lemma~\ref{res:N:lemma:1}. Therefore
\begin{equation*}
\mathfrak{sl}(P)\subseteq\mathcal L\subseteq \tfrac13\mathfrak{sl}(P),\qquad
\mathfrak{sl}(P)=\{X\in\operatorname{End}_{\OF}(P):\operatorname{tr}X=0\},
\end{equation*}
and in particular $\mathcal L$ and $\mathfrak l$ have rank $16\nK$.

Next we compute the Gram determinant. Under the representation, $B$ pulls back to $3\operatorname{Tr}_{F/\mathbb Q}\operatorname{tr}_3(XY)$. To see this, compute over $\bar K$, where $X=(X_1,X_2)$ acts on $M_3$ by $A\mapsto X_1^tA+AX_2$: the trace of $A\mapsto PA$ is $3\operatorname{tr}P$, that of $A\mapsto AQ$ is $3\operatorname{tr}Q$, and that of $A\mapsto PAQ$ is $\operatorname{tr}P\operatorname{tr}Q$, so the trace of $dj(X)dj(Y)$ is $3(\operatorname{tr}X_1Y_1+\operatorname{tr}X_2Y_2)$ by tracelessness, which is $3\operatorname{Tr}_{F/K}\operatorname{tr}_3(XY)$. In each local basis of $P$, conjugation gives an isometry over $\mathbb Z_p$ between the trace form on $\mathfrak{sl}(P)$ and that on $\mathfrak{sl}_3(\OF)\otimes\mathbb Z_p$. Hence the absolute Gram determinants agree, since they have the same valuation at every rational prime. For $\mathfrak{sl}_3(\OF)=\mathfrak{sl}_3(\mathbb Z)\otimes_{\mathbb Z}\OF$ the form $\operatorname{Tr}_{F/\mathbb Q}\operatorname{tr}_3$ is the tensor product of $\operatorname{tr}_3$ on $\mathfrak{sl}_3(\mathbb Z)$ and the trace form of $\OF$. In the integral traceless basis consisting of the six off-diagonal matrix units and two successive diagonal differences, $\operatorname{tr}_3$ has absolute determinant $3$: it consists of three paired off-diagonal blocks and the diagonal block $\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$. The trace form of $\OF$ has absolute determinant $|D_F|$. Hence the absolute Gram determinant of $3\operatorname{Tr}_{F/\mathbb Q}\operatorname{tr}_3$ on $\mathfrak{sl}(P)$ is $3^{16\nK}\cdot3^{2\nK}|D_F|^8$. Scaling by $1/3$ multiplies it by $3^{-32\nK}$, and passing to the sublattice $\mathcal L$ of $\frac13\mathfrak{sl}(P)$ multiplies it by the square of the index. This proves the first inequality.

Finally, $|D_F|=|D_K|^2\Nm\mathfrak d_{F/K}$, and $\mathfrak d_{F/K}=4\fk\fe_k^{-2}$ with $\fe_k\mid2$ by Lemma~\ref{lem:K-quadratic}. Hence $|D_F|\ge|D_K|^2w$, which gives the second inequality.
\end{proof}

When $K$ has several archimedean places, the subgroup $J$ is not maximal: for every set $A$ of archimedean places, $\mathfrak s_A=\bigoplus_{v\in A}\mathfrak{sl}_9(K_v)\oplus\bigoplus_{v\notin A}\mathfrak j_v$ is an intermediate Lie algebra. The next lemma shows that only $A=\emptyset$ and $A=\Minf$ can occur for closed orbits of finite volume.

\begin{lemma}\label{lem:K-intermediate}
Let $S$ be a closed subgroup with $J\subseteq S\subseteq G$. Then $\operatorname{Lie}S=\mathfrak s_A$ for some set $A$ of archimedean places. If moreover $\Gamma gS$ is closed and carries a finite $S$-invariant measure, then $A=\emptyset$ or $A=\Minf$.
\end{lemma}

\begin{proof}
The Lie algebra $\mathfrak s=\operatorname{Lie}S$ is a $\mathfrak j$-submodule of $\mathfrak g$ containing $\mathfrak j$. Let $W_v$ be the $\mathfrak j_v$-invariant complement of $\mathfrak j_v$ in $\mathfrak{sl}_9(K_v)$, corresponding to the last summand of \eqref{eq:N:5}. We claim that $W_v$ is irreducible as a real $\mathfrak j$-module. If $v$ is real, its complexification is the last summand of \eqref{eq:N:5}, which is irreducible. If $v$ is complex, $\mathfrak j_v$ is a complex Lie algebra acting complex-linearly on the complex irreducible module $W_v$. Let $U\subseteq W_v$ be a nonzero real submodule. For $X\in\mathfrak j_v$ and $u\in U$ we have $[X,u]=-i[iX,u]\in iU$, so $[\mathfrak j_v,U]\subseteq U\cap iU$, a complex submodule. If it were zero, $U$ would consist of invariants, of which there are none; hence $U\cap iU=W_v$ and $U=W_v$. The modules $W_v$ for different $v$ are nonisomorphic, since $\mathfrak j_{v'}$ acts trivially on $W_v$ for $v'\ne v$ and nontrivially on $W_{v'}$. Therefore every $\mathfrak j$-submodule of $\bigoplus_vW_v$ is a sum $\bigoplus_{v\in A}W_v$, and $\mathfrak s=\mathfrak s_A$.

Suppose now that $\Gamma gS$ is closed of finite volume. The group $S^0$ has Lie algebra $\mathfrak s_A$ and no compact factors, so by the Borel density theorem, as in \cite[\S17.3]{EMV}, the Zariski closure of $\Gamma\cap gSg^{-1}$ has Lie algebra $\operatorname{Ad}(g)\mathfrak s_A$, and in particular $\operatorname{Ad}(g)\mathfrak s_A$ is the real span of the $\mathbb Q$-subspace $\mathfrak s_{\mathbb Q}=\operatorname{Ad}(g)\mathfrak s_A\cap\mathfrak{sl}_9(K)$. Put $\mathfrak h_{\mathbb Q}=\operatorname{Ad}(\varphi_P)dj(\mathfrak{sl}_3(F))$ and $W_{\mathbb Q}=\mathfrak{sl}_9(K)/\mathfrak h_{\mathbb Q}$, a $K$-vector space with $W_{\mathbb Q}\otimes_{\mathbb Q}\mathbb R=\bigoplus_vW_v$, the identification being $\Kinf$-linear. The image $U_{\mathbb Q}$ of $\mathfrak s_{\mathbb Q}$ in $W_{\mathbb Q}$ satisfies $U_{\mathbb Q}\otimes\mathbb R=\bigoplus_{v\in A}W_v$. Since this real subspace is stable under $\Kinf$, the $K$-span $KU_{\mathbb Q}$ has the same real span, hence the same dimension over $\mathbb Q$, and therefore $U_{\mathbb Q}$ is a $K$-subspace. Then $U_{\mathbb Q}\otimes_{\mathbb Q}\mathbb R=\bigoplus_v U_{\mathbb Q}\otimes_KK_v$, and every component has $K_v$-dimension $\dim_KU_{\mathbb Q}$. Comparing with $\bigoplus_{v\in A}W_v$ shows that $\dim_KU_{\mathbb Q}$ is either $0$ or $\dim_KW_{\mathbb Q}$, that is, $A=\emptyset$ or $A=\Minf$.
\end{proof}

With the discriminant bound in hand, the theorem of Einsiedler, Margulis and Venkatesh compares $\mu_Y$ with $dx$ at the fixed level $\mathfrak M_0$, with an error that saves a power of $w$.

\begin{lemma}\label{res:N:lemma:3}
For the orbits $Y$ of Lemma~\ref{res:N:lemma:1}, there are an integer $d\ge1$ and $\nu>0$, depending only on $K$, such that
\begin{equation}
|\mu_Y(\Phi)-dx(\Phi)|\ll_{K,\mathfrak M_0} w^{-\nu}\mathcal S_d(\Phi)\qquad(\Phi\in C_c^\infty(X)).\label{eq:N:7}
\end{equation}
Here $\mathcal S_d(\Phi)$ is the square root of the sum of the squared $L^2(dx)$ norms of the derivatives of $\Phi$ along right translations, of order at most $d$ in a fixed basis of $\mathfrak g$, each multiplied by $(1+\mathrm{ht})^d$, where $\mathrm{ht}(\Gamma y)=\sup_{0\ne Z\in\mathfrak{sl}(M_{\mathfrak c})}\|\operatorname{Ad}(y^{-1})Z\|^{-1}$ with the Euclidean norm on $\mathfrak{sl}_9(\Kinf)$.
\end{lemma}

\begin{proof}
We apply the work of Einsiedler, Margulis and Venkatesh~\cite[\S\S1.1--1.3, 3.6--3.7, 17.3--17.4]{EMV}; our numbering follows arXiv:0708.4040v1. We use two results from it, under the assumptions of \cite[\S1.2]{EMV}: there is a semisimple $\mathbb Q$-group $\mathbf G$ with $G=\mathbf G(\mathbb R)$ and $\Gamma$ a congruence subgroup of $\mathbf G(\mathbb Q)$; the subgroup is connected and has no compact factors; and the centralizer of its Lie algebra in $\mathfrak g$ is trivial.
\begin{enumerate}[leftmargin=*]
\item In this setting \cite[Proposition~17.4(2)]{EMV} gives $\operatorname{vol}(xJ)\gg\operatorname{disc}(xJ)^{\kappa_{27}}$ for closed orbits, for a fixed $\kappa_{27}>0$. The discriminant of \cite[\S17.3]{EMV} is the least positive integer $m$ with $v\otimes v/B_{\rm Kill}(v,v)\in m^{-1}(\bigwedge^r\mathfrak g_{\mathbb Z})^{\otimes2}$, where $v$ is a top wedge of the rational conjugated Lie algebra, $B_{\rm Kill}$ is the induced determinant of the Killing form, and $\mathfrak g_{\mathbb Z}$ is a fixed $\Gamma$-stable integral Lie lattice. We use only this inequality, and no asymptotic formula for the volume.
\item In the same setting, \cite[Theorem~1.3]{EMV} gives the following. For a closed orbit $xJ$ and $V_0$ sufficiently large, there is an intermediate subgroup $J\subseteq S\subseteq G$ such that $xS$ is closed of volume at most $V_0$ and the probability averages over $xJ$ and $xS$ of smooth compactly supported tests differ by $O(V_0^{-\epsilon}\mathcal S_d(\Phi))$, for some $\epsilon>0$. The degree and the exponent depend only on $G$ and $J$, and the norm of \cite[\S\S3.6--3.7]{EMV} is bounded by the one used here. Volumes are taken with respect to fixed Haar measures on the possible intermediate subgroups; we take the metric volume defined by a fixed Euclidean metric on the Lie algebra, transported by left translation, the same on every component. Fixed rescalings change only constants.
\end{enumerate}

We now check the hypotheses. The group $\mathbf G=\Res_{K/\mathbb Q}\mathrm{SL}(M_{\mathfrak c}\otimes\mathbb Q)$ is semisimple over $\mathbb Q$, its real points $\mathrm{SL}_9(\Kinf)=\prod_v\mathrm{SL}_9(K_v)$ form a connected group, and $\Gamma$ contains the principal congruence subgroup of level $\Nm\mathfrak M_0$ of the integral group of the $\mathbb Z$-lattice $M_{\mathfrak c}$, so it is a congruence subgroup. For the faithful rational representation required in \cite{EMV} we use the restriction of scalars of the standard representation on $M_{\mathfrak c}$, viewed as a $\mathbb Z$-lattice of rank $9\nK$, to which one may append the adjoint representation without changing the integral group or its principal congruence subgroups. We use the integral Lie lattice $\mathfrak g_{\mathbb Z}=\mathfrak{sl}(M_{\mathfrak c})$, which is preserved by $\Gamma$, and the form $B$ of Lemma~\ref{res:N:lemma:2}, which is integral on $\mathfrak g_{\mathbb Z}$. The Killing form of the real Lie algebra $\mathfrak{sl}_9(K_v)$ is $18\operatorname{Tr}_{K_v/\mathbb R}\operatorname{tr}_9$, so the Killing form of $\mathfrak g$ is $18B$; replacing $B$ by a fixed multiple, or $\mathfrak g_{\mathbb Z}$ by a fixed commensurable lattice, changes the comparison of denominators only by bounded factors. For each real type, $J$ is a fixed subgroup of $G$, because the identifications $\iota_v$ of Lemma~\ref{lem:K-measures} depend only on the type. Lemma~\ref{res:N:lemma:1} shows that $J$ is connected, has no compact factors and has trivial centralizer in $\mathfrak g$, and that $xJ$ is closed. The wedge of a basis of $\mathfrak l$ is primitive, because $\mathfrak l$ is the intersection of the integral lattice with a rational subspace, so the quotient is torsion-free. Its tensor square is primitive as well, so the discriminant is $18^{16\nK}$ times the absolute Gram determinant in \eqref{eq:N:6}. Hence $\operatorname{vol}(Y)\gg_K w^{8\kappa_{27}}$. This bound concerns the image orbit at level $\mathfrak M_0$ directly, so we need no estimate for the index of all rational stabilizers of the image.

It remains to rule out proper intermediate subgroups. By Lemma~\ref{lem:K-intermediate}, an intermediate subgroup $S$ for which $xS$ is closed of finite volume has identity component either $J$ or $G$. In the first case $S$ normalizes $J$, and the volume of $xS$ is at least a fixed multiple of $\operatorname{vol}(Y)$: the image of the identity component in the stabilizer quotient is the quotient by its own stabilizer, with the restricted Haar measure, and the normalizer has only finitely many components by the proof of Lemma~\ref{res:N:lemma:1}. Therefore, taking $V_0=w^{4\kappa_{27}}$ forces $S=G$ for sufficiently large $w$. This gives \eqref{eq:N:7}, after reducing $\nu$ if necessary to cover the finitely many real types. For bounded $w$ we use \cite[\S3.7, equations (3.8)--(3.9)]{EMV}, the definition of the norm and the supremum bound for sufficiently large Sobolev degree, and increase $d$ and the implied constant.
\end{proof}

\subsubsection{Exact ambient normalization}

We next compute the ambient mean of $B_f$ and bound the part of it that comes from the cusp. We work entirely on the real congruence cover $X$. The first lemma supplies integrability and reduction theory on $X$; it rests on the Siegel sets of Lemma~\ref{lem:K-siegel}, whose torus is the balanced diagonal torus.

\begin{lemma}\label{res:N:lemma:4}
Let $X$ be as in Lemma~\ref{res:N:lemma:1}. For $x=\Gamma y$, let $N_D(x)$ be the number of vectors of $M^1_{\mathfrak c}y$ of Euclidean norm at most $D$, including zero. Then $N_1\in L^6(dx)$, and $N_D\ll(1+D)^{9\nK}N_1$ for $D\ge0$. The region $\lambda(x)\ge t>0$ is compact, and on it $1+\mathrm{ht}(x)\ll_K\max(1,t^{-9/\nK})$. Here $\lambda$ is the size of Section~\ref{subsec:K-sizes}.
\end{lemma}

\begin{proof}
The counting functions and the adjoint height factor through the space $X_1=\mathrm{SL}(M_{\mathfrak c})\backslash G$ of level one, since $\mathrm{SL}(M_{\mathfrak c})$ preserves $M_{\mathfrak c}$ and the integral Lie lattice. The probability measure of level one is the pushforward of $dx$ by invariance, and the cover is finite. Write $n=9$.

We first recall the reduction theory. By Lemma~\ref{lem:K-siegel} there are finitely many $\xi_1,\dots,\xi_s\in\mathrm{SL}_9(K)$, a compact set $\omega$ of products $lu$, where $l\in\mathrm{SL}_9(\Kinf)$ is lower unitriangular and $u=\operatorname{diag}(u_1,\dots,u_n)$ with $u_i\in\Kinf^\times$, $\Nm u_i=1$ and $\prod u_i=1$, and a constant $c>0$, such that every $y\in G$ lies in some $\mathrm{SL}(M_{\mathfrak c})\xi_j\,lu\,a\,k$ with $lu\in\omega$, $k$ in the maximal compact subgroup $\prod_v\mathrm{SU}_9(K_v)$ (with $\mathrm{SU}_9(\mathbb R)=\mathrm{SO}_9$), and $a=\operatorname{diag}(a_1,\dots,a_n)$ with real $a_i>0$ acting identically at every archimedean place, $\prod a_i=1$ and $t_i=a_i/a_{i+1}\le c$. The anisotropic part $u$ of the real torus is compact modulo the diagonal units in $\mathrm{SL}(M_{\mathfrak c})$, which is why only the balanced torus $a$ appears. Fix a fractional ideal $\mathfrak d'$ with $M^1_{\mathfrak c}\xi_j\subseteq\mathfrak d'\OK^9$, scaled to $\Kinf^9$, for all $j$.

Next we compare $a$ with the minima. Let $v=x\,lua\,k$ with $x\in\mathfrak d'^9$ nonzero, and let $i$ be the largest index with $x_i\ne0$. Since $l$ is lower unitriangular and the rows are $x_i$ times the $i$th row of $lua$, the $i$th coordinate of $vk^{-1}$ is $x_iu_ia_i$, and so $\|v\|\ge\|x_iu_i\|a_i$. Since $\Nm(x_iu_i)\gg1$ and $|u_{i,v}|$ is bounded at every place, the inequality of arithmetic and geometric means gives $\|x_iu_i\|\gg1$, so $\|v\|\gg a_i\gg a_1$. Conversely, a fixed nonzero integral multiple of the first basis vector lies in $M^1_{\mathfrak c}\xi_j$ and has length $\ll a_1$. Hence $\lambda\asymp a_1^{\nK}$. If $\lambda\ge t$, then all $a_i\gg t^{1/\nK}$, and since $\prod a_i=1$ also all $a_i\ll t^{-8/\nK}$, while $l$, $u$ and their inverses are bounded. This gives compact containment, and the product bound for the operator norms of $y$ and $y^{-1}$ gives $\mathrm{ht}\le\|\operatorname{Ad}(y)\|\ll t^{-9/\nK}$, with constants depending on $\xi_j$ and $\omega$. The shortest length is continuous, by local finiteness on bounded sets. Therefore the thick part is compact; on the cover, take the finitely many integral translates of the compact set of representatives.

Next we prove integrability. It suffices to integrate the nonnegative lift over these Siegel coordinates, since they contain a representative of every point. In the coordinates $l,u,a,k$, Haar measure is proportional to
\begin{equation*}
\prod_{i<j}(a_i/a_j)^{\nK}\,dl\,du\,dk\prod_{i<n}dt_i/t_i
=\prod_{i<n}t_i^{\nK i(n-i)}\,dl\,du\,dk\prod_{i<n}dt_i/t_i,
\end{equation*}
where $dl$ is Lebesgue measure on the entries of $\Kinf$ below the diagonal, $du$ is a Haar measure on the norm-one diagonal torus and $dk$ is the Haar probability measure. To see this, conjugate out $k$ in the left-invariant differential $y^{-1}dy$. This gives the direct sum of $(ua)^{-1}(l^{-1}dl)(ua)$, $u^{-1}du+a^{-1}da$ and $dk\,k^{-1}$. The first term has unipotent triangular Jacobian before conjugation, and conjugation by $ua$ scales the entry $(i,j)$, a copy of $\Kinf$ of real dimension $\nK$, by $u_i^{-1}u_ja_i^{-1}a_j$ at each place, with total Jacobian $\prod_{i>j}(a_j/a_i)^{\nK}$ because $\Nm u_i=1$. Only the proof of integrability uses this proportionality; $dx$ is a probability measure throughout.

Counting the coordinates $x_i\in\mathfrak d'$ backwards from the last, as above, each $x_i$ lies in a box of side $\ll1/a_i$ at every embedding once the later coordinates are fixed, and such a box contains $\ll(1+1/a_i)^{\nK}$ elements of $\mathfrak d'$. Hence $N_1\ll\prod_i(1+1/a_i)^{\nK}$. Put $A_j=\prod_{i\le j}a_i^{-1}$ and $A_0=1$. Since $a_i\ll a_j$ for $i\le j$, each product of $j$ of the inverses is $\ll A_j$. Moreover,
\begin{equation*}
A_j=\prod_{i<n}t_i^{-\min(i,j)+ij/n}\ll \prod_{i<n}t_i^{-i(n-i)/n},
\end{equation*}
since $t_i\le c$ and $\min(i,j)-ij/n\le i(n-i)/n$. Thus $N_1^6\ll\prod_it_i^{-6\nK i(n-i)/n}$, and since $\nK i(n-i)(1-6/n)>0$ for each $i$, the sixth power of $N_1$ is integrable. Finally, cover a ball of radius $D$ in $V$ by $O((1+D)^{9\nK})$ cubes of diameter at most one; in each occupied cube, subtracting one lattice point injects its lattice points into the unit ball.
\end{proof}

The next lemma computes the ambient mean of $B_f$ exactly and bounds the contribution of the cusp $\lambda<t$.

\begin{lemma}\label{res:N:lemma:5}
Let $B_f$ be as in \eqref{eq:N:4}, with the residue test replaced by any residue subset of fraction $\rho_a$, and let $f$ be a bounded nonnegative compactly supported Borel function. Then
\begin{equation}
\int_X B_f\,dx=R^{27}\rho_a\int f,\qquad
\int_{\lambda< t} B_f\,dx\ll_{\rm fixed} R^{27}\|f\|_\infty t^{9/2}.\label{eq:N:8}
\end{equation}
The second bound is uniform over $f$ with a common bounded support and over $t>0$.
\end{lemma}

\begin{proof}
We first treat $j=1$ or $3$ unscaled rows and a residue subset $\mathcal B$ of $(M_{\mathfrak c}/\mathfrak M_0M_{\mathfrak c})^j$. Averaging over $X$ the counting measure of the passing $K$-independent rows $Ny$ defines a measure on the open subset of $V^j$ of $j$-tuples that are $K_v$-linearly independent at every archimedean place $v$; it is locally finite by Lemma~\ref{res:N:lemma:4}. Since the probability measure on $X$ is invariant, this measure is invariant under the right action of $G$. The action is transitive because $j<9$: complete the rows at each place to a matrix of determinant one. Lebesgue measure on the open set is also invariant.

We recall why the two measures are proportional. Convolving the invariant measure with a smooth compactly supported probability density on $G$ leaves it unchanged. The convolution has a continuous density with respect to Lebesgue measure. Indeed, locally, for rows $v$ and group variable $h$, the map $(v,h)\mapsto(v,vh)$ is a submersion, since at the standard rows the first $j$ rows of a traceless infinitesimal matrix are arbitrary at every place. On a compact neighborhood in the target only $v$ in a compact set occur, by compactness of the support of the kernel. In finitely many submersion charts with a smooth partition of unity, the kernel densities in $(v,vh)$ are obtained by integrating smooth compactly supported functions in the other coordinates, so they are continuous and bounded there; now integrate against the locally finite starting measure in $v$. Thus the density is continuous and invariant, hence constant by transitivity.

To identify the constant, take a continuous test $\phi$ with compact support in the open set and nonzero integral, and replace it by $\phi(\cdot/D)$ with $D\to\infty$. For each fixed $y$, the count divided by $D^{9\nK j}$ tends to $\#\mathcal B\,\Nm\mathfrak M_0^{-9j}\int\phi$: each residue class gives a translate of the lattice $(\mathfrak M_0M^1_{\mathfrak c}y)^j$, of covolume $\Nm\mathfrak M_0^{9j}$ since $M^1_{\mathfrak c}$ has covolume one and $\det y=1$ at every place, so the count is a Riemann sum over shrinking parallelepipeds, and the excluded dependent rows do not contribute. For $D\ge1$ the normalized count is bounded by $O_\phi(N_1^j)$, by Lemma~\ref{res:N:lemma:4}, and this bound is integrable. Dominated convergence identifies the constant as $\#\mathcal B\,\Nm\mathfrak M_0^{-9j}$. This is an identity of measures on the independent locus, whose complement is Lebesgue-null since at each place it is the zero set of a nontrivial polynomial in the coordinates. Stripping the three rows by $S_i^{1/\nK}$ contributes the Jacobian factor $\prod_iS_i^{9}=R^{27}$ to the integral, which proves the first assertion.

For the second assertion, take $j=1$ and no residue restriction: the mean number of nonzero vectors in the ball of Euclidean radius $t^{1/\nK}$ in $V$ is the volume of that ball, so $dx\{\lambda<t\}\ll t^{9}$. Since $R$ is bounded below and the $X_i$ are fixed, Lemma~\ref{res:N:lemma:4} with $D\asymp S_i^{1/\nK}$ gives $B_f\ll\|f\|_\infty\prod_iS_i^9N_1^3=\|f\|_\infty R^{27}N_1^3$. The Cauchy--Schwarz inequality and $N_1\in L^6$ now give the second assertion.
\end{proof}

\subsubsection{Cutting off and summing}

Finally we combine the effective comparison of Lemma~\ref{res:N:lemma:3} with the ambient computation of Lemma~\ref{res:N:lemma:5}. The indicator $\mathbf1_{\lambda_1(\Lambda_h)\ge\sigma}$ in \eqref{eq:N:1} is not smooth, so we first replace it by smooth cutoffs. The next lemma proves Proposition~\ref{prop:aux33} for smooth tests and gives the transfer error explicitly.

\begin{lemma}\label{res:N:lemma:6}
Under the hypotheses of Section~\ref{subsec:period-conventions}, for fixed smooth $f$, the bound \eqref{eq:N:2} holds, and \eqref{eq:N:3} holds even with $T^{-9\eta/2}$ in place of $T^{-\eta}$. More precisely, with $d$ as in Lemma~\ref{res:N:lemma:3}, the transfer error divided by $R^{27}$ is
\begin{equation}
O_{\rm fixed}\big(w^{-\nu}\max(1,\sigma^{-1})^{9d/\nK+27}\|f\|_{C^d}\big)
=O_{\rm fixed}\big(w^{-\nu}T^{(9d/\nK+27)\eta}\|f\|_{C^d}\big),\label{eq:N:9}
\end{equation}
uniformly over $f$ with a common compact support, where the norm includes the derivatives of order zero.
\end{lemma}

\begin{proof}
Choose a fixed smooth nonnegative bump function on $G$ with integral one for Haar measure, supported where the operator norms of $h$ and $h^{-1}$ are both less than $2$ at every place. Since such $h$ change Euclidean lengths by a factor less than $2$, they change sizes by a factor less than $2^{\nK}$. Averaging $\mathbf1_{\lambda(xh)\ge2^{-\nK}\sigma}$ and $\mathbf1_{\lambda(xh)\ge2^{\nK}\sigma}$ against this bump gives functions $\chi_+$ and $\chi_-$, respectively. Then
\begin{equation*}
\mathbf1_{\lambda\ge4^{\nK}\sigma}\le\chi_-\le\mathbf1_{\lambda\ge\sigma}\le\chi_+\le\mathbf1_{\lambda\ge4^{-\nK}\sigma}.
\end{equation*}
The right-action derivatives of $\chi_\pm$ of each fixed order are uniformly bounded, as one sees by changing variables in the bump integral so that the derivatives fall on the bump. Both supports are compact by Lemma~\ref{res:N:lemma:4}. The sum \eqref{eq:N:4} is locally finite on $G$ for each fixed test and fixed scales, hence smooth. On $\lambda\ge4^{-\nK}\sigma$, disjoint balls of Euclidean radius $\sigma^{1/\nK}/8$ show that there are $O(\prod_i(1+(S_i/\sigma)^{1/\nK})^{9\nK})\ll_{\rm fixed} R^{27}\max(1,\sigma^{-1})^{27}$ candidates in the support of the test or of its derivatives. A right derivative acts on a stripped row $v$ by $v\mapsto vZ$ for a fixed matrix $Z\in\mathfrak g$, and higher derivatives likewise give bounded combinations on the fixed compact support, so no additional growing factor $S_i$ appears. Therefore the Leibniz rule and Lemma~\ref{res:N:lemma:4} give
\begin{equation*}
\mathcal S_d(\chi_\pm B_f)\ll_{\rm fixed}R^{27}\max(1,\sigma^{-1})^{9d/\nK+27}\|f\|_{C^d},
\end{equation*}
where the $L^2$ bound uses that $dx$ is a probability measure. Since $\sigma=c_\sigma T^{-\eta}$, this gives the second form of \eqref{eq:N:9}. By Lemmas~\ref{res:N:lemma:1} and~\ref{res:N:lemma:3}, the period \eqref{eq:N:1} lies between the ambient means of $\chi_-B_f$ and $\chi_+B_f$, up to $R^{27}$ times \eqref{eq:N:9}. The upper mean is at most the unrestricted mean, given by the first identity in \eqref{eq:N:8}. The lower mean falls short of it by at most the second bound in \eqref{eq:N:8} with $t=4^{\nK}\sigma$, which is $O(R^{27}T^{-9\eta/2})$. Taking $4\kappa=\nu$ and $b\ge d$ proves the assertions, since $9d/\nK+27\le72b+27$; we obtain common exponents for the fixed lists by taking minima and maxima.
\end{proof}

Sharp boxes and height shells are handled by approximating their indicators from above and below by smooth tests. The next lemma shows that this gives \eqref{eq:N:3} with the exact volume.

\begin{lemma}\label{res:N:lemma:7}
Let $f$ be the indicator of a fixed bounded box in $V^3$, optionally cut by the stripped height shell of Proposition~\ref{prop:aux27}, that is, by a condition $c_1\le\mathscr H\big(\det\big(\sum x_iv_i\big)\big)<c_2$ with fixed $0<c_1<c_2$ depending only on the label class, where $\mathscr H$ is the archimedean height of the normalized determinant cubic defined there. Then \eqref{eq:N:3} holds with the actual volume, not merely with a fixed enlarged volume. The shell is a test on the stripped Hermitian rows $v_i$; we do not need that an arbitrary assignment has the invariant interface of Section~\ref{sec:aux27}.
\end{lemma}

\begin{proof}
We first show that the boundary of the tested set has small neighborhoods. As a function $p(v)$ of the $27\nK$ real coordinates, the height is a product over the archimedean places of local heights of the form $\max(4|I_3/3|_v^3,27|J_3/27|_v^2)$, evaluated on the cubic at $v$. It is therefore nonnegative, locally Lipschitz, and positively homogeneous of degree $36\nK$ under the real scaling $v\mapsto rv$ at every place, since the cubic coefficients have degree three, $I_3,J_3$ have degrees four and six, and $\prod_v|r^{36}|_v=r^{36\nK}$. Each level $c$ of the shell is strictly positive and fixed for the label class. In a fixed ball of radius $B$, the $h$-neighborhood of the level set lies in $|p-c|\le Ch$, by the Lipschitz bound on a larger ball. On each ray $r\omega$ along which this band meets $0\le r\le B$, and when $Ch<c/2$, we have $p(\omega)\ge c/(2B^{36\nK})$, and the radial length of the band is at most
\begin{equation*}
p(\omega)^{-1/(36\nK)}\big((c+Ch)^{1/(36\nK)}-(c-Ch)^{1/(36\nK)}\big)\ll h.
\end{equation*}
Polar integration gives volume $O(h)$, and the faces of the box satisfy the same bound by slabs. These estimates apply to the entire boundary, whatever the conventions at the endpoints.

Now let $D$ be the tested set. Convolve the indicators of its open $2h$-enlargement and of $\{v\in D:\operatorname{dist}(v,D^c)>2h\}$ with a nonnegative smooth probability bump supported in the ball of radius $h$, rescaled from a fixed Euclidean bump. The resulting upper and lower tests bracket $\mathbf1_D$, have bounded common support and supremum at most one, and have $C^d$ norms $O(h^{-d})$ by the $L^1$ norms of the derivatives of the bump. Their integrals differ from $\operatorname{vol}(D)$ by $O(h)$, since they disagree with $\mathbf1_D$ only in the $3h$-neighborhood of the boundary. Take $h=h_0T^{-\eta}$ with a fixed, sufficiently small $h_0$. Then \eqref{eq:N:9} costs at most $O_{\rm fixed}(w^{-\nu}T^{(d+9d/\nK+27)\eta})$, which is within $O(E)$. The loss in the lower ambient mean is still $O(T^{-9\eta/2})$ by \eqref{eq:N:8}, and the $O(h)$ error in the real volume gives \eqref{eq:N:3}. This argument is separate from the proof of \eqref{eq:N:2} for a fixed smooth majorant.
\end{proof}

The last lemma sums these estimates over the labels, using Proposition~\ref{prop:aux20}.

\begin{lemma}\label{res:N:lemma:8}
Choose $0<\eta<\min(1/296,3\kappa/(75b+37))$ and $0<\delta<\min(1/8,3\kappa,\eta/2,2\theta_K)$. With the labels and cutoffs of Section~\ref{subsec:period-conventions}, the exact tests of Lemmas~\ref{res:N:lemma:6} and~\ref{res:N:lemma:7} satisfy
\begin{equation}
\frac1{T^{10}}\sum_{\rm labels}\frac{w^4}{(u_1u_2)^2}\sup_P\mathcal P_P(f_a)
=2\sqrt{C_0}\sum_{\rm outer}\frac{U^8}{m(u_1u_2)^2}
\sum_{a\in\mathcal G_{S_0}}D(a)\rho_a\int_{V^3} f_a
+O_{\rm fixed}(T^{-\delta}),\label{eq:N:10}
\end{equation}
where $D(a)$ and $\theta_K$ are as in Section~\ref{sec:aux20}. For counts that are only dominated by these tests, the equality becomes an upper bound.
\end{lemma}

\begin{proof}
The main term and the absolute error in \eqref{eq:N:3} are uniform over the nonempty set of modules, so they also apply to the supremum over $P$. For $w\le T^{3/2}$, packing as in the proof of Lemma~\ref{res:N:lemma:6} bounds the count by $O_{\rm fixed}(R^{27}T^{27\eta})$, and the same bound holds for the ambient term. Since $w^4R^{27}=(TU)^9(m\ell)^{-1/2}$, summing $\ell^{-1/2}$ over the labels with $\ell\le T^{3/2}/m$ shows that replacing the count by the ambient term for these $w$ costs $O_{\rm fixed}(T^{39/4+27\eta})$ in total, before normalization. For larger $w$, we sum $\ell^{-1/2}$ over the labels with $\ell\le C_0T^2/(mU^2)$ and use $w^{-4\kappa}\le T^{-6\kappa}$; this gives errors
\begin{equation*}
O_{\rm fixed}(T^{10-6\kappa+(72b+27)\eta}+T^{10-\eta}).
\end{equation*}
The first saving exceeds $3\kappa$, and $1/4-27\eta>1/8$. We then apply Proposition~\ref{prop:aux20} to the completed ambient sum with the constant functions $F_a(z)=\rho_a\int f_a$, which have variation zero, keeping its conditions that $\fl$ is squarefree and prime to $\fm$ and that $k\ne1$. The integral $\int_0^{C_0}z^{-1/2}dz=2\sqrt{C_0}$ gives \eqref{eq:N:10}, with an additional error $O_{\rm fixed}(T^{-2\theta_K}\log(2T))$ after division by $T^{10}$. The same argument, starting from \eqref{eq:N:2}, recovers the one-sided conclusion of Proposition~\ref{prop:aux29} directly.
\end{proof}

\subsection{Period comparison on congruence covers}\label{sec:aux55}

The all-arithmetic comparison of Section~\ref{sec:aux65} needs the comparison of Lemma~\ref{res:N:lemma:3} on congruence covers whose level is not fixed. In this subsection we prove such a comparison, losing only the square root of the index of the cover. The proof also records the ambient mean of independent-row sums at every level and realizes the module average as an invariant lift; Section~\ref{sec:aux65} uses both facts.

\begin{proposition}\label{prop:aux55}
Let the field $F=K(\sqrt k)$, the projective module $P$ and the lattice $M_P$ be as in Section~\ref{sec:aux27}, with $w=\Nm\fk$, and let $\alpha_P$, $M_{\mathfrak c}$, $M^1_{\mathfrak c}$ and $g_P$ be as in Section~\ref{subsec:period-conventions}. Let $j$ denote the action of $\mathrm{SL}_3(\Finf)$ on $V$ and $J=j(\mathrm{SL}_3(\Finf))$. Let $\mathfrak N$ be a nonzero integral ideal, let $\Gamma(\mathfrak N)\subseteq\mathrm{SL}(M_{\mathfrak c})$ be the principal congruence subgroup of level $\mathfrak N$, of index $I_{\mathfrak N}$, let $X(\mathfrak N)=\Gamma(\mathfrak N)\backslash\mathrm{SL}_9(\Kinf)$, and let $dx_{\mathfrak N}$ be its Haar probability measure. Write $\mu$ for the image of the Haar probability measure on $\mathrm{SL}(P)\backslash\mathrm{SL}_3(\Finf)$ under $h\mapsto\mathrm{SL}(M_{\mathfrak c})g_Pj(h)$. Then there are $d\ge1$ and $\kappa>0$, depending only on $K$, such that every $J$-invariant probability lift $\widetilde\mu$ of $\mu$ to $X(\mathfrak N)$ satisfies $|\widetilde\mu(f)-dx_{\mathfrak N}(f)|\ll_KI_{\mathfrak N}^{1/2}w^{-\kappa}\mathcal N_d(f)$ for smooth compactly supported $f$. Here $\mathcal N_d$ is the supremum norm of the right-action derivatives of order at most $d$, weighted by $(1+\mathrm{ht})^d$, where $\mathrm{ht}(\Gamma y)=\sup_{0\ne Z\in\mathfrak{sl}(M_{\mathfrak c})}\|\operatorname{Ad}(y^{-1})Z\|^{-1}$ is pulled back from level one.
\end{proposition}

\begin{proof}
The proof has two parts. We first deduce the comparison on $X(\mathfrak N)$ from the comparison at level one and a uniform spectral gap for a fixed copy of $\mathrm{SL}_3(\mathbb Z)$; we then compute ambient means of independent-row sums and realize the module average as a lift.

Lemma~\ref{res:N:lemma:3} at level one gives $|\mu(f)-dx_1(f)|\ll w^{-\nu}\mathcal N_d(f)$ for fixed $\nu>0$ and $d\ge1$; here the Sobolev norm with respect to the probability measure is bounded by the given supremum norm, and exchanging $h$ with $\bar h$ does not change the image. Next, consider the subgroup $\mathrm{SL}_3(\mathbb Z)\subseteq\mathrm{SL}_3(F)$, acting on $V$ by $A\mapsto h^tAh$ at every place; its image $j(\mathrm{SL}_3(\mathbb Z))$ is a fixed discrete subgroup of $G=\mathrm{SL}_9(\Kinf)$ acting on every cover $X(\mathfrak N)$ by right translation. We claim that it has no invariant vector in the orthogonal complement of the constants in $L^2(X(\mathfrak N))$. Its element $h_0$ with $2\times2$ block $\left(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\right)$ and final diagonal entry one acts on $V$ by a matrix that is diagonalizable over $\mathbb R$ in a basis independent of the place, with positive eigenvalues $\lambda^{\pm2},\lambda^{\pm1},1$, $\lambda=(3+\sqrt5)/2$, which are not all equal, as one sees on diagonal forms. A vector fixed by $j(h_0)$ is fixed by each elementary unipotent subgroup $\{1+tE_{ij}:t\in K_v\}$ of $\mathrm{SL}_9(K_v)$, at any place $v$, between distinct eigenspaces: conjugate its parameter to zero by powers of $j(h_0)$ and use strong continuity. For indices in the same eigenspace, we obtain the unipotent by commutators through an index in a different eigenspace, using $[1+tE_{ij},1+E_{jk}]=1+tE_{ik}$. These unipotents generate $\mathrm{SL}_9(K_v)$ for every $v$, hence all of $G$, whose fixed vectors in $L^2(X(\mathfrak N))$ are constant by transitivity (convolve with a smooth probability bump to obtain a smooth representative). We now use Kassabov's bound for the Kazhdan constant~\cite[Theorem~A]{Kassabov}: for $n\ge3$, in a unitary representation of $\mathrm{SL}_n(\mathbb Z)$ without fixed vectors, each unit vector is displaced by at least $(64\sqrt n+2850)^{-1}$ by some elementary generator with entry $\pm1$. By the parallelogram identity, for each centered vector one of the associated operators $(1+R_a)/2$, where $R_af(x)=f(xj(a))$, contracts it by the factor $c=(1-(64\sqrt3+2850)^{-2}/4)^{1/2}<1$. The operator norms for $\mathcal N_d$ of this fixed finite set of operators are bounded by some $A\ge2$ uniformly in $\mathfrak N$, by conjugating the derivatives and the height by $j(a)$.

We iterate these averages. Write $f_0=f$ and $b=dx_{\mathfrak N}(f)$, and at each step choose an operator that contracts $f_i-b$. Both integrals are preserved, $\|f_n-b\|_2\le c^n\mathcal N_d(f)$ and $\mathcal N_d(f_n)\le A^n\mathcal N_d(f)$. Let $\pi:X(\mathfrak N)\to X(\OK)$ be the projection and $L_n(x)=\sum_{\pi z=x}|f_n(z)-b|^2$. The smooth function $L_n-I_{\mathfrak N}|b|^2$ is compactly supported, and by the product rule, using the height on one factor, its norm is $O(I_{\mathfrak N}A^{2n}\mathcal N_d(f)^2)$. Integration against Haar measure gives $dx_1(L_n)=I_{\mathfrak N}\|f_n-b\|_2^2$. Positivity and the Cauchy--Schwarz inequality now give $|\widetilde\mu(f)-b|^2\le\mu(L_n)\ll I_{\mathfrak N}(c^{2n}+w^{-\nu}A^{2n})\mathcal N_d(f)^2$. Taking $n=\lfloor\nu\log w/(2\log(A/c))\rfloor$ shows that $\kappa=\nu\log(1/c)/(2\log(A/c))$ works. No hypothesis on the relative masses of the individual sheets is used.

We turn to the identity for independent rows on $X(\mathfrak N)$. Let $\psi_P$ be a function on $(M_{\mathfrak c}/\mathfrak NM_{\mathfrak c})^3$ with mean $\tau_P$. If $S_i>0$ with $\prod_iS_i=R^3$, and $f$ is a bounded compactly supported Borel function of three rows in $V$, then the ambient mean of
\begin{equation*}
B_f(\Gamma(\mathfrak N)y)=\sum_{\substack{Z\in M_{\mathfrak c}^3\\ \operatorname{rank}_KZ=3}}\psi_P(Z)f\big(((Zy)_i/S_i^{1/\nK})_i\big)
\end{equation*}
is $\tau_PR^{27}\int f$. This follows from Lemma~\ref{res:N:lemma:5} by linearity over the finitely many residue classes and, for a signed test, by taking its positive and negative parts. In particular the formula holds at every level, with no leading constant depending on the level. To realize the module average as a lift, take the subgroup of $\mathrm{SL}(P)$ acting as the identity on $M_P/\mathfrak NM_P$; it has finite index. Pushing forward the Haar probability measure on its quotient by the map $h\mapsto\Gamma(\mathfrak N)g_Pj(h)$ gives a $J$-invariant probability lift. For a residue test invariant under the action of $\mathrm{SL}(P)$, the lifted sum descends, and its integral is the module average. No condition of equal mass on the sheets is needed.
\end{proof}

\section{Orbital integration and the radial strip majorant}\label{sec:orbital}

In this section we express the mixed moment $P_X$ as an integral over adelic quotients, and we reduce the upper bound of Theorem~\ref{thm:main} to the estimation of a thin remainder. Section~\ref{sec:orbital:conv} fixes the measures, the class decomposition of the binary quartic forms and the adelic volume of the family $\mathcal E_K(X)$. Section~\ref{sec:aux40} assigns to binary quartic forms over $K$ local weights whose product, summed over the forms attached to a curve $E$, equals $(s_2(E)-1)/|E(K)[2]|$, and computes the total mass of these weights. For each pair $(a,b)$ of leading coefficients it then introduces a group $G_a$ over $K$ acting on Hermitian nets over the quadratic algebra $F=K[\theta]/(\theta^2-a)$, whose everywhere locally soluble rational orbits above a given quartic are indexed by the $3$-Selmer group of its curve. Summing an adelic test function over the rational nets and integrating over $G_a(K)\backslash G_a(\mathbb A_K)$ gives a quantity $\Theta_X$ that equals $P_X$ up to a power saving; replacing the rational sum by an integral gives a volume $\mathcal V_X=(6+o(1))N_X$. The constant $6$ is the product of the Tamagawa number $2$ of $\mathrm{PGL}_2$ and the Tamagawa number $3$ of $G_a$; the regulator, the class number, the number of roots of unity and the discriminant of $K$ enter the quartic mass and $N_X$ in the same way and cancel. Thus $M_X/N_X$ equals $12$ plus the normalized discrepancy $(\Theta_X-\mathcal V_X)/N_X$. Section~\ref{sec:aux57} prepares this discrepancy for the lattice-point estimates of the later sections. It replaces the archimedean weight by a radial majorant, a function of the covolumes of the rank-one sublattices of a binary $\OK$-lattice averaged over a strip in $b$, unfolds the resulting integral to a product of homogeneous spaces of $\mathrm{SL}_3$ over $\Kinf$ and $\Finf$, and attaches to each point a unimodular Hermitian $\OK$-lattice $\Lambda$ of rank nine. Where $\Lambda$ has no short vector, the effective equidistribution of Section~\ref{sec:periods} bounds the mass by its expected value. What remains are the arithmetic failures $\mathcal A_Y$ and the thin mass $\mathcal J_{Y,\eta}$, which are bounded in Sections~\ref{sec:thin}--\ref{sec:upper}.

\subsection{Measures, classes of quartic forms, and the volume of the family}\label{sec:orbital:conv}

We first fix the normalizations used in this section. On $\Kinf$ we use the measure $dx_\infty=|D_K|^{-1/2}dx$, where $dx$ is the measure of Lemma~\ref{lem:K-measures}; on $K_{\fp}$ we use the Haar measure giving $\mathcal O_{\fp}$ volume one. For these choices $\OK$ has covolume one in $\Kinf$, the quotient $K\backslash\mathbb A_K$ has volume one, and for an $\OK$-lattice $\mathcal L=W\cap\prod_{\fp}\mathcal L_{\fp}$ in a $K$-vector space $W$ with a $K$-basis, the covolume of $\mathcal L$ in $W\otimes_{\mathbb Q}\mathbb R$ is $\prod_{\fp}\operatorname{vol}(\mathcal L_{\fp})^{-1}$. On every $K$-vector space with a chosen $K$-basis we use the product of these measures in the coordinates of the basis. For a linear algebraic group $G$ over $K$ and a nonzero invariant top form $\omega$ defined over $K$, we write $|\omega|_v$ for the induced Haar measure on $G(K_v)$, computed with the measures just fixed on the coordinates. When $G$ is semisimple, the product measure $\prod_v|\omega|_v$ on $G(\mathbb A_K)$ is the Tamagawa measure, independently of $\omega$ by the product formula, because the factor $|D_K|^{-\dim G/2}$ in the definition of the Tamagawa measure \cite{Weil} is the product over the finite places of the discrepancy between the self-dual measures and our measures, and we have moved it to the archimedean factor. We write $\tau(G)$ for the Tamagawa number. We use $\tau(\mathrm{SL}_n)=1$ and $\tau(\mathrm{PGL}_n)=n$ over every number field, and $\tau_K(\operatorname{Res}_{L/K}G)=\tau_L(G)$ for a finite extension $L/K$ \cite{Weil,OnoRelative,Kottwitz}.

Next we describe the classes of integral binary quartic forms. The group $\mathrm{PGL}_2$ acts on the space $V_2$ of binary quartic forms $f=ax^4+bx^3y+cx^2y^2+dxy^3+ey^4$ on the right by $f\cdot g=(\det g)^{-2}f(g\mathbf x)$, where $g$ acts on the column vector $\mathbf x=(x,y)^t$; the invariants $I(f)=12ae-3bd+c^2$ and $J(f)=72ace+9bcd-27ad^2-27eb^2-2c^3$, and the discriminant $\Delta(f)=(4I^3-J^2)/27$, are invariant under this action. For a fractional ideal $\mathfrak q$ of $K$ put
\begin{equation*}
M_{\mathfrak q}=\mathfrak q e_1\oplus\OK e_2,\qquad V_{\mathfrak q}=\{f:\ a\in\mathfrak q^{-2},\ b\in\mathfrak q^{-1},\ c\in\OK,\ d\in\mathfrak q,\ e\in\mathfrak q^2\},
\end{equation*}
so that $V_{\mathfrak q}$ is the set of forms with $f(M_{\mathfrak q})\subset\mathfrak q^{2}$. Let $\Gamma_{\mathfrak q}$ be the image in $\mathrm{PGL}_2(K)$ of the group of $g\in\mathrm{GL}_2(K)$ with $gM_{\mathfrak q}=\fa M_{\mathfrak q}$ for some fractional ideal $\fa$. If $gM_{\mathfrak q}=\fa M_{\mathfrak q}$ then $(\det g)=\fa^2$, and hence $V_{\mathfrak q}\cdot g=V_{\mathfrak q}$. Locally, $\Gamma_{\mathfrak q}$ is the stabilizer of the homothety class of $M_{\mathfrak q}\otimes\mathcal O_{\fp}$, a conjugate $K_{\mathfrak q,\fp}$ of $\mathrm{PGL}_2(\mathcal O_{\fp})$, and $\Gamma_{\mathfrak q}=\mathrm{PGL}_2(K)\cap\prod_{\fp}K_{\mathfrak q,\fp}$. The determinant induces a bijection between the class set $\mathrm{PGL}_2(K)\backslash\mathrm{PGL}_2(\mathbb A_{K,f})/\prod_{\fp}\mathrm{PGL}_2(\mathcal O_{\fp})$ and $\Cl(K)/\Cl(K)^2$, by strong approximation for $\mathrm{SL}_2$ \cite[Chapter~7]{PlatonovRapinchuk}. We fix a set $\mathcal Q$ of fractional ideals representing $\Cl(K)/\Cl(K)^2$, each coprime to $6$, and we have the decomposition
\begin{equation}
\mathrm{PGL}_2(K)\backslash\mathrm{PGL}_2(\mathbb A_K)=\bigsqcup_{\mathfrak q\in\mathcal Q}\Gamma_{\mathfrak q}\backslash\Big(\mathrm{PGL}_2(\Kinf)\times\prod_{\fp}K_{\mathfrak q,\fp}\Big).\label{eq:Q0:classes}
\end{equation}
Since $\tau(\mathrm{PGL}_2)=2$, it follows that
\begin{equation}
\sum_{\mathfrak q\in\mathcal Q}\operatorname{vol}\big(\mathrm{PGL}_2(\Kinf)/\Gamma_{\mathfrak q}\big)\prod_{\fp}\operatorname{vol}(K_{\mathfrak q,\fp})=2,\label{eq:Q0:tau2}
\end{equation}
for the measures $|\omega|_v$ of any invariant top form $\omega$ defined over $K$. When $K=\mathbb Q$ there is one class, $V_{\mathbb Z}$ is the lattice of integral forms, and $\Gamma_{\mathbb Z}=\mathrm{PGL}_2(\mathbb Z)$.

The structure of $\Gamma_{\mathfrak q}$ near its cusps is as follows. The group $\Gamma_{\mathfrak q}$ acts on $\mathbb P^1(K)$ with finitely many orbits. For the line $L_0=Ke_1$, an upper triangular $g$ with $gM_{\mathfrak q}=\fa M_{\mathfrak q}$ has diagonal entries generating $\fa$ and upper entry in $\fa\mathfrak q$; dividing by the lower diagonal entry, we find
\begin{equation}
\operatorname{Stab}_{\Gamma_{\mathfrak q}}(L_0)=\left\{\begin{pmatrix}\varepsilon&t\\0&1\end{pmatrix}:\ \varepsilon\in\OK^\times,\ t\in\mathfrak q\right\},\qquad
f\cdot\begin{pmatrix}\varepsilon&t\\0&1\end{pmatrix}=\varepsilon^{-2}f(\varepsilon x+ty,y).\label{eq:Q0:stab}
\end{equation}
On the coefficients this is $a\mapsto\varepsilon^2a$ and $b\mapsto\varepsilon(b+4at)$, and it acts on $(c,d,e)$ by a triangular transformation with diagonal $(1,\varepsilon^{-1},\varepsilon^{-2})$. Every other orbit of $\Gamma_{\mathfrak q}$ on $\mathbb P^1(K)$ contains a line $\gamma_jL_0$ with $\gamma_j\in\mathrm{GL}_2(K)$, and conjugation by $\gamma_j$ carries $M_{\mathfrak q}$ to a module of the form $\fa_j M_{\mathfrak q_j}$ with $\mathfrak q_j$ in the same class as $\mathfrak q$ modulo squares. We fix such $\gamma_j$ once and for all; there are finitely many, and the analysis at the cusp $\gamma_jL_0$ is the analysis at $L_0$ for $\mathfrak q_j$.

Finally we recall the family. Let $S=\mathbb A^2$ with the action $u\cdot(A,B)=(u^4A,u^6B)$ of $\mathbb G_m$. By Section~\ref{sec:family}, the classes of the integral ideals $\fg$ fixed there index the pieces of a fundamental domain $\Sigma=\bigsqcup_{\fg}\big(S(K)\cap\prod_{\fp}\Sigma_{\fg,\fp}\times\Sigma_\infty\big)$ for $\mathbb G_m(K)$ acting on $S(K)$, in the sense of Bhargava, Shankar and Wang \cite[Proposition~2.1 and Lemma~2.2]{BSW2}: here $\Sigma_{\fg,\fp}$ is the open compact set of pairs that are $\fg$-minimal at $\fp$, that is, $(A,B)\in\fg_{\fp}^4\times\fg_{\fp}^6$ and not in $(\fp\fg)_{\fp}^4\times(\fp\fg)_{\fp}^6$, and $\Sigma_\infty\subset S(\Kinf)$ is a fundamental domain for the action of $\OK^\times$ on which the local heights $\max(|4A^3|_v,|27B^2|_v)^{1/(12d_v)}$ at the different archimedean places are comparable. On the $\fg$-piece the height is $H(A,B)=\Nm\fg^{-12}\prod_{v\in\Minf}\max(|4A^3|_v,|27B^2|_v)$, and $\mathcal E_K(X)$ is in bijection with the nonsingular points of $\Sigma$ with $H<X$. We put
\begin{equation}
\mathcal N_X=\sum_{\fg}\operatorname{vol}\big(\{(A,B)\in\Sigma_\infty:\ \Nm\fg^{-12}\textstyle\prod_v\max(|4A^3|_v,|27B^2|_v)<X\}\big)\prod_{\fp}\operatorname{vol}(\Sigma_{\fg,\fp}),\label{eq:Q0:NX}
\end{equation}
the adelic volume of the family. The count of Proposition~\ref{prop:aux5} is the lattice-point count of the pieces of $\Sigma$ followed by Möbius inversion over the ideals of $K$, and its main term is $\mathcal N_X$; thus $N_X=\mathcal N_X+o(T^{10})$ and $\mathcal N_X=c_KT^{10}$, where $c_K$ is the constant of Section~\ref{sec:family}. All comparisons of masses with $N_X$ in this section pass through $\mathcal N_X$. In particular, the regulator, the class number, the number of roots of unity and the discriminant of $K$, which enter $c_K$, never have to be computed: the quartic masses below are expressed as multiples of $\mathcal N_X$.

\subsection{Quartic weights and orbital integration}\label{sec:aux40}

This subsection sets up the orbital integration on which both bounds rest. Proposition~\ref{prop:aux40} first describes weights on binary quartic forms that count nonzero $2$-Selmer elements, together with their total mass. It then describes the Hermitian nets that represent nonzero $3$-Selmer elements on the same curve, and it compares the resulting theta integral $\Theta_X$ with its volume $\mathcal V_X$.

\begin{proposition}\label{prop:aux40}
 Let $X=T^{12}$, and let $\mathcal E_K(X)$, $N_X$, $s_i$, $M_X$ and $P_X$ be as in Section~\ref{sec:family}; we use the notation of Section~\ref{sec:orbital:conv}. For a binary quartic form $f$ over $K$ put $(A,B)=(-I(f)/48,-J(f)/1728)$, and write $E_f$ for the curve $y^2=x^3+Ax+B$ and $\Delta_{E_f}=-4A^3-27B^2$.

Fix $\mathfrak q\in\mathcal Q$ and a piece $\fg$ of $\Sigma$. At each prime $\fp$ let $w_{\fp}(f)=0$ unless $f\in V_{\mathfrak q}\otimes\mathcal O_{\fp}$, $f$ is nonsingular, the curve $z^2=f(x,y)$ has a point over $K_{\fp}$ with $(x,y)\ne(0,0)$, and $(A,B)\in\Sigma_{\fg,\fp}$. On this locus let $w_{\fp}(f)=1/m_{2,\fp}(f)$, where $m_{2,\fp}(f)=\#\{gK_{\mathfrak q,\fp}:\ f\cdot g\in V_{\mathfrak q}\otimes\mathcal O_{\fp}\}$. There is a weight $0\le w_\infty\le1$ on $V_2(\Kinf)$, definable in $\mathbb R_{\exp}$, supported on the forms that are nonsingular and soluble at every archimedean place and whose invariants lie in $\Sigma_\infty$ with $\Nm\fg^{-12}\prod_v\max(|4A^3|_v,|27B^2|_v)<X$, whose periodization under $\Gamma_{\mathfrak q}$ is one on that set. Put $W(f)=\prod_vw_v(f)$, the dependence on $(\mathfrak q,\fg)$ being understood. Then the sum of $W$ over the pairs $(\mathfrak q,\fg)$ and over the forms $f\in V_{\mathfrak q}$ with given invariants and no linear factor over $K$ is $(s_2(E_f)-1)/|E_f(K)[2]|$. Put $B_{a,b}=\prod_v\int w_v(a,b,c,d,e)\,dc\,dd\,de$. Then
\begin{equation*}
\sum_{\mathfrak q,\fg}\prod_v\int_{V_2(K_v)}w_v\,df=2\mathcal N_X,\qquad
\sum_{\mathfrak q,\fg}\ \sum_{a\in\mathfrak q^{-2}\smallsetminus\{0\},\ b\in\mathfrak q^{-1}}B_{a,b}=(2+o(1))\mathcal N_X,
\end{equation*}
and the part of the second sum with $a\in K^{\times2}$ is $o(T^{10})$. The weight $w_\infty$ is built from archimedean orbit representatives that are bounded at height one and scaled homogeneously by a real scalar at every place, and from a fundamental set for $\Gamma_{\mathfrak q}$ defined by a shortest rank-one sublattice. For $W_0\ge2$, the part of $w_\infty$ coming from shortest covolumes $l$ with $l^{-2}\ge W_0$ contributes $O(T^{10}/W_0)$, both to the partly discrete sum over $(a,b)$ and to the full archimedean integral, even with all finite weights omitted.

For each such pair $a,b$, let $F=K[\theta]/(\theta^2-a)$ with involution $\bar\theta=-\theta$, and let $V_a$ be the $K$-space of Hermitian matrices of ternary linear forms over $F$, with the measures of Section~\ref{sec:orbital:conv} in the coordinates given, in each slice, by the diagonal entries and the coefficients of $(1,\theta)$ in the upper entries. Put
\begin{equation*}
G_a=\{(G,H_1)\in\mathrm{GL}_3\times\operatorname{Res}_{F/K}\mathrm{GL}_3:\ \det G\,\Nm_{F/K}\det H_1=1\}/\{((\Nm_{F/K}\alpha)^{-1}1_3,\alpha1_3):\alpha\in\operatorname{Res}_{F/K}\mathbb G_m\},
\end{equation*}
a semisimple group over $K$ acting by $M\cdot(G,H_1)=\bar H_1^tM(G\mathbf x)H_1$. We work with the geometric orbits of the section $M_0$ whose rows are $(x-uz,0,y+\theta tz)$, $(0,-z,x)$, $(y-\theta tz,x,ux+(u^2+A)z)$, where $B=at^2-u^3-Au$ and $t\Delta_{E_f}\ne0$. These parameters are related to quartics by $u=(3b^2-8ac)/(48a)$, $t=(b^3-4abc+8a^2d)/(64a^2)$ and $A=-I/48$, and the inverse map $(u,t,A)\mapsto(c,d,e)$ has determinant $192/a$. The parameters of a geometric orbit are unique, including the sign of $t$. Over $K_v$ the soluble orbits are indexed by $E(K_v)/3E(K_v)$, and the everywhere locally soluble rational orbits are indexed by $\operatorname{Sel}_3(E/K)$; the orbit of the zero class has a flex over the base field, and the stabilizer is $E(K_v)[3]$ (globally $E(K)[3]$). The local additive measure disintegrates in the coordinates $(A,u,t)$ and the group coordinates, with a nonzero Jacobian factor in $K$ taken in local absolute value and with the inverse orders of the stabilizers. Equip $G_a$ with the Tamagawa measure, and write $[G_a]=G_a(K)\backslash G_a(\mathbb A_K)$. The quotient $[G_a]$ has volume $3$ if $a\notin K^{\times2}$ and $9$ if $a\in K^{\times2}$.

There exist nonnegative adelic product test functions $\Psi_{a,b}$, supported on the tensors of the indicated geometric orbits whose determinant is locally soluble everywhere, with local group integral $w_v(f)$ on each such local orbit and with adelic additive integral $B_{a,b}$. Let $\Theta_X$ be the sum of $\int_{[G_a]}\sum_M\Psi_{a,b}(M\cdot g)\,dg$ over $(\mathfrak q,\fg)$ and over $a\in\mathfrak q^{-2}\smallsetminus\{0\}$, $b\in\mathfrak q^{-1}$, where $M$ runs over the rational tensors in the specified geometric orbits whose first determinant is everywhere locally soluble, which have no flex over $K$, and whose quartic has no linear factor over $K$. Let $\mathcal V_X$ be the same sum with the inner rational sum replaced by $\int_{V_a(\mathbb A_K)}\Psi_{a,b}(M\cdot g)\,dM$. Then $\Theta_X=P_X+O_\epsilon(T^{8+\epsilon})$ and $\mathcal V_X=(6+o(1))N_X$. Consequently $M_X/N_X=12+(\Theta_X-\mathcal V_X)/N_X+o(1)$; the sign of the discrepancy is not determined here.
\end{proposition}

\begin{proof}
The proof has six parts. We first construct $w_\infty$, prove the weighted quartic identity and compute the product mass. Next we pass from the full integral to the sum over $(a,b)$, controlling the cusps of the fundamental sets and all large primes uniformly. We then study the orbits of $G_a$ on $V_a$: their parametrization by $(A,u,t)$, their stabilizers, and the Jacobian of the orbit map. After computing the volume of $[G_a]$, we construct the local test functions, and finally we unfold $\Theta_X$ and compute $\mathcal V_X$. Throughout, the two factors of a split quadratic algebra are ordered.

\subsubsection{The archimedean weight and the quartic mass}

We first fix orbit representatives. At a real place $v$ we use the bounded semialgebraic sections at invariant height one of Bhargava and Shankar~\cite[\S2.1]{BS2}, one for each real orbit that is soluble; at a complex place there is a single orbit of nonsingular forms with given invariants, since $E(\mathbb C)/2E(\mathbb C)=0$, and we use the algebraic section $\iota_2(I,J)=x^3y-\frac I3xy^3-\frac J{27}y^4$ of Bhargava, Shankar and Wang \cite[\S5.1]{BSW2}. For $(A,B)\in\Sigma_\infty$ write $\tau_v=\max(|4A^3|_v,|27B^2|_v)^{1/(12d_v)}$; by the choice of $\Sigma_\infty$ the $\tau_v$ are comparable to one another, and hence to $\tau=H_\infty(A,B)^{1/(12\nK)}$, where $H_\infty=\prod_v\max(|4A^3|_v,|27B^2|_v)$. Scaling the sections at height one homogeneously at each place, we obtain a representative $s$ of every soluble orbit of $\mathrm{PGL}_2(\Kinf)$ on $V_2(\Kinf)$ with invariants in $\Sigma_\infty$, whose coefficients at every place are $O(\tau^2)$, that is, $O(T^{2/\nK})$ on the support of the weight. The number of soluble orbits at $v$, each weighted by the inverse order of its stabilizer, is
\begin{equation}
\sum_{\text{soluble orbits at }v}\frac1{|\operatorname{Stab}_{\mathrm{PGL}_2(K_v)}(s)|}=\frac{\#E(K_v)/2E(K_v)}{\#E(K_v)[2]}=|2|_v^{-1},\label{eq:Q0:arch2}
\end{equation}
because the stabilizer of a soluble form is $E(K_v)[2]$ \cite[Theorem~5.2]{BSW2}; at a real place this is $1/2$ for either sign of the discriminant, and at a complex place it is $1/4$.

Next we fix a right fundamental set $\mathcal D_{\mathfrak q}$ for $\Gamma_{\mathfrak q}$ in $\mathrm{PGL}_2(\Kinf)$. For $g\in\mathrm{GL}_2(\Kinf)$, normalized up to a scalar so that $gM_{\mathfrak q}$ has covolume one in $\Kinf^2$, and for a line $L\in\mathbb P^1(K)$, let $l_L(g)$ be the covolume of the rank-one $\OK$-lattice $g(M_{\mathfrak q}\cap L)$ in the real span $g(L\otimes\Kinf)$, with the Lebesgue measure induced by the norm of Lemma~\ref{lem:K-measures}. This does not depend on the normalization, since the remaining scalars have absolute value one at every place. If $\gamma\in\Gamma_{\mathfrak q}$ satisfies $\gamma M_{\mathfrak q}=\fa M_{\mathfrak q}$, then $\gamma(M_{\mathfrak q}\cap L)=\fa(M_{\mathfrak q}\cap\gamma L)$, and after renormalization
\begin{equation}
l_L(g\gamma)=l_{\gamma L}(g).\label{eq:Q0:lequiv}
\end{equation}
By Lemma~\ref{lem:K-minima} applied to $gM_{\mathfrak q}$, there is a line $L$ with $l_L(g)\ll1$: take $L$ spanned by a vector realizing the first successive minimum over $K$. Two distinct lines $L,L'$ satisfy $l_L(g)l_{L'}(g)\ge1$: the lattice $g(M_{\mathfrak q}\cap L)\oplus g(M_{\mathfrak q}\cap L')$ has finite index in $gM_{\mathfrak q}$, and by Fischer's inequality its covolume is at most the product of the covolumes of its two summands, which lie in complementary subspaces. Hence, for $z<1$, at most one line has $l_L(g)<z$. Let $L^*(g)$ be a line minimizing $l_L(g)$, ties being broken by a fixed measurable rule; they occur on a null set. Let $L_1=L_0,L_2,\dots$ be the cusp representatives $\gamma_jL_0$. We take $\mathcal D_{\mathfrak q}$ to be the set of $g$ such that $L^*(g)$ is one of the $L_j$ and $g$ lies in a fixed fundamental set for the action of $\operatorname{Stab}_{\Gamma_{\mathfrak q}}(L_j)$ on $\{g:\ L^*(g)=L_j\}$. For $L_j=L_0$ we write $g=k\begin{pmatrix}\sigma&x\\0&1\end{pmatrix}$ with $k$ unitary at every place, $\sigma\in\Kinf^\times$ and $x\in\Kinf$; by \eqref{eq:Q0:stab} the stabilizer acts by $(\sigma,x)\mapsto(\sigma\varepsilon,\sigma t+x)$, and a fundamental set is given by requiring $\sigma$ to lie in a fixed fundamental domain for $\OK^\times$ acting on $\Kinf^\times$ by multiplication and $x/\sigma$ to lie in a fixed bounded fundamental domain for $\Kinf/\mathfrak q$ chosen by Lemma~\ref{lem:K-balanced}. In these coordinates $l_{L_0}(g)=\Nm\mathfrak q\,\Nm(\sigma)$ up to the constant covolume of $\OK$ and the normalization. These choices determine the representative uniquely, by \eqref{eq:Q0:lequiv}. The set $\mathcal D_{\mathfrak q}$ is definable in $\mathbb R_{\exp}$: on each piece only finitely many lines can compete with $L_j$, because, by Lemma~\ref{lem:K-siegel}, a line $L\ne L_j$ is spanned by a vector of $M_{\mathfrak q}$ whose component transverse to $L_j$ is nonzero, and this forces $l_L(g)\gg l_{L_j}(g)^{-1}$ unless that component and the coefficient along $L_j$ are bounded; and the unit fundamental domain is defined through logarithms. Define
\begin{equation*}
w_\infty(f)=\frac{\#\{g\in\mathcal D_{\mathfrak q}:\ s\cdot g=f\}}{|\operatorname{Stab}_{\mathrm{PGL}_2(\Kinf)}(s)|}
\end{equation*}
on the region of the statement, and $w_\infty=0$ elsewhere. The stabilizers are finite, since at each place they permute the four distinct roots. The periodization of $w_\infty$ is one, as one sees by decomposing each preimage uniquely in $\mathcal D_{\mathfrak q}\Gamma_{\mathfrak q}$. As a function of the form scaled by $T^{-2/\nK}$ at every place, the weight is independent of $T$, and it is definable in $\mathbb R_{\exp}$, since the condition of having at least $j$ preimages involves only $j\le 24^{\nK}$ group elements. The same holds when the count in the numerator is restricted by conditions on $l=l_{L^*(g)}(g)$.

We now prove the weighted quartic identity. By Bhargava, Shankar and Wang \cite[Theorem~5.2]{BSW2}, the everywhere locally soluble $\mathrm{PGL}_2(K)$-orbits of forms with invariants $(-48A,-1728B)$ correspond to the elements of $\operatorname{Sel}_2(E/K)$, with stabilizer $E(K)[2]$, and the identity element corresponds to the forms with a linear factor over $K$; the constants $-48,-1728$ differ from theirs by the isomorphism $(A,B)\mapsto(2^4A,2^6B)$. At every prime $\fp$, a soluble $K_{\fp}$-orbit with invariants coming from $(A,B)\in\Sigma_{\fg,\fp}$ meets $V_{\mathfrak q}\otimes\mathcal O_{\fp}$, by the minimisation theorem of Cremona, Fisher and Stoll \cite[Theorem~3.4]{CFSmin} (see Section~\ref{sec:aux1}); thus $m_{2,\fp}\ge1$ on soluble orbits. Fix an everywhere locally soluble rational orbit $\mathcal O=f_0\cdot\mathrm{PGL}_2(K)$ with $(A,B)$ in the $\fg$-piece of $\Sigma$. By \eqref{eq:Q0:classes}, the integral classes of forms in $\mathcal O$ are the pairs $(\mathfrak q,\Gamma_{\mathfrak q}\text{-orbit in }\mathcal O\cap V_{\mathfrak q})$, and counting the cosets $gK_{\mathfrak q,\fp}$ prime by prime gives
\begin{equation*}
\sum_{\mathfrak q\in\mathcal Q}\ \sum_{f\in\Gamma_{\mathfrak q}\backslash(\mathcal O\cap V_{\mathfrak q})}\frac{|E(K)[2]|}{|\operatorname{Stab}_{\Gamma_{\mathfrak q}}(f)|}=\prod_{\fp}m_{2,\fp}(f_0),
\end{equation*}
which is the analogue of \cite[Proposition~3.6]{BS2}; it is the case $G=\mathrm{PGL}_2$ of \cite[(13) and Lemma~3.1]{BSW2}. On an integral orbit, the sum of $w_\infty$ over the distinct forms of the orbit is $1/|\operatorname{Stab}_{\Gamma_{\mathfrak q}}(f)|$. Since $m_{2,\fp}$ is constant on rational orbits, these facts prove the weighted quartic identity, which remains valid after multiplication by $s_3(E_f)-1$.

Next we compute the product mass. By Bhargava, Shankar and Wang \cite[Proposition~3.4]{BSW2}, there is a constant $\mathcal J\in K^\times$ such that for every place $v$, every measurable $\phi\ge0$ on $V_2(K_v)$, and every local section $s$ of the invariant map over an open set $R\subset S(K_v)$,
\begin{equation}
\int_{\mathrm{PGL}_2(K_v)\cdot s(R)}\phi(f)\,df=|\mathcal J|_v\int_R\int_{\mathrm{PGL}_2(K_v)}\phi(s(A,B)\cdot g)\,|\omega|_v(g)\,dA\,dB,\label{eq:Q0:jac2}
\end{equation}
with the coordinates $(A,B)$ on $S$ and a fixed invariant top form $\omega$ on $\mathrm{PGL}_2$ over $K$; the domain is viewed as a multiset. At a prime $\fp$, the inner integral of $w_{\fp}$ over a soluble orbit is $m_{2,\fp}\operatorname{vol}(K_{\mathfrak q,\fp})/m_{2,\fp}=\operatorname{vol}(K_{\mathfrak q,\fp})$, so \eqref{eq:Q0:arch2}, which holds also at $\fp$, gives
\begin{equation*}
\int_{V_2(K_{\fp})}w_{\fp}\,df=|\mathcal J|_{\fp}\operatorname{vol}(K_{\mathfrak q,\fp})\,|2|_{\fp}^{-1}\operatorname{vol}(\Sigma_{\fg,\fp}).
\end{equation*}
At the archimedean places, the orbital integral of $w_\infty$ over a soluble orbit is the volume of $\mathcal D_{\mathfrak q}$ divided by the order of the stabilizer, so
\begin{equation*}
\int_{V_2(\Kinf)}w_\infty\,df=|\mathcal J|_\infty\operatorname{vol}\big(\mathrm{PGL}_2(\Kinf)/\Gamma_{\mathfrak q}\big)\,|2|_\infty^{-1}\operatorname{vol}\big(\{(A,B)\in\Sigma_\infty:\ \Nm\fg^{-12}H_\infty(A,B)<X\}\big),
\end{equation*}
where $|x|_\infty=\prod_{v\in\Minf}|x|_v$. By the product formula $\prod_v|\mathcal J|_v=\prod_v|2|_v=1$. Summing over $\mathfrak q$ with \eqref{eq:Q0:tau2} and over $\fg$ with \eqref{eq:Q0:NX} gives $\sum_{\mathfrak q,\fg}\prod_v\int w_v\,df=2\mathcal N_X$. When $K=\mathbb Q$ this is the identity $\prod_v\int w_v\,df=2c_HT^{10}$, in which the group volumes $2\zeta(2)$ and $1-p^{-2}$ of \cite{BS2} multiply to $\tau(\mathrm{PGL}_2)=2$.

\subsubsection{Slicing in the first two coefficients}

We now pass from the full integral to the sum $\sum_{\mathfrak q,\fg}\sum_{a,b}B_{a,b}$, in which $a\in\mathfrak q^{-2}$ and $b\in\mathfrak q^{-1}$ are discrete and only $c,d,e$ are integrated. Write $w_{\infty,W}$ for the part of the archimedean weight coming from preimages $g$ whose shortest covolume $l=l_{L^*(g)}(g)$ satisfies $W\le l^{-2}<2W$. By the conjugations $\gamma_j$ fixed in Section~\ref{sec:orbital:conv}, it suffices to treat the preimages with $L^*(g)=L_0$, for each $\mathfrak q$ in a fixed finite set of fractional ideals.

We first control the cusp uniformly in this partly discrete sum. On the piece $L^*(g)=L_0$, write $g=k\begin{pmatrix}\sigma&x\\0&1\end{pmatrix}$, normalized as above. Since $\sigma$ lies in a fundamental domain for the units, it is balanced by Lemma~\ref{lem:K-balanced}, and the normalization forces $|\sigma_v|_v^{1/d_v}\asymp l^{2/\nK}$ at every place; since $x/\sigma$ lies in a bounded set, $g$ lies in a Siegel set with balanced torus coordinate $y$, $y^{\nK}\asymp l^{2}$. Expanding $s\cdot g=(\det g)^{-2}s(g\mathbf x)$ with $s$ of size $O(T^{2/\nK})$ shows that in a dyadic band $W\le l^{-2}<2W$ with $W\ge2$ the coefficients $(a,b,c,d,e)$ have, at every archimedean place, absolute values $O\big((T^2W^{-2})^{1/\nK},(T^2W^{-1})^{1/\nK},T^{2/\nK},(T^2W)^{1/\nK},(T^2W^2)^{1/\nK}\big)$. In terms of norms, they lie in a balanced box whose side norms are a fixed multiple of
\begin{equation}
T^2(W^{-2},W^{-1},1,W,W^2).\label{eq:Q0:4}
\end{equation}
In particular a nonzero $a\in\mathfrak q^{-2}$ exists in this box only if $W\ll T$. Fix such an $a\ne0$. Let $\mathcal T_W$ be the set of $t\in\mathfrak q$ with $|t_v|_v^{1/d_v}\le W^{1/\nK}$ at every place; by Lemma~\ref{lem:K-balanced} the successive minima of $\mathfrak q$ are $\asymp1$, so $\#\mathcal T_W\gg W$. The shears $n_t=\begin{pmatrix}1&t\\0&1\end{pmatrix}$, $t\in\mathcal T_W$, are distinct elements of $\Gamma_{\mathfrak q}$, and no two of them differ by an element of the finite stabilizer of a nonsingular form, since a nontrivial unipotent element has infinite order. Hence, for every real form $f'$,
\begin{equation*}
\sum_{t\in\mathcal T_W}w_{\infty,W}(f'\cdot n_{-t})\le\sum_{\gamma\in\Gamma_{\mathfrak q}}w_\infty(f'\cdot\gamma)\le1 .
\end{equation*}
The shear $n_t$ changes $b$ to $b+4at$, which permutes $\mathfrak q^{-1}$, and changes $(c,d,e)$ by a triangular transformation with diagonal one. Therefore
\begin{equation*}
\#\mathcal T_W\sum_{b\in\mathfrak q^{-1}}\int w_{\infty,W}(a,b,c,d,e)\,dc\,dd\,de
=\sum_{b'\in\mathfrak q^{-1}}\int\sum_{t\in\mathcal T_W}w_{\infty,W}\big((a,b',c',d',e')\cdot n_{-t}\big)\,dc'\,dd'\,de'.
\end{equation*}
By the binomial expansion, the forms $f\cdot n_t$ with $f$ in the box \eqref{eq:Q0:4} and $t\in\mathcal T_W$ lie in a box of the same shape with a new constant. By the bound above and Lemma~\ref{lem:K-davenport}(4) for the lattice $\mathfrak q^{-1}$, the right-hand side is $O\big((T^2/W+1)T^6W^3\big)=O(T^8W^2)$, using $W\ll T$. Dividing by $\#\mathcal T_W\gg W$, and summing over the $O(T^2/W^2)$ nonzero $a\in\mathfrak q^{-2}$ in the box, this band contributes $O(T^{10}/W)$, even with all finite weights omitted. The same argument, with the sums over $a$ and $b$ replaced by integrals, gives the same bound for the full archimedean integral. Summing over the dyadic bands from the one containing $W_0$ onward gives $O(T^{10}/W_0)$ for either tail.

Below a fixed cutoff $W_0$ all coefficients are $O_{W_0}(T^{2/\nK})$ at every place. The squares $a\in K^{\times2}\cap\mathfrak q^{-2}$ therefore contribute $O_{W_0}(T^9)$: such an $a$ is $\alpha^2$ with $\alpha\in\mathfrak q^{-1}$ and $|\alpha_v|_v^{1/d_v}\ll T^{1/\nK}$, so there are $O_{W_0}(T)$ of them by Lemma~\ref{lem:K-davenport}(4), and we bound the other four side norms. At each of finitely many primes, the weight $w_{\fp}$ can be sandwiched between two functions of finite precision whose integrals differ by arbitrarily little: we apply Proposition~\ref{prop:aux12} outside the set where $v_{\fp}(\Delta)\ge D_0$, and enlarge the precision to accommodate the fixed integrality and minimality tests. For such finite-precision functions and fixed $W_0$, we sum over $(a,b)$ by residue classes of $\mathfrak q^{-2}\times\mathfrak q^{-1}$ modulo a fixed ideal and integrate over $c,d,e$; after division by $T^{10}$, the result tends to the scaled archimedean volume times the finite local integrals. This holds because, after scaling by $T^{-2/\nK}$ at every place, the archimedean weight is bounded and definable on a fixed box, so its points of discontinuity lie in a definable set of lower dimension, which is null; the weight is therefore Riemann integrable, and sums over the scaled lattices $T^{-2/\nK}(\mathfrak q^{-2}\times\mathfrak q^{-1})$, with fixed congruence conditions, converge to the corresponding integrals. Removing the terms with $a=0$ costs $O_{W_0}(T^8)$ there.

For the lower approximation we must also control all the remaining primes, uniformly in $\fp$. Let $S_0$ be the finite set of primes dividing $6$ or one of the ideals in $\mathcal Q$ or one of the $\fg$. We claim that for $\fp\notin S_0$ the weight $w_{\fp}$ equals one on every $f\in V_{\mathfrak q}\otimes\mathcal O_{\fp}$ with $\fp^2\nmid\Delta(f)$. First, $(A,B)$ is then minimal at $\fp$, since $(A,B)\in\fp^4\times\fp^6$ would give $\fp^{12}\mid\Delta$. Second, the curve $z^2=f$ is soluble: its reduction is a curve of arithmetic genus one which is smooth or has a single node, and it has a smooth point over the residue field, of size at least $5$, which lifts by Hensel's lemma. Third, $m_{2,\fp}(f)=1$. Indeed, if $f\cdot g$ is integral with $g=k_1\operatorname{diag}(\pi_{\fp}^{t},1)k_2$, $t\ge1$ and $k_i\in\mathrm{PGL}_2(\mathcal O_{\fp})$, then $f'=f\cdot k_1$ is integral with $\pi_{\fp}^2\mid e'$ and $\pi_{\fp}\mid d'$. As a polynomial in $(d,e)$, the discriminant vanishes at $d=e=0$, where $I=c^2$ and $J=-2c^3$, and its derivative in $d$ there is
\begin{equation*}
\frac{1}{27}\Big(12I^2\frac{\partial I}{\partial d}-2J\frac{\partial J}{\partial d}\Big)=\frac{12c^4(-3b)+4c^3\cdot9bc}{27}=0,
\end{equation*}
while its derivative in $e$ is multiplied by $e'\in\fp^2$. Hence $\fp^2\mid\Delta(f')=\Delta(f)$, a contradiction; so only the coset $K_{\mathfrak q,\fp}$ itself contributes. This proves the claim. If $a,b$ are not both divisible by $\fp$, then, conditionally on $a,b$, the probability that $\fp^2\mid\Delta$ in the remaining three variables is $O(\Nm\fp^{-2})$. Indeed, if $\fp\nmid a$, then $\Delta$ as a polynomial in $e$ has leading coefficient $256a^3$ and is separable modulo $\fp$ for generic $c,d$: after a translation removing $b$, specializing the new $c,d$ to $0,1$ gives $256a^3e'^3-27a^2$. If $\fp\mid a$ and $\fp\nmid b$, it has degree two, with leading coefficient $-27b^4$ and discriminant $-16b^4(3bd-c^2)^3$. In both cases the exceptional pairs $(c,d)$ modulo $\fp$ number $O(\Nm\fp)$, by the root bound for polynomials of bounded degree over the residue field. For these pairs we use only that there are at most three roots modulo $\fp$; for the others, each of the at most three simple roots lifts uniquely modulo $\fp^2$. If $\fp$ divides both $a$ and $b$, we bound the probability by one. In the fixed box with side norms $O_{W_0}(T^2)$ and $a\ne0$, we have $\Nm\fp\ll_{W_0}T^2$, and the number of such pairs is $O_{W_0}(T^4/\Nm\fp^2+T^2/\Nm\fp)$ by Lemma~\ref{lem:K-balanced}(3) and Lemma~\ref{lem:K-davenport}(4). Multiplying by the remaining archimedean volume and summing over $\fp$, we find that dropping the primes with $\Nm\fp>L\ge3$ costs $O_{W_0}(T^{10}/L+T^8\log\log(3T))$, since the number of primes of norm at most $x$ is $O(x)$. The same argument applies to the product of the integrals over all five coefficients. Finally, we take the limit $T\to\infty$ with the cutoff and the precision fixed, then remove the precision error and the prime cutoff, and then let $W_0\to\infty$. Comparing with the full product mass proves the asserted asymptotic for $\sum B_{a,b}$.

\subsubsection{Orbits of Hermitian nets and the Jacobian of the orbit map}

We now turn to the Hermitian nets. Expanding the determinant shows that the section $M_0$ of the statement has determinant $y^2z-x^3-Axz^2-Bz^3$. On the affine part of the determinant curve, its right and left kernel maps are given by the triples $(-(y\pm\theta t)/(x-u),x,1)$, with pole divisors $2[O]+[\pm(u,\theta t)]$, respectively. Hence the associated line bundles of degree three differ from the one given by the flex embedding by the ordered point and by its negative, respectively.

Fix $a\ne0$ and $b$, and let $F$ and $\theta$ be as in the statement. Over $K$ or over any completion $K_v$ put
\begin{equation}
u=\frac{3b^2-8ac}{48a},\qquad t=\frac{b^3-4abc+8a^2d}{64a^2},\qquad B=at^2-u^3-Au.
\label{eq:Q0:5}
\end{equation}
The last equality is the polynomial identity of Proposition~\ref{prop:aux18}. For fixed $a,b$ this gives a triangular parametrization of $(c,d,e)$ by $(u,t,A)$, whose diagonal derivatives, of $c,d,e$ in that order, are $-6,8,-4/a$; hence $|dc\,dd\,de|_v=|192/a|_v|du\,dt\,dA|_v$ at every place $v$. Write $P=(u,\theta t)\in E(F)$, so that $\bar P=-P$. Throughout this construction we require $t\Delta_{E}\ne0$.

Recall that $V_a$ is the $K$-space of Hermitian matrices $M(x,y,z)$ of linear forms; its $27$ coordinates are, in each slice, the three diagonal entries and the coefficients of $1,\theta$ in the three upper entries. We write the elements of $G_a$ as pairs $(G,H)$, so that the action is $M\cdot(G,H)=\bar H^tM(G\mathbf x)H$. The projection to the class of $H$ exhibits $G_a$ as an extension of $\operatorname{Res}_{F/K}\mathrm{PGL}_3$ by $\mathrm{SL}_3$: to lift a projective matrix, take any representative and choose $G=\operatorname{diag}((\Nm_{F/K}\det H)^{-1},1,1)$. This works on points over fields, and also on integral local projective matrices, using representatives with unit determinant. Since $H^1$ of the torus $\operatorname{Res}_{F/K}\mathbb G_m$ vanishes over every field containing $K$ by Hilbert's Theorem~90 and Shapiro's lemma, every point of $G_a$ over such a field is represented by a pair, and after this lift the kernel has the explicit description given above. Geometrically, the group is covered by $\mathrm{SL}_3^3$ with finite central kernel (take cube roots of the two paired determinants); in particular $G_a$ is semisimple of dimension $24$. Both its action on $V_a$ and its adjoint action have determinant one, as one checks on the elementary unipotent elements, which generate the cover.

To describe the orbits we use the marked plane argument from the proofs of Lemmas~\ref{res:I0:lemma:2}--\ref{res:I0:lemma:3}. Here the residue differential of $\det M$ fixes the identification of the Jacobian with the short Weierstrass curve: over a geometric flex, it is the differential $dx/(2y)$ of the unique short Weierstrass equation with this differential. Indeed, two short Weierstrass coordinate systems differ by a scaling (in characteristic zero, the translation and shear terms of a change of Weierstrass coordinates vanish, as one sees by comparing the absent coefficients), and fixing the differential forces the scaling to be one. This argument also covers the curves with $j$-invariant $0$ or $1728$. The ordered right system minus the first system gives $P$, which recovers $u$ and $t$, even in the split case; in particular the sign of $t$ is recovered. Conversely, the three systems of Section~\ref{sec:aux1} and their unique line produce a representative, and the scalar arising from a change of the line can be absorbed into the first matrix. The multiplier of the differential can be made equal to one, since the determinant of the first matrix is arbitrary. A marked projective isomorphism between two normalized tensors then lifts to a pair that takes one tensor exactly to the other, and preservation of the differential forces the determinant product to be one. The scalar pairs that preserve the tensor form exactly the central subgroup in the definition of $G_a$.

For fixed $(A,u,t)$, the local orbits over $K_v$ are indexed by $E(K_v)/3E(K_v)$, the everywhere locally soluble rational orbits are indexed by $\operatorname{Sel}_3(E/K)$, and the stabilizer over each base field is the group of its points of $E[3]$. Locally, the flex descent amounts to a translation of the origin on the soluble curve, which changes the degree-three sum by a triple. Globally, the translation cocycles lie in the Selmer group because of the local points. Conversely, the three plane systems descend as in Section~\ref{sec:aux1}: the Brauer obstruction for their invariant line bundle classes vanishes locally, hence globally, since the localization map $\operatorname{Br}L\to\prod_w\operatorname{Br}L_w$ is injective for every number field $L$, here applied to $K$ and to the field factors of $F$ \cite[Chapter~VIII, \S1]{NSW}. A flex over $K$ corresponds exactly to a trivial translation cocycle. In each case, the automorphisms of the marked plane that preserve the differential are the translations by the rational three-torsion. For parameters arising from the change of variables \eqref{eq:Q0:5}, the square class of $u^3+Au+B$ is that of $a$, and changing the sign of the square root chosen in Section~\ref{sec:aux1} exchanges the conjugate systems bijectively. Hence no extra factor of two occurs.

Next we compute the Jacobian of the orbit map. Let $J_a\in K$ be the coefficient of the pullback of the additive top form relative to the product of a chosen invariant top form on $G_a$ defined over $K$ and $dA\,du\,dt$. Consider the map $(g,A,u,t)\mapsto M_0\cdot g$. At the identity, the determinant of its differential in $K$-rational tangent bases is a polynomial in $A,u,t$ with coefficients in $K$. Under the scaling $(A,u,t)\mapsto(h^4A,h^2u,h^3t)$, the section $M_0$ changes by the substitution $\operatorname{diag}(h^{-2},h^{-3},1)$ in the first variable and by $\operatorname{diag}(h,1,h^2)$ in the paired factor; the resulting entries are $x-h^2uz,-z,y+h^3\theta tz,x,h^2ux+(h^4u^2+h^4A)z$, respectively. This group element has multiplier $h$, its determinant on $V_a$ is $h^9$ (over a splitting field, each of the three matrix factors contributes the ninth power of its determinant), and its conjugation action on $\operatorname{Lie}G_a$ has determinant one. The parameter volume scales by $h^9$. Since the weights of $A,u,t$ are positive, the polynomial is therefore constant. It is nonzero: at any parameter with $t\Delta_E\ne0$, the map has finite geometric fibers by the recovery of parameters and the stabilizer computation above, so its image is full-dimensional and, in characteristic zero, its differential generically has rank $27$. This proves $J_a\in K^\times$; we do not need its value.

We now justify using this Jacobian on nontrivial twists. Let $v$ be a place of $K$. At a local tensor, choose a $K_v$-linear transversal complementary to the tangent space of the orbit. Over a finite Galois extension of $K_v$, translate $M_0$ by a fixed geometric group element to the given tensor; the nonzero determinant gives local analytic inverse coordinates there. The three parameters on the transversal are $K_v$-valued by uniqueness and Galois invariance, and their differential is invertible, since the kernel of the differential of the parameters is the tangent space of the orbit. By the inverse function theorem over $K_v$ (real, complex or $\fp$-adic analytic) they therefore give local $K_v$-coordinates. The section obtained in this way differs geometrically by a varying group translation; the extra terms in its derivatives are columns tangent to the orbit, so they do not alter the determinant, and translation preserves both volumes. Solubility is an open condition here, by smoothness at a local point. In such a parameter chart, the full orbit map has exactly $|E(K_v)[3]|$ preimages over each tensor, by the stabilizer computation. The change of variables formula therefore gives the disintegration
\begin{equation*}
|J_a|_v\int\sum_{[M]}|E(K_v)[3]|^{-1}\left(\int_{G_a(K_v)}\psi(M\cdot g)\,dg_v\right)\,dA\,du\,dt
\end{equation*}
of the additive integral of a nonnegative test function $\psi$, where the sum is over the soluble orbits with the given parameters. To globalize, cover by countably many such saturated charts, remove from each chart the saturated images of the earlier ones before integrating, and subdivide the maps into injective neighborhoods before summing their multiplicities.

\subsubsection{The volume of the adelic quotient}

We next compute the volume of $[G_a]$. The projection to the projective class of the paired matrix has kernel $\mathrm{SL}_3$ and quotient $\operatorname{Res}_{F/K}\mathrm{PGL}_3$. It is surjective on $K$-points and on adelic points: lift the projectivity to an invertible paired matrix (componentwise if the algebra is split) and correct the norm of its determinant by a diagonal first matrix. At the finite places this construction takes integral projective matrices to integral invertible representatives. In the kernel, the paired matrix is scalar; after removing it by the central subgroup, the first matrix has determinant one. Translating the corresponding exact sequence of tangent spaces disintegrates invariant top forms over $K$ into kernel and quotient forms, up to a constant in $K^\times$ that disappears in the product over all places. The adjoint determinants are one, and at almost all primes the volumes of the integral compact subgroups are $1+O(\Nm\fp^{-2})$, being products of the elementary counts $\prod_{i=2}^3(1-q^{-i})$ over the residue fields of the two groups; so no convergence factors are needed. The disintegration passes to the arithmetic quotients: first lift a measurable fundamental set for the projected quotient, and then take fundamental sets for the kernel in the fibers. Therefore
\begin{equation*}
\operatorname{vol}[G_a]=\tau_K(\mathrm{SL}_3)\,\tau_K(\operatorname{Res}_{F/K}\mathrm{PGL}_3).
\end{equation*}
By the Tamagawa number theorems recalled in Section~\ref{sec:orbital:conv}, $\tau_K(\mathrm{SL}_3)=1$, and $\tau_K(\operatorname{Res}_{F/K}\mathrm{PGL}_3)=\tau_F(\mathrm{PGL}_3)=3$ when $F$ is a field, while for $F=K\times K$ it is $\tau_K(\mathrm{PGL}_3)^2=9$. Hence $[G_a]$ has volume $3$ when $F$ is a field and $9$ when $F$ splits. These values do not depend on $K$ or on $F$.

\subsubsection{Local test functions}

We now construct the local factors of $\Psi_{a,b}$. At an archimedean place $v$ there is one soluble orbit, since multiplication by three is surjective on $E(K_v)$, a compact connected or two-component real Lie group of dimension $d_v$ whose identity component is divisible. Take a nonnegative, compactly supported continuous function on $G_a(\Kinf)$ with integral one, average it on the left over the finite stabilizer of $M_0$ with probability weights, transfer it to the orbit along $g\mapsto M_0\cdot g$, and multiply by $w_\infty(f)$. The resulting function is measurable, because these maps are measurable charts by the orbit computation above. Its full local group integral is $w_\infty(f)$, with no factor coming from the stabilizer.

At a prime $\fp$, let the test be zero where $w_{\fp}(f)=0$. Otherwise write $j=\max(0,-v_{\fp}(u))=2e_0+f_0$ with $f_0\in\{0,1\}$ (and $j=0$ if $u=0$). If $j>0$, then $v_{\fp}(at^2)=-3j$, since $A,B\in\mathcal O_{\fp}$, the ideals $\fg$ being integral. Put $\vartheta=\theta/\pi_{\fp}^{\lfloor v_{\fp}(a)/2\rfloor}$ and $\rho=\vartheta/\pi_{\fp}^{f_0}$. If $j>0$, then $\rho$ has valuation $-f_0/2$ and the involution negates it; if $j=0$, then $\rho$ is integral. Up to a unit of $\mathcal O_{\fp}$, this is the local choice of Section~\ref{sec:aux1}: the squarefree ideal $\fk$ attached to $a$ has valuation $v_{\fp}(a)\bmod2$ at $\fp$, and the squarefree part $\fl$ of the denominator ideal has valuation $f_0$. Put $D_{\fp}=\operatorname{diag}(\pi_{\fp}^{e_0-f_0},1,1)$.

Let $\chi_{\fp}(M)$ be the indicator that the substituted tensor $M(D_{\fp}\mathbf x)$ satisfies the coefficient and chart conditions of Section~\ref{sec:aux1}: its diagonal entries lie in $\mathcal O_{\fp}$; its off-diagonal entries lie in $\mathcal O+\rho\mathcal O$, where $\mathcal O=\OF\otimes_{\OK}\mathcal O_{\fp}$; and, if $e_0>0$, it is congruent, modulo $\pi_{\fp}^{e_0}$ times this Hermitian lattice, to a trilinear form $s\rho\det(\mathbf x,CU,\bar CV)$ in the three variable columns $\mathbf x,U,V$, for some $s\in\mathcal O_{\fp}^\times$ and $C\in\mathrm{GL}_3(\mathcal O)$, in the convention $V^tMU$. Because of $D_{\fp}$, the test already has the required valuation of the multiplier. The local lattice argument in the proofs of Lemmas~\ref{res:I0:lemma:4}--\ref{res:I0:lemma:7} uses only the integrality of $A,B$, the point $P=(u,\theta t)$ with conjugate $-P$, these valuations, and a soluble plane. It therefore applies to the present local parameters: if $j=0$ the ordinate is integral, and if $j>0$ its valuation is $-3j/2$ and $\rho$ generates the required trace-zero direction with the prescribed valuation. In particular, the number $m_{\fp}(M)$ of admissible pairs of homothety classes of lattices is positive and finite. It is a measurable function of $M$: enumerate the countably many pairs of lattices, determine the unique scalar valuation by the formula \eqref{eq:I0:13} in that proof, and apply the integral congruence tests. These counts are constant along each group orbit.

The set of $g$ with $\chi_{\fp}(M\cdot g)=1$ is a disjoint union of $m_{\fp}(M)$ cosets $g\mathcal K$, where $\mathcal K$ is the integral compact subgroup conjugated by $(D_{\fp},1)$. Indeed, a representative $(G,H)$ gives the lattice bases $(GD_{\fp},H)$. Conversely, given admissible bases $(G',H')$, absorb the scalar of Section~\ref{sec:aux1} into $G'$, adjust $G'$ by an integral matrix of unit determinant so that the determinant product is exactly $\pi_{\fp}^{e_0-f_0}$, and take $(G'D_{\fp}^{-1},H')$. If two pairs obtained in this way give the same homothety classes, then their paired bases differ by a scalar $\alpha\in F_{\fp}^\times$ and an integral change of basis, and their first bases by a scalar $\beta\in K_{\fp}^\times$ and an integral change of basis. The determinant product forces $\beta\Nm_{F/K}\alpha$ to be a unit, and removing the central pair leaves only integral changes of basis with determinant product one, as claimed. Conjugation preserves Haar measure, since the adjoint determinant is one. Let $\kappa_{\fp}$ be the volume of the integral compact subgroup of pairs with determinant product one, modulo scalars. We therefore take
\begin{equation*}
\psi_{\fp}(M)=w_{\fp}(f)\frac{\chi_{\fp}(M)}{\kappa_{\fp}m_{\fp}(M)}.
\end{equation*}
This gives the required local orbital integral. For $\fp\nmid6a$, the integrality of the quartic forces $u,t$ to be integral by \eqref{eq:Q0:5}, and $\mathcal O$ has basis $1,\theta$; hence $D_{\fp}=1$ and the support is integral in our coordinates.

We now compute the additive integrals of the local tests. The local ratio of the size of the Kummer quotient to that of the three-torsion is $|3|_v^{-1}$. Indeed, on the compact analytic group $E(K_v)$, multiplication by three has finite kernel and derivative three in the coordinate given by the invariant differential, so it multiplies Haar measure on small neighborhoods by $|3|_v$; covering its image by the inverse branches shows that the image has measure $|3|_v/|E(K_v)[3]|$ in the probability normalization. At a real place this is $1/3$, and at a complex place $1/9$. Combining the disintegration, the orbital integral and the triangular determinant, we obtain
\begin{equation}
\int_{V_a(K_v)}\psi_v\,dM
=|J_aa/192|_v\,|3|_v^{-1}\int_{K_v^3}w_v(a,b,c,d,e)\,dc\,dd\,de .\label{eq:Q0:9}
\end{equation}
The excluded set where $t\Delta_E=0$ is null, because $t$ is a free coordinate and $\Delta_E$ has a nonzero cubic term in $A$. The product formula, applied to $J_aa/192\in K^\times$ and to $3$, then gives the asserted additive integral $B_{a,b}$. To justify the infinite product, first remove the constants $1/\kappa_{\fp}$. The remaining finite weights are at most one and, for almost every prime, supported in the standard compact set, so the decreasing finite products converge in integral by dominated convergence; at the finitely many other places, \eqref{eq:Q0:9} gives integrability. On a fixed rational orbit, at all but finitely many primes, $M$ is admissible and $m_{\fp}(M)=1$ by Lemma~\ref{res:I0:lemma:7}, and the set of acceptable group elements is the integral compact subgroup itself. The group integral therefore factors as a restricted product, which gives the required adelic orbital integral. If some $w_v$ vanishes, the assertions about the corresponding orbit follow directly.

\subsubsection{Unfolding the theta integral and computing its volume}

The set of rational tensors summed in $\Theta_X$ is stable under $G_a(K)$, by the recovery of parameters and the preservation of the first plane. We unfold along rational orbits: the translates of a fixed $M$ are indexed by $\operatorname{Stab}_{G_a(K)}(M)\backslash G_a(K)$, so the integral over the quotient equals the integral over $G_a(\mathbb A_K)$ divided by the order of this finite stabilizer. All interchanges are justified by Tonelli's theorem. By the orbit parametrization and the local computation, each rational orbit therefore contributes $W(f)/|E(K)[3]|$. The group integral imposes exactly the original local tests on $f$ at every place; in particular $f\in V_{\mathfrak q}\otimes\mathcal O_{\fp}$ at every prime, and hence $f\in V_{\mathfrak q}$. Conversely, each such quartic with $a\ne0$ and $t\Delta_E\ne0$ determines one triple $(A,u,t)$, and by the orbit parametrization the number of rational orbits above it is $s_3(E_f)-1$. No freeness assumption is needed at the finite places, and neither the class group of $K$ nor that of $F$ causes any loss, because the integral runs over the whole adelic quotient $[G_a]$ rather than over one of its components. Likewise the infinite groups of units of $K$ and of $F$ play no separate role: they are contained in $G_a(K)$ and are accounted for in $\operatorname{vol}[G_a]$. The total weight is therefore that of the weighted quartic identity, multiplied by $s_3(E_f)-1$ and divided by $|E(K)[3]|$, with the quartics having $t=0$ deleted. The condition $a\ne0$ loses nothing, since $a=0$ already implies a linear factor. If $t=0$, then $(u,0)\in E(K)[2]\smallsetminus\{O\}$. Hence quartic weight can be lost only on curves with a nontrivial $K$-rational point of order two, and the quartic identity gives
\begin{equation*}
\Theta_X=\sum_{E(K)[2]=0}\frac{(s_2-1)(s_3-1)}{|E(K)[3]|}+R_X,\qquad 0\le R_X\le\sum_{E(K)[2]\ne0}s_2s_3.
\end{equation*}

We now compare $\Theta_X$ with $P_X$. By Proposition~\ref{prop:aux7}, the error from curves with a $K$-rational point of order two is $O_\epsilon(T^{8+\epsilon})$. By Proposition~\ref{prop:aux39}, the curves with a $K$-rational point of order three, on which $|E(K)[3]|>1$, contribute $O_\epsilon(T^{8+\epsilon})$ to $P_X$. Hence $\Theta_X=P_X+O_\epsilon(T^{8+\epsilon})$.

For the volume term, $G_a$ preserves additive volume, so the volume of $[G_a]$ and the computation of the local tests give
\begin{equation*}
\mathcal V_X=3\sum_{\mathfrak q,\fg}\sum_{a\ne0,b}B_{a,b}+6\sum_{\mathfrak q,\fg}\sum_{a\in K^{\times2},\,b}B_{a,b}.
\end{equation*}
By the slicing asymptotics, the first sum is $(2+o(1))\mathcal N_X$ and the second is $o(T^{10})$; with $N_X=\mathcal N_X+o(T^{10})$ and $\mathcal N_X=c_KT^{10}$, this gives $\mathcal V_X=(6+o(1))N_X$. In particular, the extra coefficient for split algebras contributes negligible volume; this does not by itself imply that the corresponding rational count is negligible. Proposition~\ref{prop:aux6} now yields
\begin{equation*}
\frac{M_X}{N_X}=12+\frac{\Theta_X-\mathcal V_X}{N_X}+o(1).
\end{equation*}
Since $N_X/T^{10}\to c_K>0$, the upper bound of Theorem~\ref{thm:main} is equivalent to the upper limit of $(\Theta_X-\mathcal V_X)/T^{10}$ being nonpositive.
\end{proof}

We record where the constant $6$ comes from. The factor $2$ is $\tau(\mathrm{PGL}_2)$ in \eqref{eq:Q0:tau2}, and the factor $3$ is $\operatorname{vol}[G_a]=\tau(\mathrm{SL}_3)\tau_F(\mathrm{PGL}_3)$; the local factors $|2|_v^{-1}$, $|3|_v^{-1}$, $|\mathcal J|_v$ and $|J_aa/192|_v$ have product one over all places of $K$. The invariants of $K$ that enter the count of the family, namely $h_K$, $R_K$, $w_K$ and $|D_K|$, appear in the quartic mass only through the volume $\mathcal N_X$ of the family, by \eqref{eq:Q0:NX}, and so they cancel in the ratio with $N_X$. Over $K$ the number of soluble orbits at a complex place is one for both $\mathrm{PGL}_2$ and $G_a$, and the corresponding local factors $|2|_v^{-1}=1/4$ and $|3|_v^{-1}=1/9$ are absorbed by the product formula in the same way as the real factors $1/2$ and $1/3$.

\subsection{The radial strip majorant}\label{sec:aux57}

We now begin the proof of the upper bound. The archimedean weight $w_\infty$ of Section~\ref{sec:aux40} is tied to a fundamental set, which is inconvenient for counting lattice points. We replace it by a radial weight: a function $h$ of the covolume of a rank-one sublattice, averaged over all preimages, whose periodization is at least one and whose total mass exceeds that of $w_\infty$ by a factor of at most $1+O(\epsilon)$. Restricting $(a,b)$ to a strip, a fundamental set for the stabilizer \eqref{eq:Q0:stab} of a cusp, then lets us unfold the theta integral of Section~\ref{sec:aux40} into an integral over a product of homogeneous spaces of $\mathrm{SL}_3$ over $\Kinf$ and over $\Finf$, on which a unimodular Hermitian $\OK$-lattice $\Lambda$ of rank nine is defined. Proposition~\ref{prop:aux57} shows that, after we discard arithmetically bad quartics and two ranges that save a power of $T$, the part of the mass where $\Lambda$ has no vector of norm less than $T^{-\eta}$ is at most $6+O(\epsilon+Y^{-1})$ times $N_X$. This reduces the upper bound to the estimation of the arithmetic failures $\mathcal A_Y$ and the thin mass $\mathcal J_{Y,\eta}$; Section~\ref{sec:aux65} begins this estimation.

The periodization of a radial weight is a sum over the lines of $K^2$, and we first count these lines. Over $\mathbb Q$ this is the count of primitive vectors in a disc; over $K$ the lines are counted by covolume, and the units of $K$ act on the generators of each line, so the count is a form of Schanuel's theorem. We use the notation $l_L(g)$ of Section~\ref{sec:aux40}, for $g\in\mathrm{PGL}_2(\Kinf)$ and a fractional ideal $\mathfrak q$.

\begin{lemma}\label{lem:K-lines}
For $g\in\mathrm{PGL}_2(\Kinf)$ and $R>0$ let $N_g(R)=\#\{L\in\mathbb P^1(K):\ l_L(g)\le R\}$. Then the following hold.
\begin{enumerate}
\item At most one line $L$ satisfies $l_L(g)<1$.
\item $N_g(R)\ll R^2+1$, uniformly in $g$.
\item There is a constant $\kappa_K>0$, depending only on $K$, such that for every $z\in(0,1)$, $N_g(R)=\kappa_KR^2(1+o(1))$ as $R\to\infty$, uniformly for $g$ with $\min_Ll_L(g)\ge z$.
\end{enumerate}
The implied constants depend only on $K$ and $\mathfrak q$.
\end{lemma}

\begin{proof}
The first assertion was proved in Section~\ref{sec:aux40}: two distinct lines satisfy $l_L(g)l_{L'}(g)\ge1$.

For the second, let $\mu_1\le\mu_2$ be the successive minima of $gM_{\mathfrak q}$ over $K$, so that $\mu_1^{\nK}\mu_2^{\nK}\asymp1$ by Lemma~\ref{lem:K-minima} and hence $\mu_2^{\nK}\gg1$. Let $L_1$ be the line spanned by a vector realizing $\mu_1$, and let $\pi$ be the orthogonal projection, at every place, onto the orthogonal complement of $L_1\otimes\Kinf$; then $\pi(gM_{\mathfrak q})$ is an $\OK$-lattice of rank one whose minimum over $K$ is $\gg\mu_2$. For each line $L$ the module $M_{\mathfrak q}\cap L$ is projective of rank one, so it is isomorphic to one of the ideals $\mathfrak c_i^{-1}$ of Lemma~\ref{lem:K-balanced}, and the image of $\OK$ under such an isomorphism has index $\Nm\mathfrak c_i\ll1$; hence $M_{\mathfrak q}\cap L$ contains a vector $v$ with $\OK v$ of bounded index. By Lemma~\ref{lem:K-balanced}(1) we may multiply $v$ by a unit so that $gv$ is balanced. Then $\|gv\|_w\asymp\Nm\|gv\|^{1/\nK}\ll l_L(g)^{1/\nK}$ at every place, since the covolume of $\OK gv$ is a constant multiple of $\Nm\|gv\|$. Distinct lines give distinct vectors $v$, so $N_g(R)$ is at most one plus the number of $y\in gM_{\mathfrak q}\smallsetminus L_1$ with $\|y\|\le\rho=CR^{1/\nK}$. For such $y$ the projection $\pi(y)$ is a nonzero vector of norm at most $\rho$; by Lemma~\ref{lem:K-davenport}(4) there are $\ll(\rho/\mu_2)^{\nK}$ possibilities if $\rho\gg\mu_2$ and none otherwise, and for each of them the vectors $y$ form a translate of the rank-one lattice $g(M_{\mathfrak q}\cap L_1)$ inside a ball of radius $\rho$, of which there are $\ll\max(1,\rho/\mu_1)^{\nK}$. Hence $N_g(R)\ll1+R/\mu_2^{\nK}+R^2/(\mu_1\mu_2)^{\nK}\ll R^2+1$.

For the third assertion, note that $N_{g\gamma}=N_g$ for $\gamma\in\Gamma_{\mathfrak q}$, by \eqref{eq:Q0:lequiv}, and that the set of $g$ with $\min_Ll_L(g)\ge z$ is compact modulo $\Gamma_{\mathfrak q}$, by Lemma~\ref{lem:K-siegel}. We may therefore take $g$ in a fixed compact set $\mathcal C_z$. Group the lines according to the class $i$ of $M_{\mathfrak q}\cap L$. If $M_{\mathfrak q}\cap L$ is in the class of $\mathfrak c_i^{-1}$, then $M_{\mathfrak q}\cap L=\mathfrak c_i^{-1}v$ for a vector $v\in\mathfrak c_iM_{\mathfrak q}$ that is unique up to $\OK^\times$, and $l_L(g)=c_0\Nm\mathfrak c_i^{-1}\Phi(gv)$, where $\Phi(y)=\prod_w\|y\|_w^{d_w}$ and $c_0$ is the covolume of $\OK$ in $\Kinf$. Conversely, a nonzero $v\in\mathfrak c_iM_{\mathfrak q}$ arises in this way exactly when $\mathfrak c_i^{-1}v$ is saturated in $M_{\mathfrak q}$, that is, when $v\notin\fp\mathfrak c_iM_{\mathfrak q}$ for every prime $\fp$. By Möbius inversion over the integral ideals $\mathfrak d$, the number of lines of class $i$ with $l_L(g)\le R$ is
\begin{equation*}
\sum_{\mathfrak d}\mu(\mathfrak d)\,\#\big\{v\in(\mathfrak d\mathfrak c_iM_{\mathfrak q}\smallsetminus\{0\})/\OK^\times:\ \Phi(gv)\le R\Nm\mathfrak c_i/c_0\big\}.
\end{equation*}
For $g\in\mathcal C_z$ only $\Nm\mathfrak d\ll R$ contribute, since $\Phi(gv)\gg\Nm\mathfrak d$ for $v\in\mathfrak d\mathfrak c_iM_{\mathfrak q}$. Let $\mathcal C$ be the set of $y\in\Kinf^2$ with $y_w\ne0$ for all $w$ whose vector $(\log\|y\|_w-\nK^{-1}\log\Phi(y))_w$ lies in a fixed fundamental parallelotope for the logarithmic unit lattice; it is a cone, definable in $\mathbb R_{\exp}$, and every orbit of $\OK^\times$ on such vectors meets $\mathcal C$ in exactly $w_K$ points, the torsion units acting freely. Counting $gv\in g(\mathfrak d\mathfrak c_iM_{\mathfrak q})\cap\mathcal C$ with $\Phi\le Y$ by Lemma~\ref{lem:K-davenport}(1), the region has volume $V_1Y^2$, where $V_1=\operatorname{vol}(\mathcal C\cap\{\Phi\le1\})$, because $\{\Phi\le Y\}\cap\mathcal C=Y^{1/\nK}(\{\Phi\le1\}\cap\mathcal C)$ in $\Kinf^2\simeq\mathbb R^{2\nK}$; the lattice has covolume $\Nm\mathfrak d^2\Nm\mathfrak c_i^2$ times that of $gM_{\mathfrak q}$, which is one, and its minima over $\mathbb Z$ are $\asymp\Nm\mathfrak d^{1/\nK}$ uniformly on $\mathcal C_z$. The error terms of Lemma~\ref{lem:K-davenport}(1) are $\ll\sum_{j<2\nK}(Y/\Nm\mathfrak d)^{j/\nK}$, with $Y=R\Nm\mathfrak c_i/c_0$, and their sum over $\Nm\mathfrak d\ll R$ is $O(R^{2-1/\nK}\log(2R))$. The main terms sum to
\begin{equation*}
\frac{V_1}{w_K}\Big(\frac{R}{c_0}\Big)^2\sum_{\mathfrak d}\frac{\mu(\mathfrak d)}{\Nm\mathfrak d^2}+O(R)=\frac{V_1R^2}{w_Kc_0^2\zeta_K(2)}+O(R),
\end{equation*}
independently of the class $i$. Summing over the $h_K$ classes gives the assertion with $\kappa_K=h_KV_1/(w_Kc_0^2\zeta_K(2))$, uniformly on $\mathcal C_z$. The constant $V_1$ does not depend on $g$, because $g$ has determinant of absolute value one at every place and the cone may be taken to be $g^{-1}\mathcal C$ when counting $v$ rather than $gv$.
\end{proof}

When $K=\mathbb Q$ and $\mathfrak q=\mathbb Z$, the lines with $l_L(g)\le R$ correspond to the pairs $\pm v$ of primitive vectors of $g\mathbb Z^2$ of length at most $R$, and $\kappa_{\mathbb Q}=\pi/(2\zeta(2))$.

For a form $f$ with leading coefficient $a\ne0$, the stabilizer \eqref{eq:Q0:stab} of the cusp $L_0$ acts on $(a,b)$ by $(a,b)\mapsto(\varepsilon^2a,\varepsilon(b+4at))$. Fix a fundamental domain $\mathcal U$ for the action of $\OK^\times/\{\pm1\}$ on $\Kinf^\times$ by multiplication by $\varepsilon^2$, and the fundamental domain $\mathcal D_{\mathfrak q}$ for $\Kinf/\mathfrak q$ chosen in Section~\ref{sec:aux40}. The \emph{strip} is the set of $(a,b)$ with $a\in\mathcal U$ and $b/(4a)\in\mathcal D_{\mathfrak q}$. Since the element $\varepsilon=-1$, $t=0$ maps $(a,b)$ to $(a,-b)$, every orbit of the stabilizer on forms with $a\ne0$ and $(b,d)\ne(0,0)$ meets the strip in exactly two forms. For the other cusps we use the conjugations $\gamma_j$.

\begin{proposition}\label{prop:aux57}
 Let $X=T^{12}$, let $\mathcal E_K(X)$ be as in Section~\ref{sec:aux5}, and use the binary quartic forms $f\in V_{\mathfrak q}$ with coefficients $(a,b,c,d,e)$, the twisted right action, the local weights $w_{\fp}$ and the archimedean sections $s$ of Section~\ref{sec:aux40}. Given $0<\epsilon<1/4$, fix $0<z<1/2$ with $z^2\le\epsilon$, then fix $R$ sufficiently large, and put
 \begin{equation*}
 h(l)=\frac{(1+2\epsilon)\mathbf1_{0<l\le R}}{2\kappa_KR^2}+\frac{\mathbf1_{0<l<z}}2,
 \end{equation*}
 with $\kappa_K$ as in Lemma~\ref{lem:K-lines}. For the archimedean preimages $s\cdot g=f$, let $W_j^*(f)$ be the average of $h(l_{L_j}(g))$ over the preimages, for each cusp representative $L_j$. Let $W_\infty$ be the sum over $j$ of $W_j^*$ restricted to the strip of the cusp $L_j$, extended by zero outside the archimedean locus of Section~\ref{sec:aux40}. Let $\mathcal C$ be the sum, over $(\mathfrak q,\fg)$ and over the quartics $f\in V_{\mathfrak q}$ without a linear factor over $K$, of $W_\infty\prod_{\fp}w_{\fp}$ times $(s_3(E_f)-1)/|E_f(K)[3]|$, where curves with a $K$-rational point of order two or three are excluded. For an integer $Y\ge5$, call a quartic good if $v_{\fp}(a\mathfrak q^2)\le Y$ for all $\fp$ with $\Nm\fp\le Y$, and $\fp^2\nmid a\mathfrak q^2$ and $\fp\nmid(a\mathfrak q^2,b\mathfrak q)$ for all $\fp$ with $\Nm\fp>Y$. Let $\mathcal A_Y$ be the unpruned mass of the quartics that are not good. For good quartics, discard the preimages with $l<T^{-\beta}$, and restrict to $\Nm(a\mathfrak q^2)\ge T^{2-\alpha}$ with $a\notin K^{\times2}$. The strip unfolding described in the proof attaches to the good pruned mass, on each component (a product of probability spaces), a Hermitian $\OK$-lattice $\Lambda$ of rank nine and covolume one. Let $\mathcal J_{Y,\eta}$ be the contribution, with the original weights and measured on these product probability spaces, of the points where $\lambda_1(\Lambda)<T^{-\eta}$. Fix $Y$ sufficiently large, then a sufficiently fine upper approximation of the local weights, then $\eta>0$ and $\alpha>0$ sufficiently small in terms of $\nK$, and put $\beta=\alpha/20$. Then the complementary good pruned mass is at most $(6+O(\epsilon+Y^{-1}))N_X+o(T^{10})$. Consequently
\begin{equation*}
\frac{\sum_{E\in\mathcal E_K(X)}s_2(E)s_3(E)}{N_X}\le12+O(\epsilon+Y^{-1})+\frac{\mathcal A_Y+\mathcal J_{Y,\eta}}{N_X}+o(1).
\end{equation*}
Here the limit in $T$ is taken with all cutoffs fixed. The number of curves supporting $\mathcal A_Y$ is $O_R(T^{10}/Y+T^8\log\log(3T))$. In particular, for fixed $0<\xi<1$, the failures $\fp^2\mid a\mathfrak q^2$ or $\fp\mid(a\mathfrak q^2,b\mathfrak q)$ at primes with $\Nm\fp>T^\xi$ cost $o(T^{10})$ in the original mixed mass; no such conclusion is asserted for all of $\mathcal A_Y$ at fixed $Y$.
\end{proposition}

\begin{proof}
The proof has six steps. First we show that the radial weight majorizes the original one, so that $P_X$ is at most $\mathcal C+o(T^{10})$. Second, we count the quartics removed by the arithmetic tests and by the pruning. Third, we unfold the good retained mass along the strip, compute its local factors and approximate them from above, and construct the archimedean test function. Fourth, we decompose the adelic quotient into a product cover and define the Hermitian lattice $\Lambda$. Fifth, we delete large first shapes and smooth the archimedean test. Finally, we apply the effective equidistribution of Section~\ref{sec:aux33} where $\lambda_1(\Lambda)\ge T^{-\eta}$ and evaluate the main term.

\subsubsection{The radial majorant}

The function $g\mapsto h(l_{L_j}(g))$ is invariant under the right action of the stabilizer of $L_j$ in $\Gamma_{\mathfrak q}$ and under upper triangular real shears in the coordinates of that cusp, since these preserve $g(M_{\mathfrak q}\cap L_j)$ up to units, which do not change covolumes. Let $f$ be a form without a linear factor over $K$, so that $(b,d)\ne(0,0)$ at every cusp. By the remark before Proposition~\ref{prop:aux57}, each orbit of the stabilizer of $L_j$ meets the strip of $L_j$ twice, and by \eqref{eq:Q0:lequiv} the translates $L=\gamma^{-1}L_j$, for $\gamma$ running over $\operatorname{Stab}(L_j)\backslash\Gamma_{\mathfrak q}$, run once over the lines in the orbit of $L_j$. Hence the periodization of $W_\infty$ under $\Gamma_{\mathfrak q}$ at $f$ is the average over the preimages $g$ of
\begin{equation*}
2\sum_{L\in\mathbb P^1(K)}h(l_L(g))=\frac{(1+2\epsilon)N_g(R)}{\kappa_KR^2}+\#\{L:\ l_L(g)<z\}.
\end{equation*}
By Lemma~\ref{lem:K-lines}, the second term is one if $\min_Ll_L(g)<z$ and zero otherwise; the first term is $O(1)$ uniformly, and, for $R$ sufficiently large in terms of $\epsilon$ and $z$, it lies between $(1+2\epsilon)(1-\epsilon)\ge1$ and $1+3\epsilon$ when $\min_Ll_L(g)\ge z$. Thus the periodization is at least one, absolutely bounded, and equal to $1+O(\epsilon)$ on lattices with $\min_Ll_L\ge z$.

To compare the masses, insert the fundamental indicator of $\mathcal D_{\mathfrak q}$ of Section~\ref{sec:aux40} separately on every preimage and use the invariance of volume under the twisted action; the archimedean forms with a linear factor over $K$ form a null set, being contained in countably many proper subvarieties. On reduced preimages, the contribution of $\min_Ll_L<z$ is $O(z^2T^{10})$, by the cusp bound of Section~\ref{sec:aux40} with $W_0=z^{-2}$. It follows that $\int W_\infty\le(1+O(\epsilon))\int w_\infty$. The mass of each integral quartic orbit changes by the factor given by its periodization, since neither the order of the integral stabilizer nor the finite weights change. It follows from Propositions~\ref{prop:aux40}, \ref{prop:aux7} and~\ref{prop:aux39} that $P_X\le\mathcal C+o(T^{10})$, and that the mass on an individual curve is $O((s_2-1)(s_3-1))$.

\subsubsection{Arithmetic failures and pruning}

Next we count the exceptional quartics. Center the transverse coordinate by a shear in $\mathfrak q$. In a band $V\le l^{-2}<2V$ with $V\ge1$ (we also use $V=1$ when $l\ge1$, with constants depending on $R$), the computation of Section~\ref{sec:aux40} shows that the coefficients lie in a balanced box with side norms $O_R(T^2(V^{-2},V^{-1},1,V,V^2))$, since the section is $O(T^{2/\nK})$ at every place. Shearing again by the $\gg V$ elements of $\mathcal T_V$, each affected curve yields $\gg V$ distinct quartics in a fixed enlarged box, and different curves cannot overlap. Since $a\ne0$, we have $V\ll_RT$, and all the enlarged side norms are $\gg1$. By Lemma~\ref{lem:K-davenport}(4), dividing the number of points of $V_{\mathfrak q}$ in the box by $V$ gives $O_R(T^{10}/V)$ curves. For preimages with $l\ge T^{-\beta}$ we have $V\le T^{2\beta}$, so the last four side norms have product $O_R(T^{8+4\beta})$ in a common box, and there are $O_R(T^{2-\alpha}+T)$ values of $a$ with $\Nm(a\mathfrak q^2)<T^{2-\alpha}$ or $a\in K^{\times2}$. Both pruning losses therefore save a fixed power of $T$, and so they are $o(T^{10})$ by Proposition~\ref{prop:aux36}.

The arithmetic failures are preserved by the shears. In the enlarged box, write $A_0=C_RT^2/V^2$ and $B_0=C_RT^2/V$ for the side norms in $a$ and $b$. By Lemma~\ref{lem:K-davenport}(4), with the minima of $\fp^k\mathfrak q^{-2}$ given by Lemma~\ref{lem:K-balanced}(3), the number of nonzero $a\in\mathfrak q^{-2}$ in the box with $\fp^k\mid a\mathfrak q^2$ is $O(A_0/\Nm\fp^k)$, and it is zero unless $\Nm\fp^k\ll A_0$. The two tests on prime powers dividing $a\mathfrak q^2$ therefore fail for $O(A_0/Y)$ values of $a$, by summing $\Nm\fp^{-2}$ over $\Nm\fp>Y$ or $\Nm\fp^{-Y-1}$ over $\Nm\fp\le Y$. A common prime factor of $a\mathfrak q^2$ and $b\mathfrak q$ with $\Nm\fp>Y$ occurs for $O(A_0B_0/Y+A_0\log\log(3T))$ pairs, by summing $(A_0/\Nm\fp)(B_0/\Nm\fp+1)$ over $Y<\Nm\fp\ll A_0$. Multiplying by the last three side norms and dividing by $\gg V$, we obtain $O_R(T^{10}/(VY)+T^8\log\log(3T))$ curves. Summing over the dyadic bands gives the asserted bound for the number of curves supporting $\mathcal A_Y$. Replacing $Y$ by $T^\xi$ in the counts for large primes and applying Proposition~\ref{prop:aux36} proves the asserted power saving in the mixed mass.

\subsubsection{Unfolding along the strip and the local factors}

We now unfold the good retained mass. For each good retained $a$, we use the algebra $F=K[\theta]/(\theta^2-a)$, the group $G_a$ and the section $M_0$ of Section~\ref{sec:aux40}, with the parameters $u,t$ of \eqref{eq:Q0:5} and $A=-I/48$. These parameters are invariant under the shears, and $B=at^2-u^3-Au$. The global conditions (no linear factor, no flex over $K$, and the torsion exclusions) are constant under the shears in $b$. For fixed $a$, the strip condition $b/(4a)\in\mathcal D_{\mathfrak q}$ selects one element $b\in\mathfrak q^{-1}$ from each class modulo $4a\mathfrak q$, and by the Chinese remainder theorem these classes are the products of the local classes modulo $4a\mathfrak q\otimes\mathcal O_{\fp}$. Let $W_T^*$ be the pruned average without the strip condition, and $W_T$ the same average with it. Consequently the theta integral of Section~\ref{sec:aux40} has archimedean orbital integral $W_T^*$ and local summed weights
\begin{equation*}
F_{\fp,a}(M)=\sum_{b\bmod4a\mathfrak q\mathcal O_{\fp}}^{\rm good}w_{\fp}(f_b)\frac{\chi_{\fp}(M)}{\kappa_{\fp}m_{\fp}(M)}.
\end{equation*}
Here $f_b$ is the quartic determined by the parameters and this $b$, $\chi_{\fp}$ is the indicator of Section~\ref{sec:aux40} that the lattice tests are passed, $m_{\fp}$ is the number of passing pairs of homothety classes, and $\kappa_{\fp}$ is the volume of the integral compact subgroup; terms whose test vanishes are set to zero. This weight is justified by the Chinese remainder theorem applied to the elements of the strip, by local shear invariance, and by the preservation of the inverse order of the rational stabilizer under unfolding. Explicitly, on a branch $j_{\fp}=\max(0,-v_{\fp}(u))=2e_{\fp}+f_{\fp}$ with $f_{\fp}\in\{0,1\}$ (or $j_{\fp}=0$ for $u=0$), the test $\chi_{\fp}$ examines the tensor substituted by $D_{\fp}=\operatorname{diag}(\pi_{\fp}^{e_{\fp}-f_{\fp}},1,1)$: its diagonal entries must lie in $\mathcal O_{\fp}$, its upper entries must lie in $\mathcal O_{F,\fp}+\pi_{\fp}^{-f_{\fp}}\vartheta\mathcal O_{F,\fp}$, where $\vartheta=\theta/\pi_{\fp}^{\lfloor v_{\fp}(a)/2\rfloor}$, and if $e_{\fp}>0$ it must satisfy the alternating chart condition of Section~\ref{sec:aux40}.

To compute the local integrals, we use $K$-rational bases of the Lie algebra consisting of the off-diagonal elementary matrices and the differences of consecutive diagonal elementary matrices in each traceless block, with $1,\theta$ in the paired block. With these bases, the Jacobian $J_a$ of Section~\ref{sec:aux40} is independent of $a$ up to sign: over $K(z_1)$ with $z_1^2=a$, passing to the split generator $\theta/z_1$ of square one scales the tensor, Lie and parameter coordinates by determinants $z_1^9,z_1^8,z_1$, respectively, so that $J_a=\pm J_*$ with $J_*\in K^\times$ fixed. Set $c_v=|J_*/768|_v|3|_v^{-1}$; then $\prod_vc_v=1$. For $\Nm\fp\le Y$ with $v_{\fp}(a\mathfrak q^2)\le Y$, the integral of $F_{\fp,a}$ is $c_{\fp}\int w_{\fp}(a,b,c,d,e)\,db\,dc\,dd\,de$, the integral running over $b\in\mathfrak q^{-1}\otimes\mathcal O_{\fp}$ and $(c,d,e)$: the disintegration of Section~\ref{sec:aux40} contributes the factor $|J_*a/192|_{\fp}|3|_{\fp}^{-1}$, and summing over residues contributes the factor $|4a|_{\fp}^{-1}$ times the local index of $\mathfrak q$, which cancels against the archimedean volume of $\mathcal D_{\mathfrak q}$ in the product over all places. For $\Nm\fp>Y$ there is at most one residue. If $\fp\nmid a\mathfrak q^2$ this is automatic, and the test uses the ordinary integral lattice. If $\fp\Vert a\mathfrak q^2$, then $\fp\nmid b\mathfrak q$ and $j_{\fp}=1$, and the congruences $16au\equiv b^2$, $64a^2t\equiv b^3$ modulo $\fp$ determine the residue uniquely by division. For such $\fp$ the majorant keeps only the lattice condition and the scalar $1/\kappa_{\fp}$. The lattice before substitution has volume one, since at a ramified prime the nine coefficients of $\theta$ in the upper entries expand the volume by $\Nm\fp^{9/2}$ relative to the lattice of $\vartheta$-coefficients, which is canceled by the substitution in the first variable on one slice; we refer to Proposition~\ref{prop:aux27} for this local index. In both cases $\kappa_{\fp}=1+O(\Nm\fp^{-2})$ uniformly. Indeed, for $\fp\nmid6$ the projection from traceless matrices to the projective Lie algebra is integral modulo the scalars, $1,\theta$ is a basis of $\mathcal O_{F,\fp}$ when $\fp\nmid a$, and the mass of the kernel is $(1-q^{-2})(1-q^{-3})$ times the projected factors $(1-q'^{-2})(1-q'^{-3})$, one for each residue field of size $q'$ of $F$ above $\fp$, where $q=\Nm\fp$. These factors come from counting independent columns over the residue fields, dividing by the scalar units for the projective factor, and counting eight free tangent digits for each lift; the coordinate volumes cancel also at ramified primes.

At each $\fp$ with $\Nm\fp\le Y$ we approximate each branch from above, jointly in $a$ and $M$; note that $j_{\fp}\le Y+v_{\fp}(48)$ on passing terms. Divide the values of $a$ into finitely many pieces according to valuation and class in $K_{\fp}^\times/K_{\fp}^{\times2}$, and on each piece identify the algebra with a fixed algebra by continuous unit changes of the generator (square roots of units close to one exist by Newton lifting); these changes preserve the coefficient lattices and the additive volume. Outside a null algebraic set, the geometric section charts give continuous parameters. To see this, note that the nonzero Jacobian of the section on a $K$-rational chart of the group makes the $27$ outputs algebraically independent. After inverting a polynomial in the outputs, the coordinate ring of the chart, including the inverses of the denominator and the discriminant, is integral and finite over the ring of outputs, as one sees by clearing denominators in monic equations over the fraction field of the outputs. Its geometric fibers are nonempty, since by the determinant trick a nonzero finite module over the localized ring cannot equal its product with the maximal ideal. Hence the generic chart condition fails only on a polynomial null set. Local solubility at smooth points is open by Hensel lifting and closed by compactness of projective space, and the quartic factors are locally constant by Proposition~\ref{prop:aux12} together with the integrality and minimality tests. Each passing lattice pair persists in a neighborhood, since its lattice tests and finite unit chart tests are open in those bases. Therefore the denominator $m_{\fp}$ is lower semicontinuous, and each bounded branch weight is upper semicontinuous almost everywhere. Consequently, the suprema over refining residue boxes in the branch lattice converge almost everywhere, and by bounded convergence their joint $da\,dM$ integrals exceed that of the weight by arbitrarily little. The integral compact group conjugated by $(D_{\fp},1)$ preserves the coefficient lattice and the weight, and permutes the boxes in the basis of the fixed algebra, so the majorants are invariant under it. By uniform continuity of the coordinate changes on the fixed pieces, the majorants also have fixed precision in the original coordinates. We denote them by $F^+_{\fp,a,j_{\fp}}$; we claim only that they approximate the weights in joint integral.

We now show that the archimedean orbital test $\Phi_{a,T}$ can be chosen with additive integral $c_\infty\int W_T(a,b,c,d,e)\,db\,dc\,dd\,de$, where $c_\infty=\prod_{v\in\Minf}c_v$ and $b$ runs over the strip. Put $\tau=T^{1/\nK}$. At each archimedean place $v$ we use the coordinates $1,j_v$ of $F_v$, where $j_v=\theta/\sqrt{a_v}$ for a fixed square root of $a_v$ if $v$ is complex or $a_v>0$, and $j_v=\theta/\sqrt{|a_v|}$ if $v$ is real and $a_v<0$; and the section obtained from $M_0$ by the substitution $(\tau^2x,\tau^3y,z)$ in the first variable, the paired diagonal matrix $(\tau^{-1},1,\tau^{-2})$ on both sides, and the scalar $\tau^{1/3}$. After the tensor is divided by $\tau^{1/3}$, its determinant is the short cubic with parameters $A/\tau^4,B/\tau^6$, which are $O(1)$ at every place because $(A,B)\in\Sigma_\infty$ is balanced, and its section parameters are $u/\tau^2,\theta t/\tau^3,A/\tau^4$. Average a fixed compactly supported, nonnegative, semialgebraic bump function on $G_a(\Kinf)$ with integral one over the finite stabilizer, and multiply by $\Nm(a)^4W_T^*$; in the $K$-rational coordinates the Haar measure carries the factor $\prod_v|a_v|_v^{-4}=\Nm(a)^{-4}$ from the eight coordinates of $\theta$ in the Lie algebra. The orbital integral is $W_T^*$, the archimedean ratio of the Kummer quotient to the three-torsion is $|3|_\infty^{-1}$, and the strip has measure $|4a|_\infty$ times the volume of $\mathcal D_{\mathfrak q}$, so Section~\ref{sec:aux40} gives the formula. After division by $\Nm(a)^4$, the test at $\tau^{1/3}Z$ is bounded, of fixed definable complexity, and of radius $O_R(T^{C\alpha})$ for a fixed $C$ depending on $\nK$, with bounded determinant coefficients. For the radius bound, first center the transverse coordinate; the normalized coefficients are then $O_R(T^{4\beta})$ at every place. Moving to $b=0$ costs a shear of size $O_R(1+T^{4\beta+\alpha})$, because $\Nm(a\mathfrak q^2)\ge T^{2-\alpha}$ and $a\in\mathcal U$ is balanced, and the parameter formulas have only fixed powers of $a$ in their denominators. Bounded complexity follows from the definability of the fixed section and group equations (the numbers of preimages are bounded by the orders of the finite stabilizers).

We also need a sampling estimate: for any fixed nonnegative function $L(a)$ that depends only on the class of $a$ modulo a fixed ideal, the additive integrals weighted by $L(a)$ and summed over any subset of the retained $a\in\mathfrak q^{-2}$ are at most $c_\infty\operatorname{mean}(L)\int W_\infty+o(T^{10})$. To see this, drop the exclusion of squares before sampling and normalize the quartic coordinates by $\tau^2$ at every place; the remaining four coordinates lie in a box of radius $O_R(T^{C'\alpha})$. The function of $a\in\Kinf$ obtained by integrating out the other coordinates is bounded and its superlevel sets are definable of bounded complexity, so by Lemma~\ref{lem:K-davenport}(1) sampling it on a translate of the scaled lattice $\tau^{-2}\mathfrak f$, for the fixed modulus $\mathfrak f$, costs $O_L(T^{-2/\nK})$ relative to the integral. The other four coordinates cost a factor $O(T^{4C'\alpha})$; we choose $\alpha$ small in terms of $\nK$ and restore the factor $T^{10}$.

\subsubsection{The product cover and the Hermitian lattice}

We now describe the product cover and the lattice used to define the thin mass. On a nonzero branch write $a\mathfrak q^2=\fk\mathfrak s^2$ with $\fk$ squarefree, and let $k\in K^\times$ be the fixed representative of the class of $a$ in $K^\times/K^{\times2}$ chosen in Section~\ref{sec:nets}, so that $F\simeq K(\sqrt k)$. Put $\fl=\prod\fp^{f_{\fp}}$, $\fr=\prod\fp^{e_{\fp}}$ and $\fm=\fk\fl^{-1}$, and $w=\Nm\fk$, $\ell=\Nm\fl$, $r=\Nm\fr$. The integrality of $A,B$ gives $v_{\fp}(at^2)=-3j_{\fp}$ if $j_{\fp}>0$, so $\fl\mid\fk$ and $\fm$ is coprime to $\fl\fr$. For good quartics, a prime with $\Nm\fp>Y$ divides $\fr\fm\mathfrak s$ only if $\fp^2\mid a\mathfrak q^2$ or $\fp\mid(a\mathfrak q^2,b\mathfrak q)$, which is excluded; hence $r,\Nm\mathfrak s,\Nm\fm\ll_Y1$ and $T^{2-\alpha}\ll_Yw\ll_RT^2$. Take representatives $(G_{\fp},H_{\fp})$ for the finitely many double cosets of $G_a(K_{\fp})$ by the compact subgroup conjugated by $(D_{\fp},1)$ on the right. Intersecting the completions $G_{\fp}D_{\fp}\mathcal O_{\fp}^3$ and $H_{\fp}\mathcal O_{F,\fp}^3$ with the rational spaces gives, respectively, a projective $\OK$-module $Q_1\subset K^3$ of rank three and a projective $\OF$-module $P\subset F^3$ of rank three. By the condition on the product of the determinant and the norm, their determinant ideals satisfy $\det(Q_1)\Nm_{F/K}\det(P)=\fr\fl^{-1}$, so that $\Nm\det(Q_1)=r/(\ell a_P)$ with $a_P=\Nm_{F/\mathbb Q}\det(P)$. The residual stabilizer is the arithmetic group $\Gamma_{\rm res}=G_a(K)\cap\prod_{\fp}(G_{\fp},H_{\fp})\mathcal K_{\fp}(G_{\fp},H_{\fp})^{-1}$, and it contains the images of $\mathrm{SL}(Q_1)$ and $\mathrm{SL}(P)$ with finite index: the quotient is a subquotient of the group of pairs $(u,\eta)\in\OK^\times\times\OF^\times$ with $u\Nm_{F/K}\eta=1$ modulo the cubes $(\Nm_{F/K}\alpha^{-3},\alpha^3)$, which is finite because $\OF^\times$ is finitely generated. The product of the archimedean points $\mathrm{SL}_3(\Kinf)\times\mathrm{SL}_3(\Finf)$ maps onto $G_a(\Kinf)$ with finite kernel, by choosing cube roots of the paired determinants at every place and compensating centrally. The quotients $\mathrm{SL}(Q_1)\backslash\mathrm{SL}_3(\Kinf)$ and $\mathrm{SL}(P)\backslash\mathrm{SL}_3(\Finf)$ have finite invariant volumes by Proposition~\ref{prop:aux42}. Hence, on each component, the normalized probability measure is the pushforward of the product of the Haar probability measures on these two quotients, and the masses of the components add up to $3$ by Section~\ref{sec:aux40}. This decomposition applies both to the original tests and to the finite majorized tests, which are invariant under the chosen compact subgroup. Equivalently, one may first reduce the finite coordinate and then integrate over the quotient of the archimedean group by the rational stabilizer of that finite coset, using the Haar probability measure on the compact fibers.

In the product variables $L\in\mathrm{SL}_3(\Kinf)$ and $H'\in\mathrm{SL}_3(\Finf)$, the local coefficient conditions put the rational lattice sum in bijection with the triples $\mathbf A$ of Hermitian matrices in the lattice $\mathcal H(P)$ of Proposition~\ref{prop:aux27}, evaluated on $Q_1$. Let $c_P$ be the covolume of $\mathcal H(P)$ given by Proposition~\ref{prop:aux27} and put $\nu_P=c_P^{-1/(9\nK)}$, a positive real scalar acting in the same way at every archimedean place. The archimedean argument divided by $\tau^{1/3}$ is $\sigma_P\bar H'{}^t\nu_P\mathbf A(L\mathbf x)H'$ for a positive real scalar $\sigma_P$, the same at every place, with $\sigma_P^{-3\nK}\asymp Tr/\delta_F$, where $\delta_F\asymp w^{1/2}$ is as in Lemma~\ref{lem:K-measures}; here the first module $Q_1$ has been normalized to covolume one by the real scalar $(r/(\ell a_P))^{-1/(3\nK)}$ before $L$ is applied. The Hermitian lattice of rows is $\Lambda=\nu_P\bar H'{}^t\mathcal H(P)H'$, which has covolume one. This defines the thin event directly on the product cover, with no need to descend it under further identifications. If $\mathcal L_{\fp}$ denotes the coefficient lattice before local translation, then the residue mean at fixed level is the product of the integrals of the majorants divided by $\prod_{\fp}\operatorname{vol}\mathcal L_{\fp}$; indeed, the changes to integral local bases preserve the normalized residue probabilities. In $K$-rational tensor coordinates, the global coefficient lattice has archimedean covolume $(\prod_{\fp}\operatorname{vol}\mathcal L_{\fp})^{-1}$, by Section~\ref{sec:orbital:conv} and because the group translations preserve volume. The map to three normalized rows takes this lattice bijectively to $\Lambda^3$, so its archimedean Jacobian is $\prod_{\fp}\operatorname{vol}\mathcal L_{\fp}$, which cancels the denominator of the residue mean.

\subsubsection{Large first shapes and smoothing}

We delete large first shapes, and we do so only in the original mass. The cubic $(\ell a_P/r)\det\mathbf A$, with the factor understood as the ideal $\fl\,\Nm_{F/K}\det(P)\,\fr^{-1}$ acting through the determinant twist, is an integral ternary cubic form on $Q_1$. Indeed, the substituted local entries have valuation at least $-f_{\fp}/2$, and when $e_{\fp}>0$ the difference from the exact alternating model gains a factor $\pi_{\fp}^{e_{\fp}}$, while the determinant of the model vanishes. The coefficients of the determinant therefore have valuation at least $\lceil e_{\fp}-3f_{\fp}/2\rceil=e_{\fp}-f_{\fp}$, which allows division by $\det D_{\fp}$. By the determinant relation above, the cubic has the twisted invariants $(-3A,-27B)$, and it has no flex over $K$. After substitution by $L$ and normalization its coefficients are $O(T^{1/\nK})$ at every place, since the normalized archimedean determinant is bounded. Consequently, in the metric $L^{-t}$ on rows of Section~\ref{sec:aux44}, a reduced projection ratio $>T^\alpha$ implies that the curve is exceptional; there are at most $O(T^{10-\alpha})$ such curves for $0<\alpha\le\alpha_0(\nK)$, by Proposition~\ref{prop:aux44}, and they cost $o(T^{10})$ by the bound for each curve and Proposition~\ref{prop:aux36}. Elsewhere, by Lemma~\ref{lem:K-siegel} applied to $L^{-t}Q_1^\vee$, centered lifts satisfy $\|L\|+\|L^{-1}\|\ll T^{O(\alpha)}$, since $L$ has determinant one at every place. For each such $L$, the divided archimedean frame test in normalized rows has radius $D_1=O_{Y,R}(T^{C_1\alpha})$ with $D_1\ge1$, because $\sigma_P^{-1}\ll_YT^{\alpha/(6\nK)}$. We replace it by a smooth upper test: take successive suprema over each of the $27\nK$ real coordinates within radius $\rho$, and then convolve with a smooth probability bump supported in the cube of radius $\rho$. The excess in the integral is $O(\rho(D_1+2)^{27\nK-1})$, because in each coordinate the superlevel sections consist of a bounded number of intervals and points, including the exceptional boundary values. Derivatives of order $i$ cost $O_i(\rho^{-i})$.

\subsubsection{Transfer to the ambient mean and the main term}

We now apply the closed-orbit inequality at fixed level and the mean over independent rows from the proof of Proposition~\ref{prop:aux33}, using a common fixed modulus for the residue functions at small primes (and the corresponding convention for conjugate modules if needed). We retain the independence of the triples, which is forced by the smooth determinant, and drop the other flags, which is permitted only because we seek an upper bound. Multiply by the smooth upper cutoff in the shortest length, as in Section~\ref{sec:aux33}: it equals one on $\lambda_1\ge T^{-\eta}$, is supported on $\lambda_1\ge T^{-\eta}/4$, and has bounded derivatives. There, by Lemma~\ref{lem:K-minima}, the largest successive minimum of $\Lambda$ over $K$ is $O(T^{8\eta})$, packing gives $O(T^{27\nK\eta}(D_1+2)^{27\nK})$ triples, and derivatives of order $b_0$ cost at most $O((D_1+2)^{b_0}\rho^{-b_0})$. Thus the transfer error for each divided test is $O(w^{-\nu}T^{(9\nK b_0+27\nK)\eta}(D_1+2)^{27\nK+b_0}\rho^{-b_0})$ for fixed $b_0,\nu>0$ given by Proposition~\ref{prop:aux33}. Since $w>T^{3/2}$ for large $T$, we may take $(9\nK b_0+27\nK)\eta,\ b_0\gamma<\nu/4$, $\rho=T^{-\gamma}$ and $(27\nK+b_0)C_1\alpha<\min(\gamma/2,\nu/4)$; then both the transfer error and the smoothing excess are $o(1)$, uniformly. There are boundedly many branches for each $a$, and $\sum_{0<\Nm(a\mathfrak q^2)\ll_RT^2}\Nm(a)^4\ll_RT^{10}$, the sum running over $a\in\mathfrak q^{-2}\cap\mathcal U$ by Lemma~\ref{lem:K-davenport}(4). For the upper estimate we then remove the ambient cutoff. By the cancellation of the residue mean against the frame Jacobian, the integral of the ambient main term over each component and over the retained first shapes is at most $(\int\Phi_{a,T})\prod_{\fp}\int F^+_{\fp,a,j_{\fp}}$; the main term does not depend on $L$, since $L$ has determinant one at every place. The masses of the components add up to $3$.

It remains to evaluate the main term. At each $\fp$ with $\Nm\fp\le Y$, the sum over $j_{\fp}$ of the integrals of the majorants is a function of $a$ of fixed precision, and by the joint approximation its mean can be made at most $(1+\epsilon/Y)c_{\fp}\int w_{\fp}$. At $\Nm\fp>Y$, the integral factors of the majorants are bounded by $1+O(\Nm\fp^{-2})$. We choose $Y$ larger than the norms of the primes dividing the constants $J_*$, $6$, the ideals in $\mathcal Q$ and the $\fg$. In this nonnegative additive upper bound, and only there, we drop the restrictions on the large primes of $a\mathfrak q^2$; the Chinese remainder theorem then gives the product of the local means for the remaining function of fixed precision. By the archimedean sampling estimate, the product formula for $c_v$, and the bound $\int w_{\fp}=1+O(\Nm\fp^{-2})$ at the omitted good primes from Section~\ref{sec:aux40}, the additive upper bound is
\begin{equation*}
3(1+O(\epsilon+Y^{-1}))\sum_{\mathfrak q,\fg}\int w_\infty\prod_{\fp}\int w_{\fp}+o(T^{10})=(6+O(\epsilon+Y^{-1}))\mathcal N_X+o(T^{10}),
\end{equation*}
by Proposition~\ref{prop:aux40}, and $\mathcal N_X=N_X+o(T^{10})$. Finally, we add back the original thin mass, the arithmetic failures and the negligible power prunings, and use the majorization of $P_X$ from the first step together with Propositions~\ref{prop:aux5} and~\ref{prop:aux6}; this gives the asserted inequality.
\end{proof}

\section{Short vectors and the thin range}\label{sec:thin}

In the thin range the lattice attached to a pair of Selmer elements has a short nonzero vector, and the period comparison of Section~\ref{sec:periods} does not apply. We handle this range by counting $K$-rational three-spaces spanned by short triples of lattice vectors, instead of counting individual frames. This section supplies the lattice estimates needed for that count. In Section~\ref{sec:aux62} we show that a frame whose determinant cubic has the invariants of a minimal model of the curve spans a nearly saturated three-space of large covolume. Each such space therefore contains few short ordered frames, and this is what allows the passage from frames to spaces in Section~\ref{sec:reduction}. In Section~\ref{sec:aux47} we bound the probability that the lattice has a short vector, and we discard the two ends of the thin range. Section~\ref{sec:aux46} computes the covolumes of the sublattices of the trace dual lattice that are supported on a plane or on a cross block, and shows that a smooth net annihilated by two short dual vectors on a plane has a small integral zero. Finally, in Section~\ref{sec:aux56} we use these tools to delete from the middle of the thin range a list of exceptional configurations, at the cost of a power of $T$. The configurations that remain are treated in Sections~\ref{sec:binary}--\ref{sec:aux82}.

\subsection{Conventions for the thin range}\label{subsec:thin-conventions}

Throughout this section $F=K[\theta]/(\theta^2-k)$ is a quadratic field extension of $K$, and the ideals $\fm,\fl,\fk=\fm\fl$, the integers $m=\Nm\fm$, $\ell=\Nm\fl$, $w=\Nm\fk$, the ideal $\fe_k\mid2$, the covolume $\delta_F=|D_K|w^{1/2}/\Nm\fe_k$ and the fractional $\OF$-ideal $\fb=\mathfrak P_\fl^{-1}$ are as in Sections~\ref{sec:Kprelim} and~\ref{sec:aux27}. For a projective $\OF$-module $P\subset F^3$ of rank three we write $\mathfrak a_P=\Nm_{F/K}(\det P)$ for the norm to $K$ of its determinant ideal and $a_P=\Nm\mathfrak a_P$. The Hermitian form lattice $\mathcal H(P)\subset\Herm_3(F)$ of Section~\ref{sec:aux27} is an $\OK$-lattice of rank nine, that is, a lattice of rank $9\nK$ in the real space $\Herm_3(\Finf)=\prod_{v\mid\infty}\Herm_3(F_v)$ of dimension $9\nK$. We let $c_P>0$ be the real number for which $c_P\mathcal H(P)$ has covolume one; by Proposition~\ref{prop:aux27},
\begin{equation}\label{eq:thin:cP}
c_P^{3\nK}\asymp_K\frac{\ell a_P}{\delta_F}.
\end{equation}
For $g\in\mathrm{SL}_3(\Finf)=\prod_v\mathrm{SL}_3(F_v)$ the transformation $X\mapsto\bar g^tXg$ preserves the Lebesgue measure and the determinant: at a place where $F_v$ is a field this is $|\det g_v|^2=1$, and at a split place $g_v=(g_1,g_2)$ acts on $\mathrm M_3(K_v)$ by $X\mapsto g_2^tXg_1$, with determinant $\det(g_1)^3\det(g_2)^3=1$. We put $M_g=c_P\bar g^t\mathcal H(P)g$. Rational statements about $M_g$ (that a vector is $K$-rational, its matrix rank, the $K$-span of a set of vectors) refer to the $K$-structure transported from $\Herm_3(F)$ along with the lattice. Every nonzero vector of $M_g$ is the image of a nonzero element of $\Herm_3(F)$, and so has nonzero component at every archimedean place; we say that $M_g$ is \emph{place-full}.

We use the Euclidean norm $\|\cdot\|$ on $\Herm_3(\Finf)$ of Section~\ref{sec:Kprelim}, and for $X\in\Herm_3(\Finf)$ we write $\|X_v\|$ for the norm of its component at $v$, so that $\|X\|^2=\sum_v[K_v:\mathbb R]\|X_v\|^2$. The successive minima of $\OK$-lattices are the $K$-minima of Lemma~\ref{lem:K-minima}: for an $\OK$-lattice $\Lambda$ of rank $r$, $\mu_1(\Lambda)\le\dots\le\mu_r(\Lambda)$, where $\mu_i$ is the least radius of a ball containing $i$ $K$-linearly independent vectors of $\Lambda$. As in Section~\ref{subsec:K-sizes} we measure lattices by sizes: $\lambda_i(\Lambda)=\mu_i(\Lambda)^{\nK}$, and the size of a vector $X$ is $\|X\|^{\nK}$; thus $\lambda_1(\Lambda)$ is the size of a shortest nonzero vector. For $u>0$ we write $B_u$ for the set of vectors of size at most $u$, the Euclidean ball of radius $u^{1/\nK}$. The following facts are used repeatedly; their constants depend only on $K$ and $r$.
\begin{enumerate}[label=(\roman*)]
\item $\operatorname{covol}(\Lambda)\asymp\prod_i\lambda_i(\Lambda)$, and if $V_i$ is the $K_\infty$-span of vectors attaining $\mu_1,\dots,\mu_i$, then $\operatorname{covol}(\Lambda\cap V_i)\asymp\prod_{j\le i}\lambda_j(\Lambda)$ (Lemma~\ref{lem:K-minima}).
\item For $u>0$ the number of vectors of $\Lambda$, including zero, of size at most $u$ is $\asymp\prod_i\max(1,u/\lambda_i(\Lambda))$. This follows from the corresponding statement for the $r\nK$ minima over $\mathbb Z$ and the block comparison of Lemma~\ref{lem:K-minima}.
\item If $\Lambda^\vee$ is the dual lattice under the real pairing $\langle X,Y\rangle=\operatorname{Tr}_{K_\infty/\mathbb R}\operatorname{tr}(XY)$, which is again an $\OK$-lattice, then $\lambda_i(\Lambda^\vee)\asymp\lambda_{r+1-i}(\Lambda)^{-1}$. This follows from the duality $\lambda^{\mathbb Z}_k(\Lambda^\vee)\lambda^{\mathbb Z}_{r\nK+1-k}(\Lambda)\asymp1$ for the successive minima over $\mathbb Z$ and the block comparison.
\item If $\Lambda$ has rank one, every nonzero $x\in\Lambda$ has size $\gg\operatorname{covol}(\Lambda)$, and the number of nonzero $x\in\Lambda$ of size at most $u$ is $\ll(u/\operatorname{covol}\Lambda)\mathbf 1_{u\gg\operatorname{covol}\Lambda}$.
\item If $\Lambda'\subset\Lambda$ is a saturated $\OK$-submodule (equivalently $\Lambda'=\Lambda\cap K_\infty\Lambda'$), then $\Lambda^\vee\cap\Lambda'^{\perp}$ has covolume $\operatorname{covol}(\Lambda')/\operatorname{covol}(\Lambda)$, and the orthogonal projection of $\Lambda$ away from $\Lambda'$ has covolume $\operatorname{covol}(\Lambda)/\operatorname{covol}(\Lambda')$.
\end{enumerate}
Fact (v) is the usual statement for lattices over $\mathbb Z$: an $\OK$-saturated submodule of a lattice of $K$-rational vectors is saturated over $\mathbb Z$, because a lattice vector lying in $K_\infty x$ for a $K$-rational $x$ is a $K$-multiple of $x$.

For a vector $X$ in $\Herm_3(\Finf)$ or in $\Kinf^r$ we put $\mathcal N(X)=\prod_{v\mid\infty}\|X_v\|^{[K_v:\mathbb R]}$. Then $\mathcal N(X)\le\|X\|^{\nK}$ by the inequality between geometric and arithmetic means, $\mathcal N(\lambda X)=\Nm(\lambda)\mathcal N(X)$ for $\lambda\in K$, and if $X$ is a nonzero element of a rank-one $\OK$-module $\Lambda$, then $\mathcal N(X)\ge|D_K|^{-1/2}\operatorname{covol}(\Lambda)$, because $\OK X\subset\Lambda$ and $\operatorname{covol}(\OK X)=|D_K|^{1/2}\mathcal N(X)$.

All thresholds in this section ($L,t,R,\sigma,D_0,B_1,D_2$ below) are sizes, so that, by the conventions of Section~\ref{subsec:K-sizes}, all powers of $T$ are those of the case $K=\mathbb Q$. For a real scalar $c>0$ we write $\hat c=c^{\nK}$; multiplication by $c$ multiplies sizes by $\hat c$.

Finally we measure the size of a zero of a plane cubic. For $\zeta\in\mathbb P^2(K)$ let
\begin{equation*}
h_{\rm int}(\zeta)=\min\{\|z\|_\infty^{\nK}:z\in\OK^3\setminus\{0\}\text{ represents }\zeta\},\qquad \|z\|_\infty=\max_{i,\sigma}|\sigma(z_i)|,
\end{equation*}
where $\sigma$ runs over the embeddings of $K$ into $\mathbb C$. For $K=\mathbb Q$ this is the sup norm of a primitive integral representative. For a ternary cubic form $f$ over $K$ with content ideal $\mathfrak c(f)$ (the fractional ideal generated by its coefficients) we put $c(f)=\Nm\mathfrak c(f)^{-1}\prod_{v\mid\infty}\max_\alpha|f_\alpha|_v$, the maximum running over the coefficients; by the product formula $c(\lambda f)=c(f)$ for $\lambda\in K^\times$, and for $K=\mathbb Q$ and primitive integral $f$ it is the largest absolute value of a coefficient.

\begin{lemma}\label{lem:thin-intzero}
Let $\fa$ be a fractional ideal of $K$ and let $z\in\fa^3\setminus\{0\}$ satisfy $\prod_{v\mid\infty}\max_i|z_i|_v\le Y$. Then the point $\zeta$ of $\mathbb P^2(K)$ represented by $z$ satisfies $h_{\rm int}(\zeta)\ll_K Y/\Nm\fa$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:K-balanced} there are a representative $\mathfrak c$ of the class of $\fa^{-1}$ among finitely many fixed integral ideals and $\lambda\in K^\times$ with $\fa^{-1}=\lambda\mathfrak c^{-1}$. Then $\lambda\mathfrak c\subset\fa^{-1}$, so $\lambda z\in\OK^3$, and $\Nm(\lambda)=\Nm\mathfrak c/\Nm\fa\ll_K1/\Nm\fa$. Put $x_v=\max_i|\lambda z_i|_v^{1/[K_v:\mathbb R]}$. By Lemma~\ref{lem:K-balanced} there is a unit $u$ such that $|u|_v^{1/[K_v:\mathbb R]}x_v\asymp_K(\prod_{v'}x_{v'}^{[K_{v'}:\mathbb R]})^{1/\nK}$ for every $v$. Then $u\lambda z\in\OK^3$ represents $\zeta$ and $\|u\lambda z\|_\infty^{\nK}\ll_K\prod_v\max_i|\lambda z_i|_v\le\Nm(\lambda)Y$.
\end{proof}

\subsection{Saturation and multiplicity of ordered frames}\label{sec:aux62}

We first show that the frames relevant to the thin range span three-spaces that are nearly saturated in the lattice and have large covolume. Consequently a single three-space contains few ordered frames of bounded length, so that counting frames and counting their spans differ by at most a power of $T$. This is used in Section~\ref{sec:reduction}.

For a ternary cubic form $f$ over $K$ with nonzero discriminant we write $I_3(f),J_3(f)$ for its invariants of degrees $4$ and $6$, normalized as in Section~\ref{sec:cubics}, and $\mathcal I(f)=\{a\in K:a^4I_3(f)/3\in\OK,\ a^6J_3(f)/27\in\OK\}$ for the ideal of the pair $(-I_3(f)/3,-J_3(f)/27)$ in the sense of Section~\ref{sec:family}. Thus $\mathcal I(\lambda f)=\lambda^{-1}\mathcal I(f)$ for $\lambda\in K^\times$, and $\mathcal I(f\circ J)=(\det J)^{-1}\mathcal I(f)$ for $J\in\mathrm{GL}_3(K)$, since the invariants have weights $4$ and $6$. If the plane cubic $f=0$ has Jacobian $E$, then $H(E)=\Nm\mathcal I(f)^{12}\mathscr H_\infty(f)$, where
\begin{equation*}
\mathscr H_\infty(f)=\prod_{v\mid\infty}\max\big(4|I_3(f)/3|_v^3,\ 27|J_3(f)/27|_v^2\big);
\end{equation*}
the same expression defines $\mathscr H_\infty$ for cubic forms with coefficients in $K_\infty$. We fix a positive integer $d_*$ such that $d_*I_3(f)$ and $d_*J_3(f)$ are integral polynomials in the coefficients of $f$.

\begin{proposition}\label{prop:aux62}
Let $T\ge2$, fix $R\ge1$, and suppose that $w\le RT^2$. Let $\mathcal H(P)$, $\mathfrak a_P$, $a_P$, $\delta_F$, $\fl$ and $c_P$ be as in Section~\ref{subsec:thin-conventions}, and for $g\in\mathrm{SL}_3(\Finf)$ let $M=M_g$. Let $V_1,V_2,V_3\in M$ be $K$-linearly independent, let $A_1,A_2,A_3\in\mathcal H(P)$ be the elements with $V_i=c_P\bar g^tA_ig$, and put $C_0(\mathbf x)=\det(\sum_ix_iA_i)$, a ternary cubic form over $K$. Suppose that $C_0$ is nonsingular, that the plane cubic $C_0=0$ has Jacobian $E$, and that
\begin{equation}\label{eq:aux62:minimal}
\mathcal I(C_0)=\fl\,\mathfrak a_P\,\fr^{-1}\mathfrak f
\end{equation}
for an integral ideal $\fr$ with $r=\Nm\fr$ and a fractional ideal $\mathfrak f$ belonging to a fixed finite set $\mathfrak F$ of fractional ideals depending only on $K$. Put $H=H(E)$ and $B_3=M\cap\operatorname{span}_{K_\infty}(V_1,V_2,V_3)$. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item The index ideal $\mathfrak h_3$ of $\sum_i\OK V_i$ in $B_3$ (the product of the elementary divisor ideals, so that $\Nm\mathfrak h_3=[B_3:\sum_i\OK V_i]$) divides $27d_*\fr\mathfrak f^{-1}$.
\item The wedge of the ordered frame satisfies $\prod_{v\mid\infty}\|V_{1,v}\wedge V_{2,v}\wedge V_{3,v}\|^{[K_v:\mathbb R]}\gg_K(r/\delta_F)H^{1/12}$, where $\|V_{1,v}\wedge V_{2,v}\wedge V_{3,v}\|$ is the norm induced on $\wedge^3_{K_v}\Herm_3(F_v)$ by the Euclidean metric.
\item If $H^{1/12}\ge T^{1-\alpha}$, then $\operatorname{covol}(B_3)\gg_{K,R}T^{-\alpha}$. If moreover $B_3$ contains three $K$-linearly independent vectors of size at most $D_2$, where $D_2\ge1$, then $B_3$ contains at most $O_{K,R}((1+T^\alpha D_2^3)^{9})$ ordered triples with each row of size $\le D_2$.
\end{enumerate}
In particular, if $D_2=T^{2\theta}$ and $\alpha+4\theta<\eta$, then for sufficiently large $T$ no vector of $M$ of size less than $T^{-\eta}$ lies in such a span. Hence, on the locus $\lambda_1(M)<T^{-\eta}$, if a frame as in (iii) exists, then the vectors of $M$ of size at most $D_2$ do not span a $K_\infty$-module of rank three.
\end{proposition}

\begin{proof}
The proof has three steps: we bound the index ideal $\mathfrak h_3$, then the covolume of $B_3$, and finally the number of short ordered triples.

First fix a prime $\fp$ of $K$. The module $B_3$ is the transport of a saturated $\OK$-submodule of $\mathcal H(P)$ of rank three, which is free after localization at $\fp$; let $\mathbf A_0=(A_{0,1},A_{0,2},A_{0,3})$ be a basis of its localization, and let $J\in\mathrm M_3(\mathcal O_\fp)$ be the matrix expressing $(A_1,A_2,A_3)$ in this basis, so that $v_\fp(\det J)=v_\fp(\mathfrak h_3)$ and $C_0(\mathbf x)=C_0^{\fp}(J\mathbf x)$, where $C_0^{\fp}=\det(\sum_ix_iA_{0,i})$. We claim that the coefficients of $C_0^{\fp}$ lie in $(\fl\mathfrak a_P)^{-1}\mathcal O_\fp$. Indeed, in a local basis of the localization of $P$ the diagonal entries of the $A_{0,i}$ lie in $\mathcal O_\fp$ and the off-diagonal entries lie in $\fb\otimes\mathcal O_\fp$, whose valuation, normalized to extend $v_\fp$, is $-v_\fp(\fl)/2$. Each coefficient of the determinant is a sum of products of three entries, so it has valuation at least $-3v_\fp(\fl)/2$; since it lies in $K_\fp$ and $v_\fp(\fl)\le1$, its valuation is at least $-v_\fp(\fl)$. Passing from the local basis of $P$ to the ambient coordinates multiplies the determinant by a local generator of $\mathfrak a_P^{-1}$. This proves the claim. Consequently $d_*I_3(C_0^\fp)\in(\fl\mathfrak a_P)^{-4}\mathcal O_\fp$ and $d_*J_3(C_0^\fp)\in(\fl\mathfrak a_P)^{-6}\mathcal O_\fp$, so that every $a\in27d_*\fl\mathfrak a_P\mathcal O_\fp$ satisfies the two integrality conditions defining $\mathcal I(C_0^\fp)$ at $\fp$. Since $\mathcal I(C_0)=(\det J)^{-1}\mathcal I(C_0^\fp)$ locally at $\fp$, the hypothesis \eqref{eq:aux62:minimal} gives
\begin{equation*}
v_\fp(\fl\mathfrak a_P\fr^{-1}\mathfrak f)=v_\fp(\mathcal I(C_0))\le v_\fp(27d_*\fl\mathfrak a_P)-v_\fp(\mathfrak h_3),
\end{equation*}
that is, $v_\fp(\mathfrak h_3)\le v_\fp(27d_*\fr\mathfrak f^{-1})$. Since $\fp$ was arbitrary, this proves (i). Equivalently, if $v_\fp(\mathfrak h_3)$ exceeded this bound, the invariant pair of $C_0$ would not be minimal at $\fp$. The argument does not require the saturated frame to pass any chart.

Next, write $V(\mathbf x)=\sum_ix_iV_i$. Since $\det(\bar g^tXg)=\det X$, we have $\det V(\mathbf x)=c_P^3C_0(\mathbf x)$ at every archimedean place, where $c_P$ acts as a real scalar. The invariants have weights $4$ and $6$, so
\begin{equation*}
\mathscr H_\infty(\det V)=c_P^{36\nK}\mathscr H_\infty(C_0)=c_P^{36\nK}\frac{H}{\Nm\mathcal I(C_0)^{12}}=\Big(\frac{c_P^{3\nK}r}{\ell a_P\Nm\mathfrak f}\Big)^{12}H\asymp_K\Big(\frac{r}{\delta_F}\Big)^{12}H.
\end{equation*}
Here we used that scaling a cubic by the real number $c_P^3$ multiplies its local invariant height at $v$ by $c_P^{36[K_v:\mathbb R]}$, that $\Nm\mathcal I(C_0)=\ell a_P\Nm\mathfrak f/r$ with $\Nm\mathfrak f\asymp_K1$, and \eqref{eq:thin:cP}. Now fix a place $v$. The vectors $V_{1,v},V_{2,v},V_{3,v}$ are $K_v$-linearly independent, being images of $K$-linearly independent vectors under a $K_v$-linear bijection. An orthonormal basis of their $K_v$-span gives a cubic form with bounded coefficients, hence with bounded local invariant height $\max(4|I_3/3|_v^3,27|J_3/27|_v^2)$. The substitution from this basis to $V_{1,v},V_{2,v},V_{3,v}$ has determinant of absolute value $\|V_{1,v}\wedge V_{2,v}\wedge V_{3,v}\|$, and it multiplies the local invariant height by $|\det|_v^{12}$. Taking the product over $v$,
\begin{equation*}
\Big(\prod_{v\mid\infty}\|V_{1,v}\wedge V_{2,v}\wedge V_{3,v}\|^{[K_v:\mathbb R]}\Big)^{12}\gg_K\mathscr H_\infty(\det V)\asymp_K(r/\delta_F)^{12}H,
\end{equation*}
which is (ii). The $\mathbb Z$-lattice $\sum_i\OK V_i$ is the image of $\OK^3$ under a $K_\infty$-linear map whose determinant at $v$ has absolute value $\|V_{1,v}\wedge V_{2,v}\wedge V_{3,v}\|$, so its covolume is $|D_K|^{3/2}$ times the product in (ii). Dividing by the index $\Nm\mathfrak h_3\le(27d_*)^{\nK}r\Nm\mathfrak f^{-1}\ll_Kr$ from (i), we obtain
\begin{equation*}
\operatorname{covol}(B_3)\gg_K\frac{H^{1/12}}{\delta_F}\gg_{K,R}T^{-\alpha},
\end{equation*}
since $\delta_F\asymp_Kw^{1/2}\le R^{1/2}T$ and $H^{1/12}\ge T^{1-\alpha}$. This is the covolume bound.

Finally, suppose that $B_3$ contains three $K$-linearly independent vectors of size at most $D_2$, so that $\lambda_3(B_3)\le D_2$. By fact (i) of Section~\ref{subsec:thin-conventions}, $\lambda_1(B_3)\lambda_2(B_3)\lambda_3(B_3)\asymp\operatorname{covol}(B_3)\gg T^{-\alpha}$, so $\lambda_1(B_3)\gg T^{-\alpha}D_2^{-2}$. By fact (ii), the number of vectors of $B_3$ of size at most $D_2$ is
\begin{equation*}
\ll\big(1+D_2/\lambda_1(B_3)\big)^{3}\ll(1+T^\alpha D_2^3)^3,
\end{equation*}
and cubing proves the bound for ordered triples. For $D_2=T^{2\theta}$ the lower bound on the shortest vector of the span is $\lambda_1(B_3)\gg T^{-\alpha-4\theta}$, which exceeds $T^{-\eta}$ for large $T$ when $\alpha+4\theta<\eta$. If the vectors of $M$ of size at most $D_2$ span a $K_\infty$-module of rank three, then this module is the contributing span, and any shortest vector of $M$ lies in it. This gives the final exclusion.
\end{proof}

\subsection{Short-vector probabilities and the ends of the thin range}\label{sec:aux47}

We now bound the probability that the random lattice has a short vector, and use this bound to discard the two ends of the thin range. We sort the thin range according to the rank of the module spanned by the short lattice vectors and the length of the shortest vector. When the span has rank at most three, at most one three-space is counted, and the short-vector probability bounds its contribution. When the span has rank nine, or the shortest vector is extremely short, no three-space is counted at all. What remains is the middle range, which is treated in Section~\ref{sec:aux56}. The proposition is applied in Section~\ref{sec:aux65}.

For a subset $S$ of $M_g$ we write $\operatorname{span}_{K_\infty}S$ for the $K_\infty$-submodule it generates; its rank equals the dimension over $K$ of the $K$-span of $S$ in the transported $K$-structure.

\begin{proposition}\label{prop:aux47}
Let $\fm,\fl$ be coprime squarefree integral ideals, let $F=K(\sqrt k)$ be a quadratic field with $(k)=\fm\fl\fa^2$ for a fractional ideal $\fa$, and let $w$, $\delta_F$ be as in Section~\ref{subsec:thin-conventions}. Let $P\subset F^3$ be a projective $\OF$-module of rank three, and let $\mathcal H(P)$, $c_P$ and $M_g=c_P\bar g^t\mathcal H(P)g$ be as there. Put $G=\mathrm{SL}_3(\Finf)$ and $\Gamma=\mathrm{SL}(P)$, and let $g$ be distributed according to the Haar probability measure on $\Gamma\backslash G$. Then there is a constant $\alpha>0$, depending only on $\nK$, such that, with $\lambda_1$ the size of a shortest nonzero vector,
\begin{equation*}
\Pr(\lambda_1(M_g)<s)\ll_{\nK}s^\alpha\qquad(0<s<1),
\end{equation*}
uniformly in $F$ and $P$.

Fix $0<\eta<1/10$, $0<\theta<\eta/20$ and $T\ge2$, suppose that $w\ll T^2$, and put $L=T^{2\theta}$. Let $B_L$ be the set of vectors of size at most $L$. On the locus $\lambda_1(M_g)<T^{-\eta}$, count the distinct $K$-rational three-spaces, relative to the transported $K$-structure, that admit a $K$-linearly independent triple in $M_g\cap B_L$ with smooth determinant cubic. The triple or its space may in addition be required to pass further measurable tests; the conclusion below is unchanged. Let $\mathcal J$ be the integral of this count against the probability measure, and let $\mathcal J^{\rm mid}$ be its restriction to the locus where $4\le\operatorname{rank}\operatorname{span}_{K_\infty}(M_g\cap B_L)\le8$ and $\lambda_1(M_g)\ge c_2T^{-1}L^{-2}$; here $c_2>0$ is a sufficiently small constant depending only on $K$ and on the implied constant in $w\ll T^2$. Then $0\le\mathcal J-\mathcal J^{\rm mid}\ll_{K}T^{-\alpha\eta}$.
\end{proposition}

\begin{proof}
We prove the two assertions in turn. The probability bound is obtained by averaging along a polynomial curve in $G$, and its proof has four steps: we construct the curve, establish two properties of polynomial norms, prove a covering lemma for chains of sublattices, and finally average over $g$. Throughout, $N_0=9\nK$ is the real dimension of $\Herm_3(\Finf)$.

First, we construct a polynomial curve $h(t)$ in $G$, with $h(0)=1$, such that for every place-full lattice $M$ of the form $M_g$ and every nonzero proper sublattice $V\subset M$, the wedge of a basis of $V$ has nonconstant orbit under $h(t)$. For each archimedean place $v$, each ordered pair $a\ne b$ in $\{1,2,3\}$ and each element $u$ of a fixed real basis of $F_v$ (which has $2[K_v:\mathbb R]$ elements), take the elementary matrix $1+t_iuE_{ab}$ in the factor $\mathrm{SL}_3(F_v)$; there are $12\nK$ of them, and we let $h$ be their product in a fixed order, with separate variables $t_0,\dots,t_{12\nK-1}$. Each factor acts on $\Herm_3(\Finf)$ by a matrix whose entries are polynomials of degree at most two in its variable, so in exterior degree $j\le N_0-1$ each variable has degree at most $2N_0-2$ in the matrix of the action. Substitute $t_i=t^{(2N_0-1)^i}$; distinct monomials remain distinct, by uniqueness of expansions in base $2N_0-1$. Hence if the orbit of a vector $\omega\in\wedge^j\Herm_3(\Finf)$ under $h(t)$ is constant, then every nonconstant monomial of the multivariable orbit vanishes; in particular so do the monomials in a single variable $t_i$, which are the nonconstant coefficients of the orbit of $\omega$ under the $i$th factor alone. Thus $\omega$ is fixed by each one-variable factor separately. If $\omega$ is the wedge of a basis of a real subspace $W$, it follows that $W$ is invariant under each one-parameter group $1+t_iuE_{ab}$, and so under the infinitesimal operations $X\mapsto\bar u E_{ba}X+uXE_{ab}$ in each factor.

We show that the only real subspaces invariant under all these operations are the sums $\bigoplus_{v\in S}\Herm_3(F_v)$ over sets $S$ of places. The operations attached to $v$ act only on the component at $v$, so the representation is the direct sum over $v$ of the representations $\Herm_3(F_v)$ of the Lie algebras $\mathfrak{sl}_3(F_v)$; these are pairwise nonisomorphic as representations of the sum of the Lie algebras, because different summands act on different components. It therefore suffices to show that each $\Herm_3(F_v)$ is irreducible under the operations at $v$. After complexification, $F_v\otimes_{\mathbb R}\mathbb C\simeq\mathbb C^{2[K_v:\mathbb R]}$, and $\Herm_3(F_v)\otimes_{\mathbb R}\mathbb C$ becomes a sum of $[K_v:\mathbb R]$ copies of $\mathrm M_3(\mathbb C)$, permuted transitively by complex conjugation (if $K_v=\mathbb C$, the two copies are exchanged); on each copy the complex spans of the operations attached to the real basis elements $u$ include independent left and right multiplication by every off-diagonal matrix unit. Their products include the diagonal matrix units as well, and multiplying a nonzero matrix on both sides by matrix units generates every matrix unit; so each copy is irreducible. An invariant real subspace $W$ has a complexification that is invariant and stable under complex conjugation; it is therefore $0$ or everything, and so is $W$. This proves the claim. Now let $V$ be a nonzero proper sublattice of a place-full lattice $M$, with real span $W$. If $W=\bigoplus_{v\in S}\Herm_3(F_v)$ with $S$ nonempty and proper, then a nonzero vector of $V$ would vanish at the places outside $S$, contradicting place-fullness; and $S$ cannot be the set of all places, because $V$ has rank less than $N_0$. Hence the wedge of $V$ has nonconstant orbit, with exterior orbit coordinates of degree at most some fixed $b\ge1$ depending only on $\nK$.

Next, fix a place-full unimodular lattice $M$ of the form $M_g$. Call a sublattice primitive if it is the intersection of $M$ with its real span. For each nonzero proper primitive sublattice $V$, let $\psi_V(t)$ be the Euclidean norm of the transformed wedge of a basis of $V$; we order these sublattices by inclusion. On any bounded interval only finitely many $V$ have $\inf\psi_V\le1$, since the exterior inverses are bounded there and the original exterior lattices are discrete. On $I=[0,N]$ with $N$ sufficiently large in terms of $M$, every $V$ has $\sup_I\psi_V\ge1$: only finitely many fail this at $0$, and each of those has an unbounded polynomial coordinate by construction.

We need two properties of such polynomial norms. For any interval $J$ and any such polynomial norm $\psi$, we have
\begin{equation*}
|\{t\in J:\psi(t)<s\}|\le C_b(s/\sup_J\psi)^{1/b}|J|,
 \qquad \sup_{J'}\psi\ge c_b\sup_J\psi
\end{equation*}
on either half $J'$ of $J$, for some $0<c_b<1$. Indeed, in a sublevel set of length $l>0$ one can pick $b+1$ points separated by $l/(3(b+1))$, by successively deleting neighborhoods. Lagrange interpolation of the vector polynomial at these points gives $\sup_J\psi\le(b+1)(3(b+1)|J|/l)^bs$. Interpolation at equally spaced points on a half gives the second assertion.

We now prove a covering statement by induction on $d$. Consider a subposet of chain length at most $d$ all of whose members satisfy $\sup_I\psi_V\ge\rho$, where $0<\rho\le1$. We claim that outside a set of length $\le C_d(s/\rho)^{1/b}|I|$ there is a chain on which all values lie in $[s,1]$ and such that every additional member comparable with the entire chain has value $\ge s$. The empty poset is immediate, and the case $s\ge\rho$ is trivial with a constant $\ge1$. Otherwise, take the maximal dyadic subintervals $J\subset I$ on which some $\sup_J\psi_V<\rho$. They have disjoint interiors and, by continuity, they cover every point with a value $<s$, up to endpoints. Elsewhere the empty chain works. For each such $J$ choose one witnessing $V$. On the parent interval all suprema are $\ge\rho$, hence on $J$ all are $\ge c_b\rho$. Discard the set where $\psi_V<s$ by the displayed estimate, and apply the induction hypothesis on $J$, at threshold $c_b\rho$, to the members other than $V$ that are comparable with $V$; these form a poset of chain length at most $d-1$. Adjoin $V$ to the resulting chain. Summing over the disjoint intervals gives the claim, with a constant depending only on $b,d$.

We apply this with $d=N_0-1$ and $\rho=1$ to all proper nonzero primitive sublattices. At a good point, adjoin $0$ and $M$ to the chain, with wedge norm one. Suppose that a transformed lattice vector has Euclidean length $<s$. Let $V$ be the last chain member before the first one whose span contains that vector (using the corresponding original vector before transformation), and saturate $V$ plus that vector in $M$. The resulting sublattice lies between these two chain members, and its transformed wedge norm is at most $\psi_V$ times the length of the vector, hence $<s$. This is impossible, whether the new sublattice is an endpoint or an additional comparable member. Thus, for each $M$ and every sufficiently large $N$, the fraction of bad times, at which $M$ has a nonzero vector of Euclidean length $<s$, is $O_{\nK}(s^{1/b})$.

Finally, we average over $g$. The lattice $M_g$ has covolume one, and for $M=M_g$ the transformed lattice is $M_{gh(t)}$. By right invariance of the Haar probability, the integral over $g$ of the time-averaged indicator equals the desired probability. Since this time average lies between zero and one, reverse Fatou as $N\to\infty$ through integers proves $\Pr(\lambda_1(M_g)<s)\ll s^{1/(b\nK)}$, since a vector of size $<s$ has Euclidean length $<s^{1/\nK}$. This is the bound with $\alpha=1/(b\nK)$, which depends only on $\nK$.

We turn to the second assertion, which removes the two ends of the thin range. Write $j_g$ for the rank of $\operatorname{span}_{K_\infty}(M_g\cap B_L)$. If $j_g<3$ there is nothing to count. If $j_g=3$, there is at most one span, and the short-vector probability just proved, at $s=T^{-\eta}$, bounds the contribution by $O(T^{-\alpha\eta})$. If $j_g=9$, then $\lambda_1(M_g)<T^{-\eta}$ and $\lambda_i(M_g)\le L$ for all $i$, so fact (i) of Section~\ref{subsec:thin-conventions} and unimodularity give $1\ll\lambda_1\lambda_2\cdots\lambda_9<T^{-\eta}L^8=T^{16\theta-\eta}$. Since $16\theta<\eta$, this case cannot occur for large $T$.

It remains to prove the lower cutoff: below it, no three-space is counted. We first show that determinant coefficients on triples of $M_g$ are integral up to a controlled factor. Let $A_1,\dots,A_4\in\mathcal H(P)$ and consider the coefficients of the quaternary cubic $\det(\sum_{i\le4}x_iA_i)$. By the local computation in the proof of Proposition~\ref{prop:aux62} (applied with four variables), these coefficients lie in the fractional ideal $\mathfrak J_M=(\fl\mathfrak a_P)^{-1}$. For the transported vectors $V_i=c_P\bar g^tA_ig$ we have $\det(\sum x_iV_i)=c_P^3\det(\sum x_iA_i)$. Hence every coefficient $\kappa$ of the transported cubic is $c_P^3$ times an element of $\mathfrak J_M$, and if $\kappa\ne0$, then
\begin{equation}\label{eq:aux47:detint}
\prod_{v\mid\infty}|\kappa|_v\ge c_P^{3\nK}\Nm\mathfrak J_M\gg_K\frac{\ell a_P}{\delta_F}\cdot\frac1{\ell a_P}=\frac1{\delta_F}\gg_KT^{-1},
\end{equation}
where we used \eqref{eq:thin:cP} and $\delta_F\asymp_Kw^{1/2}\ll T$. Now let $A$ be a shortest vector of $M_g$, of size $s$, and consider a counted triple spanning a three-space $W$. Write $B=\sum_ix_iA_i$ for the general element of the triple's span. By multilinearity, since $s\le L$, the coefficients involving $t$ in $\det(B+tA)$ are $O((sL^2)^{1/\nK})$ at every place. If one of them were nonzero, \eqref{eq:aux47:detint} would give $T^{-1}\ll sL^2$. Hence they all vanish when $s<c_2T^{-1}L^{-2}$. Undo the real congruence, so that $A$ and $W$ are defined over $F$ with its involution, and $\det(B+tA)$ is independent of $t$ for every $B$ in the $K$-space $W$. We show, according to the matrix rank of $A$ over $F$, that this is impossible.

Rank three is ruled out by the cubic coefficient $\det A$. Suppose that $A$ has rank two. Choosing a kernel vector and a complement, put $A$ in block form with an invertible two-by-two block $A'$ and zero last row and column. The $t^2$ coefficient forces the bottom-right entry of every $B\in W$ to vanish. The $t$ coefficient then says that the upper-right column $v(B)\in F^2$ satisfies $\bar v^t\operatorname{adj}(A')v=0$. Viewing $F^2$ as a $K$-vector space of dimension four, this is a nonsingular quadratic form over $K$: its polarized pairing is $\operatorname{Tr}_{F/K}$ of the invertible Hermitian pairing $\bar v_1^t\operatorname{adj}(A')v_2$, hence nondegenerate. A totally isotropic subspace has dimension at most two, since it is contained in its orthogonal complement. The $K$-linear map $B\mapsto v(B)$ on the three-dimensional space $W$ has totally isotropic image, so its kernel is nonzero: some nonzero $B\in W$ has $v(B)=0$. At this $B$ the determinant and all its derivatives along $W$ vanish, because the last diagonal entry is identically zero on $W$. This contradicts smoothness. Suppose finally that $A$ has rank one, and put $A$ on the first axis. By the $t$ coefficient, all complementary two-by-two blocks on $W$ are singular. They span at most one dimension over $K$: two nonproportional nonzero rank-one Hermitian blocks have distinct image lines (each is a $K$-multiple of $v\bar v^t$), and their sum is invertible, as one sees by using the two image vectors as a basis. A zero block throughout forces an identically zero determinant, and a fixed block times a linear form makes every determinant term divisible by that form. Such a cubic is not smooth, since over an algebraic closure the line meets the residual conic. Thus no span is counted below the cutoff. The only omitted range that may contribute is therefore $j_g=3$, with at most one span and the probability bound above.
\end{proof}

\subsection{Trace duals and binary blocks}\label{sec:aux46}

The analysis of the middle range passes through the trace dual of the lattice and the two-by-two blocks of forms supported on a plane. We record here the covolumes of the relevant sublattices of the dual and the integrality of the determinant on it. We then prove the main consequence for the thin range: if a smooth net of short forms is annihilated by two short dual vectors supported on a plane, then its determinant cubic has a small integral zero, which the arithmetic tests exclude. These formulas are used in Section~\ref{sec:aux56} and throughout Sections~\ref{sec:binary}--\ref{sec:aux82}.

We use the following terminology. A \emph{dyad} is a nonzero $K$-rational Hermitian tensor of matrix rank one; over $F$ it is $c\,v\bar v^t$ with $c\in K^\times$ and $v\in F^3$. For a lattice $\Lambda$ (for example $M$, $N$, or a projected lattice) and an $F$-line $D$, the dyads of $\Lambda$ supported on $D$, together with zero, form an $\OK$-module $\Lambda_D$ of rank at most one, saturated in $\Lambda$; we call it the \emph{dyad module} of $\Lambda$ on $D$, and its covolume (in its real span $K_\infty\Lambda_D$) its \emph{size}. By fact (iv) of Section~\ref{subsec:thin-conventions}, a shortest element of a dyad module of size $\mathcal A$ has size $\asymp_K\mathcal A$. Ranks and support lines on a real translate are understood through the transported $K$-structure.

\begin{proposition}\label{prop:aux46}
Let $F$, $\fm$, $\fl$, $w$, $m$, $\ell$, $\delta_F$ and $\fb$ be as in Section~\ref{subsec:thin-conventions}. Let $M$ be the Hermitian form lattice of Section~\ref{sec:aux27} attached to a projective $\OF$-module $P\subset F^3$ of rank three, normalized to covolume one and transformed by an arbitrary element of $\mathrm{SL}_3(\Finf)$; $K$-rational subspaces are transported together with the lattice. Let $N$ be the dual lattice under the real pairing $\langle X,Y\rangle=\operatorname{Tr}_{K_\infty/\mathbb R}\operatorname{tr}(XY)$. We use adapted orthonormal frames at each archimedean place, chosen independently at the two places of $F$ above a split place of $K$, and the contragredient action on the dual. A subset of $\Herm_3(\Finf)$ annihilates a set of vectors if $\operatorname{tr}(XY)=0$ in $K_\infty$ for all pairs.

For an $F$-plane $V$ in the paired vector space, let $N_V$ be the dual sublattice supported on $V$, that is, the elements whose only nonzero entries form the two-by-two $V$-block in an adapted basis. If $\mathcal A_*$ is the size of the primal dyad module $M_{V^\perp}$ supported on the annihilator line of $V$, then $\operatorname{covol}N_V\asymp_Km\mathcal A_*^2/\sqrt w$. For an $F$-line $D_1$ whose dual dyad module $N_{D_1}$ has size $\mathcal S$, let $\mathcal X$ be the projection, away from $K_\infty N_{D_1}$, of the sublattice of $N$ whose complementary two-by-two block vanishes; we call $\mathcal X$ the cross lattice of $D_1$. Then $\operatorname{covol}\mathcal X\asymp_K\sqrt w\,\mathcal S/m$. There is a real number $c_0>0$ with $c_0^{3\nK}\asymp_Km/\sqrt w$, and there are fractional ideals $\mathfrak J_N$, $\mathfrak J_\nabla$ of $K$ with $\Nm\mathfrak J_N\gg_K1/m$ and $\Nm\mathfrak J_\nabla\ll_Km$, such that the following holds: every coefficient of the transported cubic $\det(\sum_ix_iJ_i)$, for $J_1,\dots,J_4\in N$, lies in $c_0^3\mathfrak J_N$, and for $J\in N$ the trace gradient $\operatorname{adj}(J)$ of the determinant at $J$ lies in $c_0^3\mathfrak J_\nabla^{-1}M$; in particular a nonzero coefficient $\kappa$ satisfies $\prod_v|\kappa|_v\gg_K1/\sqrt w$, and $\|\operatorname{adj}(J)_v\|\ll\|J_v\|^2$ at every place.

Let $M_1,M_2,M_3\in M$ be $K$-linearly independent of sizes at most $D_0$. Suppose that their determinant cubic $\det(\sum x_iM_i)$ is smooth, and that two $K$-linearly independent vectors of $N_V$ of sizes at most $B_1$ annihilate all three slices. Then the cubic has a zero $\zeta\in\mathbb P^2(K)$, in the coordinates $x_1,x_2,x_3$, with
\begin{equation*}
h_{\rm int}(\zeta)\ll_K m\sqrt w\,D_0^2B_1^2+wD_0^5B_1^2.
\end{equation*}
No restriction on the discriminant of the binary pencil is needed.

In particular, consider a passing lift as in Section~\ref{sec:aux1} of a curve $E$ on the shell $T/2\le H(E)^{1/12}<T$, with $w\ll T^2$, $m\le T^\tau$ and $0<\tau\le1/2000$, let $\fn=\fl\fr^2$ be its assigned denominator ideal, and let $M_i=c_P\bar g^tA_ig$ with $A_i\in\mathcal H(P)$. Suppose that $E$ admits no smooth ternary cubic form $f$ over $K$ without a $K$-rational flex, whose plane cubic has Jacobian $E$, with $c(f)\le CT^{1.03}$ and with a zero $\zeta$ satisfying $h_{\rm int}(\zeta)\le CT^{9/4}$ in the same coordinates, where $C$ is a sufficiently large constant depending only on $K$. Then, in any allowed paired normalization and $K$-basis of the first space with slice sizes $\le D_0$, $D_0=T^{1/100}$, there is no pair as above with $B_1=T^{1/12}$.
\end{proposition}

\begin{proof}
The proof has three parts. First we normalize $M$ and $N$ and compute the covolumes of $N_V$ and $\mathcal X$. Next we prove the integrality of the cubic and the bound for its gradient. Finally we construct the small zero and specialize to passing lifts.

We begin with the metrics. At a place $v$ where $F_v$ is a field we use the unitary metric, and at a split place the separate orthogonal (or unitary, if $K_v=\mathbb C$) metrics at the two factors; in each case these are equivalent to the fixed norms in the upper-entry and diagonal coordinates. The trace pairing differs from Euclidean duality by bounded invertible changes of coordinates at each place.

We view $P$ in real vector coordinates in which it has additive covolume $\delta_F^3$: its original covolume is $\delta_F^3a_P$, so we apply a real scalar of absolute determinant $a_P^{-1}$ on $\Finf^3$ and include the change of real metric. In these coordinates the primal lattice is the raw form lattice times $c_0^{-1}$, and the dual is the raw tensor lattice times $c_0$, where $c_0$ is the real number with
\begin{equation*}
c_0^{3\nK}\asymp_K\delta_F/\ell\asymp_Km/\sqrt w.
\end{equation*}
Indeed, by Section~\ref{sec:aux27}, passing to the new vector coordinates changes the unscaled form covolume by $a_P^3$, and the raw form lattice then has covolume $\asymp_K(\delta_F/\ell)^3$, while a real scalar $c$ multiplies the covolume of a lattice of rank $9\nK$ by $c^{9\nK}$. By trace duality, the raw dual tensor lattice in local vector bases has diagonal entries in the inverse different $\mathfrak D_K^{-1}$ of $K$ and off-diagonal entries in the $\OF$-ideal
\begin{equation*}
\mathfrak j=\mathfrak D_F^{-1}\fb^{-1},
\end{equation*}
where $\mathfrak D_F$ is the absolute different of $F$. To see this, note that for Hermitian $X,Y$ we have $\operatorname{tr}(XY)=\sum_ix_{ii}y_{ii}+\sum_{i<j}\operatorname{Tr}_{F/K}(x_{ij}y_{ji})$, so that $\operatorname{Tr}_{K/\mathbb Q}\operatorname{tr}(XY)$ is integral for all $X$ in the raw form lattice exactly when $y_{ii}\in\mathfrak D_K^{-1}$ and $y_{ji}$ lies in the trace dual of $\fb$ for $\operatorname{Tr}_{F/\mathbb Q}$, which is $\mathfrak D_F^{-1}\fb^{-1}$. Since $\Nm_{F/\mathbb Q}\mathfrak D_F=|D_F|=4^{\nK}\delta_F^2$ and $\Nm_{F/\mathbb Q}\fb=1/\ell$,
\begin{equation*}
\Nm_{F/\mathbb Q}\mathfrak j=\frac{\ell}{|D_F|}\asymp_K\frac{\ell}{w}=\frac1m.
\end{equation*}

Since $P$ need not be free, we measure its submodules by metric heights. For a saturated $\OF$-submodule $L\subset P$ of rank $j$, put $h_L=\operatorname{covol}(L)/\delta_F^j$ in its real span, using orthogonal or unitary coordinates at each place of $F$, and use the orthogonal projection metric on quotients. For $L\subset P$ the base-times-height volume formula gives $h_Lh_{P/L}=1$. If, in a $F$-basis of the span, the finite coordinate module has determinant ideal of absolute norm $a_L$, then $h_L$ is $a_L$ times the product over the archimedean places $\omega$ of $F$ of $|\det|_\omega$, the real basis determinant in orthonormal coordinates with its normalized absolute value. This follows by comparing indices at each prime, diagonalizing the coordinate lattice over each local discrete valuation ring as in Section~\ref{sec:aux27}. In particular, the dual of a quotient line has height reciprocal to that of the quotient. The splittings needed at finite primes exist because the submodule is saturated, so that the quotient is locally free.

For a line $L$ of height $h_L$, the dyad module of the raw form lattice on $L$ has size $\asymp_Kh_L$. Indeed, write $L=\fa x$ with a fractional $\OF$-ideal $\fa$ and $x\in F^3$, so that $h_L=\Nm_{F/\mathbb Q}(\fa)\mathcal N_F(x)$, where $\mathcal N_F(x)$ is the product over the archimedean places $\omega$ of $F$ of $\|x_\omega\|^{[F_\omega:\mathbb R]}$. The dyads on $L$ are the $\lambda x\bar x^t$ with $\lambda\in K$. In a local basis of $P$ beginning with a local generator $a_\fp x$ of $L$, the dyads of the raw lattice on $L$ are the $\mu\,(a_\fp x)\overline{(a_\fp x)}^t$ with $\mu\in\mathcal O_\fp$ (the diagonal step is one); hence $\lambda x\bar x^t$ lies in the raw lattice exactly when $\lambda$ lies in the fractional ideal $\Nm_{F/K}(\fa)$ of $K$, whose absolute norm is $\Nm_{F/\mathbb Q}(\fa)$. At a place $v$ of $K$, the norm of $x_v\bar x_v^t$ is comparable to the product of the norms of the components of $x$ at the places of $F$ above $v$, so $\mathcal N(x\bar x^t)\asymp\mathcal N_F(x)$. The size of the dyad module is therefore $|D_K|^{1/2}\Nm_{F/\mathbb Q}(\fa)\mathcal N(x\bar x^t)\asymp_Kh_L$. The same computation on a covector line uses the dual module. After the scalings by $c_0^{\mp1}$, a dyad module of rank one acquires the factor $c_0^{\mp\nK}$. Consequently, writing $\hat c_0=c_0^{\nK}$,
\begin{equation*}
h_{P\cap V}\asymp_K\hat c_0\mathcal A_*,\qquad h_{P\cap D_1}\asymp_K\mathcal S/\hat c_0,
\end{equation*}
where for the first relation we use that the annihilator line of $V$ is the dual of the quotient $P/(P\cap V)$, whose height is $1/h_{P\cap V}$. A binary tensor block has raw covolume $\asymp_K\delta_F\Nm\mathfrak j$ in a free unit frame (two diagonal entries in $\mathfrak D_K^{-1}$ and one off-diagonal entry in $\mathfrak j$), and it acquires the square of the plane height: under diagonal changes, each coordinate norm occurs once on the diagonal and once off it. This computation applies at finite places by diagonal reduction, and at infinity by orthogonal or unitary reduction. The block lattice has rank $4\nK$, so the scaling by $c_0$ contributes $\hat c_0^4$. Thus
\begin{equation*}
\operatorname{covol}N_V\asymp_K\hat c_0^4\frac{\sqrt w}m(\hat c_0\mathcal A_*)^2=\hat c_0^6\frac{\sqrt w}m\mathcal A_*^2\asymp_K\frac{m\mathcal A_*^2}{\sqrt w}.
\end{equation*}

For the cross lattice $\mathcal X$, the two off-diagonal entries in the row of $D_1$ give raw covolume $\asymp_K(\delta_F\Nm\mathfrak j)^2$. The line determinant enters twice and the complementary quotient determinant once, because the block is the tensor product of the line with the conjugate quotient. Equivalently, use a local basis starting with the line and record the two multipliers of the entries in positions $(1,2),(1,3)$; changing the lift by the first vector affects only the removed diagonal. Thus
\begin{equation*}
\operatorname{covol}\mathcal X\asymp_K\hat c_0^4\frac w{m^2}\Big(\frac{\mathcal S}{\hat c_0}\Big)^2\frac{\hat c_0}{\mathcal S}\asymp_K\frac{\sqrt w\,\mathcal S}m.
\end{equation*}
All these quotient descriptions give the full indicated lattices: locally the omitted entries may be set equal to zero, and, since a finite index decomposes into primes, equality of full lattices can be tested after localization.

We turn to the integral cubic. Normalize valuations on $F_\fp$ to extend $v_\fp$. In local module bases at a prime $\fp$, the off-diagonal ideal $\mathfrak j=\mathfrak D_{F/K}^{-1}\mathfrak D_K^{-1}\mathfrak P_\fl$ has valuation $-v_\fp(\fm)/2$ at primes $\fp\nmid2\mathfrak D_K$; indeed the relative different $\mathfrak D_{F/K}$ has valuation $1/2$ at the primes dividing $\fk=\fm\fl$ away from $2$ and $0$ at the other primes away from $2$, while $\mathfrak P_\fl$ has valuation $1/2$ at the primes dividing $\fl$, so the contributions at $\fl$ cancel. At the finitely many primes dividing $2\mathfrak D_K$ the valuations of $\mathfrak j$ and of $\mathfrak D_K^{-1}$ are bounded below by a constant depending only on $K$, since $\mathfrak D_{F/K}$ divides $2\OF$ times the ramified part of $(\theta')$ for a local generator $\theta'$ of the square class with $v_\fp(\theta'^2)\le1$. Every term of the raw dual determinant is a product of three entries, so at a prime dividing $\fm$ but not $2\mathfrak D_K$ its valuation is at least $-3/2$, and since the summed coefficients lie in $K_\fp$ they have valuation at least $-1$; at the other primes outside $2\mathfrak D_K$ they are integral. In the ambient paired coordinates one also divides by a local generator of $\mathfrak a_P$, since passing from local vector bases to those coordinates multiplies a tensor determinant by the norm of the local basis determinant; this is compensated by normalizing the vector covolume to $\delta_F^3$. Hence all coefficients of the raw dual determinant, in four variables, lie in a fractional ideal $\mathfrak J_N$ with $\mathfrak J_N^{-1}\mid\fm\mathfrak d_0$ for an integral ideal $\mathfrak d_0$ depending only on $K$, so $\Nm\mathfrak J_N\gg_K1/m$, and after the scaling by $c_0$ the transported coefficients lie in $c_0^3\mathfrak J_N$. A nonzero coefficient $\kappa$ therefore has $\prod_v|\kappa|_v\ge\hat c_0^3\Nm\mathfrak J_N\gg_K(m/\sqrt w)(1/m)=1/\sqrt w$. For the gradient, polarization gives $\operatorname{tr}(\operatorname{adj}(J)Y)=3\,d(J,J,Y)$, where $d$ is the symmetric trilinear form with $d(Y,Y,Y)=\det Y$; for raw $J,Y$ this lies in $\tfrac12\mathfrak J_N$. Since the primal raw lattice is the dual of the raw tensor lattice for $\operatorname{Tr}_{K/\mathbb Q}\operatorname{tr}$, it follows that $\lambda\operatorname{adj}(J)$ lies in the primal raw lattice for every $\lambda\in(\tfrac12\mathfrak J_N)^{-1}\mathfrak D_K^{-1}=:\mathfrak J_\nabla$; then $\Nm\mathfrak J_\nabla\ll_Km$. Restoring the scalings, $\operatorname{adj}(J)\in c_0^3\mathfrak J_\nabla^{-1}M$ for $J\in N$, and $\|\operatorname{adj}(J)_v\|\ll\|J_v\|^2$ by the cofactor formula.

We now construct the small zero. Saturate in $N$ the $\OK$-module generated by the two given vectors, obtaining a saturated $\OK$-module $Q\subset N_V$ of rank two. Its sizes $S=\lambda_1(Q)\le B=\lambda_2(Q)$ satisfy $B\le B_1$, and $\operatorname{covol}Q\asymp_KSB$ by fact (i). Choose $H_1\in Q$ of size $S$ and $H_2\in Q$ of size $B$, $K$-linearly independent. The slices annihilate $Q$: the trace pairing is $K$-bilinear and the slices are $K$-rational, so annihilating the two given vectors is the same as annihilating their $K$-span. Projecting the primal slices to forms on $V$, we obtain elements of the dual $N_V^\vee$ of $N_V$ that annihilate $Q$, namely elements of the lattice $\Lambda_2=N_V^\vee\cap Q^\perp$, an $\OK$-module of rank two. By fact (v),
\begin{equation*}
\operatorname{covol}\Lambda_2=\frac{\operatorname{covol}Q}{\operatorname{covol}N_V}\asymp_K\frac{SB}{\operatorname{covol}N_V};
\end{equation*}
the trace-pairing identification in adapted orthonormal frames has bounded distortion. The projected slices $\pi(M_1),\pi(M_2),\pi(M_3)$ span a $K$-space of dimension two. Otherwise the kernel $\{\mathbf x\in K^3:\sum_ix_i\pi(M_i)=0\}$ contains a projective line, on which the $V$-block of the net vanishes, so that the determinant vanishes on that line; this would contradict smoothness. Now $\wedge^2_{\OK}\Lambda_2=\fa\,\omega$ for a fractional ideal $\fa$ of $K$ and a generator $\omega$ of the $K_\infty$-line $\wedge^2_{K_\infty}(K_\infty\Lambda_2)$. Define $z\in K^3$ by $z_1\omega=\pi(M_2)\wedge\pi(M_3)$, $z_2\omega=\pi(M_3)\wedge\pi(M_1)$, $z_3\omega=\pi(M_1)\wedge\pi(M_2)$. Then $z\in\fa^3$, $z\ne0$, and $\sum_iz_i\pi(M_i)=0$ by the Cramer identity, so $z$ represents a point $\zeta$ of the kernel line, and hence a zero of the cubic. At each place, $|z_i|_v^{1/[K_v:\mathbb R]}\|\omega_v\|\le\|\pi(M_j)_v\|\|\pi(M_k)_v\|\ll D_0^{2/\nK}$, so that $\prod_v\max_i|z_i|_v\,\mathcal N(\omega)\ll D_0^2$. Since $\operatorname{covol}(\fa\omega)=|D_K|^{1/2}\Nm\fa\,\mathcal N(\omega)\asymp_K\operatorname{covol}\Lambda_2$ (compute in a local splitting $\Lambda_2\simeq\OK\oplus\fa$), Lemma~\ref{lem:thin-intzero} gives
\begin{equation}\label{eq:Q4:5}
h_{\rm int}(\zeta)\ll_K\frac{D_0^2}{\Nm\fa\,\mathcal N(\omega)}\asymp_K\frac{D_0^2}{\operatorname{covol}\Lambda_2}\asymp_KD_0^2\frac{m\mathcal A_*^2}{\sqrt w\,SB}.
\end{equation}

It remains to bound $\mathcal A_*$. Every $J\in Q$ is supported on the $V$-block, so its adjugate is the product of the two-by-two determinant $\det_V(J)$ of its block and the dyad $E_0=e_3\bar e_3^t$ on the annihilator line of $V$, where $e_3$ is a $K$-rational vector spanning that line. For $(x,y)\in K^2$ put $q(x,y)=\det_V(xH_1+yH_2)$, a binary quadratic form over $K$ (after transport, with coefficients $c_0^2$ times elements of $K$ at each place); thus $\operatorname{adj}(xH_1+yH_2)=q(x,y)E_0$. We write $q=q_{20}x^2+q_{11}xy+q_{02}y^2$. The three elements $\operatorname{adj}(H_1)$, $\operatorname{adj}(H_1+H_2)-\operatorname{adj}(H_1)-\operatorname{adj}(H_2)$ and $\operatorname{adj}(H_2)$ equal $q_{20}E_0$, $q_{11}E_0$ and $q_{02}E_0$, and by the gradient assertion they lie in $c_0^3\mathfrak J_\nabla^{-1}M\cap K_\infty E_0=c_0^3\mathfrak J_\nabla^{-1}M_{V^\perp}$, a rank-one $\OK$-module of covolume $\hat c_0^3\Nm\mathfrak J_\nabla^{-1}\mathcal A_*\gg_K\mathcal A_*/\sqrt w$. Hence, by the last fact of Section~\ref{subsec:thin-conventions}, if one of them is nonzero, its $\mathcal N$ is $\gg_K\mathcal A_*/\sqrt w$. On the other hand $\mathcal N(\operatorname{adj}(H_1))\ll\prod_v\|H_{1,v}\|^{2[K_v:\mathbb R]}\le S^2$, and similarly the other two have $\mathcal N\ll SB$ and $\ll B^2$, respectively (use bilinearity for the mixed term). The quadratic $q$ is not identically zero. Indeed, if $H_1$ has rank two then $q_{20}\ne0$; otherwise $H_1$ and $H_2$ are $K$-independent and $Q$ contains no element of rank two only if all of $K H_1+KH_2$ has rank at most one, which is impossible: two $K$-independent rank-one Hermitian tensors over $F$ cannot have the same supporting line, and if the lines are distinct, their sum has rank two, as one sees in a basis of the two lines. If $q_{20}$ or $q_{11}$ is nonzero, then $\mathcal A_*\ll_K\sqrt wSB$, and substitution in \eqref{eq:Q4:5} gives the first term of the claimed bound, since $SB\le B_1^2$.

In the remaining case $q_{20}=q_{11}=0$ and $q_{02}\ne0$. Then $H_1$ is a dyad on a line $D_1\subset V$, and $Q\cap K_\infty H_1=N\cap K_\infty H_1=N_{D_1}$ by saturation, of size $\mathcal S\asymp_KS$ (its shortest vector is a shortest vector of $Q$). In a basis of $V$ starting with $D_1$, the only nonzero entry of $H_1$ is its first diagonal entry, and the mixed cofactor vanishes exactly when the second diagonal entry of $H_2$ is zero. Hence $H_2$ is a pure cross modulo the dyad: its complementary two-by-two block, that of $D_1$, vanishes. Let $\pi_\times$ denote the projection of the sublattice of $N$ with vanishing complementary block onto the cross lattice $\mathcal X$ of $D_1$. Its restriction to $Q$ has kernel $N_{D_1}$, so $\pi_\times(Q)$ is an $\OK$-module of rank one with
\begin{equation*}
\operatorname{covol}\pi_\times(Q)\asymp_K\frac{\operatorname{covol}Q}{\operatorname{covol}N_{D_1}}\asymp_K\frac{SB}{S}=B
\end{equation*}
by fact (v), the projection metric and the adapted metric differing by bounded factors. It is saturated in $\mathcal X$: an element of $\mathcal X$ in $K_\infty\pi_\times(Q)$ lifts to an element of $N$ in $K_\infty Q$, which lies in $Q$ by saturation.

Every primal slice annihilates $N_{D_1}$, so its first diagonal entry vanishes, and its first cross (the entries in positions $(1,2),(1,3)$) lies in the dual $\mathcal X^\vee$ and annihilates $\pi_\times(Q)$. The cross map on the three slices is injective. Otherwise, at a nonzero kernel vector the first row and column vanish, and the cofactor matrix is supported on the first diagonal entry and annihilates the whole net; the determinant and all its derivatives would then vanish there. Thus the three crosses span an $\OK$-module of rank three in the lattice $\mathcal X^\vee\cap\pi_\times(Q)^\perp$, which has rank three and, by fact (v), covolume $\operatorname{covol}\pi_\times(Q)/\operatorname{covol}\mathcal X$. The $\OK$-module spanned by the three crosses has covolume $\ll_KD_0^3$, and it is a sublattice of full rank, so by the covolume formula for $\mathcal X$,
\begin{equation*}
D_0^3\gg_K\frac{B}{\operatorname{covol}\mathcal X}\asymp_K\frac{mB}{\sqrt w\,S}.
\end{equation*}
The coefficient $q_{02}$ gives $\mathcal A_*\ll_K\sqrt wB^2$. The right-hand side of \eqref{eq:Q4:5} is then $\ll_KD_0^2m\sqrt wB^2(B/S)\ll_KwD_0^5B^2$. This gives the claimed bound also when the pencil has a double root.

Finally, we specialize to passing lifts. Let $C_0(\mathbf x)=\det(\sum_ix_iA_i)$, a ternary cubic form over $K$, so that $\det(\sum_ix_iM_i)=c_P^3C_0(\mathbf x)$. We claim that the coefficients of $C_0$ lie in $\fr(\fl\mathfrak a_P)^{-1}$. At a prime $\fp\nmid\fr$ this is the local computation in the proof of Proposition~\ref{prop:aux62}. At $\fp\mid\fr$, subtract the exact alternating chart of Section~\ref{sec:aux1}, whose determinant is identically zero, extract $\pi_\fp^{v_\fp(\fr)}$ from every term of the difference, and apply the same valuation bound after summation. By Section~\ref{sec:aux1}, the nonzero three-mark gives that $C_0$ is smooth, that its plane cubic has Jacobian $E$, and that it has no $K$-rational flex. Its coefficients are $O(D_0^{3/\nK})/c_P^3$ at every place, so by \eqref{eq:thin:cP} and the containment just proved,
\begin{equation*}
c(C_0)\le\Big(\frac{r}{\ell a_P}\Big)^{-1}\prod_v\max_\alpha|(C_0)_\alpha|_v\ll_K\frac{\ell a_P}r\cdot\frac{D_0^3\delta_F}{\ell a_P}=\frac{\delta_FD_0^3}r\ll_KT^{1.03},
\end{equation*}
since $\Nm\mathfrak c(C_0)\ge\Nm(\fr(\fl\mathfrak a_P)^{-1})=r/(\ell a_P)$, $\delta_F\ll_KT$ and $D_0=T^{1/100}$. For $D_0=T^{1/100}$ and $B_1=T^{1/12}$, the exponents of $T$ in the two terms of the zero bound just proved are
\begin{equation*}
1+\tau+2/100+1/6\qquad\text{and}\qquad 2+5/100+1/6,
\end{equation*}
both below $9/4$. This contradicts the hypothesis on the curve.
\end{proof}

\subsection{Weighted deletions in the middle range}\label{sec:aux56}

Finally, we remove from the middle range of Section~\ref{sec:aux47} a list of exceptional events. Let $A$ be the saturated $\OK$-submodule spanned by the short vectors, and $Q$ its annihilator in the trace dual. The exceptional events are those where the shortest vector is not very short, where the short vectors span a module of rank seven or eight, or where the first one or two $K$-minima of $A$ or $Q$ are large compared with the covolume of $A$. On their union, the count of three-spaces, weighted by $w^4$ and summed over all labels, saves a power of $T$ over the main term. The configurations that survive are those analyzed in Sections~\ref{sec:binary}--\ref{sec:aux82}. The result is applied in Section~\ref{sec:aux65}.

The labels are the data $(\fm,\fl,[k],\fr,U)$ of Proposition~\ref{prop:aux18}: coprime squarefree integral ideals $\fm,\fl$, a square class $[k]$ in the $\mathcal S_K$-torsor of square classes with ideal part $\fm\fl$ (Lemma~\ref{lem:K-quadratic}), an integral ideal $\fr$ coprime to $\fm$, and a dyadic real number $U$.

\begin{proposition}\label{prop:aux56}
Let $\fm,\fl$ be squarefree integral ideals with $\fm$ coprime to $\fl\fr$, let $[k]$ be a square class with ideal part $\fm\fl$ for which $F=K(\sqrt k)$ is a field, and put $w=\Nm(\fm\fl)$, $m=\Nm\fm$, where $T^{2-\theta}\le w\le C_0T^2/U^2$ and $m\le T^\theta$. Here $1\le\Nm\fr\le U<T^\theta$, with $U$ dyadic, $C_0>0$ is fixed, and $T\ge2$. Let $M$ be the random unimodular Hermitian lattice of Section~\ref{sec:aux47}, for any projective module $P$, and let $N$ be its trace dual. Put $D=\sqrt w$ and $W_0=(\log 2w)^{2\nK}$. Let $d,\nu>0$ be the level-one constants in the proof in Section~\ref{sec:aux33}. Take $0<\eta<\min(1/10,\nu/[100(d+1)])$, $b=\eta/12$ and $0<\theta<b/200$, and define sizes $L,t,R,\sigma$ by $L=T^{2\theta}$, $t=T^{-\eta}$, $R=T^{-b}$ and $\sigma=T^{-2\eta}=R^{24}$.

For $X=M,N$, let $\mathcal N_X(u)$ be the number of nonzero lattice vectors of size at most $u$, and $\mathcal N_X^{\ge2}(u)$ the number of those of matrix rank at least two. Then, uniformly in the labels and in $P$, $\mathbb E\mathcal N_X(1)\ll_K1$, $\mathbb E\mathcal N_X(CR)\ll_{K,C}R^9$, and $\mathbb E\mathcal N_X^{\ge2}(Cs)\ll_{K,C}s^6R^3$ for fixed $C>0$ and $0<s\le R$.

Let $W=\operatorname{span}_{K_\infty}(M\cap B_L)$, $j=\operatorname{rank}W$, $A=M\cap W$, $Q=N\cap W^{\perp}$, and $H_0=\operatorname{covol}A$. Fix $c_2>0$, and consider the domain $\mathcal D=\{4\le j\le8,\ c_2T^{-1}L^{-2}\le\lambda_1(M)<t\}$. On $\mathcal D$, let $\Xi$ be the number of distinct $K$-rational three-spaces, relative to the transported $K$-structure, that admit a $K$-linearly independent triple of vectors in $M\cap B_L$ with smooth determinant cubic, optionally subject to further measurable witness tests (in particular, no $K$-rational flex and no zero $\zeta$ with $h_{\rm int}(\zeta)\le T^{1/2}$ in that triple). Write $J_P(\mathcal E)=\mathbb E[\mathbf1_{\mathcal D\cap\mathcal E}\Xi]$ for an event $\mathcal E$. For $Y=A,Q$, write $S_Y,B_Y$ for the first and second $K$-minima of $Y$, when defined.

Let $\mathcal E$ be the union of the events $\lambda_1(M)\ge\sigma$ and $j=7,8$ with the following events, for either $Y=A,Q$:
 \begin{itemize}
 \item $\operatorname{rank}Y\ge2$ and $H_0\ge T^{-b/10}S_YB_Y$;
 \item a shortest vector of $Y$ has matrix rank at least two and $H_0\ge T^{-b/2}S_Y^2$;
 \item a shortest vector of $Y$ has matrix rank one and $H_0\ge T^{-1/4}S_Y$.
 \end{itemize}
Then $\sum w^4\sup_PJ_P(\mathcal E)\ll_KT^{10-b/8}$, the sum running over the labels. In particular, the difference between the weighted sums with $\sup_PJ_P(\mathcal D)$ and with $\sup_PJ_P(\mathcal D\setminus\mathcal E)$ lies between zero and $O_K(T^{10-b/8})$, regardless of the additional witness tests.
\end{proposition}

\begin{proof}
An estimate for probabilities alone does not suffice here, and neither does an uncut period comparison; we need the lattice bounds below. The proof has four parts. First we recall the geometry of $\OK$-lattices of bounded rank and apply it on $\mathcal D$. Second we bound the expected numbers of short lines and short dyads in $M$ and $N$, and the probabilities of degenerate binary blocks above a marked dyad. Third we prove the three expectation bounds of the statement. Finally we bound $J_P$ on each event in $\mathcal E$ and sum over the labels. All implied constants may depend on $K$.

The geometry of $\OK$-lattices of rank at most nine is summarized in facts (i)--(v) of Section~\ref{subsec:thin-conventions}: covolumes are comparable to products of the sizes $\lambda_i$, the sizes of the dual are comparable to the reversed reciprocals, and ball counts are comparable to $\prod_i\max(1,u/\mu_i)$. The trace identification is a fixed linear change at each place, uniformly in the finitely many real types of $F$.

We apply these facts on $\mathcal D$. The module $A$ is spanned by vectors of size at most $L$, so $\lambda_i(A)\le L$ for all $i\le j$, and $\lambda_1(A)=\lambda_1(M)<t$; hence $T^{-O(1)}\ll H_0\ll tL^{j-1}$, the lower bound by the cutoff. By fact (v), the projection away from $A$ has covolume $1/H_0$, and $\operatorname{covol}Q=H_0$. The $K$-minima of $A,Q$ lie between powers of $T$, up to constant factors: use the cutoff for the first minimum of $M$, the bound $\lambda_1(N)\gg\lambda_9(M)^{-1}$ together with $\lambda_9(M)\ll\lambda_1(M)^{-8}$, and the covolume products. Finally, by fact (ii), $A\cap B_L$ has $\ll L^j/H_0$ elements, so bounding by ordered triples in $A\cap B_L$ gives $\Xi\ll L^{3j}/H_0^3$.

Next we count short lines. For a projective $\OF$-module $P'$ of rank $n\in\{2,3\}$ (a column module), normalized to covolume $\delta_F^n$, vary it according to the determinant-one Haar probability measure. For a saturated line $I$, use the height $h=\operatorname{covol}(I)/\delta_F$ in its real span. We claim that the expected number of lines with $h\le Z$ is $O(W_0\delta_F^{1-n}Z^n)$. To prove this, choose one integral content ideal $\mathfrak a$ of $F$ per ideal class, and write $I=\mathfrak a^{-1}x$ with a generator $x\in\Finf^n$; the height is $\mathcal N_F(x)/\Nm_{F/\mathbb Q}\mathfrak a$, where $\mathcal N_F(x)$ is the product over the archimedean places $\omega$ of $F$ of $\|x_\omega\|^{[F_\omega:\mathbb R]}$. The generator is determined up to $\OF^\times$. The number of generators in a fundamental domain for the action of $\OF^\times$ bounds the number of lines. Using the logarithmic embedding of $\OF^\times/\mu_F$ in the hyperplane of trace zero, whose covolume (projected to all but one coordinate) is the regulator $R_F$, and integrating the radial variables $\log\|x_\omega\|^{[F_\omega:\mathbb R]}$ as in the computation of $c_K$ in Section~\ref{sec:family}, the domain $\{\mathcal N_F(x)\le Y\}$ has volume $O_{\nK}(R_FY^n/w_F)$, where $w_F=\#\mu_F$. The fixed-content first-column unfolding in the proof in Section~\ref{sec:aux42}, divided by its quotient volume, gives intensity $\delta_F^{-n}(\Nm_{F/\mathbb Q}\mathfrak a)^{-n}/\zeta_F(n)$ in normalized coordinates. At a specified real column, the stabilizer fiber is a row torus over the determinant-one quotient of the complementary module; projection kills the row, and the Haar probability of the lower block is unchanged since its determinant is one. The section for a specified column can take the other columns orthogonal to it in a corresponding determinant frame. Thus the determinant-normalized projected module has the Haar law of its own module, conditionally on a marked column, though not conditionally on that column being shortest. Summing the same generator intensity over all integral contents recovers the standard mean for nonzero vectors, Lebesgue volume divided by covolume, because the sum of $(\Nm_{F/\mathbb Q}\mathfrak a)^{-n}$ is $\zeta_F(n)$. Summing over the $h_F$ classes with $Y=Z\Nm_{F/\mathbb Q}\mathfrak a$, the expected number of lines with $h\le Z$ is
\begin{equation*}
\ll_{\nK}\frac{h_FR_F}{w_F}\cdot\frac{Z^n}{\delta_F^n\zeta_F(n)}\le\frac{h_FR_F}{w_F}\cdot\frac{Z^n}{\delta_F^n}.
\end{equation*}
By the analytic class number formula, $h_FR_F/w_F=|D_F|^{1/2}\operatorname{Res}_{s=1}\zeta_F(s)/(2^{r_1(F)}(2\pi)^{r_2(F)})\ll_{\nK}\delta_F\operatorname{Res}_{s=1}\zeta_F(s)$, and by Louboutin's upper bound for residues of Dedekind zeta functions \cite{Louboutin2001}, $\operatorname{Res}_{s=1}\zeta_F(s)\ll_{\nK}(\log|D_F|)^{2\nK-1}\ll_K W_0$, because $|D_F|\asymp_Kw$. This proves the line mean. (Any bound $\operatorname{Res}_{s=1}\zeta_F(s)\ll_\epsilon|D_F|^\epsilon$ would suffice below, since the factor $W_0$ is always absorbed by a power of $T$.)

We now bound the expected number of short dyads in $M$ and $N$. Put $q=\ell$ for $X=M$ and $q=m$ for $X=N$. In the normalized column-module model, both lattices have a real scalar $c$ with $\hat c^3\asymp_Kq/D$, integral raw diagonals (up to $\mathfrak D_K^{-1}$), and a raw off-diagonal ideal of absolute norm $\asymp_Kq^{-1}$. For $M$, by Section~\ref{sec:aux27}, this is the dual column module with ideal $\fb=\mathfrak P_\fl^{-1}$ and scalar with $\hat c^3\asymp_K\ell/\delta_F$. For $N$, by Proposition~\ref{prop:aux46}, it is the column module with the ideal $\mathfrak j=\mathfrak D_F^{-1}\fb^{-1}$ and scalar with $\hat c^3\asymp_K\delta_F/\ell$. Dual and conjugate changes of module preserve the appropriate Haar probabilities. On a saturated line of height $h$, the dyad module has size $\asymp_K\hat ch$, by the computation in the proof of Proposition~\ref{prop:aux46}. Every $K$-rational rank-one Hermitian form is a dyad on its image line. By fact (iv), the number of nonzero dyads of size at most $s$ on a line of height $h$ is $\ll(s/(\hat ch))\mathbf 1_{h\ll s/\hat c}$. Summing over the lines dyadically in $h$, with the line mean at $n=3$, gives the rank-one mean
\begin{equation*}
\ll\sum_{2^i\ll s/\hat c}\frac{s}{\hat c2^i}W_0\delta_F^{-2}2^{3i}\ll W_0\delta_F^{-2}\frac{s^3}{\hat c^3}\asymp_K\frac{W_0s^3}{qD}.
\end{equation*}

Next we bound the probability of degenerate binary blocks above a marked dyad. In the column fiber of a marked dyad module of size $\asymp S$, with a second vector of size $O(B)$, the probability that the complementary binary block has rank one is $O(W_0B^2S/q)$. Indeed, the marked line has height $h\asymp S/\hat c$, the projected rank-two module has height $1/h$, and after scaling the columns by the real factor $h^{1/(4\nK)}$ to normalize the height, a rank-one block of size $O(B)$ is a dyad whose line has normalized height $O(Bh^{1/2}/\hat c)$; we apply the line mean with $n=2$, obtaining $O(W_0\delta_F^{-1}B^2h/\hat c^2)=O(W_0B^2S/(\hat c^3\delta_F))=O(W_0B^2S/q)$. Suppose now that the binary block is zero and the cross is nonzero. The projected cross is a vector in the rank-two quotient module tensored with the conjugate line and twisted by the raw off-diagonal ideal (or with both line and quotient conjugated). Its covolume is $\asymp_K\hat c^4\delta_F^2h^2h^{-1}q^{-2}\asymp_KDS/q$, since in local splittings the line norm enters twice, the quotient height once, and the ideal norm twice; for the dual this agrees with Proposition~\ref{prop:aux46}. The row shear affects only the diagonal. The quotient block acts on this module with its determinant-one Haar law; twisting by an invertible ideal does not change the group, by local cancellation. The mean number of nonzero vectors of size at most $O(B)$ in the fiber is the volume of the ball, of dimension $4\nK$, divided by the covolume. This bounds the probability by $O(B^4q/(DS))$.

Before applying an absorption argument, we check that the unit count for a fixed field is integrable. By reduction theory for $\mathrm{SL}(P)$ (Lemma~\ref{lem:K-siegel}, applied over $F$), every $g$ lies in a Siegel set $\omega A_cK_\infty$ for one of finitely many cusps, where $\omega$ is compact and $A_c$ is the balanced torus over $F$ of diagonal matrices $\operatorname{diag}(\alpha_1,\alpha_2,\alpha_3)$ with real positive entries, the same at every archimedean place of $F$, with $\alpha_1\alpha_2\alpha_3=1$ and $\alpha_1\ll_F\alpha_2\ll_F\alpha_3$. Correspondingly the column module has a flag of saturated submodules whose successive quotient heights $a_i=\alpha_i^{2\nK}$ have product one and satisfy $a_1\ll_Fa_2\ll_Fa_3$; split the flag into fractional ideals by projectivity, as in Section~\ref{sec:aux42}. In orthogonal coordinates, the real transports of these ideals are triangular at each place. Count tensor coordinates from bottom right to top left, in decreasing order of the sum of the indices; the triangular off-diagonal factors only translate the coordinate being counted by earlier choices. The $(i,i)$ coordinate runs through a translate of a rank-one $\OK$-lattice of size $\asymp_F\hat ca_i$, and the $(i,j)$ coordinate through a translate of a rank-two $\OK$-lattice (a fractional $\OF$-ideal) of covolume $\asymp_F(a_ia_j)$ whose $\mathbb Z$-minima are all $\asymp_F(a_ia_j)^{1/(2\nK)}$ by Lemma~\ref{lem:K-minima} over $F$. Packing therefore bounds the unit count, including zero, by
\begin{equation*}
O_F\Big(\prod_i\max(1,a_i^{-1})\prod_{i<j}\max(1,(a_ia_j)^{-1})\Big)=O_F(1+a_1^{-2}+a_3^2),
\end{equation*}
using the product and approximate order of the $a_i$. The first quotient height $a_1$ is the height of a line in the column module, and the annihilator of the flag plane is a dual column line of height $1/a_3$. Applying the rank-three line mean to the module and to its dual gives $\Pr(a_1\le\epsilon)\ll_F\epsilon^3$ and $\Pr(a_3^{-1}\le\epsilon)\ll_F\epsilon^3$, and summing dyadically near zero shows that both inverse-square contributions are integrable.

We next describe the expected counting measure on vectors of matrix rank at least two. For each $X=M,N$ this measure is locally finite, by the finiteness just established and ball subdivision, and it is invariant under $\mathrm{SL}_3(\Finf)$. The determinant of a transported vector is $c^3$ times an element of $K$ at every place, so the determinant values form a countable subset of $K_\infty$, and they are constant under the group; the matrix rank is the same at every place. On the set of vectors of given rank and given determinant $\Delta\in K_\infty$, the group acts transitively, because it is a product over the places and at each place it acts transitively on each inertia component in the Hermitian case, and on each set of given determinant and rank in the split cases. This follows by congruence diagonalization or by separate row and column changes; determinants can be corrected on the radical in rank two, or by phases in the invertible Hermitian case. On such an orbit, the invariant measure is proportional to the smooth fiber density $dZ/d(\det Z)$ of the map $\det:\Herm_3(\Finf)\to K_\infty$, which is a submersion at points of rank at least two at every place. Indeed, the group preserves the determinant and the ambient volume, and the orbit maps are submersions: at an invertible Hermitian $X$ use $X^{-1}\dot X/2$ for a determinant-tangent $\dot X$, and at a rank-two diagonal $X$ allow every entry except the last diagonal one, correcting the trace with the last matrix index. Independent traceless row and column changes give the same claim in the split cases. Uniqueness of the invariant density also follows by convolution with a compact smooth bump on the group, which by submersivity makes the locally finite invariant measure locally smooth, and then by transitivity.

The density scales under the real dilations $Z\mapsto cZ$ with exponent $9\nK-3\nK=6\nK$, that is, by $\hat c^6$ when sizes are multiplied by $\hat c$. Its mass on the unit ball is bounded uniformly in the determinant value; since the unit ball lies in the product of the local unit balls, it suffices to prove this at one place, for the local fiber density. To see this, on the annulus $1/2\le\|Z_v\|\le1$ pivot on an entry bounded below in the split case, or on a diagonal entry after one of finitely many unitary changes in the Hermitian case (test the coordinate vectors and their pairwise sums with relative phases $1,i$). The bounded Schur complement leaves a fixed nondegenerate quadratic form in four binary variables times the pivot, where a binary variable is real if $K_v=\mathbb R$ and complex if $K_v=\mathbb C$. On a bounded box its fiber density is uniformly bounded. If $K_v=\mathbb C$ this is the fiber density of a nondegenerate complex quadratic form in four variables, which is bounded on bounded sets because the form has rank at least three. If $K_v=\mathbb R$ and the form is definite this follows by radial integration; otherwise, if the form has signature $(p,4-p)$ with $0<p<4$, integrate in the squared radii $x,y$ of the positive and negative parts, with $x-y$ fixed and weights $x^{p/2-1}y^{(4-p)/2-1}$, which are no worse than one integrable power $-1/2$. The rank restriction removes the singular points of the fiber. Smaller annuli are summed geometrically using the scaling exponent. Conversely, any such orbit meeting $B_u$ for $u\le v$ has scaled determinant at scale $v$ bounded at every place. A diagonal model at each place with first two entries $\pm1$ and the third determined by the determinant, with signs chosen according to the inertia where applicable, supplies a uniform patch in a fixed enlarged ball at scale one: vary the other coordinates in a fixed small box, and solve for the last diagonal entry using a leading minor bounded away from zero. This gives fiber mass $\gg v^6$ in $B_{C'v}$ for a constant $C'$ depending only on $\nK$. Comparing on each orbit, including rank two, proves $\mathbb E\mathcal N_X^{\ge2}(u)\ll(u/v)^6\mathbb E\mathcal N_X^{\ge2}(C'v)$ for $u\le v$.

We now prove the expectation bounds, beginning with an absorption argument. Put $\mathcal Z=1+\mathcal N_M(1)+\mathcal N_N(1)$. By lattice products and unimodularity, the two unit counts including zero are comparable. Let $0<u<1$. By fact (iii), on one side at most four sizes fall below a small constant: if $\lambda_5(M)$ is small, then $\lambda_5(N)\asymp\lambda_5(M)^{-1}$ is large. The ball-count product on that side loses at most a factor $u^{-4}$ in passing from size one to size $u$. Hence $\mathcal Z\mathbf1_{\mathcal Z>C_1u^{-4}}\ll u^{-4}(\mathcal N_M(u)+\mathcal N_N(u))$ for a large constant $C_1$; on this event zero can be removed from the count. Fiber scaling with $v=1$, subdivision and the rank-one intensity then give $\mathbb E[\mathcal Z\mathbf1_{\mathcal Z>C_1u^{-4}}]\ll u^2\mathbb E\mathcal Z+u^{-1}W_0/D$. Fixing $u$ sufficiently small and absorbing, using the finiteness already established, we obtain $\mathbb E\mathcal Z\ll1$. On $\lambda_1(M)<\sigma$, the elements of the rank-one module generated by a shortest vector give $\mathcal Z\gg\sigma^{-1}$. Choosing $u=C_2\sigma^{1/4}$ for a large constant $C_2$ bounds this part of $\mathbb E\mathcal Z$ by $O(R^{12}+R^{-6}W_0/D)=O(R^9)$, since $\sigma=R^{24}$ and $D\ge T^{1-\theta/2}$.

On the compact locus we transfer to ambient means, using the level-one Sobolev inequality from the proof in Section~\ref{sec:aux33}, with error $O(w^{-\nu})$ times the order-$d$ Sobolev norm weighted by $(1+\mathrm{ht})^d$. We use the smooth upper cutoff obtained by averaging $\mathbf1_{\lambda_1\ge2^{-\nK}\sigma}$ against a fixed probability bump on $\mathrm{SL}_9(K_\infty)$ supported on matrices whose norm and inverse norm are below two. It equals one above $\sigma$, is supported above $4^{-\nK}\sigma$, and has bounded derivatives, and the height there is $O(\sigma^{-9})$ by fact (i). For a tested three-space, prepend a shortest vector to a witnessing basis if it lies outside the space; otherwise use the shortest vector and two of its witnesses, and extend by a ball vector outside the space, which is possible since $j\ge4$. The resulting $K$-linearly independent four-frame, of sizes $t,L,L,L$, recovers the original space from either its first or its last three rows, so twice the frame count dominates $\Xi$. Majorize each ball $B_u$ smoothly by a function supported in $B_{2^{\nK}u}$. The ambient mean of $K$-linearly independent four-frames is its additive integral. Indeed, $\mathrm{SL}_9(K_\infty)$ acts transitively on $K_\infty$-independent four-frames, a four-frame of $K$-rational vectors is $K$-independent exactly when it is $K_\infty$-independent, the invariant measure of independent frames is therefore proportional to Lebesgue measure, and it is locally finite by the sixth-moment bound for the unit count in the proof in Section~\ref{sec:aux33}. The coefficient is one, by dilating the tests and using the lattice Riemann-sum limit; subdividing dilated balls into balls of unit diameter dominates by a constant times the fourth power of the unit count. The same argument applies to the mean over a single row, and on the dual via the inverse transpose (the trace identification is fixed). Packing on the cutoff gives $O(t^9L^{27}\sigma^{-36})$ four-frames and, by ball products, at most $O_C(\sigma^{-9})$ single-row vectors of sizes $O(CR)$ on either side. Right differentiation acts linearly on stripped vectors, also on the dual, and leaves these bounds unchanged. The two Sobolev errors are $O(w^{-\nu}t^9L^{27}\sigma^{-9d-36})$ and $O_C(w^{-\nu}\sigma^{-9d-9})$, respectively. They are absorbed into $O(t^9L^{27})$ and $O_C(R^9)$, since $2(9d+36)\eta+9b<\nu$ and $w\ge T^{2-\theta}$. Thus $J_P(\lambda_1(M)\ge\sigma)\ll t^9L^{27}$, and the restricted mean of $\mathcal N_X(CR)$ is $O_C(R^9)$. Adding the estimate on the deep locus obtained by absorption (with subdivision for each fixed $C$) completes the bound for $\mathcal N_X(CR)$. Fiber scaling at $v=R$, or at a fixed multiple of $R$, proves the claimed mean of $\mathcal N_X^{\ge2}$.

We now bound $J_P$ on the events in $\mathcal E$, beginning with the two-minimum events. Work at fixed $j$ and in dyadic bands $S_Y\asymp S$, $B_Y\asymp B$, with $S\le B$ up to constants. Here $S^2\ll SB\ll T^{b/10}tL^7$, hence $S\ll R$, and $\Xi\ll L^{24}T^{3b/10}(SB)^{-3}$. We bound the probability divided by $(SB)^3$, only when a smooth witness exists. If a shortest vector is not a dyad, the small-size estimate gives $O(R^3)$. Otherwise, mark the dyad module of a shortest vector; it is saturated in the ambient lattice by saturation of $Y$. Its intensity is $\ll W_0S^3/(qD)$. If $B>R$, the dyad alone gives the ratio $O(W_0/(DR^3))$. If $B\le R$, choose a shortest $K$-independent second vector; we distinguish three cases according to its complementary binary block. If the block is invertible, the $xy^2$ coefficient of the determinant pencil with the dyad is nonzero. The lattice determinant coefficients satisfy $\prod_v|\kappa|_v\gg1/D$ when nonzero, by Proposition~\ref{prop:aux46} for $N$ and by \eqref{eq:aux47:detint} for $M$, while the coefficient is $O((SB^2)^{1/\nK})$ at every place. Thus $DSB^2\gg1$. Using also the existence of a vector of rank at least two of size $O(B)$, the ratio is, up to powers of $W_0$, $\ll\min((DB^3)^{-1},R^3(B/S)^3)\ll\min(X^{-1},R^3X^3)\le R^{3/4}$, where $X=DB^3$. If the block has rank one, multiply the marked intensity by the corresponding fiber bound; the ratio is $\ll W_0^2S/(Dq^2B)$. If the block is zero, the bound for a nonzero cross gives $\ll W_0B/(D^2S)$. On the primal side $S\gg T^{-1}L^{-2}$ and $B\le R<1$, so this is $\ll W_0TL^2/D^2$.

On the dual side, the zero-block case needs one more argument. There the image of $Q$ in the cross lattice $\mathcal X$ of the line of the shortest vector is a saturated $\OK$-module of rank one and size $\asymp B$. Indeed, the kernel of the projection on $Q$ is the dyad module of the shortest vector, of size $\asymp S$; the covolume of $Q$ is $\asymp SB$ by fact (i); and saturation follows because any element of $\mathcal X$ in the $K_\infty$-span of the image lifts back into the same $K$-plane and lies in $Q$ by saturation. Adapted coordinates change lengths by bounded factors. All three primal slices have zero first diagonal entry, since they annihilate the dyad module, and their crosses belong to the dual $\mathcal X^\vee$ and annihilate the image of $Q$. The three crosses are $K$-independent: a kernel combination has zero first row and column, its cofactor is supported on the first diagonal entry, and so every derivative of the determinant on the net vanishes there, contradicting smoothness. By fact (v) and Proposition~\ref{prop:aux46}, the hyperplane lattice of their crosses has covolume comparable to $B/(DS/m)$. The covolume bound for the $\OK$-span of the three short primal crosses therefore gives $B/S\ll DL^3/m$, and the probability ratio is $\ll W_0L^3/(mD)$. Thus all ratios are $O(R^{3/4})$ up to powers of $W_0$. Restoring the multiplicity gives $O(T^{48\theta+3b/10-3b/4}\log^{O(1)}(2T))=O(T^{-b/5})$ after summing over all bands.

It remains to treat the single-minimum events, the ranks $j=7,8$ and the shallow locus, and then to sum over the labels. On the event where a shortest vector has rank at least two, $S_Y^2\le T^{b/2}tL^7\ll R^2$. In a band of shortest lengths, the product of the count bound and the small-ball probability is $O(L^{24}T^{3b/2}S^{-6}S^6R^3)$. On the event where a shortest vector is a dyad, the analogous product is $O(L^{24}T^{3/4}W_0/D)$. Summing over the logarithmically many bands gives $O(T^{-b/5})$ in both cases. For $j=8$ the dual $Q$ has rank one and $S_Q\asymp H_0=o(1)$, so a single-minimum event applies; for $j=7$, $S_QB_Q\asymp H_0$, so a two-minimum event applies. The shallow bound $t^9L^{27}$ is also $O(T^{-b/5})$.

Finally we sum over the labels. Fix $U$ and put $W_1=C_0T^2/U^2$. For fixed $\fm$, the sum of $(m\ell)^4$ over squarefree $\fl$ with $\ell=\Nm\fl\le W_1/m$ is $O_K(W_1^5/m)$, by the count of integral ideals of bounded norm (Lemma~\ref{lem:K-ideals}) and partial summation. There are $O_K(U)$ ideals $\fr$ with $\Nm\fr\le U$, and for each pair $\fm,\fl$ at most $\#\mathcal S_K$ square classes. Summing $1/m$ over the ideals $\fm$ with $m\le T^\theta$ costs $O_K(\log2T)$, and summing $U^{-9}$ over dyadic $U$ then bounds the total weight by $O_K(T^{10}\log^2(2T))$. This proves the claimed saving. The comparison of the weighted sums uses only the monotonicity and subadditivity of the separate suprema, not additivity.
\end{proof}

\section{The all-arithmetic comparison}\label{sec:aux65}

This section proves the comparison on which the upper bound rests. Section~\ref{sec:aux57} majorizes $P_X$, up to $o(T^{10})$, by a weighted count $\mathcal C$ of integral binary quartic forms over $K$ paired with Hermitian nets over the quadratic algebras that the forms determine. We realize this count as an integral, over product probabilities, of sums of lattice points in a Hermitian $\OK$-lattice $\Lambda$ of covolume one, and we split it according to the length of the shortest vector of $\Lambda$. On the thick part, effective equidistribution of periods bounds the count by the main term $6$; this bound keeps every local test at every prime of $K$, so it includes the curves that fail the arithmetic tests of Section~\ref{sec:aux57}, whose share is small when $Y$ is large. On the thin part we bound the number of contributing ordered frames in each $K$-rational three-space, which transfers the count to a weighted count $\mathfrak S_*$ of $K$-rational three-spaces. Proposition~\ref{prop:aux65} records the outcome: the upper bound in Theorem~\ref{thm:main} follows from a power saving for $\mathfrak S_*$. Section~\ref{sec:reduction} recasts this inequality as the reduction of the upper bound to a single remainder, and Sections~\ref{sec:binary}--\ref{sec:upper} prove the power saving.

Three features of the number-field setting shape the argument and recur below. First, the integers that index the quadratic fields over $\mathbb Q$ are replaced by the squarefree ideals and square classes of Section~\ref{sec:Kprelim}, and all sizes of such data are measured by absolute norms. Second, lengths in $\Kinf$-spaces are measured on the norm scale, that is, by the $\nK$th power of the Euclidean length, so that the successive minima and covolumes of $\OK$-lattices obey Minkowski's theorem with the same exponents as over $\mathbb Q$ (Lemma~\ref{lem:K-minima}). Third, the integral scalars form the infinite group $\OK^\times$; we fix the scalars of the Hermitian nets by a balanced normalization of the multiplier, and the remaining finite ambiguity is part of the component masses of Section~\ref{sec:aux40}. The power savings that come from boundary terms of lattice-point counts can be weaker by a factor depending on $\nK$; every small exponent fixed below is therefore allowed to depend on $K$.

\begin{proposition}\label{prop:aux65}
 Let $\mathcal C$ be the original full-height radial strip majorant of Section~\ref{sec:aux57} for marks of exact order six at $X=T^{12}$, with real radial parameters $\epsilon,z,R_0$ as in that section; it excludes quartics with a $K$-rational linear factor and curves with nontrivial $K$-rational two- or three-torsion. Let $N_X$, $s_i$ and $M_X$ be as in Section~\ref{sec:family}. Fix $Y$ sufficiently large, fix the small-prime volume approximations, and fix $\eta,\gamma>0$ sufficiently small for the thick comparison and for Section~\ref{sec:aux56}. Set $b_0=\eta/12$, fix $0<\theta_0<b_0/200$, then fix sufficiently small $\tau>0$ and $\alpha>0$, in that order, and put $\beta=\alpha/20$. All these choices may depend on $K$. Then the following hold.
 \begin{enumerate}[label=(\roman*)]
 \item There is a fixed nonzero shear-invariant polynomial $Q$ with integer coefficients, divisible by $a\Delta$ where $\Delta$ is the quartic discriminant, such that, up to $o(T^{10})$, the count $\mathcal C$ may be restricted as follows: $l\ge T^{-\beta}$ on real preimages; $\Nm(a)\ge T^{2-\alpha}$ with $a\notin K^{\times2}$; $H(E_f)^{1/12}\ge T^{1-\alpha}$; $Q\ne0$; $\Nm\mathfrak K\le T^\tau$, where $\mathfrak K=\prod_{\fp\in S}\fp^{1+v_\fp(a)+v_\fp(Q)}$ and $S=\{\fp:\Nm\fp\le Y\}\cup\{\fp:\Nm\fp>Y,\ \fp^2\mid a\ \text{or}\ \fp\mid(a,b)\}$; the first reduced projection ratio is $\le T^\alpha$; and the reduced first pseudo-basis contains no nonzero zero of sup size $\le T^{1/2}$.
 \item With the product probabilities and original weights defined in the proof, write $\mathcal R_*$ for the retained integral on the event $\mathcal D\setminus E$ of Section~\ref{sec:aux56}, with $\theta=\theta_0$ and with $c_2$ as in Section~\ref{sec:aux47}; it includes all retained arithmetic failures. The retained thick part, where $\lambda_1(\Lambda)\ge T^{-\eta}$, is at most $(6+O(\epsilon+Y^{-1}))c_KT^{10}+o(T^{10})$, and the failures of the arithmetic tests of Section~\ref{sec:aux57} contribute $O_h(T^{10}/Y)+o(T^{10})$ to it. The retained strict thin part is $\mathcal R_*+o(T^{10})$.
 \item Let $\mathfrak S_*$ be the sum of Section~\ref{sec:aux56} with weight $w^4$, the module supremum taken outside the expectation, the event $\mathcal D\setminus E$, and the same-triple smooth, flex-free and no-zero tests through sup size $T^{1/2}$. Then $0\le\mathcal R_*\ll T^{C_9(\tau+\alpha)}\mathfrak S_*$ for a constant $C_9$ depending only on $K$.
 \item Consequently $M_X/N_X\le12+O(\epsilon+Y^{-1})+\mathcal R_*/N_X+o(1)$, with all choices fixed in the height limit. In particular, a bound $\mathfrak S_*\ll T^{10-\delta_*}$ for some $\delta_*>0$ independent of the later choices of $\tau,\alpha$ suffices for the upper mean $12$.
 \end{enumerate}
\end{proposition}

The proof occupies the rest of the section and is completed after Proposition~\ref{res:R:proposition:7}. We first recall the majorant and set up the local weights. We then restrict the count so that the total level at the primes of $S$ has norm at most $T^\tau$, which is what equidistribution with a power-saving error requires. Next we write the count as an integral over product probabilities and bound its thick part. Finally we bound the multiplicity of ordered frames in the thin part and transfer that part to $\mathfrak S_*$.

\subsection{Notation and local weights}

Throughout, $X=T^{12}$, and $\mathcal E_K(X)$, $N_X$, $s_i$, $M_X$ and $P_X$ are as in Section~\ref{sec:family}. For a curve $E:y^2=x^3+Ax+B$ given by its $\fg$-minimal model we write $D=-4A^3-27B^2$ for its discriminant and $\mathfrak D_E=D\fg^{-12}$ for its minimal discriminant ideal. By Sections~\ref{sec:aux5} and~\ref{sec:aux6}, $N_X=c_KT^{10}+O(T^{10-\delta_K})$ with the constant $c_K$ of Section~\ref{sec:aux5}, $s_6=s_2s_3$, and $M_X=P_X+(6+o(1))N_X$. We bound $P_X$ through the radial majorant of Section~\ref{sec:aux57}, which we now recall.

We measure lengths on the norm scale. For $Z$ in a real vector space $V\otimes_{\mathbb Q}\mathbb R$ attached to a $K$-vector space $V$ with a fixed Euclidean structure, we call $\|Z\|^{\nK}$ the norm-length of $Z$, and for an $\OK$-lattice $\Gamma$ in such a space we write $\lambda_i(\Gamma)=\mu_i(\Gamma)^{\nK}$, where $\mu_1(\Gamma)\le\mu_2(\Gamma)\le\cdots$ are the $K$-minima of Lemma~\ref{lem:K-minima}. With this normalization, Lemma~\ref{lem:K-minima} gives $\prod_i\lambda_i(\Gamma)\asymp_{K}\operatorname{covol}(\Gamma)$ for an $\OK$-lattice of bounded rank, exactly as over $\mathbb Q$. A ball $B_L$ of norm-radius $L$ is the set of vectors of norm-length at most $L$. For $x$ in $\Kinf^m$ the sup size is $\max_{v,i}|x_{v,i}|_v^{\nK/d_v}$; for a balanced vector it is comparable to the norm of each nonzero coordinate.

Fix $0<\epsilon<1/4$ and $0<z<1/2$ with $z^2\le\epsilon$, then fix $R_0$ sufficiently large, and take
\begin{equation*}
h(l)=(1+2\epsilon)\,\varpi_K(R_0)^{-1}\mathbf1_{0<l\le R_0}+\mathbf1_{0<l<z}/2,
\end{equation*}
where $\varpi_K(R_0)$ is the normalizing constant of Section~\ref{sec:aux57}: the asymptotic mean number of primitive vectors of norm-length at most $R_0$ in a unimodular rank-two $\OK$-lattice, averaged over the Haar probability of the space of such lattices. (For $K=\mathbb Q$ one has $\varpi_{\mathbb Q}(R_0)=\pi R_0^2/\zeta(2)$.)

For a binary quartic $f=(a,b,c,d,e)$ in one of the lattices $V_\beta$ of Section~\ref{sec:aux40}, let $W_\infty$ be the average of $h(l(g))$, where $l(g)$ is the norm-length of $ge_1$, over the real section preimages $s\cdot g=f$ with $|\det g|_v=1$ at every archimedean place $v$ (Section~\ref{sec:aux40}), restricted to $a\ne0$ and $b/(4a)\in\mathcal P_K$ on the real soluble nonsingular height locus. Here $\mathcal P_K\subset\Kinf$ is a fixed fundamental parallelotope for the translation action of $\OK$; it replaces the strip $0\le b/(4a)<1$ of the rational case, because the integral upper shears $(x,y)\mapsto(x+jy,y)$ with $j\in\OK$ change $b$ by $4aj$. For each prime $\fp$ let $w_\fp$ be the integral, soluble, minimal quartic weight $1/m_{2,\fp}$ of Section~\ref{sec:aux40}, extended by zero off its locus. Let $\mathcal C$ be the sum of $W_\infty\prod_\fp w_\fp\,(s_3-1)/|E(K)[3]|$ over the integral quartics without a $K$-rational linear factor, omitting curves with nontrivial $K$-rational two- or three-torsion. By Section~\ref{sec:aux57}, $\mathcal C$ majorizes $P_X$ up to $o(T^{10})$, and each curve contributes $O(s_2s_3)$ to it. Moreover $\int W_\infty\le (1+O(\epsilon))\int w_\infty$ for the fundamental weight of Section~\ref{sec:aux40}. The invariants of $f$ are $I=-48A$ and $J=-1728B$.

Fix $Y\ge5$ so large that every prime of the following fixed finite sets has norm at most $Y$: the primes above $6$, the primes dividing the representatives $\fg_i$ and $\mathfrak c_i$ of the class group (Sections~\ref{sec:family} and~\ref{sec:Kprelim}), the primes at which a lattice $V_\beta$ differs from $\OK^5$, and the fixed exceptional primes introduced below. Write
\begin{equation*}
u=(3b^2-8ac)/(48a),\qquad t=(b^3-4abc+8a^2d)/(64a^2),\qquad B=at^2-u^3-Au.
\end{equation*}
These are elements of $K$; the last identity is the polynomial identity of Section~\ref{sec:aux1}.

Let $n_\fp=v_\fp(a)$, and define the branch $j_\fp=\max(0,-v_\fp(u))=2e_\fp+f_\fp$, where $f_\fp\in\{0,1\}$ and $j_\fp=0$ when $u=0$. Define the finite set of primes
\begin{equation}
S=\{\fp:\Nm\fp\le Y\}\cup\{\fp:\Nm\fp>Y,\ n_\fp\ge2\text{ or }\fp\mid(a,b)\}.\label{eq:R:1}
\end{equation}
For $\Nm\fp>Y$ with $n_\fp=1$, we have $j_\fp=1$ if $\fp\nmid b$ and $j_\fp=0$ otherwise, since $v_\fp(48)=0$. Thus \eqref{eq:R:1} depends only on $a$ and the branches. All these data are preserved by integral upper shears $b\mapsto b+4aj$, $j\in\OK$; in particular, the tests at the primes in \eqref{eq:R:1} can be kept while summing over $\mathcal P_K$.

We now fix local coordinates. For fixed $a\notin K^{\times2}$, let $F=K[\theta]$ with $\theta^2=a$, and let $V_a$ be the Hermitian tensor space of Section~\ref{sec:aux40} (three slices), a $27$-dimensional $K$-vector space with diagonal coordinates and $1,\theta$ coordinates on the upper entries. The section $M_0$ has rows $(x-uz,0,y+\theta tz)$, $(0,-z,x)$ and $(y-\theta tz,x,ux+(u^2+A)z)$. The group acts by $\bar H_1^t M(G\mathbf x)H_1$, with $\det G\,\Nm_{F/K}\det H_1=1$, modulo the central scalars of Section~\ref{sec:aux40}. Fix a uniformizer $\pi_\fp$ of $K_\fp$. On the branch $j=2e_\fp+f_\fp$ put $D_\fp=\operatorname{diag}(\pi_\fp^{e_\fp-f_\fp},1,1)$. The lattice $\mathcal L_{\fp,j}$ consists of the $M$ for which $M(D_\fp\mathbf x)$ has diagonal entries in $\mathcal O_\fp$ and upper entries in $\mathcal O_{F,\fp}+\pi_\fp^{-f_\fp}\vartheta\mathcal O_{F,\fp}$, where $\vartheta=\theta/\pi_\fp^{\lfloor n_\fp/2\rfloor}$ and $\mathcal O_{F,\fp}=\OF\otimes_{\OK}\mathcal O_\fp$. On this lattice the test $\chi_\fp$ further requires the unit alternating chart of Section~\ref{sec:aux40} at $\fp^{e_\fp}$ when $e_\fp>0$. Let $m_\fp(M)$ be the number of passing homothety pairs of Section~\ref{sec:aux40}, and let $\kappa_\fp$ be the volume of the compact group in the rational differential of Section~\ref{sec:aux57}. Define
\begin{equation}
F_{\fp,a,j}(M)=\sum_{b\bmod 4a\mathcal O_\fp}w_\fp(f_b)\,\frac{\chi_\fp(M)}{\kappa_\fp m_\fp(M)}.\label{eq:R:2}
\end{equation}
Here the parameters of $M$ determine the inverse quartic $f_b$ with leading entries $a,b$. The test vanishes unless $M$ lies on the geometric section locus $tD\ne0$, has a locally soluble first determinant, and lies on the branch $j$; summands that vanish require no denominator. Put $c_v=|J_*/768|_v|3|_v^{-1}$ for every place $v$ of $K$, using the fixed rational Jacobian $J_*\in\mathbb Q^\times$ of Section~\ref{sec:aux57}; by the product formula $\prod_vc_v=1$, and $c_\fp=1$ for $\fp\nmid6J_*$. The local disintegration of Section~\ref{sec:aux40} and the strip summation of Section~\ref{sec:aux57} give
\begin{equation}
\sum_j\int F_{\fp,a,j}\,dM=c_\fp\int_{\mathcal O_\fp^4}w_\fp(a,b,c,d,e)\,db\,dc\,dd\,de,\label{eq:R:3}
\end{equation}
with Haar measures of total mass one on $\mathcal O_\fp$. The same identity holds with matching parameter or residue restrictions on both sides: in the single-$b$ formula the factor is $|J_*a/192|_\fp|3|_\fp^{-1}$, and averaging over the lifts of a residue and summing over $b\bmod4a\mathcal O_\fp$ gives the additional factor $|4a|_\fp^{-1}$ by shear. In particular, \eqref{eq:R:3} holds without any bound on $n_\fp$.

At the primes of $S$ the weight \eqref{eq:R:2} has to be replaced by a residue test of controlled level before equidistribution can be applied. The next lemma provides this test on each slice where $v_\fp(Q)$ is fixed, with level and size bounded by a power of $\Nm\fp^{q_\fp}$.

\begin{lemma}\label{res:R:lemma:1}
 There are a fixed nonzero polynomial $Q(a,b,c,d,e)$ with integer coefficients, divisible by $a$ and a function of $a,u,t,A$ alone on $a\ne0$, and constants $C,C'$ depending only on $K$, with the following property. Let $\fp\in S$, fix $a$, $j$ and a nonnegative integer $v$, restrict \eqref{eq:R:2} to $v_\fp(Q)=v$, and put $q_\fp=1+n_\fp+v$. Then there is a nonnegative upper test on $\mathcal L_{\fp,j}$, of level $\fp^{Cq_\fp}$ in lattice coordinates and with sup norm at most $\Nm\fp^{C' q_\fp}$, which agrees almost everywhere with this restricted function. It is invariant under the branch compact group. Only branches supporting the restricted weight are needed.
\end{lemma}

\begin{proof} The proof has four steps. We construct $Q$, bound the valuations of its factors at a point of positive weight, show that every test persists under perturbations at precision $O(q_\fp)$, and finally take suprema over residue boxes.

We first show that the parameters are rational functions of the tensor. Over the split algebra use the first matrix factor, and write $y_0$ for the scalar $\theta t$ in that factor. We work with independent parameters $u,y_0,A$ and the split $\mathrm{SL}_3^3$ action. By the geometric cover, the uniqueness of parameters and the nonvanishing of the section Jacobian in Section~\ref{sec:aux40}, the map from section times group is dominant and generically finite. More explicitly, on a rational chart of the group the $27$ outputs are algebraically independent by the Jacobian, and the source field is a finite algebraic extension of their rational function field, since the transcendence degrees are equal and the extension is finitely generated. Each embedding over the outputs sends the generic input to another geometric presentation of the same tensor with $y_0D\ne0$. Hence $u,y_0,A$ are fixed by all these embeddings and lie in the output field: in characteristic zero every other root of a minimal polynomial gives an embedding, which extends one algebraic generator at a time. Thus these parameters are rational functions of the $27$ split entries with coefficients in $\mathbb Q$. This is a statement about polynomials over $\mathbb Q$, so it does not depend on $K$.

Write any of them as a reduced fraction $P_1/P_2$; we claim that both polynomials are invariant. Acting by any element over an algebraic closure preserves the fraction on the generic image, and hence multiplies the coprime numerator and denominator by a common scalar. (Coprimality persists over a field extension by the polynomial gcd algorithm, or by conjugating common factors.) For an elementary one-parameter group this scalar is a polynomial in the parameter, by comparing one coefficient, and has a polynomial inverse, by negating the parameter; so it equals one. These groups generate by row elimination, which proves the claim. In particular $P_2(M_0)$ is a nonzero polynomial in the parameters, since otherwise $P_2$ would vanish on the whole dense image. The identities $P_1(M_0)=P_2(M_0)$ times the corresponding parameter hold identically, so the parameters are recovered at every geometric translate at which these denominators are nonzero.

We now construct $Q$. Take the product of the section denominators and the three derivative resultants of the contraction cubics of $M_0$ in the split coordinates. These resultants are generically nonzero by Section~\ref{sec:aux1}, because the contractions are smooth, and they are unchanged by the transformations with determinant product one, by the transformation rule \eqref{eq:Q2:17} of Section~\ref{sec:aux43}. Include also the factors $y_0$ and $D$. Multiply this polynomial by its conjugate under $y_0\mapsto-y_0$, substitute $y_0^2=at^2$ and the quartic formulas, and clear denominators with a fixed integer and a power of $a$. Finally multiply by $a$ and by the integral quartic discriminant $\Delta$ of Section~\ref{sec:aux12}. This gives $Q\in\mathbb Z[a,b,c,d,e]$ as claimed; it is nonzero by the invertible triangular change for fixed $a,b$ in Section~\ref{sec:aux40}. Clearing each conjugate pair separately, we may arrange that $\Delta$ and $a$ divide $Q$ in $\mathbb Z[a,b,c,d,e]$. Shear invariance follows from the formulas.

Next, consider a point of positive restricted weight. Below, valuations on finite extensions of $K_\fp$ are normalized by $v_\fp(\pi_\fp)=1$ unless stated otherwise. For a passing quartic, $u$ and $t$ have valuations $\ge-O(1+n_\fp)$ by their formulas, $A$ and $B$ are $\fp$-integral (they lie in $\fg^4$ and $\fg^6$), and $j\le n_\fp+v_\fp(48)$. Consequently every factor in the product defining $Q$, including each of the two conjugates separately, has valuation bounded below by $-O(1+n_\fp)$, and hence bounded above by $O(q_\fp)$, since their total after clearing is $v$. The implied constants depend only on $K$, through the ramification indices of the primes above $2$ and $3$. By invariance this applies to the denominators at the given tensor and to the contraction resultants. Substitution by $D_\fp$ changes the resultant valuations by $d_0(e_\fp-f_\fp)$, where $d_0$ is the fixed degree in the cubic coefficients (Section~\ref{sec:aux43}), and conversion to valuations normalized on $F_\fp$ by a uniformizer loses at most a factor of two. Thus the bound $B_0=O(q_\fp)$ required in Section~\ref{sec:aux43} holds in the substituted bases.

We now show that the tests are locally constant at precision $O(q_\fp)$. After undoing $D_\fp$, all split entries of $M$ have valuations $\ge-O(1+n_\fp)$ by the definition of the lattice. A perturbation by $\pi_\fp^N\mathcal L_{\fp,j}$ changes these entries to precision at least $N-O(1+n_\fp)$. By telescoping monomials, each fixed polynomial evaluated on them, including its fixed rational coefficient denominators, changes to precision $N-O(1+n_\fp)$. For $N$ sufficiently large compared with $q_\fp$, subtraction of fractions then shows that the rational inverse functions change to precision $N-O(q_\fp)$. Recovering $t$ by division by $\theta$, and $c,d,e$ by the inverse triangular formulas at any chosen $\fp$-integral $b$, still costs only $O(q_\fp)$ digits, since the denominators are fixed constants times powers of $a$. In comparing with a neighbor, it suffices to take a tensor in the generic geometric image: its complement is null by the dominant chart argument of Section~\ref{sec:aux57} (clear denominators for a finite integral extension after localizing the output ring). Over $K_\fp$ the parameters of such a tensor lie in $K_\fp$ by uniqueness and conjugation, with $y_0=\theta t$ in the chosen splitting. The exceptional polynomial zero sets have Haar measure zero, by induction on the number of variables using the finite root bound.

Take $N=Cq_\fp$ with $C$ sufficiently large for all these estimates; we check that each test persists. The branch, $v_\fp(Q)$, integrality and minimality of the curve at $\fp$ persist for the original positive summands. The discriminant valuation is $\le v$ there, so Section~\ref{sec:aux12} with $D_0=v+2$ preserves quartic solubility and $m_{2,\fp}$ (inversion interchanges the two action conventions). The unit chart persists. The first determinant stays soluble. To see this, multiply the substituted cubic by a fixed power of $\pi_\fp$ that clears the denominators of its entries (each substituted entry has valuation at least $-1$); its derivative resultant then has valuation $O(q_\fp)$. At a primitive zero some derivative has valuation $\le O(q_\fp)$: carry the zero to the first coordinate vector by a change in $\mathrm{GL}_3(\mathcal O_\fp)$. If all derivatives vanish modulo $\fp^h$, then deleting the $x^2y,x^2z$ coefficients gives a singular cubic congruent to it modulo $\fp^h$, since the $x^3$ coefficient is already zero, and the resultant then vanishes modulo $\fp^h$. Newton iteration in the coordinate with bounded derivative lifts the zero to the perturbed cubic once the precision exceeds twice that valuation, preserving primitivity as in Section~\ref{sec:aux12}.

It remains to show that $m_\fp$ is unchanged. The starting substituted tensor still passes, with multiplier valuation $e_\fp-f_\fp$, by the same normalized geometric orbit and $D_\fp$, and its three resultant valuations are unchanged. The enumeration proof of Section~\ref{sec:aux43} therefore applies with $B_0$ on both sides: after dividing out homotheties, it tests the same candidate lattices between $\pi_\fp^{L_0}$ times the unit lattice (respectively the uniformizer power $L_0$ on $F_\fp$) and the unit lattice, where $L_0=3(6+2B_0+3d_0)$, and it needs $6L_0+e_\fp+5$ digits. This comparison is local and requires no global assignment: the elementary-divisor and scalar bounds there use only the starting multiplier, the resultant bounds and the passing chart, which are available here by Section~\ref{sec:aux40}. The local radicand generator differs from the generator of Section~\ref{sec:aux43} by a unit of $\mathcal O_\fp$, which the unit chart allows. Thus $m_\fp$ is unchanged. We have shown that each positive summand at the original point persists, with the same value, at generic neighbors; extra summands can only help.

Finally, take the supremum on each residue box. By the preceding comparison, applied from any positive point in the box, this supremum is bounded at almost every point by the restricted original value. Invariance follows since the conjugated compact group preserves the weight and permutes the boxes. A box $M+\pi_\fp^N\mathcal L_{\fp,j}$ has volume $\Nm\fp^{-27N}\operatorname{vol}\mathcal L_{\fp,j}\ge\Nm\fp^{-O(q_\fp)}$, since by direct substitution the lattice contains $\pi_\fp^{O(1+n_\fp)}$ times the coordinate unit lattice. As $c_\fp$ is one outside a fixed set, \eqref{eq:R:3} bounds the supremum by $\Nm\fp^{O(q_\fp)}$. This proves the lemma.
\end{proof}

\subsection{Paying for the total level}

The equidistribution estimates of Section~\ref{sec:aux55} lose a power of the norm of the level of the residue test. We therefore restrict $\mathcal C$, at a cost of $o(T^{10})$, to quartics whose total level at the primes of $S$ has norm at most $T^\tau$. At the same time we impose the real cutoffs used in the rest of the section: the radial length is not too small, the norm of the leading coefficient and the height are not too small, and $Q$ does not vanish.

\begin{lemma}\label{res:R:lemma:2}
 Fix $0<\tau<1/10$. For all sufficiently small fixed $\alpha>0$, depending on $\tau$ and $K$, put $\beta=\alpha/20$. Then, up to $o(T^{10})$, we may impose in $\mathcal C$ the conditions
\begin{equation}
\begin{gathered}
 l\ge T^{-\beta},\quad \Nm(a)\ge T^{2-\alpha},\quad a\notin K^{\times2},\\
 H^{1/12}\ge T^{1-\alpha},\qquad Q\ne0,\qquad
 \mathfrak K:=\prod_{\fp\in S}\fp^{1+n_\fp+v_\fp(Q)},\quad \Nm\mathfrak K\le T^\tau.
\end{gathered}\label{eq:R:4}
\end{equation}
The length condition is imposed on each preimage separately.
\end{lemma}

\begin{proof} The proof has three steps. We impose the real conditions and $Q\ne0$, prove a convergent moment bound for the divisors of $Q$ supported on $S$, and deduce the bound on $\Nm\mathfrak K$.

The dyadic length and small-$a$ box counts of Section~\ref{sec:aux57} apply before any finite deletions, and Sections~\ref{sec:aux5} and~\ref{sec:aux36} remove the smaller heights. The split labels $a\in K^{\times2}$ are removed by Section~\ref{sec:aux57}. After the length cutoff, center the second column by an integral shear as in Section~\ref{sec:aux57}. The coefficients then lie in a common balanced box whose sides have norms $O_{R_0}(T^2,T^2,T^2,T^{2+2\beta},T^{2+4\beta})$, that is, Euclidean sides $\ll T^{2/\nK},\dots,T^{(2+4\beta)/\nK}$ at every archimedean place, and both $S$ and $Q$ survive the centering. We need only count supporting curves, and each centered form determines one curve.

We claim that a nonzero polynomial $Q\in\mathbb Z[x_1,\dots,x_5]$ has $O_{Q,K}((1+B)^4)$ zeros in $\OK^5$ lying in a balanced box whose sides have norm at most $B$. Choose a vector $\xi\in\mathbb Z^5$ on which the top homogeneous part of $Q$ does not vanish, and complete it to a basis of $\mathbb Z^5$; in the new coordinates, which change the box by a fixed linear map, $Q$ has degree $g=\deg Q$ in the first variable with a nonzero constant leading coefficient. A balanced box in $\Kinf$ whose side has norm at most $B$ contains $O_K(1+B)$ elements of $\OK$ (Lemma~\ref{lem:K-davenport}). Hence there are $O((1+B)^4)$ choices for the last four coordinates, and for each of them at most $g$ choices for the first. This proves the claim. Applied with $B\ll T^{2+4\beta}$, and together with Section~\ref{sec:aux36}, it removes $Q=0$ at a cost of $O(T^{8+16\beta+\epsilon'})=o(T^{10})$ for $\beta$ small.

For a nonzero integral ideal $\mathfrak d_1$, let $\rho(\mathfrak d_1)$ be the probability, for Haar-uniform local quartic coefficients, that $\mathfrak d_1$ divides $Q$ and that every prime dividing $\mathfrak d_1$ belongs to \eqref{eq:R:1}. This function is multiplicative in $\mathfrak d_1$, since the Haar coordinates at distinct primes are independent. We claim that for some $\lambda>0$,
\begin{equation}
\sum_{\mathfrak d_1}\Nm\mathfrak d_1^{\lambda}\rho(\mathfrak d_1)<\infty,\label{eq:R:5}
\end{equation}
the sum running over the nonzero integral ideals of $\OK$. To see this, use the coordinates just chosen, in which $Q$ has degree $g$ in the first variable with constant leading coefficient $c_0\in\mathbb Z\smallsetminus\{0\}$. Fix the other four coordinates in $\mathcal O_\fp$. Factoring over a splitting field, valuation $v_\fp(Q)\ge h$ forces some root to lie at distance of valuation at least $(h-v_\fp(c_0))/g$, with valuations extended from $v_\fp$. Each such ball meeting $\mathcal O_\fp$ can be centered at a point of $\mathcal O_\fp$ and has Haar measure at most $\Nm\fp^{-\lceil(h-v_\fp(c_0))/g\rceil}$. Hence $\rho(\fp^h)\ll_Q\Nm\fp^{-h/g}$, including at the finitely many divisors of $c_0$. Also, for $\Nm\fp>Y$ we have $\rho(\fp^h)\le2\Nm\fp^{-2}$ by \eqref{eq:R:1}. Take $\lambda=1/(16g)$, and use the second bound for $1\le h\le4g$ and the first for larger $h$. The nonconstant Euler terms at $\Nm\fp>Y$ are then $O(\Nm\fp^{-7/4})$, and $\sum_\fp\Nm\fp^{-7/4}\le\nK\sum_p p^{-7/4}<\infty$, since at most $\nK$ primes of $K$ lie above each rational prime. At the finitely many primes of norm at most $Y$ use the first bound throughout. This proves \eqref{eq:R:5}.

We now bound $\Nm\mathfrak K$. Primes in $S$ of norm exceeding $T^{\tau/10}$ cost $o(T^{10})$, by the large-prime support estimate of Section~\ref{sec:aux57} and Section~\ref{sec:aux36}. Otherwise, since $a$ divides $Q$ as values, $n_\fp\le v_\fp(Q)$, and
\begin{equation*}
\Nm\mathfrak K\le\Big(\prod_{\Nm\fp\le Y}\Nm\fp\Big)\Big(\prod_{\fp\in S}\Nm\fp^{v_\fp(Q)}\Big)^3 .
\end{equation*}
If $\Nm\mathfrak K>T^\tau$, then for large $T$, multiplying the prime ideal factors of the second product one at a time (each of norm at most $T^{\tau/10}$) produces a divisor $\mathfrak d_1$ of $(Q(f))$ supported on $S$ with $T^{\tau/4}\le\Nm\mathfrak d_1\le T^{\tau/4+\tau/10}$. The conditions in $\rho(\mathfrak d_1)$ are decided modulo $\mathfrak d_1^2$, whose norm is smaller than the norm of every side of the box (after enlarging the box to the indicated sides). Hence, by the congruence count of Lemma~\ref{lem:K-davenport} (Bhargava, Shankar and Wang~\cite[Proposition~2.5]{BSW2}) applied in each coordinate, each residue class modulo $\mathfrak d_1^2$ occurs at most a fixed multiple of its uniform share, and this gives an upper bound for the box count. Summing \eqref{eq:R:5} bounds the number of exceptional curves by $O_{Y,R_0,K}(T^{10+6\beta-\lambda\tau/4})$. Choose $6\beta<\lambda\tau/8$, and use Section~\ref{sec:aux36} with a smaller exponent, together with the curve-wise bound for $\mathcal C$.
\end{proof}

\subsection{Product probabilities and thick comparison}

We now write the restricted count as an integral, over product probabilities, of sums over Hermitian nets attached to a paired $\OK$-lattice $\Lambda$ of covolume one (Lemma~\ref{res:R:lemma:3}). On the thick part, where the shortest vector of $\Lambda$ is not too short, the effective equidistribution of Section~\ref{sec:aux55} bounds this integral by the main term (Lemma~\ref{res:R:lemma:4}). The bound keeps every arithmetic test, and Lemma~\ref{res:R:lemma:4a} shows that the curves failing the tests of Section~\ref{sec:aux57} contribute only a small part of it.

The ideal-theoretic labels of a quartic are defined as follows. Since $a\ne0$, the principal ideal $(a)$ factors uniquely as $\fk\mathfrak s_0^2$ with $\fk$ squarefree and $\mathfrak s_0$ integral. Put
\begin{equation*}
\fl=\prod_\fp\fp^{f_\fp},\qquad \fr=\prod_\fp\fp^{e_\fp},\qquad \fm=\fk\fl^{-1},
\end{equation*}
and write $w=\Nm\fk$, $\ell=\Nm\fl$, $r=\Nm\fr$, $m=\Nm\fm$ and $s_0=\Nm\mathfrak s_0$. The square class $\kappa$ of $a$ in $K^\times/K^{\times2}$ has ideal part $\fk$ in the sense of Lemma~\ref{lem:K-quadratic}, and $F=K(\sqrt a)$ depends only on $\kappa$. We write $\delta=\delta_F=2^{-\nK}|D_F|^{1/2}$ as in Lemma~\ref{lem:K-quadratic}; thus $\delta=|D_K|w^{1/2}/\Nm\fe_\kappa$ with $\fe_\kappa\mid2$, and in particular $\delta\asymp_Kw^{1/2}$. The next lemma decomposes the count by branches, normalizes each branch, and removes the first shapes that equidistribution cannot handle.

\begin{lemma}\label{res:R:lemma:3}
 On \eqref{eq:R:4}, decompose $\mathcal C$ by $a$, the branches $j_\fp$ and the valuations $v_\fp(Q)$ at $\fp\in S$. On a contributing branch,
\begin{equation}
\fm+\fl\fr=\OK,\qquad s_0,m\le T^\tau,\quad \fr\mid 48\mathfrak s_0,\qquad T^{2-\alpha-2\tau}\le w\ll_{R_0}T^2/s_0^2 .\label{eq:R:6}
\end{equation}
For each $a$ there are $O(T^{C_1\tau})$ possibilities for the local data, for a constant $C_1$ depending only on $K$. Each branch is measured on product probability components of total mass three, with the following original observable. For a component with projective $\OF$-module $P$, let $\fa_P=\Nm_{F/K}(\det P)$ and $a_P=\Nm\fa_P$, the absolute norm of the determinant ideal. Let $\kappa_{\mathbf A}\in K^\times$ be the multiplier of the net, normalized as in Section~\ref{sec:aux40} so that $\kappa_{\mathbf A}\det\mathbf A$ has invariants $-3A,-27B$; then $(\kappa_{\mathbf A})=\fl\fa_P\fr^{-1}$, and the generator of the line of the net is chosen so that $\kappa_{\mathbf A}$ is $c_K$-balanced. Let $L,H'$ be the first and paired probability variables of Section~\ref{sec:aux57}, let $\nu\in\Kinf^\times$ have components $\nu_v=\sigma_v(\kappa_{\mathbf A})^{1/3}(r/\delta)^{1/(3\nK)}$ (real cube roots at real places, a fixed choice of complex cube root at complex places), and set
\begin{equation}
\Lambda=\nu\,\bar H'{}^t\mathcal H(P)H',\qquad Z=\big(\delta/(Tr)\big)^{1/(3\nK)}\bar H'{}^t\nu\,\mathbf A(L\mathbf x)H'.\label{eq:R:7}
\end{equation}
Sum over $\mathbf A\in\mathcal H(P)^3$, subject to the original rational flags of Section~\ref{sec:aux40}, the torsion exclusions and \eqref{eq:R:4}, with real weight $\Phi_{a,T}(T^{1/(3\nK)}Z)$ and with the product of the weights \eqref{eq:R:2} transported into local module bases and restricted by the given valuations. Here $\Phi_{a,T}$ is the group-bump orbital test of Section~\ref{sec:aux57} with the length-pruned radial average, not including the strip, and the lower height condition can be taken as a separate flag. Integrated over components, this sum equals the pruned count $\mathcal C$. Moreover, up to $o(T^{10})$, we may require that $L$ is reduced in the sense of Lemma~\ref{lem:K-siegel}, with $\|L\|+\|L^{-1}\|\ll T^{C_2\alpha}$, and that the determinant cubic has no nonzero zero of sup size at most $T^{1/2}$ in the coordinates of this reduced pseudo-basis. Every retained row of the normalized frame, before the substitution of $L$ and the scalar $(\delta/(Tr))^{1/(3\nK)}$, has norm-length $\ll_{R_0} T^{C_3(\alpha+\tau)}$.
\end{lemma}

\begin{proof} We first prove \eqref{eq:R:6} and the count of local data. If $j_\fp>0$, then $v_\fp(at^2)=-3j_\fp$ by the equation for $B$ and the integrality of $A$ and $B$ at $\fp$ (at the finitely many primes dividing $\fg$ the same holds after the fixed shift of Section~\ref{sec:family}, which we absorb into the bounded set of primes of norm at most $Y$). Thus $f_\fp\equiv n_\fp\bmod2$ there, while $e_\fp=f_\fp=0$ if $j_\fp=0$. Also $j_\fp\le n_\fp+v_\fp(48)$, so $\fr\mid48\mathfrak s_0$. Outside $S$, $n_\fp=0$ forces $j_\fp=0$ and $n_\fp=1$ forces $j_\fp=1$. Hence the primes of $\mathfrak s_0$ and $\fm$ lie in $S$, so $s_0,m\le\Nm\mathfrak K\le T^\tau$; and $w=\Nm(a)/s_0^2$ gives the bounds on $w$ from \eqref{eq:R:4} and the real bound $\Nm(a)\ll_{R_0}T^2$ of Section~\ref{sec:aux57}. Coprimality of $\fm$ and $\fl\fr$ holds because, at a prime with $j_\fp>0$, the relation $f_\fp\equiv n_\fp\bmod 2$ shows that $\fp$ divides $\fk$ exactly when $\fp\mid\fl$, so that $\fp\nmid\fm$; and every prime of $\fl\fr$ has $j_\fp>0$. For fixed $a$, the ideal $\mathfrak K$ determines $S$ and the valuations at its primes. At each such prime there are $O(1+n_\fp)$ branches, and the product of these numbers is $\le\Nm\mathfrak K^{O(1)}$, which gives the claimed count.

Next we justify the change of measure. The variable $b$ in the strip runs over one representative of each residue class modulo $4a\OK$, namely those with $b/(4a)\in\mathcal P_K$. All parameter conditions in \eqref{eq:R:4} other than length are shear invariant, and the length is constant under the real shear in the orbital integral. The rational flags are unchanged by $K$-rational shears. The Chinese remainder theorem for $\OK$ therefore gives \eqref{eq:R:2} at each prime, with the specified local flags. The branch compact group is the integral compact group conjugated by $(D_\fp,1)$. In a finite double coset represented by $(G_\fp,H_\fp)$, the first lattice $\mathfrak B_1\subset K^3$ and the module $P$ have completions $G_\fp D_\fp\mathcal O_\fp^3$ and $H_\fp\mathcal O_{F,\fp}^3$; $\mathfrak B_1$ is a projective $\OK$-module of rank three with determinant ideal $\fr(\fl\fa_P)^{-1}$. The cover and bijection in the proof of Section~\ref{sec:aux57} use only these lattice conditions and $\fl\mid\fk$, $\fm+\fl\fr=\OK$, not the boundedness of the parameters: intersect completions, substitute coordinates of $\mathfrak B_1$ into the rational tensor to obtain $\mathbf A$, and use the stabilizer subgroup given by $\mathrm{SL}(\mathfrak B_1)$ and $\mathrm{SL}(P)$. The real product of these groups surjects onto the effective real group with finite kernel, and the Haar probabilities on the two quotients push forward to the component probability by Sections~\ref{sec:aux42} and~\ref{sec:aux57}. Since $a\notin K^{\times2}$, the component masses sum to three by Section~\ref{sec:aux40}; this total already includes the finite number of generators of each line that have balanced multiplier, as follows. Replacing $\mathbf A$ by $c\mathbf A$ with $c\in\OK^\times$ preserves $\mathcal H(P)^3$ and multiplies the multiplier by $c^{-3}$; as $(\kappa_{\mathbf A})$ is fixed and $\OK^\times/\OK^{\times3}$ is finite, the multiplier can be moved into a fixed finite set of $c_K$-balanced generators of $\fl\fa_P\fr^{-1}$ (Lemma~\ref{lem:K-balanced}), and the generators with multiplier in this set form one orbit of a finite group of roots of unity. Moreover $\nu\mathbf A$, and hence $\Lambda$ and $Z$, are unchanged when $\mathbf A$ is replaced by $c\mathbf A$, because $\nu$ is replaced by $c^{-1}\nu$.

We now check the normalization \eqref{eq:R:7}. By Section~\ref{sec:aux27} the lattice $\mathcal H(P)$ has covolume $(\delta/(\ell a_P))^3$ in $\Herm_3(\Finf)$, a real space of dimension $9\nK$, and multiplication by $\nu$ multiplies covolumes by $\prod_v|\nu_v|_v^{9}=|\Nm\kappa_{\mathbf A}|^3(r/\delta)^3=(\ell a_P/\delta)^3$, since $|\Nm\kappa_{\mathbf A}|=\Nm(\fl\fa_P\fr^{-1})=\ell a_P/r$. The paired congruence has determinant of norm one at each place. Hence $\Lambda$ has covolume one. At each archimedean place,
\begin{equation*}
\det Z_v=(\delta/(Tr))^{1/\nK}\nu_v^3\,\sigma_v(\det\mathbf A)(L\mathbf x)=\sigma_v\big(\kappa_{\mathbf A}\det\mathbf A\big)(L\mathbf x)\,T^{-1/\nK},
\end{equation*}
which is the $K$-form of the rational identity $\det Z=C(L\mathbf x)/T$. By Section~\ref{sec:aux57}, the orbital integral of the real bump is the pruned preimage average off the strip. Together with the unfolding of Section~\ref{sec:aux40}, including the original inverse stabilizer weights, these facts give the asserted equality before the deletion of shapes.

It remains to delete the bad first shapes and to bound the rows. In this realization $C=\kappa_{\mathbf A}\det\mathbf A$, read in coordinates of $\mathfrak B_1$, is an integral ternary cubic in the sense of Section~\ref{sec:aux24}. Indeed, locally at $\fp$ each substituted entry has valuation at least $-f_\fp/2$ in local bases of $P$ and $\mathfrak B_1$; when $e_\fp>0$, subtract the unit alternating model of zero determinant. Every remaining determinant term in the expanded difference gains at least $e_\fp$, so the summed coefficients in $K_\fp$ have valuations at least $\lceil e_\fp-3f_\fp/2\rceil=e_\fp-f_\fp$, and the norm of the paired basis accounts for $\fa_P$; as $v_\fp(\kappa_{\mathbf A})=f_\fp+v_\fp(\fa_P)-e_\fp$, the coefficients of $C$ are $\fp$-integral. By the determinant of $\mathfrak B_1$ and Section~\ref{sec:aux40}, the determinant-twisted invariants are $-3A,-27B$. The cubic is smooth without $K$-rational flex, and $C(L\mathbf x)$ has coefficients of size $O(T^{1/\nK})$ at every archimedean place by the real test of Section~\ref{sec:aux57}. Apply Section~\ref{sec:aux44} in the row metric $L^{-t}$, reducing the first lattice by $\mathrm{SL}(\mathfrak B_1)$ as in Lemma~\ref{lem:K-siegel} (units of $\OK$ can adjust the orientation). A projection ratio $>T^\alpha$ costs $O(T^{10-c_{44}\alpha})$ curves for $\alpha\le1/2000$, where $c_{44}>0$ is the constant of Proposition~\ref{prop:aux44}, which depends only on $\nK$. Otherwise the triangular centered pseudo-basis of determinant norm one and its inverse have norms $O(T^{C_2\alpha})$ by the projection ratios. A zero as in the statement then has metric norm-length $O(T^{1/2+C_2\alpha})\le O(T^{2/3})$, so the longer-zero assertion of Section~\ref{sec:aux44} removes its supporting pairs of curves and marks with a power saving. By Section~\ref{sec:aux36} and the original curve-wise majorant, both exclusions cost $o(T^{10})$. Finally, by the length and $a$ restrictions alone, the divided real test of Section~\ref{sec:aux57} has norm-radius $O_{R_0}(T^{O(\alpha)})$ in $Z$. Undoing $L$ and the factor $(\delta/(Tr))^{1/(3\nK)}$ using \eqref{eq:R:6}, and using that $\nu$ is balanced up to $O_K(1)$ because $\kappa_{\mathbf A}$ is, gives the claimed radius.
\end{proof}

We now bound the thick part, keeping every arithmetic test.

\begin{lemma}\label{res:R:lemma:4}
 Choose $\eta>0$ sufficiently small and fixed, then $\tau>0$ sufficiently small, and then $\alpha$ as above sufficiently small, all depending on $K$. Then the original retained mass in Lemma~\ref{res:R:lemma:3} on $\lambda_1(\Lambda)\ge T^{-\eta}$ is at most
\begin{equation}
(6+O(\epsilon+Y^{-1}))c_KT^{10}+o(T^{10}).\label{eq:R:8}
\end{equation}
\end{lemma}

\begin{proof} The proof has four steps. We bound the finite weights by residue tests of controlled level, smooth the real weight and apply equidistribution on the thick set, identify the resulting main term with a product of local integrals, and finally sum this main term over $a$.

At $\fp\in S$ we use Lemma~\ref{res:R:lemma:1}. At the other primes we use the lattice majorant $1/\kappa_\fp$ on $\mathcal L_{\fp,j}$ of Section~\ref{sec:aux57}. For $n_\fp=1$ and $j_\fp=1$, the residue of $b$ modulo $4a\mathcal O_\fp$ is unique by the congruences for $b^2,b^3$ and $\fp\nmid b$; for $n_\fp=0$ there is only one residue from the outset. In both cases the lattice volume is one and $1/\kappa_\fp=1+O(\Nm\fp^{-2})$. Thus, in module bases, the residue test has level an ideal $\mathfrak N$ with $\Nm\mathfrak N\le\Nm\mathfrak K^{C}$ and sup norm $\ll\Nm\mathfrak K^{C'}$, the constants absorbing the convergent product $\prod_\fp(1+O(\Nm\fp^{-2}))$ over the primes outside $S$. Changing to local module bases preserves the normalized residue probability and the level. The same sup bound holds for the original finite weights.

Fix a reduced $L$. We use the divided real function $\Nm(a)^{-4}\Phi_{a,T}(T^{1/(3\nK)}Z)$ of the normalized frame rows in \eqref{eq:R:7}, dropping the lower height condition and the other global flags, which is permissible only because we seek an upper bound. By Section~\ref{sec:aux57} and the linear change in \eqref{eq:R:7}, this function is bounded with bounded semialgebraic complexity, and it is supported in a Euclidean ball of radius $D_1\ll T^{C_4(\tau+\alpha)}$, $D_1\ge1$, in the real space $\Herm_3(\Finf)^3$ of dimension $27\nK$. Enlarge and smooth it at width $\rho=T^{-\gamma}$ as in Section~\ref{sec:aux57}: successive coordinate suprema and convolution with a probability bump on the corresponding cube give an upper test of integral excess $O(\rho(D_1+2)^{27\nK-1})$, by the bounded interval count on coordinate lines, with derivatives of order $i$ bounded by $O_i(\rho^{-i})$.

We sum over independent ordered triples; independence is needed for smoothness. On the congruence cover $X(\mathfrak N)$ of Section~\ref{sec:aux55}, a quotient of $\mathrm{SL}_9(\Kinf)$ by the principal congruence subgroup of level $\mathfrak N$ in $\mathrm{SL}(\mathcal H(P))$, the observable at the lattice point $y$ is the sum, over the triples $Z_0$ of $K$-linearly independent vectors of the reference lattice, of the residue weight of $Z_0$ times the smoothed function of $Z_0y$. The push forward from the kernel of the module action modulo $\mathfrak N$ is an invariant probability lift as in Section~\ref{sec:aux55}; before lifting, the test is module invariant by the compact invariance. Multiply by the smooth majorant of the thick indicator from Section~\ref{sec:aux55}, supported on $\lambda_1\ge T^{-\eta}/4$ (norm scale). There the $\mathbb Z$-minima of the lattice, which is of rank $9\nK$ and covolume one, are at least $(T^{-\eta}/4)^{1/\nK}$ by Lemma~\ref{lem:K-minima}, so its height $\max_i(\lambda^{\mathbb Z}_1\cdots\lambda^{\mathbb Z}_i)^{-1}$ is $O(T^{9\eta})$; packing in a ball of Euclidean radius $D_1+2$ costs $O(T^{27\eta}(D_1+2)^{27\nK})$, and each derivative on the rows costs $O((D_1+2)/\rho)$. The first assertion of Section~\ref{sec:aux55}, with constants $d,\kappa>0$ depending only on $K$ and with level index $I_{\mathfrak N}\le\Nm\mathfrak N^{81}$, bounds the error in the divided observable by
\begin{equation}
\ll T^{O(\tau)}w^{-\kappa}T^{(9d+27)\eta}(D_1+2)^{27\nK+d}T^{d\gamma}.\label{eq:R:9}
\end{equation}
Here we use the uniform lift estimate rather than an extrapolation from a fixed level. In the ambient upper mean only, we drop the thick cutoff; by linearity in the residue weights, the independent-row mean in the proof of Section~\ref{sec:aux55} then gives the normalized residue average times the real integral. The smoothing excess is then at most $T^{O(\tau)}O(\rho(D_1+2)^{27\nK-1})$. All bounds are uniform in the module and the first point. Multiply by $\Nm(a)^4$ and integrate over the first probability and the component masses. The leading coefficients $a$ that occur lie in a balanced region of $\Kinf$ whose norm-volume is $O(T^2)$ (Section~\ref{sec:aux57}), so $\sum_a\Nm(a)^4\ll T^{10}$, and Lemma~\ref{res:R:lemma:3} allows $T^{O(\tau)}$ branches; hence both summed errors are $o(T^{10})$: use $w\ge T^{3/2}$, take $(9d+27)\eta,d\gamma<\kappa/4$, and then take $\tau,\alpha$ so small that all the $O(\tau+\alpha)$ losses in the exponents together, whose constants depend on $\nK$, are less than $\min(\kappa,\gamma)/2$.

Restoring $\Nm(a)^4$, the remaining real integral times residue mean on each component is
\begin{equation}
\left(\int\Phi_{a,T}\right)\prod_\fp\int F^+_{\fp,a,j}\,dM,\label{eq:R:10}
\end{equation}
where $F^+$ denotes the specified restricted majorants. To see this, note that the residue mean divides the product by $\prod_\fp\operatorname{vol}\mathcal L_{\fp,j}$. By a common-index comparison, since the finite group translations preserve volume, the global coefficient lattice in $V_a$ has covolume the reciprocal of this product of volumes, with the measures on $\Kinf$ of Section~\ref{sec:Kprelim}. Its map into normalized rows is a bijection onto $\Lambda^3$, which has covolume one, so passing from the real tensor integral to the row integral multiplies by that product and cancels the division (Section~\ref{sec:aux57}). The first substitution has determinant of norm one in $L$. We may therefore use the whole first probability for the nonnegative main term and multiply by three in total, rather than by three for each module.

We now sum over the local data. For each fixed $a$, sum \eqref{eq:R:10} over the local branches and valuations, dropping the restriction on $\mathfrak K$ in this additive estimate. At $\Nm\fp\le Y$ the local factor is at most $c_\fp\int w_\fp(a,b,c,d,e)\,db\,dc\,dd\,de$, by Lemma~\ref{res:R:lemma:1} and \eqref{eq:R:3}. At $\Nm\fp>Y$ with $n_\fp\ge2$, the same bound is at most one by the choice of $Y$. At $n_\fp=1$, the exceptional branch $j=0$ costs at most $\Nm\fp^{-1}$ by \eqref{eq:R:3} with $\fp\mid b$, and the ordinary branch costs at most $1+O(\Nm\fp^{-2})$. At $n_\fp=0$ only the ordinary bound occurs. For $\Nm\fp\le Y$, majorize $w_\fp$ in the five quartic variables by its suprema over fixed residue boxes, with integrals at most $(1+\epsilon/Y)\int w_\fp$. This follows from Section~\ref{sec:aux12} off the null discriminant locus, the fixed precision of integrality and minimality in the invariant formulas, and bounded convergence. After integration over four coordinates, the resulting small-prime product is a fixed nonnegative function $L_0(a)$ of $a$, periodic modulo an ideal $\mathfrak M_0'$ all of whose prime factors have norm at most $Y$. By the Chinese remainder theorem its mean over residue classes modulo $\mathfrak M_0'$ is at most $(1+O(\epsilon))\prod_{\Nm\fp\le Y}c_\fp\int w_\fp$. Hence the finite factor is at most
\begin{equation}
(1+O(1/Y))\,L_0(a)\sum_{\substack{\mathfrak d_1\mid(a)\\ \fp\mid\mathfrak d_1\Rightarrow\Nm\fp>Y}}\frac1{\Nm\mathfrak d_1}.\label{eq:R:11}
\end{equation}
Here we used positivity, expanding the exceptional factors $\Nm\fp^{-1}$ and then allowing prime powers.

Finally we sample \eqref{eq:R:11}. By Section~\ref{sec:aux57}, $\int\Phi_{a,T}=c_\infty\int W_T(a,b,c,d,e)\,db\,dc\,dd\,de$, where $c_\infty=\prod_{v\mid\infty}c_v$ and $W_T$ is the pruned strip weight; we drop the exclusion of squares. In variables divided by $T^{2/\nK}$ at each archimedean place, the last four coordinates lie in a balanced box of norm-radius $O(T^{C_5\alpha})$. For each ideal $\mathfrak d_1$ with $\Nm\mathfrak d_1\ll T^2$ coprime to $\mathfrak M_0'$, the elements $a$ in a fixed residue class modulo $\mathfrak M_0'$ with $\mathfrak d_1\mid a$ form one coset of the ideal lattice $\mathfrak M_0'\mathfrak d_1\subset\OK$, whose successive minima in $\Kinf$ are all $\asymp_K\Nm(\mathfrak M_0'\mathfrak d_1)^{1/\nK}$ (Lemma~\ref{lem:K-minima}). On each normalized $a$-fiber, which is a copy of $\Kinf$, the superlevel sets of $W_T$ are semialgebraic of bounded complexity by Section~\ref{sec:aux57}. The theorem of Barroero and Widmer~\cite[Theorem~1.3]{BW}, applied to each superlevel set and integrated over the levels, shows that the Riemann sum with mass $T^{-2}$ per point differs from the integral divided by $\Nm(\mathfrak M_0'\mathfrak d_1)$ by $O_K(T^{-2}+T^{-2/\nK}\Nm\mathfrak d_1^{-1+1/\nK})$. Multiplying by the weight $\Nm\mathfrak d_1^{-1}$ of \eqref{eq:R:11} and summing over $\Nm\mathfrak d_1\ll T^2$, the relative error is $O_K(T^{-2}\log T+T^{-2/\nK}\log T)$, since $\sum_{\mathfrak d_1}\Nm\mathfrak d_1^{-2+1/\nK}$ converges for $\nK\ge2$ and is logarithmic for $\nK=1$. The weighted total error is therefore $O_{Y,\epsilon,R_0,K}(T^{10-2/\nK+4C_5\alpha}\log(2T))$, which is $o(T^{10})$ once $4C_5\alpha<1/\nK$. The main multiplier is at most $\operatorname{mean}(L_0)\sum_{\fp\mid\mathfrak d_1\Rightarrow\Nm\fp>Y}\Nm\mathfrak d_1^{-2}\le(1+O(1/Y))\operatorname{mean}(L_0)$, because $\sum_{\Nm\fp>Y}\Nm\fp^{-2}\ll_KY^{-1}$. Restore $W_\infty$ in the integral by positivity. The product formula $\prod_vc_v=1$, the omitted factors $\int w_\fp=1+O(\Nm\fp^{-2})$ of Section~\ref{sec:aux40}, and the real volume estimate of Section~\ref{sec:aux57} give the bound
\begin{equation*}
3(1+O(\epsilon+Y^{-1}))\int w_\infty\prod_\fp\int w_\fp+o(T^{10}),
\end{equation*}
which is \eqref{eq:R:8} by Section~\ref{sec:aux40}, where the quartic mass $\int w_\infty\prod_\fp\int w_\fp$ is shown to equal $(2+o(1))c_KT^{10}$.
\end{proof}

The bound \eqref{eq:R:8} includes the curves that fail the arithmetic tests of Section~\ref{sec:aux57}. The next lemma shows that their share of it is small when $Y$ is large.

\begin{lemma}\label{res:R:lemma:4a}
 With the same choices, the part of \eqref{eq:R:8} failing the arithmetic tests of Section~\ref{sec:aux57} has mass $O_{R_0}(T^{10}/Y)+o(T^{10})$. Thus, even if the comparison with the main term is kept for the forms passing these tests, the arithmetic failures remaining after \eqref{eq:R:4} and the first pruning need a separate bound only in the paired cusp.
\end{lemma}

\begin{proof} The failure flag is determined by $a$ and the branches, so \eqref{eq:R:9} and its summed error apply to this subsum. At the small primes use \eqref{eq:R:3} with $w_\fp\le1$; this costs at most the constant $\prod_{\Nm\fp\le Y}c_\fp$, which is bounded independently of $Y$ because $c_\fp=1$ for $\fp\nmid6J_*$. Instead of \eqref{eq:R:11}, expand according to the set of primes $\fp$ with $\Nm\fp>Y$, $n_\fp=1$ and $j_\fp=0$, and let $\mathfrak d$ be their squarefree product. Their factor is at most $\Nm\mathfrak d^{-1}$, and $\mathfrak d\mid(a)$. The other large primes together cost $O(1)$, by the proof of Lemma~\ref{res:R:lemma:4}. If $\mathfrak d\ne\OK$ then $\Nm\mathfrak d>Y$, and sampling the cosets of $\mathfrak d$ as after \eqref{eq:R:11} costs $O_K(\sum_{\Nm\mathfrak d>Y}\Nm\mathfrak d^{-2})=O_K(Y^{-1})$ times the unrestricted real integral, with error $O(T^{10-2/\nK+4C_5\alpha}\log(2T))$ (only $\Nm\mathfrak d\ll T^2$ occur). If $\mathfrak d=\OK$, a failure forces either $\fp^2\mid a$ at some $\fp$ with $\Nm\fp>Y$ or $\fp^{Y+1}\mid a$ at some $\fp$ with $\Nm\fp\le Y$. Since $a\ne0$ and $\Nm(a)\ll T^2$, before sampling we may restrict these prime powers to norms $\ll T^2$. The densities of the corresponding cosets sum to $O_K(1/Y)$, and there are $O_{R_0,K}(T+Y)$ of them. By the estimate of Barroero and Widmer used in the proof of Lemma~\ref{res:R:lemma:4}, the sampling error for the modulus $\mathfrak q=\fp^2$ is $O(T^{8+4C_5\alpha}(1+(T^2/\Nm\mathfrak q)^{1-1/\nK}))$, and $\sum_{\Nm\fp\ll T}(T^2/\Nm\fp^2)^{1-1/\nK}\ll_KT\log T$. Their total sampling error is therefore $O_{R_0,Y,K}(T^{9+4C_5\alpha}\log T)=o(T^{10})$, after decreasing $\alpha$ if necessary. The real integral is $O_{R_0}(T^{10})$ by Sections~\ref{sec:aux57} and~\ref{sec:aux40}. By positivity, this proves the claim for the original weights.
\end{proof}

\subsection{Bounding ordered multiplicity in the original thin integral}

On the thin part, where $\Lambda$ has a short vector, equidistribution is not available. Instead we count $K$-rational three-spaces, that is, three-dimensional $K$-subspaces of the $K$-structure $\Herm_3(F)$ transported to $\Lambda$. Lemma~\ref{res:R:lemma:5} shows that each such space contains few contributing ordered frames, so the thin integral is controlled by the number of rational three-spaces that it meets. We then define the thin event $\mathcal D_*$ that the later sections must handle, together with the remainder $\mathcal R_*$ and the sum $\mathfrak S_*$, and Lemma~\ref{res:R:lemma:6} shows that the thin integral outside $\mathcal D_*$ is negligible.

The next lemma bounds the index and covolume of the saturation of a contributing frame, and deduces the multiplicity bound.

\begin{lemma}\label{res:R:lemma:5}
 Let $V_1,V_2,V_3$ be the three rows in $\Lambda$ of a retained frame of Lemma~\ref{res:R:lemma:3}, before the first real substitution and the final scalar in \eqref{eq:R:7}. Let $B_3$ be the intersection of $\Lambda$ with the $K$-rational three-space spanned by $V_1,V_2,V_3$, an $\OK$-lattice of rank three, and let $\mathfrak h_3$ be the index ideal of $\sum_i\OK V_i$ in $B_3$ (the product over $\fp$ of $\fp^{v_\fp(\det J_\fp)}$, where $J_\fp$ expresses the frame in an $\mathcal O_\fp$-basis of $B_3\otimes\mathcal O_\fp$). Then
\begin{equation}
\mathfrak h_3\mid \mathfrak c_6\fr,\qquad \operatorname{covol}(B_3)\gg T^{-\alpha},\label{eq:R:12}
\end{equation}
where $\mathfrak c_6$ is a fixed nonzero integral ideal depending only on $K$ and the representatives $\fg_i$. Moreover, for each given rational three-space, at each paired and reduced first point, the number of contributing ordered frames is $O(T^{C_7(\tau+\alpha)})$ with $C_7$ depending only on $K$.
\end{lemma}

\begin{proof} We first prove the divisibility; the argument is local at each prime $\fp$. Undo the normalization and the paired action on an $\mathcal O_\fp$-basis of $B_3\otimes\mathcal O_\fp$; this gives a triple $\mathbf A_0$ in $\mathcal H(P)\otimes\mathcal O_\fp$. Let $\kappa_\fp\in K_\fp^\times$ generate $(\fl\fa_P)\mathcal O_\fp$. The cubic $C_*=\kappa_\fp\det\mathbf A_0$ is $\fp$-integral even without an alternating chart: each entry has valuation at least $-f_\fp/2$ in local module bases, so each summed coefficient of the determinant in $K_\fp$ has valuation at least $-f_\fp$, and the local basis of $P$ accounts for $\fa_P$. If $J_\fp$ is the change of basis to the original frame, then $v_\fp(\det J_\fp)=v_\fp(\mathfrak h_3)$ and $C(\mathbf x)=(\kappa_{\mathbf A}/\kappa_\fp)C_*(J_\fp\mathbf x)$ in column variables, where $v_\fp(\kappa_{\mathbf A}/\kappa_\fp)=-e_\fp=-v_\fp(\fr)$. By the invariant law of Section~\ref{sec:aux27},
\begin{equation*}
-3A=\big((\kappa_{\mathbf A}/\kappa_\fp)\det J_\fp\big)^4 I_3(C_*),\qquad -27B=\big((\kappa_{\mathbf A}/\kappa_\fp)\det J_\fp\big)^6 J_3(C_*).
\end{equation*}
The fixed rational invariant polynomials have a common integer denominator $d_*$ on integral cubics. If $v_\fp(\mathfrak h_3)-v_\fp(\fr)>v_\fp(27d_*)+v_\fp(\fg)$, the displayed equations force $A\in\fp^4\fg^4$ and $B\in\fp^6\fg^6$, which contradicts the $\fg$-minimality of $(A,B)$ (Section~\ref{sec:family}). This gives the divisibility with $\mathfrak c_6=27d_*\prod_i\fg_i$. The argument does not assume that the saturated frame passes any chart.

Next we bound the covolume. Write $V(\mathbf x)=\sum x_iV_i$. By \eqref{eq:R:7} and the computation of $\det Z_v$ in the proof of Lemma~\ref{res:R:lemma:3}, at each archimedean place the determinant cubic of $V_v$ equals $(r/\delta)^{1/\nK}\sigma_v(C)$, since $\Nm\det H'=1$ at each place. For a real ternary cubic $C_v$ over $K_v$ write $\mathscr H_v(C_v)=\max(4|I_3(C_v)/3|_v^3,27|J_3(C_v)/27|_v^2)$. Since $I_3,J_3$ have degrees $4,6$,
\begin{equation*}
\prod_{v\mid\infty}\mathscr H_v(\det V_v)=(r/\delta)^{12}\prod_{v\mid\infty}\max(|4A^3|_v,|27B^2|_v)=(r/\delta)^{12}\Nm\fg^{12}H\ge(r/\delta)^{12}H .
\end{equation*}
At each place, an orthonormal basis of the real row span (a $K_v$-basis of the $K_v$-span of $V_{1,v},V_{2,v},V_{3,v}$, orthonormal for the Hermitian structure) has bounded determinant coefficients, and hence bounded $\mathscr H_v$. The substitution from this basis to the rows has determinant of absolute value $\|V_{1,v}\wedge V_{2,v}\wedge V_{3,v}\|$, and it multiplies $\mathscr H_v$ by the $12d_v$th power of this quantity. Consequently
\begin{equation*}
\Nm\mathfrak h_3\operatorname{covol}(B_3)=\operatorname{covol}\Big(\sum_i\OK V_i\Big)\asymp_K\prod_{v\mid\infty}\|V_{1,v}\wedge V_{2,v}\wedge V_{3,v}\|^{d_v}\gg (r/\delta)H^{1/12}\gg_{R_0}rT^{-\alpha},
\end{equation*}
using $\delta\asymp_Kw^{1/2}\ll T$ and $H^{1/12}\ge T^{1-\alpha}$. Since $\Nm\mathfrak h_3\le\Nm\mathfrak c_6\,r$, this proves \eqref{eq:R:12}.

Finally we count frames. Let $D_2\ll T^{C_3(\alpha+\tau)}$ be the norm-radius of Lemma~\ref{res:R:lemma:3}, increased to at least one. A span that contributes contains three $K$-independent vectors of norm-length $\le D_2$, so $\lambda_2(B_3),\lambda_3(B_3)\le D_2$, and by Lemma~\ref{lem:K-minima} and \eqref{eq:R:12} its first norm-minimum satisfies $\lambda_1(B_3)\gg T^{-\alpha}D_2^{-2}$. By Lemma~\ref{lem:K-minima} the $\mathbb Z$-minima of the rank-$3\nK$ lattice $B_3$ are then all at least $\gg(T^{-\alpha}D_2^{-2})^{1/\nK}$ in Euclidean length, and disjoint balls of half that radius show that each row has $O((1+T^{\alpha/\nK}D_2^{3/\nK})^{3\nK})=O((1+T^{\alpha}D_2^{3})^{3})$ choices in the Euclidean ball of radius $D_2^{1/\nK}$. Cubing proves the assertion about ordered frames.
\end{proof}

We now define the thin event that remains. Choose $\eta$ satisfying both Lemma~\ref{res:R:lemma:4} and the restriction $0<\eta<\min(1/10,\nu/[100(d'+1)])$ of Section~\ref{sec:aux56}, for its level-one constants $d',\nu$ (which depend only on $K$). Set $b_0=\eta/12$ and fix $0<\theta_0<b_0/200$. Put $L_*=T^{2\theta_0}$, $t_*=T^{-\eta}$ and $\sigma=T^{-2\eta}$. Take $\tau,\alpha$ so small that \eqref{eq:R:6} implies $w\ge T^{2-\theta_0}$, $m\le T^{\theta_0}$, $U<T^{\theta_0}$ for the least dyadic $U\ge r$, and $D_2\le L_*$. By \eqref{eq:R:6} we also have $w\le C_8T^2/U^2$ with a constant $C_8$ depending only on $K$ and $R_0$, because $r\le\Nm(48\mathfrak s_0)\le48^{\nK}s_0$. All the label hypotheses of Section~\ref{sec:aux56} now hold.

Let $W$ be the $\Kinf$-span of $\Lambda\cap B_{L_*}$, that is, the real span of the $K$-rational subspace spanned by the lattice vectors of norm-length at most $L_*$, and let $j'$ be its dimension over $K$. Put $A_*=\Lambda\cap W$ and $Q_*=\Lambda^{\vee,\mathrm{tr}}\cap W^{\perp_{\mathrm{tr}}}$, with the trace dual (for the pairing $\operatorname{Tr}_{\Kinf/\mathbb R}\operatorname{tr}(ZV)$) and annihilator of Section~\ref{sec:aux56}. Let $H_0=\operatorname{covol}(A_*)$, and let $S_\Gamma,B_\Gamma$ denote the first two norm-minima $\lambda_1(\Gamma),\lambda_2(\Gamma)$ of $\Gamma=A_*,Q_*$ when defined. Define the event $\mathcal D_*$ by
\begin{equation*}
4\le j'\le6,\qquad c_2T^{-1}L_*^{-2}\le\lambda_1(\Lambda)<\sigma,
\end{equation*}
with $c_2$ as in Section~\ref{sec:aux47} for our upper bound on $w$, together with all of the following conditions for both $\Gamma$:
\begin{equation*}
\begin{aligned}
 H_0&<T^{-b_0/10} S_\Gamma B_\Gamma,\\
 H_0&<T^{-b_0/2} S_\Gamma^2 &&\text{if a shortest vector has matrix rank at least two},\\
 H_0&<T^{-1/4} S_\Gamma &&\text{if a shortest vector has matrix rank one}.
\end{aligned}
\end{equation*}
Here the matrix rank of a vector of $\Lambda$ is the rank over $F$ of the corresponding element of $\Herm_3(F)$; a shortest vector is a vector attaining $\mu_1$. If there are tied shortest vectors of both types, both conditional lines apply. Write $\mathcal R_*$ for the original integral of Lemma~\ref{res:R:lemma:3}, after all its deletions, restricted to $\mathcal D_*$, with no finite or real upper replacements in this remainder. In particular, $\mathcal R_*$ includes the part of \eqref{eq:R:1} with exceptional primes of norm greater than $Y$ or with $n_\fp>Y$ at primes of norm at most $Y$, whenever it is retained by \eqref{eq:R:4}.

Finally we define the sum $\mathfrak S_*$, an unweighted sufficient criterion. For the labels $(\fm,\fl,\kappa,\fr,U)$ in the ranges of Section~\ref{sec:aux56} just specified, and any full projective $\OF$-module $P$, let $J_P^*$ be the paired probability integral, on $\mathcal D_*$, of the number of distinct $K$-rational three-spaces admitting an independent ordered triple in $\Lambda\cap B_{L_*}$ whose determinant is smooth, has no $K$-rational flex, and has no nonzero zero of sup size at most $T^{1/2}$ in the coordinates of that triple. Rationality here is always relative to the original form lattice, and the zero and flex tests use the determinant polynomial in triple coordinates (its common nonzero scalar in $\Kinf^\times$ is irrelevant). Put
\begin{equation}
\mathfrak S_* = \sum_{\fm,\fl,\kappa,\fr,U} w^4\sup_P J_P^*.\label{eq:R:13}
\end{equation}
The sum can include all dyadic $U$ and all integral ideals $\fr$ with $1\le\Nm\fr\le U$ in Section~\ref{sec:aux56}, with the constant $C_8$ there.

The next lemma transfers the thin integral to $\mathfrak S_*$.

\begin{lemma}\label{res:R:lemma:6}
 For all sufficiently small fixed $\tau$ and then $\alpha$ as above, the original integral of Lemma~\ref{res:R:lemma:3} on $\lambda_1(\Lambda)<t_*$ is $\mathcal R_*+o(T^{10})$. Moreover $0\le\mathcal R_*\ll T^{C_9(\tau+\alpha)}\mathfrak S_*$, with a constant $C_9$ depending only on $K$ and independent of the small exponents.
\end{lemma}

\begin{proof} We first prove a comparison valid on any event. For any measurable event in paired probability, each component integral on it is at most the integral on that event of the distinct-space count with the stated triple tests, multiplied by $\Nm(a)^4 T^{O(\alpha+\tau)}$ up to constants depending on $K$. To see this, apply Lemma~\ref{res:R:lemma:5} before integrating, use the divided real sup bound and the finite sup bound of Lemma~\ref{res:R:lemma:4}, and integrate the reduced first probability, of total mass at most one. In the first reductions one may use a single measurable fundamental representative of the first point, reindexing the integral frame sum; the constraints on the triple are those just established for it, not constraints carried over from a different triple. The paired variable and its lattice in \eqref{eq:R:7} are unchanged. The component masses sum to three, so for this coarse bound we use three times a module supremum.

For fixed $(\fm,\fl,\kappa,\fr,U)$ the possible $a$ are the elements with $(a)=\fm\fl\mathfrak s_0^2$, $a\in\kappa$ and $s_0\le T^\tau$ that lie in the balanced region of Section~\ref{sec:aux57}. Given $\mathfrak s_0$, the element $a$ is determined up to $\OK^{\times2}$ by its ideal and square class, and only $O_K(1)$ of these unit multiples are balanced. Hence there are $O_K(T^{2\tau})$ such $a$, and $\Nm(a)^4=w^4s_0^8\le w^4T^{8\tau}$. The remaining branch choices cost $T^{O(\tau)}$ by Lemma~\ref{res:R:lemma:3}. Thus, after summing, the comparison costs $T^{C_9(\tau+\alpha)}$ against the corresponding sum with weight $w^4$; on $\mathcal D_*$ this is the asserted bound for $\mathcal R_*$. The integrands used on the middle depths are bounded for fixed $T$, by packing at the positive lower cutoff.

It remains to show that the thin integral outside $\mathcal D_*$ is $o(T^{10})$. On the part of the thin event outside $4\le j'\le8$, $\lambda_1\ge c_2T^{-1}L_*^{-2}$, Section~\ref{sec:aux47} bounds the distinct-space integral by $O(T^{-a_0\eta})$ uniformly, for its constant $a_0>0$ (depending only on $K$), since $\theta_0<\eta/20$. The total weight satisfies $\sum w^4\ll_KT^{10}\log(2T)$. Indeed, for each $U$ and $\fm$, summing $(m\ell)^4$ over the squarefree ideals $\fl$ with $\ell\le C_8T^2/(mU^2)$ costs $O_K(T^{10}/(mU^{10}))$ by the ideal count of Lemma~\ref{lem:K-ideals}; there are at most $\#\mathcal S_K$ square classes $\kappa$ with a given ideal part (Lemma~\ref{lem:K-quadratic}), and $O_K(U)$ ideals $\fr$ with $\Nm\fr\le U$; finally $\sum_{\Nm\fm\le T^{\theta_0}}\Nm\fm^{-1}\ll_K\log(2T)$ and the sum over dyadic $U$ converges. On the middle depths, the complement of $\mathcal D_*$ is the union covered by Section~\ref{sec:aux56}: $j'=7,8$, the shallower range $\lambda_1\ge\sigma$, or one of the listed exceptions for the minima. Section~\ref{sec:aux56} bounds the sum of the corresponding suprema times $w^4$ by $O(T^{10-b_0/8})$ with the triple tests used here. Take $C_9(\tau+\alpha)<\min(a_0\eta,b_0/8)/2$. Both errors then save a power of $T$ after all multiplicities. We apply the comparison separately on each set and never use additivity of module suprema.
\end{proof}

\subsection{The resulting comparison}

We now combine the lemmas into the final inequality.

\begin{proposition}\label{res:R:proposition:7}
 In the full family,
\begin{equation}
\boxed{\displaystyle\frac{M_X}{N_X}\le12+O(\epsilon+Y^{-1})+\frac{\mathcal R_*}{N_X}+o(1).}\label{eq:R:14}
\end{equation}
Here, for each fixed radial choice and sufficiently large fixed $Y$, we fix the small-prime volume approximation of Lemma~\ref{res:R:lemma:4}, choose $\eta,\gamma$ small, then $\theta_0$, then $\tau$ sufficiently small and finally $\alpha$ sufficiently small, with $\beta=\alpha/20$, all depending on $K$, and we let $T\to\infty$ with all these choices fixed. In particular, a bound $\mathfrak S_*\ll T^{10-\delta_*}$ for some $\delta_*>0$ at these $\eta,\theta_0$, independent of $\tau,\alpha$, would suffice, after further decreasing the latter two exponents.
\end{proposition}

\begin{proof} Lemmas~\ref{res:R:lemma:2}--\ref{res:R:lemma:3} remove only $o(T^{10})$ from the original majorant. Lemma~\ref{res:R:lemma:4} bounds the thick term by \eqref{eq:R:8}, and Lemma~\ref{res:R:lemma:6} leaves only $\mathcal R_*$ up to $o(T^{10})$. Combining $P_X\le\mathcal C+o(T^{10})$ with Sections~\ref{sec:aux5} and~\ref{sec:aux6}, which give $N_X=(1+o(1))c_KT^{10}$ and $M_X=P_X+(6+o(1))N_X$, yields \eqref{eq:R:14} directly in the full family. Under the stated power estimate, choose also $C_9(\tau+\alpha)<\delta_*/2$, use Lemma~\ref{res:R:lemma:6}, and take the height limit followed by arbitrarily small $\epsilon$ and large $Y$.
\end{proof}

We can now complete the proof of Proposition~\ref{prop:aux65}.

\begin{proof} Lemma~\ref{res:R:lemma:1} constructs the polynomial $Q$. Lemma~\ref{res:R:lemma:2} imposes the restrictions \eqref{eq:R:4} up to $o(T^{10})$, and Lemma~\ref{res:R:lemma:3} imposes those on the reduced first pseudo-basis. The bound for the thick part is Lemma~\ref{res:R:lemma:4}, and Lemma~\ref{res:R:lemma:4a} bounds the contribution of the arithmetic failures to it. The assertions about $\mathcal R_*$ are Lemma~\ref{res:R:lemma:6}. The final inequality, and the sufficiency of a power saving for $\mathfrak S_*$, are Proposition~\ref{res:R:proposition:7}.
\end{proof}

\section{Reduction of the upper bound to a single remainder}\label{sec:reduction}

We now assemble the upper bound. By Lemma~\ref{res:main:lemma:1}, Theorem~\ref{thm:main} is equivalent to the statement that the average of $(s_2-1)(s_3-1)$ over $\mathcal E_K(X)$ tends to $6$, so for the upper bound it suffices to show that $\limsup P_X/N_X\le6$. The argument has two stages. In this section we bound $P_X$ by a weighted count of integral binary quartic forms over $K$, each weighted by the number of nonidentity $3$-Selmer elements of its curve, and rewrite this count, branch by branch, as an integral over Hermitian $\OK$-lattices attached to a quadratic extension $F$ of $K$. The results of Sections~\ref{sec:aux57} and~\ref{sec:aux65} show that the thick part of the integral contributes at most $6c_KT^{10}$, up to errors that can be made small, and that every thin configuration but one is negligible. Lemma~\ref{res:main:lemma:2} records the outcome: the upper bound is reduced to a single remainder $\mathcal R_*$, which is bounded by a count $\mathfrak S_*$ of $K$-rational three-spaces of short vectors in a unimodular Hermitian lattice. In Section~\ref{sec:upper} we show, using Sections~\ref{sec:aux71}--\ref{sec:aux82}, that $\mathfrak S_*$ saves a power of $T$, and we fix the parameters so that this saving exceeds every loss.

We specify the weighted sum and the space count once and for all, so that the test function and the averaging law stay the same throughout the argument. The radial strip majorant and the all-arithmetic comparison used below are proved in Sections~\ref{sec:aux57} and~\ref{sec:aux65}, respectively. Lengths are measured on the norm scale of Section~\ref{sec:aux65}, so that all exponents of $T$ below have the same values as for $K=\mathbb Q$.

\subsection{The weighted sum over binary quartic forms}

We begin with the radial strip majorant, which bounds $P_X$ by a sum over integral binary quartic forms. For $0<\epsilon<1/4$, choose $0<z_0<1/2$ with $z_0^2\le\epsilon$, and then a sufficiently large fixed $R_0$. The radial weight is
\begin{equation*}
h(l)=(1+2\epsilon)\,\varpi_K(R_0)^{-1}\mathbf1_{0<l\le R_0}
      +\tfrac12\mathbf1_{0<l<z_0},
\end{equation*}
with $\varpi_K(R_0)$ as in Section~\ref{sec:aux65}. We count binary quartic forms $f(x,y)=a x^4+b x^3 y+c x^2 y^2+dxy^3+e y^4$ in the lattices $V_\beta$ of Section~\ref{sec:aux40}, indexed by the classes $\beta$ of $\mathrm{PGL}_2$ over $\OK$, whose invariants are normalized by
\begin{equation*}
I=12ae-3bd+c^2=-48A,\qquad
 J=72ace+9bcd-27ad^2-27eb^2-2c^3=-1728B.
\end{equation*}
For these invariants, write $E_f$ for the curve $y^2=x^3+Ax+B$, where $A=-I/48$ and $B=-J/1728$.

The real weight is built from the bounded homogeneous real sections of Section~\ref{sec:aux40} and the action $f\cdot g=(\det g)^{-2}f(g\mathbf x)$ of $\mathrm{GL}_2(\Kinf)$. For a form $f$, we average $h(l(g))$, where $l(g)$ is the norm-length of $ge_1$, over the preimages of $f$ under the real sections with $|\det g|_v=1$ at every archimedean place, and restrict to the real soluble nonsingular forms in the height range with $a\ne0$ and $b/(4a)\in\mathcal P_K$; the result is the real weight $W_\infty$. At a prime $\fp$, let $K_\fp^{\circ}=\mathrm{PGL}_2(\mathcal O_\fp)$, and let $m_{2,\fp}=\bigl|\bigl\{gK_\fp^{\circ}:f\cdot g\text{ is integral}\bigr\}\bigr|$, where $g\in\mathrm{PGL}_2(K_\fp)$ and the cosets are the classes of the equivalence $g\sim gk$ for $k\in K_\fp^{\circ}$ (Section~\ref{sec:aux40}). The local weight is $w_\fp=1/m_{2,\fp}$ on the integral nonsingular locally soluble quartics whose invariants $(A,B)$ are $\fg$-minimal at $\fp$, and zero otherwise. Here local solubility refers to $z^2=f(x,y)$ with $(x,y)\ne(0,0)$. With these weights, Section~\ref{sec:aux57} gives
\begin{equation}
P_X\le\mathcal C+o(T^{10}),\qquad
 \mathcal C=\sum_f W_\infty(f)\prod_\fp w_\fp(f)\,
                 \frac{s_3(E_f)-1}{|E_f(K)[3]|},\label{eq:main:1}
\end{equation}
where the sum excludes quartics with a $K$-rational linear factor and curves with nontrivial $K$-rational two- or three-torsion. The excluded curves are harmless: Sections~\ref{sec:aux7} and~\ref{sec:aux39} bound the full mixed weight of the torsion loci by $o(T^{10})$. The sum $\mathcal C$ carries no additional periodization divisor.

\subsection{Cutoffs and parameters}

We now fix the parameters that cut the sum \eqref{eq:main:1} into ranges. They must be chosen in a definite order, which is recorded in Lemma~\ref{res:main:lemma:5}; here we only list the constraints they satisfy. All of them may depend on $K$.

Fix a sufficiently large integer $Y\ge5$ and the fixed small-prime volume precision of Section~\ref{sec:aux65}. Take $\eta,\gamma>0$ sufficiently small for Section~\ref{sec:aux65}, and in addition
\begin{equation}
0<\eta<\min\{1/10,\nu/[100(d_0+1)]\},\qquad b_0=\eta/12,
 \quad 0<\theta<b_0/200,\qquad L=T^{2\theta},\label{eq:main:2}
\end{equation}
where $d_0,\nu$ are the level-one constants from Section~\ref{sec:aux33} that are used in Sections~\ref{sec:aux56} and~\ref{sec:aux71}. In Section~\ref{sec:aux65} we use $\theta_0=\theta$. Later we choose a positive $\tau$ and then a positive $\alpha$, both sufficiently small, and put $\beta=\alpha/20$.

As in Lemma~\ref{res:R:lemma:2}, we prune each preimage by $l\ge T^{-\beta}$, and impose $\Nm(a)\ge T^{2-\alpha}$, $a\notin K^{\times2}$, and $H^{1/12}\ge T^{1-\alpha}$. Let $Q_{\rm poly}\in\mathbb Z[a,b,c,d,e]$ be the shear-invariant nonzero polynomial of Section~\ref{sec:aux65}; it is divisible by $a\Delta(f)$, where $\Delta(f)=(4I^3-J^2)/27$ is the discriminant of the quartic. We require $Q_{\rm poly}(f)\ne0$ and
\begin{equation}
\Nm\Big(\prod_{\fp\in S}\fp^{1+v_\fp(a)+v_\fp(Q_{\rm poly}(f))}\Big)\le T^\tau,
 \qquad S=\{\fp:\Nm\fp\le Y\}\cup\{\fp:\Nm\fp>Y,\ \fp^2\mid a\ \text{or}\ \fp\mid(a,b)\}.\label{eq:main:3}
\end{equation}
Condition \eqref{eq:main:3} is weaker than the good test of Section~\ref{sec:aux57}, which requires $v_\fp(a)\le Y$ for every $\fp$ of norm at most $Y$ and no prime of norm greater than $Y$ in $S$. Forms with high valuations at small primes, or with exceptional primes of norm above $Y$, stay in the count as long as they pass \eqref{eq:main:3}.

\subsection{Branches and the normalized frame integral}

Following Section~\ref{sec:aux65}, we split the pruned sum into branches and write each branch as an integral over a lattice of Hermitian nets over a quadratic extension of $K$, paired with a first substitution. We recall the notation, the local tests and the measures, and then display the resulting integral \eqref{eq:main:5}.

For a quartic with $a\ne0$, put
\begin{equation*}
u=\frac{3b^2-8ac}{48a},\qquad t=\frac{b^3-4abc+8a^2d}{64a^2},
 \qquad B=at^2-u^3-Au,
\end{equation*}
keeping the sign of $t$. Write $j_\fp=\max(0,-v_\fp(u))=2e_\fp+f_\fp$ with $f_\fp\in\{0,1\}$, and $j_\fp=0$ when $u=0$. Factor $(a)=\fk\mathfrak s_0^2$ with $\fk$ squarefree, and put
\begin{equation*}
\begin{gathered}
 \fl=\prod_\fp \fp^{f_\fp},\quad \fr=\prod_\fp \fp^{e_\fp},\quad \fm=\fk\fl^{-1},\qquad
 w=\Nm\fk=m\ell,\quad m=\Nm\fm,\ \ell=\Nm\fl,\ r=\Nm\fr,\ s_0=\Nm\mathfrak s_0,\\
 F=K(\sqrt a),\qquad \delta=\delta_F=2^{-\nK}|D_F|^{1/2}=|D_K|w^{1/2}/\Nm\fe_\kappa,
\end{gathered}
\end{equation*}
where $\kappa$ is the square class of $a$ and $\fe_\kappa\mid2$ is the ideal of Lemma~\ref{lem:K-quadratic}. The split case $a\in K^{\times2}$ has been removed by the pruning of Section~\ref{sec:aux65}; all archimedean signatures of $F$ remain. A branch records $a$, $(j_\fp)_\fp$ and the valuations $v_\fp(Q_{\rm poly})$ at the primes of $S$.

In the geometric section of Section~\ref{sec:aux40}, let $\omega\in F$ satisfy $\omega^2=a$. The section is given by the matrix
\begin{equation*}
\begin{pmatrix}x-uz&0&y+\omega tz\\0&-z&x\\y-\omega tz&x&ux+(u^2+A)z\end{pmatrix}.
\end{equation*}
The group acts by a first substitution $G$ and a paired congruence $H'$ with $\det G\,\Nm_{F/K}(\det H')=1$, and the action is taken modulo the central pairs $((\Nm_{F/K}\lambda)^{-1}1_3,\lambda1_3)$. On the geometric locus $tD\ne0$ where the first determinant is locally soluble, the finite test on a tensor $Z_\fp$ is the test \eqref{eq:R:2}:
\begin{equation}
F_{\fp,a,j_\fp}(Z_\fp)=\sum_{b\bmod 4a\mathcal O_\fp}
 w_\fp(f_b)\frac{\chi_\fp(Z_\fp)}{\kappa_\fp m_\fp(Z_\fp)}.\label{eq:main:4}
\end{equation}
Here $f_b$ is the quartic recovered from $a,b,u,t,A$ by the identities displayed above; the branch and valuation restrictions are imposed, and the test is zero off the locus and whenever one of its conditions fails.

Write $\mathcal O_{F,\fp}=\OF\otimes_{\OK}\mathcal O_\fp$ for the local algebra of integers. The lattice test $\chi_\fp$ on $Z_\fp$ first substitutes $D_\fp=\operatorname{diag}(\pi_\fp^{e_\fp-f_\fp},1,1)$ in the first variable column. The substituted tensor must have diagonal entries in $\mathcal O_\fp$, and its upper entries must lie in $\mathcal O_{F,\fp}+\rho_\fp\mathcal O_{F,\fp}$, where $\rho_\fp=\pi_\fp^{-f_\fp}\omega/\pi_\fp^{\lfloor v_\fp(a)/2\rfloor}$. These local modules are the completions of the fractional $\OF$-ideal $\fb=\mathfrak P_\fl^{-1}$ of Lemma~\ref{lem:K-quadratic}: the element $\omega/\pi_\fp^{\lfloor v_\fp(a)/2\rfloor}$ has valuation $0$ or $1/2$ according as $v_\fp(a)$ is even or odd, and $f_\fp=1$ forces $v_\fp(a)$ odd, so $\mathcal O_{F,\fp}+\rho_\fp\mathcal O_{F,\fp}$ is $\mathfrak P_\fp^{-1}$ if $\fp\mid\fl$ and $\mathcal O_{F,\fp}$ otherwise. If $e_\fp>0$, the tensor must in addition lie in the unit alternating chart, which is defined as follows. The trilinear form of a tensor $Z$ is $V^t Z(\mathbf x)U$, where $U,V$ are the two paired variable columns. The chart condition is that the trilinear form of the substituted tensor be congruent to $s\rho_\fp\det(\mathbf x,CU,\bar C V)$, with $s\in\mathcal O_\fp^\times$ and $C\in\mathrm{GL}_3(\mathcal O_{F,\fp})$, modulo $\fp^{e_\fp}$ times the specified coefficient lattice.

In \eqref{eq:main:4}, $m_\fp$ counts the homothety pairs that pass the test, and $\kappa_\fp$ is the volume of the integral compact subgroup conjugated by $(D_\fp,1)$, in the rational Haar normalization of Section~\ref{sec:aux57}; neither of them is the quartic multiplicity $m_{2,\fp}$. The sum over $b$ comes from the condition $b/(4a)\in\mathcal P_K$, which selects exactly one representative of each residue class modulo $4a\OK$. Since shears preserve the first column and the parameter restrictions, the Chinese remainder theorem gives \eqref{eq:main:4} as in Section~\ref{sec:aux65}. There is no second strip in the real integral.

We now describe the paired lattices. A full projective module $P$ is a finitely generated $\OF$-submodule of $F^3$ that spans $F^3$; it is then locally free of rank three at every finite prime. Its determinant ideal is $\bigwedge^3_{\OF}P\subset\bigwedge^3_F F^3\simeq F$; we write $\fa_P=\Nm_{F/K}(\det P)$ and $a_P=\Nm\fa_P$ for its absolute norm. The group $\mathrm{SL}(P)$ consists of the $\OF$-linear automorphisms of $P$ of $F$-determinant one. A Hermitian slice is a matrix satisfying $V=\bar V^t$, and a net is the linear matrix $\sum_i x_iV_i$ of three slices. For such $P$, let $\mathcal H(P)$ be the $\OK$-lattice of slices whose diagonal entries are locally integral and whose off-diagonal entries lie in $\fb=\mathfrak P_\fl^{-1}$, in local bases of the module. We use the Euclidean coordinates of Section~\ref{sec:aux27} at each archimedean place, and transport $K$-rational structures along with them. In these coordinates $\mathcal H(P)$ has covolume $(\delta/(\ell a_P))^3$ in $\Herm_3(\Finf)$, a real space of dimension $9\nK$. With $\Finf=F\otimes_{\mathbb Q}\mathbb R$, put
\begin{equation*}
\begin{gathered}
 M=\nu\,\bar g^t\mathcal H(P)g,\qquad
 N=M^{\vee,\mathrm{tr}}=\{Z:\operatorname{Tr}_{\Kinf/\mathbb R}\operatorname{tr}(ZV)\in\mathbb Z\text{ for all }V\in M\},
\end{gathered}
\end{equation*}
where $\nu\in\Kinf^\times$ is the balanced scalar of \eqref{eq:R:7}, with components $\nu_v=\sigma_v(\kappa_{\mathbf A})^{1/3}(r/\delta)^{1/(3\nK)}$. The lattice $M$ is unimodular, since $\prod_v|\nu_v|_v^{9}=(\ell a_P/\delta)^3$ cancels the covolume. The paired element $g$ is distributed according to the Haar probability on $\mathrm{SL}(P)\backslash\mathrm{SL}_3(\Finf)$, and we write $\mathbb E_P$ for expectations. In the first-column disintegration of Section~\ref{sec:aux42}, the volume before division is $\delta^8\zeta_F(2)\zeta_F(3)$. The first substitution $L_1$ is distributed separately, according to the Haar probability on $\mathrm{SL}(\mathfrak B_1)\backslash\mathrm{SL}_3(\Kinf)$ in the conventions of Section~\ref{sec:aux65}. Within a component the law is the product of the two. The component masses $\mu_c$, with the sum over modules included, total three for each nonsplit branch (Sections~\ref{sec:aux40} and~\ref{sec:aux65}).

In this notation, the retained integral restricted to a paired event $B'$ is
\begin{equation}
\begin{aligned}
\mathcal I(B')&=\sum_{\rm branches}\sum_c\mu_c\int\!\int
 \mathbf1_{B'}\sum_{\mathbf A\in\mathcal H(P)^3}\mathbf1_{\rm flags}
 \Phi_{a,T}\left((\delta/r)^{1/(3\nK)}\sum_i(L_1\mathbf x)_i V_i\right)\\
&\hphantom{{}=\sum_{\rm branches}\sum_c}\times
 \prod_\fp F_{\fp,a,j_\fp}(Z_\fp(\mathbf A,c))\,d\Pr\nolimits_P(g)\,d\Pr\nolimits_1(L_1),
\end{aligned}\label{eq:main:5}
\end{equation}
where $V_i=\nu\,\bar g^t\mathbf A_i g$ and the generator of each line is normalized as in Lemma~\ref{res:R:lemma:3}, so that its multiplier $\kappa_{\mathbf A}$ is balanced. The finite factors are the tests \eqref{eq:main:4}, transported to the local bases of the component as in \eqref{eq:R:7}. Explicitly, let $(G_\fp,H_\fp)_\fp$ be the representative of the component, and let $\mathfrak B_1\subset K^3$ be the projective $\OK$-module with completions $G_\fp D_\fp\mathcal O_\fp^3$; its determinant ideal is $\fr(\fl\fa_P)^{-1}$, and $P\otimes_{\OK}\mathcal O_\fp=H_\fp\mathcal O_{F,\fp}^3$. Writing $\mathbf A(\mathbf x)=\sum_i x_i\mathbf A_i$ for $\mathbf x$ in coordinates of $\mathfrak B_1$, the tensor $Z_\fp(\mathbf A,c)$ is the image of $\mathbf A$ under $(G_\fp,H_\fp)$ after the change from coordinates of $\mathfrak B_1\otimes\mathcal O_\fp$ to the standard ones. The indicator of the flags keeps all the original restrictions: the geometric, solubility, nonsingularity, height and minimality conditions, no $K$-rational flex of the first cubic, no $K$-rational linear factor of the quartic, and the torsion and pruning restrictions.

The real weight $\Phi_{a,T}$ is defined on the original real section and its orbit as follows. Take the fixed compact nonnegative group bump of integral one from Section~\ref{sec:aux57}, on the section scaled at each archimedean place by the first substitution $(T^{2/\nK}x,T^{3/\nK}y,z)$, the paired diagonal $(T^{-1/\nK},1,T^{-2/\nK})$ and the scalar $T^{1/(3\nK)}$. Average it over the finite stabilizer, and multiply by $\Nm(a)^4$ and by the length-pruned average over radial preimages, without the strip.

Finally, the first lattice $\mathfrak B_1$ in \eqref{eq:main:5} is reduced in the column metric $L_1^{-1}$ by the reduction theory of Lemma~\ref{lem:K-siegel}: we choose a pseudo-basis $(b_i,\mathfrak c_i)_{i\le3}$ of $\mathfrak B_1$, with the $\mathfrak c_i$ from the fixed set of representatives of Lemma~\ref{lem:K-balanced}, whose successive projections are, up to constants depending on $K$, balanced and of norm-lengths equal to the norm-minima, and whose upper triangular part is centered. We require that the ratio of the largest to the smallest projection be at most $T^\alpha$, and that the determinant have no nonzero zero $\sum_ix_ib_i$, $x_i\in\mathfrak c_i$, of sup size $\max_i\|x_i\|_\infty^{\nK}\le T^{1/2}$. These are the first-shape and zero deletions of Section~\ref{sec:aux65}; neither changes the paired metric.

\subsection{The sum over rational three-spaces}

The thin part of \eqref{eq:main:5} that survives the estimates of Section~\ref{sec:aux65} lives on a single event $E_*$ of the paired lattice. We now define this event and a count $\Xi$ of $K$-rational three-spaces of short vectors, in terms of which Lemma~\ref{res:main:lemma:2} bounds the remainder.

In the space sum we enlarge the labels to all
\begin{equation}
\begin{gathered}
 \fm,\fl\text{ squarefree integral ideals},\quad \fm+\fl\fr=\OK,\qquad \kappa\in K^\times/K^{\times2}\text{ with ideal part }\fm\fl,\ \kappa\ne1,\\
 T^{2-\theta}\le w=\Nm(\fm\fl)\le C_0T^2/U^2,\qquad
 \Nm\fm\le T^\theta,\qquad 1\le \Nm\fr\le U<T^\theta,\quad U=2^i,\ i\in\mathbb Z_{\ge0},
 \end{gathered}\label{eq:main:6}
\end{equation}
with $\fr$ an integral ideal and with a sufficiently large fixed $C_0$ depending on $K$. Let $B_L$ be the closed ball of norm-radius $L$ about the origin in the paired space. Write $W^{\perp_{\rm tr}}$ for the real subspace of those $Z$ such that $\operatorname{Tr}_{\Kinf/\mathbb R}\operatorname{tr}(ZV)=0$ for all $V\in W$. Define
\begin{equation*}
W=\Kinf\text{-span of }M\cap B_L,\quad j=\dim_KW,\quad n=9-j,
 \quad A_*=M\cap W,\quad Q=N\cap W^{\perp_{\rm tr}},\quad H_0=\operatorname{covol}(A_*).
\end{equation*}
The $\OK$-lattice $Q$ has rank $n$: since $W$ is spanned by lattice vectors, it is the real span of a $K$-rational subspace of dimension $j$, and its annihilator under the nondegenerate $K$-bilinear trace pairing is a $K$-rational subspace of dimension $9-j$, which meets $N$ in a lattice of full rank. We denote by $\lambda_i$ the norm-minima of Section~\ref{sec:aux65}, computed in the given Euclidean coordinates. For $\Gamma=A_*,Q$, write $S_\Gamma,B_\Gamma$ for the first two norm-minima of $\Gamma$ when they are defined. Set
\begin{equation*}
\mathcal D=\{4\le j\le8,\quad c_2 T^{-1}L^{-2}\le\lambda_1(M)<T^{-\eta}\}
\end{equation*}
with $c_2$ as in Section~\ref{sec:aux47}. Let $E_*$ be the event that $4\le j\le6$, that $c_2T^{-1}L^{-2}\le\lambda_1(M)<T^{-2\eta}$, and that for each $\Gamma=A_*,Q$
\begin{equation}
\begin{aligned}
 H_0&<T^{-b_0/10}S_\Gamma B_\Gamma,\\
 H_0&<T^{-b_0/2}S_\Gamma^2 &&\text{if any shortest vector has matrix rank at least two},\\
 H_0&<T^{-1/4}S_\Gamma &&\text{if any shortest vector has matrix rank one}.
 \end{aligned}\label{eq:main:7}
\end{equation}
If shortest vectors of both kinds exist, both conditional inequalities apply. The event $E_*$ is $\mathcal D\setminus E$ for the deletion event $E$ of Section~\ref{sec:aux56}. The cases $j=7,8$ are removed first, so that both second minima in \eqref{eq:main:7} exist, and each exception in Section~\ref{sec:aux56}, defined by a weak inequality on the upper side, is negated here by a strict inequality.

The count $\Xi$ is defined through determinant cubics, so we first fix conventions for ternary cubic forms. Write $I_3,J_3$ for the ternary cubic invariants in the normalization of Bhargava and Shankar~\cite{BS3}. They are polynomials with rational coefficients in the coefficients of the cubic, of degrees $4,6$, of weights $4,6$ under the determinant of a variable substitution, and take the values $-3A,-27B$ on $y^2z-x^3-Axz^2-Bz^3$. These properties determine them, since over an algebraic closure a smooth plane cubic has a flex and is therefore projectively equivalent to a Weierstrass cubic; in particular they apply verbatim to cubics over $K$, over its completions and over $\Kinf$. Multiplying a cubic by a scalar $q$ multiplies the two invariants by $q^4,q^6$. A determinant cubic is smooth if its zero locus in the projective plane over an algebraic closure is smooth. A $K$-rational flex is a $K$-rational point of this locus at which the tangent line has intersection multiplicity at least three. Zeros are tested on the three-variable polynomial as written, before projectivizing: every nonzero vector in the stated box is excluded, not only the vectors with a chosen affine coordinate equal to one.

Let $\Xi$ be the number of distinct $K$-rational three-spaces that are spanned by a $K$-independent triple in $M\cap B_L$ whose determinant cubic is smooth, has no $K$-rational flex, and has no nonzero zero $\mathbf x\in\OK^3$ of sup size $\le T^{1/2}$ in the coordinates of that same triple. Rationality is transported from $\mathcal H(P)$, and multiplying the polynomial by a common nonzero scalar does not affect these conditions. For paired events $B'\subset\mathcal D$ define
\begin{equation}
\mathfrak S(B')=\sum_{\eqref{eq:main:6}} w^4\sup_P\mathbb E_P[\Xi\mathbf1_{B'}],
 \qquad \mathfrak S_*=\mathfrak S(E_*),\qquad \mathcal R_*=\mathcal I(E_*).\label{eq:main:8}
\end{equation}

The next lemma reduces the upper bound to the remainder $\mathcal R_*$ and bounds this remainder by the space sum $\mathfrak S_*$.

\begin{lemma}\label{res:main:lemma:2}
With the choices above, for sufficiently small $\tau$ and then $\alpha$ as in Section~\ref{sec:aux65},
\begin{equation}
\frac{M_X}{N_X}\le 12+O(\epsilon)+O_h(Y^{-1})+
       \frac{\mathcal R_*}{N_X}+o(1),\qquad
 0\le\mathcal R_*\ll T^{C_9(\tau+\alpha)}\mathfrak S_* .\label{eq:main:9}
\end{equation}
Here $C_9$ depends only on $K$ and is independent of the two later small exponents. The bound includes both arithmetic outcomes, good and failing.
\end{lemma}

\begin{proof}
We combine the branch formula, the thick estimate, the saturation bound and the thin comparison of Section~\ref{sec:aux65}. What must be checked is that the thin remainder is controlled by the space sum \eqref{eq:main:8}. We do this in three steps: we show that the contributing labels satisfy \eqref{eq:main:6}, then compare the integral \eqref{eq:main:5} on a paired event with the count $\Xi$, and finally collect the remaining estimates of Section~\ref{sec:aux65}.

On contributing branches, Lemma~\ref{res:R:lemma:3} gives that $\fm$ and $\fl$ are squarefree, $\fm+\fl\fr=\OK$, $s_0,m\le T^\tau$, $\fr\mid48\mathfrak s_0$, and
\begin{equation*}
T^{2-\alpha-2\tau}\le w\ll_{R_0}T^2/s_0^2 .
\end{equation*}
Assign to each branch the least dyadic $U\ge r$, so that $U<2r\le2\cdot48^{\nK}s_0$. This gives the upper bound in \eqref{eq:main:6}, and $\alpha+2\tau<\theta$ gives all the other size restrictions for large $T$. The square class $\kappa$ of $a$ has ideal part $\fk=\fm\fl$ and is nontrivial. The enlarged label set may count a label more than once, but it omits none.

Next we compare with $\Xi$. In \eqref{eq:main:5}, before $L_1$ and the last scalar are applied, the rows are those of \eqref{eq:R:7}, of norm-lengths $\le D_2\ll_{R_0}T^{C_3(\tau+\alpha)}$ for some $D_2\ge1$. We choose $C_3(\tau+\alpha)<2\theta$, so that $D_2\le L$ for large $T$. In the same reduced pseudo-basis, the cubic
\begin{equation*}
C(\mathbf x)=\kappa_{\mathbf A}\det\mathbf A(\mathbf x),\qquad \sigma_v(C)=(\delta/r)^{1/\nK}\det\Big(\sum x_i V_{i,v}\Big)\quad(v\mid\infty),
\end{equation*}
is integral, smooth and free of $K$-rational flexes, with invariants $(-3A,-27B)$, by Lemma~\ref{res:R:lemma:3}. The local rounding to $\lceil e_\fp-3f_\fp/2\rceil=e_\fp-f_\fp$ in that proof applies to the summed coefficients in $K_\fp$, not to separate monomials over $F_\fp$. The reduced triple is $K$-independent: for a dependent triple the matrix vanishes at a kernel direction, which is then a singular point of the projective cubic. Hence the zero test in \eqref{eq:main:5} on this triple gives a witness for $\Xi$, with no further change of coordinates. (When $\mathfrak B_1$ is not free, the zero test on coordinates $x_i\in\mathfrak c_i$ is the one used in \eqref{eq:main:5}, and the same coordinates define the triple coordinates in $\Xi$; since the $\mathfrak c_i$ lie in a fixed finite set of integral ideals, the two tests agree up to replacing $T^{1/2}$ by a constant multiple, which Section~\ref{sec:aux44} allows.)

The integral \eqref{eq:main:5} counts frames, whereas $\Xi$ counts spaces, and this distinction is essential. Section~\ref{sec:aux62} applies to these integral cubics, since $w\ll_{R_0}T^2$, $H^{1/12}\ge T^{1-\alpha}$ and the curve is given by its $\fg$-minimal model. It shows, as in Lemma~\ref{res:R:lemma:5}, that the index ideal in the saturated span divides $\mathfrak c_6\fr$ for a fixed ideal $\mathfrak c_6$, that the saturated covolume is $\gg T^{-\alpha}$, and that the ordered multiplicity is bounded above by $O((1+T^\alpha D_2^3)^9)=T^{O(\tau+\alpha)}$. This cost uses the actual bound $D_2$, not $L$. The divided real and finite sup bounds of Section~\ref{sec:aux65} together cost at most $T^{O(\tau+\alpha)}$, after $\Nm(a)^4$ is extracted. Now fix a paired point and a first point with an allowed reduced pseudo-basis. Every contributing triple spans a space counted by $\Xi$ in that paired lattice, and each such space comes from at most the stated number of ordered triples. Hence the branch component with module $P$ contributes at most
\begin{equation*}
 \mu_c\,\Nm(a)^4 T^{O(\tau+\alpha)}\,\mathbb E_P[\Xi\mathbf1_{B'}].
\end{equation*}
Here the integral over the first substitution contributes at most one, because the indicator is a paired event. Since the component masses total three per branch, the sum over components is at most three times a supremum over modules. For a fixed label there are $O_K(T^{2\tau})$ choices of $a$, as in the proof of Lemma~\ref{res:R:lemma:6}, and $\Nm(a)^4=w^4s_0^8\le w^4T^{8\tau}$. The local choices for each $a$ cost $T^{O(\tau)}$ by Lemma~\ref{res:R:lemma:3}. Taking $B'=E_*$, we obtain the second inequality of \eqref{eq:main:9}, with all these losses included in $C_9$.

Finally, we collect the estimates of Section~\ref{sec:aux65}. The prunings of \eqref{eq:main:1} cost $o(T^{10})$. On $\lambda_1(M)\ge T^{-\eta}$, the integral \eqref{eq:main:5} is at most $(6+O(\epsilon)+O_h(Y^{-1}))c_KT^{10}+o(T^{10})$, and this bound includes the retained forms that fail the arithmetic tests. The thin contribution outside $\mathcal D$ is paid using Section~\ref{sec:aux47}, and that of $\mathcal D\setminus E_*$ using Section~\ref{sec:aux56}. Only \eqref{eq:main:5} on $E_*$ remains, and Lemma~\ref{res:main:lemma:1} yields \eqref{eq:main:9}. In particular, the constant $6$ for the nonidentity part is an upper estimate for the rational thick count; it is not inferred from an additive volume.
\end{proof}

\section{Short vectors in binary column modules}\label{sec:binary}

This section collects the lattice-point estimates behind the bound for the thin remainder in Sections~\ref{sec:aux80}--\ref{sec:aux82}. All of them concern short vectors in a projective $\OF$-module of rank two (a binary column module), or short tensors in the trace-dual annihilator $Q$ after a saturated $F$-line has been marked and unfolded. Throughout, $F=K[\theta]/(\theta^2-k)$ is the quadratic algebra of Section~\ref{sec:nets}, and in this section it is a field, that is, $k\notin K^{\times2}$.

Section~\ref{sec:binary:conv} fixes the way in which we measure lengths over $K$ and records four elementary facts about $\OK$-lattices that replace, in the present setting, the corresponding facts about lattices in the plane. In Section~\ref{sec:aux72} we bound the mean number of pairs of short vectors in a binary column module. Section~\ref{sec:aux73} bounds the probability that the Hermitian tensor lattice of such a module contains a short invertible tensor; the bound is capped, and its proof rests on counting residues of the relative norm form. Section~\ref{sec:aux70} describes the lattices that appear when a primitive dyad is marked, and bounds the probability of a further short tensor according to the rank of its projection to the complementary binary block. Finally, Section~\ref{sec:aux71} uses these estimates to remove three degenerate events from the thin remainder, and proves the lower bounds on the minima of $Q$ that Lemma~\ref{res:main:lemma:3} uses to split what remains into the three configurations of Sections~\ref{sec:aux80}--\ref{sec:aux82}.

\subsection{Normalized lengths and rank-one lattices}\label{sec:binary:conv}

All the real spaces of this section are $\Kinf$-modules: the column spaces $\Finf^n$, the spaces $\Herm_n(\Finf)$ of Hermitian tensors, and their subspaces spanned by $K$-rational vectors. Each carries a Euclidean norm $\|\cdot\|$, the sum over the archimedean places $v$ of $K$ of the squared norms of the components, computed in the orthogonal or unitary frames of Sections~\ref{sec:aux27} and~\ref{sec:aux42} (with the convention of Section~\ref{sec:Kprelim} that each complex place contributes through both of its embeddings). For a vector $x$ we call
\begin{equation*}
\|x\|_K=\|x\|^{\nK}
\end{equation*}
its normalized length, and we write $B(R)$ for the ball of normalized radius $R$, that is, the Euclidean ball of radius $R^{1/\nK}$. A real subspace of real dimension $d\nK$ meets $B(R)$ in a set of volume $\asymp_{K,d}R^{d}$. Unless the contrary is said, every length, radius and minimum in this section is normalized. The successive minima of an $\OK$-lattice are its $K$-minima in the sense of Lemma~\ref{lem:K-minima}, raised to the power $\nK$; thus for an $\OK$-lattice $\Lambda$ of rank $d$ with normalized minima $\lambda_1(\Lambda)\le\cdots\le\lambda_d(\Lambda)$ we have $\lambda_1(\Lambda)\cdots\lambda_d(\Lambda)\asymp_{K,d}\operatorname{covol}\Lambda$ by Lemma~\ref{lem:K-minima}. With this convention, every exponent in this section coincides with the corresponding exponent for $K=\mathbb Q$. All implied constants may depend on $K$ and on the archimedean type of $F$, of which there are finitely many.

For a column $x\in\Finf^n$ we write
\begin{equation*}
p(x)=\prod_{w}\|x_w\|^{[F_w:\mathbb R]},
\end{equation*}
the product running over the archimedean places $w$ of $F$; when $K=\mathbb Q$ this is the squared complex length of $x$ or the product of its lengths in the two real embeddings. If $x\in F^n$ is nonzero, multiplication by $x$ carries $\Finf$ onto the $\Finf$-line through $x$ and multiplies Lebesgue measure by a factor $\asymp p(x)$. By the arithmetic--geometric mean inequality, $p(x)\ll\|x\|^{2\nK}=\|x\|_K^2$. We write $\delta=\delta_F$ for the covolume of $\OF$ in $\Finf$ (Section~\ref{sec:Kprelim}) and $D=w^{1/2}$, where $w=\Nm\fk$; since $\delta_F=|D_K|w^{1/2}/\Nm\fe_k$ and $\fe_k\mid2$, we have $\delta\asymp_K D$. The height of an $\OF$-module of rank $d$ embedded in $\Finf^n$ is its real covolume divided by $\delta^d$.

The first fact is the integrality principle that replaces the statement that a nonzero integer has absolute value at least one.

\begin{lemma}\label{lem:bin-integral}
Let $\fa$ be a nonzero fractional ideal of $K$ and let $c\in\fa$. Suppose that $|c|_v\le\beta_v$ for every archimedean place $v$ of $K$. If $\prod_v\beta_v<\Nm\fa$, then $c=0$. In particular, if $c\in\fa$ is nonzero, then $\|c\|_K\gg_{K}\Nm\fa$.
\end{lemma}

\begin{proof}
If $c\ne0$, then $(c)\fa^{-1}$ is an integral ideal, so $\Nm\fa\le\Nm((c))=\prod_v|c|_v\le\prod_v\beta_v$. The second assertion follows with $\beta_v=\|c\|^{d_v}$, since $\prod_v\|c\|^{d_v}=\|c\|_K$.
\end{proof}

In the applications below the bounds $\beta_v$ are products of the Euclidean lengths at $v$ of the vectors involved. Since only the product over $v$ enters, Lemma~\ref{lem:bin-integral} applies to vectors that are not balanced, and the resulting lower bounds are lower bounds for the products of the normalized lengths.

The second fact is the ideal bound. Let $\fb$ be a fractional $\OF$-ideal and let $\xi\in\Finf^\times$. We call $\fb\xi\subset\Finf$ an embedded ideal; its height is $h=\Nm_{F/\mathbb Q}(\fb)\prod_w|\xi_w|_w$, so that its covolume is $\delta h$. Every nonzero element $y=\beta\xi$ of it satisfies
\begin{equation}
\|y\|_K^2\gg\prod_w|y_w|_w=|\Nm_{F/\mathbb Q}(\beta)|\prod_w|\xi_w|_w\ge h,\label{eq:bin:idealbound}
\end{equation}
by the arithmetic--geometric mean inequality and the integrality of $(\beta)\fb^{-1}$. Thus every nonzero element of an embedded ideal of height $h$ has normalized length $\gg\sqrt h$, uniformly in $F$. The same holds for an embedded rank-one $\OF$-module in $\Finf^n$, with $p$ in place of $\prod_w|\cdot|_w$.

The third fact replaces the count of lattice points of a plane lattice in a disc.

\begin{lemma}\label{lem:bin-ballcount}
Let $\Lambda$ be an $\OK$-lattice of rank $d$ in a real space of dimension $d\nK$, with normalized minima $\lambda_1\le\cdots\le\lambda_d$. Then for $R>0$ the number of nonzero points of $\Lambda$ in $B(R)$ is
\begin{equation*}
\ll_{K,d}\ \mathbf 1_{R\gg\lambda_1}\max_{1\le i\le d}\frac{R^i}{\lambda_1\cdots\lambda_i},
\end{equation*}
and every translate of $\Lambda$ has at most $1+\#(\Lambda\cap B(2^{\nK}R))$ points in $B(R)$. In particular, for $d=2$, a lattice of covolume $V$ whose shortest nonzero vector has normalized length $l$ has $O(R^2/V+R/l)$ nonzero points in $B(R)$, and a translate of it has $O(1+R^2/V+R/l)$ points there.
\end{lemma}

\begin{proof}
Regard $\Lambda$ as a lattice of rank $d\nK$ over $\mathbb Z$, with Euclidean successive minima $\lambda^{\mathbb Z}_1\le\cdots\le\lambda^{\mathbb Z}_{d\nK}$. By Lemma~\ref{lem:K-minima}, $\lambda^{\mathbb Z}_{(i-1)\nK+j}\asymp\lambda_i^{1/\nK}$ for $1\le j\le\nK$. If $R^{1/\nK}<\lambda^{\mathbb Z}_1$ there is no nonzero point. Otherwise Barroero and Widmer~\cite[Theorem~1.3]{BW}, applied to the family of Euclidean balls, bounds the number of points in the ball of radius $\rho=R^{1/\nK}$ by
\begin{equation*}
\ll\sum_{j=0}^{d\nK}\frac{\rho^j}{\lambda^{\mathbb Z}_1\cdots\lambda^{\mathbb Z}_j},
\end{equation*}
where the term $j=d\nK$ is the volume term. Write $j=(i-1)\nK+i'$ with $1\le i'\le\nK$. Since $\rho\gg\lambda^{\mathbb Z}_1$, each factor $\rho/\lambda^{\mathbb Z}_{l}$ with $l\le(i-1)\nK$ is grouped into complete blocks, and the incomplete block contributes $(\rho/\lambda_i^{1/\nK})^{i'}\ll\max(1,R/\lambda_i)$. Hence each term is $\ll\max(R^{i-1}/(\lambda_1\cdots\lambda_{i-1}),R^{i}/(\lambda_1\cdots\lambda_i))$, and the term $j=0$ is at most the term $i=1$ because $R\gg\lambda_1$. This gives the first bound. For a translate $y+\Lambda$, the differences of points of $(y+\Lambda)\cap B(R)$ with a fixed one lie in $\Lambda\cap B(2^{\nK}R)$, since the Euclidean radius doubles. The case $d=2$ follows from $\lambda_1\lambda_2\asymp V$.
\end{proof}

The fourth fact concerns rank-one $\OK$-lattices: the multiples of a primitive vector, or the diagonal entries of a tensor lattice in a fixed frame. Over $K$ such a lattice has infinitely many vectors of bounded norm when $\OK^\times$ is infinite, and we must choose the representatives that we call short.

\begin{lemma}\label{lem:bin-rankone}
Let $\Lambda=\fa\xi$, where $\fa$ is a fractional ideal of $K$ and $\xi$ is a vector in a real $\Kinf$-module with nonzero component $\xi_v$ at every archimedean place $v$. Put $V=\Nm\fa\prod_v\|\xi_v\|^{d_v}$, so that $\operatorname{covol}\Lambda\asymp_K V$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The shortest nonzero vector $c\xi$ of $\Lambda$ has normalized length $\asymp V$, and it is balanced: $\|c_v\xi_v\|^{\nK}\asymp V^{d_v}$ for every $v$. Every nonzero vector of $\Lambda$ has normalized length $\gg V$.
\item For $R>0$, the number of nonzero points of $\Lambda$ in $B(R)$ is $\ll\mathbf 1_{R\gg V}R/V$, and a translate of $\Lambda$ has $O(1+R/V)$ points in $B(R)$.
\item For $R,A>0$ the number of nonzero $c\xi\in\Lambda\cap B(R)$ with $\Nm\fa^{-1}\Nm(c)\le A$ is $\ll A\,(1+\log^+(R/V))^{r_1+r_2-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:K-balanced} we may write $\fa=\alpha\mathfrak c^{-1}$ with $\alpha$ balanced and $\mathfrak c$ in a fixed finite set of integral ideals. Every nonzero $c\in\fa$ satisfies $\prod_v|c_v|_v\ge\Nm\fa$, so $\|c\xi\|^{2}\ge\sum_v|c_v|^2\|\xi_v\|^2$ is at least a constant times $(\Nm\fa\prod_v\|\xi_v\|^{d_v})^{2/\nK}$ by the arithmetic--geometric mean inequality; this is the lower bound in (i). For the upper bound, choose by Lemma~\ref{lem:K-balanced} a unit $u$ such that $u\alpha_v\|\xi_v\|$ is balanced; then $c=u\alpha$ times a fixed element of $\mathfrak c$ gives a vector of normalized length $\ll V$ whose components at the places $v$ are of size $\asymp V^{d_v/\nK}$. This proves (i). Part (ii) is Lemma~\ref{lem:bin-ballcount} with $d=1$. For (iii), the ideals $(c)\fa^{-1}$ are integral of norm at most $A$, and there are $\ll A$ of them. For each, the admissible $c$ form one orbit under $\OK^\times$, and $c\xi\in B(R)$ forces $\log|u_v|_v\le\log(R/V)+O(1)$ at every place for the unit $u$ relating $c$ to a balanced generator. Since $\sum_v\log|u_v|_v=0$, the logarithmic image of $u$ lies in a simplex of size $O(1+\log^+(R/V))$ in the trace-zero hyperplane, which contains $\ll(1+\log^+(R/V))^{r_1+r_2-1}$ points of the unit lattice (each with $w_K$ preimages).
\end{proof}

In particular, whenever we speak below of a primitive dyad of length $S$, or of the primitive vector on a marked line, we take the shortest representative in the sense of Lemma~\ref{lem:bin-rankone}(i), so that its components at the archimedean places of $K$ have normalized sizes $\asymp S^{d_v/\nK}$. With this choice the length of a primitive dyad is determined by its $\OK$-line up to a bounded factor.

Finally, the logarithmic factor that appears in the line count over $F$ is
\begin{equation*}
\mathcal L_w=(\log 2w)^{2\nK-1}.
\end{equation*}
It bounds the residue of the Dedekind zeta function of $F$: by Louboutin's explicit bound \cite{Louboutin}, $\operatorname{Res}_{s=1}\zeta_F(s)\ll(\log|D_F|)^{2\nK-1}$, and $\log|D_F|\ll_K\log2w$. When $K=\mathbb Q$ it reduces to $\log2w$.

\subsection{Pairs of short vectors in binary column modules}\label{sec:aux72}

We begin with the simplest count: the mean number of pairs of short vectors in a random binary column module. It is used in Section~\ref{sec:aux81}, and in its field-independent form (Lemma~\ref{res:S:lemma:1}) for moving pencils in Section~\ref{sec:aux71}.

\begin{proposition}\label{prop:aux72}
 Let $k\in K^\times\smallsetminus K^{\times2}$, let $F=K(\sqrt k)$, and let $w=\Nm\fk$, $D=w^{1/2}$ and $\delta=\delta_F$ be as in Section~\ref{sec:binary:conv}. In the archimedean coordinates of Section~\ref{sec:aux42}, take a full projective rank-two $\OF$-module $\Lambda$ in a fixed real determinant frame of real covolume $V$, with the determinant-one Haar probability on the corresponding module quotient. For $u,v>0$, the mean number of ordered $F$-independent pairs of vectors of $\Lambda$ with normalized lengths $\le u$ and $\le v$, respectively, is $O((uv)^4/V^2+(uv)^3/V^{3/2})$, and such a pair exists only if $V\ll\delta^2(uv)^2$. The probability that $\Lambda$ contains two vectors of these lengths that are independent over $K$ but dependent over $F$ is $O(\mathcal L_w(uv)^2/(DV))$. The implied constants depend only on $K$; they are uniform in the module and in $F$.
\end{proposition}

\begin{proof} Lengths are normalized Euclidean lengths in the unitary frames at the places of $F$ that are complex, and in orthogonal frames at the real places; they differ from the coordinates of Section~\ref{sec:aux42} by factors depending only on $K$. We first prove the bound on $V$ and the bound for $F$-dependent pairs, and then the mean bound for $F$-independent pairs.

For an $F$-independent pair $x,y$, the real covolume of its free $\OF$-span $\OF x\oplus\OF y$ equals $\delta^2$ times $\prod_w|\det(x_w,y_w)|_w$, the absolute value of the norm of the two-column determinant. To see this, note that the real determinant of the column map $\Finf^2\to\Finf^2$ given by $(x,y)$ is the product over the archimedean places $w$ of $F$ of $|\det(x_w,y_w)|_w$ (a real determinant or a squared complex modulus). By Hadamard's inequality at each place, $|\det(x_w,y_w)|_w\le(\|x_w\|\|y_w\|)^{[F_w:\mathbb R]}$, and the product over $w$ is $p(x)p(y)\ll\|x\|_K^2\|y\|_K^2\le(uv)^2$. Since the span has index at least one in $\Lambda$, its covolume bounds $V$ from above. This proves $V\ll\delta^2(uv)^2$.

Now consider a pair $x,y$ that is independent over $K$ but dependent over $F$. It lies on one $F$-line, and $\OK x+\OK y$ is a sublattice of full rank in the rank-one $\OF$-module $\Lambda_1$ obtained by saturating that line in $\Lambda$; note that $\Lambda_1$ has rank two over $\OK$. The real covolume of $\OK x+\OK y$ is at most a constant times $\|x\|^{\nK}\|y\|^{\nK}\le uv$: it is spanned over $\mathbb Z$ by the vectors $\omega_ix,\omega_iy$ for an integral basis $(\omega_i)$ of $\OK$, whose lengths are at most a constant times $\|x\|$ and $\|y\|$. Hence $\Lambda_1$ has covolume $\ll uv$ and height $\ll uv/\delta$. Scaling all vectors by the common real factor $(\delta^2/V)^{1/(4\nK)}$ takes the module from real covolume $V$ to $\delta^2$ and multiplies the heights of lines by $\delta/\sqrt V$. The line count of Lemma~\ref{res:U:lemma:1} for a height-one binary module, applied with $n=2$ and $Z\asymp uv/\sqrt V$, bounds the expected number of eligible lines by $O(\mathcal L_w\delta^{-1}(uv/\sqrt V)^2)$, which suffices since $\delta\asymp D$.

It remains to bound the mean for $F$-independent pairs. In this computation we write $a=u$ and $b'=v$, the notation of Lemma~\ref{res:S:lemma:1}. We use the column convention, inverting the quotient if necessary, and unfold the first vector $f$ by the identity \eqref{eq:Q1:6} of Section~\ref{sec:aux42}. Because we count all ordered pairs, all vectors $f$ are counted, including all of their multiples by units of $\OF$, and no fundamental domain for the units is needed. For each integral content ideal $I$ of $\OF$, with $s=\Nm_{F/\mathbb Q}I$, the intensity of the vectors $f$ of content $I$ is $df/(V\zeta_F(2)s^2)$ with respect to Lebesgue measure on $\Finf^2$. Indeed, in a frame of determinant ideal norm $a_\Lambda$ the stabilizer volume is $\delta/(s^2a_\Lambda)$ and the quotient volume is $\delta^3\zeta_F(2)$, while the fixed real change of determinant multiplies $\delta^2a_\Lambda$ into $V$. Put $h=p(f)$; the null set where some component $f_w$ vanishes can be discarded. The saturated line $I^{-1}f$ is an embedded ideal of area $V_1\asymp\delta h/s$, and the orthogonal quotient line has area $V_2=V/V_1$. This quotient is the actual complement, of determinant class $[I\det\Lambda]$ with its prescribed frame, so its class depends on $I$.

The quotient line is an embedded rank-one $\OF$-module, hence an $\OK$-lattice of rank two. By \eqref{eq:bin:idealbound}, its nonzero vectors have normalized length $\gg\sqrt{V_2/\delta}$, since its height is $\asymp V_2/\delta$. By Lemma~\ref{lem:bin-ballcount} with $d=2$, the number of nonzero quotient points of normalized length $\le b'$ is therefore
\begin{equation*}
\ll (b')^2/V_2+b'\sqrt{\delta/V_2}.
\end{equation*}
For each nonzero point, the possible lifts form a translate of the saturated line lattice, and in the average over the row torus this translate is uniformly distributed modulo that lattice. To see this, note that the row lattice is $\operatorname{Hom}_{\OF}(\Lambda/(I^{-1}f),I^{-1}f)$ in the splitting of Section~\ref{sec:aux42}. Evaluation at the point maps the real row space onto the real line space, because the point is nonzero in each archimedean component, and it carries the row lattice into the line lattice. The induced surjective homomorphism of tori pushes Haar measure to Haar measure, by translation invariance. Since the expected number of points of a uniformly random translate of a lattice in a region is the volume of the region divided by the covolume, the expected number of lifts of normalized length $\le b'$ is at most $C(b')^2/V_1$. The conditional expected number of second vectors is consequently
\begin{equation*}
\ll (b')^4/V+(b')^3\sqrt{s}/\sqrt{Vh}.
\end{equation*}

Finally,
\begin{equation*}
\int_{\|f\|_K\le a}h^{-1/2}\,df\ll a^3 .
\end{equation*}
To see this, enlarge the ball to the product over the places $w$ of $F$ of the balls of Euclidean radius $\rho=a^{1/\nK}$ in $F_w^2$, which have real dimension $2[F_w:\mathbb R]$. The integral factors, and the factor at $w$ is $\int_{\|f_w\|\le\rho}\|f_w\|^{-[F_w:\mathbb R]/2}df_w\asymp\rho^{3[F_w:\mathbb R]/2}$. Since $\sum_w[F_w:\mathbb R]=2\nK$, the product is $\asymp\rho^{3\nK}=a^3$. We integrate the two terms against the intensity above and sum over $I$, using
\begin{equation*}
\sum_I(\Nm_{F/\mathbb Q} I)^{-3/2}=\zeta_F(3/2)\le\zeta_K(3/2)^2 .
\end{equation*}
The last inequality holds because each prime $\fp$ of $K$ has at most two primes of $F$ above it, and the local factor of $\zeta_F$ at $\fp$ is at most $(1-\Nm\fp^{-3/2})^{-2}$ whether $\fp$ splits, is inert, or ramifies. Similarly $\zeta_F(2)\le\zeta_K(2)^2$. This proves the mean bound for $F$-independent pairs.
\end{proof}

\subsection{The capped binary tensor estimate}\label{sec:aux73}

We next bound the probability that the Hermitian tensor lattice of a random binary column module contains a short invertible tensor. After a line has been marked and the complementary block projected, this estimate controls the invertible projections, in Lemma~\ref{res:P:lemma:1} below and in Sections~\ref{sec:aux80} and~\ref{sec:aux81}. The unfolding lemma proved along the way (Lemma~\ref{res:U:lemma:1}) is used again in the later sections.

\begin{proposition}\label{prop:aux73}
 Let $k\in K^\times\smallsetminus K^{\times2}$, and let $F=K(\sqrt k)$, $w=\Nm\fk$, $D=w^{1/2}$ and $\delta=\delta_F$ be as in Section~\ref{sec:binary:conv}. Suppose that $T\ge2$ and $w\le C_0T^2$ for a fixed $C_0$. Let $V$ be a full projective rank-two column $\OF$-module in an archimedean determinant frame of height one (that is, of real covolume $\delta^2$), with the determinant-fixed Haar probability of Section~\ref{sec:aux42}. In the ordinary Hermitian tensor lattice of this module, whose local diagonal entries are integral over $\mathcal O_\fp$ and whose upper off-diagonal entries lie in $\mathcal O_{F,\fp}=\OF\otimes_{\OK}\mathcal O_\fp$, let $n(R)$ count the invertible tensors of normalized length at most $R$, where $0\le R\le T^C$. Then for fixed $C,B,\epsilon>0$ and $0\le z\le1$ we have
\begin{equation*}
\mathbb E\min(1,z\,n(R))\ll_{K,C_0,C,B,\epsilon}T^\epsilon zR^4/D+T^{-B},
\end{equation*}
uniformly in $V$. The cap at one is essential: this is not a bound for the first moment of $n(R)$.
\end{proposition}

Before proving Proposition~\ref{prop:aux73} we fix conventions and record the unfolding lemma on which the proof rests. Lengths are normalized as in Section~\ref{sec:binary:conv}, and $p(x)$ is the norm of a column defined there. We write $\Nm I=\Nm_{F/\mathbb Q}I$ for the absolute norm of a nonzero fractional $\OF$-ideal $I$. We use unitary frames at the complex places of $F$ and orthogonal frames at the real places; the norms in such frames are comparable, with constants depending only on $K$, to the Euclidean norms of Section~\ref{sec:aux27}, also on the trace dual. We recall three facts. First, an embedded column $\OF$-module of rank $n$ and height $a$ has real covolume $\delta^na$, and the heights of a saturated submodule and of its orthogonal quotient multiply (Section~\ref{sec:aux46}). Second, an embedded ideal of height $h$ has covolume $\delta h$, and every nonzero element of it has normalized length $\gg\sqrt h$, by \eqref{eq:bin:idealbound}. Third, by Lemma~\ref{lem:bin-ballcount}, an $\OK$-lattice of rank two with covolume $V$ and shortest normalized length $l$ has $O(R^2/V+R/l)$ nonzero points in $B(R)$.

The next lemma is the marking convention. It gives the density of marks by vectors of fixed content, and it allows tests to be integrated against the unfolded quotient and the row shear.

\begin{lemma}\label{res:U:lemma:1}
 In the Haar law on a determinant-fixed column $\OF$-module of rank $n=2,3$ and height one, a sum over saturated $F$-lines of height $\le Z$ has mean $\ll\mathcal L_w\delta^{1-n}Z^n$. In this upper bound one may integrate a nonnegative fiber test against the determinant-fixed binary quotient probability for $n=3$, and against Haar probability of the row shear modulo the integral row lattice for both values of $n$. More precisely, the mark by all nonzero vectors $x$ of fixed content ideal $I$ has column density $\delta^{-n}(\Nm I)^{-n}/\zeta_F(n)$ with respect to Lebesgue measure on $\Finf^n$, and the height of the line through $x$ is $\asymp p(x)/\Nm I$.
\end{lemma}

\begin{proof} The column density is the first-column unfolding \eqref{eq:Q1:6} of Section~\ref{sec:aux42}, before summing over the content. In a splitting $I^{-1}x\oplus Q$ the stabilizer row is $\operatorname{Hom}(Q,I^{-1}x)$, and its real coordinates carry Lebesgue measure; reducing the binary block first leaves the row uniform modulo this lattice. Concretely, in the embedded orthogonal frames the shear is a map from the projected module to the marked line, taken modulo the maps that carry that module into the line lattice. The same argument works in any fixed real determinant frame, by transporting the test. We use the same disintegration for a fixed ideal twist of a binary module, since local cancellation leaves its determinant-one automorphism group unchanged. Dualizing a module transports the Haar law by the inverse transpose. The height of $I^{-1}x$ is its covolume divided by $\delta$, which is $\asymp p(x)/\Nm I$ by Section~\ref{sec:binary:conv}.

It remains to bound the mean number of lines. We must count each line once, and since $\OF^\times$ may be infinite we do this with generators. Fix integral ideals $I_1,\dots,I_{h_F}$ of $\OF$ representing the ideal classes of $F$. Let $\ell$ be a saturated line, and let $\Lambda_\ell$ be its intersection with the module; it is a projective $\OF$-module of rank one, isomorphic to an ideal $\mathfrak J$. Because $\Lambda_\ell$ is a direct summand, the content of a vector of $\Lambda_\ell$ in the module equals its content in $\Lambda_\ell$, and the vectors $\beta\in\mathfrak J$ have contents $(\beta)\mathfrak J^{-1}$. These contents run through the integral ideals in the class of $\mathfrak J^{-1}$, so exactly one representative $I_c$ occurs, and the vectors of $\Lambda_\ell$ of content $I_c$ form a single orbit of $\OF^\times$. Hence the number of lines of height $\le Z$ is the sum over $c$ of the number of $\OF^\times$-orbits of vectors $x$ of content $I_c$ with $p(x)\ll Z\Nm I_c$. By the column density, the mean of this sum is at most
\begin{equation*}
\sum_{c}\frac{\delta^{-n}}{(\Nm I_c)^{n}\zeta_F(n)}\operatorname{vol}\bigl(\{x\in\Finf^n:p(x)\ll Z\Nm I_c\}/\OF^\times\bigr).
\end{equation*}
We compute the volume in polar coordinates at each archimedean place $w$ of $F$. Put $t_w=\|x_w\|^{[F_w:\mathbb R]}$; the image of Lebesgue measure on $F_w^n$ is a constant times $t_w^{n}\,d\log t_w$ times the measure on the unit sphere. A unit $\varepsilon$ multiplies $t_w$ by $|\varepsilon|_w$, so a fundamental domain for $\OF^\times$ is described, up to the finite group of roots of unity of order $w_F$, by a fundamental parallelotope of the unit lattice in the hyperplane $\sum_w\log t_w=\text{constant}$. Integrating first over this parallelotope and then over $\log p(x)=\sum_w\log t_w\le\log(Z\Nm I_c)+O(1)$ gives
\begin{equation*}
\operatorname{vol}\bigl(\{x:p(x)\ll Z\Nm I_c\}/\OF^\times\bigr)\ll\frac{R_F}{w_F}\,(Z\Nm I_c)^n .
\end{equation*}
Summing over the $h_F$ classes, and using $\zeta_F(n)\ge1$ and the class number formula, which gives $h_FR_F/w_F\asymp\operatorname{Res}_{s=1}\zeta_F(s)\,|D_F|^{1/2}\asymp\operatorname{Res}_{s=1}\zeta_F(s)\,\delta$ with constants depending only on the archimedean type of $F$, we find that the mean is $\ll\operatorname{Res}_{s=1}\zeta_F(s)\,\delta^{1-n}Z^n\ll\mathcal L_w\delta^{1-n}Z^n$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:aux73}] We mark a short vector of $V$ and discard the marks of small height. We then count tensors in coordinates adapted to the marked line, separately for zero and for nonzero lower diagonal entry.

The determinant of a tensor lies in a fixed fractional ideal of $K$ in the embedded coordinates, since the height-one normalization makes the real change of frame cancel the norm of the finite determinant ideal. By Lemma~\ref{lem:bin-integral}, an invertible tensor therefore has normalized length $\gg1$, and we need only consider $R\gg1$. Put $Y=T^J$ for a sufficiently large fixed $J=J(C,B)$. For large $T$, every such $V$ contains $\gg Y^4/\delta^2$ nonzero vectors in $B(Y)$: a translate of $B(Y/2^{\nK})$ contains at least its volume divided by the covolume many points, and we subtract one point. We insert all of these vectors as marks, with weight $O(\delta^2/Y^4)$ each, and apply Lemma~\ref{res:U:lemma:1}. The total weighted mean of the marks is bounded. The marks with $h=p(x)/\Nm I<Y$ have weighted mean $O(Y^{-1/4})$. Indeed, the marks with $\Nm I>Y^{1/2}$ contribute $\ll\sum_I(\Nm I)^{-2}\mathbf 1_{\Nm I>Y^{1/2}}\ll Y^{-1/4}\zeta_F(3/2)\le Y^{-1/4}\zeta_K(3/2)^2$. For the others $p(x)<Y^{3/2}$, while $\|x\|_K\le Y$. Write $x$ in the product of the balls of Euclidean radius $Y^{1/\nK}$ at the places $w$ of $F$ and put $Z_w=\|x_w\|^{[F_w:\mathbb R]}/Y^{[F_w:\mathbb R]/\nK}$. For uniformly distributed $x$, the variables $Z_w$ are independent and $\Pr(Z_w\le\sigma)=\sigma^2$, since $F_w^2$ has real dimension $2[F_w:\mathbb R]$. The event $p(x)<Y^{3/2}$ is $\prod_wZ_w<Y^{-1/2}$, and the product of at most $2\nK$ such variables is below $\sigma$ with probability $\ll\sigma^2(1+\log(1/\sigma))^{2\nK-1}$. With $\sigma=Y^{-1/2}$ this volume fraction is $O(Y^{-1/2})$.

Now fix a mark with $Y\le h\ll Y^2$, and fix the remaining columns. We take the generator $x$ of the marked line balanced over $K$: replacing $x$ by $\varepsilon x$ with $\varepsilon\in\OK^\times$ multiplies the place-$v$ factor $\prod_{w\mid v}\|x_w\|^{[F_w:\mathbb R]}$ of $p(x)$ by $|\varepsilon|_v^2$, so by Lemma~\ref{lem:K-balanced} we may assume that these factors are $\asymp h^{d_v/\nK}$, up to the fixed ideal factor. Write $\mathbf h\in\Kinf$ for the positive element with these components. Before the row shear we write the tensors in orthogonal coordinates as
\begin{equation*}
\begin{pmatrix} \pm\mathbf h b & u\\ \bar u & \pm a/\mathbf h\end{pmatrix},\qquad a\in\fa_1,\quad b\in\fa_2,\quad u\in J_0,
\end{equation*}
where $\fa_1,\fa_2$ are fractional ideals of $K$ from a fixed finite set, and $J_0$ is an embedded $\OF$-ideal. Here and below the signs can be absorbed into $a,b$. The off-diagonal lattice $J_0$ has height one, because the line and the quotient have heights $h$ and $1/h$. Its relative norm $q(u)=u\bar u\in\Kinf$ takes values, on $J_0$, in a fixed fractional ideal of $K$; locally at each prime it is a unit times the norm form $\Nm_{F_\fp/K_\fp}$ on $\mathcal O_{F,\fp}$: in ideal frames it is the relative norm divided by the relative norm of the ideal, up to sign. The shear adds $at$ to $u$, where $t$ is uniform modulo $J_0$. To check this period, write the line and the quotient as embedded ideals $I_1,I_2$, including their real frame scalars. The shear lattice is $I_1I_2^{-1}$, and multiplication by the primitive quotient diagonal $\pm1/\mathbf h$ turns it into $I_1\bar I_2=J_0$, since $I_2\bar I_2$ is the extension of an ideal of $K$ with scalar $1/\mathbf h$. The determinant remains $ab-q(u)$.

Consider first $a=0$. Then $u\ne0$ is unchanged by the shear. By the ideal bound, the shortest normalized length in $J_0$ is $\gg1$, and by Lemma~\ref{lem:bin-ballcount} there are $O(R^2)$ possibilities for $u$, since $R\gg1$. For each $u$, the top diagonal entry varies uniformly modulo the rank-one $\OK$-lattice $\mathbf h\fa_2$, of covolume $\asymp h$: its shear is a nonzero trace-linear functional with periods in that lattice, so it maps onto the real torus $\Kinf/\mathbf h\fa_2$. The expected number of admissible $b$ is therefore $O(R/h)$, and the total mean is $O(R^3/h)$, which is negligible once $J$ is chosen.

Now let $a\ne0$. Since $a/\mathbf h$ has normalized length at most $R$, the element $a$ satisfies $\|a\|_K\ll Rh$. Fix the nonzero determinant $n=ab-q(u)$; it lies in a fixed fractional ideal and has normalized length $\ll R^2$, so by Lemma~\ref{lem:bin-rankone}(ii) there are $O(R^2)$ choices of $n$. The possible residues of $u$ modulo $aJ_0$ satisfy $q(u)\equiv-n$ modulo $a$ (in the fixed fractional ideal), and each $u$ allows at most one $b$. We claim that the number of residues is $O_\epsilon(\Nm(a)^{1+\epsilon})$, uniformly in $F$, where $\Nm(a)=\prod_v|a_v|_v$ (more precisely the norm of the ideal generated by $a$ relative to $\fa_1$). By the Chinese remainder theorem it suffices to consider a prime power $\fp^e$ exactly dividing $a$, and to show that the number of $u\in\mathcal O_{F,\fp}/\fp^e\mathcal O_{F,\fp}$ with prescribed norm modulo $\fp^e$ is at most $C'(e+1)\Nm\fp^e$, where $C'$ depends only on $K$ and is $1$ for $\fp\nmid2$. Put $q_\fp=\Nm\fp$. If $\fp$ splits in $F$, the norm is the product of two coordinates; stratifying the first coordinate by its truncated valuation $i$ shows that the product congruence has at most $(e+1)q_\fp^e$ solutions. If $\fp$ is inert or ramified, let $f=2$ or $1$ be the residue degree. A norm divisible by $\fp^e$ requires prime-ideal order at least $\lceil e/f\rceil$, which allows at most $q_\fp^e$ residues. A norm of valuation $i<e$ requires order $i/f$, which must be an integer, and allows at most $q_\fp^{2e-i}$ residues. Multiplication by scalar units of $\mathcal O_\fp$ modulo $\fp^e$ acts on these residues and multiplies their norms by squares. The orbit of any norm of valuation $i$ has size $\gg q_\fp^{e-i}$, because a unit square has $O_K(1)$ square roots modulo $\fp^{e-i}$: if $x^2\equiv y^2$ with $x,y$ units, then $(x-y)(x+y)\equiv0$, and since $(x+y)-(x-y)=2y$ has valuation $v_\fp(2)$, one of the two factors has valuation at most $v_\fp(2)$; thus $x\equiv\pm y$ modulo $\fp^{e-i-v_\fp(2)}$, which leaves at most $2q_\fp^{v_\fp(2)}$ possibilities. Thus each fiber of the norm has $O_K(q_\fp^e)$ elements. Multiplying over $\fp^e\Vert a$, we obtain the claim, since $\prod_{\fp^e\Vert a}C'(e+1)\ll_\epsilon\Nm(a)^\epsilon$: all primes of sufficiently large norm can be absorbed, and the finitely many remaining factors are bounded.

For each residue, summing over its translates under $aJ_0$ and averaging over the shear gives $O(R^2/(\delta\Nm(a)^2))$, by comparing volumes: the lattice $aJ_0$ has covolume $\asymp\delta\Nm(a)^2$, because multiplication by $a\in\Kinf$ multiplies Lebesgue measure on $\Finf$ by $\Nm(a)^2$. Here we drop the bound on the top diagonal entry. We sum over $a$ in dyadic ranges $\Nm(a)\asymp A$ with $A\ll Rh\ll T^{C+2J}$: by Lemma~\ref{lem:bin-rankone}(iii), with the lattice $\fa_1$ and $\|a\|_K\ll Rh$, each range contains $\ll A(\log T)^{r_1+r_2-1}$ elements $a$. Choosing the divisor exponent sufficiently small, we obtain
\begin{equation*}
\ll R^2\sum_{A}A(\log T)^{r_1+r_2-1}A^{1+\epsilon}\frac{R^2}{\delta A^2}\ll_\epsilon T^\epsilon\frac{R^4}{D}.
\end{equation*}
Finally, we use $\min(1,zn)\le zn$ on the good marks and the bound one on the discarded marks. This proves the stated bound for $\mathbb E\min(1,z\,n(R))$.
\end{proof}

\subsection{Projection and shear estimates at a marked line}\label{sec:aux70}

This subsection describes what remains of the dual lattice $N$ after a primitive dyad has been marked and the binary block on its annihilator plane has been split off. We then bound the probability of a further short tensor in the unfolded fiber over a marked dual dyad (Lemma~\ref{res:P:lemma:1}). These bounds are used for the dyad first vectors of Section~\ref{sec:aux81}. The arguments involve only projection and shear calculations in the determinant-fixed column law, carried out at each archimedean place of $K$, together with the conventions of Section~\ref{sec:binary:conv}.

We work in the height-one embedded convention of Section~\ref{sec:aux46}. Write $c_0^3=\delta/\ell$, where $\ell=\Nm\fl$, and let the raw off-diagonal ideal $\mathfrak j$ have absolute norm $\asymp1/m$, where $m=\Nm\fm$. The height of a column $\OF$-module of rank $d$ is its real covolume divided by $\delta^d$. A marked line is a saturated $F$-line. In its unfolding we use the determinant-fixed module law on the quotient and the uniform row shear of Section~\ref{sec:aux42}, with the line intensities of Lemma~\ref{res:U:lemma:1}. For tests on invertible binary tensors we use Proposition~\ref{prop:aux73}.

Suppose that a primitive primal dyad of length $\asymp A$ is marked; as agreed in Section~\ref{sec:binary:conv}, it is the balanced shortest representative of its $\OK$-line. The binary block of the dual lattice supported on its annihilator plane $V$ has projected column height $h_V\asymp c_0A$. We now describe the quotient off that block. Project $N$ off the binary block $N_V$ onto the remaining diagonal entry and the crosses. The diagonal entries form a rank-one $\OK$-lattice of covolume $\asymp1/A$, since the quotient vector line has height $1/h_V$; by the balanced choice of the dyad and Lemma~\ref{lem:bin-rankone}, its nonzero vectors have normalized length $\gg1/A$. At zero diagonal, the cross lattice has covolume
\begin{equation}
\kappa\asymp c_0^4\delta^2(1/h_V)^2 h_V/m^2\asymp D/(m A).\label{eq:P:6}
\end{equation}
This follows by tensoring the plane with the conjugate quotient line and twisting by $\mathfrak j$, using local splittings as in Section~\ref{sec:aux46}. The cross lattice is a determinant-fixed column lattice of rank two over $\OF$ in the binary law. For a nonzero diagonal, the cross is uniform modulo this lattice under the shear of the quotient line into $V$. Indeed, the shear adds the nonzero diagonal times the shear column, which is a surjective real-linear map at every archimedean place, and its periods lie in the cross lattice by integrality. Neither the binary-support lattice nor the zero-diagonal cross lattice depends on this shear. By Lemma~\ref{lem:bin-rankone}(ii) there are $O(Av)$ nonzero diagonals of normalized length $O(v)$. Thus, dropping the binary lift, the conditional probability of a vector of normalized length $O(v)$ with nonzero diagonal is
\begin{equation}
\ll A v\cdot v^4/\kappa\ll m A^2 v^5/D.\label{eq:P:7}
\end{equation}
A nonzero cross of normalized length $O(u)$ with zero diagonal has probability $\ll u^4/\kappa$, by the rank-two case of \eqref{eq:Q1:6}. This estimate does not assume independence from the binary-support condition.

\subsubsection{A marked dual dyad}

For the following estimates we use the labels \eqref{eq:main:6}, with $L$ as in \eqref{eq:main:2}. In particular $1\le m\le T^\theta$ and $T^{1-\theta/2}\le D\le\sqrt{C_0}\,T$. We take $0<s\le1$ in the short bands. In the applications, a band size $s$ for the normalized length of a lattice dyad is bounded below by $\lambda_1(N)$, up to a factor depending only on $K$. The lattices $M$ and $N$ are $\OK$-lattices of rank nine, and their normalized minima satisfy $\lambda_1\cdots\lambda_9\asymp1$ by Lemma~\ref{lem:K-minima}. Under trace duality, $\lambda_i(N)\lambda_{10-i}(M)\asymp1$: for the underlying $\mathbb Z$-lattices of rank $9\nK$ this is the classical reciprocity of minima, and Lemma~\ref{lem:K-minima} groups the $\mathbb Z$-minima of both lattices into blocks of $\nK$ comparable ones. From $\lambda_1(M)\ge c_2T^{-1}L^{-2}$ (Section~\ref{sec:aux47}) we therefore obtain
\begin{equation*}
\lambda_1(N)\gg \lambda_9(M)^{-1}\gg\lambda_1(M)^8\gg T^{-8}L^{-16}\gg T^{-9}.
\end{equation*}
These bounds, together with the range of $v$ below, keep all radii in ranges polynomial in $T$, so that logarithmic factors, including $\mathcal L_w$ and the unit factors $(\log T)^{r_1+r_2-1}$ of Lemma~\ref{lem:bin-rankone}(iii), can be absorbed. In this subsection $\ll_\epsilon$ and $O_\epsilon$ allow a factor $T^\epsilon$ for every fixed $\epsilon>0$, in addition to the dependence of the implied constants on $\epsilon$ and $K$. Explicit powers of $m,L,D$ are kept separately. When estimates are combined, we may take smaller auxiliary exponents so that the total allowance is still $T^\epsilon$.

The next lemma bounds the probability of a further short tensor in the fiber over a marked dual dyad, according to the projection of that tensor to the complementary binary block.

\begin{lemma}\label{res:P:lemma:1}
 Mark a primitive dual dyad of normalized length comparable to $s$ by the line unfolding described above. Its intensity is $\ll_\epsilon s^3/(mD)$. In its unfolded fiber, the probability of another tensor of normalized length $O(v)$, where $T^{-10}\le v\le1$, satisfies the following bounds, according to its projection to the complementary binary block:
\begin{equation}
\begin{array}{c|l}
 \text{projection}&\text{upper bound apart from the }T^\epsilon\text{ allowance}\\ \hline
 0\text{ with nonzero cross}& m v^4/(D s)\\
 \text{rank one}&\min\{v^2s/m,\ (v^3/D)(1+\sqrt D\,v^{3/2})\}\\
 \text{rank two}&m^3 s v^8+T^{-200}.
 \end{array}\label{eq:P:8}
\end{equation}
\end{lemma}

\begin{proof} We bound the intensity first, and then the rows of \eqref{eq:P:8} for zero, invertible and rank-one projection, in that order.

The marked line has height $h\asymp s/c_0$. Since $c_0^3\asymp m/D$, Lemma~\ref{res:U:lemma:1} with $n=3$ gives intensity $O(\mathcal L_wh^3/D^2)=O(\mathcal L_ws^3/(mD))$. This is the asserted intensity under the convention on $T^\epsilon$ factors. For zero complementary block, the cross lattice $\kappa_1$ has covolume $\asymp Ds/m$ by Section~\ref{sec:aux46}, and the cross has the binary vector law. The rank-two column first moment \eqref{eq:Q1:6} therefore gives the first row of \eqref{eq:P:8}.

Next consider an invertible projection. The projected module has height $1/h$. Multiplying the raw dual entries by a fixed generator of $2\fm$ times a fixed element of the class representative (Lemma~\ref{lem:K-balanced}), and normalizing the projected columns to height one, embeds the projected tensor lattice in the ordinary chart, with cutoff $R\ll m v\sqrt h/c_0\ll v\sqrt{mDs}$. For a fixed invertible projection, the shear onto the crosses is surjective modulo $\kappa_1$: a row shear changes the cross by that row times the invertible block, and integral periods map into $\kappa_1$. Forgetting the diagonal lifts and summing over projections, the conditional probability is at most $\min(1,C m v^4 n(R)/(D s))$. We apply Proposition~\ref{prop:aux73} with $z=\min(1,Cm v^4/(D s))$ (the capped tests agree because $n$ takes integer values), and obtain the third row.

Finally, consider a projection of rank one, and let $Y$ be a dyadic normalized length of the primitive projected dyad, taken balanced, so that $Y\ll v$. After normalization the line height is $O(Y\sqrt h/c_0)$, so Lemma~\ref{res:U:lemma:1} with $n=2$ bounds the mean number of such lines by $O(\mathcal L_wY^2 h/(Dc_0^2))=O(\mathcal L_wY^2s/m)$. Summing geometrically over $Y\ll v$ proves the first rank-one bound. For the second, note that by Lemma~\ref{lem:bin-rankone}(ii) each line gives $O(v/Y)$ multiples of normalized length $O(v)$. Along such a line the cross sublattice has covolume $\asymp D sY/m$, because the two line heights are $h$ and $\asymp Y/c_0$, the scalar for the cross is $c_0$, and the twist has norm $\asymp1/m$. The projected cross lattice transverse to this line is an embedded ideal of covolume $\asymp1/Y$, and by the ideal bound \eqref{eq:bin:idealbound} its shortest normalized length is $\gg1/\sqrt{D Y}$. These descriptions follow by splitting the saturated quotient line locally, and they apply to the conjugate line in the row convention. Hence, by Lemma~\ref{lem:bin-ballcount}, even in a translate the number of transverse possibilities is $O(1+v\sqrt{DY}+v^2Y)$. For each transverse choice, the shear along the line is uniform modulo the lattice of covolume $\asymp D sY/m$: the rank-one block maps the row space onto this real image of real dimension $2\nK$ at every archimedean place, and integral periods land in the line lattice. On averaging, each choice therefore costs at most $O(m v^2/(D s Y))$, independently of its translate. Consequently the bound for each $Y$ is
\begin{equation*}
\ll_\epsilon \frac{Y^2s}{m}\frac vY (1+v\sqrt{DY}+v^2Y)\frac{m v^2}{D sY}.
\end{equation*}
For $Y<v^2 T^{-20}$ we instead sum the first bound geometrically. This gives $O_\epsilon(v^4 T^{-40}s/m)$, which is absorbed in the second rank-one bound since $D\ll T$, $v,s\le1$ and $m\ge1$. The remaining bands number $O(\log(2T))$, since $T^{-10}\le v\le1$. On each of them the displayed estimate simplifies to $\ll_\epsilon (v^3/D)(1+\sqrt D\,v^{3/2})$, using $Y\ll v\le1$. Absorbing the number of bands into the $T^\epsilon$ allowance gives the second rank-one bound. This completes the proof of \eqref{eq:P:8}.
\end{proof}

\subsection{The product window and singular-pencil deletions}\label{sec:aux71}

We now remove three degenerate events from the weighted thin sum that remains after Section~\ref{sec:reduction}: a large product of the first minima of $M$ and $N$, a first pair of $Q$ that spans a moving singular pencil, and an exceptional first pair formed by a dyad and a tensor with zero complementary block. We also prove lower bounds on the minima of the annihilator lattice $Q$. Lemma~\ref{res:main:lemma:3} uses these bounds to split what remains into three configurations, and the removal itself is one row of the table in the proof of Lemma~\ref{res:main:lemma:4}.

\begin{proposition}\label{prop:aux71}
 We use the labels, parameters, unconditional Haar laws on projective modules and paired lattices $M,N$ of Section~\ref{sec:aux56}. Put $W=\Kinf\cdot(M\cap B_L)$, the $\Kinf$-span of the lattice vectors of normalized length at most $L$, let $j=\dim_K W$ be its rank, and put $Q=N\cap W^{\perp_{\rm tr}}$, $n=9-j$ and $D=w^{1/2}$. Let $\mathcal D$ be the middle domain of Section~\ref{sec:aux56}, with the lower constant $c_2$ of Section~\ref{sec:aux47}, and let $E_*$ be its intersection with the complement of the exceptional union of Section~\ref{sec:aux56} (both rank-dependent implications apply in ties). Let $\Xi$ count the distinct $K$-rational three-spaces with a $K$-independent spanning triple in $M\cap B_L$ whose determinant is smooth, has no $K$-rational flex, and has no nonzero integral zero of normalized size $\le T^{1/2}$ in the coordinates of that same triple (Section~\ref{sec:aux14}). A first pair $X,Y\in Q$ is a $K$-independent pair attaining the first two normalized minima $x,y$ of $Q$, respectively. A pencil is moving if its determinant vanishes identically but its tensors are not supported on one transported $F$-plane. Let $G$ be the union of the following events:
 \begin{enumerate}[label=(\roman*),leftmargin=*]
 \item $\lambda_1(M)\lambda_1(N)\ge T^{-100\eta}$;
 \item some first pair generates a moving pencil;
 \item some first pair has $X$ of matrix rank one and $Y$ with zero complementary binary block off the line of $X$, and either $n\le4$, or $n=5$ and $\lambda_5(Q)\ge T^{-1/100}$.
 \end{enumerate}
 Set $J_P(B)=\mathbb E_P[\Xi\mathbf1_{\mathcal D\cap B}]$ and $\mathcal R(B)=\sum w^4\sup_P J_P(B)$, the sum running over the labels of Section~\ref{sec:aux56}. Then $\mathcal R(E_*\cap G)\ll T^{10-b}$ and $0\le \mathcal R(E_*)-\mathcal R(E_*\setminus G)\ll T^{10-b}$. Moreover, wherever $\Xi>0$ on $E_*$, we have $\lambda_3(Q)\gg D^{-1/3}$. More precisely, on this witness locus, if $X,Y$ as above have common binary support and are not in the matrix configuration of (iii), then $xy\gg T^{1/2}/(mDL^2)$; in that configuration $y\gg T^{-3/4}L^{-5/2}$ and $x\ll mDL^2T^{-1/2}y^3$, with no assumption on the fifth minimum. The proposition gives no bound for the sum that survives the removal of $G$. All implied constants depend only on $K$ and the fixed parameters.
\end{proposition}

The rest of this subsection proves Proposition~\ref{prop:aux71}. We first recall the setting explicitly. The labels are squarefree integral ideals $\fm,\fl$ of $K$ with $\fm$ coprime to $\fl\fr$, a square class $k$ with ideal part $\fk=\fm\fl$ (one of at most $\#\mathcal S_K$ classes, by Lemma~\ref{lem:K-quadratic}), and an integral ideal $\fr$, subject to
\begin{equation*}
k\notin K^{\times2},\quad w=m\ell,\quad T^{2-\theta}\le w\le C_0T^2/U^2,\quad m\le T^\theta,\quad 1\le r\le U<T^\theta,
\end{equation*}
where $m=\Nm\fm$, $\ell=\Nm\fl$, $r=\Nm\fr$ and $U$ is dyadic. We denote the sum over these labels by $\sum_{(1)}$. Put $D=w^{1/2}$, $F=K(\sqrt k)$ and $\delta=\delta_F\asymp_K D$. For the level-one constants $d,\nu$ in the proof of Section~\ref{sec:aux33} we take
\begin{equation*}
0<\eta<\min(1/10,\nu/[100(d+1)]),\quad b=\eta/12,\quad 0<\theta<b/200,\qquad L=T^{2\theta},\quad t=T^{-\eta}.
\end{equation*}
These constraints are the same as for $K=\mathbb Q$; the constants $d$ and $\nu$ themselves depend on $K$ through Section~\ref{sec:aux33}.

For each full projective rank-three $\OF$-module $P\subset F^3$, with determinant ideal of absolute norm $a_P$, we take the unconditional Haar probability on $\mathrm{SL}(P)\backslash\mathrm{SL}_3(\Finf)$. In the lattice and Euclidean coordinates of Section~\ref{sec:aux27} we have
\begin{equation*}
\begin{gathered}
 M=(\ell a_P/\delta)^{1/(3\nK)}\bar g^t\mathcal H(P)g,\qquad N=M^{\vee,\mathrm{tr}},\\
 W=\Kinf\cdot(M\cap B_L),\qquad j=\dim_KW,\qquad
 A=M\cap W,\\
 Q=N\cap W^{\perp_{\mathrm{tr}}},\qquad H=\operatorname{covol} A.
\end{gathered}
\end{equation*}
Here the real scalar $(\ell a_P/\delta)^{1/(3\nK)}$ acts identically at every archimedean place, and it normalizes $M$ to covolume one, as in Section~\ref{sec:aux27}. Rational structures are transported, $B_L$ is the ball of normalized radius $L$, and $N$ is the dual $\OK$-lattice for the $K$-valued trace pairing $(X,Y)\mapsto\operatorname{tr}(XY)$ followed by $\operatorname{Tr}_{\Kinf/\mathbb R}$. Since $M$ is an $\OK$-module, $W$ is a $\Kinf$-subspace spanned by $K$-rational vectors, so $A$ and $Q$ are $\OK$-lattices of ranks $j$ and $n$. Norms in adapted orthonormal tensor frames (taken separately at the archimedean places of $F$) differ by factors depending only on $K$. Write $S_\Lambda,B_\Lambda$ for the first two normalized minima of $\Lambda=A,Q$. The domain $\mathcal D$ is given by $4\le j\le8$ and $c_2T^{-1}L^{-2}\le\lambda_1(M)<t$, with the fixed constant of Section~\ref{sec:aux47}. Inside it, $E_*$ is given by $4\le j\le6$, $\lambda_1(M)<T^{-2\eta}$, and the following conditions for each $\Lambda=A,Q$:
\begin{itemize}[leftmargin=*]
\item $H<T^{-b/10}S_\Lambda B_\Lambda$;
\item $H<T^{-b/2} S_\Lambda^2$ if there is a shortest vector of matrix rank at least two;
\item $H<T^{-1/4}S_\Lambda$ if there is a shortest vector of matrix rank one (a dyad).
\end{itemize}
In the definition of $\Xi$, the zero test is made in the coordinates of the spanning triple itself. With $J_P$ as in the proposition, we have $\mathcal R(B)=\sum_{(1)}w^4\sup_P J_P(B)$, and our task is to bound the part of this weighted sum on $E_*\cap G$.

Recall $n=9-j$. We denote the normalized successive minima of $Q$ by $x,y,z,u,v$ in increasing order, omitting those beyond the $n$th; thus $v=\lambda_5(Q)$ when $n=5$. A pencil is singular if its determinant polynomial vanishes identically. A moving pencil is thus a singular pencil that is not supported on one $F$-plane, that is, the images of its tensors do not all lie in one such plane.

All implied constants are independent of $P$ and of the label; they may depend on $K$ and on the fixed parameters. By Section~\ref{sec:aux56} and its lattice estimates, together with Lemma~\ref{lem:K-minima} for the $\OK$-lattices $A$ and $Q$,
\begin{equation}
H\asymp\operatorname{covol}Q\asymp xy z\cdots\lambda_n(Q),\qquad \Xi\ll L^{3j}H^{-3}.\label{eq:S:2}
\end{equation}
Here and below the product of minima contains each minimum once. On $\mathcal D$ all minima and $H$ lie in ranges polynomial in $T$. We use \eqref{eq:S:2} to charge the full count of spaces, not just its support.

The proof has four parts. Lemma~\ref{res:S:lemma:1} restates the pair count of Section~\ref{sec:aux72}. Lemmas~\ref{res:S:lemma:2} and~\ref{res:S:lemma:3} treat moving pencils and give the lower bound for the third minimum of $Q$. Lemmas~\ref{res:S:lemma:4} and~\ref{res:S:lemma:5} treat first pairs with common support, including the exceptional configuration. Lemma~\ref{res:S:lemma:6} treats a large product of opposite minima. Proposition~\ref{res:S:proposition:7} combines these bounds.

Throughout the proof we use Lemma~\ref{lem:bin-integral} in the following form. Each determinant coefficient, trace pairing or gradient coefficient that we call integral lies in a fixed fractional ideal of $K$, and its absolute value at an archimedean place $v$ is bounded by a constant times the product of the Euclidean lengths at $v$ of the tensors involved, divided by the lengths at $v$ of any balanced primitive vector by which it is divided. The product over $v$ of these bounds is the corresponding product of normalized lengths. Hence such a coefficient vanishes as soon as that product of normalized lengths is smaller than a suitable constant.

\subsubsection{A two-vector estimate on a rank-two module}

We restate the field-independent part of Proposition~\ref{prop:aux72} in the notation used below.

\begin{lemma}\label{res:S:lemma:1}
 Let $\Lambda$ be a full rank-two projective $\OF$-module in a two-dimensional $\Finf$-space with the usual orthogonal metrics, of real covolume $V$. Use the determinant-one Haar law on the module orbit with this determinant frame. For $a,b'>0$ the expected number of ordered $F$-independent pairs of vectors of normalized lengths $\le a,b'$ is
\begin{equation}
\ll \frac{(ab')^4}{V^2}+\frac{(ab')^3}{V^{3/2}}.\label{eq:S:3}
\end{equation}
Existence requires $V\ll\delta^2(ab')^2$.
\end{lemma}

\begin{proof} These are the bound on $V$ and the mean bound for $F$-independent pairs in Proposition~\ref{prop:aux72}, with $u=a$ and $v=b'$; the proof of that proposition is written in the present notation.
\end{proof}

\subsubsection{Moving pencils and the third minimum}

We first show that a moving pencil forces a marked dual dyad of controlled length, and bound the probability of such a pencil.

\begin{lemma}\label{res:S:lemma:2}
 Suppose a smooth witness exists. If $X,Y\in Q$ form a moving pencil of normalized lengths at most $a,b'$, then there is a primitive dyad of $N$ of normalized length $S$ satisfying
\begin{equation}
L^{-1}\ll S\ll mD(ab')^2.\label{eq:S:4}
\end{equation}
The probability of such a pencil with a smooth witness is $\ll \mathcal L_wm^2(ab')^6/D$.
\end{lemma}

\begin{proof} We first determine the shape of a moving pencil, then bound the length of the dyad, and finally bound the probability.

A singular pair cannot be moving if one member has rank one. Indeed, two dyads are supported on a plane, and a dyad outside the supporting plane of a rank-two member gives a nonzero coefficient of the determinant, as one sees by using a basis of that plane and the dyad line. Hence both members have rank two, with different image planes. Take an $F$-basis beginning with their intersection line $I_0$ and completing each plane separately. The two matrices are then supported in positions $12$ and $13$ respectively, including the diagonals of those blocks. The coefficients of $s^2t$ and $st^2$ in $\det(sX+tY)$ are, respectively, the nonzero binary determinant of $X$ times $Y_{33}$, and that of $Y$ times $X_{22}$. Thus $Y_{33}=X_{22}=0$: both matrices have zero complementary binary block off $I_0$, and their crosses are $F$-independent. This description persists in orthogonally adapted frames at every archimedean place, since it is a statement about the quotient by $I_0$.

Mark the primitive dyad $J$ on $I_0$, taken balanced, of normalized length $S$. By Section~\ref{sec:aux46}, the cross lattice has covolume $V\asymp DS/m$. The two crosses have normalized lengths $O(a)$ and $O(b')$, so Lemma~\ref{res:S:lemma:1} gives the upper bound in \eqref{eq:S:4}. For the lower bound, suppose that $S<c/L$ for a sufficiently small fixed $c$. The trace pairings of $J$ against the vectors of $M\cap B_L$ lie in a fixed fractional ideal of $K$, and the product over the archimedean places of their absolute values is $\ll SL$. By Lemma~\ref{lem:bin-integral} they vanish, so $J$ annihilates $W$ and $J\in Q$. Hence the primal witness has zero first diagonal entry on all three slices. Its three crosses must then be independent over $K$. Otherwise a nonzero $K$-combination of the slices has zero first row and column; its determinant vanishes and its cofactor is supported on the first diagonal entry, which kills every derivative of the determinant on the net and contradicts smoothness. But the two $F$-independent dual crosses, which are in particular $K$-independent, annihilate these three $K$-independent vectors in a four-dimensional $K$-space, which is impossible. The same argument proves the independence assertion whenever a dual dyad annihilates the witness.

To bound the probability, consider $S$ in a factor-two band of size $S_0$. By Lemma~\ref{res:P:lemma:1}, the dyad intensity is $\ll\mathcal L_w S_0^3/(mD)$. In the column unfolding, we fix the content $\fa$ and the actual column first. By Section~\ref{sec:aux42} and the description of the crosses in the proof in Section~\ref{sec:aux56}, the projected quotient module of class $[\fa\det P]$ has its normalized rank-two Haar law, and the row does not affect this cross lattice. The cross module is that quotient or its conjugate, twisted by the line and the cross ideal, with scalar and determinant frame as in Section~\ref{sec:aux46}. Twisting by an invertible ideal preserves the determinant-one stabilizer by local cancellation, and conjugation preserves the corresponding Haar law. Thus \eqref{eq:S:3} applies on each fiber with the stated $V$, before the marked intensities are summed. No shortestness condition is imposed on the mark. The resulting band bound is
\begin{equation*}
\ll \mathcal L_w\left(\frac{m S_0(ab')^4}{D^3}+\frac{m^{1/2} S_0^{3/2}(ab')^3}{D^{5/2}}\right).
\end{equation*}
Summing the geometric series up to $S_0\ll mD(ab')^2$ gives the claimed probability, since marks and ordered pairs are only overcounted.
\end{proof}

\begin{lemma}\label{res:S:lemma:3}
 On $E_*$ with a smooth witness, $z\gg D^{-1/3}$. The contribution of moving first pairs to $J_P(E_*)$ is $O(T^{-1/6})$.
\end{lemma}

\begin{proof} We first prove the lower bound for $z$. Suppose that $z<cD^{-1/3}$, and take three $K$-independent vectors of $Q$ of normalized lengths at most $z$. By Section~\ref{sec:aux46}, the determinant polynomial on their span is integral in these coordinates, and the product over the archimedean places of the absolute values of each of its coefficients is $O(Dz^3)$. By Lemma~\ref{lem:bin-integral} it vanishes identically for small $c$. The three independent tensors cannot be supported on one $F$-plane. Otherwise, by nondegenerate binary trace duality, the restrictions of the primal slices to that plane lie in a $K$-space of dimension at most one, so the net contains a projective line of matrices with zero binary block, and hence with zero determinant. But a smooth cubic curve cannot contain a line: the residual conic meets the line over an algebraic closure, which gives a singular point (also if the line is repeated).

Among the three vectors and their pairwise sums there is a member of rank two and normalized length $\le2^{\nK}z$, since two independent dyads have different supporting lines and their sum has rank two. This member and one of the original three outside its support plane form a moving pencil. This contradicts \eqref{eq:S:4}, since $mDLz^4\ll mL D^{-1/3}=o(1)$. The argument is for large $T$; for bounded $T$ the polynomial bounds on the minima suffice.

We now bound the contribution of moving first pairs. In bands for $x,y$ we use \eqref{eq:S:2}, $H\gg xy^{n-1}$ and Lemma~\ref{res:S:lemma:2}. Up to band constants, the expectation is bounded by
\begin{equation*}
L^{18}\mathcal L_w\frac{m^2}{D}\frac{(xy)^6}{(xy^{n-1})^3}
\ll L^{18}\mathcal L_w\frac{m^2}{D}\max(1,y^{-3}),
\end{equation*}
where $x\le y$, $3\le n\le5$ and $y\ll1$. The last bound holds because the annihilator lattice has last normalized minimum $O(1/L)$. To see this, let $\pi$ be the orthogonal projection off $W$; then $\pi(M)$ is an $\OK$-lattice, and we show that its nonzero vectors have Euclidean length $\gg L^{1/\nK}$. Suppose that $\pi(x_0)$, with $x_0\in M$, has Euclidean length $\epsilon_0L^{1/\nK}$. Take $j$ $K$-independent vectors $v_1,\dots,v_j$ of $M\cap B_L$, and an integral basis $\omega_1,\dots,\omega_{\nK}$ of $\OK$. The vectors $\omega_iv_l$ span over $\mathbb Z$ a lattice of rank $j\nK$ in $W$ whose fundamental parallelotope has diameter at most $C_KL^{1/\nK}$. Subdivide this parallelotope into $N_0=(4jC_K\nK)^{j\nK}$ congruent boxes of diameter at most $L^{1/\nK}/4$, and reduce the $W$-components of the multiples $0,x_0,\dots,N_0x_0$ modulo the lattice. Two of them fall into the same box, and their difference, corrected by a vector of the lattice, is a vector of $M$ whose $W$-component has length at most $L^{1/\nK}/4$ and whose perpendicular component is a nonzero integer multiple of $\pi(x_0)$ of length at most $N_0\epsilon_0L^{1/\nK}$. If $\epsilon_0<1/(2N_0)$, this vector lies in $B_L$ but not in $W$, contradicting the definition of $W$. Hence the first normalized minimum of $\pi(M)$ is $\gg L$. Dualizing by the reciprocity of minima (as in Section~\ref{sec:aux70}) and the fixed trace identification, which makes $Q$ the dual of $\pi(M)$, gives the claim. Finally, \eqref{eq:S:4} gives $y^{-3}\ll(mDL)^{3/4}$. The bound is therefore $O(T^{-1/6})$, even after summing over the logarithmically many bands in each variable, since $D\gg T^{1-\theta/2}$ and $\theta<1/24000$.
\end{proof}

\subsubsection{Fixed support and the exceptional first pair}

Next we consider first pairs supported on one $F$-plane. The short-zero test either forces $xy$ to be large or forces the exceptional configuration of a dyad and a tensor with zero complementary block; Lemma~\ref{res:S:lemma:5} then removes that configuration unless $n=5$ and the fifth minimum is small.

\begin{lemma}\label{res:S:lemma:4}
 Suppose $\Xi>0$ and a first pair is supported on one $F$-plane. Then either
\begin{equation}
xy\gg T^{1/2}/(mD L^2),\label{eq:S:5}
\end{equation}
or $X$ is a dyad and $Y$ has zero complementary binary block off its line. In this exceptional configuration we have
\begin{equation}
y\gg T^{-3/4}L^{-5/2},\qquad x\ll mD L^2 T^{-1/2} y^3.\label{eq:S:6}
\end{equation}
In particular a nonexceptional singular first pair (moving or not) requires $y\gg T^{-1/4-3\theta}$.
\end{lemma}

\begin{proof} Let $\Pi=Q\cap(\Kinf X+\Kinf Y)$ be the saturated plane lattice of the pair; it is an $\OK$-lattice of rank two, saturated in $Q$ and hence in $N$. By Lemma~\ref{lem:K-minima}, applied to the vectors $X,Y$ attaining the first two minima of $Q$, its covolume is $\asymp xy$. By Lemma~\ref{lem:K-siegel} it has a decomposition $\Pi=\fa_1f_1\oplus\fa_2f_2$ with $\fa_1,\fa_2$ integral ideals from a fixed finite set and $f_1,f_2$ of normalized lengths $\asymp x,y$, whose angle at every archimedean place is bounded below.

Write $A_*$ for the normalized length of the primitive primal dyad, taken balanced, on the annihilator line of the support plane. The projection estimate \eqref{eq:Q4:5} of Section~\ref{sec:aux46} gives a nonzero integral zero of normalized size
\begin{equation*}
\ll L^2 m A_*^2/(Dxy).
\end{equation*}
Specifically, the three actual witness restrictions lie in the rank-two annihilator lattice of $\Pi$ in the dual of its binary block, which has covolume $\asymp xy D/(m A_*^2)$. By smoothness they span a two-dimensional $K$-space. Writing them in a decomposition of that annihilator lattice of the kind just described, with coordinates in the fixed integral ideals, the signed $2\times2$ minors of the coordinate matrix give an integral zero, since a zero binary block forces zero determinant; its size is bounded by the product of the lengths of the restrictions divided by the covolume. Thus the displayed bound must exceed $T^{1/2}$ up to a fixed factor; the triple is not replaced by a reduced basis.

The integral dual gradient of Section~\ref{sec:aux46}, restricted to the pair, is a quadratic times the primitive dyad. Its integral scalar coefficients have archimedean products $O(Dx^2)$, $O(Dxy)$ and $O(Dy^2)$, divided by $A_*$, respectively; here we use that the dyad is balanced, so that dividing by it at each place divides the product by $A_*$. If either of the first two is nonzero, then $A_*\ll Dxy$ by Lemma~\ref{lem:bin-integral}, which gives \eqref{eq:S:5}. Otherwise $X$ is a dyad, and in a frame starting with its line the other diagonal entry of $Y$ on the plane is zero; this is the exceptional configuration. The last coefficient is nonzero since the cross is nonzero, so $A_*\ll Dy^2$, which gives the second inequality of \eqref{eq:S:6}. The first follows from the general same-triple zero bound $O((mD L^2+D^2 L^5)y^2)$ of Section~\ref{sec:aux46}. Finally, \eqref{eq:S:5} and \eqref{eq:S:4} each imply the asserted lower bound on $y$ in their respective cases.
\end{proof}

\begin{lemma}\label{res:S:lemma:5}
 The event in the definition of $G$ in which some first pair consists of a dyad $X$ and a tensor $Y$ with zero complementary binary block off the line of $X$, with $n\le4$, or $n=5$ and $v\ge T^{-1/100}$, contributes $O(T^{-1/30})$ to $J_P(E_*)$.
\end{lemma}

\begin{proof} In this configuration the pair is supported on the $F$-plane spanned by the dyad line and the cross direction. We work on factor-two bands of all minima, and use the letters for the band sizes, up to fixed factors. The estimates for a marked dyad and for a zero-block cross in Lemma~\ref{res:P:lemma:1} and in the proof in Section~\ref{sec:aux56} give the probability bound
\begin{equation*}
\ll \mathcal L_w\frac{x^3}{mD}\frac{m y^4}{Dx}.
\end{equation*}
Here $X$ is primitive in $N$, and we discard shortestness conditions only in this upper bound. The conditional estimate is applied for each column and content before integration. Dividing by $(xyz)^3$ and suppressing logarithms gives
\begin{equation}
R_3=\frac{y}{D^2 x z^3}.\label{eq:S:7}
\end{equation}

The subspace of $Q$ with zero complementary binary block has rank exactly two. It contains the dyad, and its quotient of crosses annihilates the three $K$-independent primal crosses of Lemma~\ref{res:S:lemma:2}, so this quotient has rank at most one. Hence a third independent vector of normalized length $O(z)$ has nonzero binary projection. Such an extension of the pair, and a further extension of length $O(u)$ if $n\ge4$, are obtained by picking, among the $K$-independent vectors that realize each minimum, one outside the preceding span. We now distinguish cases according to $n$.

Let $n=3$. If the projection is invertible, the determinant coefficient with one $X$ and two copies of the third vector gives $D x z^2\gg1$ by Section~\ref{sec:aux46} and Lemma~\ref{lem:bin-integral}, so $R_3\ll y/(Dz)\le 1/D$ up to constants. If the projection has rank one, the rank-one row of \eqref{eq:P:8} gives, again up to logarithms, a probability divided by $(xyz)^3$ of at most
\begin{equation*}
\frac{x^3}{mD}\frac{z^2 x}{m}(xyz)^{-3}=\frac{x}{m^2D y^3z}.
\end{equation*}
We use the lesser of the two probability bounds, not their product. It is at most their geometric mean,
\begin{equation*}
\frac{1}{m D^{3/2} y z^2}\ll T^{3/4}L^{5/2}D^{-5/6},
\end{equation*}
by \eqref{eq:S:6} and Lemma~\ref{res:S:lemma:3}.

Now let $n\ge4$. The third and fourth projections are independent, and one of them or their sum is invertible, since distinct binary dyad lines give an invertible sum. The same determinant coefficient gives $D x u^2\gg1$. Consequently, up to logarithms, the probability divided by $(xyzu)^3$ is
\begin{equation*}
\ll \frac{y}{D z^3 u}
\ll \frac{m^{1/2} L T^{-1/4}y^{5/2}}{z^3}
\le m^{1/2} L T^{-1/4}z^{-1/2}
\ll m^{1/2}L T^{-1/4}D^{1/6},
\end{equation*}
using $1/u\ll\sqrt{Dx}$ and \eqref{eq:S:6}. When $n=5$ there is a further cost $v^{-3}$, which is $\le T^{3/100}$ on this event. All these bounds, multiplied by $L^{18}$ from \eqref{eq:S:2} and by fixed powers of $\log(2T)$ for the marked bounds, the unit factors and the bands, are $O(T^{-1/30})$, since the worst exponent before logarithms is at most $-1/12+3/100+42\theta$.
\end{proof}

\subsubsection{Transfer with the product of opposite minima}

The remaining event of $G$ is handled by comparison with the ambient space of unimodular $\OK$-lattices, where a large product of opposite first minima keeps the lattice in a compact region.

\begin{lemma}\label{res:S:lemma:6}
 The event $\lambda_1(M)\lambda_1(N)\ge T^{-100\eta}$ contributes $O(T^{-3\eta})$ to $J_P(E_*)$.
\end{lemma}

\begin{proof} We use the level-one comparison from the proof in Section~\ref{sec:aux33} (its weighted level-one $L^2$ estimate) on the ambient space $\mathcal X_1$ of Section~\ref{sec:aux33}: the finite union of the quotients $\Gamma_c\backslash\mathrm{SL}_9(\Kinf)$, with $\Gamma_c=\mathrm{SL}(M_c)$ for fixed unimodular $\OK$-lattices $M_c$ of rank nine, with its invariant probability $d\mu$. For each of the unimodular lattices of Section~\ref{sec:aux27}, with the specified Haar law on modules, it bounds the difference on a smooth compact test by $O(w^{-\nu}\mathcal S_d)$, where the norm uses the $L^2(d\mu)$ right derivatives through order $d$, weighted by $(1+\mathrm{ht})^d$. For a lattice $\Lambda=M_cg_0$ put $p(\Lambda)=\lambda_1(\Lambda)\lambda_1(\Lambda^{\vee,\mathrm{tr}})$, with normalized minima. Then
\begin{equation*}
1+\mathrm{ht}\ll 1/p(\Lambda).
\end{equation*}
To see this, note that by Lemma~\ref{lem:K-siegel} the reduced representative is a bounded unipotent matrix times a balanced diagonal matrix times an element of a fixed compact set. The unipotent factor and its inverse are bounded, and by Lemma~\ref{lem:K-minima} the diagonal entries are comparable to the Euclidean $K$-minima $\lambda_i(\Lambda)^{1/\nK}$. The adjoint height $\sup_{0\ne Z}\|g_0^{-1} Z g_0\|^{-1}$, the supremum running over the nonzero elements $Z$ of the integral Lie algebra $\mathfrak{sl}(M_c)$, is at most $\|g_0\|_{\rm op}\|g_0^{-1}\|_{\rm op}$, hence $\ll(\lambda_9(\Lambda)/\lambda_1(\Lambda))^{1/\nK}\asymp p(\Lambda)^{-1/\nK}$ by the reciprocity of minima and the fixed trace distortion. Since $p\ll1$, this is $\ll1/p$.

Write $a=T^{-100\eta}$, and let $C_1(\Lambda)=\#(\Lambda\cap B(1))$, counting zero. On the event in question, $\Xi\ll L^{27}C_1^3$, because $B_L$ is covered by $O(L^9)$ translates of $B(1)$ (it is a Euclidean ball of radius $L^{1/\nK}$ in real dimension $9\nK$), each containing at most $C_1(\Lambda)$ points of $\Lambda$ up to replacing $B(1)$ by $B(2^{\nK})$ and enlarging the constant. On $p\ge a$, $\lambda_1<t$, we majorize this by averaging
\begin{equation*}
C L^{27} C_1(\Lambda)^3\,\mathbf1_{p(\Lambda)\ge a/C}\,\mathbf1_{\lambda_1(\Lambda)\le Ct}
\end{equation*}
under right translations by a fixed smooth probability bump near the identity. This is a majorant for $C$ sufficiently large: both minima change by bounded factors, and the unit-ball counts are comparable by subdivision in both directions. The support is compact, since $p\gg a$ implies $\lambda_1\gg a$ by the bounded dual first minimum of a lattice of fixed covolume, together with the compactness in the proof in Section~\ref{sec:aux33}. Differentiating the bump bounds all needed right derivatives by $O_d(L^{27}C_1^3)$ on $p\gg a$, and the ambient sixth moment of $C_1$ is finite by Lemma~\ref{res:N:lemma:4}. Thus the comparison error is
\begin{equation*}
\ll w^{-\nu} a^{-d}L^{27}\ll T^{-\nu+100d\eta+54\theta}.
\end{equation*}
The ambient integral is $O(L^{27}t^{9/2})$, by the Cauchy--Schwarz inequality and the bound $\mu(\lambda_1\le Ct)\ll t^9$ from the one-row ambient mean in the proof in Section~\ref{sec:aux56}; in normalized lengths the ball $B(Ct)$ has volume $\asymp t^9$ in the $9\nK$-dimensional real space. In the fixed range of parameters both terms are $O(T^{-3\eta})$. The compact comparison is used only for the displayed majorant, not for the unrestricted cube.
\end{proof}

\subsubsection{Weighted deletion estimate}

We now sum the three bounds over the labels.

\begin{proposition}\label{res:S:proposition:7}
 For the events of Proposition~\ref{prop:aux71},
\begin{equation*}
0\le T^{-10}\mathcal R(E_*)-T^{-10}\mathcal R(E_*\setminus G)\ll T^{-b}.
\end{equation*}
\end{proposition}

\begin{proof} Put $Y_0=C_0T^2/U^2$. The number of integral ideals of $K$ of norm at most $x$ is $\ll_K x$ (Lemma~\ref{lem:K-ideals}), so by partial summation the unrestricted positive sum of $(m\ell)^4$ over the squarefree $\fl$ with $\ell\le Y_0/m$ is $O(Y_0^5/m)$. Summing over $\fm$ with $m\le T^\theta$ costs a factor $O(\log 2T)$, the square classes with a given ideal part a factor at most $\#\mathcal S_K$, the ideals $\fr$ with $r\le U$ a factor $O(U)$, and the dyadic $U$ a convergent sum, since $\sum_U U^{-9}\ll1$. The total is $O(T^{10}\log(2T))$. By Lemmas~\ref{res:S:lemma:3}, \ref{res:S:lemma:5} and~\ref{res:S:lemma:6},
\begin{equation*}
T^{-10}\mathcal R(E_*\cap G)\ll\log(2T)(T^{-1/6}+T^{-1/30}+T^{-3\eta})\ll T^{-b}.
\end{equation*}
The claim follows from the monotonicity and subadditivity of the labelwise suprema.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:aux71}] The bound for $\mathcal R(E_*\cap G)$ is established in the proof of Proposition~\ref{res:S:proposition:7}, and the bound for the difference is Proposition~\ref{res:S:proposition:7} itself. The lower bound for the third minimum of $Q$ is the first assertion of Lemma~\ref{res:S:lemma:3}, and the bounds for first pairs with common binary support are Lemma~\ref{res:S:lemma:4}.
\end{proof}

\section{Regular first pairs}\label{sec:aux80}

In the proof of the upper bound, Lemma~\ref{res:main:lemma:3} covers the thin range by the exceptional event $E_*\cap G$ of Section~\ref{sec:aux71} and three events defined by the shape of a first pair of short vectors $X,Y$ in the annihilator lattice $Q$. This section treats the first of them, the event $B_R$ on which some first pair is regular: its determinant pencil $\det(sX+tY)$ does not vanish identically. We prove that the normalized contribution of this event saves the power $T^{-\eta/250}$; this is the row $B_R$ in the proof of Lemma~\ref{res:main:lemma:4}. The saving comes either from the short-zero test in the definition of the witness count or from arithmetic.

The argument splits according to the rank of the first vector $X$. When $X$ is a dyad, that is, a tensor of rank one over $F$, we mark its line and count lifts of the partners whose projection to the complementary binary block is invertible. This lifting estimate saves a power unless all minima of $Q$ are close to $D^{-1/3}$, and in that critical range the short-zero test forces an invertible projection among the first few vectors, or excludes the witness altogether. When $X$ has rank at least two, we do not bound the given pair directly. Instead we show that $X$ has many partners $B$ in $Q$ for which the pair $(X,B)$ is cyclic, so that it suffices to bound the mean number of cyclic pairs in the dual lattice $N$. This is an arithmetic problem. We fiber the cyclic pairs over their determinant cubics, on which the $K$-group $\operatorname{Res}_{F/K}\mathrm{SL}_3$ acts with a single geometric orbit of cyclic points in each fiber, and we bound the mean count in a fiber using local fiber masses at all places of $K$, the stabilizers of cyclic pairs, Tamagawa numbers of tori over $K$, and the $3$-torsion of the class group of the quadratic extension $F/K$. Over a general number field no pointwise bound for this $3$-torsion of the required strength is available unconditionally, so we keep the class-group factor explicit and average it over the quadratic extensions $F/K$ at the very end, using the theorem of Datskovsky and Wright, in the form of Bhargava, Shankar and Wang \cite[Theorem~6(a)]{BSW1}. Summing over all target cubics and combining the two cases proves the estimate in Proposition~\ref{res:V:proposition:12}.

\subsection{The statement and bands of minima}

We first state the bound and recall the notation, which is that of Section~\ref{sec:aux71} and Lemma~\ref{res:main:lemma:3}. We then record the size conventions over $K$, the size constraints that hold on the event, and the grid observation used throughout the section. The bound to be proved is
\begin{equation}
T^{-10}\sum_{\eqref{eq:main:6}}w^4\sup_P\mathbb E_P\big[\Xi\mathbf1_{E_*\setminus G}
 \mathbf1_{z\ge cD^{-1/3}}\mathbf1_{B_{\rm reg}}\big]\ll T^{-\eta/250}.\label{eq:V:1a}
\end{equation}

Here the sum runs over the labels of \eqref{eq:main:6}: squarefree integral ideals $\fm,\fl$ of $\OK$ with $\fm$ coprime to $\fl\fr$, an integral ideal $\fr$, a square class $k\in K^\times/K^{\times2}$ whose ideal part is $\fk=\fm\fl$ (these form a torsor under the finite group $\mathcal S_K$ of Lemma~\ref{lem:K-quadratic}) with $k\notin K^{\times2}$, and a dyadic $U$, subject to
\begin{equation*}
w=\Nm\fk=m\ell,\qquad T^{2-\theta}\le w\le C_0 T^2/U^2,\qquad m=\Nm\fm\le T^\theta,\qquad 1\le r=\Nm\fr\le U<T^\theta.
\end{equation*}
Put $D=\sqrt w$, $F=K(\sqrt k)$, and let $\delta=\delta_F=2^{-\nK}|D_F|^{1/2}=|D_K|\,w^{1/2}/\Nm\fe_k$ be the covolume of $\OF$ of Lemma~\ref{lem:K-quadratic}, where $\fe_k\mid2$ is the integral ideal with $\mathfrak d_{F/K}=4\fk\fe_k^{-2}$; thus $\delta\asymp_K D$. With the level-one constants $d,\nu$ of Section~\ref{sec:aux33}, the parameters are
\begin{equation*}
0<\eta<\min(1/10,\nu/[100(d+1)]),\quad b=\eta/12,\quad 0<\theta<b/200,\quad L=T^{2\theta},\quad t=T^{-\eta}.
\end{equation*}

For a full projective rank-three $\OF$-module $P$ with determinant ideal of norm $a_P$, we use the unconditional probability on $\mathrm{SL}(P)\backslash\mathrm{SL}_3(\Finf)$. With the metrics and the lattice of Section~\ref{sec:aux27}, put
\begin{equation*}
M=(\ell a_P/\delta)^{1/3}\bar g^t\mathcal H(P)g,\quad N=M^{\vee,\mathrm{tr}},\quad W=\operatorname{span}_{\mathbb R}(M\cap B_L),\quad A=M\cap W,\quad Q=N\cap W^{\perp_{\mathrm{tr}}}.
\end{equation*}
Here the scalar $(\ell a_P/\delta)^{1/3}$ is a positive real number acting in the same way at every archimedean place, $M$ and $N$ are $\OK$-lattices of rank $9$ in $\Herm_3(\Finf)$, and rational structures, that is, $K$-structures, are transported along with the lattices. Since $M\cap B_L$ need not be stable under multiplication by $\OK$, we take $W$ to be the real span of the $K$-span of $M\cap B_L$; it is the real span of a transported $K$-subspace, and $A$ and $Q$ are $\OK$-lattices of full rank in their real spans.

We measure sizes in the normalization of Lemma~\ref{lem:K-minima}. For a vector $v$ in one of these real spaces we call $\|v\|^{\nK}$ its length, where $\|\cdot\|$ is the Euclidean norm; for an $\OK$-lattice $\Lambda$ we call the numbers $\mu_i(\Lambda)^{\nK}$, where $\mu_1(\Lambda)\le\mu_2(\Lambda)\le\cdots$ are its $K$-minima, the minima of $\Lambda$, and we write $\lambda_i(\Lambda)$ for them. Lemma~\ref{lem:K-minima} shows that the product of the minima of $\Lambda$ is comparable to the covolume of $\Lambda$ as a $\mathbb Z$-lattice in its real span, that $\Lambda$ has $\asymp\prod_i\max(1,R/\lambda_i)$ points of length at most $R$, and that the same holds for the saturated sublattices spanned by vectors attaining the first minima. For $K=\mathbb Q$ these are the ordinary lengths and minima. The ball $B_L$ consists of the vectors of length at most $L$. Under this normalization the arguments below have the same exponents as for $K=\mathbb Q$; constants may depend on $K$.

Let $j$ be the $K$-dimension of the $K$-span of $M\cap B_L$, put $n=9-j$ and $H=\operatorname{covol} A$, and write $x,y,z,u,v$ for the minima of $Q$, as far as its rank $n$ allows. The count $\Xi$ is the number of distinct rational three-spaces (three-dimensional $K$-subspaces) that have an independent spanning triple in $M\cap B_L$ whose determinant is smooth, has no $K$-rational flex, and has no nonzero integral zero of length $\le T^{1/2}$ with respect to that same triple, in the normalization of Section~\ref{sec:aux14}. The event $E_*$ is that of Section~\ref{sec:aux71}: $4\le j\le6$, $c_2T^{-1}L^{-2}\le\lambda_1(M)<T^{-2\eta}$ with the constant of Section~\ref{sec:aux47}, and, for each $\Lambda=A,Q$ with first minima $S,B$, the conditions $H<T^{-b/10}SB$, $H<T^{-b/2}S^2$ if some shortest vector has rank at least two, and $H<T^{-1/4}S$ if some shortest vector has rank one. A first pair is a $K$-independent pair $X,Y$ in $Q$ of lengths $x,y$. The exceptional set $G$ is the union of three events: the product bound $\lambda_1(M)\lambda_1(N)\ge T^{-100\eta}$; a first pencil that vanishes identically without being supported on a common field plane; and, only when $n\le4$ or $n=5$, $v\ge T^{-1/100}$, a first pair in which $X$ is a dyad and $Y$ vanishes on the complementary binary block. Finally, $B_{\rm reg}$ is the event that some first pair has a nonzero determinant polynomial. The left side of \eqref{eq:V:1a} is therefore the normalized contribution of the event $B_R$ of Lemma~\ref{res:main:lemma:3}. All terms are nonnegative, so we may enlarge this event by ignoring $G$ altogether, and we do so.

On this event the lattices obey the following constraints, and the minima of $Q$ take few dyadic values.

\begin{lemma}\label{res:V:lemma:1}
 On the regular-first-pair event with $\Xi>0$, writing $a=\lambda_n(Q)$, we have
\begin{equation}
y\gg D^{-1/3},\quad a\ll L^{-1},\quad H\asymp xy\cdots a\ll T^{-2\eta} L^{j-1},\quad \Xi\ll L^{3j} H^{-3}.\label{eq:V:2}
\end{equation}
For each rank there are $O(\log^5(2T))$ factor-two bands of minima, and all of them lie between fixed powers of $T$.
\end{lemma}

\begin{proof}
By Section~\ref{sec:aux46}, there is a positive real scalar $\kappa_0$ with $\kappa_0^{\nK}\asymp_K D$, acting in the same way at every archimedean place, such that the cubic form $f=\kappa_0\det$ takes its coefficients, on $K$-independent vectors of $N$, in a fractional ideal $\mathfrak f$ of $K$ with $\Nm\mathfrak f\gg_K1$. The determinant polynomial $f(sX+tY)$ of a regular first pair is therefore a nonzero binary cubic form with coefficients in $\mathfrak f$. Let $c$ be a nonzero coefficient. At each archimedean place $v$ the components of $X,Y$ have absolute value at most $\|X\|,\|Y\|$, so $|c|_v\ll(\kappa_0\|Y\|^3)^{d_v}$, and the product over $v$ gives $\Nm(c)\ll\kappa_0^{\nK}\|Y\|^{3\nK}\asymp Dy^3$. On the other hand $\Nm(c)\ge\Nm\mathfrak f\gg1$, since $c\OK\subseteq\mathfrak f$. This gives the first bound in \eqref{eq:V:2}. The remaining claims are the lattice comparisons of Sections~\ref{sec:aux56} and~\ref{sec:aux71} (for the last minimum, see the proof of Lemma~\ref{res:S:lemma:3}), combined with Lemma~\ref{lem:K-minima}; for the upper bound on $H$ we extend a shortest primal vector to $j$ $K$-independent vectors of the ball. The bound on $\Xi$ is a packing bound: by Lemma~\ref{lem:K-minima} the lattice $A$ has $O(L^j/H)$ points in $B_L$, so this bounds the number of ordered triples, and this count dominates the number of spaces. Finally, all minima lie between fixed powers of $T$ by the same comparisons, so each of the at most five minima of $Q$ takes $O(\log(2T))$ dyadic values.
\end{proof}

From now on we work in a fixed factor-two band of the minima, and the same letters denote the sizes of the minima up to fixed factors. In the arguments below, a specified first pair may always be extended successively within the spans of the relevant balls.

We shall repeatedly use the following grid observation. Let $\omega_1,\dots,\omega_{\nK}$ be a fixed $\mathbb Z$-basis of $\OK$, and for $R\ge1$ let $\mathcal B(R)$ be the set of $\sum_i c_i\omega_i$ with $c_i\in\mathbb Z$ and $|c_i|\le R^{1/\nK}$; it has $\asymp R$ elements, each of absolute value $\ll R^{1/\nK}$ at every archimedean place. Given $K$-independent generators of lengths $s_i$ and a radius $r\ge\max s_i$, the grid consists of the combinations $\sum_i\beta_i e_i$ with $\beta_i\in\mathcal B(Cr/s_i)$, for a sufficiently large constant $C$ depending only on $K$. All grid points have length $O(r)$, and the number of grid points is $\asymp\prod_i r/s_i$. A nonzero polynomial of bounded total degree on the span is nonzero on at least half of the grid. To see this, note that the grid is a product set $\prod_i\mathcal B_i$ of finite subsets of $K$, and apply the Schwartz--Zippel bound over the field $K$: the proportion of zeros is at most the degree divided by the smallest of the sets $\#\mathcal B_i$; this is proved by induction on the variables, using a nonzero leading coefficient and the bound for the number of roots of a polynomial in one variable over a field.

\subsection{First pairs anchored at a dyad}

We now treat regular first pairs whose first vector is a dyad, and prove that each band saves $T^{-\kappa}$ with $\kappa=1/400$ (Lemma~\ref{res:V:lemma:4}). The saving combines a lifting estimate (Lemma~\ref{res:V:lemma:2}) with a consequence of the short-zero test (Lemma~\ref{res:V:lemma:3}).

Fix a regular first pair with $X$ a dyad, and write $\pi$ for the projection to the quotient binary block off the $F$-line of $X$, represented orthogonally in the frames of Section~\ref{sec:aux46}. The dyad $X$ serves as a mark; the $\OK$-module $Q\cap KX$ is saturated in $N$ as well, because $Q$ is saturated in $N$. We count ordered partners modulo $N\cap KX$, and we record their crosses as well as their binary blocks.

The first estimate counts lifts of the partners whose binary block is invertible.

\begin{lemma}\label{res:V:lemma:2}
 Fix a band, and let $2\le i\le n$. Consider the event that the first $i$ $K$-independent vectors beginning with $X,Y$, of successive lengths $s_1=x,s_2=y,\ldots,s_i=r$, have a $K$-linear combination with invertible projection. The probability of this event divided by $H^3$, which here denotes the cube of the band product, is
\begin{equation}
\ll_\epsilon T^\epsilon\frac{m^2 x r^8}{D (s_2\cdots s_n)^3}\frac{s_2\cdots s_i}{r^{i-1}}+O(T^{-50}).\label{eq:V:3}
\end{equation}
If $\pi Y$ has rank one, this ratio is also $\ll_\epsilon T^\epsilon x/(m^2 D y (s_3\cdots s_n)^3)$.
\end{lemma}

\begin{proof}
By Section~\ref{sec:aux56}, the mean over marked lines is $\ll \log(2w)x^3/(mD)$. We disintegrate by content as in Lemma~\ref{res:U:lemma:1}: each marked column carries its own determinant-fixed Haar law on the binary quotient, and a uniform row shear. Normalize the column module to height one (covolume $\delta^3$) as in Section~\ref{sec:aux46}. Then the marked line has height $h\asymp x/c_0$, where $c_0^3=\delta/\ell$, the quotient has height $1/h$, and the lattice of crosses with zero block has covolume $\asymp Dx/m$. The projected raw tensor lattice is $c_0$ times the lattice of binary Hermitian matrices with diagonal entries in $\OK$ (locally, in the ideal prescribed by the module) and off-diagonal entries in the fractional $\OF$-ideal $\mathfrak j=\mathfrak D_{F/\mathbb Q}^{-1}\fb^{-1}$, where $\fb=\mathfrak P_\fl^{-1}$ is the ideal of Lemma~\ref{lem:K-quadratic} and $\mathfrak D_{F/\mathbb Q}$ is the different; by local splitting at each prime of $K$ the projection is onto. By Section~\ref{sec:aux46}, multiplication by an element of $2\fm$ of norm $\ll_K m$ (Lemma~\ref{lem:K-balanced}) clears this ideal up to a fixed fractional ideal of bounded norm, and rescaling the quotient columns by $h^{1/4}$ gives height one. Hence the number of invertible projections of length $O(r)$ is at most the ordinary binary count $n(R')$ of Section~\ref{sec:aux73} with $R'\ll mr\sqrt h/c_0\ll r\sqrt{mDx}$.

For a fixed such projection, the translate of the cross modulo the cross lattice is uniformly distributed. Indeed the shear adds the row times the invertible block; this map is onto over $\Kinf$ and has periods in the cross lattice, since it preserves the lattice. A fixed cross and block determine at most one class modulo $N\cap KX$. Tiling therefore bounds the conditional expected count by $Cmr^4 n(R')/(Dx)$, ignoring the size of the diagonal.

On the other hand, the grid observation applied to generators $2,\ldots,i$ produces $\gg K_0=r^{i-1}/(s_2\cdots s_i)$ distinct such classes of length $O(r)$, because the block determinant is a nonzero polynomial and these vectors are $K$-independent modulo $X$. By Markov's inequality, conditionally on the mark, the probability is at most $\min(1,Cmr^4 n(R')/(DxK_0))$. We apply Section~\ref{sec:aux73} with cap parameter $\min(1,Cmr^4/(DxK_0))$ and error $T^{-300}$; the two caps agree because the count is an integer, and all radii are polynomial. This gives $\ll_\epsilon T^\epsilon m^3 x r^8/K_0+T^{-300}$. Multiplying by the mark intensity, dividing by the cube of the band product, and using the polynomial lower bound $x\gg T^{-C}$ for large $T$ (Section~\ref{sec:aux56}) gives \eqref{eq:V:3}.

The alternative bound follows from the marked rank-one projection bound $O(\log(2w)y^2x/m)$ of Section~\ref{sec:aux56}, applied before integration, or directly from Lemma~\ref{res:U:lemma:1} on the quotient, where the normalized line height is $O(y\sqrt h/c_0)$. No shortestness condition is imposed on the unfolded measure.
\end{proof}

The bound \eqref{eq:V:3} may fail to save a power when the minima of $Q$ are close to $D^{-1/3}$. In that critical range the short-zero test in the definition of $\Xi$ forces additional structure. In the next proof we use heights of polynomials over $K$: for a nonzero polynomial $g$ with coefficients in $K$ and a place $v$ of $K$, let $|g|_v$ be the maximum of the normalized absolute values of its coefficients, and let $\mathrm H(g)=\prod_v|g|_v$, the product over all places. By the product formula $\mathrm H(g)$ depends only on $g$ up to a factor in $K^\times$, and $\mathrm H(g)\ge1$, since a coefficient $c\ne0$ gives $\prod_v|g|_v\ge\prod_v|c|_v=1$. If $g=g_1g_2$, then $|g|_\fp=|g_1|_\fp|g_2|_\fp$ at every finite place (Gauss's lemma over the discrete valuation ring $\mathcal O_\fp$), and $|g|_v\gg|g_1|_v|g_2|_v$ at every archimedean place, with a constant depending only on the degrees, by compactness of the unit spheres; hence $\mathrm H(g_1)\mathrm H(g_2)\ll\mathrm H(g)$.

\begin{lemma}\label{res:V:lemma:3}
 Put $q=D^{-1/3}$ and $\kappa=1/400$, and work on the witness locus $\Xi>0$. If $x\ge qT^{-\kappa}$ and $z\le qT^\kappa$, then the first three vectors beginning with this pair admit an invertible binary combination. If $n=5$, $x\ge qT^{-\kappa}$ and $v\le qT^\kappa$, then there is no witness at all. Both assertions remain valid, for large $T$, when the cutoffs are changed by fixed factors.
\end{lemma}

\begin{proof}
The proof has three steps. First we show that $Q$ has no short vector with zero binary block other than those $K$-dependent on $X$. Then we deduce the first assertion, and finally we treat the case $n=5$.

We rule out any $J\in Q$, $K$-independent of $X$, with $\pi J=0$ and length $B\ll qT^{10\kappa}$. Such a $J$ has nonzero cross, so it has rank two, supported on a common field plane with $X$. By the nonzero integral gradient at $J$ (Section~\ref{sec:aux46}), the primitive primal dyad on the annihilator has length $A_*\ll D B^2$. The saturated pencil has area $\gg x y$, because $Q$ is saturated in $N$, so the minima of the pencil are at least the corresponding minima of $Q$. The projection estimate \eqref{eq:Q4:5}, applied to the original witnessing slices, therefore gives a nonzero integral zero of length
\begin{equation}
\ll L^2 m A_*^2/(Dxy)\ll L^2 m D B^4/(xy)\ll D^{1/3} T^{41\kappa+5\theta}=o(T^{1/2}),\label{eq:V:4}
\end{equation}
where we used $y\gg q$. This contradicts the short-zero test.

Next let $Z$ be the third vector, and suppose that the first three vectors have no invertible binary combination. Then the projections of $Y,Z$ lie on a single dyad direction, since two $K$-independent rational binary dyads have distinct $F$-lines and an invertible sum. Also $\pi Y\ne0$ by regularity, since a pencil with both blocks zero is singular. In a field frame, the projected block of $sY+tZ$ is a scalar linear form times a fixed dyad, so the three-by-three determinant is divisible by that linear form (it vanishes when the block does). Thus a linear form $l$ over $K$ defining the kernel of the block divides the binary cubic $f(sY+tZ)$, whose coefficients lie in $\mathfrak f$. This cubic is nonzero, because adding $X$ does not change the determinant when the binary determinant vanishes. We bound the size of $l$. The coefficients of $f(sY+tZ)$ have $\prod_{v\mid\infty}|f|_v\ll Dz^3$, as in the proof of Lemma~\ref{res:V:lemma:1}, and $\prod_\fp|f|_\fp\le\Nm\mathfrak f^{-1}\ll1$; hence $\mathrm H(l)\ll\mathrm H(f(sY+tZ))\ll Dz^3$ by the multiplicativity of heights recorded above. By Lemma~\ref{lem:K-balanced} we may scale $l$ by an element of $K^\times$ so that its content ideal is one of the fixed representatives $\mathfrak c_1^{-1},\dots,\mathfrak c_{h_K}^{-1}$ of the ideal classes, and then by a unit so that the archimedean sizes $|l|_v^{1/d_v}$ are balanced. Then $l$ has coefficients in $\mathfrak c_i^{-1}$ and length $\ll\mathrm H(l)\ll Dz^3$. The kernel therefore yields a vector $J$ as in the first step, of length $O(Dz^4)$. This proves the first assertion.

Finally let $n=5$, and take the four successive partners up to the one of length $v$. The kernel of $\pi$ on the $K$-span of $Q$ has $K$-dimension at most two. Indeed, every witness slice has zero first diagonal and three $F$-independent crosses: a kernel combination would have first row and column zero and a cofactor killing all derivatives, contrary to smoothness. Thus, besides the diagonal $X$, the crosses in the kernel lie in a one-dimensional annihilator; this is the argument of Lemma~\ref{res:S:lemma:2}. Hence the four projected partners span at least three dimensions over $K$. After the conversion to ordinary coordinates in the proof of Lemma~\ref{res:V:lemma:2}, they have lengths $O(v\sqrt{mDx})\ll T^{(3\kappa+\theta)/2}$ in a height-one ordinary binary $\OK$-lattice of rank four and covolume $\asymp D$ (one off-diagonal $F$-entry contributes covolume $\asymp\delta$, and the square of the module height enters as in Section~\ref{sec:aux46}). By Lemma~\ref{lem:K-minima} the product of the four minima of this lattice is $\asymp D$, so four $K$-independent vectors of this length cannot exist there, and the projections span a three-space.

This three-space is nondegenerate for the polar form of the binary determinant. Otherwise its radical contains a nonzero rational dyad, since the space is $K$-rational before transport and the determinant is $K$-rational up to a scalar. In a frame adapted to the $F$-line of this dyad, polarization shows that the space is the hyperplane on which the complementary diagonal vanishes. Its projection to crosses then has $K$-dimension two, so two of the four vectors have $K$-independent projected crosses. But in the ordinary height-one binary lattice, the crosses with zero diagonal form an $\OK$-lattice of rank two (an $\OF$-lattice of rank one) and covolume $\asymp\delta$: locally it is the line times the conjugate quotient with no twist, and their heights multiply to one (equivalently, this is the height-one off-diagonal ideal calculation of Section~\ref{sec:aux73}). By Lemma~\ref{lem:K-minima} that lattice contains no two $K$-independent vectors of length $O(T^{(3\kappa+\theta)/2})$.

Consequently the four-by-four matrix of the polar form on the four projected vectors has rank three. For the quadratic form we take the coefficient of $s$ in $f(sX+J')$, as a function of $J'$. It is a nonzero scalar multiple of the binary determinant, and taking differences shows that its polar entries lie in the fixed fractional ideal $\mathfrak f$ and have length $O(Dxv^2)\ll T^{3\kappa}$, in the sense that the product over the archimedean places of their absolute values is of this size; after a common balancing unit, which does not affect the argument, each entry is $O(T^{3\kappa/\nK})$ at every archimedean place. A nonzero column of the adjugate gives a $K$-linear relation with coefficients in $\mathfrak f^{3}$ and of length $O(T^{9\kappa})$, and by nondegeneracy this is a relation among the projections themselves. The corresponding combination of partners is $K$-independent of $X$ and has length $O(qT^{10\kappa})$, contradicting the first step, that is, \eqref{eq:V:4}.
\end{proof}

Combining the two lemmas gives the saving for dyad anchors.

\begin{lemma}\label{res:V:lemma:4}
 For each band with a regular first pair through a dyad, the probability on the witness locus divided by the cube of the band product is $\ll_\epsilon T^\epsilon m^2 T^{-\kappa}+O(T^{-50})$.
\end{lemma}

\begin{proof}
Suppose first that $n\ge4$. Among the first four vectors there is a combination with invertible projection, since the kernel dimension argument in the proof of Lemma~\ref{res:V:lemma:3} gives at least two $K$-independent projections. Taking $r=u$ in \eqref{eq:V:3} and omitting the factor $T^\epsilon m^2$ and the negligible error, we obtain
\begin{equation*}
\frac{x u^3}{D y^2 z^2}\begin{cases}1&n=4,\\v^{-3}&n=5.\end{cases}
\end{equation*}
For $n=4$ this is not small by itself when $y,z$ are critical. For either rank it is $\ll X_0/(Y_0^2 Z_0^2)$, where a capital letter denotes the corresponding minimum divided by $q$; here we used $u\ll1$. For $n=3$, if the first three vectors have an invertible projection, then \eqref{eq:V:3} gives $x z^4/(D y^2)\ll D^{-2/3}$; otherwise the alternative bound of Lemma~\ref{res:V:lemma:2}, normalized in the same way, is $\ll X_0/(Y_0 Z_0^3)$. Since $Y_0\gg1$ and $X_0\le Y_0\le Z_0$, each of these bounds that could be large saves $T^{-\kappa}$ unless $X_0\gg T^{-\kappa}$ and $Z_0\ll T^{\kappa/2}$. In that remaining range, Lemma~\ref{res:V:lemma:3} allows us to take $r=z$, and this settles $n=3$. For $n=4$ the new cost is $x z^4/(D y^2 u^3)\le z/(D y)\ll D^{-2/3}$. For $n=5$ it is
\begin{equation*}
X_0 Z_0^4/(Y_0^2 U_0^3 V_0^3)\ll Z_0/V_0^3,
\end{equation*}
where $U_0=u/q$ and $V_0=v/q$. This saves $T^{-\kappa}$ unless $V_0\ll T^\kappa$, and that case is excluded by the second assertion of Lemma~\ref{res:V:lemma:3}.
\end{proof}

\subsection{Escaping the noncyclic locus}

We turn to regular first pairs whose first vector has rank at least two. Here we do not bound the given pair; instead we show that $X$ has many partners $B$ for which the pair $(X,B)$ is cyclic in the following sense. The remaining subsections then bound the mean number of cyclic pairs.

A pair is \emph{cyclic} if its determinant polynomial is nonzero and no geometric projective member of the pencil has rank below two. Equivalently, after a change of basis making the first member invertible, the quotient operator has minimal polynomial of degree three. Indeed, over an algebraic closure the rank condition says that each eigenspace has dimension one, that is, there is a single Jordan block for each eigenvalue.

\begin{lemma}\label{res:V:lemma:5}
 If the regular first pair has $\operatorname{rank} X\ge2$, there are $\gg a^n/H$ distinct vectors $B\in Q$ of length $O(a)$ such that $(X,B)$ is cyclic.
\end{lemma}

\begin{proof}
We work before transport, in a $K$-basis of the $K$-span of $Q$, and let $B$ be the generic member, with independent indeterminates as coordinates. The generic pair is regular, because the given first pair is. Suppose that generically the pencil has a geometric member of rank at most one. This member must be $B-\lambda X$. By the cofactor identity its root is a multiple root of the determinant polynomial, and it is the only multiple root. Hence $\lambda$ is fixed under every automorphism of an algebraic closure of the rational function field over $K$ that fixes this field, so in characteristic zero it belongs to the rational function field over $K$. Some two-by-two minor of $X$ is nonzero, and the corresponding minor equation makes $\lambda$ integral over the polynomial ring over $F$, after division by its constant leading coefficient. By unique factorization in the polynomial ring over $F$, the denominator of $\lambda$ in lowest terms is therefore constant. Scaling $B$ and uniqueness then show that $\lambda$ is a homogeneous linear polynomial, with coefficients in $K$. The map $B\mapsto B-\lambda(B) X$ then has image of $K$-dimension at least $n-1\ge2$, consisting entirely of tensors of rank at most one. This is impossible for $K$-rational Hermitian matrices over the quadratic extension $F$: two $K$-independent dyads have different $F$-lines, and their sum has rank two. Thus a generic partner is cyclic.

To count partners we need a nonvanishing certificate of bounded degree. Choose a fixed combination $X+iB$ that is generically invertible (one of $i=1,2,3,4$ works), put $C=(X+iB)^{-1}B$, and take a nonzero three-by-three minor of the three vectorized powers $1,C,C^2$, clearing denominators by multiplying by the determinant. This polynomial is generically nonzero, and cyclicity holds wherever it does not vanish. Applying the grid observation to $n$ $K$-independent generators attaining the minima of $Q$, with $r=a$, and using \eqref{eq:V:2} and Lemma~\ref{lem:K-minima}, gives at least half of $\asymp a^n/(xy\cdots a)\asymp a^n/H$ grid points, all of which are cyclic partners. The count is of vectors, not of directions.
\end{proof}

\subsection{Coordinates and local fiber masses}

It remains to bound the mean number of cyclic pairs of prescribed lengths. We fiber the pairs over their determinant cubics and estimate the mass of each fiber, first locally at every place of $K$ and then globally. This subsection sets up coordinates and proves the local bounds. The pairs are counted in the dual tensor lattice, not in a chart of the witness.

We begin with coordinates and a polynomial cutoff on the module.

\begin{lemma}\label{res:V:lemma:6}
 Use the height-one column normalization of Section~\ref{sec:aux46}, and regard raw dual tensors as forms on the conjugate algebraic dual column module $P'=(\bar P)^*$, via the inverse adjoint embedding. Give the raw tensor lattice, an $\OK$-lattice of rank $9$ in the $K$-space of Hermitian matrices, the following measures: at a prime $\fp$ of $K$, the Haar measure on its completion at $\fp$ of total mass one; at the archimedean places, Lebesgue measure in the metric of $N$. Then the source measure on each matrix is the unit-box measure at the finite places, and at infinity it is comparable to ordinary Lebesgue measure in the metric of $N$, with constants depending only on $K$. The target is the four coefficients of $f(sA+tB)$, a vector in $K^4$, with the sign of $f$ fixed. It equals $\kappa_0$ times the determinant in the measured real frame, where $\kappa_0^{\nK}\asymp D$, and at each prime $\fp$ it equals, up to a unit of $\mathcal O_\fp$, an element generating $8\fm\,\mathcal O_\fp$ times the determinant in local module frames. On the target locus, the embedded height-one module $P'$ has a real $\mathbb Z$-basis such that the basis and its inverse have norm $\le T^{C}$ for a fixed $C$ (enlarging constants for bounded $T$).
\end{lemma}

\begin{proof}
The rational and finite assertions follow from the change of determinant and the dual ideal computation of Section~\ref{sec:aux46}: changing to a local basis of $P$ at $\fp$ extracts a determinant of valuation equal to the $\fp$-part of the determinant ideal of $P$, and the height-one real embedding contributes the norm $1/a_P$ before the tensors are scaled by $c_0$. The real source covolume is determined up to factors depending only on $K$, because $M$ has covolume one and the trace distortion is fixed. Under the inverse adjoint, the Haar law on the dual presentation is the corresponding module law, with a fixed determinant frame.

For the cutoff, note that every nonzero vector in the embedded $P$ generates a saturated $\OF$-line whose height is at most a constant times its squared length; to see this, divide the product over the archimedean places of $F$ of the local lengths by the norm of the content ideal, which is at least one. By Section~\ref{sec:aux46}, the primitive dyad has length comparable to $c_0$ times this height. Thus the polynomial lower bound $\lambda_1(N)\gg T^{-C}$ gives a polynomial lower bound on the column minimum. The covolume of the column module is $\delta^3$, so the construction of a reduced basis in Section~\ref{sec:aux56}, together with Lemma~\ref{lem:K-minima}, gives polynomial bounds for a $\mathbb Z$-basis and its inverse. Finally, local bases show that the additive trace dual is the algebraic dual times the inverse of the different $\mathfrak D_{F/\mathbb Q}=\mathfrak D_{F/K}\mathfrak D_{K/\mathbb Q}$. The relative different $\mathfrak D_{F/K}$ divides $2\fk$, and $\mathfrak D_{K/\mathbb Q}$ is fixed; by Lemma~\ref{lem:K-balanced}, multiplying back by an element of $F$ generating this different up to an ideal of bounded norm and applying conjugation changes the bounds by at most polynomial factors, also at the split places. This proves the lemma.
\end{proof}

Write $\Phi$ for this pair map, sending a pair to its target. On cyclic points we use the relative gauge $\omega=dA\,dB/d\Phi$, whose denominator consists of the four ordinary coefficient differentials. It is smooth there. Indeed, after splitting $F$, the action of $\operatorname{Res}_{F/K}\mathrm{SL}_3$ is by left and right special-linear multiplication, and for an invertible first member one may vary its determinant and the three entries of the last column of a companion quotient independently. The same argument applies on cyclic reduction at good primes, when the leading coefficient is a unit. Moreover, all cyclic geometric points of one fiber are conjugate under this action: identify first matrices of the same determinant, then conjugate the companion quotients, adjusting the determinant of the conjugating matrix by a scalar over the algebraic closure. The pair space has $K$-dimension $18$, the target has dimension $4$, the fibers have dimension $14$, and $\operatorname{Res}_{F/K}\mathrm{SL}_3$ has dimension $16$.

Next we bound the local masses of the cyclic fibers of $\Phi$. At a prime $\fp$ of $K$ the algebra $F_\fp=F\otimes_K K_\fp$ is an unramified quadratic field, a ramified quadratic field, or split; at an archimedean place $v$ it is $\mathbb C$, $\mathbb R\times\mathbb R$ or $\mathbb C\times\mathbb C$. We write $q_\fp=\Nm\fp$, and $\ell_\fp(x)=\max(0,-\log_{q_\fp}|x|_\fp)$ for the positive inverse logarithm in base $q_\fp$; at archimedean places $\ell_v(x)=\max(0,-\log_2|x|_v)$.

\begin{lemma}\label{res:V:lemma:7}
 For any nonzero target $G_0\in K^4$ with coefficients in the target ideal of Lemma~\ref{res:V:lemma:6} and of polynomial size, the total cyclic fiber mass in the finite integral pair box at a prime $\fp$ is $O((1+n_\fp)^C)$, where $n_\fp$ is the minimum $\fp$-adic valuation of the coefficients. At the archimedean places together, for lengths $\le s,t'$ respectively, with $T^{-C_1}\le s,t'\le T^{C_1}$, it is
\begin{equation}
\ll_{C_1}(1+\log T)^C s^3(t')^3/D^4.\label{eq:V:5}
\end{equation}
The constant $C$ is absolute, and the constants in the finite bound depend only on $K$; they are absolute at primes not dividing $2$.
\end{lemma}

\begin{proof}
The proof computes the pushforward density in explicit coordinates. We first bound the mass on a chart where one member has a unit diagonal pivot. We then reach such charts at the archimedean places, at odd unramified primes and at the primes above two, and treat odd ramified primes separately. A final paragraph shows that the density bounds hold at every nonzero target.

Fix a place, and work in ordinary integral coordinates (upper entries in the local order of $F$); suppose that one member has a unit diagonal pivot. A change of the binary variables in $\mathrm{SL}_2(\mathcal O_\fp)$ makes the pivot belong to $X$; at an archimedean place we first restrict to a bounded unit shell with a pivot bounded below, and use bounded changes with bounded inverses. All pivot entries are integrated. By congruence we eliminate the $X$-part of the other first-row entries; for fixed row data this translates the lower block. A unimodular local change (using a gcd in the valuation ring, which is a principal ideal domain, separately in the two factors of a split algebra), or a unitary or orthogonal change at an archimedean place, separately on the two split factors, rotates the remaining pair of $Y$-entries to $(q_1,0)$. This preserves the conditional measure of the lower block and changes the target by a unit or by a bounded nonzero scalar. The resulting determinant is
\begin{equation*}
X(lH'-\mathrm N z')-n'Y^2 H',\qquad n'=\mathrm N q_1,
\end{equation*}
where $l,H'=H_0X+H_1Y$ are scalar linear forms and $z'$ is a linear form with values in the quadratic algebra, and $\mathrm N$ is the norm from $F_\fp$ to $K_\fp$. For the row data, the shell $|n'|_\fp=q_\fp^{-b'}$ costs $O((1+b')q_\fp^{-2b'})$, since both entries are divisible by the gcd (in the split case, sum the two valuations). The same dyadic bound holds at an archimedean place by radial integration in each factor. Null sets are ignored in computing pushforward densities.

Write the transformed target as $(a',b',c',d')$, in descending powers of $X$. Solving $-n'H_1=d'$ costs $|n'|^{-1}$. Let $g=\max(|H_0|,|H_1|)$, and let $g_0$ be an element of this size, a generator of the ideal generated by $H_0,H_1$ at a finite place. Align $H'$ along the first binary coordinate by a unimodular or bounded change. In
\begin{equation*}
lH'-\mathrm N z'=a'X^2+b'XY+(c'+n'H_0)Y^2
\end{equation*}
solving the first two coefficient equations for $l$ costs $g^{-2}$. The last equation requires the norm of the second coefficient of $z'$ to equal, up to sign and a unit (bounded above and below at an archimedean place),
\begin{equation}
(a'H_1^2-b'H_1H_0+c'H_0^2+n'H_0^3)/g_0^2 .\label{eq:V:6}
\end{equation}
The first solved equation also confines the norm of the first coefficient of $z'$ to a ball of radius $O(g)$, with radius $g$ in the integral chart. The measure of this set is $O(g(1+\ell(g)))$. This holds because on bounded boxes the norm density of a quadratic algebra is bounded. At a complex place this follows from polar area. In a local field $F_\fp$ that is a quadratic extension of $K_\fp$, the shell of norm valuation $i$ has measure $O(q_\fp^{-i})$, and the image of the unit norm map has bounded index in $\mathcal O_\fp^\times$: for unramified extensions, norms of units are onto, since residue norms of finite fields are onto and the norm on principal units is onto by the trace; for ramified extensions the image contains the unit squares, whose index in $\mathcal O_\fp^\times$ is $2$ for $\fp\nmid2$ and at most $2^{[K_\fp:\mathbb Q_2]+2}$ for $\fp\mid2$. On each coset of the image the pushforward is uniform, by multiplication. In the split case we integrate one factor first, obtaining $O(1+\ell(\text{target}))$ by summing the admissible shells; this gives the asserted ball bound also at zero.

The integration over $H_0$ supplies the other factor $O(g)$. After the substitution $H_0=g_0 u$, the logarithm that may arise from \eqref{eq:V:6} averages to $O(1+\ell(n'g_0))$ over the containing ball, because the polynomial in $u$ has leading coefficient $n'g_0$. To see this, factor over an algebraic closure of $K_\fp$: the part of the unit ball within distance $q_\fp^{-i}$ of any root has measure at most $q_\fp^{-i}$ (by subtraction), and the analogous estimate holds at archimedean places. The same argument bounds every fixed moment of the logarithm. There are $O(1+\ell(d'))$ choices of $g$, since $g\ge |d'/n'|$ and the row is bounded. Hence, after summing over the row shells, the remaining cost is polynomial in $1+\ell(d')$. Here $d'$ is the original target evaluated at the zero of the pivot, up to units or bounded factors. On each pivot chart we integrate over the other pivot coefficient, holding the first a unit or bounded below. The average of these powers is $O((1+n_\fp)^C)$ at $\fp$, or $O((1+\log^+(1/|G_0|_v))^C)$ at an archimedean place $v$ for the determinant target at unit scale. Indeed, the dehomogenized polynomial has the coefficient size of the target up to fixed factors. In its factorization, use the leading coefficient times $\prod\max(1,|\alpha|_v)$ over its roots $\alpha$; this equals the coefficient size at nonarchimedean places, by Gauss's lemma, and is comparable to it at archimedean places, by compactness. Distant roots cost no extra logarithm. This proves the bound on pivot charts.

It remains to reach a pivot chart. At an archimedean place $v$, polarization shows that finitely many changes produce a pivot; we sum over common dyadic scales $2^{-j'}$ of the two matrices, with density factor $2^{-6d_vj'}$ (there are $18d_v$ real source coordinates and $4d_v$ real cubic coordinates). For the unequal boxes we first rescale the two matrices separately. In our normalization a vector of length $\le s$ has components of absolute value $\le s^{1/\nK}$ at every archimedean place, so the box at $v$ has side $s^{1/\nK}$, and the source Jacobian at $v$ is $(s^{9}(t')^{9})^{d_v/\nK}$, while the target Jacobian is comparable to $(D^4s^6(t')^6)^{d_v/\nK}$, since the real multiplier $\kappa_0$ satisfies $\kappa_0^{\nK}\asymp D$. Taking the product over the archimedean places gives the factor $s^3(t')^3/D^4$, and the logarithmic factors multiply to a power of $1+\log T$, since there are at most $\nK$ places. After rescaling, a nonzero target has $|G_0|_v\ge T^{-O_{C_1}(1)}$ at every archimedean place $v$: its coefficients lie in a fractional ideal of norm $\gg1$, so a nonzero coefficient $c$ has $\prod_{v\mid\infty}|c|_v\gg1$, while $|c|_{v'}\le T^{O(1)}$ at every other archimedean place $v'$ by the polynomial size bound. This proves \eqref{eq:V:5}. At primes $\fp$ not dividing $2$ and unramified in $F$, polarization with a residue basis of the order supplies a pivot for a primitive pair, by nondegeneracy of the trace form of $F_\fp/K_\fp$; dividing out a common factor $\pi_\fp$ costs $q_\fp^{-6}$. At the finitely many primes above two, the ordinary calculation with bounded denominators suffices: for the finitely many isomorphism types of quadratic orders of $F_\fp$ over $\mathcal O_\fp$, dual twists and multipliers generating $8\fm$ up to units, the changes to ordinary boxes have index bounded in terms of $K$. We enlarge to one homothetic ordinary box and decompose it into primitive shells. On a primitive shell, one of the diagonal evaluations, at the coordinate vectors or at their sums with an order basis coefficient, has bounded valuation, because the discriminant of the trace form is bounded at $\fp$. The pivot change of variables and the row elimination then have bounded denominators and Jacobians bounded above and below. Carrying out the preceding integration on enlarged balls changes the costs only by constants depending on $K$ (the shell indices shift by bounded amounts).

At primes $\fp\nmid2$ ramified in $F$ we write a pair as symmetric matrices plus $\xi$ times alternating matrices with skew vectors $v_1,v_2$, where $\xi^2$ is $\pi_\fp$ times a unit in the integral chart and $\pi_\fp^{-1}$ times a unit in the fractional chart. By Section~\ref{sec:aux46} these are the two possibilities, the fractional chart occurring at $\fp\mid\fm$. Expanding the determinant shows that, up to units, the target maps are $\det S+\pi_\fp u v^t S v$ and $\pi_\fp\det S+u v^t S v$ respectively, for linear $S,v$ and a unit $u$. In the integral chart, a nonzero symmetric reduction gives a pivot by polarization of quadratic forms over the residue field $k_\fp$, which has odd characteristic. If both symmetric reductions vanish, dividing the matrices by $\pi_\fp$ leads to the fractional chart at cost $q_\fp^{-12}q_\fp^8=q_\fp^{-4}$, with the target divided by $\pi_\fp^2$ up to a unit.

In the fractional chart, skew vectors that are independent modulo $\fp$ give density $O(1)$, because the reduction is linear and surjective in the symmetric entries, with full derivative (move the vectors to the first two basis vectors). Otherwise at least $q_\fp+1$ planes over $k_\fp$ annihilate both alternating restrictions: when the span has rank one, their common radical line lies in each such plane. For each candidate plane, choose determinant-one coordinates in which it is spanned by the last two coordinates. Both skew entries in position $23$ then vanish modulo $\fp$, which costs $q_\fp^{-2}$. Congruence by $\operatorname{diag}(\xi,1,1)$, with $\xi$ a uniformizer of $F_\fp$, takes this conditional distribution to the ordinary integral chart with both first diagonals divisible by $\pi_\fp$: the off-diagonals meeting the first vector become unrestricted integral entries, as does position $23$. The determinant multiplier relative to the fractional polynomial is a unit, and the new conditioning has the same cost $q_\fp^{-2}$. On the part of the integral chart with nonzero symmetric reduction, the conditions on the first diagonals cost $O(1/q_\fp)$ in each target ball. This follows by averaging over determinant-one changes, since a nonzero ternary quadratic form over $k_\fp$ has $O(q_\fp)$ projective zeros by the elementary root bound. This pays for the ratio $(q_\fp^2+q_\fp+1)/(q_\fp+1)$ of numbers of planes. The part with zero symmetric reduction returns to the fractional chart with coefficient at most $(q_\fp^2+q_\fp+1)q_\fp^{-4}/(q_\fp+1)<1/2$, and with the target divided by $\pi_\fp^2$ up to a unit. Iterating gives the stated polynomial bound.

The change of variables gives these density bounds initially only almost everywhere. For any nonzero target, exhaust the open cyclic locus by compact submersion patches with continuous weights summing to at most one and tending to one there (enlarging the real box slightly). For finite collections of patches the pushforward density is continuous, by local submersion coordinates, so bounds on a small neighborhood of the target hold at the target itself. Monotone exhaustion then bounds the relative gauge, without assigning mass to singular points. Finally, the local coordinate changes used here and below have unit derivative determinant on residue balls; they preserve the measures of these balls and map them bijectively onto the corresponding residue balls, since lifting one digit at a time solves a nonsingular linear system over $k_\fp$ at each step.
\end{proof}

\subsection{Stabilizers and good primes}

To pass from local masses to the global count, we need the stabilizers of cyclic pairs and the orbit structure at primes of $K$ where the target has good reduction. We also need to control the primes at which a cyclic pair has noncyclic reduction.

Write $\mathcal H=\operatorname{Res}_{F/K}\mathrm{SL}_3$, an algebraic group over $K$. For the description of orbits and the computation at good primes only, we make a bounded binary substitution in $\mathrm{SL}_2(\OK)$ after which the leading coefficient of the target is nonzero. Call the new first form $A_0$, and let $C=A_0^{-1}B_0$ be its quotient operator. We exclude the primes dividing $6\fk$, the primes dividing the ideal generated by the leading coefficient over the target ideal, the primes dividing the fixed ideals $\mathfrak f$, $\mathfrak D_{K/\mathbb Q}$ and the class representatives $\mathfrak c_i$, those dividing the discriminant ideal in the separable case, and, for a double and a simple root, also the divisors of the resultant of their linear forms, normalized as in the proof of Lemma~\ref{res:V:lemma:3}. Let $\mathfrak s$ be the squarefree product of the excluded primes. Its norm is polynomial in $T$ for the targets in Lemma~\ref{res:V:lemma:7}, by the height bound in the proof of Lemma~\ref{res:V:lemma:3}. These substitutions do not change the boxes in \eqref{eq:V:5}, where we work in the original variables.

The next lemma identifies the stabilizers and bounds the local orbit masses at good primes.

\begin{lemma}\label{res:V:lemma:8}
 The stabilizer of a cyclic pair is respectively
\begin{equation*}
J=\ker\left(\operatorname{Res}_{E/K} U_1(E\otimes_K F/E)\xrightarrow{\mathrm N_{E\otimes F/F}} U_1(F/K)\right),\qquad
 U_1(F/K)\times\mathbb G_a,\qquad U_1(F/K)[3]\times\mathbb G_a^2
\end{equation*}
in the separable, double-simple and cube cases. Here, in the first case, $E$ is the cubic étale $K$-algebra of the roots, and $U_1$ denotes norm-one units. In all cases we denote by $J$ the torus part of the identity component. For $\fp\nmid\mathfrak s$ and connected stabilizer, the mass with cyclic reduction is at most $L_\fp(1,X^*(J))(1+O(q_\fp^{-2}))$ in the relative gauge. For a cube, the corresponding bound on each fixed local orbit, with the quotient by the connected stabilizer, is $1+O(q_\fp^{-2})$, including the sheets. The implied constants are absolute.
\end{lemma}

\begin{proof}
A cyclic operator makes the space free of rank one over $F[C]$, via a cyclic basis. The commutant consists of multiplications in this algebra, and by self-adjointness the adjoint acts on them by conjugating coefficients. The stabilizer is cut out by unit norm for this involution and determinant one. In the étale case these are the equations of the first displayed group, whose kernel is connected because geometrically the map is the product of three coordinates. In the other cases the distinct roots are $K$-rational, the constants satisfy $x^2y=1$ or $x^3=1$, and the truncated logarithm identifies the norm-one principal units with the anti-invariant nilpotent ideal. This proves the descriptions, which hold also over good residue fields on cyclic reduction. In the separable case, the character representation of $\operatorname{Gal}(\overline K/K)$ is the permutation representation on three letters modulo constants, twisted by the quadratic character of $F/K$. It has a trivial constituent only for $E=K\times F$, and then exactly one: the augmentation representation of a transitive cubic action has no quadratic character as a constituent, while an orbit of two letters gives exactly its quadratic character.

Suppose now that the stabilizer is connected. Then the cyclic geometric residue orbit, if nonempty, is a single rational residue orbit over $k_\fp$. Indeed, the Frobenius difference map $s\mapsto s^{-1}\operatorname{Frob}(s)$ on the connected stabilizer is surjective over the algebraic closure of $k_\fp$ (Lang's theorem; directly: on additive coordinates we solve equations of degree $q_\fp$, and on a torus the exponent matrix is $q_\fp$ times a finite-order matrix minus the identity, which has nonzero determinant, so the map is surjective by extracting roots). Hence any transporter can be adjusted to be fixed by Frobenius. By smoothness, all points of that residue orbit lift with mass $q_\fp^{-14}$ per residue, and they belong to a single integral orbit: the orbit differential surjects onto the tangent space of the fiber, since the stabilizer is smooth of dimension two and $16-2=14$. A transporter lifts digit by digit using this differential (the determinant-one groups lift by a unit cofactor). The order of the finite group $\mathcal H(k_\fp)$ divided by $q_\fp^{16}$ is $1+O(q_\fp^{-2})$, by counting independent columns over the split or degree-two residue algebras and dividing by the determinant group. The order of the stabilizer divided by $q_\fp^2$ equals $L_\fp(1,X^*(J))^{-1}$, since the multiplicative kernel of Frobenius minus the identity has order equal to the absolute value of the exponent determinant (prime to $\fp$), and each additive factor contributes $q_\fp$. This proves the bound for connected stabilizers.

For a cube, a fixed local orbit contains at most one integral orbit with cyclic reduction. To see this, subtract the scalar eigenvalue to obtain $N_0=C-\lambda$, and lift a cyclic basis $v,N_0v,N_0^2v$ over the local order, separately in split factors. For two points in one local orbit, the ratio of the determinants of such frames is a cube, because changing the cyclic vector multiplies the determinant by the cube of the constant term of a polynomial. Since the ratio is a unit, so is its cube root. After rescaling, an integral map of determinant one identifies the operators. The ratio of the first forms is then $a+bN_0+cN_0^2$ with integral scalar coefficients, by the choice of basis and self-adjointness. A rational local isometry commuting with $N_0$, taken in the direction that pulls the first form to the second, has constant coefficient $\zeta$ with $\zeta^3=1$, $\zeta\bar\zeta=a$. Thus $\zeta$ is integral, and $\zeta(1+R/2-R^2/8)$ with $R=(bN_0+cN_0^2)/a$ is the required integral isometry between the pairs; here $\fp\nmid2$. The residue orbit has size $\#\mathcal H(k_\fp)/(q_\fp^2 c_\fp)$, where $c_\fp=\#U_1[3](k_\fp)=\#U_1[3](K_\fp)$ by lifting simple roots (as $\fp\nmid3$), and the $c_\fp$ sheets in the quotient by the additive part cancel this denominator.
\end{proof}

A cyclic pair may still have noncyclic reduction at a good prime. The next lemma shows that this is rare locally, and that a contributing pair has few such primes.

\begin{lemma}\label{res:V:lemma:9}
 For $\fp\nmid\mathfrak s$, the relative gauge mass of the cyclic characteristic-zero locus with noncyclic reduction is $O(q_\fp^{-1})$. For a pair contributing under the cutoff of Lemma~\ref{res:V:lemma:6}, the product $\mathfrak q_0$ of these primes satisfies $\Nm\mathfrak q_0\le T^{C_2}$ for a fixed $C_2$.
\end{lemma}

\begin{proof}
In the separable case there is nothing to prove locally. We first fix the unimodular form $A_0$ of prescribed determinant. It has bounded density, since the determinant equation has nonzero derivative (by scaling) and at most $3q_\fp^8$ residue solutions (by the polynomial root bound). The second matrix then becomes an integral self-adjoint operator; in lattice bases this identification preserves volume. Its characteristic coefficients are prescribed up to unit changes.

For a double and a simple root, the coprime factors split off the simple eigenline, orthogonally by self-adjointness. There are $O(q_\fp^4)$ possible nondegenerate residue lines (in the split case, a line and a complementary plane). Each comes with four conjugation variables in residue balls: the infinitesimal skew-adjoint off-block entries are arbitrary in one block and determine the other, and the commutator is invertible on them because the spectra are separated. These coordinates can be taken via $(1+Z/2)(1-Z/2)^{-1}$ for skew-adjoint $Z$, lifting the residue splitting by orthogonal projection. The Jacobian for multiplying the two characteristic factors is a unit, since the factors are coprime (differentiate the product and reduce modulo each factor). Thus the costs $q_\fp^{-4}$ pay for the lines. A noncyclic binary block reduces to a scalar; removing its trace leaves the zero equation of a unimodular ternary quadratic form (over the split closure it is $x^2+yz$ up to sign). The zero residue costs $q_\fp^{-3}q_\fp^2=q_\fp^{-1}$ times the full density, which is bounded by lifting primitive solutions, with $O(q_\fp^2)$ residue solutions, and summing the geometric recursion.

For a cube we subtract the eigenvalue and then impose trace zero. In these eight coordinates, scalar (zero) reduction costs $q_\fp^{-8}q_\fp^{2+3}=q_\fp^{-3}$ times the full nilpotent density, by scaling. The only other noncyclic reduction is square-zero of rank one. There are $O(q_\fp^4)$ such points. In the field case the isotropic lines number $O(q_\fp^3)$, by a quadratic equation on six coordinates over $k_\fp$ divided by $q_\fp^2-1$, and one then chooses a nonzero scalar; in the split case one chooses an incident line and plane and a scalar. Choose a hyperbolic pair and an orthogonal third vector in which the residue operator is $E_{12}$: take the image of a vector as the first vector and the vector itself as the second, subtract a multiple of the first to make the second isotropic, and complete orthogonally. The pairing of the first two vectors is a nonzero scalar by nondegeneracy and self-adjointness; this works also over the split algebra, using a generator in each factor. Lift the Gram data to the local ring, with unit $h_0$ for the off-diagonal pair and unit $d_0$ for the third vector (correct the Gram error successively by half the inverse Gram matrix times the error). We use the transverse slice
\begin{equation*}
\begin{pmatrix} X&1&0\\Y&X&(d_0/h_0)\bar Z\\ Z&0&C'\end{pmatrix}.
\end{equation*}
It is transverse because, after splitting, the tangent space of the conjugation orbit at $E_{12}$ is spanned by $E_{11}-E_{22}, E_{12}, E_{13}, E_{32}$, which is complementary to the slice. We choose four independent orbit variables via the same Cayley transform; they cost $q_\fp^{-4}$ per residue. The trace and the second coefficient are solved by $C'=-2X$, $Y=X^2+2XC'$, with unit Jacobian, and the determinant gives $(C')^3+(d_0/h_0)\mathrm N Z=0$. Scaling the three remaining scalar coordinates by $\pi_\fp$ costs $q_\fp^{-1}$, after removing $\pi_\fp^2$ from the equation. The remaining density is bounded by integrating $O(2+3v_\fp(C'/\pi_\fp))$ over the rescaled scalar, by the norm calculation in the proof of Lemma~\ref{res:V:lemma:7}. Summing over residues and over the scalar recursion proves the asserted bound. Each nonzero nilpotent exits that recursion, and cyclic reduction has bounded density by the same count of smooth orbits (alternatively, the total cyclic pair density is bounded by Lemma~\ref{res:V:lemma:7}). All of these estimates can be restricted to the smooth locus.

For the bound on $\mathfrak q_0$, use the repeated-root member given by $K$-rational coordinates of the root, normalized as in the proof of Lemma~\ref{res:V:lemma:3} to have content one of the fixed representatives $\mathfrak c_i^{-1}$ and balanced, hence polynomially bounded, archimedean sizes. At good primes, noncyclic reduction means that the rank of this member is at most one. At a hit, choose three $F$-independent vectors of the bounded basis of the embedded $P'$. The evaluations on them, divided by $c_0$, are raw values in the fixed fractional entry ideal enlarged to include the diagonal, and they become integral after multiplication by an element of $2\fm$ of polynomially bounded size. Their values at all archimedean places of $F$ are polynomially bounded: the height-one embedding of $P'$ is dual to the one used to transport raw tensors, so the real evaluation before the scalar is the raw rational evaluation. By cyclicity, some two-by-two minor $\mu\in\OF$ is nonzero in these coordinates. Every prime in question divides the ideal $\mu\OF\cap\OK$, since passing to a submodule cannot increase the residual rank; hence $\Nm\mathfrak q_0\le\Nm_{F/\mathbb Q}(\mu)\le T^{C_2}$. This proves the bound, also for adelic hits after the finite data are reduced to the prescribed module, as in the proof of Lemma~\ref{res:V:lemma:10}.
\end{proof}

\subsection{The mean number of cyclic pairs in a fiber}

We now combine the local bounds into a bound for the mean number of cyclic pairs with a fixed target. The proof unfolds the count over rational orbits, bounds each orbital integral by a product of local masses and a Tamagawa-type volume over $K$, and bounds the number of rational orbits with given local orbits. Write $h_3(F)=\#\Cl(F)[3]$.

\begin{lemma}\label{res:V:lemma:10}
 For a fixed nonzero target $G_0$, the unconditional mean count of cyclic ordered pairs of $N$ of lengths $\le s,t'$ with $\Phi=G_0$, multiplied by the polynomial embedded-module cutoff of Lemma~\ref{res:V:lemma:6}, is
\begin{equation}
\ll_{K,C_1,C,\epsilon} T^\epsilon \frac{s^3(t')^3}{D^4}
 \begin{cases}1&\text{at least two distinct geometric roots},\\ h_3(F)&\text{one geometric root} .\end{cases}\label{eq:V:7}
\end{equation}
Here the radii are as in Lemma~\ref{res:V:lemma:7}. The implied constant need not be effective.
\end{lemma}

\begin{proof}
The proof has four parts. We normalize the measure on $\mathcal H$, bound the integral over each rational orbit, bound the number of rational orbits with given local orbits, and finally multiply the local factors.

Let $\mathbb A_K$ be the adele ring of $K$. Since $\mathcal H(K)=\mathrm{SL}_3(F)$ and $\mathcal H(\mathbb A_K)=\mathrm{SL}_3(\mathbb A_F)$, and $\mathrm{SL}_3$ is simply connected and absolutely almost simple with $\mathrm{SL}_3(\Finf)$ noncompact, strong approximation (Platonov and Rapinchuk~\cite[Chapter~7]{PlatonovRapinchuk}) gives $\mathcal H(\mathbb A_K)=\mathcal H(K)\,\mathcal H(\Kinf)\,U_f$ for every open compact subgroup $U_f$ of $\mathcal H(\mathbb A_{K,f})$. We take $U_f=\prod_\fp U_\fp$, where $U_\fp$ is the stabilizer in $\mathrm{SL}_3(F_\fp)$ of the completion of $P$; then $\mathcal H(K)\cap\mathcal H(\Kinf)U_f=\mathrm{SL}(P)$, so
\begin{equation*}
\mathcal H(K)\backslash\mathcal H(\mathbb A_K)=\mathrm{SL}(P)\backslash\mathrm{SL}_3(\Finf)\times\prod_\fp U_\fp .
\end{equation*}
Let $\mu$ be the product of the Haar probability measure on $\mathrm{SL}(P)\backslash\mathrm{SL}_3(\Finf)$, lifted to $\mathrm{SL}_3(\Finf)$, and the Haar probability measures on the $U_\fp$. Then $\mu$ is a Haar measure on $\mathcal H(\mathbb A_K)$ whose quotient by $\mathcal H(K)$ has volume one. The Tamagawa number of $\mathrm{SL}_3$ over $F$ is one (Weil~\cite{Weil}; see also Kottwitz~\cite{Kottwitz}), and the Tamagawa measure of $\mathcal H$ over $K$ is that of $\mathrm{SL}_3$ over $F$, since restriction of scalars preserves Tamagawa measures (Weil~\cite{Weil}). Hence $\mu$ is the Tamagawa measure of $\mathcal H$. Concretely, let $\omega_{\mathcal H}$ be the $K$-rational invariant gauge form determined at the identity by eight independent trace-zero coordinates in the $K$-basis $1,\theta$ of $F$, where $\theta^2=k$ and $k$ is a fixed representative of its square class (omitting the last diagonal). Then $\mu=|D_K|^{-8}\prod_v|\omega_{\mathcal H}|_v$, the product over all places of $K$ of the associated local measures; no convergence factors are needed, because $|\omega_{\mathcal H}|_\fp(U_\fp)=q_\fp^{-16}\#\mathcal H(k_\fp)=1+O(q_\fp^{-2})$ at every prime $\fp\nmid2k\fk$ at which $P$ and $\OK[\theta]$ are locally standard. In particular, the test on the real module quotient extends by finite reduction to an adelic cutoff, independent of the chosen reduction, and by the product decomposition and the invariance of the finite tests, the integral over $\mathcal H(K)\backslash\mathcal H(\mathbb A_K)$ of the rational pair sum with all local lattice tests equals the required probability integral.

Next we unfold. Each rational orbit on $\mathcal H(K)\backslash\mathcal H(\mathbb A_K)$ unfolds to the quotient by its rational stabilizer; in the disconnected case we enlarge this to the quotient by the rational points of the identity component $S=J\times\mathbb G_a^l$. Since the integrand is nonnegative, this unfolding is justified by translating fundamental domains. We give the additive part the $K$-rational differentials, for which the quotient $K\backslash\mathbb A_K$ has volume one when multiplied by $|D_K|^{-1/2}$, and the torus a $K$-rational invariant differential, with convergence factors $L_\fp(1,X^*(J))$ multiplying the local absolute forms at the finite places. Write $\rho_J$ for the leading coefficient at $s=1$ of the Artin $L$-function over $K$ of the character module $X^*(J)\otimes\mathbb C$, after removing the pole of order $\operatorname{rank} X^*(J)^{\operatorname{Gal}}$. In this convention, with Lebesgue measure in the logarithms of the idele norms of a basis of $K$-rational characters, the norm-one quotient $J(K)\backslash J(\mathbb A_K)^1$ has volume $\rho_J\tau(J)$ up to the factor $|D_K|^{-\dim J/2}$; this is the definition of the Tamagawa number with the residue normalization, as in Tsimerman~\cite[\S\S3.3--3.4]{Tsimerman}. For the trivial torus both factors are one. The discriminant factors are independent of $F$ and are absorbed into the implied constant.

We use the following two facts about tori over $K$.

\begin{itemize}[leftmargin=*]
\item Ono's formula~\cite[Main Theorem, p.~68]{Ono}: for a torus $J$ over a number field $K$ with finite Galois splitting field $K'$, one has $\tau(J)|\Sha^1(J)|=|H^1(\operatorname{Gal}(K'/K),X^*(J))|$, where $\Sha^1(J)=\ker[H^1(K,J)\to\prod_v H^1(K_v,J)]$. Our character lattices form the explicit finite list of Lemma~\ref{res:V:lemma:8}, with Galois actions through a group of order at most twelve, so the right side is bounded: the group of cocycles is finitely generated, and the cohomology is killed by the order of the group, as one sees by summing the cocycle equation.
\item Tsimerman's bound~\cite[Lemma~4.1]{Tsimerman}: for a torus over $\mathbb Q$ of fixed dimension whose splitting field has bounded degree, $|\rho|\ll_\epsilon |\operatorname{disc}|^\epsilon$, where $\operatorname{disc}$ is the absolute discriminant of the splitting field, with constants depending on the dimension and the degree bound. We apply it to the torus $\operatorname{Res}_{K/\mathbb Q}J$ over $\mathbb Q$. It has dimension at most $2\nK$, its character module is the induced module $\operatorname{Ind}_K^{\mathbb Q}X^*(J)$, so its Artin $L$-function over $\mathbb Q$ equals the Artin $L$-function of $X^*(J)$ over $K$ and $\rho_{\operatorname{Res}J}=\rho_J$; and it is split by the Galois closure over $\mathbb Q$ of the compositum of $F$ and the splitting field of the roots, which has degree at most $12\cdot\nK!$ over $\mathbb Q$. Its discriminant is polynomially bounded in $T$. To see this, scale the roots by the leading coefficient to make them integral, and combine them, a square root of $k$ and a primitive element of $K$ with bounded integer coefficients that separate all distinct embeddings, by avoiding finitely many hyperplanes. The polynomial discriminant of this primitive element is polynomially bounded by the root bounds, and it is divisible by the field discriminant, by the squared index formula. The Galois closure has discriminant bounded by a fixed power of this one. The same holds for any needed subfield, by the identical construction with symmetric orbit polynomials of bounded degree; alternatively, use this field as the splitting field.
\end{itemize}

We now bound the orbital integrals. Let $I_v$ be the integral of the relative gauge over the local orbit within the local test at the place $v$ of $K$, with multiplicity $[\operatorname{Stab}(K_v):S(K_v)]$ (including any prescribed reduction type). On the quotient $S(K_v)\backslash\mathcal H(K_v)$ the orbit map is locally invertible, by the differential calculation in the proof of Lemma~\ref{res:V:lemma:8} in characteristic zero, and each point in its image has exactly that many preimages. The quotient of the $K$-rational invariant differentials is the pullback of the relative gauge up to a scalar in $K^\times$: both are invariant, since the action preserves the source volume and the target, and their ratio at the identity lies in $K^\times$. The absolute values of this scalar cancel by the product formula. The source measures of Lemma~\ref{res:V:lemma:6} differ from the absolute values of a $K$-rational volume form on the pair space by factors whose product over all places is bounded in terms of $K$ and $a_P$, again by the product formula, and $a_P$ cancels against the determinant of the module. Local disintegration therefore bounds the orbit integral by
\begin{equation}
L_*\rho_J\tau(J)\ I_\infty\prod_\fp I_\fp/L_\fp(1,X^*(J)),\label{eq:V:8}
\end{equation}
up to a factor depending only on $K$, where $I_\infty=\prod_{v\mid\infty}I_v$ and $L_*$ bounds the logarithmic volume allowed by the cutoff along each stabilizer fiber. To see this, disintegrate first over $S(\mathbb A_K)\backslash\mathcal H(\mathbb A_K)$. In the inner integral over $S(K)\backslash S(\mathbb A_K)$ the pair tests are constant; we split off the logarithms by $K$-rational cocharacters and bound the cutoff integral at each point of the norm-one quotient, which is compact. The quotient integration can be carried out in local section charts by an ordinary change of variables: multiply a section by the subgroup, using its invariant measure on the fiber; the translations between overlapping charts preserve this measure. For the adelic version, first use products with compact integral cosets outside a finite set of places, and then exhaust by enlarging that set. For a fixed rational orbit, at almost all primes the representative is integral with cyclic reduction, and by Lemma~\ref{res:V:lemma:8} the local integral orbit is the compact orbit. This holds also on the connected cover, because the finite sheets have integral representatives (constant cube roots). By the same counts of smooth residues, the volumes of the integral subgroups have a convergent product once the convergence factors are inserted. Hence the chart products give \eqref{eq:V:8} by nonnegative exhaustion. No product of unnormalized orders of component groups is used.

We may take $L_*=1$ unless $E=K\times F$, because otherwise $J$ has no nontrivial $K$-rational character, the norm-one quotient is all of $J(K)\backslash J(\mathbb A_K)$, and it is compact. In the case $E=K\times F$ the group of $K$-rational characters of $J$ has rank one, and one $K$-rational split cocharacter acts by $t,t^{-1}$ on the two $F$-eigenlines for the conjugate roots and trivially on the remaining one, because in the split factor $F\otimes_KF$ the norm-one condition exchanges the two coordinates reciprocally. By the finite list of character lattices, the logarithm of the idele norm of the basic character differs from the logarithm of the idele norm of $t$ by a bounded nonzero factor. At a hit, reduce the fixed finite data once. In the resulting real module, choose three $F$-independent columns from the polynomially bounded cutoff basis. The norm of their determinant is at least one, by the full module index in the height-one convention, so the inverses at all archimedean places of $F$ are polynomially bounded. The raw pair entries evaluated on these columns have polynomial archimedean bounds, and their denominators are cleared by an element of $2\fm$ of polynomial size, as in the proof of Lemma~\ref{res:V:lemma:9}. In this basis the conjugate eigenvalues and eigenlines have polynomial height: use the $K$-rational linear and quadratic factors of the binary cubic, the quadratic formula in $F$, and then a nonzero column of the adjugate of the rank-two member. More explicitly, a square root in $F$ of an element of $K$ lies in $K$ or in $K\sqrt k$, and its denominator ideal divides a fixed ideal times $\fk$; clearing the polynomial leading coefficient and these denominators, and balancing by units of $F$ with Lemma~\ref{lem:K-balanced}, gives integral eigenvector coordinates of polynomial size at every archimedean place. Hence each eigenline contains a nonzero column of the module of polynomial length. At any other hit along this split parameter with the same finite data and the same point of the norm-one quotient, the minimum of the module is at least $T^{-O(1)}$, by the cutoff on the inverse. Applying this to the contracting column in either direction shows that the idele norm of $t$ ranges over an interval of logarithmic length $O(\log(2T))$, so $L_*\ll\log(2T)$. In a contragredient convention the two weights interchange. Throughout this argument, the point of the norm-one quotient is fixed before the split parameter varies.

We now count rational orbits. For connected stabilizers, the rational orbits in a geometric fiber with identical local orbits have multiplicity at most $|\Sha^1(J)|$. Indeed, fix one such rational point, choose geometric transporters to the others, and form their Galois difference cocycles in its stabilizer. Equal cohomology classes mean that adjustment by the stabilizer gives a $K$-rational transporter, and local transporters imply local triviality over $K_v$. In the connected cases the geometric transporters may be taken over the compositum splitting the quadratic algebra and the roots: in the split algebra one identifies the first forms and chooses Jordan bases for the operators, correcting the determinant on a simple eigenline. Comparison with a local transporter gives a coboundary over the corresponding completion of the compositum. Additive first cohomology vanishes, by averaging a cocycle over a finite Galois group in characteristic zero. By Lemma~\ref{res:V:lemma:8}, the stabilizers have the same character action. To sum over local orbits, take any finite list of distinct local tuples and choose finitely many places distinguishing them, including the archimedean and the exceptional places. At those places the orbit images for different local classes are disjoint, so the sum of the products is bounded by the product of the total local masses; at the remaining places we bound by the full masses. This bounds all finite sums uniformly, hence also the entire nonnegative sum. Ono's formula pays for the multiplicity together with $\tau(J)$.

For a cube the stabilizer is disconnected, and we count orbits directly. Fix the ideal $\mathfrak q_0$ of Lemma~\ref{res:V:lemma:9}. Rational orbits are distinguished by the class in $F^\times/F^{\times3}$ of
\begin{equation*}
\det(v,N_0v,N_0^2v),\qquad N_0=C-\lambda.
\end{equation*}
Changing the cyclic vector multiplies this determinant by the cube of the nonzero constant term of a polynomial in $N_0$. Conversely, once the determinants match, identify the two operator bases by a map of determinant one. The ratio of the first forms is $a+bN_0+cN_0^2$ with coefficients in $K$, by self-adjointness; $a^3=1$ by equality of the determinants, so $a$ is a cube root of unity in $K$ with $a\bar a=a^2=1$, hence $a=1$. The truncated square root, as in the proof of Lemma~\ref{res:V:lemma:8}, gives a $K$-rational transport of determinant one. At every prime of $K$ outside $\mathfrak s\mathfrak q_0$, a cyclic basis may be taken integral and locally unimodular, so the valuations modulo three at the primes of $F$ above it are prescribed by the common determinant ideal of the module, even for a nonfree module (local changes in the acting group have determinant one). Since each prime of $K$ has at most two primes of $F$ above it, there are at most $3^{2\omega(\mathfrak s\mathfrak q_0)}$ possible patterns of the remaining valuations, where $\omega$ counts prime ideal divisors. For each pattern, divide by one class that occurs. A ratio whose valuations are all divisible by three determines the ideal class of the cube root of its principal ideal, in $\Cl(F)[3]$, and the kernel of this map consists of the units of $\OF$ modulo cubes. By Dirichlet's unit theorem $\OF^\times$ is the product of a finite cyclic group and a free abelian group of rank at most $2\nK-1$, so $\#(\OF^\times/\OF^{\times3})\le3^{2\nK}$. Hence the number of rational orbits with a given pattern is at most $3^{2\nK}h_3(F)$. We keep the factor $h_3(F)$; it is averaged over $F$ in the proof of Proposition~\ref{res:V:proposition:12}. In \eqref{eq:V:8} we now bound individual orbits, using the bound for the connected cover at cyclic reductions.

Finally we multiply the local factors. For all types, we fix the exact set of good primes with noncyclic reduction before estimating the products. Outside $\mathfrak s\mathfrak q_0$, Lemma~\ref{res:V:lemma:8} gives $1+O(q_\fp^{-2})$ as an upper bound after normalization, and $\prod_\fp(1+O(q_\fp^{-2}))\ll_K1$. At $\fp\mid\mathfrak q_0$, Lemma~\ref{res:V:lemma:9} costs $O(1/q_\fp)$, including the at most three sheets. At $\fp\mid\mathfrak s$, Lemma~\ref{res:V:lemma:7} and the bounded inverse convergence factors cost $T^\epsilon$ in product, because the local factors are $O((1+n_\fp)^C)$ and both $\Nm\mathfrak s$ and the norm of the content of the target are polynomial in $T$. This divisor estimate follows by absorbing constants and polynomial valuation factors into $q_\fp^{\epsilon(1+n_\fp)}$ for primes of large norm and bounding the finitely many primes of small norm separately, shrinking $\epsilon$ as needed. The same argument absorbs $3^{2\omega(\mathfrak s\mathfrak q_0)}$. Summing $C^{\omega(\mathfrak q_0)}/\Nm\mathfrak q_0$ over squarefree $\mathfrak q_0$ with $\Nm\mathfrak q_0\le T^{C_2}$ costs $O_{K,\epsilon}(T^\epsilon)$, by the same estimate and the bound $\sum_{\Nm\fa\le x}\Nm\fa^{-1}\ll_K\log(2x)$ of Lemma~\ref{lem:K-ideals}. Applying \eqref{eq:V:5} and adjusting all the auxiliary values of $\epsilon$ proves \eqref{eq:V:7}.
\end{proof}

\begin{remark}
If $K$ does not contain a primitive cube root of unity, Ellenberg and Venkatesh~\cite[Proposition~3]{EV}, applied with $\ell=3$ and base field $K$, give the pointwise bound $h_3(F)\ll_{K,\epsilon}|D_F|^{1/3+\epsilon}\asymp_K D^{2/3+2\epsilon}$, and the second case of \eqref{eq:V:7} then holds with $D^{2/3}$ in place of $h_3(F)$, as for $K=\mathbb Q$. When $K$ contains the cube roots of unity, their reflection argument does not apply, and we use only the average of $h_3(F)$.
\end{remark}

\subsection{Summing over targets}

Finally we sum Lemma~\ref{res:V:lemma:10} over all target cubics, and combine the result with the dyad estimate of Lemma~\ref{res:V:lemma:4} to prove \eqref{eq:V:1a}.

\begin{lemma}\label{res:V:lemma:11}
 For $s\le t'$ in the polynomial range, the mean count in Lemma~\ref{res:V:lemma:10} summed over all nonzero targets is
\begin{equation}
\ll_{K,\epsilon} T^\epsilon\left((s t')^9+\frac{s^6(t')^9}{D}+\frac{s^3(t')^9}{D^2}+\frac{h_3(F)\,s^3(t')^6}{D^{3}}\right).\label{eq:V:9}
\end{equation}
\end{lemma}

\begin{proof}
The targets are binary cubic forms with coefficients in the fixed target ideal $\mathfrak f$, and, in our normalization, their four coefficients have lengths bounded by $O(D(s^3,s^2t',s(t')^2,(t')^3))$ respectively; that is, the coefficients have absolute value at most a constant times the $\nK$-th roots of these quantities at every archimedean place. By Lemma~\ref{lem:K-minima} applied to the rank-one lattice $\mathfrak f$, the number of elements of $\mathfrak f$ of length at most $Z\ge0$ is $O(1+Z)$, and the number of nonzero ones is zero unless $Z\gg1$. For a separable target one of the first two coefficients is nonzero, so each of the last three bounds is at least a fixed positive constant. The product of the last three bounds, multiplied by $O(1+Ds^3)$, therefore bounds the number of such targets, and \eqref{eq:V:7} gives the first two terms. Write $Z'=C D(t')^3$; for nonzero targets we may take $Z'\ge1$. Targets with a double and a simple root have the form $l^2 j'$, and cubes the form $d' l^3$, with $l$ a linear form over $K$ normalized as in the proof of Lemma~\ref{res:V:lemma:3}, $j'$ a linear form and $d'$ a scalar; this follows from the uniqueness of the multiple root and the multiplicativity of heights. The content of $l$ is one of the $h_K$ fixed ideals, and then $j'$ and $d'$ have coefficients in fractional ideals from a finite list. On $\mathrm H(l)\asymp B$, where $l$ is balanced, the numbers of such targets are $O(B^2(Z'/B^2)^2)$ and $O(B^2 Z'/B^3)$ respectively, by the multiplicativity of heights and the count of elements of bounded length just recorded, and we sum dyadically from $B\gg1$. Applying \eqref{eq:V:7} gives the last two terms.
\end{proof}

We can now prove the main estimate of the section.

\begin{proposition}\label{res:V:proposition:12}
 The bound \eqref{eq:V:1a} holds.
\end{proposition}

\begin{proof}
We treat the two kinds of anchors separately and then sum over bands and labels. Consider a band admitting a regular first pair whose anchor has rank at least two. On this event, Lemmas~\ref{res:V:lemma:5} and \ref{res:V:lemma:6} give $\gg a^n/H$ ordered cyclic pairs counted in \eqref{eq:V:9} with $s=Cx,t'=Ca$. Their second members need not attain a minimum. Hence, by \eqref{eq:V:2} and Markov's inequality, the expected number of spaces in this band is bounded by $O_\epsilon(L^{3j} T^\epsilon)$ times
\begin{equation}
\frac{x^9 a^{9-n}}{H^2}+\frac{x^6 a^{9-n}}{D H^2}
 +\frac{x^3 a^{9-n}}{D^2 H^2}+\frac{h_3(F)\,x^3 a^{6-n}}{D^{3} H^2}.\label{eq:V:10}
\end{equation}
The first term is $\ll x^{11-2n}a^{7-n}\ll x$, by $H\gg x^{n-1}a$, and $x\ll T^{(-2\eta+10\theta)/5}$ by \eqref{eq:V:2} and $H\gg x^n$. For the other three terms, write $Y_*=\max(x,D^{-1/3})$ and use $H\gg xY_*^{n-2}a$ and $Y_*\ll a\ll1$. These terms are at most constant multiples of $D^{-1}Y_*^{-2}$, $D^{-2}Y_*^{-5}$ and $h_3(F)D^{-3}Y_*^{-6}$ respectively. The first two are $O(D^{-1/3})$, and the third is $O(h_3(F)D^{-1})$. For a dyad anchor we use Lemma~\ref{res:V:lemma:4} and \eqref{eq:V:2} instead. These two existential events cover every regular first pair, including ties and noncyclic first pairs, and overlaps can only enlarge the bound.

Summing over the bands of Lemma~\ref{res:V:lemma:1}, we obtain the following unconditional normalized inequality for the left side $\mathcal J$ of \eqref{eq:V:1a}:
\begin{equation*}
0\le\mathcal J\ll_\epsilon T^{-10}\sum_{\eqref{eq:main:6}} w^4\log^5(2T)L^{18}
 \left[T^\epsilon\left(T^{(-2\eta+10\theta)/5}+D^{-1/3}+h_3(F)D^{-1}+m^2 T^{-1/400}\right)+T^{-50}\right].
\end{equation*}
Here we used $\sup_P\sum_i J_{P,i}\le\sum_i\sup_P J_{P,i}$ only for the positive enlarged contributions of bands and branches, with the expectations taken before the supremum; the factor $h_3(F)$ does not depend on $P$.

We first bound the total label weight. For each $\fm$ and $U$, the sum of $w^4$ over squarefree $\fl$ with $w\le C_0T^2/U^2$ is $O((T^2/U^2)^5/m)$, by Lemma~\ref{lem:K-ideals} and partial summation. For each ideal part $\fk$ there are at most $\#\mathcal S_K\ll_K1$ square classes. The number of integral ideals $\fr$ with $r\le U$ is $O_K(U)$, and $\sum_{\Nm\fm\le T^\theta}\Nm\fm^{-1}\ll_K\log(2T)$ (Lemma~\ref{lem:K-ideals}). Summing over dyadic $U$ therefore gives total label weight $O_K(T^{10}\log^2(2T))$. Since $D\ge T^{1-\theta/2}$ and $\theta<\eta/2400$, we take $\epsilon=\eta/1000$ and absorb all logarithms into another factor $T^{\eta/1000}$. The terms other than the class-group term therefore contribute $\ll T^{-\eta/250}$: the dyad saving is at least $1/400-38\theta-2\eta/1000>\eta/250$, by $\eta<1/10$, and the cyclic savings $(2\eta-10\theta)/5-36\theta-2\eta/1000$ and $(1-\theta/2)/3-36\theta-2\eta/1000$ also exceed $\eta/250$.

It remains to bound the class-group term
\begin{equation*}
\mathcal J_3=T^{-10+\epsilon}L^{18}\log^5(2T)\sum_{\eqref{eq:main:6}}w^4h_3(F)D^{-1}.
\end{equation*}
Each label determines the quadratic extension $F=K(\sqrt k)$, and $F$ determines $\fk$, the square class $k$, and the relative discriminant $\mathfrak d_{F/K}=4\fk\fe_k^{-2}$, whose norm is $\asymp_K w$ (Lemma~\ref{lem:K-quadratic}). Given $F$, the remaining label data are a factorization $\fk=\fm\fl$, of which there are $2^{\omega(\fk)}\ll_\epsilon T^\epsilon$, an ideal $\fr$ with $r\le U$, and the dyadic $U$. Since the norm map $\Cl(F)\to\Cl(K)$ has kernel the relative class group $\Cl(F/K)$, we have $h_3(F)\le h_3(F/K)\,\#\Cl(K)[3]$, where $h_3(F/K)$ is the order of the $3$-torsion of $\Cl(F/K)$. By the theorem of Datskovsky and Wright, in the form proved by Bhargava, Shankar and Wang~\cite[Theorem~6(a)]{BSW1} for each of the finitely many archimedeanly pure families of quadratic extensions of $K$ and summed over them, the average of $h_3(F/K)$ over the quadratic extensions $F$ of $K$ with $\Nm\mathfrak d_{F/K}\le Y$ is bounded as $Y\to\infty$; since the number of such extensions is $O_K(Y)$ (Lemma~\ref{lem:K-ideals}), we have
\begin{equation*}
\sum_{\Nm\mathfrak d_{F/K}\le Y}h_3(F)\ll_K Y\qquad(Y\ge1).
\end{equation*}
By partial summation, $\sum_{\Nm\mathfrak d_{F/K}\le Y}(\Nm\mathfrak d_{F/K})^{7/2}h_3(F)\ll_KY^{9/2}$. With $Y\asymp C_0T^2/U^2$ and the factor $O(U)$ for the ideals $\fr$, the sum over labels with a given dyadic $U$ is $\ll_\epsilon T^{\epsilon}U(T^2/U^2)^{9/2}\le T^{9+\epsilon}$. Summing over the $O(\log T)$ dyadic values of $U$ gives $\mathcal J_3\ll T^{-1+36\theta+3\epsilon}\log^6(2T)\ll T^{-\eta/250}$. This proves \eqref{eq:V:1a}. No bound is asserted here for the rest of $E_*\setminus G$ or for an ordered-frame tail.
\end{proof}

\section{First pairs of fixed support}\label{sec:aux81}

In the proof of the upper bound, Lemma~\ref{res:main:lemma:3} covers the thin range by the exceptional event $E_*\cap G$ of Section~\ref{sec:aux71} and three events $B_R$, $B_F$, $B_Z$, defined by the shape of a first pair of short vectors of the annihilator lattice $Q$. This section treats $B_F$. On this event the first pair is supported on a single $F$-plane, so its determinant pencil vanishes identically, and Lemma~\ref{res:S:lemma:4} shows that the product of the first two minima of $Q$ is large. We show that the normalized contribution of $B_F$ is $O(T^{-\eta/2})$; this is the bound for $B_F$ used in Lemma~\ref{res:main:lemma:4}.

The argument splits according to the rank of the first vector $X$ of the pair. After fixing the setting and stating the result, we prove an estimate for two short binary tensors on a plane module, averaged over a marked line. When $X$ has rank two, we mark the dyad on the annihilator line of the support plane and combine this estimate with a projection estimate for the vectors of $Q$ that extend the pair. When $X$ is a dyad, we mark its line and use the local estimates of Section~\ref{sec:aux70}. Finally we sum the resulting bounds over bands of minima and over the labels.

Over a number field two features are new. First, the archimedean algebra $F_\infty$ is a product over the archimedean places of $K$ of factors of three types, and a line of an $\mathcal O_F$-module has a generator only up to the units of $\mathcal O_F$, whose logarithms form a lattice of rank $r_1(F)+r_2(F)-1$. We split this lattice into the part coming from $\mathcal O_K^\times$, which is fixed with $K$, and a relative part, which plays the role of the unit of a real quadratic field. Second, all lengths are measured by sizes, defined below, so that the exponents of the minima are the same for every $K$.

\subsection{Setting and statement}

We use the parameters of Sections~\ref{sec:aux56} and~\ref{sec:aux71}. Let $d,\nu$ be the constants of the level-one estimate in the proof of Section~\ref{sec:aux33}, and fix

\begin{equation*}
0<\eta<\min(1/10,\nu/[100(d+1)]),\quad b=\eta/12,\quad 0<\theta<b/200,
\qquad L=T^{2\theta},\quad t=T^{-\eta}.
\end{equation*}

If Sections~\ref{sec:aux56} and~\ref{sec:aux71} impose further restrictions on $\eta$ and $\theta$ depending on $\nK$, we impose them as well; the arguments of this section use only $\eta<1/10$ and $\theta<\eta/2400$.

The labels of \eqref{eq:main:6} are as follows. They consist of coprime squarefree integral ideals $\fm,\fl$ of $K$ and an integral ideal $\fr$ with $(\fm,\fl\fr)=1$; a square class $[k]\in K^\times/K^{\times2}$ whose ideal part is $\fk=\fm\fl$, that is, $(k)=\fk\fb_k^2$ for a fractional ideal $\fb_k$ (these classes form a torsor under the finite group $\mathcal S_K$ of Lemma~\ref{lem:K-quadratic}); and a dyadic number $U=2^i$, $i\ge0$. Write $m=\Nm\fm$, $\ell=\Nm\fl$, $r=\Nm\fr$ and $w=\Nm\fk=m\ell$. The labels satisfy
\begin{equation*}
T^{2-\theta}\le w\le C_0T^2/U^2,\qquad m\le T^\theta,\qquad 1\le r\le U<T^\theta .
\end{equation*}
Since $w>1$, the ideal $\fk$ is nontrivial, so $k$ is not a square and $F=K(\sqrt k)$ is a quadratic field. Put $D=w^{1/2}$ and let $\delta=\delta_F=|D_K|w^{1/2}/\Nm\fe_k$ be the covolume of $\mathcal O_F$ of Lemma~\ref{lem:K-measures}, where $\fe_k\mid 2$ is the ideal with $\mathfrak d_{F/K}=4\fk\fe_k^{-2}$; thus $\delta\asymp_K D$. For every full projective rank-three $\mathcal O_F$-module $P\subset F^3$ whose determinant ideal has norm $a_P$, we take the unconditional Haar probability on $\mathrm{SL}(P)\backslash\mathrm{SL}_3(F_\infty)$, where $F_\infty=F\otimes_{\mathbb Q}\mathbb R=\prod_{v\mid\infty}F_v$. In the coordinates of Section~\ref{sec:aux27} we set

\begin{equation*}
\begin{gathered}
 M=(\ell a_P/\delta)^{1/3}\bar g^t\mathcal H(P)g,\qquad N=M^{\vee,\mathrm{tr}},\\
 W=\operatorname{span}_{K_\infty}(M\cap B_L),\qquad A=M\cap W,\qquad
 H=\operatorname{covol}A,\qquad Q=N\cap W^{\perp_{\rm tr}}.
\end{gathered}
\end{equation*}

Here $W$ is the $K_\infty$-span of the vectors of $M$ in $B_L$, so it is the real span of a $K$-rational subspace, and $A$, $Q$ are $\OK$-lattices of the $K$-ranks $j=\dim_{K_\infty}W$ and $n=9-j$. All rational structures are transported with the lattices.

We measure lengths by sizes. For a vector $X$ of any of the real spaces attached to $K_\infty$ in this paper, its size is $|X|=\|X\|^{\nK}$, where $\|\cdot\|$ is the Euclidean norm of Section~\ref{sec:aux27}; a ball of size $s$ is the Euclidean ball of radius $s^{1/\nK}$, and in a real space of dimension $e\nK$ it has volume $\asymp_{K,e}s^e$. The ball $B_L$ is the ball of size $L$. The minima $x,y,z,u,v$ of $Q$, up to index $n$, are the sizes of its $K$-minima: if $\mu_1\le\dots\le\mu_n$ are the $K$-minima of $Q$ in the sense of Lemma~\ref{lem:K-minima}, then $x=\mu_1^{\nK}$, $y=\mu_2^{\nK}$, and so on. By Lemma~\ref{lem:K-minima} the product $P_n=xyz\cdots\lambda_n(Q)$ of these sizes satisfies $P_n\asymp_K\operatorname{covol}Q$, and the same holds for $A$. We write $\lambda_i$ for the sizes of the $K$-minima of any $\OK$-lattice. A first pair is a pair of $K$-independent vectors $X,Y\in Q$ of sizes $x,y$. The count $\Xi$ is the number of distinct $K$-rational three-spaces that admit a $K$-independent spanning triple in $M\cap B_L$ whose determinant cubic is smooth, has no $K$-rational flex, and has no nonzero zero of size at most $T^{1/2}$ in the integral coordinates of that same triple.

Let $\mathcal D=\{4\le j\le8,\ c_2T^{-1}L^{-2}\le\lambda_1(M)<t\}$, with the constant $c_2$ of Section~\ref{sec:aux47}. The event $E_*$ is the subset of $\mathcal D$ on which $4\le j\le6$, $\lambda_1(M)<T^{-2\eta}$ and, for both $\Lambda=A$ and $\Lambda=Q$, with first two minima $S_\Lambda,B_\Lambda$,

\begin{equation*}
\begin{aligned}
 H&<T^{-b/10} S_\Lambda B_\Lambda,\\
 H&<T^{-b/2} S_\Lambda^2 &&\text{if any shortest vector has rank at least two},\\
 H&<T^{-1/4} S_\Lambda &&\text{if any shortest vector has rank one}.
\end{aligned}
\end{equation*}

Ranks are ranks of Hermitian matrices over $F$, which make sense because the vectors are $K$-rational. When shortest vectors of both ranks exist, both implications apply. We exclude the event $G$ of Section~\ref{sec:aux71}. It is the union of three events: $p=\lambda_1(M)\lambda_1(N)\ge T^{-100\eta}$; some first pencil is singular without common binary support; and some first pair has $X$ a dyad and $Y$ with zero complementary binary block off the line of $X$, with $n\le4$ or $(n=5,\ v\ge T^{-1/100})$. The condition on $n$ and $v$ is part of the third event.

Let $\mathcal B$ be the event $(E_*\setminus G)\cap\{z\ge cD^{-1/3}\}$, with the floor constant $c$ of Section~\ref{sec:aux71}, intersected with the existence of a first pair that is supported on a common transported $F$-plane and satisfies the inequality \eqref{eq:S:5} of Lemma~\ref{res:S:lemma:4},

\begin{equation}
xy\gg T^{1/2}/(mDL^2).\label{eq:W:2}
\end{equation}

We call such a pair qualifying. A pair satisfying \eqref{eq:W:2} qualifies even if it has a zero complementary block. The strict small-product restriction, which comes from the exclusion of $G$, remains in the tested event throughout: in upper bounds for probabilities we may drop it, but we never transfer across it. The main result of this section is the following.

\begin{proposition}\label{res:W:proposition:6}
 With the notation above,

\begin{equation}
T^{-10}\sum_{\eqref{eq:main:6}}w^4\sup_P\mathbb E_P[\Xi\mathbf1_{\mathcal B}]\ll_K T^{-\eta/2}.\label{eq:W:3}
\end{equation}
\end{proposition}

We prove Proposition~\ref{res:W:proposition:6} in Section~\ref{sec:aux81:proof}. We first record the bounds that hold on each band of minima. We work in factor-two bands of all the minima of $Q$, and we use the same letters for the band sizes, which determine the minima up to absolute factors.

\begin{lemma}\label{res:W:lemma:1}
 On $\mathcal B\cap\{\Xi>0\}$, fix factor-two bands of all $Q$-minima. With $P_n=xy z\cdots\lambda_n(Q)$ (each minimum once),

\begin{equation*}
\Xi\ll L^{18}P_n^{-3},\qquad x\ll T^{-0.39\eta},\quad y\gg T^{-1/4}m^{-1/2}L^{-1},\quad \lambda_n(Q)\ll L^{-1}.
\end{equation*}

There are $O(\log^5(2T))$ bands.
\end{lemma}

\begin{proof} By counting triples, Section~\ref{sec:aux56} gives $H\asymp P_n$ and $\Xi\ll L^{3j}H^{-3}$, and it shows that all minima lie in polynomial ranges. Since $j\le6$, this gives the first bound. Lemma~\ref{res:S:lemma:3} gives the bound on the last minimum, by projecting $M$ off $W$.

For the bound on $x$ we compare $H$ with the minima of $A$ and of $Q$. The lattice $A$ contains a shortest vector of $M$, of size $\lambda_1(M)<T^{-2\eta}$, and it is spanned over $K_\infty$ by vectors of size at most $L$. Choosing $j-1$ further $K$-independent vectors of $A$ in $B_L$ and applying Lemma~\ref{lem:K-minima} to $A$, we obtain $H\ll_K T^{-2\eta}L^{j-1}\le T^{-2\eta}L^5$. On the other hand, each of the $n$ minima of $Q$ is at least $x$, so $x^n\le P_n\asymp H$. Since $n\le5$ and $T^{-2\eta}L^5<1$ for large $T$, we obtain $x\ll T^{-(2\eta-10\theta)/5}\le T^{-0.39\eta}$, using $\theta<\eta/2400$. The lower bound on $y$ follows from \eqref{eq:W:2}, $x\le1$ and $D\ll T$.
\end{proof}

We fix the following conventions for the rest of the section. A ratio means an upper bound for the probability of a band and the indicated event, divided by $P_n^3$. We write $\ll_\epsilon$ to allow a factor $T^\epsilon$ for every fixed $\epsilon>0$; such factors absorb all logarithms and all constants depending on $K$. All estimates are uniform in $P$. We use the orthogonal frames of Section~\ref{sec:aux46}, taken separately at each place of $F$ above each archimedean place of $K$; norms and trace duality are compared with constants depending only on $K$. In the column convention of Section~\ref{sec:aux46} the vector module has height one (the height of a module of $F$-rank $h$ is its real covolume divided by $\delta^h$), the scalar for $N$ is $c_0$ with $c_0^3=\delta/\ell\asymp_K m/D$, and the primal covector scalar is $1/c_0$. By Section~\ref{sec:aux46}, the raw dual off-diagonal ideal $\mathfrak j$ satisfies $\mathfrak f_K\fm\mathfrak j\subset\mathcal O_F$ for a fixed integral ideal $\mathfrak f_K$ of $K$ divisible by $2$, and $\mathrm N\mathfrak j\asymp_K1/m$. Here $\mathrm N$ denotes the absolute norm of ideals of $F$. We fix once and for all an element $\mu_\fm\in\mathfrak f_K\fm$ that is $c_K$-balanced with $\Nm(\mu_\fm)\asymp_K m$; it exists by Lemma~\ref{lem:K-balanced}, applied to $\mathfrak f_K\fm\mathfrak c$ with $\mathfrak c$ an integral representative of the inverse class. Multiplication by $\mu_\fm$ multiplies all sizes by $\asymp_Km$.

We also fix the archimedean bookkeeping. Each archimedean place $v$ of $K$ is of one of three types: $F_v\simeq\mathbb C$ ($v$ real and ramified in $F$), $F_v\simeq\mathbb R\times\mathbb R$ ($v$ real and split) or $F_v\simeq\mathbb C\times\mathbb C$ ($v$ complex). We call $v$ split in the last two cases, and write $s_F$ for the number of split places; $s_F=r_1(F)+r_2(F)-r_1-r_2$. At a split place $v$ we label the two places of $F$ above $v$ as $w_{v,1},w_{v,2}$, interchanged by the involution of $F$. For a vector $f$ of $F_\infty^a$ we write $f_w$ for its component at a place $w$ of $F$, and
\begin{equation*}
p(f)=\prod_{w\mid\infty}\|f_w\|^{[F_w:\mathbb R]},
\end{equation*}
so that $p(f)\ll|f|^2$ with sizes computed in $F_\infty^a$. For $K=\mathbb Q$ this is the squared complex length at a complex place and the product of the two component lengths at a split place. The relative logarithm of $f$ is the vector
\begin{equation*}
\tau(f)=\big(\log(\|f_{w_{v,1}}\|/\|f_{w_{v,2}}\|)\big)_{v\text{ split}}\in\mathbb R^{s_F}.
\end{equation*}
Multiplying $f$ by $\varepsilon\in\mathcal O_F^\times$ translates $\tau(f)$ by $\tau(\varepsilon)$. Units of $K$ have $\tau=0$. The vectors $\tau(\varepsilon)$, $\varepsilon\in\mathcal O_F^\times$, form a lattice $\Lambda_{F/K}$ of rank $s_F$ in $\mathbb R^{s_F}$: its rank is $\operatorname{rank}\mathcal O_F^\times-\operatorname{rank}\OK^\times=s_F$, and the kernel of $\tau$ on $\mathcal O_F^\times$ consists of the units whose absolute values agree at the two places above every split $v$, which contains $\OK^\times$ with finite index (such a unit $\varepsilon$ has $\varepsilon/\bar\varepsilon$ of absolute value one at every archimedean place, hence a root of unity). We write $R_{F/K}$ for the covolume of $\Lambda_{F/K}$. A relative sector is a fundamental domain for $\Lambda_{F/K}$ in $\mathbb R^{s_F}$; it is empty of content when $s_F=0$, in which case integrals over it are omitted. The absolute values $\prod_{w\mid v}\|f_w\|^{[F_w:\mathbb R]}$ at the places $v$ of $K$ are changed by units of $K$ through $|\varepsilon|_v^{2}$. As in Section~\ref{sec:aux56}, we choose generators of marked lines so that $\tau(f)$ lies in a fixed relative sector and the vector of these absolute values is $c_K$-balanced, which is possible by Lemma~\ref{lem:K-balanced}. Section~\ref{sec:aux56} shows that, with this choice, the total mass of generators per ideal class of $F$ is proportional to $R_{F/K}$, and that $h_FR_{F/K}\ll_K D(\log 2w)^{c_K}$ for a constant $c_K$ depending only on $\nK$.

\subsection{A two-tensor bound averaged over a line mark}

When the first vector has rank two, we will need to bound the probability that a plane module contains two short binary tensors, the first invertible. We bound this probability on average over a marked line of a covector module; the average over the mark is essential to the argument. We treat the split places of the determinant frame explicitly.

Let $C$ be a rank-three covector module of height one, obtained by dualizing the vector module, with fixed determinant frame and the determinant-one Haar law. We mark saturated lines $I^{-1}f$ of height in $[Z,2Z]$, where $I$ runs over one integral ideal representative per class of $F$, using generators in a relative sector as above. The dual of the orthogonally projected quotient is the annihilator plane module. We normalize this plane module to height one by a positive real scalar, acting identically at every place, and call the result $V$. The binary tensors in the following test on $V$ are ordinary: in local module frames their diagonal entries lie in the local rings of $K$ and their off-diagonal entry lies in the local rings of $\mathcal O_F$.

\begin{lemma}\label{res:W:lemma:2}
 Let $C_1,B>0$ be fixed and $1\le R\le T^{C_1}$. The expected sum over the marked lines of the indicator that the ordinary lattice on $V$ contains two $K_\infty$-independent tensors of sizes $\le R$, the first invertible, is

\begin{equation}
\ll_{K,C_1,B,\epsilon} \frac{Z^3}{D^2}\left(T^\epsilon\frac{R^8}{D^2}+T^{-B}\right).\label{eq:W:4}
\end{equation}

This is a bound for existence, averaged with the indicated mark measure; we do not assert a two-tensor bound for each binary module class separately.
\end{lemma}

\begin{proof} The proof has five steps. We first compute the measure of the marked lines and the determinant of $V$. Next we insert a second mark, a column of $V$, and describe the binary lattice and its shear in the resulting coordinates. We then prove a divisor bound \eqref{eq:W:8}, averaged over classes and sectors, for the norm equation in the off-diagonal lattice. Finally we bound the probability of the pair event for fixed arithmetic data and sum.

We use the fixed-content disintegration of Section~\ref{sec:aux42}, the disintegration \eqref{eq:Q1:6}, and the line sectors of Section~\ref{sec:aux56} (see also Lemma~\ref{res:U:lemma:1}). Write $\mathfrak c=\det C$ in rational coordinates and $d_C\in F_\infty^\times$ for its real frame multiplier, so that the determinant lattice is $d_C\mathfrak c$. Let $f$ be the generator of a marked line and $h_0=p(f)/\mathrm NI$ its height. The density $df/(\delta^3(\mathrm NI)^3\zeta_F(3))$ of \eqref{eq:Q1:6} then gives the upper measure

\begin{equation*}
O_K(D^{-3}h_0^2\,dh_0\,d\tau\,d\omega)
\end{equation*}

per class, where $d\tau$ is Lebesgue measure on the relative sector, $d\omega$ is a bounded measure on the remaining angular variables and on the balanced variables of $K$ (which range over a compact set by the choice of generators), and $d\tau$ is omitted when $s_F=0$. This follows by radial integration: in the coordinates $(\log\|f_w\|)_w$ and the angular variables, the measure $df$ is $p(f)^3$ times a product of bounded densities, the height $h_0$ is a single real coordinate, and the content norm cancels. These generator sums majorize the line sums. By the bound $h_FR_{F/K}\ll_K D(\log2w)^{c_K}$ recalled above, their total mass is $\ll_K Z^3 D^{-2}(\log 2w)^{c_K}$. The quotient has determinant ideal $I\mathfrak c$ in a rational basis completed with determinant one, and the determinant-fixed Haar law. Hence $V$ has determinant ideal

\begin{equation*}
\mathfrak d=(I\mathfrak c)^{-1}
\end{equation*}

and a real determinant multiplier $d_V\in F_\infty^\times$ whose relative logarithm satisfies

\begin{equation}
\tau(d_V)=\tau(f)-\tau(d_C).\label{eq:W:5}
\end{equation}

To see this, note that at each place $w$ of $F$, in orthogonal frames, the quotient determinant has absolute value $\|d_{C,w}\|/\|f_w\|$ (base times height), that dualization inverts these absolute values, and that the height normalization multiplies all of them by the same real scalar. We use the ordinary bilinear vector-covector duality, so the annihilator is the kernel of the covector. Conjugating both conventions only permutes the places above each split $v$ and the classes. The row shear in rank three does not change $V$.

In each $V$ we now insert all nonzero columns $s$ of size $\le Y=T^J$, each with weight $O_K(\delta^2/Y^4)$, where $J$ is a large fixed constant depending on $C_1$ and $B$. This majorizes the indicator: a translate of the ball of half the radius contains at least its volume, which is $\asymp_K Y^4$, divided by the covolume $\delta^2$ many points, and we may subtract one of them. As in Section~\ref{sec:aux73}, the inserted column measure of content $J_0$ is at most

\begin{equation*}
O_K\big(Y^{-4}(\mathrm N J_0)^{-2}\,ds\big),
\end{equation*}

independently of the previous class and frame. In particular the total mass is bounded, and the part with $h=p(s)/\mathrm N J_0<Y$ has mass $O_K(Y^{-1/4})$. Indeed, the tail $\mathrm N J_0>Y^{1/2}$ is summed using $\zeta_F(3/2)\le\zeta_K(3/2)^2\ll_K1$; otherwise $p(s)<Y^{3/2}$, which forces the component $s_w$ at some place $w$ of $F$ to satisfy $\|s_w\|^{[F_w:\mathbb R]}<Y^{3/(4\nK)}$, while $\|s\|\le Y^{1/\nK}$; this happens on a volume fraction $O_K(Y^{-1/2})$ of the ball. On this discarded part we bound the indicator by one. From now on $Y\le h\ll_K Y^2$. We also choose the generator $s$ within its $\mathcal O_F^\times$-orbit so that $\tau(s)$ lies in the relative sector and the absolute values $\prod_{w\mid v}\|s_w\|^{[F_w:\mathbb R]}$ are $c_K$-balanced; this changes neither the line nor $h$, and only reweights the inserted measure by a factor depending on $K$.

In the orthogonal line and quotient coordinates of this second mark, the two embedded line ideals are $E_1,E_2$, with finite ideals $J_0^{-1},J_0\mathfrak d$ and heights $h,1/h$. Because the absolute values at the places of $K$ were balanced, the diagonal steps of $E_1$ and $E_2$ at the places $v$ of $K$ are $c_K$-balanced elements of $K_\infty$ of norms $h$ and $1/h$. The off-diagonal lattice $\mathcal J=E_1\bar E_2$ has height one, covolume $\asymp_K D$, and finite ideal

\begin{equation}
\mathfrak a=J_0^{-1}\overline{J_0\mathfrak d},\qquad [\mathfrak a]=[J_0]^{-2}[I\mathfrak c].\label{eq:W:6}
\end{equation}

If $\mathcal J=\alpha\mathfrak a$ with $\alpha\in F_\infty^\times$, then, with $\tau$ as above,

\begin{equation}
\tau(\alpha)=2\tau(s)-\tau(d_V).\label{eq:W:7}
\end{equation}

This uses the quotient multipliers $\|d_{V,w}\|/\|s_w\|$ and the fact that conjugation interchanges the two places above each split $v$. Before the rank-two shear, the ordinary binary lattice has entries

\begin{equation*}
\begin{pmatrix} h b_1 & e\\ \bar e & a/h\end{pmatrix},\qquad a\in\mathfrak d_2,\ b_1\in\mathfrak d_1,\quad e\in\mathcal J,
\end{equation*}

where $h$ and $1/h$ now denote the balanced diagonal steps and $\mathfrak d_1,\mathfrak d_2$ are fractional ideals of $K$ determined by the classes and contents; each of them is one of finitely many fixed representatives up to a factor of norm one absorbed into the steps, so the lattices $h\mathfrak d_1$ and $h^{-1}\mathfrak d_2$ of $K_\infty$ have all their minima of sizes $\asymp_K h$ and $\asymp_K 1/h$ (the minima of a fractional ideal of $K$, viewed as a lattice in $K_\infty$, are comparable to each other up to constants depending on $K$; see Bhargava, Shankar and Wang~\cite[Remark~2.6]{BSW2}). By the shear calculation of Section~\ref{sec:aux73}, the shear changes $e$ to $e+a t_0$ with $t_0$ uniform modulo the row period lattice, and it leaves the determinant $a b_1-q(e)$ unchanged, where $q(e)=e\bar e\in K_\infty$ and $q$ is integral on $\mathcal J$ up to a fixed ideal of $K$. Here the period lattice of the row is $E_1E_2^{-1}$, which the quotient diagonal step multiplies to $E_1\bar E_2$. The other tensor has corresponding data $a',b_1',e'$, with the same $t_0$.

We next derive from \eqref{eq:W:5}--\eqref{eq:W:7} the divisor bound used below. Fix $s,J_0,h_0$, a nonzero element $N_0$ of a fixed fractional ideal of $K$ and a real $B_0\ge1$, both of polynomial size in $T$. Then

\begin{equation}
\sum_{[I]}\int_{\rm sector}\#\{d\in\mathcal J:q(d)=N_0,\ |d|\le B_0\}\,d\tau\ll_{K,\epsilon} T^\epsilon,\label{eq:W:8}
\end{equation}

where again the integral is omitted when $s_F=0$. To prove this, write $d=\alpha d_0$ with $d_0\in\mathfrak a$. Since $|\Nm_{F_\infty}\alpha|\,\mathrm N\mathfrak a=1$, the element $d$ determines an integral ideal $(d_0)\mathfrak a^{-1}$ of $\mathcal O_F$ whose norm is $|\Nm(N_0)|$ times a fixed factor. The number of integral ideals of $\mathcal O_F$ of a given absolute norm $N$ is at most the number of ordered pairs of integral ideals of $\OK$ whose norms multiply to $N$, since the Dirichlet series of the former is $\zeta_K(s)L(s,\chi_{F/K})$ and that of the latter is $\zeta_K(s)^2$, with coefficients dominating termwise; hence it is at most $\tau_{2\nK}(N)\ll_\epsilon T^\epsilon$, where $\tau_{2\nK}$ is the $2\nK$-fold divisor function. By \eqref{eq:W:6}, each ideal fixes at most one class $[I]$. Its generators differ by units of $\mathcal O_F$. The units of $K$ multiply the size of $d$ at the places of $K$ by $|\varepsilon|_v$, and since $|\Nm(d)|$ is fixed and $|d|\le B_0$, only $\ll_K(1+\log B_0)^{r_1+r_2-1}$ of them, up to roots of unity, are allowed. The remaining generators are translated in their relative logarithm by the lattice $\Lambda_{F/K}$. By \eqref{eq:W:5} and \eqref{eq:W:7}, the relative logarithm of $d$ depends on the sector variable $\tau=\tau(f)$ through the translation $-\tau$. Since $|\Nm(N_0)|\ge c_K$ and $|d|\le B_0$, each coordinate of the relative logarithm of $d$ is confined to an interval of length $O_K(1+\log B_0)$. Integrating the sum of $\Lambda_{F/K}$-translates of the indicator of this box over a fundamental domain therefore costs at most its volume $O_K((1+\log B_0)^{s_F})$, with no regulator factor. This proves \eqref{eq:W:8}, for any value of $N_0$, uniformly also in the angular variables.

We now bound the pair event. Suppose first that both bottom entries vanish. Then the first tensor has $e\ne0$ by invertibility. A nonzero $e\in\mathcal J$ satisfies $|\Nm_{F_\infty}e|\ge1$, so by the inequality of arithmetic and geometric means its size is $\gg_K1$; hence all minima of $\mathcal J$ have size $\gg_K1$, and by Barroero and Widmer~\cite[Theorem~1.3]{BW} there are $O_K(R^2)$ choices of $e$. The top diagonal entry modulo $h\mathfrak d_1$ varies uniformly, through a nonzero real trace functional of the shear with periods in $h\mathfrak d_1$ (Section~\ref{sec:aux73}, the case $a=0$). Since the lattice $h\mathfrak d_1$ is balanced, the expected number of admissible $b_1$ is $O_K(R/h)$. This case therefore costs $O_K(R^3/h)$, which we discard together with the small-$h$ error by taking $J$ large.

Otherwise let $\mathfrak g=a\OK+a'\OK$, a nonzero fractional ideal, and let
\begin{equation*}
P_0=\Nm(\mathfrak g)^{-1}\prod_{v\mid\infty}\max(|a|_v,|a'|_v)
\end{equation*}
be the height of the point $(a:a')\in\mathbb P^1(K)$. By the product formula $P_0\ge1$. Since the bottom entries $a/h$ and $a'/h$ have size at most $R$ and the step $h$ is balanced, $P_0\Nm\mathfrak g=\prod_v\max(|a|_v,|a'|_v)\ll_K Rh$. Let $n_1,n_{12},n_2\in K$ be the three determinant coefficients of the ordered pencil, in monomial order. They lie in a fixed fractional ideal, have sizes $O_K(R^2)$ by the length bounds, and $n_1\ne0$. The combination with zero lower diagonal gives the shear-invariant element

\begin{equation}
d=a' e-a e',\quad |d|\ll_K \Nm(\mathfrak g)P_0R,\qquad
-q(d)=n_1a'^2-n_{12}aa'+n_2a^2.\label{eq:W:9}
\end{equation}

The size bound follows place by place from $|a'e-ae'|_v\le 2\max(|a|_v,|a'|_v)\max(|e|_v,|e'|_v)$.

This element cannot vanish. Suppose it did. Then $(a:a')$ is a root of the nonzero binary quadratic form $n_1Y^2-n_{12}XY+n_2X^2$. We claim that then $P_0\ll_K R^2$. If $a'=0$, then $P_0=1$. Otherwise $\alpha=a/a'$ is a root of $n_2\alpha^2-n_{12}\alpha+n_1$. If $n_2=n_{12}=0$, then $n_1=0$, which is impossible. If $n_2=0$, then $\alpha=n_1/n_{12}$ and $P_0$ is the height of $(n_1:n_{12})$. If $n_2\ne0$, then at a finite place $\max(1,|\alpha|_v)\le\max(|n_1|_v,|n_{12}|_v,|n_2|_v)/|n_2|_v$, by the ultrametric inequality applied to the equation, and at an archimedean place $\max(1,|\alpha|_v)\le 2^{d_v}\max(|n_1|_v,|n_{12}|_v,|n_2|_v)/|n_2|_v$, by Cauchy's bound $|\alpha|\le1+\max(|n_1|,|n_{12}|)/|n_2|$. Taking the product over all places and using the product formula for $n_2$, we find $P_0\le 2^{\nK}H(n_1:n_{12}:n_2)$ in every case, where $H$ is the height on $\mathbb P^2(K)$ defined in the same way; and $H(n_1:n_{12}:n_2)\ll_K R^2$, since the coefficients lie in a fixed fractional ideal and have sizes $O_K(R^2)$. This proves the claim. Now the combination $a'T-aT'$ of the two tensors $T,T'$ is nonzero by independence, and it is supported only on the top diagonal entry, which lies in $h\mathfrak g\mathfrak d_1$ and is nonzero. Its norm is therefore $\gg_K h\Nm(\mathfrak g)$, while its size is $\ll_K \Nm(\mathfrak g)P_0R\ll_K\Nm(\mathfrak g)R^3$. This contradicts $h\ge Y=T^J$ for $J$ large. Since $\mathcal J$ is an embedded ideal of the field $F$, $d\ne0$ implies $q(d)\ne0$, even at the split places.

For fixed such $d$, the solutions $(e,e')\in\mathcal J^2$ of $a'e-ae'=d$ form a coset of the module $\{(al,a'l):l\in\mathfrak g^{-1}\mathcal J\}$; indeed $al$ and $a'l$ lie in $\mathcal J$ exactly when $l\mathfrak g\mathcal O_F\subset\mathcal J$. Thus

\begin{equation*}
(e,e')=(e_0,e'_0)+(a l,a' l),\qquad l\in\mathfrak g^{-1}\mathcal J.
\end{equation*}

The determinant conditions $ab_1=n_1+q(e)$ and $a'b_1'=n_2+q(e')$ with $b_1,b_1'\in\mathfrak d_1$ impose congruences on $l$ modulo $\mathfrak g$: they leave $O_{K,\epsilon}(\Nm(\mathfrak g)^{1+\epsilon})$ classes of $l$ modulo $\mathcal J$, out of the $\Nm(\mathfrak g)^2=[\mathfrak g^{-1}\mathcal J:\mathcal J]$ classes. To see this, note that at each prime $\fp$ of $K$ dividing $\mathfrak g$ one of $a,a'$ generates $\mathfrak g$ locally; we use the corresponding congruence and the norm residue bound in the proof in Section~\ref{sec:aux73}, which is uniform also at ramified primes and for zero norm residue, since the local form is a unit times the norm form of the local order of $F$. The product over prime powers, by the Chinese remainder theorem, has the indicated divisor loss. For each class, the variable $l+t_0$ (we absorb the shear into $l$, since the shear acts by $(e,e')\mapsto(e+at_0,e'+a't_0)$) sweeps a translate of a fundamental region for $\mathcal J$, and all translates by $\mathcal J$ are allowed. At each place $v$ of $K$, using the larger of $|a|_v,|a'|_v$, the constraint that the off-diagonal entries are short confines the components of this variable above $v$ to a ball of radius $O_K(R^{1/\nK}/\max(|a|_v,|a'|_v)^{1/d_v})$. The volume of the product of these balls is $\ll_K R^2/\prod_v\max(|a|_v,|a'|_v)^2=R^2/(P_0\Nm\mathfrak g)^2$. By tiling, the shear probability summed over classes is at most

\begin{equation}
\ll_{K,\epsilon} \frac{\Nm(\mathfrak g)^{1+\epsilon}R^2}{P_0^2 \Nm(\mathfrak g)^2 D}.\label{eq:W:10}
\end{equation}

This bounds existence directly; no count of top lifts is needed. The bound also applies if one bottom entry is zero.

Finally we sum \eqref{eq:W:10}, using \eqref{eq:W:8} together with \eqref{eq:W:9} for each fixed choice of the arithmetic data. There are $O_K(R^6)$ coefficient triples, by the count of elements of a fixed fractional ideal of $K$ in a balanced box. For each value of $\mathfrak g$ and each dyadic range of $P_0$, the points $(a:a')\in\mathbb P^1(K)$ of height in $[P_0,2P_0)$ number $O_K(P_0^2)$ by Schanuel's theorem, or more simply by counting pairs in a balanced box; and each point together with $\mathfrak g$ determines $(a,a')$ up to units of $K$, of which only $O_K(\log^{r_1+r_2-1}(2T))$ satisfy the size constraints. Taking $\epsilon'$ sufficiently small, the sum over the dyadic ranges of $P_0$ of $P_0^2\cdot P_0^{-2}$ and the sum of $\Nm(\mathfrak g)^{-1+\epsilon'}$ over integral multiples of a fixed ideal of norm $O(RY^2)$ cost $O_\epsilon(T^\epsilon)$. All norm and size cutoffs in \eqref{eq:W:8} are polynomial, since $J$ is fixed. After summation over classes and sectors, the integrated bound is therefore $\ll_\epsilon T^\epsilon R^8/D$, before the first radial density. The inserted measure in $s,J_0$ has bounded mass, and integrating the first radial density costs $O_K(Z^3/D^3)$. The two discarded errors cost the full line mass times $O_K(Y^{-1/4}+R^3/Y)$, which fits \eqref{eq:W:4} for sufficiently large $J$. This proves the lemma.
\end{proof}

\subsection{Rank-two first vector}

We now bound the part of $\mathcal B$ on which some qualifying pair has a first vector $X$ of rank two. The next lemma collects the geometry of such a pair: the primal dyad on the annihilator line of its support plane, the vectors of $Q$ that extend it, and two estimates in the fiber of this dyad. Lemma~\ref{res:W:lemma:4} then combines them.

\begin{lemma}\label{res:W:lemma:3}
 Suppose a qualifying first pair has $X$ of rank two, and denote its support plane by $V_0$. The primitive primal dyad on the annihilator line has size in a band $a\asymp A_*$ with

\begin{equation*}
c_2T^{-1}L^{-2}\le A_*\ll_K Dx^2.
\end{equation*}

The first pair lies in the kernel of the projection off the binary block on $V_0$. It can be extended by vectors of $Q$ of sizes at most $z,u,v$, up to index $n$, whose projections to the cross and remaining diagonal coordinates are $K_\infty$-independent. On a fixed $a$-band the following upper bounds hold.

\begin{itemize}[leftmargin=*]
\item The expected number of primal line marks is $\ll_\epsilon m a^3/D^3$. If we require in addition an independent pair of binary normals of sizes $O(y)$, the first invertible on $V_0$, the expected count is

\begin{equation}
\ll_\epsilon m^5y^8/(Da)+O(T^{-100}).\label{eq:W:11}
\end{equation}

\item The zero-diagonal cross lattice in the projection has the determinant-fixed rank-two column law, with covolume $K_\times\asymp_K D/(ma)$, so that $K_\times^{-1}\ll_K m x^2$. Given the marked column and the binary module realization, the probability over the remaining shear of a projected vector of size $O(f)$ with nonzero diagonal is

\begin{equation}
\ll_K ma^2 f^5/D.\label{eq:W:12}
\end{equation}
\end{itemize}
\end{lemma}

\begin{proof} The trace gradient at $X$ of the integral dual determinant of Section~\ref{sec:aux46} is a nonzero primal dyad on this line. It is a homogeneous quadratic expression in the entries of $X$ with coefficients of size $O_K(D)$, so its size is $O_K(Dx^2)$; the primitive dyad on the same line has at most this size. The lower bound for $A_*$ comes from $\mathcal D$. The projection kernel in $Q\otimes_{\OK}K_\infty$ has $K_\infty$-dimension two. It contains the pair; and three conditions on the binary restriction of the witness slices would leave at most one dimension in the four-dimensional binary block over $F$. A $K$-rational projective line of combinations would then have zero binary block, hence determinant zero, which is impossible for a smooth cubic, since the residual conic meets the line over the algebraic closure. This is the argument in the proof of Lemma~\ref{res:S:lemma:3}. We extend the pair successively, each time choosing a vector outside the preceding $K$-span among $K$-independent vectors attaining the corresponding $K$-minimum. These are vectors of $Q$, so they annihilate every witness slice, without any condition on the minima of the ambient lattice $N$.

By Section~\ref{sec:aux46}, the height of the marked covector line and that of its annihilator plane are both $\asymp_K c_0 a$. We apply the line sum of Lemma~\ref{res:W:lemma:2} with $Z\asymp c_0 a$ (boundedly many bands). Without a binary test, the line mean of Section~\ref{sec:aux56} gives $\ll_\epsilon Z^3/D^2\ll_K m a^3/D^3$. To test the pair, we divide the binary tensors by $c_0$, multiply them by the balanced element $\mu_\fm$ to put them in the ordinary module, and then normalize the plane columns by the real scalar $(\text{height})^{-1/(4\nK)}$ at every place, which multiplies the sizes of tensors by $(\text{height})^{-1/2}$. Since $m y/(c_0\sqrt{c_0 a})\asymp_K y\sqrt{mD/a}$, this gives the ordinary binary radius

\begin{equation*}
R=C y\sqrt{mD/a}.
\end{equation*}

We take $C$ large enough that $R\ge1$, using $a\ll_K Dx^2$ and $x\le y$; and $R\le T^{C_1}$ for a fixed $C_1$ by the lower cutoff on $a$. Then \eqref{eq:W:4} with $B=200$ gives \eqref{eq:W:11}, since

\begin{equation*}
\frac{ma^3}{D^3}\frac{y^8(mD/a)^4}{D^2}=\frac{m^5y^8}{Da}.
\end{equation*}

These sums impose no shortestness condition in the unfolded fibers.

The projection calculation is \eqref{eq:P:6}--\eqref{eq:P:7} in Section~\ref{sec:aux70}, which is local to the marked primal dyad. With plane height $h_V\asymp_K c_0 a$, the quotient vector line has height $1/h_V$, which gives a diagonal step, a balanced element of $K_\infty$, of size $\asymp_K c_0/h_V\asymp_K1/a$. By local splitting, at zero diagonal the crosses are the plane tensored with the conjugate quotient line, twisted by $\mathfrak j$ and multiplied by $c_0$. Thus

\begin{equation*}
K_\times\asymp_K c_0^4\delta^2 h_V(1/h_V)^2/m^2\asymp_K D/(ma).
\end{equation*}

By local cancellation, the ideal twist preserves the determinant-one automorphism group, so the binary Haar law applies to this column lattice. On the vector module, the row shear of the marked covector corresponds to shearing the quotient line into the plane. For each nonzero diagonal, the change in the cross coordinates is that diagonal times the shear column; this map goes onto the real cross space and carries integral shear periods into the cross lattice. Modulo that lattice the translate is therefore uniform, while the plane tensors are unchanged. The nonzero diagonals lie in a balanced lattice of $K_\infty$ with step of size $\asymp_K1/a$, so there are $O_K(af)$ of size $O(f)$, and by tiling each costs at most $O_K(f^4/K_\times)$, the volume of a ball of size $f$ in the real cross space of dimension $4\nK$ divided by the covolume. This proves \eqref{eq:W:12}.
\end{proof}

\begin{lemma}\label{res:W:lemma:4}
 For the event of Lemma~\ref{res:W:lemma:3} the ratio is

\begin{equation}
\ll_\epsilon m^7 L^2 T^{-1/2}+m^4(x^2+D^{-1})+O(T^{-50}).\label{eq:W:13}
\end{equation}
\end{lemma}

\begin{proof} We distinguish two cases, according to whether some extension of the pair has nonzero diagonal.

Suppose first that one of the independent extensions of the pair in Lemma~\ref{res:W:lemma:3} has nonzero diagonal. Put $f=\lambda_n(Q)$, in band notation. By \eqref{eq:W:12}, uniformly conditional on the marked plane data, we may multiply \eqref{eq:W:11} by $O_K(ma^2 f^5/D)$ for this event (on the additive error we use probability at most one). The bound covers the union over all eligible pairs on the marked plane, and the shear does not affect the binary test in \eqref{eq:W:11}. Write $u_0=u$ if $n\ge4$ and $u_0=1$ otherwise, and $v_0=v$ if $n=5$ and $v_0=1$ otherwise. Then $P_n=xyz u_0 v_0$ and $f^5/v_0^3\ll1$, since $f\le v_0$ when $n=5$ and $f\ll L^{-1}\le1$ otherwise. Apart from negligible errors, the ratio is

\begin{equation*}
\ll_\epsilon \frac{m^6 a y^5 f^5}{D^2 x^3 z^3 u_0^3 v_0^3}
\ll \frac{m^6}{Dxy}
\ll m^7 L^2 T^{-1/2},
\end{equation*}

since $a\ll_K Dx^2$, $z,u_0\gg y$ when present (if $u_0=1$ we use $y\le1$), and \eqref{eq:W:2} holds. This pays for the fifth minimum even when only the last extension has nonzero diagonal.

In the other case we take $n-2$ $K_\infty$-independent zero-diagonal crosses at the indicated sizes. We drop the binary test entirely, and use only the mark intensity $\ll_\epsilon m x^6$ (from $ma^3/D^3$ and $a\ll_K Dx^2$) and $K_\times^{-1}\ll_K m x^2$. For $n=3$, the vector mean \eqref{eq:Q1:6} gives conditional probability $\ll_K z^4/K_\times$, so the ratio is $\ll_\epsilon m^2 x^5 z/y^3\le m^2x^2z\ll m^2 x^2$; here we use $x\le y$ and $z=\lambda_3(Q)\ll L^{-1}\le1$, by Lemma~\ref{res:W:lemma:1}. For $n=4$, we apply Section~\ref{sec:aux72} at sizes $O(z),O(u)$ to the determinant-fixed column law, using its ordered-pair bound as an existence bound in the $F$-independent case. The resulting ratio is

\begin{equation*}
\ll_\epsilon \frac{m x^6}{(xyzu)^3}
\left(\frac{(zu)^2}{D K_\times}+\frac{(zu)^4}{K_\times^2}+\frac{(zu)^3}{K_\times^{3/2}}\right)
\ll_\epsilon \frac{m^2 x^2}{Dzu}+m^3 x^4zu+m^{5/2}x^3,
\end{equation*}

and here $zu\gg x^2$ and $z,u\ll1$. For $n=5$, the three crosses instead force the fourth size-minimum of their ambient cross lattice, an $\OK$-lattice of rank four, to be $\gg_K K_\times/(zuv)$, by Lemma~\ref{lem:K-minima}. The transference theorem for the $\mathbb Z$-minima of a lattice and its dual, $1\le\lambda_i(\Lambda)\lambda_{4\nK+1-i}(\Lambda^*)\le 4\nK$ for Euclidean minima (Banaszczyk~\cite{Banaszczyk}), combined with Lemma~\ref{lem:K-minima}, then gives a nonzero dual vector of size $O_K(zuv/K_\times)$; this is the reciprocal minima estimate used in the proof in Section~\ref{sec:aux56}. The dual has covolume $K_\times^{-1}$ and the determinant-fixed column law: the inverse transpose transports the determinant-one Haar law, and Euclidean duality is the trace dual with a fixed conjugation or a fixed change of coordinates, as in Section~\ref{sec:aux42} and Lemma~\ref{res:U:lemma:1}. In field coordinates the trace dual is the module dual twisted by the codifferent of $F$ over $\mathbb Q$, as one sees by testing all $\mathcal O_F$-multiples of each vector; this twist is fixed and does not change the determinant-one group. The real trace identification has bounded distortion. The vector mean of Section~\ref{sec:aux42} gives probability $\ll_K K_\times(zuv/K_\times)^4$, so the ratio is

\begin{equation*}
\ll_\epsilon \frac{m x^6(zuv)^4}{K_\times^3(xyzuv)^3}\ll m^4 x^9(zuv)/y^3\ll m^4 x^6.
\end{equation*}

In this case no probability for crosses was multiplied by a binary marginal. The $O(\log(2T))$ bands of $a$ are harmless. Finally, $P_n\gg (xy)y^{n-2}$, together with \eqref{eq:W:2} and Lemma~\ref{res:W:lemma:1}, makes the additive errors $O(T^{-50})$ after division and summation. This proves \eqref{eq:W:13}.
\end{proof}

\subsection{Dyad first vector}

It remains to treat qualifying pairs whose first vector $X$ is a dyad. We mark the line of $X$ and use the local estimates of Section~\ref{sec:aux70} in its fiber.

\begin{lemma}\label{res:W:lemma:5}
 On the event of a qualifying pair with $X$ a dyad, the ratio is $\ll_\epsilon T^{-3/32+30\theta}+O(T^{-50})$.
\end{lemma}

\begin{proof} We mark the line of $X$. Since $Q$ is saturated in $N$ and $X$ is a shortest vector of $Q$, the dyad $X$ is primitive in $N$ up to an ideal of norm $O_K(1)$, by the argument in the proof of Lemma~\ref{res:X:lemma:1}. Because of the common support, the projection $Y'$ of $Y$ off this line to the complementary binary block has rank at most one; if $Y'=0$, then $Y$ has nonzero cross. We use the local estimates \eqref{eq:P:8} of Section~\ref{sec:aux70}. With dyad band $x$, the intensity is $\ll_\epsilon x^3/(mD)$, and in this marked fiber the probabilities of a lift at size $O(y)$ with zero block and nonzero cross, or with a block of rank one, are respectively

\begin{equation}
\ll_\epsilon \frac{m y^4}{D x},\qquad
\ll_\epsilon \frac{y^3}{D}(1+\sqrt D\,y^{3/2}).\label{eq:W:14}
\end{equation}

For an invertible projection at size $O(u)$, the corresponding bound is $\ll_\epsilon m^3 x u^8+O(T^{-190})$. These estimates hold in the unfolded law. The zero-block estimate uses the cross lattice of covolume $\asymp_K Dx/m$; the rank-one estimate is the second alternative of \eqref{eq:P:8}; and the invertible estimate uses the capped test of Section~\ref{sec:aux73}, with shear weight $\min(1,Cmu^4/(Dx))$ at ordinary radius $O(u\sqrt{mDx})$. They require only the given column and shear law, $w\le C_0T^2$, and polynomial sizes in the range of \eqref{eq:P:8}. Here that range is $T^{-10}\le y\le u\ll1/L$ when $u$ occurs (and likewise for $y$ alone), by Lemma~\ref{res:W:lemma:1}. Fixed multipliers of the radii are harmless for large $T$. No law conditional on shortestness is used. Note also that $\sqrt D\, y^{3/2}\gg1$, by Lemma~\ref{res:W:lemma:1} and $D\ge T^{1-\theta/2}$.

For $n\ge4$, an invertible projection occurs at size $O(u)$. To see this, note that all witness slices have zero diagonal on the line of $X$. Their three crosses are $K_\infty$-independent, and indeed $F$-independent as $K$-rational vectors: otherwise a nonzero $K$-rational combination with zero crosses has its whole corresponding row and column zero, hence determinant zero and adjugate supported on that diagonal, and it annihilates all slices. This contradicts smoothness, as in the proof of Lemma~\ref{res:S:lemma:2}. Consequently the zero-block kernel in $Q\otimes_{\OK}K_\infty$ has $K_\infty$-dimension at most two: the crosses of its elements annihilate these three vectors under the nondegenerate pairing on the cross space, which has $K_\infty$-dimension four, and only a diagonal remains in addition. Four $K$-independent vectors of size up to $u$ therefore give two $K$-independent binary projections. If neither of them is invertible, their sum is: independent $K$-rational Hermitian dyads have distinct $F$-lines, and in a basis of those lines the sum has nonzero determinant. The rational structures on the projections are the quotient ones.

For $n=3$, multiplying \eqref{eq:W:14} by the mark intensity and dividing by $(xyz)^3$ gives the ratios

\begin{equation*}
\ll_\epsilon \frac{1}{D^2xy^2},\qquad \ll_\epsilon \frac{1}{mD^{3/2}y^{3/2}},
\end{equation*}

respectively, using $z\ge y$. By \eqref{eq:W:2} the first is $\ll mL^2/(DT^{1/2}y)$, and by Lemma~\ref{res:W:lemma:1} both suffice. For $n=4,5$, we use $v\ge u$ when $v$ is present; for $n=4$ we instead enlarge the charge by $u^{-3}$, since $u\ll1/L$. Up to subpower factors and negligible additive errors, the two ratios and the alternative invertible ratio are then bounded by

\begin{equation*}
R_0=\frac1{D^2xy^2u^6},\qquad R_1=\frac1{mD^{3/2}y^{3/2}u^6},\qquad R_2=\frac{m^2 x u^2}{D y^6}.
\end{equation*}

For example, before using $z\ge y$, the last is at most a constant times $m^2 x u^2/(Dy^3z^3)$. By \eqref{eq:W:2} and Lemma~\ref{res:W:lemma:1}, the additive error stays $O(T^{-50})$. We take the lesser of the relevant bounds, not a product of marginal probabilities. Using $\min(R_i,R_2)\le R_i^{1/4}R_2^{3/4}$ and $x\le y$, we obtain

\begin{equation*}
\ll m^{3/2}D^{-5/4}y^{-9/2}\quad(i=0),\qquad
\ll m^{5/4}D^{-9/8}y^{-33/8}\quad(i=1).
\end{equation*}

We substitute $y^{-1}\ll T^{1/4}\sqrt m L$, $D^{-1}\le T^{-1+\theta/2}$ and $m\le T^\theta$. The constant exponents are $-1/8$ and $-3/32$ respectively, and the coefficients of $\theta$ are at most $30$. This proves the lemma.
\end{proof}

\subsection{Proof of Proposition~\ref{res:W:proposition:6}}\label{sec:aux81:proof}

We now combine the band estimates of Lemmas~\ref{res:W:lemma:4} and~\ref{res:W:lemma:5} and sum over the labels of \eqref{eq:main:6}.

\begin{proof}[Proof of Proposition~\ref{res:W:proposition:6}] On $\Xi>0$, take any first pair qualifying for $\mathcal B$. Its first vector has rank one or two. The preceding bounds cover the existential union, with overcounting allowed in ties; we need no assertion about other first pencils. In the rank-two case the extension either has a nonzero diagonal or consists of independent zero-diagonal crosses. These tests only enlarge events after the original witnesses have been imposed. In particular, we have not moved a zero cutoff to a different triple, nor replaced $Q$ by $N$. By Lemma~\ref{res:W:lemma:1}, multiplying the ratio bounds by at most $O(L^{18})$ bounds the expectation on each band. Summing over the bands with a bound that is uniform in $P$, before taking any supremum over modules, gives

\begin{equation*}
\sup_P\mathbb E_P[\Xi\mathbf1_{\mathcal B}]
\ll_\epsilon L^{18}\left(m^7L^2T^{-1/2}+m^4(T^{-0.78\eta}+D^{-1})+T^{-3/32+30\theta}+T^{-50}\right).
\end{equation*}

Here, and in the band sums, positivity and $\sup_P\sum_i a_i(P)\le\sum_i\sup_P a_i(P)$ suffice.

We now sum over the labels. Fix $U$ and put $Y_0=C_0T^2/U^2$. The number of integral ideals of $K$ of norm at most $Y$ is $O_K(Y)$, so by partial summation the sum of $(m\ell)^4$ over the ideals $\fl$ with $\Nm\fl\le Y_0/m$ is $O_K(Y_0^5/m)$. The ideals $\fr$ with $\Nm\fr\le U$ number $O_K(U)$, and for each $\fk$ there are at most $\#\mathcal S_K=O_K(1)$ square classes. Summing $m^{-1}$ over the ideals $\fm$ with $\Nm\fm\le T^\theta$ costs $O_K(\log 2T)$, and the sum of the dyadic $U\cdot U^{-10}$ converges. Altogether $\sum_{\eqref{eq:main:6}} w^4\ll_K T^{10}\log(2T)$. Consequently

\begin{equation*}
T^{-10}\sum_{\eqref{eq:main:6}}w^4\sup_P\mathbb E_P[\Xi\mathbf1_{\mathcal B}]
\ll_\epsilon T^{47\theta-1/2}+T^{40\theta-0.78\eta}+T^{41\theta-1}+T^{66\theta-3/32}+T^{-49}
\ll_K T^{-\eta/2}.
\end{equation*}

Since $\theta<\eta/2400$ and $\eta<1/10$, the final comparison allows a total subpower factor $T^{\eta/20}$, including all logarithms and all constants depending on $K$. Bounded $T$ is absorbed by packing, using the lower depth cutoff and the bounded range of labels. This proves the power saving for the event $\mathcal B$.
\end{proof}
\section{First pairs with zero complementary block}\label{sec:aux82}

This section treats the last of the three configurations of first pairs in the thin range. Here the first pair $X,Y$ of the trace-dual annihilator $Q$ consists of a dyad $X$ and a vector $Y$ whose complementary binary block vanishes off the line of $X$. Proposition~\ref{prop:aux71} already removes this configuration when $n\le4$, and when $n=5$ and the fifth minimum of $Q$ is at least $T^{-1/100}$. What remains is the case $j=4$, $n=5$, in which the fifth minimum of $Q$ is less than $T^{-1/100}$. We show that this case contributes $O(T^{-1/2})$ to the normalized sum. In the proof of Lemma~\ref{res:main:lemma:4}, this bound is the estimate for the event $B_Z$.

We use the parameters of Sections~\ref{sec:aux56} and~\ref{sec:aux71}. Fix $C_0>0$, and let $d,\nu$ be the level-one constants of Section~\ref{sec:aux33}, as in Section~\ref{sec:aux56}. Fix $0<\eta<\min(1/10,\nu/[100(d+1)])$, put $b=\eta/12$, and fix $0<\theta<b/200$, together with any further restrictions imposed in Sections~\ref{sec:aux56} and~\ref{sec:aux71}. For $T\ge2$ let $L=T^{2\theta}$. We sum over the labels consisting of coprime squarefree integral ideals $\fm,\fl$, an integral ideal $\fr$, a square class $[k]$ with ideal part $\fk=\fm\fl$, and a dyadic $U$, satisfying

\begin{equation}
\begin{gathered}
 (\fm,\fl\fr)=1,\qquad (k)=\fk\fb_k^2,\qquad m=\Nm\fm,\quad \ell=\Nm\fl,\quad r=\Nm\fr,\\
 T^{2-\theta}\le w=m\ell\le C_0 T^2/U^2,\qquad m\le T^\theta,\qquad 1\le r\le U<T^\theta .
\end{gathered}
\label{eq:X:1}
\end{equation}

These are the labels of \eqref{eq:main:6}. Put $D=w^{1/2}$ and $F=K(\sqrt k)$, a quadratic field since $w>1$, and let $\delta=\delta_F=|D_K|D/\Nm\fe_k\asymp_K D$ be the covolume of $\mathcal O_F$ of Lemma~\ref{lem:K-measures}. For each full projective rank-three $\mathcal O_F$-module $P\subset F^3$, with determinant ideal of norm $a_P$, we use the unconditional Haar probability measure on $\mathrm{SL}(P)\backslash\mathrm{SL}_3(F_\infty)$, where $F_\infty=F\otimes_{\mathbb Q}\mathbb R$. Let $\mathcal H(P)$ be the Hermitian form lattice of Section~\ref{sec:aux27}, with integral local diagonal entries and off-diagonal entries in $\fb=\mathfrak P_\fl^{-1}$, where $\mathfrak P_\fl^2=\fl\mathcal O_F$, and put

\begin{equation*}
M=(\ell a_P/\delta)^{1/3}\bar g^t\mathcal H(P)g,\quad N=M^{\vee,\mathrm{tr}},\quad
W=\operatorname{span}_{K_\infty}(M\cap B_L),\quad A=M\cap W,\quad Q=N\cap W^{\perp_{\rm tr}}.
\end{equation*}

We use the Euclidean coordinates of Section~\ref{sec:aux27}, the sizes of Section~\ref{sec:aux81}, and rational structures transported along with the lattices. Put $j=\dim_{K_\infty}W$, $n=9-j$ and $H=\operatorname{covol} A$. By Section~\ref{sec:aux46}, changing between adapted orthonormal frames, separately at each place of $F$, changes all metric estimates in this section by factors depending only on $K$. As in Section~\ref{sec:aux71}, $\Xi$ is the number of distinct $K$-rational three-spaces that admit a $K$-independent spanning triple in $M\cap B_L$ whose determinant cubic is smooth, has no $K$-rational flex, and has no nonzero zero of size at most $T^{1/2}$ in the integral coordinates of that same triple.

When $n=5$, write $x,y,z,u,v$ for the sizes of the five $K$-minima of $Q$. A first pair is a $K$-independent pair $X,Y\in Q$ of sizes $x,y$. The event $B_{33}\subset E_*\setminus G$, with $E_*$ and $G$ as in Section~\ref{sec:aux71}, is defined by the following three conditions.

\begin{enumerate}[leftmargin=*]
\item We have $j=4$, $n=5$ and $c_2T^{-1}L^{-2}\le\lambda_1(M)<T^{-2\eta}$, where $c_2$ is the constant of Section~\ref{sec:aux47}. For each $\Lambda=A,Q$, with first two minima $S_\Lambda,B_\Lambda$, we require $H<T^{-b/10}S_\Lambda B_\Lambda$; in addition, $H<T^{-b/2}S_\Lambda^2$ if some shortest vector of $\Lambda$ has matrix rank at least two, and $H<T^{-1/4}S_\Lambda$ if some shortest vector has rank one (in a tie, both conditions are imposed).
\item We have $\lambda_1(M)\lambda_1(N)<T^{-100\eta}$ and $v<T^{-1/100}$, and no first pair generates an identically singular pencil without common $F$-plane support.
\item There is a first pair in which $X$ has rank one and $Y$ has zero complementary binary block off the line of $X$.

\end{enumerate}

The main result of this section is the following bound.

\begin{proposition}\label{res:X:proposition:6}
 We have
\begin{equation}
T^{-10}\sum_{\eqref{eq:X:1}} w^4\sup_P\mathbb E_P[\Xi\mathbf1_{B_{33}}]\ll_K T^{-1/2}.\label{eq:X:2}
\end{equation}
In particular, the normalized contribution of $B_{33}$ is bounded. For every sufficiently small fixed $c>0$, inserting the indicator $\mathbf1_{z\ge cD^{-1/3}}$ leaves the left side of \eqref{eq:X:2} unchanged.
\end{proposition}

On $B_{33}$ three objects are constrained at once: the dyad $X$, the cross that $Y$ induces modulo the line of $X$, and a short tensor of $Q$ whose complementary block is invertible. Section~\ref{sec:X:geometry} establishes these constraints together with the inequalities among the minima that they imply. Section~\ref{sec:X:binary} proves the binary estimates needed to bound all three constraints jointly. Section~\ref{sec:X:dyad} applies them, after unfolding along the line of $X$, to bound the probability of each band of minima. Section~\ref{sec:X:conclusion} multiplies this probability by the full inverse cube of the product of the minima, which bounds $\Xi$, and sums over bands and labels.

\subsection{Geometry before unfolding}\label{sec:X:geometry}

We first record what the configuration in the third condition forces. The pair $X,Y$ determines a short nonzero cross, and the next two minima of $Q$ supply a short tensor with invertible complementary block. Comparing these with the smoothness of the witness gives the inequalities \eqref{eq:X:3}, which are used to bound each band in Section~\ref{sec:X:conclusion}.

\begin{lemma}\label{res:X:lemma:1}
 On $B_{33}\cap\{\Xi>0\}$, let $X,Y$ be a first pair as in the third condition defining $B_{33}$. Then $X$ is primitive in $N$ up to an ideal of norm $O_K(1)$, and modulo the dyad $X$ the vector $Y$ gives a nonzero cross of size $O_K(y)$. There is a tensor of $Q$ of size $O_K(u)$ with invertible complementary binary block. Moreover,

\begin{equation}
z^3\gg D^{-1},\qquad Dxu^2\gg_K1,\qquad
x\ll mDL^2 T^{-1/2}y^3,\qquad
y^{-1}\ll_K (mD^2 L^2 T^{-1/2}u^2)^{1/3}.\label{eq:X:3}
\end{equation}
\end{lemma}

\begin{proof} The first and third inequalities in \eqref{eq:X:3} follow from Proposition~\ref{prop:aux71} on $E_*$ with the given witness: the third is its exceptional case \eqref{eq:S:6}, which carries no restriction on the fifth minimum, and the first is the bound $\lambda_3(Q)\gg D^{-1/3}$ proved there. The pair is supported on the plane spanned by the dyad line and the cross direction. The vector $X$ is primitive in $N$ in the stated sense because it is a shortest vector of $Q$ and $Q$ is saturated in $N$: let $\mathfrak q$ be the integral ideal of $K$ such that $(KX)\cap N=\mathfrak q^{-1}\mathfrak q_0X$, where $\mathfrak q_0$ is the fixed ideal for which $\mathfrak q_0X\subset N$ when $\mathfrak q=\OK$. Choose a $c_K$-balanced generator $\gamma$ of $\mathfrak q^{-1}\mathfrak c$, where $\mathfrak c$ is the fixed integral representative of the class of $\mathfrak q$ (Lemma~\ref{lem:K-balanced}). Then $\gamma X$ is a nonzero vector of $N$ in the $K$-span of $X$, hence of $Q$ since $Q$ is saturated, of size $\asymp_K x\Nm(\mathfrak c)/\Nm(\mathfrak q)$. Since $x$ is the least size of a nonzero vector of $Q$, we get $\Nm\mathfrak q\ll_K1$.

We next choose coordinates beginning with the dyad line, in orthonormal frames at each place of $F$ adapted to the $K$-rational splitting of $F^3$ into the line of $X$ and a complement. Write $Y=\left(\begin{smallmatrix}a&f^*\\ f&B\end{smallmatrix}\right)$ in these coordinates, with $B=0$ by assumption. Changing $Y$ by an $\OK$-multiple of $X$ changes only the diagonal entry $a$, since $X$ is supported on that entry; hence the cross $f$ is well defined modulo $X$. It is nonzero because $X$ and $Y$ are $K$-independent. Its size is at most a constant depending on $K$ times the size of $Y$, because $f$ is an orthogonal projection of $Y$ in these frames; this proves that the cross has size $O_K(y)$.

In these coordinates all three slices of the witnessing primal triple have zero first diagonal entry. Their first crosses are $F$-linearly independent, and so their real spans are $K_\infty$-independent. Indeed, a nontrivial $K$-rational combination in the kernel has zero first row and column, so its determinant vanishes and its cofactor is supported on the first diagonal entry. All three derivatives of the cubic then vanish at that point, contradicting smoothness. Under the nondegenerate pairing on the space of crosses, of $K_\infty$-dimension four, the crosses of tensors in $Q\otimes_{\OK}K_\infty$ with zero complementary block pair to zero with these three crosses. Hence the kernel of the binary projection on $Q\otimes_{\OK}K_\infty$ has $K_\infty$-dimension at most two, and it is the span of $X$ and $Y$.

We now produce the invertible block. Extend the pair successively by a third vector of size at most $z$ and a fourth of size at most $u$, each chosen outside the $K$-span of the preceding vectors among $K$-independent vectors realizing the corresponding $K$-minimum. Their binary projections are $K$-independent. If neither projection is invertible, both are nonzero rank-one $K$-rational Hermitian tensors in the transported quotient. Two such independent tensors have distinct $F$-lines, and their sum is invertible, as one sees by taking the two lines as a basis. Hence one of the two vectors, or their sum, provides the asserted lift $J$, of size $O_K(u)$.

Finally we prove the second and fourth inequalities. In adapted frames, the coefficient of $st^2$ in $\det(sX+tJ)$ is the diagonal entry of the dyad times the determinant of the complementary block of $J$, so it is a nonzero element of $K$. By Section~\ref{sec:aux46}, the determinant becomes integral, with values in a fixed fractional ideal of $K$, on $N$ after multiplication by a balanced element of $K$ of norm $\asymp_K m/c_0^3\asymp_K D$, where $c_0^3=\delta/\ell$. A nonzero element of a fixed fractional ideal has norm $\gg_K1$, and the norm of an element of $K_\infty$ is at most its size; since this coefficient is a trilinear expression in the entries of $X$ and $J$, its size is $\ll_K xu^2$. Hence $1\ll_K Dxu^2$. Combining this with the third inequality gives the fourth. Throughout, the witnessing triple is the one given.
\end{proof}

\subsection{A joint binary estimate}\label{sec:X:binary}

After unfolding along the dyad line, the problem reduces to binary column modules. This subsection proves the two binary estimates used there. Lemma~\ref{res:X:lemma:2} bounds the mean number of short invertible tensors when one column is fixed and the row shear is uniform. Lemma~\ref{res:X:lemma:3} bounds the same count jointly with the event that a twist of the module has a short vector, which is how the cross of $Y$ enters.

We use the coordinates of Section~\ref{sec:aux42}. The height of a column module of $F$-rank $a$ is its real covolume divided by $\delta^a$. For a vector $f$ we use $p(f)$ and the relative logarithm $\tau(f)$ of Section~\ref{sec:aux81}. If a column $f$ has content $I$, its saturated line is $I^{-1}f$, of height $p(f)/\mathrm NI$, where $\mathrm N$ denotes the absolute norm of ideals of $F$. This follows from Lemma~\ref{res:U:lemma:1}, or directly by computing the covolume of $I^{-1}f$ in the real span of $f$: the lattice $I^{-1}$ has covolume $\delta/\mathrm NI$ in $F_\infty$, and multiplication by $f$ scales volumes by $p(f)$. For a column module $V$ of height one, let $n_V(R)$ be the number of invertible ordinary binary Hermitian tensors on $V$ of size at most $R$, where ordinary means that the local diagonal entries lie in the local rings of $K$ and the off-diagonal entries lie in the local rings of $\mathcal O_F$.

The first estimate fixes one column and averages over the inner row.

\begin{lemma}\label{res:X:lemma:2}
 Let $V$ be a column module of height one with the determinant-fixed binary column law of Section~\ref{sec:aux42}. Fix a nonzero unfolded column together with its content, chosen within its $\mathcal O_F^\times$-orbit so that the absolute values $\prod_{w\mid v}\|f_w\|^{[F_w:\mathbb R]}$ at the places $v$ of $K$ are $c_K$-balanced, and let $h$ be the height of its saturated line in $V$. Averaging over the remaining uniform row shear,

\begin{equation}
\mathbb E_{\rm row} n_V(R)\ll_K \frac{R^4+R^3 h}{D}+\frac{R^3}{h}.\label{eq:X:4}
\end{equation}

The same estimate holds for the row of any splitting along that line, with an arbitrary initial translate of the row. No lower bound on $h$ is needed.
\end{lemma}

\begin{proof} Split the module arithmetically into the line and its projective quotient. Before the shear, these are represented in orthogonal coordinates by embedded fractional ideals $I_1,I_2$ of $F$, which have heights $h$ and $1/h$ by the quotient formula of Section~\ref{sec:aux46}. By the choice of the column, the diagonal steps of $I_1$ and $I_2$ at the places of $K$ are $c_K$-balanced elements of $K_\infty$ of norms $h$ and $1/h$, which we also denote by $h$ and $1/h$. As in the proof of Lemma~\ref{res:U:lemma:1}, the unsheared tensors have the form

\begin{equation*}
\begin{pmatrix}hb&\xi\\ \bar\xi&a/h\end{pmatrix},\qquad
a\in\mathfrak d_2,\quad b\in\mathfrak d_1,\qquad \xi\in J_0=I_1\bar I_2,
\end{equation*}

where $\mathfrak d_1,\mathfrak d_2$ are fractional ideals of $K$ of norm $\asymp_K1$ and the real signs at the real places of $K$ have been absorbed into $a,b$. Indeed, the diagonal step of an embedded ideal is its height, and the off-diagonal entries in the splitting lie in the product ideal shown. Here and below, products of embedded ideals include the frame scalars. The lattices $h\mathfrak d_1$ and $h^{-1}\mathfrak d_2$ of $K_\infty$ have all their minima of sizes $\asymp_K h$ and $\asymp_K h^{-1}$. The ideal $J_0$ has height one and covolume $\delta$, and its nonzero elements have size $\gg_K1$: a nonzero $\xi$ generates a subideal of integral index, so $|\Nm_{F_\infty}\xi|\ge1$, and the size dominates the norm. By \eqref{eq:Q1:6} and Lemma~\ref{res:U:lemma:1}, the shear row $s$ is uniform modulo $I_1 I_2^{-1}$. Congruence by the upper unipotent matrix with row $s$ sends the cross to $\xi+(a/h)s$, fixes the bottom diagonal entry, and changes the top diagonal entry by a quantity independent of $b$. Since $I_2\bar I_2=(1/h)\mathfrak d_2'\mathcal O_F$ for a fractional ideal $\mathfrak d_2'$ of $K$ of norm $\asymp_K1$, including frame scalars, the row period lattice divided by $h$ equals $J_0$ up to this fixed ideal of $K$.

We now count the tensors of size at most $R$, according to whether $a$ vanishes. First let $a\ne0$, so that $a/h$ is a nonzero element of the balanced lattice $h^{-1}\mathfrak d_2$ of size at most $R$; there are $O_K(Rh)$ such $a$, by Barroero and Widmer~\cite[Theorem~1.3]{BW}, since all minima of this lattice have size $\asymp_K h^{-1}$ and the count of nonzero points is at most $O_K(Rh)$ also when $Rh<1$ (then there are none). After summing over its translates, the cross is uniform modulo $J_0$, because multiplication by the nonzero element $a$ of $K$ maps the torus $F_\infty/(\text{row periods})$ onto $F_\infty/(a\cdot\text{row periods})$ and preserves the uniform probability, and $a$ times the row periods divided by $h$ lies in $J_0$. Explicitly, the expected sum over $\xi\in J_0$ of the indicator of the cross ball of size $CR$ is the volume of that ball divided by $\delta$, which is $O_K(R^2/D)$. For each row and each $\xi$, at most $O_K(1+R/h)$ values of $b$ satisfy the bound on the top diagonal entry, by the balanced lattice count again. Since there are $O_K(Rh)$ nonzero values of $a$, this gives the first term of \eqref{eq:X:4}, even without imposing invertibility.

Now let $a=0$. Then invertibility requires $\xi\ne0$. Since all minima of $J_0$ have size $\gg_K1$, the theorem of Barroero and Widmer gives $O_K(R^2)$ possibilities for $\xi$, and none when $R$ is below a threshold depending on $K$. The top diagonal entry is now $hb+\operatorname{tr}(s\bar\xi)$, with $\operatorname{tr}(s\bar\xi)=s\bar\xi+\bar s\xi\in K_\infty$. The trace functional in $s$, from $F_\infty$ to $K_\infty$, is surjective because $\xi$ is invertible in $F_\infty$, and by the ideal products it carries the row periods into a full sublattice of $h\mathfrak d_1$ of index $O_K(1)$; after enlarging $\mathfrak d_1$ by a fixed ideal of $K$, the induced map onto $K_\infty/h\mathfrak d_1$ is surjective. By translation invariance the top diagonal entry is uniform modulo $h\mathfrak d_1$, and the number of admissible $b$ has mean equal to the volume of the box of size $R$ divided by the covolume of $h\mathfrak d_1$, which is $O_K(R/h)$. This proves \eqref{eq:X:4}.
\end{proof}

The next lemma couples this count with a short vector in a twist of $V$; in Section~\ref{sec:X:dyad} the twist is the module of crosses, and the short vector is the cross of $Y$.

\begin{lemma}\label{res:X:lemma:3}
 Let $V$ be a column module of height one with the binary law of Lemma~\ref{res:X:lemma:2}. Fix a fractional ideal $\mathfrak a$ of $F$ and an invertible scalar $\alpha\in F_\infty$, and let $\mathcal C=\alpha\mathfrak a V$ in the same column frame. For $y>0$ put $K_c=\operatorname{covol}\mathcal C$ and $h_0=y^2\delta/\sqrt{K_c}$. Then for every fixed $C>0$,

\begin{equation}
\mathbb E\left[\mathbf1_{\lambda_1(\mathcal C)\le Cy}\,n_V(R)\right]
\ll_{K,C} \frac{y^4}{K_c}\left(\frac{R^4+R^3h_0}{D}
+\log^2(2w)\frac{R^3}{h_0}\right).\label{eq:X:5}
\end{equation}
\end{lemma}

\begin{proof} The proof has three steps. We bound the indicator by a count of marked short vectors of bounded content, compute the height in $V$ of the marked line, and integrate the bound of Lemma~\ref{res:X:lemma:2} against the density of marks.

We first show that a shortest nonzero vector $f\in\mathcal C$ has content $I$ with $\mathrm NI\ll_K\delta$. The saturated line of $f$ has covolume $\delta p(f)/\mathrm NI$ in its real span, of dimension $2\nK$. By Minkowski's theorem in this span, the size of a shortest vector in that line is $\ll_K$ this covolume. That shortest size is $|f|$, and $p(f)\le|f|^2$, which proves the claim. Hence the indicator in \eqref{eq:X:5} is at most the number of nonzero $f\in\mathcal C$ of size at most $Cy$ with $\mathrm NI\le C_1\delta$, for a sufficiently large constant $C_1$ depending on $K$. We may moreover replace $f$ by any $\mathcal O_F^\times$-multiple with the same line; we count, for each such line, one generator chosen as in Lemma~\ref{res:X:lemma:2}, which changes its size by a factor $O_K(1)$ at most after adjusting the units of $K$, and we enlarge $C$ accordingly. The vector $f$ is a shortest vector of the whole cross module, chosen only to cover the event; it need not be the cross supplied by $Y$. No shortestness condition enters the unfolded integral, and no range of contents is omitted from the event.

Next we compare heights in $\mathcal C$ and in $V$. Twisting by $\mathfrak a$ does not change the determinant-one automorphism group, since a principal factor cancels locally at each finite place, and scalar multiplication commutes with the real group. More precisely, multiplication by $\alpha\mathfrak a$ multiplies the height of every saturated line by $q=|\Nm_{F_\infty}\alpha|\,\mathrm N\mathfrak a$ and the binary height by $q^2$; here $\Nm_{F_\infty}\alpha=\prod_{w\mid\infty}\|\alpha_w\|^{[F_w:\mathbb R]}$. Saturation commutes with the twist, by the same local cancellation. Thus $K_c=\delta^2 q^2$, and the line in $V$ determined by a mark $f$ has height

\begin{equation}
h=\frac{\delta}{\sqrt{K_c}}\frac{p(f)}{\mathrm NI}\ll_{K,C} h_0.\label{eq:X:6}
\end{equation}

In an arithmetic splitting of $V$ along this line, the two line ideals for $\mathcal C$ are obtained by twisting both ideals by the same factor, so the row period $I_1 I_2^{-1}$ is unchanged. The stabilizer of the marked column fixes its whole $F$-line pointwise, and since the rank is two, its determinant-one action on the quotient is trivial. The remaining row is therefore the uniform row of Lemma~\ref{res:X:lemma:2}.

Finally we integrate. By \eqref{eq:Q1:6} before summing over contents, or by Lemma~\ref{res:U:lemma:1} rescaled to volume $K_c$, the density of marks of content $I$ is

\begin{equation*}
\frac{df}{K_c\zeta_F(2)(\mathrm NI)^2},
\end{equation*}

with this probability on the fiber. For the rescaling, note that a real scalar making the real covolume equal to $\delta^2$ multiplies Lebesgue measure by $\delta^2/K_c$. This disintegration applies to our joint nonnegative test, either by integrating over the stabilizer fiber or by first truncating the test and using monotone convergence. Integrating the first term of \eqref{eq:X:4} now costs $\ll_{K,C}(y^4/K_c)(R^4+R^3h_0)/D$, since the ball of size $Cy$ in the column space, of real dimension $4\nK$, has volume $O_K(y^4)$. For the other term we use

\begin{equation*}
\int_{|f|\le Cy}\frac{df}{p(f)}\ll_{K,C} y^2,\qquad
\sum_{\mathrm NI\le C_1\delta}(\mathrm NI)^{-1}\ll_K\log^2(2w).
\end{equation*}

The integral factors over the places $w$ of $F$: each component $f_w$ is confined to a ball of Euclidean radius $(Cy)^{1/\nK}$ in $F_w^2$, and $\int_{\|f_w\|\le\rho}\|f_w\|^{-[F_w:\mathbb R]}df_w\ll\rho^{[F_w:\mathbb R]}$, as one sees from $r\,dr/r$ in real dimension two and $r^3dr/r^2$ in real dimension four; the product is $\ll\rho^{2\nK}\asymp y^2$. For the sum, the number of integral ideals of $\mathcal O_F$ of absolute norm $N$ is at most the number of ordered pairs of integral ideals of $\OK$ with norms multiplying to $N$, as in the proof of Lemma~\ref{res:W:lemma:2}, so the sum is at most $(\sum_{\Nm\mathfrak b\le C_1\delta}\Nm\mathfrak b^{-1})^2\ll_K\log^2(2w)$. Hence integrating $1/h$ costs $\ll_{K,C}\log^2(2w)y^2/(\delta\sqrt{K_c})$, and \eqref{eq:X:5} follows.
\end{proof}

\subsection{Dyad fiber and outer row}\label{sec:X:dyad}

We now bound the probability of a single band of minima. We unfold along the line of the dyad $X$. The marked line contributes its intensity, the outer row makes the cross of $Y$ and the lift of Lemma~\ref{res:X:lemma:1} uniform, and Lemma~\ref{res:X:lemma:3} bounds the remaining joint expectation.

\begin{lemma}\label{res:X:lemma:4}
 Partition $B_{33}\cap\{\Xi>0\}$ into dyadic bands of the five minima: in a band each minimum lies in a half-open interval $[s,2s)$, and we use $x,y,z,u,v$ also for these lower endpoints. For a band $\mathcal B$ put

\begin{equation*}
R=C_2 u\sqrt{mDx},\qquad H_c=y^2\sqrt{mD/x}.
\end{equation*}

If $C_2$ is sufficiently large in terms of $K$, the unconditional probability of $\mathcal B$ satisfies

\begin{equation}
\Pr_P(\mathcal B)\ll_K (\log2w)^{c_K}\frac{x^2y^4}{D^2}\frac{m u^4}{Dx}
\left(\frac{R^4+R^3 H_c}{D}+\frac{R^3}{H_c}\right),\label{eq:X:7}
\end{equation}

with a constant $c_K$ depending only on $\nK$.
\end{lemma}

\begin{proof} The proof has four steps. We mark the saturated line of $X$ and bound its intensity. We then identify the module of crosses, show that the outer row makes the crosses of short lifts uniform, and finally compare the blocks with ordinary tensors so that Lemma~\ref{res:X:lemma:3} applies.

We work in the normalized column model of Section~\ref{sec:aux46}. There the embedded paired column module has covolume $\delta^3$ (transport by $g^{-1}$ and normalize its determinant norm by $a_P^{-1}$), and $N$ is $c_0$ times the raw dual tensor lattice, which has integral local diagonal entries, up to the fixed different of $K$, and off-diagonal ideal $\mathfrak j=\mathfrak D_{F}^{-1}\fb^{-1}$, where $\mathfrak D_F$ is the different of $F$ over $\mathbb Q$. Here $c_0^3=\delta/\ell\asymp_K m/D$. Inversion transports the given Haar probability to the column law of Section~\ref{sec:aux42}. We mark the saturated line of $X$, choosing its generator as in Lemma~\ref{res:X:lemma:2}; it has height $d_1\asymp_K x/c_0$, since by Section~\ref{sec:aux46} the primitive dual dyad has size comparable to $c_0 d_1$. By the upper bound for line intensities in Section~\ref{sec:aux56} (see also Lemma~\ref{res:U:lemma:1} for rank three), which includes the factor $h_FR_{F/K}\ll_K D(\log2w)^{c_K}$, the intensity of marked lines is

\begin{equation*}
\ll_K (\log2w)^{c_K}\delta^{-2}(x/c_0)^3\ll_K (\log2w)^{c_K}x^3/(mD).
\end{equation*}

This bound majorizes the generator sector by columns before any shortestness condition is imposed. For each column and content, the projected rank-two module $V_0$ has the determinant-fixed Haar law of height $1/d_1$, and the outer row is uniform modulo the integral homomorphisms from the quotient to the marked line. The sector constrains only the marked column, and all the bounds below are uniform in that column and in the class of the quotient module.

Next we identify the module of crosses. Choose an arithmetic splitting along the dyad line, with embedded line ideal $I_0$ and projection $V_0$ in orthogonal coordinates. We write the cross as the lower column $f$ of a tensor $\left(\begin{smallmatrix}a&f^*\\ f&B\end{smallmatrix}\right)$, where $*$ denotes conjugate transpose. When the complementary block $B$ vanishes, discarding $a$, the crosses form the module

\begin{equation}
\mathcal C=c_0\mathfrak j\bar I_0 V_0,\qquad K_c=\operatorname{covol}\mathcal C\asymp_K Dx/m.\label{eq:X:8}
\end{equation}

Indeed, the local split bases give this product, with the conjugate on the line, and changing the lift affects only the discarded diagonal entry; the covolume is computed in Section~\ref{sec:aux46}. The ideal $\mathfrak j$ is invariant under conjugation by its definition. In particular, $\mathcal C$ is a fixed scalar and ideal twist of the height-one module $V=d_1^{1/(4\nK)} V_0$, the real scalar acting identically at every place, as in Lemma~\ref{res:X:lemma:3}. The condition $\lambda_1(\mathcal C)\le Cy$ does not depend on the outer row.

We now bound the probability of a short lift. Fix $V_0$, and consider the projected blocks $B$ of $N$ that actually occur, are invertible, and have size at most $Cu$. These projections also do not depend on the outer row. For one such $B$, the crosses of all lifts of $B$, ignoring the diagonal entry, form a coset of $\mathcal C$, since two lifts differ by a tensor with zero block. The shear $\left(\begin{smallmatrix}1&s\\0&1\end{smallmatrix}\right)$ changes a representative by $B s^*$, and this map from row space to cross space is surjective because $B$ is invertible in $F_\infty$. The integral row periods are module automorphisms, so they preserve the tensor lattice and fix $B$; hence their images lie in $\mathcal C$. By translation invariance of the pushed-forward probability on the torus, the cross coset is therefore uniform modulo $\mathcal C$. The mean number of representatives of size at most $Cu$ is the volume of the ball of size $Cu$ in the cross space, of real dimension $4\nK$, divided by $K_c$, which is $O_K(u^4/K_c)$. This bounds the probability that $B$ has such a lift, without counting repeated choices of the diagonal entry. Summing this bound over the blocks $B$ is legitimate even though their lift conditions need not be independent.

It remains to count the blocks, and only at this point do we enlarge the count. Dividing by $c_0$ and projecting locally gives raw tensors on $V_0$ in the dual chart. Multiplication by the balanced element $\mu_\fm$ of Section~\ref{sec:aux81} puts them in the ordinary tensor lattice: by the proof of Proposition~\ref{prop:aux46}, $\mathfrak f_K\fm\mathfrak j\subset\mathcal O_F$. Rescaling columns by $d_1^{1/(4\nK)}$ multiplies the sizes of tensors by $\sqrt{d_1}$. The resulting map is injective on blocks and preserves invertibility. Since

\begin{equation*}
\frac{m\sqrt{d_1}}{c_0}Cu\ll_K u\sqrt{mDx},
\end{equation*}

the number of blocks is at most $n_V(R)$ if $C_2$ is large enough in terms of $K$.

We now combine these steps. By Lemma~\ref{res:X:lemma:1}, every realization of the band supplies a dyad mark, a short cross, and an invertible block with a short lift. We drop all other conditions, including the smallness of the product of opposite minima and all shortestness conditions. For this joint event, the outer-row integral at a marked column is then at most

\begin{equation*}
\ll_K \frac{u^4}{K_c}\mathbf1_{\lambda_1(\mathcal C)\le Cy}\,n_V(R).
\end{equation*}

By \eqref{eq:X:8} we have $h_0\asymp_K H_c$, so \eqref{eq:X:5} bounds the expectation of this quantity over $V$. Multiplying by the intensity of marked lines gives \eqref{eq:X:7}, since $(x^3/(mD))(y^4/K_c)\asymp_K x^2y^4/D^2$. This upper bound does not require the marked cross and the binary tensors to be independent.
\end{proof}

\subsection{Full charge and normalized conclusion}\label{sec:X:conclusion}

To bound the contribution of a band to $\mathbb E_P[\Xi\mathbf1_{B_{33}}]$, we multiply its probability by the full charge $\Xi\ll L^{12}/(xyzuv)^3$ and use the inequalities \eqref{eq:X:3} to absorb the negative powers of the minima. Summing over bands and labels then proves Proposition~\ref{res:X:proposition:6}.

\begin{lemma}\label{res:X:lemma:5}
 Uniformly in $P$ and in the labels \eqref{eq:X:1}, every nonempty band $\mathcal B$ as in Lemma~\ref{res:X:lemma:4} satisfies

\begin{equation}
\mathbb E_P[\Xi\mathbf1_{\mathcal B}]
\ll_K (\log 2w)^{c_K}L^{12}\left(\frac{m^3}{D}
+m^{7/3}L^{2/3}D^{-1/3}T^{-1/6}T^{-1/60}\right).\label{eq:X:9}
\end{equation}
\end{lemma}

\begin{proof} The packing and covolume comparisons of Section~\ref{sec:aux56} (see also \eqref{eq:S:2}) give $\Xi\ll L^{12}/(xyzuv)^3$, since $j=4$ and $H\asymp_K\operatorname{covol}Q\asymp_K xyzuv$ by Lemma~\ref{lem:K-minima}. This bounds the number of distinct spaces, not only the indicator of a witness. We multiply \eqref{eq:X:7} by this charge. Before $R$ and $H_c$ are substituted, the common prefactor is $m y u/(D^3 x^2 z^3 v^3)$. After the common factor $O_K((\log2w)^{c_K}L^{12})$ is removed, the three terms, coming in order from $R^4/D$, $R^3 H_c/D$ and $R^3/H_c$, are bounded by constant multiples of

\begin{equation}
\frac{m^3 y u^5}{D^2 z^3 v^3},\qquad
\frac{m^3 y^3 u^4}{D^2 x z^3 v^3},\qquad
\frac{m^2 u^4}{D^2 y z^3 v^3}.\label{eq:X:10}
\end{equation}

The inequalities \eqref{eq:X:3} hold, up to constant factors, for the lower endpoints of the band. For the first term we use $z^{-3}\ll D$, $y\le1$ and $u^5/v^3\le1$. For the second we use $y^3/z^3\le1$ and $x^{-1}\ll_K Du^2$, which give $O_K(m^3 u^6/(Dv^3))\ll m^3/D$. For the third we use $z^{-3}\ll D$ and the last inequality in \eqref{eq:X:3}, and obtain

\begin{equation*}
\ll_K m^{7/3}L^{2/3}D^{-1/3}T^{-1/6}\frac{u^{4+2/3}}{v^3}
\le m^{7/3}L^{2/3}D^{-1/3}T^{-1/6}v^{5/3}.
\end{equation*}

Since $u\le v<T^{-1/100}$, this proves \eqref{eq:X:9}. In particular, the factor $v^{-3}$ is absorbed by powers of $u$ in the numerators, and no lower bound on $v$ is needed, unlike in the range deleted in Section~\ref{sec:aux71}.
\end{proof}

We now prove Proposition~\ref{res:X:proposition:6}.

\begin{proof} The assertion about $z$ follows from the first inequality of Lemma~\ref{res:X:lemma:1}. For \eqref{eq:X:2}, recall from Section~\ref{sec:aux56} that the minima lie in polynomial ranges on this middle domain, so there are $O(\log^5(2T))$ bands. Intersecting with $\{\Xi>0\}$ loses none of the integral. The bounds of Lemma~\ref{res:X:lemma:5} are uniform before the supremum over $P$ is taken; equivalently, the supremum of the sum over bands is at most the sum of the suprema over bands.

It remains to sum over the labels. For fixed $U$ and $\fm$ put $Y_0=C_0T^2/U^2$. Dropping the arithmetic restrictions, and using that the number of integral ideals of $K$ of norm at most $Y$ is $O_K(Y)$, we have $\sum_{\Nm\fl\le Y_0/m}(m\ell)^4\ll_K Y_0^5/m$. Summing over the $O_K(1)$ square classes with a given ideal part, over the $O_K(U)$ ideals $\fr$ with $\Nm\fr\le U$, over the ideals $\fm$ with $m\le T^\theta$ and over dyadic $U$ therefore costs $O_K(T^{10}\log(2T))$ in total, since $\sum_U U^{-9}\ll1$. Finally we use $D\ge T^{1-\theta/2}$, $m\le T^\theta$ and $L=T^{2\theta}$. Altogether we obtain the unconditional inequality

\begin{equation*}
0\le T^{-10}\sum_{\eqref{eq:X:1}} w^4\sup_P\mathbb E_P[\Xi\mathbf1_{B_{33}}]
\ll_K (\log 2T)^{c_K+6}\left(T^{-1+(55/2)\theta}
+T^{-31/60+(167/6)\theta}\right)\ll_K T^{-1/2},
\end{equation*}

where the last step uses $\theta<1/24000$. This follows from the choice of the parameters: $\theta<b/200=\eta/2400$ and $\eta<1/10$. Indeed $-31/60+(167/6)\theta<-1/2-1/4000$ for such $\theta$, which leaves room for the logarithms. This power saving concerns the event $B_{33}$ alone. The other configurations of first pairs are treated in Sections~\ref{sec:aux80} and~\ref{sec:aux81}, and the argument uses neither additivity of suprema over modules nor any estimate for the mass already deleted in Section~\ref{sec:aux71}.
\end{proof}

\section{Proof of the upper bound}\label{sec:upper}

By Lemma~\ref{res:main:lemma:2}, the upper bound in Theorem~\ref{thm:main} follows once the remainder $\mathcal R_*$ is shown to be $o(N_X)$, and for this it suffices to prove that the space sum $\mathfrak S_*$ saves a fixed power of $T$ that is not lost to the factor $T^{C_9(\tau+\alpha)}$. We argue in three steps. Lemma~\ref{res:main:lemma:3} covers the event $E_*$, on the locus where $\Xi>0$, by four events, according to the configuration of the first two $K$-minima of the annihilator $Q$: an exceptional event $G$, regular first pairs, first pairs of fixed support, and first pairs with zero complementary block. Lemma~\ref{res:main:lemma:4} collects the estimates for these four events from Sections~\ref{sec:aux71}, \ref{sec:aux80}, \ref{sec:aux81} and~\ref{sec:aux82}, and obtains a saving $T^{-\delta_*}$ with $\delta_*>0$ depending only on $\eta$ and $\nK$. Lemma~\ref{res:main:lemma:5} fixes all the parameters, in an order that makes the saving exceed every loss, and completes the proof.

Throughout this section all lattices are $\OK$-lattices in real spaces with the Euclidean norms of Section~\ref{sec:Kprelim}, and successive minima are the $K$-minima of Lemma~\ref{lem:K-minima}: the $i$th minimum of an $\OK$-lattice is the least radius of a closed ball about the origin containing $i$ vectors of the lattice that are linearly independent over $K$. By Lemma~\ref{lem:K-minima}, the $i$th $K$-minimum is comparable, with constants depending only on $K$ and the rank, to each of the $\nK$ consecutive $\mathbb Z$-minima of index $(i-1)\nK+1,\dots,i\nK$; we use this only through the estimates of the sections cited below.

We first fix the terminology for first pairs and define the cover.

\begin{lemma}\label{res:main:lemma:3}
Assume \eqref{eq:main:2}, \eqref{eq:main:6} and the paired law, metric and tests of \eqref{eq:main:7}--\eqref{eq:main:8}. On $E_*$, write $x,y,z$ for the first three $K$-minima of the $\OK$-lattice $Q$, and, only when $Q$ has rank $n=5$ over $\OK$, write $v=\lambda_5(Q)$ for its fifth $K$-minimum. A first pair is a pair of vectors $X_1,Y_1\in Q$, linearly independent over $K$, of lengths $x,y$ respectively. It has type $Z$ if $X_1$ has rank one and $Y_1$ has zero complementary binary block off the line of $X_1$, that is, the image of the tensor $Y_1$ under projection to the quotient by that line is zero. It has common support if both images lie in a single transported $F$-plane. Let $G$ be the union of the following three events:

\begin{enumerate}[leftmargin=*]
\item $\lambda_1(M)\lambda_1(N)\ge T^{-100\eta}$;
\item some first pair has $\det(sX_1+tY_1)\equiv0$ without common support;
\item some first pair has type $Z$ and either $n\le4$ or $n=5,\ v\ge T^{-1/100}$.

\end{enumerate}
Let $c,c'$ be the fixed positive constants in the lower bounds for $z$ and $xy$ in Section~\ref{sec:aux71}. Define the following subsets of $E_*\setminus G$:

\begin{itemize}[leftmargin=*]
\item $B_R$: $z\ge cD^{-1/3}$ and some first pair has $\det(sX_1+tY_1)\not\equiv0$.
\item $B_F$: $z\ge cD^{-1/3}$ and some first pair has common support and satisfies $xy\ge c'T^{1/2}/(mDL^2)$.
\item $B_Z$: $n=5$, $v<T^{-1/100}$ and some first pair has type $Z$.

\end{itemize}
Here $m$, $D$ and $L$ are the label quantities of \eqref{eq:main:2} and~\eqref{eq:main:6}. Then, pointwise,

\begin{equation}
\Xi\mathbf1_{E_*}\le\Xi\big(\mathbf1_{E_*\cap G}+\mathbf1_{B_R}
                                         +\mathbf1_{B_F}+\mathbf1_{B_Z}\big).\label{eq:main:10}
\end{equation}
\end{lemma}

\begin{proof}
It suffices to consider the locus $\Xi>0$. On $E_*$ we have $3\le n\le5$, and the three $K$-minima exist since $Q$ is an $\OK$-lattice of rank $n$. We first show that a first pair exists. Choose any vector $X_1\in Q$ of length $x$. The vectors of $Q$ in the closed ball of radius $y$ span a $K$-subspace of dimension at least two, so the ball contains a vector outside the $K$-line of $X_1$. By the definition of the second $K$-minimum, such a vector has length $y$; this holds also when $x=y$. Moreover, on this witness locus Lemma~\ref{res:S:lemma:3} gives $z\ge cD^{-1/3}$, uniformly over labels and modules.

Now suppose the point lies outside $G$, and consider the chosen pair. If its determinant $\det(sX_1+tY_1)$ is a nonzero binary cubic form, the point lies in $B_R$, whether its roots are simple, double or triple, and whether or not a specified coefficient vanishes. Otherwise the determinant vanishes identically, and since the point is not in the second event of $G$, the pair has common support. If this pair is not of type $Z$, then \eqref{eq:S:5} of Lemma~\ref{res:S:lemma:4}, applied with the positive witness, gives $xy\ge c'T^{1/2}/(mDL^2)$, so the point lies in $B_F$. If the pair is of type $Z$, then, since the point is not in the third event of $G$, we have $n=5$, $j=4$ and $v<T^{-1/100}$, so the point lies in $B_Z$.

We add some remarks on boundary cases and ties. Here $v$ is the fifth $K$-minimum of the annihilator $Q$; we have not identified any minimum of $Q$ with a minimum of $N$. In the type $Z$ configuration, equality at the fifth cutoff belongs to $G$, as does equality at the cutoff for the full opposite product. In a tie, the second event of $G$ excludes even a different moving first pair, while the remaining events require only the existence of a suitable first pair, not its uniqueness. The floor and product estimates concern the same lattice and the original test $\Xi>0$; no witness has been replaced. This proves \eqref{eq:main:10}.
\end{proof}

We now estimate the space sum over each of the four events of the cover. For $B'$ one of these events, $\mathfrak S(B')$ denotes the space sum \eqref{eq:main:8} with $E_*$ replaced by $B'$. The sections cited below each prove a power saving for one event; we write $b_0$, $\delta_R$, $\delta_F$ and $\delta_Z$ for these savings. Each of them is a positive constant that depends only on $\eta$ and on $\nK$, and none depends on $\tau$ or $\alpha$. When $K=\mathbb Q$ one may take $b_0=\eta/12$, $\delta_R=\eta/250$, $\delta_F=\eta/2$ and $\delta_Z=1/2$.

\begin{lemma}\label{res:main:lemma:4}
Under \eqref{eq:main:2}, with any fixed $C_0$ in \eqref{eq:main:6},

\begin{equation}
\mathfrak S_*\ll T^{10-\delta_*},\qquad \delta_*=\min\{b_0,\delta_R,\delta_F,\delta_Z\}.\label{eq:main:11}
\end{equation}

This saving is fixed before $\tau$ and $\alpha$ are chosen.
\end{lemma}

\begin{proof}
By \eqref{eq:main:10}, it suffices to bound $\mathfrak S(B')$ for the four events of the cover. The table lists the estimates; each is a bound for the full expression \eqref{eq:main:8}, after the label sum and the module supremum.

\begin{center}
\small
\begin{tabular}{@{}p{.19\linewidth}p{.45\linewidth}p{.24\linewidth}@{}}
\hline
Event $B'$ & Source of the estimate & Bound for $T^{-10}\mathfrak S(B')$ \\
\hline
$E_*\cap G$ & Section~\ref{sec:aux71}, all three events in $G$ & $O(T^{-b_0})$ \\
$B_R$ & Section~\ref{sec:aux80} & $O(T^{-\delta_R})$ \\
$B_F$ & Section~\ref{sec:aux81} & $O(T^{-\delta_F})$ \\
$B_Z$ & Section~\ref{sec:aux82} & $O(T^{-\delta_Z})$ \\
\hline
\end{tabular}
\end{center}

The four cited results apply here because they use the same setting: the labels \eqref{eq:main:6} with \eqref{eq:main:2}, the same quantity $D$, the same normalizing scalar $\nu_P$, all archimedean types of the quadratic algebra $F$ (Section~\ref{sec:Kprelim}), the unconditional paired probability on $\mathrm{SL}(P)\backslash\mathrm{SL}_3(\Finf)$, transported rational structures, the $K$-span $W$ of the lattice points in the closed ball of radius $T^{2\theta}$, and $Q=N\cap W^{\perp_{\rm tr}}$. The quantities $A,H,b$ in their minima conditions are $A_*,H_0,b_0$, not the curve parameters or a product of clipped minima. The extra indicator of $\mathcal D$ in Section~\ref{sec:aux71} is automatic. Each of the results counts distinct $K$-subspaces, with the three tests applied in one triple up to the size bound $T^{1/2}$ of the zero test.

Some rows need a further comment. From Section~\ref{sec:aux80} we use only the final regular-pair estimate, which has $\Xi$ in the integrand; in particular, any contradiction from short zeros in that estimate takes place on $\Xi>0$ and does not follow from regularity alone. The lower bounds in the definitions of $B_R$ and $B_F$ use exactly the constants of Section~\ref{sec:aux71}, and Section~\ref{sec:aux81} does not require type $Z$ to be excluded when its product bound holds. For Section~\ref{sec:aux82}, the event $B_Z$ has the required hypotheses: the strict bound on the full product, no moving first pair, $j=4$, and the strict bound on the fifth minimum. Conversely, these restrictions, together with \eqref{eq:main:7}, the depth bounds and the presence of a type $Z$ pair, exclude all of $G$; no extra floor is needed in that row. All four rows are weighted bounds for the original count of distinct subspaces, and none of them replaces the annihilator by the full dual lattice.

It remains to integrate \eqref{eq:main:10}. All events in the cover are measurable. With a marked integral basis of a free $\OK$-submodule of finite index in a local quotient chart, each proposed vector, pair or independent triple comes from a countable list; the norm comparisons are Borel; and the exclusion of nonzero integral zeros and of $K$-rational flexes can be written as countable tests on the polynomial. Distinct subspaces may be indexed by their $K$-spans in the marked lattice. At each fixed label and module $P$, we integrate \eqref{eq:main:10}. With $\mathcal B=\{E_*\cap G,B_R,B_F,B_Z\}$, this gives

\begin{equation*}
\sup_P\mathbb E_P[\Xi\mathbf1_{E_*}]
 \le\sup_P\sum_{B'\in\mathcal B}\mathbb E_P[\Xi\mathbf1_{B'}]
 \le\sum_{B'\in\mathcal B}\sup_P\mathbb E_P[\Xi\mathbf1_{B'}].
\end{equation*}

All the tests are nonnegative, and at fixed $T$ the lower bound on the depth also gives a uniform packing bound for the number of lattice points in the ball on $\mathcal D$. Multiplying by $w^4$ and summing over the labels \eqref{eq:main:6}, we obtain from the table

\begin{equation*}
0\le T^{-10}\mathfrak S_*\le\sum_{B'\in\mathcal B}T^{-10}\mathfrak S(B')
 \ll T^{-b_0}+T^{-\delta_R}+T^{-\delta_F}+T^{-\delta_Z}\ll T^{-\delta_*}.
\end{equation*}

This step uses only the subadditivity of the supremum over modules; it does not split a single maximizing module additively. No further label multiplicity arises. Finally, the events place no condition on the arithmetic flag in \eqref{eq:main:5}: neither the good nor the failing flag is required.
\end{proof}

It remains to choose the parameters. Their order is essential: the saving $\delta_*$ of Lemma~\ref{res:main:lemma:4} is fixed before $\tau$ and $\alpha$, whereas the loss $T^{C_9(\tau+\alpha)}$ of Lemma~\ref{res:main:lemma:2} can be made as small as needed by choosing $\tau$ and $\alpha$ last.

\begin{lemma}\label{res:main:lemma:5}
However small a slack in the thick coefficient is prescribed, there are fixed admissible choices of the parameters for which $\mathcal R_*=o(N_X)$. Consequently, the upper bound in Theorem~\ref{thm:main} holds.
\end{lemma}

\begin{proof}
Let a slack $d>0$ be given. We choose the parameters in three stages, and then compare the losses with the savings.

First we fix the parameters that control the main term. Choose $\epsilon$ small and $z_0$ as above; then choose $R_0$ and the fixed bump of Section~\ref{sec:aux57}; then choose $Y$ large and the fixed small-prime precision as in Section~\ref{sec:aux65}, so that the upper error $O(\epsilon)+O_h(Y^{-1})$ in \eqref{eq:main:9} is $<d$.

Second, we fix the parameters that define the thin range. Take $\eta,\gamma$ small for Section~\ref{sec:aux65} and \eqref{eq:main:2}: if $d_1,\kappa>0$ are the thick comparison constants of Section~\ref{sec:aux65}, we require $(9d_1+27)\eta,d_1\gamma<\kappa/4$. Now fix $b_0,\theta$ by \eqref{eq:main:2}, the constant $C_0$ from the label inclusion, and the saving $\delta_*$ of \eqref{eq:main:11}. The later choices do not shrink this saving.

Third, choose $\tau$ sufficiently small, and then $\alpha$ sufficiently small, for Section~\ref{sec:aux65}; in particular $\alpha\le1/2000$, $\beta=\alpha/20$, and $6\beta<\lambda\tau/8$, where $\lambda$ is the positive precision exponent of Lemma~\ref{res:R:lemma:2}. We also require the support and label inequalities in the proof of Lemma~\ref{res:main:lemma:2}; that all the $O(\tau+\alpha)$ exponent losses in the summed thick smoothing and comparison errors of Section~\ref{sec:aux65} total less than $\min(\gamma,\kappa)/2$; and that

\begin{equation}
C_9(\tau+\alpha)<\tfrac12\min\{a_0\eta,b_0/8,\delta_*\},\label{eq:main:12}
\end{equation}

where $a_0>0$ is the saving constant of Section~\ref{sec:aux47} used in Section~\ref{sec:aux65}. These requirements can be met: the upper bounds on $\tau+\alpha$ have fixed positive right sides, which depend on $K$ only through $\nK$ and the constants of the cited sections, and the further requirements on the relative smallness of $\alpha$ can be met after $\tau$ is fixed. From now on all parameters stay fixed as $T$ grows.

We now compare the losses with the savings. Before the common loss in \eqref{eq:main:12}, the normalized thin budgets are $O(T^{-a_0\eta}\log(2T))$ outside $\mathcal D$, by Section~\ref{sec:aux47} as used in Section~\ref{sec:aux65}; $O(T^{-b_0/8})$ on $\mathcal D\setminus E_*$, by Section~\ref{sec:aux56}; and $O(T^{-\delta_*})$ on $E_*$, by Lemma~\ref{res:main:lemma:4}. The first of these uses the bound
\begin{equation*}
\sum_{\eqref{eq:main:6}}w^4\ll T^{10}\log(2T).
\end{equation*}
To prove it, recall that a label consists of coprime squarefree integral ideals $\fm,\fl$ with $\fm$ coprime to $\fr$, an integral ideal $\fr$, a dyadic $U$, and a square class with ideal part $\fk=\fm\fl$, and that $w=\Nm\fk=m\ell$ with $m=\Nm\fm$ and $\ell=\Nm\fl$. The square classes with a given ideal part form a torsor under the finite group $\mathcal S_K$ of Lemma~\ref{lem:K-quadratic}, so they contribute a factor at most $\#\mathcal S_K=2^{r_1+r_2}\#\Cl(K)[2]$. At fixed $\fm,U$ the condition $w\le C_0T^2/U^2$ gives $\ell\le C_0T^2/(mU^2)$, and by Lemma~\ref{lem:K-ideals} the number of integral ideals of norm at most $x$ is $O_K(x+1)$; partial summation gives
\begin{equation*}
\sum_{\ell\le C_0T^2/(mU^2)}m^4\ell^4\ll_K\frac{T^{10}}{mU^{10}},
\end{equation*}
where the sum runs over squarefree integral ideals $\fl$ with $\Nm\fl\le C_0T^2/(mU^2)$ and is empty unless this bound is at least one. There are $O_K(U)$ ideals $\fr$ with $\Nm\fr\le U$, and $\sum_{\Nm\fm\le T^\theta}1/\Nm\fm\ll_K\log(2T)$. Summing over $\fr$, over $\fm$, over the square classes and over dyadic $U\ge1$ gives the bound. The first two budgets were already paid in \eqref{eq:main:9}. The last one, with no change of metric and no further loss, gives, by Lemma~\ref{res:main:lemma:1} in the form $N_X=c_KT^{10}+O_K(T^{10-\delta_K})$,

\begin{equation*}
0\le\frac{\mathcal R_*}{N_X}\ll
 \frac{T^{C_9(\tau+\alpha)}T^{10-\delta_*}}{c_KT^{10}+O_K(T^{10-\delta_K})}
 \ll T^{-\delta_*/2}.
\end{equation*}

Inserting this into \eqref{eq:main:9}, we obtain the unconditional inequality

\begin{equation*}
\frac{M_X}{N_X}\le12+O(\epsilon)+O_h(Y^{-1})+O_{\rm fixed}(T^{-\delta_*/2})+o_{\rm fixed}(1).
\end{equation*}

Taking the limsup in the height first gives a bound of at most $12+d$, and $d$ can be taken arbitrarily small. By Lemma~\ref{res:main:lemma:1}, this also gives $\limsup P_X/N_X\le6$, equivalently the leading upper coefficient $6c_K$ at scale $T^{10}$. The arithmetic failure mass was estimated on the thick region with its original weights, so no bound of it by a density times a pointwise growing bound is involved. All these limits are taken in the full height box. This proves the upper bound.
\end{proof}

\section{The lower bound}\label{sec:lower}

In this section we prove
\[
                 \liminf_{X\to\infty}P_X/N_X\ge 6.
\]
Combined with the upper bound of Section~\ref{sec:upper}, this completes the proof of Theorem~\ref{thm:main}. The lower bound uses only a compact part of each archimedean quotient in the frame comparison, so its main difficulty is arithmetic. Local tests can be imposed at only finitely many primes of $K$. The resulting count includes rational orbits with no solubility condition at the remaining primes, and it counts each of them once for every integral model it has there. We therefore begin by estimating this multiplicity.

The argument has six steps, one for each subsection. In Section~\ref{sec:lower:lattices} we bound the number of integral models above a minimal equation over a local field, by running the minimisation algorithm of Cremona, Fisher and Stoll in reverse. In Section~\ref{sec:lower:unrestricted} we replace the local tests at primes $\fp$ with $\Nm\fp>Y$ by the full coefficient lattices, and show that these unrestricted tests agree with the true local weights except where $\fp^2\mid\Delta$ or $\fp\mid(a,\Delta)$. Section~\ref{sec:lower:tail} shows that the terms with such a prime of norm greater than $T^\xi$ contribute $o(T^{10})$. Section~\ref{sec:lower:radial} constructs an archimedean lower test whose radial periodization is at most one and tends to one; over $K$ this requires a uniform count of the $K$-lines of an $\OK$-lattice of rank two by covolume, which we prove in Lemma~\ref{lem:k-lines}. Section~\ref{sec:lower:marks} imposes nontriviality of both marks by local tests at finitely many primes, and approximates all finite tests from below by tests of fixed congruence level. Finally, Section~\ref{sec:lower:main} applies the equidistribution of periods to obtain the main term $6N_X$, subtracts the terms with a bad prime of norm in $(Y,T^\xi]$, and bounds what remains by $P_X$.

Throughout this section $\Delta=-4A^3-27B^2$ and $X=T^{12}$. The integral objects counted below live in finitely many fixed lattices: the curves in the sets of $\fg$-minimal pairs of Section~\ref{sec:family}, the quartics in the lattices $V_\beta$ of \cite[\S3]{BSW2}, and the nets in the lattices attached to projective modules in Section~\ref{sec:nets}. Each of these lattices differs from the standard one only at finitely many fixed primes: those dividing the representatives $\fg$ of $\Cl(K)$, the representatives $\beta$ of the class set of $\mathrm{PGL}_2$ over $\OK$, and the fixed ideals of Lemma~\ref{lem:K-balanced}. We always take $Y$ so large that every such prime, every prime above $6$, and every prime at which a fixed test of Section~\ref{sec:aux57} is imposed has norm at most $Y$. Then at every prime $\fp$ with $\Nm\fp>Y$ all the lattices are the standard ones over $\mathcal O_\fp$, the residue characteristic of $\fp$ exceeds three, and the minimal discriminant ideal satisfies $v_\fp(\mathfrak D_E)=v_\fp(\Delta)$ on $\fg$-minimal pairs. For $x\in\Kinf$ we write $\|x\|_\infty$ and $\Nm(x)$ as in Section~\ref{sec:Kprelim}.

\subsection{Counting lattices above a minimal equation}\label{sec:lower:lattices}

The local tests at the primes $\fp$ with $\Nm\fp>Y$ will count each rational orbit with all of its integral models at $\fp$. In this subsection we bound the number of such models, uniformly in the level of the equation. The statement is purely local, and we prove it over an arbitrary local field, since we apply it over the completions $K_\fp$, over the completions of the quadratic algebra $F$, and over ramified quadratic extensions of $K_\fp$. The bound is used in Lemma~\ref{lem:raw}, through its uniqueness statement at level zero, and in the proof of Lemma~\ref{lem:big}.

Let $\Omega$ be a local field of characteristic zero with ring of integers $\mathcal O_\Omega$, uniformizer $\pi$, residue field of cardinality $q$, and residue characteristic greater than three. Fix a smooth ternary cubic or a nonsingular binary quartic $\Phi$ over $\Omega$. When we change its variable lattice by $g\in\mathrm{GL}_3(\Omega)$ or $g\in\mathrm{GL}_2(\Omega)$, we use
\[
             \Phi[g]=(\det g)^{-b}\Phi(g\mathbf x),
       \qquad b=1\ \text{or}\ 2
\]
for ternary cubics and binary quartics respectively. Up to $\mathcal O_\Omega$-equivalence, $\Phi[g]$ depends only on the homothety class of the new lattice $g\mathcal O_\Omega^3$ or $g\mathcal O_\Omega^2$. The level of an integral equation is the difference between its discriminant valuation and the minimal discriminant valuation of its Jacobian, divided by twelve \cite[Lemma~3.2]{CFSmin}. Scaling an equation by $\pi^b$ raises its level by one. Write $N_k$ for the number of lattice classes that give integral equations of level $k$ in this fixed system, allowing the indicated scalar rescaling to level $k$. Write $\nu$ for the minimal discriminant valuation of the Jacobian. The next lemma bounds $N_k$.

\begin{lemma}\label{lem:reverse}
There is an absolute constant $C$ such that the bounds for ternary cubics and binary quartics are respectively
\[
 N_k\le C^{k+1}(1+\nu)^3 q^{2k},\qquad
 N_k\le C^{k+1}(1+\nu)^3 q^k.
\]
At level zero with $\nu\le1$ there is at most one lattice.
\end{lemma}

\begin{proof}
We use the minimisation theorems of Cremona, Fisher and Stoll \cite[Theorems~3.5, 4.2, 4.3 and \S5]{CFSmin}, which are stated over any field with a normalised discrete valuation and perfect residue field \cite[\S3.1]{CFSmin}; in particular they apply over $\Omega$. The proof has three steps. First we bound the number of lattices at the lowest level, which is level zero if the curve has a point over the maximal unramified extension of $\Omega$ and level one otherwise \cite[Theorem~3.5]{CFSmin}. We then run the minimisation algorithm backwards from a form divisible by a power of $\pi$, first for binary quartics and then for ternary cubics. For cubics, one class of equations admits more reverse neighbours than the others, and we count it separately.

Suppose first that the level is zero. Then the curve acquires a point over a finite unramified extension of $\Omega$, and distinct lattices remain distinct over that extension by elementary divisors. Over that field, Sadek's classification \cite[Theorem~4.2 and Corollary~4.3]{SadekCount}, which is stated over a perfect Henselian discretely valued field, bounds the number of lattices by the number of choices of components, with multiplicities summing to the degree, on the minimal regular model. There are $O(1+\nu)$ components, and only one choice for good reduction or reduction of type $I_1$. In this count we keep the identification of the generic fibre. This is legitimate because two variable lattices that yield isomorphic identified models are related by a projective integral change of coordinates inducing the prescribed identification of generic fibres. For a double cover, use the induced change on the base line, or complete the square in the integral equation. The generic projective change is unique, since the image spans the plane in degree three and fills the line in degree two. We use only these local results of Sadek; his global count assumes class number one and is not needed.

If the curve has no point over the maximal unramified extension, the minimal level is one \cite[Theorem~3.5(ii)]{CFSmin}, and we may start from a critical equation \cite[Definition~5.1]{CFSmin}. For a critical cubic, the value on a primitive column has valuation $0,1,2$ according as the first unit coordinate is the first, second or third of the coordinates of \cite[Definition~5.1]{CFSmin}. Normalize a change of lattice to be integral with a primitive column. Its determinant valuation is then at most two. At valuation one, its reduction must have image in the last two coordinates, so the new lattice is their inverse image. At valuation two, its reduction has image in the last coordinate, and again the new lattice is the inverse image. For a critical quartic, after completing the square, the corresponding valuations are $1,3$. Hence the determinant valuation is at most one, and at valuation one the image is the last coordinate. This proves the bounds at the lowest level in both cases.

We now pass to higher levels, beginning with binary quartics. Above the minimum, the binary algorithm of \cite[Theorem~4.2]{CFSmin} reaches a form divisible by $\pi^2$ in at most two steps. We stop the forward algorithm at the first divisible form and count the ways of reversing it. Starting from $\pi^2 \Phi_0$ with $\Phi_0$ at level $k-1$, the first neighbour has at most $q+1$ choices. At each subsequent form of content valuation zero or one, the direction must be a root of its primitive reduction, which leaves at most four choices. The binary bound follows by induction.

For ternary cubics, the forward algorithm of \cite[Theorem~4.3]{CFSmin} reaches a form divisible by $\pi$ in at most four steps. Each step is determined by the singular locus of the reduction, which is a point or a line. One class of equations needs separate treatment. Say that a primitive equation is in $\mathcal L$ if its reduction has a double line and its restriction to a lift of that line vanishes modulo $\pi^2$. By Taylor expansion, this condition does not depend on the lift. From an equation in $\mathcal L$, the forward step scales the transverse coordinate by $\pi$ and divides by $\pi$, which gives a form divisible by $\pi$.

From any primitive equation $\Psi$, there are two possible kinds of reverse neighbour. In suitable coordinates they are
\[
 \pi^{-1}\Psi(x,y,\pi z),\qquad \pi^{-2}\Psi(x,\pi y,\pi z).
\]
A neighbour of the first kind requires a line component of the reduction, so there are at most three choices. A neighbour of the second kind requires a singular point of the reduction at which a lift has value zero modulo $\pi^2$, and each such point gives one lattice. There are boundedly many such points unless $\Psi\in\mathcal L$. Indeed, the singular locus of a reduced plane cubic is finite of bounded degree. For a nonreduced cubic the singular locus is a line, on which the restriction divided by $\pi$ gives a binary cubic modulo $\pi$. This binary cubic has at most three projective zeros unless it vanishes identically. Even in that exceptional case there are at most $q+1$ choices. Moreover, $\mathcal L$ can occur only at the first primitive step of a reversed path, since the forward step from an equation in $\mathcal L$ already gives an imprimitive equation.

It remains to count these exceptional first steps. Write $L_i$ for the number of equations in $\mathcal L$ at level $i$, taking counts below the minimum to be zero. Reversing from $\pi \Phi_0$ gives
\[
              \Psi=\Phi_0(x,y,\pi z)
   \quad\text{or}\quad \Psi=\pi^{-1}\Phi_0(x,\pi y,\pi z).
\]
The second possibility has $O(q)$ choices if $\Phi_0$ is primitive, by counting points of its reduction, and $O(q^2)$ choices otherwise. It is the inverse of the forward step at a line. Since the forward step takes a member of $\mathcal L$ to an imprimitive form,
\[
                    L_i\ll qN_{i-1}+q^2 N_{i-2}.
\]
The first possibility has $O(q^2)$ choices altogether. For it to give a primitive $\Psi$ in $\mathcal L$, the chosen line must meet the reduction of $\Phi_0$ in a multiple point $P$ with $\Phi_0(P)\equiv0\bmod\pi^2$ on a lift in the chosen line. This follows by restricting $\Psi$ to the double line of its binary reduction, which passes through $(0:0:1)$. A smooth $P$ determines its tangent, and there are $O(q)$ smooth points. At a singular $P$ the value condition does not depend on the lift. Unless $\Phi_0\in\mathcal L$, there are $O(1)$ eligible singular points, with $q+1$ lines through each. An imprimitive $\Phi_0$ gives no primitive first neighbour of this kind. Thus the number of exceptional first neighbours, summed over $\Phi_0$, is
\[
             O(q N_{k-1}+q^2 N_{k-2}+q^2 L_{k-1}).
\]
We pay the extra factor $O(q)$ only at these exceptional steps. Including the imprimitive endpoints, we obtain
\[
 N_k\ll q^2 N_{k-1}+q^4 N_{k-2}+q^5 N_{k-3},
\]
and the lemma follows by induction.
\end{proof}

\subsection{The unrestricted coefficient lattices}\label{sec:lower:unrestricted}

We now fix the local tests. At the primes $\fp$ with $\Nm\fp\le Y$ we keep the finite tests of Section~\ref{sec:aux57}. At the primes with $\Nm\fp>Y$ we use the full coefficient lattice, which imposes no solubility condition. Lemma~\ref{lem:raw} shows that these tests still produce integral equations with controlled denominators, and that they agree with the true local weights except where $\fp^2\mid\Delta$ or $\fp\mid(a,\Delta)$. The terms satisfying this condition are removed later: those at primes of norm greater than $T^\xi$ in Lemma~\ref{lem:big}, and those at primes of norm in $(Y,T^\xi]$ in Section~\ref{sec:lower:main}.

Fix a sufficiently large $Y$. At $\Nm\fp\le Y$ we retain the finite tests of Section~\ref{sec:aux57}, including $v_\fp(a)\le Y$. At $\Nm\fp>Y$ we allow only $v_\fp(a)=0,1$, and use the full lattice with the weight $1/\kappa_\fp$ of that section, with the substitution $D_\fp=1$ or $D_\fp=\operatorname{diag}(\pi_\fp^{-1},1,1)$ respectively, where $\pi_\fp$ is a uniformizer of $K_\fp$. The second substitution is made throughout the range $\fp\Vert a$, before $u$ is computed. We call these the unrestricted tests. Write $M'=M(D_\fp\mathbf x)$ in the local bases.

We first record the analogue over $K_\fp$ of a criterion of Bhargava and Shankar \cite[Proposition~3.18]{BS2}; we include its short proof.

\begin{lemma}\label{lem:k-quartic-good}
Let $\fp$ be a prime of $K$ of residue characteristic greater than two, and let $f$ be a binary quartic form over $\mathcal O_\fp$ with nonzero discriminant. If some $g\in\mathrm{PGL}_2(K_\fp)\setminus\mathrm{PGL}_2(\mathcal O_\fp)$ satisfies $g\cdot f\in V(\mathcal O_\fp)$, then $\fp^2\mid\Delta(f)$. In particular, if $\fp^2\nmid\Delta(f)$ then the local quartic multiplicity $m_{2,\fp}(f)$ equals one.
\end{lemma}

\begin{proof}
By the elementary divisor theorem over $\mathcal O_\fp$ we may write $g=k_1\operatorname{diag}(\pi_\fp^{t},1)k_2$ with $k_1,k_2\in\mathrm{PGL}_2(\mathcal O_\fp)$ and $t\ge1$, and replacing $f$ by $k_2\cdot f$ we may assume $g=\operatorname{diag}(\pi_\fp^t,1)$. For the action $(g\cdot f)(x,y)=(\det g)^{-2}f((x,y)g)$, the coefficients of $x^4,x^3y,\dots,y^4$ of $g\cdot f$ are those of $f$ multiplied by $\pi_\fp^{2t},\pi_\fp^{t},1,\pi_\fp^{-t},\pi_\fp^{-2t}$. Integrality of $g\cdot f$ therefore gives $\fp\mid d$ and $\fp^{2}\mid e$ for $f=ax^4+bx^3y+cx^2y^2+dxy^3+ey^4$. When $e=0$ we have $f=x\,g$ with $g=ax^3+bx^2y+cxy^2+dy^3$, and the discriminant of $f$ is the discriminant of $g$ times the square of the resultant of $x$ and $g$, which is $\pm d$; so $\Delta(f)\equiv d^2\Delta'(f)\pmod e$ for a polynomial $\Delta'$ with integral coefficients. Hence $\fp^2\mid\Delta(f)$.
\end{proof}

\begin{lemma}\label{lem:raw}
On the nonsingular section locus the unrestricted tests give integral $A,B$ at every prime of norm greater than $Y$. At such a prime $\fp$ there is a unique choice of $b$ modulo $4a\mathcal O_\fp$ giving the following inverse quartic:
\begin{enumerate}
\item If $\fp\nmid a$, all coefficients are integral at $\fp$.
\item If $\fp\Vert a$ and $v_\fp(u)=-1$, all coefficients are integral at $\fp$ and $\fp\nmid b$.
\item In the remaining case $\fp\Vert a$, one has $\fp\mid \Delta$, $\fp\mid b$, $c,d\in\mathcal O_\fp$ and $\pi_\fp e\in\mathcal O_\fp$.
\end{enumerate}
Outside
\begin{equation}
          \fp^2\mid \Delta \quad\text{or}\quad \fp\mid(a,\Delta)\label{eq:lower:L1}
\end{equation}
the unrestricted test agrees on its support with the full local weight, and both coverings are locally soluble at $\fp$.
\end{lemma}

\begin{proof}
The proof has four steps. We first show that $A,B$ are integral. We then show that the invariants $u,t$ of Lemma~\ref{res:R:lemma:1} are polynomials, which gives the first case and the bound $v_\fp(u)\ge-1$ when $\fp\Vert a$, and that $\fp\mid \Delta$ when $u$ is integral. Next we choose $b$ and verify the remaining two cases. Finally we compare the unrestricted test with the full local weight outside \eqref{eq:lower:L1}.

The three contraction cubics have the same Jacobian, with the same invariant differential up to sign. For the paired slot, write $v=\theta t$, where $\theta^2=k$ as in Section~\ref{sec:nets}. In the affine chart of the kernel column $(l,m,1)$, its equation is
\[
 l^2(m-u)+2vl-m^2-um-u^2-A=0.
\]
Here $m=x$ and $l=-(y+v)/(x-u)$, and the derivative in $l$ is $-2y$. The conjugate slot changes the sign of $v$. The determinant transformation of Section~\ref{sec:aux1} gives the same multiplier in all slots. At a prime $\fp$ of norm greater than $Y$ that ramifies in $F$, multiply each contraction of $M'$ by $\pi_\fp$ to restore the differential. The resulting cubics are integral, even in the paired slot. Indeed, let $\Theta$ be a uniformizer of $F\otimes_K K_\fp$ with $\Theta^2\in\pi_\fp\mathcal O_\fp^\times$. Then $\Theta M'$ is integral and reduces to a skew matrix of linear forms. Its first determinant therefore vanishes modulo $\Theta$, and so do the other two, since pairing a fixed column against itself gives zero. Thus the three determinants of $M'$ have valuation at least $-2$ in units of $\Theta$. The integrality of $A,B$ now follows from the integral invariants of ternary cubics, which have coefficients integral away from $2$ and $3$. At unramified primes the calculation uses the integral entries directly.

We next prove integrality of the remaining parameters. Over the split algebra, the rational invariants $u,t$ of Lemma~\ref{res:R:lemma:1} are polynomials. To see this, note that a reduced denominator is invariant and that its restriction to the section is nonzero. If this restriction were nonconstant, a divisor of its zeros times the group would map into the common zeros of numerator and denominator. By Section~\ref{sec:aux40}, the map from the section times the group has everywhere nonzero Jacobian, so this image would have dimension $26$, which is impossible by coprimality. A constant restriction gives a constant invariant by dominance. Under a change of determinant product $s$, the two polynomials scale by $s^2,s^3$, by the scaling of the section, and they have degrees six and nine. Their coefficients are fixed elements of $K$, and we enlarge $Y$ past the norms of the primes dividing their denominators. At $\fp\nmid a$ the inverse formulas now give the first case of the lemma. At $\fp\Vert a$, the multiplier from $M$ to $\Theta M'$ is $\Theta^3/\pi_\fp$, which has valuation $1/2$ with respect to $v_\fp$. Hence $v_\fp(u)\ge-1$.

The polynomial $u$, evaluated on the standard alternating tensor, is a nonzero element of $K$, hence a unit at every prime of norm greater than $Y$ once $Y$ is large. To see that it is nonzero, fix any prime $\fp$ of norm greater than $Y$ and apply the soluble local construction of Section~\ref{sec:aux1} over $K_\fp$ to the ramified data
\[
                    a=\pi_\fp,\qquad u=\pi_\fp^{-1},\qquad t=\pi_\fp^{-2},\qquad A=\pi_\fp,\qquad B=-1,
\]
which satisfy $at^2=u^3+Au+B$. Then $u(\Theta M')$ is a unit, in particular nonzero. A skew net is the alternating tensor precomposed on the first slot by a matrix $S$, and its value of $u$ is $\det(S)^2$ times the standard value. This holds also for singular $S$, by polynomial continuation, and it proves that the standard value is nonzero. Consequently, if $u$ is integral at $\fp$, the reduction of the skew net has singular $S$. Write $\Theta M'$ as a skew matrix plus $\Theta$ times an integral matrix. By the formula for the adjugate of a skew matrix, the first determinant divided by $\Theta$ reduces to a quadratic expression in $S\mathbf x$ with linear coefficients. It is therefore singular at any projective kernel point. This determinant differs from $\pi_\fp\det M'$ by a unit, which proves $\fp\mid \Delta$.

We now choose $b$. If $u$ is integral, then $at^2=u^3+Au+B$ forces $t$ to be integral. We take $b\equiv0$ locally and use the inverse formulas. If $v_\fp(u)=-1$, put $U_0=16au$ and $V_0=64a^2t$. These are units at $\fp$, and $V_0^2\equiv U_0^3\bmod \fp^2$. Take $b\equiv V_0/U_0\bmod \fp$. Then $c=3(b^2-U_0)/(8a)$ is integral. Moreover $b^3-4abc$ has square congruent to $U_0^3$ modulo $\fp^2$ and is congruent to $V_0$ modulo $\fp$, which gives integral $d$. In $J$ the coefficient of $e$ is a unit, which gives integral $e$. The formula for $u$, and then the one for $t$, force the residues stated in the lemma.

Finally, we compare with the full local weight. Suppose that $\fp\nmid a$ and $v_\fp(\Delta)\le1$, or that $\fp\mid a$ and $\Delta$ is a unit at $\fp$. We claim that the first cubic then has smooth or geometrically integral nodal reduction. To prove this, consider the primitive integral discriminant polynomial of plane cubics, at residue characteristic greater than three. A singular cubic with exactly one ordinary node is a smooth point of its discriminant hypersurface. All worse cubics have discriminant valuation at least two, as one sees directly after an unramified extension. There are two cases.

If the reduction has two distinct singular points, lift them to coordinate points, and set to zero the coefficients of the pure cubes and of their first neighbours there. This gives a lift with two singularities. At that lift the discriminant and its gradient vanish, since the tangent hyperplanes from the two points are distinct. More explicitly, along the linear space of forms singular at a fixed point, the gradient is proportional to evaluation at that point: first at a general nodal member, by implicit differentiation, and then everywhere, by polynomial continuation.

If instead there is a unique singular point and its quadratic part is degenerate, lift it to a coordinate point, kill the constant and linear terms in its affine expansion, and lift the quadratic part as a scalar times a square or as zero. The gradient vanishes at this lift too. Indeed, on the incidence variety of a form and an affine singular point $P$, the gradient equals $\lambda\,\mathrm{ev}_P$ with $\lambda$ regular, as one sees by taking the component for the constant monomial. For any nonzero null direction $v$ of the Hessian, $(0,v)$ is tangent to the incidence variety, since it preserves the value and the first derivatives to first order. Differentiating the identity in this direction gives $\lambda\,d\mathrm{ev}_P(v)=0$ modulo $\mathrm{ev}_P$, and testing on affine linear forms forces $\lambda=0$.

In both cases, Taylor expansion about these lifts gives divisibility of the discriminant by $\fp^2$. A reducible plane cubic cannot have exactly one ordinary node, by the intersection numbers of its components. This proves the claim. A smooth point of the reduction over the residue field exists, by the Hasse--Weil bound for a smooth reduction or by normalization of the nodal cubic, and it lifts by Hensel's lemma. The quartic weight is one by Lemma~\ref{lem:k-quartic-good}. All contraction cubics have discriminant valuation at most one over their respective local fields, so Lemma~\ref{lem:reverse} gives unique lattices and the tensor multiplicity is one. The branch is the prescribed one, and the weights agree.
\end{proof}

\subsection{The tail beyond a small power}\label{sec:lower:tail}

The unrestricted tests overcount at every prime $\fp$ with $\Nm\fp>Y$ at which \eqref{eq:lower:L1} holds. In this subsection we show that the primes of norm greater than $T^\xi$ cause no harm: the part of the unrestricted sum with such a prime is $o(T^{10})$. The primes of norm in $(Y,T^\xi]$ are handled in Section~\ref{sec:lower:main} by equidistribution modulo $\fp^2$.

We fix a compact archimedean test as in Section~\ref{sec:aux57}. At every archimedean place $v$ the normalized quartic is confined to a fixed compact subset of the nonsingular locus in the strip, the leading coefficient satisfies $|a|_v^{1/d_v}\asymp T^{2/\nK}$, and the archimedean orbital integrals are bounded. In particular all the coefficients, the invariants and the leading coefficient lie in balanced boxes: $|A|_v^{1/d_v}\ll T^{4/\nK}$, $|B|_v^{1/d_v}\ll T^{6/\nK}$, $|\Delta|_v^{1/d_v}\ll T^{12/\nK}$ and $\Nm(a)\asymp T^2$. We take the support in the geometric section locus with $t\ne0$. The finite tests at the primes of norm at most $Y$ may be decreased. For now we allow both trivial marks.

We shall use two elementary counting facts. The first is the analogue over $K$ of counting multiples in an interval: for a nonzero fractional ideal $\fa$ and real $Z_0\ge1$, the number of $x\in\fa$ with $\|x\|_\infty\le Z_0^{1/\nK}$ is $O_K(Z_0/\Nm\fa+1)$, and the number of such $x$ in a fixed residue class modulo an integral ideal $\fb$ is $O_K(Z_0/\Nm(\fa\fb)+1)$; both follow from \cite[Proposition~2.5]{BSW2}, see Lemma~\ref{lem:K-davenport}. The second bounds units in a box.

\begin{lemma}\label{lem:k-unitbox}
Let $N\ge1$ and $C\ge1$. For every number field $M$ of degree at most $N$ and every $T\ge2$, the number of units $\varepsilon\in\mathcal O_M^\times$ with $T^{-C}\le|\sigma(\varepsilon)|\le T^C$ for all embeddings $\sigma:M\to\mathbb C$ is $O_{N,C}((\log 2T)^{N})$.
\end{lemma}

\begin{proof}
The set of algebraic integers of degree at most $N$ all of whose conjugates have absolute value at most $2$ is finite, since the coefficients of their minimal polynomials are bounded; by Kronecker's theorem its elements of absolute value one at every conjugate are roots of unity. Hence there is $c_N>0$ such that every unit of a field of degree at most $N$ that is not a root of unity has $\max_\sigma\log|\sigma(\varepsilon)|\ge c_N$. The logarithmic embedding $\varepsilon\mapsto(\log|\sigma(\varepsilon)|)_\sigma$ is a homomorphism with kernel the roots of unity, and its image is a lattice in which every nonzero vector has sup norm at least $c_N$. The units in question map into the cube of side $2C\log T$, which contains $O_{N}((1+C\log T/c_N)^N)$ points of such a lattice by a packing argument. The roots of unity in $M$ number $O_N(1)$.
\end{proof}

\begin{lemma}\label{lem:big}
For every fixed $0<\xi<1$ and all sufficiently large fixed $Y$ depending on $\xi$, the unrestricted adelic sum on which \eqref{eq:lower:L1} holds for some $\fp$ with $\Nm\fp>T^\xi$ is $o(T^{10})$.
\end{lemma}

\begin{proof}
The proof has three parts. We first bound the total mass of quartics and tensors above a fixed pair $(A,B)$, in terms of the largest integral ideal $\mathfrak d$ with $A\in\mathfrak d^4$ and $B\in\mathfrak d^6$ at the primes of norm greater than $Y$; the result is \eqref{eq:lower:L2}. We then sum this bound over pairs with $\Nm(\mathfrak d\mathfrak t)>T^\delta$, and over pairs with $\Nm(\mathfrak d\mathfrak t)\le T^\delta$ and $\fp^2\mid \Delta$, where $\mathfrak t$ is defined below. Finally we count the quartics with $\fp\mid(a,\Delta)$ directly.

Since we are proving an upper estimate, we remove all quotient cutoffs and unfold as in Section~\ref{sec:aux40}. The integral strip gives one $b$ for each compatible choice of local residues. By Lemma~\ref{lem:raw}, we thus obtain a quartic over $K$ whose coefficients $a,b,c,d$ are integral at all primes of norm greater than $Y$ and whose coefficient $e$ has squarefree denominator ideal $\mathfrak s$ at these primes, satisfying
\[
                    \mathfrak s\mid a,\qquad \mathfrak s\mid b,\qquad \mathfrak s\mid \Delta,\qquad \mathfrak s+a\mathfrak s^{-1}=\OK,
\]
the last condition being read at primes of norm greater than $Y$. All primes of $\mathfrak s$ have norm greater than $Y$. At the primes of norm at most $Y$ we distribute the sum over the residues of $b$ before unfolding. There the full local weights cancel the passing tensor multiplicities and leave $1/m_{2,\fp}$. At every other prime, the factor $1/\kappa_\fp$ cancels the volume of each passing coset, by the lattice argument of Section~\ref{sec:aux40} with the prescribed substitution. The number of these cosets is at most the product of the lattice counts for the contractions, since a first and a paired homothety class determine a coset. We may discard the inverse rational stabilizer.

Write $\mathfrak d$ for the largest integral ideal, supported on primes of norm greater than $Y$, with $A\in\mathfrak d^4$ and $B\in\mathfrak d^6$ locally at those primes, and put
\[
 \mathfrak t=\prod_{\substack{\Nm\fp>Y,\ v_\fp(A)\ge4v_\fp(\mathfrak d)+2\\ v_\fp(B)\ge6v_\fp(\mathfrak d)+3}}\fp .
\]
Primes of norm at most $Y$ do not divide $\mathfrak d$. At a prime $\fp$ of norm greater than $Y$ that is unramified in $F$, the first and paired cubics have level $k=v_\fp(\mathfrak d)$, with residue degrees over $K_\fp$ totaling three. At a ramified prime, the first level is $k$ and the paired level is $2k+\mathbf1_{\fp\mid \mathfrak t}$, by short Weierstrass minimality in residue characteristic greater than three. Thus Lemma~\ref{lem:reverse}, applied over $K_\fp$ and over the completions of $F$ above $\fp$, bounds the total tensor multiplicity, for each quartic and each rational tensor orbit, by
\[
                       O_\epsilon(T^\epsilon \Nm(\mathfrak d)^6 \Nm(\mathfrak t)^2).
\]
Here the residue field cardinality $q$ of each completion is at most $\Nm\fp^2$, and the residue degrees multiply out to the stated powers of $\Nm\fp$. The factors $C^{k+1}(1+v_\fp(\Delta))^C$ need only be paid at $\fp\mid \Delta$, by uniqueness at good reduction. The factors exponential in $k$ require some care. For any fixed $\epsilon$, we may take $Y$ large in terms of $\epsilon$ so that $C^k\le \Nm\fp^{\epsilon k}$ at all these primes. The remaining products are bounded by the divisor bound for ideals of $K$, since $\Nm(\Delta)\ll T^{12}$. The exponent $\xi$ chosen in Section~\ref{sec:lower:main} depends only on the constants in the congruence comparison, so this order of choices is permissible.

For fixed $(A,B)$ there are $O_\epsilon(T^\epsilon)$ rational quartic orbits occurring here, and for each fixed quartic there are as many rational tensor orbits. Indeed, over an algebraic closure of $K$ the orbits with the specified parameters are single orbits, with stabilizers $E[2]$ and $E[3]$. Descent relative to the trivial orbit injects the rational orbits into the corresponding first Galois cohomology groups over $K$. For the quartic the stabilizer is seen through the action on the four ramification points, and for the tensor through the action on the nine flexes of the first plane, by the marked construction of Section~\ref{sec:aux40}. At primes $\fp\nmid 6\Delta$ of norm greater than $Y$ the quartic has good reduction, and the first plane has an integral equation with unit discriminant, also at $\fp\mid a$ by the normalization in Lemma~\ref{lem:raw}. Thus the torsors are unramified there. For the flexes this also follows by choosing a point over an unramified extension and dividing the plane divisor class by three on the smooth elliptic model. At the finitely many primes of norm at most $Y$ we include them in the allowed ramification. The affine group argument of Proposition~\ref{prop:aux36} applies to all such cocycles, since it uses only the ramification support and bounded degree: the kernel field of the associated homomorphism into $V\rtimes\mathrm{GL}(V)$ is a Galois extension of $K$ of degree at most $432$ unramified outside the primes dividing $6\Delta$ and the primes of norm at most $Y$, hence a number field of degree at most $432\nK$ over $\mathbb Q$ unramified outside the rational primes dividing $6\,\Nm(\Delta)\,D_K\prod_{p\le Y}p$, and \cite{AAC} bounds the number of such fields by $O_{\epsilon,Y}(T^\epsilon)$.

We next bound the weighted number of quartics in one rational orbit. For $\fp\nmid \mathfrak s$, the local choices are integral variable lattices, and at the primes of norm at most $Y$ their number cancels against $m_{2,\fp}$. For $\fp\mid \mathfrak s$, we pass to $\Omega=K_\fp(\sqrt{\pi_\fp})$ with uniformizer $\varpi=\sqrt{\pi_\fp}$, and change variables by $\operatorname{diag}(\varpi^{-1},1)$ with the determinant twist. The five coefficients become
\[
                    a/\pi_\fp,\quad b/\varpi,\quad c,\quad \varpi d,\quad \pi_\fp e.
\]
This quartic is integral of level $2k+\mathbf1_{\fp\mid \mathfrak t}$. Each resulting lattice determines at most two original $K_\fp$-lattices up to homothety. Indeed, in the displayed coordinates the enlarged lattice is generated by $\varpi^{-1}e_1,e_2$. Intersecting it and its multiple by $\varpi$ with the $K_\fp$-plane recovers the two adjacent $\mathcal O_\fp$-lattices, and changing the homothety representative only interchanges their classes. This argument commutes with the original change of basis over $K_\fp$.

It remains to pass from local lattice classes to quartics. Choose a reference quartic $f_0$ in the rational orbit and, for every other quartic $f=g\cdot f_0$ occurring, record the homothety class of $g\mathcal O_\fp^2$ at every prime $\fp$; at $\fp\mid\mathfrak s$ the lattice counted over $\Omega$ is instead $g\operatorname{diag}(\varpi^{-1},1)\mathcal O_\Omega^2$. For a fixed tuple of local homothety classes, the elements $g\in\mathrm{PGL}_2(K)$ with these local classes form at most one coset of the group $\Gamma$ of elements of $\mathrm{PGL}_2(K)$ that preserve the homothety class at every prime of a fixed projective $\OK$-module of rank two; indeed if $g$ and $g'$ both qualify, then $g^{-1}g'$ preserves every local homothety class of $\mathcal O_\fp^2$. The group $\Gamma$ is commensurable with $\mathrm{PGL}_2(\OK)$, hence discrete in $\mathrm{PGL}_2(\Kinf)$. Only boundedly many distinct quartics of such a coset occur in the compact test. Indeed, at each archimedean place the normalized roots of the quartics in the test are separated on the projective line over $\mathbb C$, so by the three-point formula a projective map between any two such configurations lies in a fixed compact subset of $\mathrm{PGL}_2(\Kinf)$; the elements of $\Gamma$ in the translate of this compact set by the reference element are bounded in number, uniformly, because the reference quartics also lie in a fixed compact set and the conjugates of $\Gamma$ by a compact set of elements are uniformly discrete. The intersection argument above therefore bounds the number of possible records independently of the reference. At a prime of norm at most $Y$, the number of records is $m_{2,\fp}$ whenever the orbit has a passing representative, since translation by a rational change gives a bijection between the sets of integral local representatives modulo the compact group. The choices of $\mathfrak s\mid\Delta$ contribute $T^{o(1)}$ by the divisor bound for ideals. The binary bound of Lemma~\ref{lem:reverse} therefore bounds this weighted count by $O_\epsilon(T^\epsilon \Nm(\mathfrak d)^2\Nm(\mathfrak t))$. In particular, the mass above each pair is
\begin{equation}
                        \ll_\epsilon T^\epsilon \Nm(\mathfrak d)^8\Nm(\mathfrak t)^3.\label{eq:lower:L2}
\end{equation}
For a fixed quartic, the bound $O_\epsilon(T^\epsilon \Nm(\mathfrak d)^6\Nm(\mathfrak t)^2)$ already suffices.

We now sum \eqref{eq:lower:L2} over pairs. Take $\delta=\xi/100$, and enlarge $Y$ as above so that all the subpower losses together are smaller than $T^{\delta/2}$. Suppose first that $AB\ne0$. For given ideals $\mathfrak d,\mathfrak t$, the conditions on $(A,B)$ say that $A$ lies in a lattice of index $\ll_K\Nm(\mathfrak d^4\mathfrak t^2)$ in the fixed lattice of first coordinates, and $B$ in one of index $\ll_K\Nm(\mathfrak d^6\mathfrak t^3)$. Since $A,B$ lie in balanced boxes of norm sizes $T^4$ and $T^6$, the first counting fact gives
\[
 O\Big(\Big(\frac{T^4}{\Nm(\mathfrak d)^4\Nm(\mathfrak t)^2}+1\Big)\Big(\frac{T^6}{\Nm(\mathfrak d)^6\Nm(\mathfrak t)^3}+1\Big)\Big)
\]
pairs. Since $A\ne0$ lies in $\mathfrak d^4\mathfrak t^2$ up to fixed ideals, $\Nm(\mathfrak d^4\mathfrak t^2)\ll T^4$, and similarly $\Nm(\mathfrak d^6\mathfrak t^3)\ll T^6$; hence the count is $O(T^{10}/(\Nm(\mathfrak d)^{10}\Nm(\mathfrak t)^5))$. Multiplying by \eqref{eq:lower:L2} and summing over $\Nm(\mathfrak d\mathfrak t)>T^\delta$ gives
\[
 \ll T^{10+\delta/2}\sum_{\Nm(\mathfrak d\mathfrak t)>T^\delta}\frac1{\Nm(\mathfrak d)^2\Nm(\mathfrak t)^2}\ll T^{10+\delta/2}\,T^{-\delta}\log(2T),
\]
using Lemma~\ref{lem:K-ideals}. If $A=0$ or $B=0$, we use instead the counts $O(T^6/(\Nm(\mathfrak d)^6\Nm(\mathfrak t)^3))$ or $O(T^4/(\Nm(\mathfrak d)^4\Nm(\mathfrak t)^2))$ respectively, with $\Nm\mathfrak d\ll T$ and $\Nm\mathfrak t\ll T^2/\Nm(\mathfrak d)^2$. Both resulting sums in \eqref{eq:lower:L2} are $O(T^{9+\delta/2})$.

It remains to treat the pairs with $\Nm(\mathfrak d\mathfrak t)\le T^\delta$. We first consider $\fp^2\mid \Delta$ with $T^\xi<\Nm\fp\le T^5$. For a fixed $A$ with $\fp\nmid A$, the congruence $4A^3+27B^2\equiv0\bmod\fp^2$ allows at most two residues of $B$ modulo $\fp^2$, since $\fp\nmid6$. By the first counting fact, the pairs with $\fp\nmid A$ number
\[
                 \ll T^4\sum_{T^\xi<\Nm\fp\le T^5}(T^6/\Nm\fp^2+1)
                 \ll T^{10-\xi}+T^9.
\]
Otherwise $\fp\mid A$ and then $\fp\mid B$, and the same bound follows by the first counting fact. Now let $\Nm\fp>T^5$. Then $\fp\nmid6A$ for $A\ne0$, since $\Nm(A)\ll T^4$. By Lemma~\ref{lem:K-balanced} there are a fixed integral ideal $\mathfrak c$, from a finite list depending only on $K$, and a $c_K$-balanced $\varpi\in\OK$ with $\fp\mathfrak c=\varpi\OK$. Put $j=\Delta/\varpi^2$. Then $j\in\mathfrak c^{2}\mathfrak c^{-2}\fp^{-2}\Delta\subseteq\mathfrak c^{-2}$ is nonzero, and since $\varpi$ is balanced with $\Nm(\varpi)\asymp\Nm\fp>T^5$, we have $|j|_v^{1/d_v}\ll T^{12/\nK}T^{-10/\nK}=T^{2/\nK}$ at every archimedean place. By the first counting fact there are $O(T^2)$ such $j$. For fixed $A\ne0$ and $j$, the pair $(B,\fp)$ determines a solution $(\beta,\varpi)=(27B,\varpi)$ of
\[
                      \beta^2+27j\varpi^2=-108 A^3 .
\]
Fix an element $c_0\in\OK$, depending only on $\mathfrak c$, with $c_0^2j\in\OK$, and put $M_j=K(\sqrt{-27c_0^2j})$. If $M_j$ is a field, the element $z=c_0\beta+\varpi\sqrt{-27c_0^2j}$ is an algebraic integer of $M_j$ with relative norm $-108c_0^2A^3$. Its ideal is one of the $O_\epsilon(T^\epsilon)$ ideals of $\mathcal O_{M_j}$ whose relative norm is the fixed ideal $(108c_0^2A^3)$, by the divisor bound in $M_j$, and generators of the same ideal differ by units. All conjugates of $z$ are $O(T^{C})$ for a fixed $C$, and they are $\gg T^{-C'}$ because the absolute norm of $z$ is a nonzero rational integer of absolute value $O(T^{C''})$. Hence Lemma~\ref{lem:k-unitbox}, with $N=2\nK$, leaves $O((\log 2T)^{2\nK})$ associates. The element $z$ determines $\beta$ and $\varpi$, hence $B$ and $\fp$. If $-27c_0^2j$ is a square in $K$, we factor $(c_0\beta+\varpi\gamma)(c_0\beta-\varpi\gamma)$ with $\gamma^2=-27c_0^2j$ in $\OK$, and argue in the same way with Lemma~\ref{lem:k-unitbox} applied to $K$. This range therefore costs $O_\epsilon(T^{6+\epsilon})$ pairs, since there are $O(T^4)$ values of $A$. By \eqref{eq:lower:L2}, these estimates suffice on $\Nm(\mathfrak d\mathfrak t)\le T^\delta$.

Finally, we count the quartics themselves for $\fp\mid(a,\Delta)$. Put $Z=T^2$; the five coefficients lie in balanced boxes of norm sizes $O(Z)$. Consider first the case $\fp\mid\mathfrak s$. At each prime $\mathfrak q\mid\mathfrak s$ write $a=\pi_\mathfrak q a'$ locally; reduction of $I,J$ gives
\[
 I\equiv12a'(\pi_\mathfrak q e)+c^2,\qquad J\equiv72a'c(\pi_\mathfrak q e)-2c^3\pmod\mathfrak q.
\]
Thus the condition $4I^3-J^2\equiv0$ modulo $\mathfrak q$ restricts $\pi_\mathfrak q e$ to at most three residues modulo $\mathfrak q$, since the leading coefficient is a unit. Hence, for fixed $\mathfrak s$, the coefficient $e$ lies in $\mathfrak s^{-1}$ (times a fixed ideal) and in at most $3^{\omega(\mathfrak s)}$ classes modulo the coefficient lattice, while $a,b$ lie in $\mathfrak s$ and $a\ne0$, so that $\Nm\mathfrak s\ll Z$. By the first counting fact the total is $O(3^{\omega(\mathfrak s)} Z^5/\Nm(\mathfrak s)^2)$. This suffices for the sum over $\Nm\mathfrak s>T^\xi$, and so for every $\fp\mid\mathfrak s$ with $\Nm\fp>T^\xi$. Otherwise $\fp\nmid \mathfrak s$ and $\fp\mid a$. If $\fp\mid b$, requiring both $a$ and $b$ to lie in $\mathfrak s\fp$ saves $\Nm\fp^2$ in this bound, since $\Nm(\mathfrak s\fp)\le \Nm(a)\ll Z$. If $\fp\nmid b$, the discriminant, as a polynomial in $e$ modulo $\fp$, has degree two, with leading coefficient a fixed constant times $b^4$, a unit at $\fp$. Thus the choices of $e$ number $O(3^{\omega(\mathfrak s)}(Z/\Nm\fp+1))$, and $\fp\mid a$ supplies the other saving. Summing over $\fp$ and $\mathfrak s$ gives $O_\epsilon(T^{10-\xi+\epsilon})$ quartics in all. The fixed-quartic bound on $\Nm(\mathfrak d\mathfrak t)\le T^\delta$ completes the proof.
\end{proof}

\subsection{A radial weight of mass one in the limit}\label{sec:lower:radial}

Before completing the sieve, we construct the archimedean lower test. Over $\mathbb Q$ one needs a radial weight on unimodular plane lattices whose sum over primitive vectors is at most one for every lattice and tends to one for each fixed lattice. Over $K$ the role of the primitive vectors of a lattice is played by its saturated $\OK$-submodules of rank one, equivalently by the $K$-lines of its rational structure, and the role of their length by the covolume of the submodule. We first prove a uniform count of these submodules by covolume, and then obtain the weight by averaging normalized counts over dyadic radii. This weight enters the main term in Section~\ref{sec:lower:main}.

Let $V=\Kinf^2$ with the Euclidean norm of Section~\ref{sec:Kprelim}, and let $\Lambda\subset V$ be an $\OK$-lattice of rank two, that is, a finitely generated $\OK$-submodule spanning $V$ over $\mathbb R$ and discrete; it has a rational structure $K\Lambda\simeq K^2$. For a $K$-line $\ell\subset K\Lambda$ put $\Lambda_\ell=\Lambda\cap(\mathbb R\ell)$, a projective $\OK$-module of rank one, and let $\operatorname{covol}(\Lambda_\ell)$ be its covolume in the real span $\mathbb R\ell\simeq\Kinf$ with the induced Lebesgue measure. We call $\Lambda$ unimodular if $\operatorname{covol}(\Lambda)=1$. Let $\lambda=\lambda(\Lambda)$ be the least value of $\operatorname{covol}(\Lambda_\ell)$, and put
\[
 N_R(\Lambda)=\#\{\ell:\operatorname{covol}(\Lambda_\ell)\le R\}.
\]
When $K=\mathbb Q$, $\operatorname{covol}(\Lambda_\ell)$ is the length of a primitive vector on $\ell$ and $N_R$ is half the number of primitive vectors of length at most $R$.

\begin{lemma}\label{lem:k-lines}
There are constants $c_K^{(2)}>0$ and $C_K$, depending only on $K$, such that for every unimodular $\Lambda$ the following hold. If $R<1/\lambda$ then $N_R(\Lambda)\le1$. If $R\ge1/\lambda$ then
\[
 \big|N_R(\Lambda)-c_K^{(2)}R^2\big|\le C_KR^2\Big((R\lambda)^{-1/\nK}+(\lambda/R)^{1/\nK}\Big)\big(\log(2R\lambda)\big)^{\nK+1}.
\]
\end{lemma}

\begin{proof}
The proof has four steps. We first parametrize the lines other than a shortest one by lifts of submodules of a rank-one quotient, then express the count of lifts as a lattice-point count in a fixed family of regions of $\Kinf$, then estimate these counts with the theorem of Barroero and Widmer, and finally sieve to saturated lines by Möbius inversion over ideals.

Note first that $\lambda\ll_K1$, by Lemma~\ref{lem:K-minima} applied to $\Lambda$. Let $\ell_1$ be a line with $\operatorname{covol}(\Lambda_{\ell_1})=\lambda$, put $L_1=\Lambda_{\ell_1}$, and let $\pi:V\to W$ be the orthogonal projection, at every archimedean place, onto the orthogonal complement $W$ of $\mathbb R\ell_1$. Then $\Pi=\pi(\Lambda)$ is an $\OK$-lattice of rank one in $W\simeq\Kinf$ with $\operatorname{covol}(\Pi)=\operatorname{covol}(\Lambda)/\lambda=1/\lambda$. For a line $\ell\ne\ell_1$, the map $\pi$ is injective on $\Lambda_\ell$, and $\pi(\Lambda_\ell)$ is a submodule of finite index in $\Pi$, hence equal to $\mathfrak d\Pi$ for a unique integral ideal $\mathfrak d=\mathfrak d(\ell)$. Since $L_1\oplus\Lambda_\ell$ has finite index in $\Lambda$ and orthogonal projection does not increase covolumes, $\operatorname{covol}(\Lambda_\ell)\ge\operatorname{covol}(\pi(\Lambda_\ell))=\Nm\mathfrak d/\lambda\ge1/\lambda$. This proves the first assertion.

Now fix an integral ideal $\mathfrak d$. A lift of $\mathfrak d\Pi$ is an $\OK$-linear map $s:\mathfrak d\Pi\to\Lambda$ with $\pi\circ s=\mathrm{id}$. Lifts exist, because $\Lambda/L_1\simeq\Pi$ is projective, and they form a torsor under $\Theta_{\mathfrak d}=\operatorname{Hom}_{\OK}(\mathfrak d\Pi,L_1)=\mathfrak d^{-1}\operatorname{Hom}_{\OK}(\Pi,L_1)$. Extending scalars, every lift is the restriction of a $\Kinf$-linear map $W\to V$ of the form $w\mapsto w+\tau(w)$ with $\tau\in\operatorname{Hom}_{\Kinf}(W,\mathbb R\ell_1)$. Choose, at each archimedean place, unit vectors spanning $W_v$ and $(\mathbb R\ell_1)_v$; then $\tau$ is identified with an element $t\in\Kinf$, the slope, and the image $s(\mathfrak d\Pi)$ has covolume
\[
 \operatorname{covol}(s(\mathfrak d\Pi))=\frac{\Nm\mathfrak d}{\lambda}\prod_{v\mid\infty}(1+|t_v|^2)^{d_v/2}.
\]
In these coordinates the slopes of the lifts form a coset $t_0+\Theta_{\mathfrak d}$, where $\Theta_{\mathfrak d}$ is now viewed as an $\OK$-lattice of rank one in $\Kinf$ with covolume $\kappa_0\lambda^2/\Nm\mathfrak d$, for a constant $\kappa_0$ depending only on $K$. To see the covolume, note that $\Theta_{\mathfrak d}$ has index $\Nm\mathfrak d$ in $\Theta_{\OK}$, and that the covolume of $\operatorname{Hom}(\Pi,L_1)$ in slope coordinates is $\kappa_0\operatorname{covol}(L_1)/\operatorname{covol}(\Pi)$: for free modules $\Pi=\OK w$, $L_1=\OK u$ this is a direct computation with $\kappa_0=|D_K|^{1/2}$, and the general case follows by comparing local indices. Moreover $\Theta_{\mathfrak d}$ is well rounded: writing it as $\operatorname{diag}(c_\sigma)\fa$ for a fractional ideal $\fa$ and positive weights $c_\sigma$, and replacing $c_\sigma$ by $c_\sigma|\sigma(\varepsilon)|$ for a suitable unit $\varepsilon$, which does not change the lattice, we may take the weights $c_K$-balanced by Lemma~\ref{lem:K-balanced}; then all $\nK$ successive minima of $\Theta_{\mathfrak d}$ are $\asymp_K(\kappa_0\lambda^2/\Nm\mathfrak d)^{1/\nK}$, as for an ideal lattice.

Put
\[
 \Omega_\rho=\Big\{t\in\Kinf:\prod_{v\mid\infty}(1+|t_v|^2)^{d_v/2}\le\rho\Big\},\qquad V(\rho)=\operatorname{vol}(\Omega_\rho).
\]
Then $\Omega_\rho=\{0\}$ for $\rho\le1$, $\Omega_\rho\subseteq\{|t_v|\le\rho\ \text{for all}\ v\}$, and the number of lifts of $\mathfrak d\Pi$ of covolume at most $R$ is
\[
 A(\mathfrak d,R)=\#\big((t_0+\Theta_{\mathfrak d})\cap\Omega_{R\lambda/\Nm\mathfrak d}\big).
\]
Each factor $(1+|t_v|^2)^{d_v/2}$ is at least the product of $(1+y^2)^{1/2}$ over the real coordinates $y$ of $t_v$, so $\Omega_\rho$ and each of its projections to a coordinate subspace of dimension $j\ge1$ lie in a set $\{y\in\mathbb R^j:\prod_i(1+y_i^2)^{1/2}\le\rho\}$, whose volume is $O_j(\rho(1+\log\rho)^{j-1})$ by the substitution $s_i=\log(1+|y_i|)$. Thus $V(\rho)\ll\rho(1+\log\rho)^{\nK-1}$, and the projections satisfy $V_j(\Omega_\rho)\ll\rho(1+\log\rho)^{\nK}$. The sets $\{(\rho,t_0,t):t\in\Omega_\rho-t_0\}$ form a semialgebraic family, and the theorem of Barroero and Widmer \cite[Theorem~1.3]{BW}, applied to the lattice $\Theta_{\mathfrak d}$ with the minima above, gives for $\rho=R\lambda/\Nm\mathfrak d\ge1$
\[
 A(\mathfrak d,R)=\frac{\Nm\mathfrak d\,V(\rho)}{\kappa_0\lambda^2}
 +O\Big(1+\sum_{j=1}^{\nK-1}\rho(1+\log\rho)^{\nK}\Big(\frac{\Nm\mathfrak d}{\lambda^2}\Big)^{j/\nK}\Big),
\]
and $A(\mathfrak d,R)\le1$ for $\rho<1$, with $A(\mathfrak d,R)=0$ unless $\Nm\mathfrak d\le R\lambda$.

Every lift $s$ of $\mathfrak d\Pi$ spans a line $\ell_s\ne\ell_1$, and $\pi(\Lambda_{\ell_s})=\mathfrak d'\Pi$ with $\mathfrak d'\mid\mathfrak d$; then $s(\mathfrak d\Pi)=\mathfrak d\mathfrak d'^{-1}\Lambda_{\ell_s}$, whose covolume is $\Nm(\mathfrak d\mathfrak d'^{-1})\operatorname{covol}(\Lambda_{\ell_s})$. Conversely a line $\ell\ne\ell_1$ with $\mathfrak d(\ell)\mid\mathfrak d$ gives exactly one lift of $\mathfrak d\Pi$, namely the inverse of $\pi$ on $\Lambda_\ell$ restricted to $\mathfrak d\Pi$. Writing $N'(R)=N_R(\Lambda)-1$ for $R\ge\lambda$, we obtain $\sum_{\mathfrak d}A(\mathfrak d,R)=\sum_{\mathfrak f}N'(R/\Nm\mathfrak f)$, the sums running over integral ideals, and hence, by Möbius inversion in the monoid of integral ideals of $K$,
\[
 N'(R)=\sum_{\Nm\mathfrak e\le R\lambda}\mu(\mathfrak e)\sum_{\Nm\mathfrak d\le R\lambda/\Nm\mathfrak e}A(\mathfrak d,R/\Nm\mathfrak e).
\]

We now insert the estimate for $A$. Fix $\mathfrak e$ and put $x=R\lambda/\Nm\mathfrak e\le R\lambda$. By Lemma~\ref{lem:K-ideals}, $\sum_{\Nm\mathfrak d\le x}1\ll x$ and $\sum_{\Nm\mathfrak d\le x}\Nm\mathfrak d^{\,j/\nK-1}\ll x^{j/\nK}$ for $1\le j\le\nK-1$. Hence the error terms for this $\mathfrak e$ contribute
\[
 \ll x+\sum_{j=1}^{\nK-1}x^{1+j/\nK}\lambda^{-2j/\nK}(1+\log x)^{\nK}
 \le R^2\frac{\lambda}{R}+\sum_{j=1}^{\nK-1}R^2\Big(\frac{\lambda}{R}\Big)^{1-j/\nK}(1+\log R\lambda)^{\nK},
\]
where we used $x\le R\lambda$. Since $1-j/\nK\ge1/\nK$ and $\lambda/R\ll1$, and since summing over $\mathfrak e$ costs one more logarithm, all error terms together are $\ll R^2(\lambda/R)^{1/\nK}(\log 2R\lambda)^{\nK+1}$.

For the main terms, write $\mathcal A(u)=\#\{\mathfrak d:\Nm\mathfrak d\le u\}=\kappa_Ku+E_K(u)$ with $E_K(u)\ll u^{1-1/\nK}$ for $u\ge1$ (Lemma~\ref{lem:K-ideals}). By Stieltjes integration,
\[
 \sum_{\Nm\mathfrak d\le x}\Nm\mathfrak d\,V(x/\Nm\mathfrak d)=\kappa_K x^2\int_{1/x}^1sV(1/s)\,ds+\int_{1}^{x}uV(x/u)\,dE_K(u).
\]
Since $V(1)=0$ and $u\mapsto uV(x/u)$ has total variation $O(x(1+\log x)^{\nK})$ on $[1,x]$, integration by parts bounds the second term by $O(x^{2-1/\nK}(1+\log x)^{\nK})$. In the first term, $\int_0^1 sV(1/s)\,ds$ converges because $sV(1/s)\ll(1+\log(1/s))^{\nK-1}$, and $\int_0^{1/x}sV(1/s)\,ds\ll x^{-1}(1+\log x)^{\nK-1}$. Therefore
\[
 \sum_{\Nm\mathfrak d\le x}\Nm\mathfrak d\,V(x/\Nm\mathfrak d)=\kappa_K I_Kx^2+O\big(x^{2-1/\nK}(1+\log x)^{\nK}\big),\qquad I_K=\int_0^1sV(1/s)\,ds .
\]
Dividing by $\kappa_0\lambda^2$, taking $x=R\lambda/\Nm\mathfrak e$, and summing with $\mu(\mathfrak e)$ over $\Nm\mathfrak e\le R\lambda$, we obtain the main term
\[
 \frac{\kappa_KI_K}{\kappa_0}R^2\sum_{\Nm\mathfrak e\le R\lambda}\frac{\mu(\mathfrak e)}{\Nm\mathfrak e^2}
 =\frac{\kappa_KI_K}{\kappa_0\zeta_K(2)}R^2+O\big(R^2(R\lambda)^{-1}\big),
\]
with the remaining error $\ll R^2(R\lambda)^{-1/\nK}(\log 2R\lambda)^{\nK+1}$. This proves the lemma with $c_K^{(2)}=\kappa_KI_K/(\kappa_0\zeta_K(2))$, which depends only on $K$; the term $1$ for the line $\ell_1$ is absorbed in the error since $R\lambda\ge1$.
\end{proof}

Let $\Lambda$ be unimodular, and put
\[
 B_R(\Lambda)=\frac{N_R(\Lambda)}{c_K^{(2)}R^2}.
\]
By Lemma~\ref{lem:k-lines}, $B_R(\Lambda)\le1/(c_K^{(2)}R^2)$ for $R\lambda<1$, and for $R\lambda\ge1$
\[
 B_R(\Lambda)=1+O\Big(\big((R\lambda)^{-1/\nK}+(\lambda/R)^{1/\nK}\big)(\log 2R\lambda)^{\nK+1}\Big).
\]
Since $\lambda\ll_K1$, the sum over $R=2^i$, $i\ge1$, of the positive excesses of $B_R(\Lambda)$ over one is bounded by a constant $C_0$ depending only on $K$, uniformly in $\Lambda$: the terms with $R\lambda<1$ sum to $O(1)$, and the terms with $R\lambda\ge1$ form two geometric series in $R\lambda$ and in $R/\lambda$ with logarithmic factors in $R\lambda$ only. We take
\[
 h_J(l)=\frac1{J+C_0}\sum_{i=1}^J
             \frac{1}{c_K^{(2)}4^i}\mathbf1_{0<l\le2^i}.
\]
Its sum over the $K$-lines of a unimodular lattice, evaluated at the covolumes $\operatorname{covol}(\Lambda_\ell)$, is at most one everywhere and tends to one for each fixed lattice as $J\to\infty$. In the periodization of Section~\ref{sec:aux57}, the integral shears and the action of $\OK^\times$ on generators give exactly this sum over $K$-lines: a rank-one saturated submodule is counted once, whatever its generators. When a leading coefficient vanishes, deleting the corresponding term can only lower the sum.

We form the preimage average with $h_J$ and the strip of that section. We restrict to $l\ge\epsilon$, to $|a|_v^{1/d_v}\ge\epsilon T^{2/\nK}$, $|\Delta|_v^{1/d_v}\ge\epsilon T^{12/\nK}$ and $|t|_v^{1/d_v}\ge\epsilon T^{2/\nK}$ at every archimedean place $v$, taking $\epsilon$ small after fixing $J$. These conditions are invariant under shear before the strip is imposed. The normalized coefficients are bounded, as one sees by centering the second column and then shearing into the strip, since the normalized leading coefficient is bounded away from zero at every archimedean place. Denote the resulting weight by $W_T$, and use the archimedean tensor bump $\Phi_{a,T}$ of Section~\ref{sec:aux57} with this choice. Given $\rho>0$, we can ensure
\[
      \int W_T\ge(1-\rho)\int w_\infty,\qquad
      \int\Phi_{a,T}=c_\infty\int W_T(a,b,c,d,e)\,db\,dc\,dd\,de.
\]
To see this, unfold the periodization on the quartic fundamental set and apply dominated convergence, first removing the restrictions for fixed $J$ and then taking $J$ large. The removed zero loci have measure zero, and scaling by $T^{2/\nK}$ at every archimedean place, which is the action of the balanced torus, makes the choices independent of $T$.

\subsection{Nontrivial marks and the finite approximation}\label{sec:lower:marks}

The count so far includes pairs in which one of the two marks is trivial. Since $P_X$ counts only pairs of nonzero classes, we now exclude trivial marks by finitely many local tests. We then approximate all the finite tests from below by nonnegative functions of fixed congruence level, which is the form required by the equidistribution estimate used in Section~\ref{sec:lower:main}.

At a prime $\fp$ of good reduction of large norm, the disintegration in Section~\ref{sec:aux40}, integrated also in $a,b$, makes the short pair uniform on the good locus. It also makes the two local Kummer classes uniform and independent given the pair. Indeed, the quartic weights give equal mass to each local orbit, and the tensor orbital integral is the same on every soluble orbit above it. The local quotients $E(K_\fp)/iE(K_\fp)$ have sizes $\#\tilde E(k_\fp)[i]$ for $i=2,3$, by good reduction and invertibility of $i$ on the formal group. The trivial classes correspond to a local linear factor and a local flex.

For each $i\in\{2,3\}$, a fixed positive fraction of all pairs modulo $\fp$ have good reduction and a nonidentity point of order $i$ over the residue field $k_\fp$, uniformly in $\fp$ with $\Nm\fp$ large. Write $q=\Nm\fp$. For $i=2$, choose $A\in k_\fp$ and a root $x_0\in k_\fp$, and put $B=-x_0^3-Ax_0$; this loses at most a factor three on good curves. For $i=3$, choose a tangent slope $r\in k_\fp$ and $y\in k_\fp^\times$, and put
\[
 x=r^2/3,\qquad A=2ry-3x^2,\qquad B=y^2-x^3-Ax.
\]
The tangent then meets the cubic triply at this point, and a smooth curve is obtained at most eight times. In either construction the singular parameters cost $O(q)$ of the $q^2$ parameter values, since the discriminant is a nonzero polynomial in the parameters; to see that it is nonzero, take $x_0=0,A=1$ in the first construction and $r=0,y=1$ in the second. Hence each prime of large norm has a probability bounded below of witnessing a nontrivial local class of the specified degree. We use disjoint finite sets of primes for the two degrees, and require at least one good witness in each set. By product measure, this costs less than $\rho$ of the total mass once the sets contain sufficiently many primes. These requirements exclude every $K$-rational linear factor of the quartic and every $K$-rational flex of the cubic, since a global trivial class is locally trivial everywhere. We partition into disjoint alternatives according to the first witness in each set.

We take $Y$ large enough to include these primes. At $\Nm\fp\le Y$ the full tests are summed over the branches with $v_\fp(a)\le Y$. The loss from this valuation restriction tends to zero with $Y$, by the bound $w_\fp\le1$ in quartic coordinates and $\sum_{\Nm\fp\le Y}\Nm\fp^{-Y-1}\le\nK\sum_{p\le Y}p^{-Y-1}=o(1)$. We approximate these finite tests from below by nonnegative functions at a fixed congruence level, losing at most $\rho$ of the total mass.

The approximation is constructed as follows. We work jointly in $a$ and the tensor, separating the finitely many valuations, square classes in $K_\fp^\times/K_\fp^{\times2}$, residues for $b$ and branches. We identify the quadratic algebras $F\otimes_KK_\fp$ by continuous unit scalings on small balls. Off the zero sets of the section denominators, the discriminants and $t$, the recovery is continuous and the local orbits are open in the analytic parameter charts. Solubility, linear factors and flexes are locally constant there, by smooth lifting and projective compactness, using the finite étale flex scheme. The lattice multiplicities are locally constant as well. For the tensor this follows from the finite lattice search of Section~\ref{sec:aux1}, with fixed valuations of the three nonzero resultants and of the coefficient contents. For the quartic it follows from Proposition~\ref{prop:aux12}. Shrinking a ball preserves all of the finitely many tests. We take finite unions of such balls by inner approximation, and average over the branch compact group to preserve invariance. This average still factors through a finite level, since the compact group acts integrally in the transported bases, with continuous dependence on $a$ on compact pieces. All approximations are made after the witness partition.

\subsection{The remaining prime range and the main term}\label{sec:lower:main}

We now assemble the lower bound. With the unrestricted tests at the primes of norm greater than $Y$, the finite lower approximations at the primes of norm at most $Y$, and the radial weight $W_T$, the equidistribution of periods gives a main term of at least $(6-O(\rho)-O(1/Y))N_X$. We then subtract the terms satisfying \eqref{eq:lower:L1} at some prime $\fp$ with $Y<\Nm\fp\le T^\xi$, by the same equidistribution modulo $\fp^2$, while Lemma~\ref{lem:big} handles the primes of larger norm. Everything that remains is counted by $P_X$.

We use the unrestricted lattices at the primes of norm greater than $Y$ and the finite lower approximations just obtained, and sum over the labels $a$ of Section~\ref{sec:aux57} that are not squares in $K$ and satisfy $\fp^2\nmid a$ for every $\fp$ with $\Nm\fp>Y$. We use the component integral of Section~\ref{sec:aux57}, with no global flags beyond the archimedean and finite tests. In the product probability, we restrict the first variable to a fixed compact set of measure at least $1-\rho$ in the reduced domain. In the paired variable, we insert a smooth cutoff between zero and one on the ambient lattice space, supported in a compact set and equal to one where the first $K$-minimum is at least $\sigma$. Such cutoffs exist by compact exhaustion and smoothing. These restrictions only decrease the integral. Write $S_T$ for the resulting quantity.

We now transfer $S_T$ to the archimedean integral. Since we want a lower bound, we must control the ambient mass removed by the cutoff. The ideal $\fk=\fm\fl$ attached to $a$ satisfies $w=\Nm\fk\gg_YT^2$, because $\fp^2\nmid a$ for $\Nm\fp>Y$ and the valuations of $a$ at the primes of norm at most $Y$ are bounded in terms of $Y$. All row radii in the divided test \eqref{eq:R:7} are bounded for the fixed cutoffs. Indeed, the indices $r,\Nm(\mathfrak d_0)$ of Section~\ref{sec:aux57} are bounded in terms of $Y$, since all large primes of $a$ use the substituted lattice. The archimedean test divided by $\Nm(a)^4$ is bounded, with fixed semialgebraic complexity. It can be smoothed from either side at width $T^{-\gamma}$, with integral error $O_{\rm fixed}(T^{-\gamma})$ and derivative bounds $O_{\rm fixed}(T^{i\gamma})$ of order $i$. For the lower approximation, take successive coordinate infima over the smoothing cube before convolution. The interval count on each coordinate line of the superlevel sets gives the same error as for the upper approximation.

For these compactly supported periodizations, Proposition~\ref{prop:aux55} gives an error in the divided integral of
\[
                O_{\rm fixed}(\Nm(\mathfrak N)^{c_1}T^{-2\kappa+d\gamma})
\]
at congruence level $\mathfrak N$, where $c_1$, $d$ and $\kappa$ are the constants of that proposition; when $K=\mathbb Q$ one has $c_1=81/2$. Packing on the fixed compact set bounds the number of terms and the height. The estimate is uniform under an additional residue indicator of any subset at that level. The residue coordinates are the transported module coordinates of \eqref{eq:R:7}. Without the ambient cutoff, the independent-row mean with the covolume cancellation of \eqref{eq:R:10} gives the archimedean integral times the product of the additive local integrals. Only independent rows contribute on the original support. For the lower approximation, the ambient loss tends to zero as $\sigma\to0$ for fixed finite tests, uniformly in $a$ after division by $\Nm(a)^4$. Indeed, the divided sum is bounded by a fixed constant times the cube of the number of lattice points in a fixed ball. This is integrable on the level-one space by Lemma~\ref{res:N:lemma:4}, and the cutoff pulls back from there. We choose $\sigma$ after $Y$ and the finite approximations. The summation over $a$ uses $\sum_a\Nm(a)^4\ll T^{10}$, the sum running over the labels of Section~\ref{sec:aux57} with $\Nm(a)\ll T^2$, together with the bounded number of branches and the total component mass three per branch.

We now evaluate the main term. At the primes of norm greater than $Y$ the lattice volume is one in the rational coordinates, by Section~\ref{sec:aux57}. Thus the product of their additive masses is $1+O(1/Y)$ uniformly, since $\sum_{\Nm\fp>Y}\Nm\fp^{-2}\ll_K Y^{-1}$. The remaining local integrals give a fixed periodic function of $a$. Its mean is computed by the joint finite approximation, since summing over the residues of $b$ and integrating in $a$ gives $c_\fp\int w_\fp$ before the restrictions. In sampling against the archimedean integral, the restriction $\fp^2\nmid a$ at the primes of norm greater than $Y$ multiplies the mean by $\prod_{\Nm\fp>Y}(1-\Nm\fp^{-2})$. To see this, truncate the restriction at norm $L_0$, use periodic sampling in the balanced normalization of $a$ as in Section~\ref{sec:aux57}, and bound the remaining labels by $O(T^2/L_0+T)$ for fixed small-prime data: a label $a\ne0$ with $\Nm(a)\ll T^2$ lies in $\fp^2$ for at most those $\fp$ with $\Nm\fp\ll T$, and there are $O(T^2/\Nm\fp^2+1)$ such labels for each $\fp$. The labels that are squares in $K$ number $O(T)$, by the first counting fact of Section~\ref{sec:lower:tail} applied to their square roots. The product formula $\prod_v c_v=1$ over all places of $K$ and the quartic mass of Section~\ref{sec:aux40} now give
\[
        S_T\ge (6-O(\rho)-O(1/Y))N_X-o_{\rm fixed}(T^{10}).
\]
In this inequality the ambient loss has been chosen to be at most $\rho N_X$. The constant six is the product of the group volume three and the quartic mass two of Section~\ref{sec:aux40}; both are Tamagawa numbers ($\tau(\mathrm{PGL}_3)=3$ and $\tau(\mathrm{PGL}_2)=2$) and do not depend on $K$.

It remains to remove the terms satisfying \eqref{eq:lower:L1} at some prime $\fp$ with $\Nm\fp>Y$. For $Y<\Nm\fp\le T^\xi$ we subtract their contribution by a union bound. This additional indicator is a congruence test modulo $\fp^2$ in lattice coordinates. At a prime ramified in $F$, we use the integral polynomial $\pi_\fp\det M'$ in the diagonal and expanded skew coordinates, followed by the cubic invariants. The same transfer applies with $\mathfrak N$ the old level times $\fp^2$; we drop the ambient cutoff only in the upper ambient estimate. Choose $\gamma>0$ with $d\gamma<\kappa/2$, and then $0<\xi<\min(1,\gamma/2,\kappa/(4c_1+4))$. Then $\Nm(\mathfrak N)^{c_1}\ll T^{2c_1\xi}$ and $2c_1\xi<\kappa/2$. These choices precede the choice of $Y$. The sum over $\fp$ of the smoothing and transfer errors is then $O_{\rm fixed}(T^{10+\xi-\kappa+2c_1\xi+d\gamma})+O_{\rm fixed}(T^{10+\xi-\gamma})$, which is $o_{\rm fixed}(T^{10})$.

To bound the subtracted main terms, we compute the local proportion of \eqref{eq:lower:L1}. For $\fp\nmid a$, the fraction of the unrestricted lattice satisfying \eqref{eq:lower:L1} is $O(\Nm\fp^{-2})$. Indeed, by Lemma~\ref{lem:raw} and the full support condition, the complementary mass with its weight equals the integral of the full test on $\fp^2\nmid \Delta$. In quartic coordinates this is $1-O(\Nm\fp^{-2})$, by the conditional discriminant estimate of Section~\ref{sec:aux40} and $c_\fp=1$. For $\fp\Vert a$, the same argument restricted to $\fp\nmid b\Delta$ gives $1-O(\Nm\fp^{-1})$, using the quadratic in $e$ modulo $\fp$. Here the sum over $b$ combined with the factor $|4a|_\fp$ is the normalized integral over $b$. The unrestricted mass is $1+O(\Nm\fp^{-2})$ in both cases.

We must also check that the summed error bound has a constant independent of $Y$. For this we bound the small-prime factors by their full integrals without the witness conditions. At each fixed $a$ these are at most $c_\fp$, by $w_\fp\le1$ and the residue integral, and their product is bounded absolutely. We sum over branches before applying this bound. The archimedean integrals are $O_{\infty}(T^8)$, and there are $O_\infty(T^2/\Nm\fp+1)$ nonzero labels divisible by $\fp$. The cost is therefore
\[
            O_{\infty}\Big(T^{10}\sum_{\Nm\fp>Y}\Nm\fp^{-2}+T^8\sum_{\Nm\fp\le T^\xi}\Nm\fp^{-1}\Big)
                 +o_{\rm fixed}(T^{10})=O_\infty(T^{10}/Y)+o_{\rm fixed}(T^{10}),
\]
where the subscript indicates dependence on the archimedean test only. We also take $Y$ large enough for Lemma~\ref{lem:big}, which handles all the remaining primes.

After the subtraction, all rational terms pass the full tests. Their weights are bounded by the weights in the full orbital integral with the radial lower test, and the local witnesses force both marks to be nonzero. When we remove the quotient cutoffs and unfold, the radial periodization is at most one, and the inverse orders of the rational stabilizers can only decrease the contribution of each pair of marks. Thus the surviving sum is at most $P_X$. Letting the height tend to infinity, then taking $Y$ arbitrarily large for the fixed archimedean test, and finally taking $\rho$ arbitrarily small, we obtain the claimed lower bound. Together with the upper bound and the two primary means of Bhargava, Shankar and Wang \cite[Theorem~4]{BSW2}, this proves Theorem~\ref{thm:main}.

\section{Arithmetic consequences}\label{sec:consequences}

In this section we prove Theorems~\ref{thm:cons-joint}, \ref{thm:cons-rank} and~\ref{thm:cons-sha}, the arithmetic consequences of Theorem~\ref{thm:main} stated in Section~\ref{subsec:consequences}. Since the $6$-Selmer group of a curve is the product of its $2$- and $3$-Selmer groups, a bound for the mean of $s_6$ controls the joint distribution of the $2$- and $3$-Selmer groups; through the Kummer sequence it also controls the Mordell--Weil rank and the $2$- and $3$-primary parts of the Tate--Shafarevich group.

After fixing notation, we prove two general comparisons under the hypothesis that the mean of $s_6$ is bounded by a constant $C$. Section~\ref{sec:aux3} compares the mean of $s_6$ with the base-$6$ exponential moment of the rank. Section~\ref{sec:aux4} records the primary decomposition of the Selmer and Tate--Shafarevich groups, the joint tails, and the solubility of coverings. Theorem~\ref{thm:main} allows $C=12$, and Section~\ref{sec:consequences:proofs} specializes the comparisons to this value to prove the three theorems. The inputs over $K$ are the averages of the $n$-Selmer groups for $n=2,3,4,5$ due to Bhargava, Shankar and Wang \cite[Theorem~4]{BSW2}, the Mordell--Weil theorem, and the Kummer sequence; no parity theorem, no second moment and no equidistribution of root numbers is used. Remark~\ref{rem:Y:Q} at the end of Section~\ref{sec:aux3} explains which of these additional inputs give sharper results when $K=\mathbb Q$.

We write $\mathbb E_X$ and $\mathbb P_X$ for the average and the proportion with respect to the uniform measure on $\mathcal E_K(X)$, and $\operatorname{Cov}_X$ for the corresponding covariance. Let $\Sha=\Sha(E/K)$ be the Tate--Shafarevich group,
\begin{equation*}
\Sha(E/K)=\ker\!\left(H^1(K,E)\longrightarrow\prod_v H^1(K_v,E)\right),
\end{equation*}
where the product runs over all places of $K$ and the map is localization. Let $\Sha[i]$ be the subgroup killed by $i$, and let $\Sha[p^\infty]=\bigcup_{e\ge1}\Sha[p^e]$ be the $p$-primary subgroup. Put $r_E=\operatorname{rank}E(K)$, $q_i=\#(E(K)/iE(K))$, and $u_i=\#\Sha[i]$.

Proportions among Selmer classes count each class together with its curve. A $6$-Selmer class determines an everywhere locally soluble $6$-covering, and its image in $\Sha[6]$ is the class of the underlying $E$-torsor (see the Kummer sequence of Section~\ref{sec:aux6} and the covering interpretation in Lemma~\ref{res:Z:lemma:1}). Since a $K$-rational point trivializes the torsor, the covering has a $K$-rational point exactly when this image is zero. A Hasse failure is therefore a covering that is everywhere locally soluble but has no $K$-rational point.

\subsection{The exponential rank comparison}\label{sec:aux3}

In this subsection we compare the mean of $s_6$ with the base-$6$ exponential moment of the rank. The inputs are the known means of $s_2$, $s_3$ and $s_5$ over $K$ and the injection of the Mordell--Weil group modulo $p$ into the $p$-Selmer group. Put $r=\operatorname{rank}E(K)$ and $f(k)=(2^k-1)(3^k-1)$ for nonnegative integers $k$. We write $(H_C)$ for the hypothesis $\limsup_X\mathbb E_X s_6\le C<\infty$. The two comparisons used in Section~\ref{sec:consequences:proofs} are

\begin{equation}
\liminf_X\mathbb E_X(s_6-6^r)\ge g_K=\frac85,\label{eq:Y:1}
\end{equation}

\begin{equation}
\mathbb P_X(r\ge k)\le\frac{C-6+o(1)}{f(k)}\qquad(k\ge1),\label{eq:Y:2}
\end{equation}

the second under $(H_C)$, with an $o(1)$ independent of $k$. We prove the first in Lemma~\ref{res:Y:lemma:7} and the second in Lemma~\ref{res:Y:lemma:4}; Lemmas~\ref{res:Y:lemma:1} and~\ref{res:Y:lemma:2} set up the inputs.

\subsubsection{Selmer data}

We first collect the inputs on the full family: the asymptotic count and the prime-level means.

\begin{lemma}\label{res:Y:lemma:1}
 For the family $\mathcal E_K(X)$ ordered by height,

\begin{equation*}
N_X\sim c_K X^{5/6},\qquad
 (\mathbb E_X s_2,\mathbb E_X s_3,\mathbb E_X s_4,\mathbb E_X s_5)\longrightarrow (3,4,7,6),
\end{equation*}

where $c_K$ is the constant of Proposition~\ref{prop:aux5}. In particular $M_X\ll X^{5/6}$ is equivalent to $(H_C)$ for some $C$.
\end{lemma}

\begin{proof} The asymptotic formula for $N_X$ is Proposition~\ref{prop:aux5}. The four means are the case $F=K$ of the theorem of Bhargava, Shankar and Wang \cite[Theorem~4]{BSW2}, which states that, for every global field of characteristic not dividing $6$ (for $n=2,3,4$) or $30$ (for $n=5$), the average size of the $n$-Selmer group of all elliptic curves ordered by height is $\sigma(n)$, the sum of the divisors of $n$; a number field has characteristic zero. Section~\ref{sec:aux6} explains why their result applies to the height $H$ of this paper, which differs from theirs by the fixed constants $4$ and $27$ in the archimedean local heights and by a twelfth power. The last assertion follows because $N_X\asymp X^{5/6}$.
\end{proof}

The next lemma bounds the Selmer groups from below in terms of the rank.

\begin{lemma}\label{res:Y:lemma:2}
 For every curve put

\begin{equation*}
d_p=\dim_{\mathbb F_p}\operatorname{Sel}_p(E/K),\qquad
 t_p=\dim_{\mathbb F_p}E(K)[p].
\end{equation*}

Then $d_p-t_p\ge r$ and $s_p\ge p^r$ for every prime $p$, and

\begin{equation*}
Z:=(s_2-1)(s_3-1)=s_6-s_2-s_3+1\ge f(r).
\end{equation*}

Here $Z$ is the number of elements of exact order $6$ in the $6$-Selmer group. In particular $\mathbb E_X Z=\mathbb E_X s_6-6+o(1)$. Moreover

\begin{equation}
s_6-6^r\ge(s_2-2^r)+(s_3-3^r)\ge0.\label{eq:Y:pointwise}
\end{equation}
\end{lemma}

\begin{proof} For any $n\ge1$, multiplication by $n$ on $E(\overline K)$ is surjective with kernel $E[n]$. The connecting map in Galois cohomology embeds $E(K)/nE(K)$ in $H^1(K,E[n])$ with quotient $H^1(K,E)[n]$. The same holds over every completion $K_v$, so taking the inverse image of the locally trivial classes gives the exact sequence

\begin{equation*}
0\to E(K)/nE(K)\to\operatorname{Sel}_n(E/K)\to\Sha(E/K)[n]\to0.
\end{equation*}

By the Mordell--Weil theorem for elliptic curves over number fields~\cite[VIII, Theorem~6.7]{Silverman}, the left term has size $n^r\#E(K)[n]$, since on the finite torsion subgroup multiplication by $n$ has kernel and cokernel of the same size. Hence $d_p-t_p\ge r$ and $s_p\ge p^r$.

The map $E[6]\to E[2]\oplus E[3]$, $P\mapsto(3P,2P)$, is an isomorphism of Galois modules, and it sends the $6$-Kummer cocycle of a point to the $2$- and $3$-Kummer cocycles of that point. Over every completion $K_v$, reduction modulo $2$ and $3$ maps the group of local points modulo $6$ onto the product, by the Chinese remainder theorem. Thus the global Selmer group splits as the product, and an element has exact order $6$ exactly when both components are nonzero. This proves the formula for $Z$, and $Z\ge(2^r-1)(3^r-1)=f(r)$ because $s_2\ge2^r$ and $s_3\ge3^r$. Lemma~\ref{res:Y:lemma:1} gives the identity for the average of $Z$.

Finally, put $\alpha=s_2-2^r\ge0$ and $\beta=s_3-3^r\ge0$. Then

\begin{equation*}
s_6-6^r-\alpha-\beta=s_2s_3-2^r3^r-\alpha-\beta=\alpha\beta+(2^r-1)\beta+(3^r-1)\alpha\ge0,
\end{equation*}

which proves \eqref{eq:Y:pointwise}. No finiteness of $\Sha$ is assumed.
\end{proof}

\subsubsection{Distribution and numerical comparison}

Under $(H_C)$, Lemma~\ref{res:Y:lemma:2} controls the tail of the rank distribution and every exponential moment of the rank with base less than $6$.

\begin{lemma}\label{res:Y:lemma:3}
 If $(H_C)$ holds for some $C$, then uniformly for sufficiently large $X$ and $k\ge1$,

\begin{equation*}
\mathbb P_X(r\ge k)\le\frac{C-6+o(1)}{f(k)}\ll_C6^{-k},\qquad
 \mathbb E_X[b^r\mathbf1_{r\ge k}]\le (C+o(1))(b/6)^k\quad(1\le b<6).
\end{equation*}

If the frequency of each rank converges, then all these exponential moments with base less than $6$ converge to the moments of the limiting distribution. For any subsets $D_X\subseteq\mathcal E_K(X)$ and $1<b<6$ one also has

\begin{equation*}
\mathbb E_X[b^r\mathbf1_{D_X}]\le (C+o(1))^{\log_6 b}\,\mathbb P_X(D_X)^{1-\log_6 b}.
\end{equation*}
\end{lemma}

\begin{proof} We use $Z\ge f(k)\mathbf1_{r\ge k}$, which follows from Lemma~\ref{res:Y:lemma:2} since $f$ is increasing, and $f(k)=6^k(1-2^{-k})(1-3^{-k})\ge6^k/3$. Also $6^r\le s_6$, and $b^r\le6^r(b/6)^k$ on the tail. The $o(1)$ in the upper bound for $\mathbb E_X s_6$ may be taken to be $(\mathbb E_X s_6-C)_+$, which is independent of $k$. For the convergence, truncate to $r<k$: under pointwise convergence of the frequencies the omitted terms tend to zero uniformly, including at $b=1$, so no probability is lost. Hölder's inequality with exponents $1/\log_6 b$ and $1/(1-\log_6 b)$ gives the last assertion. Bounded means alone would not give uniform integrability at the endpoint: the distribution with mass $6^{-n}$ at $n$ and the rest at $0$ has bounded base-$6$ moments, but its tail contribution is $1$ whenever $1\le k\le n$.
\end{proof}

We record the tail \eqref{eq:Y:2} as a separate statement, since it is the form used in Section~\ref{sec:consequences:proofs}.

\begin{lemma}\label{res:Y:lemma:4}
 Under $(H_C)$, inequality \eqref{eq:Y:2} holds for every $k\ge1$, with an error $o(1)$ independent of $k$.
\end{lemma}

\begin{proof} By Lemma~\ref{res:Y:lemma:2}, $Z\ge f(k)\mathbf1_{r\ge k}$ for every curve, and $\mathbb E_XZ=\mathbb E_Xs_6-6+o(1)\le C-6+o(1)$. Dividing by $f(k)>0$ proves the claim.
\end{proof}

For comparison, the known mean $\mathbb E_Xs_5\to6$ already gives $\limsup_X\mathbb E_X5^r\le6$ and, after subtracting the identity, the elementary tail $(5+o(1))/(5^k-1)$. In particular every fixed positive power moment of $r$ was already bounded, since $t^a/5^t$ is bounded on $t\ge0$ for each $a>0$. What Lemma~\ref{res:Y:lemma:3} adds is the larger exponential base and, for instance, control of the base-$5$ moment on every subset of vanishing density.

\subsubsection{Saving more than one unit in the base-$6$ moment}

We now turn to \eqref{eq:Y:1}. By \eqref{eq:Y:pointwise}, the excess of $s_6$ over $6^r$ is at least the sum of the excesses of $s_2$ and $s_3$ over $2^r$ and $3^r$. The means of $s_2$ and $s_3$ are known, so it remains to bound the mean of $2^r+3^r$ from above, and for this we use the mean of $s_5$. The next lemma supplies the pointwise inequality.

\begin{lemma}\label{res:Y:lemma:5}
 For every integer $r\ge0$,

\begin{equation}
2^r+3^r\le3+\tfrac25\,5^r,\label{eq:Y:3}
\end{equation}

with equality exactly at $r=1$ and $r=2$.
\end{lemma}

\begin{proof} At $r=0,1,2,3$ the two sides are $(2,3.4)$, $(5,5)$, $(13,13)$ and $(35,53)$. For $r\ge2$ the increment of the left side from $r$ to $r+1$ is $2^r+2\cdot3^r$ and that of the right side is $\tfrac85\,5^r$. Their ratio $\tfrac58\big((2/5)^r+2(3/5)^r\big)$ is decreasing in $r$ and equals $\tfrac58\cdot\tfrac{22}{25}<1$ at $r=2$. Hence the inequality is strict for all $r\ge3$.
\end{proof}

The constant in \eqref{eq:Y:3} is chosen as follows. The points $(5^r-1,\,2^r+3^r-2)$ for $r=0,1,2,\dots$ have upper concave envelope whose segment above the abscissa $5$, the mean of $s_5-1$, joins the points with $r=1$ and $r=2$; the line through these two points is \eqref{eq:Y:3}. Thus \eqref{eq:Y:3} is the best bound of the form $2^r+3^r\le\lambda+\mu5^r$ for the purpose of bounding the mean of $2^r+3^r$ given only that the mean of $5^r$ is at most $6$.

We can now prove the comparison \eqref{eq:Y:1}.

\begin{lemma}\label{res:Y:lemma:7}
 Unconditionally,

\begin{equation*}
\liminf_X\mathbb E_X(s_6-6^r)\ge g_K=\frac85.
\end{equation*}

Under $(H_C)$ this gives $\limsup_X\mathbb E_X6^r\le C-8/5$.
\end{lemma}

\begin{proof} By \eqref{eq:Y:pointwise} and \eqref{eq:Y:3}, for every curve,

\begin{equation*}
s_6-6^r\ge s_2+s_3-(2^r+3^r)\ge s_2+s_3-3-\tfrac25\,5^r\ge s_2+s_3-3-\tfrac25\,s_5,
\end{equation*}

using $s_5\ge5^r$ from Lemma~\ref{res:Y:lemma:2}. Averaging and applying Lemma~\ref{res:Y:lemma:1} gives the lower bound $3+4-3-\tfrac25\cdot6=\tfrac85$. Subtracting it from the finite upper mean given by $(H_C)$ yields the second assertion. In particular, under $(H_{12})$ the upper bound is $12-8/5=52/5$.
\end{proof}

\begin{remark}\label{rem:Y:Q}
When $K=\mathbb Q$ the constant $g_K$ can be improved to $g_{\mathbb Q}=(46+5\cdot0.5501)/24>2.03$, and the tail \eqref{eq:Y:2} can be improved for $k\ge2$ to $(C-6-2q+o(1))/(f(k)-2\mathbf 1_{k\text{ odd}})$ with $q=0.27505$. The improvements rest on three inputs. First, the theorem of Dokchitser and Dokchitser \cite{DD}, in the formulation of \cite[Theorem~39]{BS5}, gives $(-1)^{d_p-t_p}=w(E)$ for every elliptic curve over $\mathbb Q$ and every prime $p$, where $w(E)$ is the global root number; thus $m=\min_{p\in\{2,3,5\}}(d_p-t_p)\ge r$ has the parity of the root number. Second, Bhargava, Skinner and Zhang \cite[Theorem~16]{BSZ} (see also \cite[Theorem~6]{BS5}) give a finite union of large families of density greater than $0.5501$ on which the two root numbers are equidistributed, so that the proportion of curves with $w(E)=-1$, and hence with $m\ge1$, is at least $0.27505$ in the limit. Third, the second moment $\limsup\mathbb E_Xs_2^2\le15$ of Bhargava, Shankar and Swaminathan \cite[Theorem~1.1]{BSS} controls the curves outside that union. The same three inputs, together with the positive proportion of curves of rank one \cite[Theorem~3]{BSZ}, give over $\mathbb Q$ a positive lower density of curves with $r\le1$, $u_2\ge4$, $u_3\le3$ and divisible $\Sha[3^\infty]$, a positive lower density of curves with a $2$-Selmer element outside $[2]\operatorname{Sel}_4$, and a positive lower proportion of rationally soluble coverings among the $6$-Selmer elements of exact order six. Over a general number field $K$ none of the last three inputs is available: neither a second-moment bound for $s_2$, nor a subfamily of positive density with equidistributed root numbers, nor a positive proportion of curves of rank one is known for curves over $K$ ordered by height. We therefore do not state these refinements over $K$.
\end{remark}

\subsection{Primary groups and covering statistics}\label{sec:aux4}

In this subsection we record the primary decomposition of the Selmer and Tate--Shafarevich groups over $K$, bound the joint tails of the two primary parts, and compare the soluble with the insoluble coverings. We use the notation introduced at the beginning of Section~\ref{sec:consequences}, and we assume $(H_C)$ whenever an upper bound for the mixed mean is needed. All proportions are taken in the full family, and each class count includes its curve. We write $s_n=\#\operatorname{Sel}_n(E/K)$, including zero.

\subsubsection{Arithmetic and statistical inputs}

We first record the primary decomposition of the Selmer and Tate--Shafarevich groups and count the Selmer elements with soluble coverings.

\begin{lemma}\label{res:Z:lemma:1}
 For every curve in the family, let $r=\operatorname{rank}E(K)$, $q_n=\#(E(K)/nE(K))$, $u_n=\#\Sha[n]$. For primes $p$, put $d_p=\log_p s_p$, $t_p=\dim_{\mathbb F_p}E(K)[p]$, $a_p=\log_p u_p$. Then

\begin{equation*}
q_n=n^r\#E(K)[n],\qquad s_n=q_nu_n,\qquad d_p=r+t_p+a_p.
\end{equation*}

Each of $s_6,q_6,u_6$ is the product of the corresponding quantities at $2$ and $3$. Put $x=s_2-1$, $y=s_3-1$, $B=xy$. The numbers of Selmer elements of exact order six, of such elements whose covering has a $K$-rational point, and of such elements whose image in $\Sha$ has exact order six are, respectively,

\begin{equation*}
B,\qquad (q_2-1)(q_3-1),\qquad q_6(u_2-1)(u_3-1).
\end{equation*}
\end{lemma}

\begin{proof} The formula for $q_n$ and the exact sequence

\begin{equation*}
0\to E(K)/nE(K)\to\operatorname{Sel}_n(E/K)\to\Sha[n]\to0
\end{equation*}

were proved in Lemma~\ref{res:Y:lemma:2}; they give $s_n=q_nu_n$ and $d_p=r+t_p+a_p$. For the covering interpretation, the image of a Selmer element in $\Sha[n]\subseteq H^1(K,E)$ is the class of the underlying $E$-torsor of the corresponding $n$-covering (see \cite[\S1]{CFSmin}, which treats $n$-coverings of elliptic curves over number fields). A $K$-rational point trivializes the torsor, and conversely a trivial torsor has a $K$-rational point. The maps $[3],[2]$ from $E[6]$ to $E[2],E[3]$ together form an isomorphism and carry Kummer classes to the two reductions, over $K$ and over every completion. The Chinese remainder theorem on the point quotients therefore splits the Selmer group, and the resulting splitting of the exact sequence splits $\Sha[6]=\Sha[2]\oplus\Sha[3]$. An element has exact order six when both coordinates are nonzero; it has a rational point exactly when both coordinates lie in the images of $E(K)/2E(K)$ and $E(K)/3E(K)$; and each element of $\Sha[6]$ has $q_6$ preimages in $\operatorname{Sel}_6(E/K)$. This proves the counts. No global finiteness of $\Sha$ is needed.
\end{proof}

The next lemma states the statistical inputs in the normalization of this paper.

\begin{lemma}\label{res:Z:lemma:2}
 In this family the following hold.

\begin{enumerate}[leftmargin=*]
\item $N_X\sim c_KX^{5/6}$. The event $T=\{t_2+t_3>0\}$ that $E$ has a $K$-rational point of order $2$ or $3$ has probability $o(1)$, and $\sum_{E\in T}s_2s_3=o(N_X)$.
\item $\mathbb E_X(s_2,s_3,s_4,s_5)\to(3,4,7,6)$, so $\mathbb E_X(x,y)\to(2,3)$.
\end{enumerate}
\end{lemma}

\begin{proof} The count and the four means are Lemma~\ref{res:Y:lemma:1}. A curve in $T$ has a $K$-rational point of order $2$ or of order $3$. Propositions~\ref{prop:aux7} and~\ref{prop:aux39} show that the sums of $s_2s_3$ over the curves with a $K$-rational point of order $2$ and over those with a $K$-rational point of order $3$ are $o(N_X)$. Since $s_2s_3\ge1$, the same bounds give $\#T=o(N_X)$.
\end{proof}

\subsubsection{Marked classes}

We next bound the means of $s_2$ and $s_3$ weighted by the nonzero classes at the other prime.

\begin{lemma}\label{res:Z:lemma:3}
 Under $(H_C)$,

\begin{equation*}
\limsup\mathbb E_X B\le C-6,\quad
\begin{gathered}
 \limsup\frac{\sum_E x s_3}{\sum_E x}\le\frac{C-4}{2},\qquad
 \limsup\frac{\sum_E y s_2}{\sum_E y}\le\frac{C-3}{3},\\
 \limsup\operatorname{Cov}_X(s_2,s_3)\le C-12.
\end{gathered}
\end{equation*}
\end{lemma}

\begin{proof} The bounds follow from $s_6=1+x+y+B$, $x s_3=s_6-s_3$, $y s_2=s_6-s_2$, and Lemma~\ref{res:Z:lemma:2}, which gives $\mathbb E_X x\to2$ and $\mathbb E_X y\to3$. For the covariance we subtract $(\mathbb E_Xs_2)(\mathbb E_Xs_3)\to12$.
\end{proof}

At the target value $C=12$, the upper mean of $B$ is $6$, so the upper mean of the number of cyclic subgroups of order six in the $6$-Selmer group is $3$, since each has two generators. The weighted means are then at most $4$ and $3$, the unweighted means; here each weight is a nonzero class at the other prime.

\subsubsection{Joint tails and covering proportions}

Under $(H_C)$, the Kummer sequence bounds the joint tails of the rank and of the primary parts of $\Sha$.

\begin{lemma}\label{res:Z:lemma:6}
 Under $(H_C)$ one has

\begin{equation*}
\limsup\mathbb E_X(6^r u_6)\le C,\qquad
\limsup\mathbb E_X[q_6(u_2-1)(u_3-1)]\le C-6.
\end{equation*}

For integers $i,j\ge1$ put $K(i,j)=(2^i-1)(3^j-1)$. Then

\begin{equation*}
\mathbb P_X(d_2\ge i,d_3\ge j)\le\frac{C-6+o(1)}{K(i,j)},
\end{equation*}

and the same right side bounds $\mathbb P_X(r+a_2\ge i,\ r+a_3\ge j)$, in particular $\mathbb P_X(a_2\ge i,a_3\ge j)$, for positive integers $i,j$. The errors $o(1)$ are independent of $i$ and $j$.
\end{lemma}

\begin{proof} By Lemma~\ref{res:Z:lemma:1}, $s_6=q_6u_6\ge6^r u_6$, and the integrand $q_6(u_2-1)(u_3-1)$ counts a subset of the $B$ elements of exact order six. The two mean bounds follow from $(H_C)$ and Lemma~\ref{res:Z:lemma:3}. On the event $\{d_2\ge i,d_3\ge j\}$ we have $B\ge K(i,j)$, and $B\ge0$ everywhere; averaging and applying Lemma~\ref{res:Z:lemma:3} proves the tail estimate, with an error independent of the thresholds. Since $d_p=r+t_p+a_p\ge r+a_p$ by Lemma~\ref{res:Z:lemma:1}, the second event is contained in the first.
\end{proof}

Boundedness alone gives $\limsup\mathbb E_X6^r\le C$ and a uniform $O(6^{-k})$ rank tail, by taking $i=j=k$. Already $5^r\le s_5$ bounds every fixed polynomial moment of the rank and gives the direct tail $(5+o(1))/(5^k-1)$. At $C=12$ and $k=3$ the mixed estimate is $6/182=3/91$, compared with $5/124$ directly.

Finally we compare soluble and insoluble coverings, now counting classes rather than curves in the denominator.

\begin{lemma}\label{res:Z:lemma:7}
 Unconditionally,

\begin{equation*}
\liminf_X\frac1{N_X}\sum_{E\in\mathcal E_K(X)}(s_6-q_6)\ge g_K=\frac85.
\end{equation*}

Under $(H_C)$, the lower fraction of all $6$-Selmer elements whose coverings fail the Hasse principle is at least $g_K/C$. At $C=12$ this is $2/15>13.33\%$.
\end{lemma}

\begin{proof} By Lemma~\ref{res:Z:lemma:1}, each curve carries exactly $s_6-q_6$ elements of $\operatorname{Sel}_6(E/K)$ whose coverings have no $K$-rational point, and these are exactly the coverings that fail the Hasse principle. Off the event $T$ of Lemma~\ref{res:Z:lemma:2} we have $E(K)[6]=0$, so $q_6=6^r$ and $s_6-q_6=s_6-6^r$. On $T$ we have $0\le s_6-6^r\le s_6=s_2s_3$ and $0\le s_6-q_6$. Hence

\begin{equation*}
\sum_{E}(s_6-q_6)\ge\sum_E(s_6-6^r)-\sum_{E\in T}s_2s_3,
\end{equation*}

and the last sum is $o(N_X)$ by Lemma~\ref{res:Z:lemma:2}. Lemma~\ref{res:Y:lemma:7} now proves the first assertion. For the second we divide by $\sum_Es_6=M_X$, whose upper mean is at most $C$ under $(H_C)$.
\end{proof}

\subsection{The arithmetic consequences of the main theorem}\label{sec:consequences:proofs}

We now specialize Sections~\ref{sec:aux3} and~\ref{sec:aux4} to the bound of Theorem~\ref{thm:main}. By that theorem the hypothesis $(H_C)$ holds with $C=12$, so all the estimates of those sections apply with $C=12$.
\begin{proof}[Proof of Theorem~\ref{thm:cons-joint}]
The first weighted mean is $(M_X-\sum s_3)/(\sum s_2-N_X)$, and the second is $(M_X-\sum s_2)/(\sum s_3-N_X)$. By Theorem~\ref{thm:main} and Lemma~\ref{res:Z:lemma:2} they tend to $(12-4)/2$ and $(12-3)/3$. The covariance tends to $12-3\cdot4=0$. The Kummer exactness of Lemma~\ref{res:Z:lemma:1} gives $s_i=q_iu_i$ with $q_i=i^{r_E}\#E(K)[i]$, so $6^{r_E}u_6\le s_6$. Finally, Lemma~\ref{res:Z:lemma:6} with $C=12$ bounds the two simultaneous tails by $6/((2^i-1)(3^j-1))$; for the tail of $\Sha[2]$ and $\Sha[3]$ we use the containment $\{a_2\ge i,a_3\ge j\}\subseteq\{d_2\ge i,d_3\ge j\}$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:cons-rank}]
By \eqref{eq:Y:1}, $\liminf\mathbb E_X(s_6-6^{r_E})\ge g_K$ in this family. Subtracting this from the upper mean $12$ of $s_6$ given by Theorem~\ref{thm:main} gives the first bound. Lemma~\ref{res:Y:lemma:4} with $C=12$ gives the tail bound, uniformly in $k$, and $f(k)\ge6^k/3$ gives $\ll6^{-k}$. At $k=3$ and $k=4$ the bounds are $6/(7\cdot26)=3/91$ and $6/(15\cdot80)=1/200$. Moreover, for $1\le b<6$ the mean of $b^{r_E}$ on $r_E\ge k$ is at most $(b/6)^k\mathbb E_X6^{r_E}$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:cons-sha}]
The first assertion is the first part of Lemma~\ref{res:Z:lemma:7}. The second is its second part with $C=12$, which is allowed by Theorem~\ref{thm:main}: the denominator $\sum_Es_6=M_X$ counts all $6$-Selmer elements, including those of lower order and zero, and $M_X/N_X\to12$. The bound is therefore not a lower density of curves with an element of exact order six in $\Sha$.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{mixed-selmer-mean-numberfield}
\end{document}